\documentclass[11pt,leqno]{amsart}
\usepackage[letterpaper,textwidth=6.1in,textheight=8.8in,centering]{geometry}
\usepackage{amsmath,amssymb,mathtools,mathrsfs,bm,enumitem,microtype}
\usepackage{needspace,etoolbox}
\usepackage[T1]{fontenc}
\usepackage{lmodern,xcolor,booktabs,array,longtable}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,allcolors=blue,linktoc=page]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\hypersetup{pdftitle={Cluster Structures and Deformed W-Algebras I: q-Wronskians and Poisson Geometry},pdfauthor={Anton M. Zeitlin},bookmarksdepth=3}
\numberwithin{equation}{section}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}%
  {.8\baselineskip \@plus .2\baselineskip}{-.5em}%
  {\normalfont\normalsize\bfseries}}
\makeatother
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{solutionlemma}{Lemma}
\newtheorem{solutiontheorem}[solutionlemma]{Theorem}
\newtheorem{solutionprop}[solutionlemma]{Proposition}

\newtheorem{citedresult}{Proposition}[section]

\crefname{citedresult}{proposition}{propositions}
\Crefname{citedresult}{Proposition}{Propositions}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem*{definition*}{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\OrdCl}{\mathcal C}
\newcommand{\U}{\mathcal U}
\newcommand{\R}{\mathcal R}
\newcommand{\InvRing}{\mathcal I}
\newcommand{\Wr}{\mathscr W}
\newcommand{\wt}{\operatorname{wt}}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\id}{id}
\title[Cluster Structures and Deformed $W$-Algebras I]{Cluster Structures and Deformed $W$-Algebras I: $q$-Wronskians and Poisson Geometry}
\author[A. M. Zeitlin]{Anton M. Zeitlin}
\address{School of Mathematics,\newline
  Georgia Institute of Technology,\newline
  686 Cherry Street,\newline
  Atlanta, GA 30332-0160, USA}

\email{\href{mailto:zeitlin@gatech.edu}{zeitlin@gatech.edu}}
\date{}
\AtBeginEnvironment{abstract}{%
  \hyphenpenalty=10000\relax\exhyphenpenalty=10000\relax}
\begin{document}
\begin{abstract}
Universal $q$-Wronskians encode $q$-opers in Steinberg normal form together with their trivializations to a fixed Cartan twist. They generalize the $q$-Wronskian matrices of scalar $q$-difference equations and also arise in the ODE/IM correspondence. Their generalized minors satisfy the $QQ$-relations, which led to a cluster algebra interpretation of $QQ$-systems.

We recover classical difference $W$-algebras in every finite simple type from these cluster structures. We construct a cluster-compatible Poisson bracket on the Wronskian space. The bracket of two Steinberg parameters is polynomial in the parameters and their lattice translates. The Hamiltonian action of these classical $W$-algebras on the Steinberg parameters lifts to a regular action on the entire space of \mbox{universal $q$-Wronskians}.

Ratios of shifted principal minors give the Miura variables and carry the free-field Poisson brackets. In these variables the Steinberg parameters become fundamental $q$-characters or their folded analogues. This identifies the coefficient Poisson algebras with both classical limits of the Frenkel--Reshetikhin deformed $W$-algebra in the automorphism-twisted and untwisted constructions. Varying the initial value of the universal $q$-Wronskian induces a Lie algebra action on two character algebras. The negative Chevalley generators act by extended screenings.

The Wronskian coordinate ring and its subring of invariants under a maximal unipotent subgroup are upper cluster algebras. Cluster variables generate the full ring in every type. We prove the same for the invariant ring except in the untwisted $G_2$ and $F_4$ cases. For $G_2$, we compute the nonzero quotient of the invariant ring by the cluster algebra as a module over the Steinberg parameter ring. We determine the conductor and normalization of the cluster algebra and prove that it is not finitely generated over the parameter ring. For $F_4$, we reduce the open problem to three fundamental degrees.
\end{abstract}
\maketitle
\vspace{-11pt}
{\fontsize{10pt}{10.5pt}\selectfont\tableofcontents}
\clearpage

\section{Introduction}\label{sec:classical-intro}

Classical $W$-algebras arose in part from the Hamiltonian theory
of the Korteweg--de Vries (KdV) equation. Lax \cite{LaxKdV}
described this nonlinear equation as an evolution of the potential
$V$ in the linear differential operator $L=\partial_x^2+V(x)$.
The KdV flow belongs to a hierarchy of commuting flows on the
space of such operators.

Gel'fand and Dickey \cite{GD76} extended this hierarchy to operators of higher order,
\[
 L=\partial_x^n+\sum_{a=2}^n w_a(x)\partial_x^{n-a},
 \qquad n\geq 2.
\]
The flows on the coefficients $w_2,\ldots,w_n$ are Hamiltonian
with respect to two compatible Poisson brackets. With the second
Adler--Gel'fand--Dickey bracket \cite{Adler,GD78}, the differential
polynomials in these coefficients form the classical $W$-algebra
of $\mathfrak{sl}_n$. For $n=2$ this is the classical Virasoro
algebra, generated by the field $w_2=V$ up to normalization.

How does $\mathfrak{sl}_n$ enter this description? Writing $Lf=0$
as a first-order system for $(f^{(n-1)},\ldots,f)^{\mathsf T}$
gives a companion matrix of trace zero, since $L$ has no
$\partial_x^{n-1}$ term. Drinfeld and Sokolov \cite{DrinfeldSokolov}
considered a larger class of first-order systems with traceless
matrices having ones on the first subdiagonal and zeros below it.
Each system has a unique companion form under upper triangular
changes of basis with ones on the diagonal. Hamiltonian reduction
by these $x$-dependent gauge transformations recovers the second
bracket on the coefficients of $L$.

Drinfeld--Sokolov reduction extends to every simple Lie algebra
$\mathfrak g$.
The resulting gauge classes are now called \emph{opers} \cite{BDOpers}. In rank
$r$ the $r$ coefficients of a normal form generate the principal
classical $W$-algebra of $\mathfrak g$ as a differential algebra
\cite{dDSKV}.

One way to deform this reduction is to replace differential
equations by systems in which the spectral variable $u$ undergoes
the multiplicative shift $u\mapsto qu$.
This leads to difference Drinfeld--Sokolov reduction \cite{FRSTS,SS}.
A second approach arose from the study of the center of a quantum
affine algebra at the critical level \cite{FRVirasoro}. It led to
a two-parameter deformed $W$-algebra \cite{FR,FHR}. Letting either
parameter tend to one gives a classical limit. How do the two
resulting Poisson brackets compare with the bracket obtained by
reduction?

We recover both classical limits in every finite simple type.
Our cluster coordinates come from solutions of the difference
equations. We construct Poisson brackets compatible
with cluster mutation and show that they induce polynomial
brackets on the coefficients of the equations
(Theorem~\ref{intro:cl-main}). To compare with reduction, we
represent these coefficients by formal series, called currents.
With the choice of shift in Theorem~\ref{intro:classical-limits},
difference Drinfeld--Sokolov reduction gives the same brackets
on the currents up to an overall sign. When roots have different
lengths, one of the two reductions combines the shift with a
Dynkin diagram automorphism.

Why use a whole basis of solutions to study the coefficients?
The reason is already visible in the differential equation
\[
 f''(x)+V(x)f(x)=0.
\]
A single solution $f$ determines $V$ wherever $f$ is nonzero.
Indeed, for $h=f'/f$ we have
\[
 V=-h'-h^2.
\]
This is the rank-one \textbf{Miura transformation} \cite{Miura1968}.
Rescaling $f$
by a nonzero constant leaves $h$ unchanged. At a zero of $f$,
the logarithmic derivative has a pole even if $V$ is regular there.

A second, linearly independent solution $g$ allows us to recover
$V$ without dividing by $f$. The determinant $f'g-fg'$ is constant
by the equation, so we can normalize it to one.

The \textbf{Wronskian matrix} $F$ of the two solutions then satisfies
\[
 F(x)=\begin{pmatrix}f'(x)&g'(x)\\ f(x)&g(x)\end{pmatrix},
 \qquad
 F'(x)F(x)^{-1}=\begin{pmatrix}0&-V(x)\\1&0\end{pmatrix}.
\]
Since $\det F=1$, the second identity recovers $V$ even at a zero
of $f$. A change of normalized basis multiplies $F$ on the right
by a constant matrix in $SL_2$ and leaves $F'F^{-1}$ unchanged.
Thus a Hamiltonian flow of the potential $V$ leaves open how
the initial basis of solutions should vary. The Poisson bracket
we construct answers this question in the difference setting.

\paragraph{The difference equation.}
Under the shift $u\mapsto qu$ a pair of consecutive values
replaces a solution and its derivative. For $q,u_0\in\mathbb C^\times$
we write $u_j=q^ju_0$ and consider two sequences $a=(a_j)$ and
$b=(b_j)$, $j\in\mathbb Z$. When these sequences come from
functions of $u$, we have $a_j=a(u_j)$ and $b_j=b(u_j)$.
We assume that their \textbf{$q$-Wronskian matrix}
\[
 S_j=\begin{pmatrix}a_{j+1}&b_{j+1}\\a_j&b_j\end{pmatrix}
\]
has determinant one for every $j$.

What equation do these sequences satisfy? The matrix
$A_j=S_{j+1}S_j^{-1}$ carries the columns of $S_j$ to those of
$S_{j+1}$. Since the second row of $S_{j+1}$ is the first row
of $S_j$, the second row of $A_j$ is $(1,0)$. The condition
$\det A_j=1$ fixes the upper right entry. Denoting the remaining
entry by $\vartheta_j$, we obtain
\[
 A_j=C(\vartheta_j),\qquad C(t)=\begin{pmatrix}t&-1\\1&0\end{pmatrix}.
\]
The first row of $S_{j+1}=C(\vartheta_j)S_j$ gives the same scalar
equation for both columns. For the second column it reads
\[
 b_{j+2}+b_j=\vartheta_j b_{j+1}.
\]
For $b_{j+1}\ne 0$ the formula
$\vartheta_j=b_{j+2}/b_{j+1}+b_j/b_{j+1}$ is the difference
analogue of the Miura formula for $V$. Even when $b_{j+1}=0$,
the matrix $S_{j+1}S_j^{-1}$ still determines $\vartheta_j$.

\Needspace{10\baselineskip}
\paragraph{The normal form in higher rank.}
The condition $\det C(t)=1$ plays the role of the trace-zero
condition on the differential companion matrix. To see how to
construct a higher-order difference equation, we first pass from
$SL_2$ to $SL_3$. We let one copy of $C(t)$ act on the
first two coordinates and another on the last two. Their product is
\[
 \begin{pmatrix}t_1&-1&0\\1&0&0\\0&0&1\end{pmatrix}
 \begin{pmatrix}1&0&0\\0&t_2&-1\\0&1&0\end{pmatrix}
 =
 \begin{pmatrix}t_1&-t_2&1\\1&0&0\\0&1&0\end{pmatrix}.
\]
The two lower rows shift the entries of a column by one place.
The top row gives the next value of a solution in terms of the
preceding three.

The two copies of $SL_2$ in this example correspond to the two
simple roots of $SL_3$. This observation extends the construction to
any simple, simply connected algebraic group $G$ over $\mathbb C$.
We fix a maximal torus $H\subset G$ and a choice of positive roots.
A choice of parametrizations of the positive simple root subgroups,
called a \textbf{pinning}, fixes a homomorphism
$\varphi_i:SL_2\to G$ for each simple root $i$. We write
$z_i(t)=\varphi_i(C(t))$.

The products of the $z_i(t_i)$ in a fixed order, with each simple
root occurring once and the parameters varying independently,
form the \textbf{Steinberg section} \cite{Steinberg}. For meromorphic
$t_i(u)$ the system in a faithful representation of $G$ is
\[
 s(qu)=A(u)s(u),\qquad
 A(u)=\prod_i^{\longrightarrow}z_i(t_i(u)).
\]
The arrow indicates the chosen order. We call the functions
$t_i(u)$ that parametrize $A(u)$ the \textbf{Steinberg parameters}.
They play the role of the coefficients in the scalar equation.
In rank one, for instance, $\vartheta_j=t_1(u_j)$.

The matrix $A(u)$ defines a \textbf{$q$-connection}. It identifies
the vector space at $u$, called the fiber at $u$, with the fiber
at $qu$. To see the geometric condition on $A(u)$ that defines
a $q$-oper, we first consider solutions that vanish at a given
lattice point.

In the $SL_2$ example the column at $u=u_j$ is
$(b_{j+1},b_j)^{\mathsf T}$. Thus the condition $b_j=0$
singles out the line $L_u=\mathbb C(1,0)^{\mathsf T}$ in
the fiber at $u$.

At $qu$ the column is $(b_{j+2},b_{j+1})^{\mathsf T}$.
In this fiber we can compare two lines. The image
$C(\vartheta_j)L_u$ corresponds to solutions with $b_j=0$,
whereas $L_{qu}$ corresponds to solutions with $b_{j+1}=0$.
These lines are distinct, since
\[
 C(\vartheta_j)L_u=\mathbb C(\vartheta_j,1)^{\mathsf T},
 \qquad L_{qu}=\mathbb C(1,0)^{\mathsf T}.
\]
Equivalently, a nonzero solution of the second-order equation
cannot vanish at two consecutive lattice points.

In the $SL_3$ example, requiring the last entry of a column to
vanish defines a plane. Requiring the last two entries to vanish
defines a line in that plane. For $SL_n$ these successive
vanishing conditions give the standard full flag, a nested
sequence of subspaces of dimensions $1,\ldots,n-1$. We now
compare the image of the flag at $u$ with the flag at $qu$.

For a general $G$ a flag is a point of $G/B_+$, where $B_+$ is the
Borel subgroup determined by the positive roots. Let $c$ be the
Coxeter element obtained by multiplying the simple reflections in
the order of the Steinberg factors. Two flags $g_1B_+$ and $g_2B_+$
have \emph{relative position} $c$ if
$g_1^{-1}g_2\in B_+\dot c B_+$, where $\dot c$ represents $c$ in
the normalizer of $H$. For $SL_2$ this condition says precisely
that the two lines are distinct.

A $q$-connection equipped with a flag $F_+(u)$ in each fiber is a
\textbf{$(G,q)$-oper} if $F_+(qu)$ and $A(u)F_+(u)$ have relative
position $c$. This definition extends the one for $SL_n$ in
\cite{KSZOpers} to general $G$ \cite{FKSZ}.

To specify the normal form we take the oper flag to be $B_+$
in every fiber. The oper condition then gives $A(u)\in B_+\dot cB_+$.
Writing $N_+$ for the unipotent radical of $B_+$, we impose
the additional condition $A(u)\in N_+\dot cN_+$ for the lift
$\dot c=\prod_i^{\longrightarrow}z_i(0)$. Within this cell each
orbit under $N_+$-valued changes of trivialization has a unique
representative in the Steinberg section
(Subsection~\ref{subsec:oper-reductions} and
Corollary~\ref{cor:normalization-difference}).

\enlargethispage{1.6\baselineskip}
\paragraph{The universal $q$-Wronskian.}
On the integer lattice a fundamental solution matrix with initial
value $S_0\in G$ satisfies $S_{j+1}=A(u_j)S_j$. Thus two successive
values determine $A(u_j)=S_{j+1}S_j^{-1}$, as in rank one.

The points $u_j=q^ju_0$, $j\in\mathbb Z$, form the orbit of
$u_0$ under the shift $u\mapsto qu$. So far we have chosen an
initial basis at $u_0$ and followed it along this orbit.
We now seek a single meromorphic change of basis $W(u)$ on
the whole spectral domain. What form should the equation take
in this basis?

To see which constant systems arise naturally, we return to
the rank-one equation and suppose that $\vartheta_j=t$ for all $j$.
The characteristic polynomial of the companion matrix $C(t)$ is
$\lambda^2-t\lambda+1$. Since $\det C(t)=1$, its eigenvalues
are reciprocal. We denote them by $\zeta$ and $\zeta^{-1}$,
so that $t=\zeta+\zeta^{-1}$.
For $t\ne\pm2$ these eigenvalues are distinct, and the scalar
equation has two independent solutions $\zeta^j$ and $\zeta^{-j}$.
In an eigenbasis of $C(t)$ the system therefore takes the form
\[
 v_{j+1}=Zv_j,\qquad Z=\operatorname{diag}(\zeta,\zeta^{-1}).
\]
On the lattice we could absorb $Z$ into the basis, since
$Z^{-j}v_j$ is constant. Counting steps from $u_m$ gives the
constant vector $Z^{m-j}v_j$ instead. The multipliers $\zeta$
and $\zeta^{-1}$ are independent of the starting point, so we
retain them in the normal form.

For a general $G$ the maximal torus $H$ plays the role of the
diagonal subgroup of $SL_2$. We fix an element $Z\in H$, called
the \textbf{Cartan twist}, and consider systems that can be
brought to the form $v(qu)=Zv(u)$. In a basis diagonalizing $H$,
each component of $v$ then satisfies a scalar equation with a
constant multiplier. Substituting $v(u)=W(u)s(u)$ gives
$W(qu)A(u)=ZW(u)$. Thus we seek a meromorphic $G$-valued
function $W$ satisfying
\begin{equation}\label{intro:meromorphic-connection}
 A(u)=W(qu)^{-1}ZW(u).
\end{equation}
With $A(u)$ in the Steinberg section, we call such a $W$ a
\textbf{universal $(G,q)$-Wronskian}, or simply a
\textbf{universal $q$-Wronskian} when $G$ is understood.
The notion of a $(G,q)$-Wronskian was introduced in \cite{KZ}
as a generalization of the $q$-Wronskian matrix for $SL_n$
\cite{KSZOpers,KZToroidal}. Its universal form first appeared
in \cite[\S4.4]{KZ} and was studied further in \cite{Miura}.

On the orbit $u_j=q^ju_0$ we write $W_j=W(u_j)$. Iterating the
constant system gives $v_j=Z^jv_0$. Returning to the original
basis, we obtain the fundamental solution matrix
\[
 S_j=W_j^{-1}Z^j,\qquad S_{j+1}=A(u_j)S_j.
\]
Equivalently, $W_j=Z^jS_j^{-1}$. Thus in rank one the universal
$q$-Wronskian is the inverse of the $q$-Wronskian matrix multiplied
on the left by $Z^j$. Since $S_0=W_0^{-1}$, the solution with
initial value $s_0$ is $s_j=W_j^{-1}Z^jW_0s_0$.

Two successive values of $W$ determine the Steinberg parameters
$\vartheta_{i,j}=t_i(u_j)$ through the equation
\begin{equation}\label{intro:forward-recurrence}
 W_{j+1}^{-1}ZW_j
   =\prod_i^{\longrightarrow}z_i(\vartheta_{i,j}),
 \qquad j\in\mathbb Z.
\end{equation}
We now study \eqref{intro:forward-recurrence} as an algebraic
system on the integer lattice. We keep $Z$ fixed and allow $W_0$
and all the $\vartheta_{i,j}$ to vary independently, without
requiring the $W_j$ to be values of a single meromorphic function.
The equation determines all other $W_j$ by regular operations in
both directions, since $z_i(t)$ and its inverse are polynomial in $t$.
The resulting \textbf{space of discrete universal $q$-Wronskians}
has coordinate ring
\[
 \mathcal R=\mathbb C[G]\otimes
       \mathbb C[\vartheta_{i,j}:i\text{ a simple root},\ j\in\mathbb Z].
\]
The first factor records $W_0$ and the second the Steinberg
parameters $\vartheta_{i,j}$. Each regular function involves
only finitely many lattice sites.

\enlargethispage{1.3\baselineskip}
\paragraph{The Poisson bracket.}
A Poisson bracket on the ring of Steinberg parameters would
assign to each Hamiltonian $f$ in this ring a variation
$\delta_f\vartheta_{i,j}=\{f,\vartheta_{i,j}\}$. How should
$W_0$ vary with the parameters? We construct the bracket first
on the space of discrete universal $q$-Wronskians and then prove
that it restricts to the ring of Steinberg parameters. The same
bracket gives $\delta_f W_0=\{f,W_0\}$ and hence determines the
variation of every $W_j$.

To choose coordinates for this bracket, we return to rank one.
The scalar equation at $j-1$ and the condition $\det S_j=1$
give the two identities
\[
 \underbrace{\vartheta_{j-1} b_j=b_{j-1}+b_{j+1}}_{TQ\text{-relation}},
 \qquad
 \underbrace{a_{j+1}b_j-a_jb_{j+1}=1}_{QQ\text{-relation}}.
\]
The scalar equation on the left has the form of
\textbf{Baxter's $TQ$-relation} in quantum integrable systems
\cite{Baxter1972}. There $T$ and $Q$ denote the eigenvalues of
a transfer matrix and a $Q$-operator on a common eigenvector
\cite{BLZq,FH}.
Here $\vartheta_{j-1}$ plays the role of $T$ and the solution $b$
that of $Q$. The \textbf{$QQ$-relation} on the right involves
two $Q$-functions, the solutions $a$ and $b$.

If we use the values of $b$ alone as coordinates, the $TQ$-relation
lets us exchange $b_j$ for $\vartheta_{j-1}$. With a suitable choice
of coordinates from both solutions, the $QQ$-relation lets us
exchange the same $b_j$ for $a_{j+1}$. These changes of coordinates
are examples of \textbf{cluster mutation}.

In higher rank, certain matrix coefficients in the fundamental
representations of $G$, called \textbf{generalized minors}, replace
the solution values. Their $QQ$-relations generalize the
determinant identity \cite{FKSZ,KZ}. Eliminating auxiliary minors
gives analogues of the exchange~$b_j\leftrightarrow\vartheta_{j-1}$.
Starting with a suitable collection of minors, we obtain new coordinate systems, called
\textbf{clusters}, by successive mutations.

The Miura formula involves ratios of solution values. For
coordinates $X,Y$ in the same cluster we therefore seek a
\textbf{log-canonical} bracket, that is, a bracket of the form
\[
 \{X,Y\}=\Lambda_{XY}XY,\qquad \Lambda_{XY}\in\mathbb C.
\]
By the product rule the bracket of two ratios of cluster coordinates
then has the same form. We require this property in every cluster,
as in the definition of a compatible Poisson bracket
\cite{GSVPoisson}. We construct such a bracket and prove that it
preserves $\mathcal R$.

A priori the bracket of two Steinberg parameters could depend
on $W_0$. We prove that it is a polynomial in the parameters
and their shifts alone. By expressing the parameters in terms
of ratios of shifted minors, we identify the resulting Poisson
algebra with a classical limit of the deformed $W$-algebra
(Theorem~\ref{intro:cl-main}).

In simply laced type, where all roots have the same length,
the two classical limits give the same bracket \cite{FR,FHR}.
When root lengths differ, the $q$-opers described above give
only one of the two brackets. To recover the other, we work with
a simply laced group and let a Dynkin diagram automorphism
permute its simple roots at each lattice step.

In both constructions we use the minors themselves to study
regularity at their zeros. In rank one the Miura formula recovers
$\vartheta_{j-1}$ from three consecutive values of $b$ by dividing
by $b_j$. If $b_j=0$,
the condition $\det S_j=1$ forces $a_j\ne0$, so we can use the
other solution $a$ instead. Since the bracket preserves $\mathcal R$,
every polynomial Hamiltonian in the Steinberg parameters acts
regularly on the pair of solutions even at such a zero
(Theorem~\ref{intro:cl-main}\textup{(iii)}). To understand the role
of the second solution, we first examine what one solution
determines at a zero.

\subsection{The rank-one universal \texorpdfstring{$q$}{q}-Wronskian and its scalar equation}
\label{intro:rank-one}

In this subsection we express the universal $q$-Wronskian for
$SL_2$ in terms of two solutions of the scalar equation. We then
compare the two choices of cluster coordinates, using the
$TQ$-relation for a single solution and the $QQ$-relation for the pair.

For $SL_2$ we have $\vartheta_{1,j}=\vartheta_j$, and
\eqref{intro:forward-recurrence} takes the form
\[
 z_1(t)=\begin{pmatrix}t&-1\\1&0\end{pmatrix},
 \qquad W_{j+1}^{-1}ZW_j=z_1(\vartheta_{1,j}).
\]
In the products obtained by iterating $S_{j+1}=z_1(\vartheta_{1,j})S_j$,
the indices decrease from left to right. To put them in increasing
order, we reverse the lattice index. Site $k$ in the reversed
order is the original site $-k$. The step ending there starts at
$-k-1$, so in every rank we write $\theta_{i,k}=\vartheta_{i,-k-1}$.
In rank one we set $P_k=a_{-k}$, $Q_k=b_{-k}$ and
\begin{equation}\label{intro:rank-one-dictionary}
 g_k=S_{-k}=W_{-k}^{-1}Z^{-k},\qquad
 W_j=Z^jg_{-j}^{-1},\qquad
 \theta_k=\theta_{1,k}=\vartheta_{1,-k-1}.
\end{equation}
Substituting $j=-k-1$ in \eqref{intro:forward-recurrence} gives
\[
 g_kg_{k+1}^{-1}
 =W_{-k}^{-1}ZW_{-k-1}=z_1(\theta_k).
\]
The second row $(P_k,Q_k)$ of $g_k=z_1(\theta_k)g_{k+1}$ is
the first row of $g_{k+1}$. Thus
\begin{equation}\label{intro:rank-one-matrix}
 g_k=\begin{pmatrix}P_{k-1}&Q_{k-1}\\P_k&Q_k\end{pmatrix}\in SL_2,
 \qquad
 g_k=\begin{pmatrix}\theta_k&-1\\1&0\end{pmatrix}g_{k+1}.
\end{equation}
In these coordinates the upper right entry gives the $TQ$-relation
\begin{equation}\label{intro:cl-scalar}
 Q_{k-1}+Q_{k+1}=\theta_kQ_k,
\end{equation}
and the upper left entry gives the same scalar equation for $P$.
Each column of $g_k$ consists of two consecutive values of a
solution. For fixed coefficients, these two values determine
the solution in both directions.

\enlargethispage{1.5\baselineskip}
The $QQ$-relation is the determinant identity
\[
 P_{k-1}Q_k-Q_{k-1}P_k=1.
\]
By \eqref{intro:cl-scalar} the discrete Wronskian on the left is
independent of $k$. Conversely, any two solutions with Wronskian
one define $g_k\in SL_2$ by \eqref{intro:rank-one-matrix}.
The initial matrix $g_0$ and the coefficients $\theta_k$ determine
the full sequence.

For $Z=\operatorname{diag}(\zeta,\zeta^{-1})$, we have
\[
 Q_k=(g_k)_{22}=(g_k^{-1})_{11}=\zeta^k(W_{-k})_{11}.
\]
Thus $Q_k$ is the upper left entry of $g_k^{-1}$, the
\emph{principal minor} we use for $SL_2$. The first column of $g_k$
records the companion solution $P$.

For a meromorphic universal $q$-Wronskian, we write
$\mathcal Q(u)=W_{11}(u)$. Since $u_{-k}=q^{-k}u_0$, we have
$Q_k=\zeta^k\mathcal Q(u_{-k})$. The coefficient
$\theta_k=\vartheta_{1,-k-1}=t_1(q^{-1}u_{-k})$ belongs to the
step from $q^{-1}u_{-k}$ to $u_{-k}$. Setting $u=u_{-k}$ in
\eqref{intro:cl-scalar} and cancelling $\zeta^k$ gives
\[
 \zeta\,\mathcal Q(q^{-1}u)+\zeta^{-1}\mathcal Q(qu)
     =t_1(q^{-1}u)\mathcal Q(u).
\]

At a zero of $\mathcal Q$ where the coefficient and the shifted
values are regular, the two terms on the left must cancel.
In the nondegenerate polynomial setting of \cite{FKSZ,KZ}, these
cancellation conditions at the roots of the $Q$-polynomials give
the Bethe equations.

If $\mathcal Q\not\equiv0$, the $TQ$-relation determines $t_1$
uniquely as a meromorphic function. We can divide by $\mathcal Q(u)$
away from its zeros and continue the quotient across them.

On the integer lattice we have no such continuation.
For $Q_k\ne0$, \eqref{intro:cl-scalar} gives
\[
 \theta_k=\frac{Q_{k-1}}{Q_k}+\frac{Q_{k+1}}{Q_k}.
\]
This is the rank-one difference Miura formula. When $Q_{k-1}$
is also nonzero, $\theta_k$ is the sum of the ratio $Q_{k+1}/Q_k$
and the inverse of the preceding ratio $Q_k/Q_{k-1}$.

In the coordinates $(Q_\ell)_{\ell\in\mathbb Z}$ the $TQ$-relation
exchanges $Q_k$ with $\theta_k$ by mutation, leaving all
other $Q_\ell$ fixed.
Each set of coordinates gives a
torus on which all its entries are nonzero. On the overlap of
the two tori we can solve for either exchange partner in terms
of the other.

When $Q_k=0$, equation~\eqref{intro:cl-scalar} reduces to
$Q_{k+1}=-Q_{k-1}$. Can we nevertheless recover $\theta_k$
from the \emph{entire} sequence $Q$?

The answer is no. Only the equation at site $k$ involves
$\theta_k$, and there it is multiplied by $Q_k$. We can
therefore vary $\theta_k$ freely without changing $Q$.

For example, the initial rows $(P_{-1},Q_{-1})=(0,1)$ and
$(P_0,Q_0)=(-1,0)$ have determinant one. The next row is
$(-\theta_0,-1)$. Varying $\theta_0$ alone changes $P_1$ but
leaves every $Q_k$ unchanged. At $\theta_0=0$ both exchange partners vanish.

The two solutions together determine $\theta_k$ by a formula
that is regular even at $Q_k=0$. Taking the determinant of the
rows at $k-1$ and $k+1$ and using \eqref{intro:rank-one-matrix} gives
\[
 \theta_k=P_{k-1}Q_{k+1}-Q_{k-1}P_{k+1}.
\]

What is lost when we retain the coefficients and $Q$ but forget
$P$? Right multiplication of all $g_k$ by the same lower
unitriangular matrix replaces $P_k$ by $P_k+aQ_k$ and fixes $Q_k$
and every $\theta_k$. Conversely, two companions with the prescribed determinant differ
by a multiple of $Q$ on the two initial rows. Since their difference
also satisfies \eqref{intro:cl-scalar}, the same multiple works at
every site. For $S=\mathbb C[\theta_k:k\in\mathbb Z]$,
the three coordinate rings are
\[
 \underbrace{S}_{\text{equation coefficients}}
 \ \subset\
 \underbrace{\mathbb C[Q_{-1},Q_0]\otimes S}_{\text{coefficients and initial values of $Q$}}
 \ \subset\
 \underbrace{\mathbb C[SL_2]\otimes S}_{\text{data for $P$ and $Q$}}.
\]
The middle ring consists of the regular functions invariant
under the change of companion. For fixed Steinberg parameters,
the pair $(Q_{-1},Q_0)$ can be any nonzero vector in $\mathbb C^2$.
It specifies a line together with a nonzero vector on it,
a \emph{decorated flag} for $SL_2$. The quotient is the punctured
plane, and its affine closure adds the origin. Allowing the
parameters to vary gives the middle ring, which we call the
\textbf{decorated coordinate ring}. The last ring is the
\textbf{full coordinate ring} of the universal $q$-Wronskian.

The example at $Q_0=0$ explains why we retain the coefficients in
the middle ring. On the initial cluster torus, where every $Q_k$ is
nonzero, the Miura formula recovers each $\theta_k$. Conversely,
any sequence of nonzero $Q_k$ gives such coefficients and the two
initial values $Q_{-1},Q_0$. Thus the $Q_k$, $k\in\mathbb Z$, are
algebraically independent over $\mathbb C$ and generate the
fraction field of the decorated coordinate ring.

What replaces $Q_k$ when we use both solutions?
For any $k$ we can take as coordinates
\[
 \ldots,Q_{k-2},Q_{k-1},Q_k,P_k,P_{k+1},P_{k+2},\ldots .
\]
When these coordinates are nonzero, the determinant identity
recovers the remaining values of $P$ to the left and of $Q$ to
the right. The $QQ$-relation
\[
 Q_kP_{k-1}=1+Q_{k-1}P_k
\]
exchanges $Q_k$ with $P_{k-1}$. This mutation moves the site
where we retain both solutions from $k$ to $k-1$ and leaves
all other coordinates fixed.

\subsection{Generalized minors and the full and decorated coordinate rings}
\label{intro:two-seeds}

In this subsection we describe the two choices of cluster coordinates
in higher rank. We then explain how a diagram automorphism enters
the construction of the two classical limits and state the results
on the corresponding coordinate rings.

\subsubsection{Generalized minors and the two cluster structures}
\label{intro:seed-geometry}

Here we explain how the choice between retaining one solution
and retaining a normalized pair of solutions extends to higher
rank. We first express the Miura variables as ratios of shifted
principal minors. We then describe the cluster structures on the
decorated and full coordinate rings.

In rank one a nonzero solution $b$ determines the line spanned by
$(b_{j+1},b_j)^{\mathsf T}$ at each site $j$. The connection carries
each line to the next. This line is transverse to the oper flag,
the first coordinate line, precisely when $b_j\ne0$. Thus
transversality at sites $j$ and $j+1$ says exactly that the ratio
$b_j/b_{j+1}$ is defined and nonzero.

The higher-rank analogue of this family of lines is a second
flag preserved by the connection. Let $B_-$ be the Borel
subgroup opposite to $B_+$. A \textbf{Miura structure} is a choice
of such a flag $F_-(u)\in G/B_-$. In Steinberg normal form the
oper flag is the standard flag $B_+$.

Suppose the two flags are transverse at both
$u$ and $qu$. At each of these points we can then write the second
flag uniquely in the form $UB_-$ with $U\in N_+$. For $SL_n$,
$N_+$ consists of upper triangular matrices with ones on the
diagonal. Since $U^{-1}$ sends $UB_-$ to $B_-$ and fixes $B_+$,
the condition $A(u)F_-(u)=F_-(qu)$ gives
\[
 M(u)=U(qu)^{-1}A(u)U(u)\in B_-.
\]

\enlargethispage{1.5\baselineskip}
How much of $M(u)$ can we recover from its diagonal? For $SL_2$,
multiplication on either side by elements of $N_+$ leaves the
lower left entry of $C(t)$ equal to one. Since $M(u)$ is lower
triangular with determinant one, it has the form
\[
 M(u)=\begin{pmatrix}a(u)&0\\1&a(u)^{-1}\end{pmatrix}.
\]
In higher rank the projection $\pi_H:B_-\to H$ plays the role
of taking the diagonal. The Steinberg form of $A(u)$ implies
that $M(u)$ has a unique factorization
\[
 M(u)=\prod_i^{\longrightarrow}P_i(a_i(u)),\qquad
 P_i(a)=\varphi_i\begin{pmatrix}a&0\\1&a^{-1}\end{pmatrix},
 \quad a\ne0,
\]
in the same order as the factors $z_i$ of $A(u)$. The projection of
$P_i(a)$ is $\alpha_i^\vee(a)$, where $\alpha_i^\vee$ is the coroot
of the simple root $\alpha_i$. The fundamental weight $\omega_i$
pairs to one with $\alpha_i^\vee$ and to~zero with the other simple
coroots. It follows that $\omega_i(\pi_H(M(u)))=a_i(u)$ for every
$i$, so the projection determines all the factors of $M(u)$.
We call the $a_i(u)$ the \textbf{Miura variables}.

Conversely, given the Miura variables, there is a unique
$N_+$-valued change of trivialization $U$ for which
$A(u)=U(qu)M(u)U(u)^{-1}$ is in Steinberg normal form.
The \textbf{difference Miura map} sends the functions $a_i(u)$
to the Steinberg parameters $t_i(u)$ of this representative.

For $SL_2$ we write $a=a(u)$ and $a^+=a(qu)$. The lower right
entry of $U(qu)M(u)U(u)^{-1}$ must vanish, which fixes the
upper right entry of $U(u)$ to be $a^{-1}$. We obtain
\[
 \underbrace{\begin{pmatrix}1&(a^+)^{-1}\\0&1\end{pmatrix}}_{U(qu)}\,
 \underbrace{\begin{pmatrix}a&0\\1&a^{-1}\end{pmatrix}}_{M(u)}\,
 \underbrace{\begin{pmatrix}1&-a^{-1}\\0&1\end{pmatrix}}_{U(u)^{-1}}
 =\begin{pmatrix}a+(a^+)^{-1}&-1\\1&0\end{pmatrix}.
\]
Thus $t_1(u)=a(u)+a(qu)^{-1}$. To identify $a(u)$ in terms of
a solution, recall that $B_-$ stabilizes the second coordinate
line. The line $U(u)B_-$ is therefore spanned by
\[
 U(u)\binom{0}{1}=\binom{a(u)^{-1}}{1}.
\]
Where $b_j$ and $b_{j+1}$ are nonzero, the line of the solution
$b$ is spanned by $(b_{j+1}/b_j,1)^{\mathsf T}$. Comparing the
first coordinates gives
\[
 a(u_j)=\frac{b_j}{b_{j+1}},\qquad
 a(q^{-k-1}u_0)=\frac{Q_{k+1}}{Q_k}\quad (j=-k-1).
\]
How do we obtain the analogous ratios in higher rank?

\enlargethispage{1.4\baselineskip}
The universal $q$-Wronskian $W$ gives us the preserved flag.
The constant connection with matrix $Z$ preserves the standard
flag $B_-$, since $Z\in H$. Returning to the original trivialization
gives
\[
 F_-(u)=W(u)^{-1}B_-,\qquad
 A(u)F_-(u)=W(qu)^{-1}ZB_-=F_-(qu).
\]
In rank one $F_-(u_j)$ is the line spanned by the second
column of $S_j=W_j^{-1}Z^j$. To find the analogue of the entry
$\mathcal Q(u)=W_{11}(u)$ in higher rank, we use the fundamental
weight $\omega_i$ that extracts $a_i(u)$ from $\pi_H(M(u))$.

Let $v_i$ be a highest-weight vector in the fundamental
representation $V(\omega_i)$. For $g\in G$, the coefficient of $v_i$
in the weight decomposition of $gv_i$ is the
\textbf{principal minor} $\Delta_{\omega_i,\omega_i}(g)$. More
generally, the Weyl group translates of the highest-weight line
are the extremal weight lines. The matrix coefficients between
these lines, with the extremal vectors normalized using the
pinning, are the \textbf{generalized minors}. For $SL_n$ these
are ordinary matrix minors up to signs. In particular,
\[
 \Delta_{\omega_i,\omega_i}(g)=\det(g_{ab})_{1\le a,b\le i}.
\]

We set $\mathcal Q_i(u)=\Delta_{\omega_i,\omega_i}(W(u))$. Where all
these minors are nonzero at $u$ and $qu$, Gauss decomposition
gives $W=b_-U^{-1}$ with $b_-\in B_-$ and $U\in N_+$.
Since $W^{-1}B_-=UB_-$, this is precisely the factor $U$ in
the expression for $F_-$. Substitution in
\eqref{intro:meromorphic-connection} gives
\[
 M(u)=b_-(qu)^{-1}Zb_-(u).
\]
The factor $U^{-1}$ fixes a highest-weight vector, so
$\mathcal Q_i(u)=\omega_i(\pi_H(b_-(u)))$. Projecting $M(u)$
to the torus now gives
\[
 a_i(u)=\omega_i(Z)\frac{\mathcal Q_i(u)}{\mathcal Q_i(qu)}.
\]
As in rank one, we absorb the twist into the lattice coordinates
\[
 Q_{i,k}=\omega_i(Z)^k\Delta_{\omega_i,\omega_i}(W_{-k}).
\]
For $W_j=W(q^ju_0)$ we obtain
\[
 a_i(q^{-k-1}u_0)=\frac{Q_{i,k+1}}{Q_{i,k}}.
\]
Only $W_{-k-1}$ and $W_{-k}$ enter this calculation. The same
ratio therefore gives the Miura variable for a single step of
any discrete universal $q$-Wronskian wherever both Gauss
decompositions exist.

\enlargethispage{1.4\baselineskip}
What information do the principal minors leave undetermined?
With the Steinberg parameters fixed, we replace $W_0$ by
$h^{-1}W_0$, where $h$ belongs to the subgroup $N_-$ generated
by the negative root subgroups. By
\eqref{intro:forward-recurrence}, this replaces $W_j$ by
$Z^jh^{-1}Z^{-j}W_j$. The left factor belongs to $N_-$ and
fixes the covector extracting the highest-weight component.
Thus the principal minors and the preserved flags $W_j^{-1}B_-$
are unchanged.

Allowing $h$ to range over all of $G$ lets us vary $W_0$ arbitrarily
while keeping the Steinberg parameters fixed. The $G$-invariants
are therefore precisely the polynomials in these parameters.
Writing $S$ for this ring, we obtain the higher-rank analogue
of the inclusions in Subsection~\ref{intro:rank-one},
\[
 \underbrace{S=\mathcal R^G}_{\text{Steinberg parameters}}
 \ \subseteq\
 \underbrace{\mathcal R^{N_-}}_{\text{decorated coordinate ring}}
 \ \subseteq\
 \underbrace{\mathcal R}_{\text{full coordinate ring}} .
\]
The ring $S$ records the coefficients of the equation. The
decorated ring also retains the principal minors, including the
normalizations that cancel in their ratios. The full ring
records the entire initial value $W_0$. The freedom to replace
$W_0$ by $h^{-1}W_0$ for $h\in N_-$ generalizes the change of
companion $P\mapsto P+aQ$ in rank one. Other generalized minors
can distinguish points on the same $N_-$-orbit.

These other minors help us derive exchange relations in the
decorated ring. In rank one, for instance, we multiply the
determinant formula for $\theta_k$ by $Q_k$. The $QQ$-relations
at $k$ and $k+1$ then eliminate $P$ and give
$Q_k\theta_k=Q_{k-1}+Q_{k+1}$. In higher rank we similarly
eliminate auxiliary minors from the $QQ$-relations to obtain
exchange relations among principal coordinates.

For $q$-opers with a Cartan twist, the link with $QQ$-systems
and Bethe equations was established in \cite{FKSZ}. The connection
between $QQ$-systems and cluster algebras via $q$-Wronskians was
first pointed out in \cite[\S6.6]{KZToroidal}. In type~$A$ the
$QQ$-relations follow from identities among minors of the
$q$-Wronskian matrix. These same identities describe cluster
exchanges on double Bruhat cells \cite{BFZ,FZ}. This led to the
observation that the B\"acklund transformations of the $QQ$-system,
which act on the Cartan twist by simple reflections, arise
from cluster mutations.

The extension of this cluster interpretation to general $G$ was
proposed in \cite{KZToroidal} and made explicit in
\cite[pp.~1--3]{KZ}. For a nondegenerate $(G,q)$-Wronskian with
regular singularities, the $Q$-functions are generalized minors.
The defining equation of the $q$-Wronskian supplies the shifts
$u\mapsto qu$ that turn the identities for these minors \cite{FZ}
into the $QQ$-relations \cite[Proposition~4.17]{KZ}.
The lecture notes
\cite[Section~4, especially \S4.7.1]{BetheLectures} trace this
correspondence from rank one to general $G$.

What plays the role of the rank-one $TQ$-relation in higher rank?
In quantum integrable systems the generalized $TQ$-relations
express transfer-matrix eigenvalues in terms of $Q$-functions
through $q$-characters \cite{FH}. For a finite-dimensional type~1
quantum loop module, the \textbf{$q$-character} records the joint
generalized eigenvalues of the Cartan currents as monomials in
spectral variables with their multiplicities \cite{FRqchar}.
The $q$-character of a fundamental representation is a Laurent
polynomial in these variables. Evaluating it on ratios of shifted
$Q$-functions gives, in rank one, the two terms of the Miura
formula for $\theta_k$.

For simply laced $G$, \cite[Conjecture~8.4]{FKSZ} predicts that the
generalized $TQ$-relations give the coordinates $T_j(z)$ of the
canonical representative in \cite[(8.2)]{FKSZ} for the nondegenerate
$q$-opers considered there. Those formulas also involve the
polynomials specifying the regular singularities.

On the lattice we take the Steinberg parameters to be independent
and prescribe no polynomials for the regular singularities.
How can we express
these parameters in terms of ratios of shifted principal minors?
For simply laced $G$ the answer was obtained in the language
of $(G,c)$-bands. As explained in \cite[pp.~2--4]{FL} and
\cite[after Proposition~44]{FLIntro}, the definition of a band
was motivated by the $q$-Wronskian construction and its adaptation
to shifted quantum affine algebras \cite[\S10.4, Remark~10.14]{GHL1}.

In the inverse coordinates of Subsection~\ref{intro:rank-one},
$(G,c)$-bands are precisely the discrete universal $q$-Wronskians
of \eqref{intro:forward-recurrence}. Indeed, writing $\Sigma_c$
for the Steinberg section, we obtain
\[
 g_k=W_{-k}^{-1}Z^{-k},\qquad
 g_kg_{k+1}^{-1}=W_{-k}^{-1}ZW_{-k-1}\in\Sigma_c.
\]
The second relation is the band condition
\cite[Definition~1.1]{FL}. Conversely, $W_j=Z^jg_{-j}^{-1}$.

For these bands, Francone and Leclerc identified the pullback
by the discrete Miura map with the $q$-character homomorphism
\cite[Theorem~30]{FLIntro}. This identification was extended to~every
finite simple type in \cite[Theorems~6.5 and~7.7]{Miura}
without using cluster algebras. The idea is to fix the $q$-oper and vary
the additional flag that defines its Miura structure. The Miura
variables then vary, while the Steinberg parameters remain fixed.

The Gauss decomposition above expresses the Miura variables as
ratios of shifted principal minors \cite[Section~9.2]{Miura}.
To construct a Poisson bracket that remains regular when a
denominator vanishes, we use the minors themselves as cluster
coordinates.

\paragraph{The principal and full seeds.}
To describe the possible mutations, we specify
a \textbf{seed} for each of the decorated and full coordinate rings. A seed
consists of algebraically independent coordinates, a choice of
which coordinates may be exchanged, and an integer exchange
matrix $B$. The exchangeable coordinates are \emph{mutable} and
form a \emph{cluster}. The others are \emph{frozen}.

The matrix has one row per coordinate and one column per mutable
coordinate, each with only finitely many nonzero entries. Its
mutable submatrix is skew-symmetrizable, meaning that multiplying
its rows by suitable positive integers makes it skew-symmetric.
As in the rank-one examples, a \textbf{mutation} replaces one
mutable coordinate while keeping all the others fixed. It also
updates $B$. The product of the old and new coordinates is a sum of two~monomials. The positive entries of the exchange
column give the exponents in one monomial and the absolute values
of the negative entries give those in the other. The updated
matrix determines the next exchanges.

The coordinates of the \textbf{principal seed} are the principal
minors $Q_{i,k}=\Delta_{\omega_i,\omega_i}(g_k^{-1})$.
The Steinberg factors in $g_kg_{k+1}^{-1}$ give an ordered list
of simple-root labels, which we call \emph{block $k$}. Reading
the blocks in increasing order of $k$ gives the \emph{positive
word}.

This word records the successive steps of the equation. To
distinguish initial values on the same $N_-$-orbit, we also need
minors involving other extremal weight vectors. We specify these
vectors by inserting finitely many negative letters into the
positive word. The resulting list of simple-root labels, each
with a sign, is a \textbf{signed word}.

\enlargethispage{1.5\baselineskip}
How does the word specify a minor? Let $a_p$ be the simple-root
label at position $p$, ignoring its sign. The interval from $p$
to the next occurrence of $a_p$ is a \textbf{chamber}. We follow
the positive and negative letters separately.

At the beginning of block $k$ we set $F=g_k$. Each positive
letter $a$ with parameter $t$ replaces $F$ by $z_a(t)^{-1}F$,
so at the end of the block $F=g_{k+1}$. Negative letters leave
$F$ unchanged. We write $F(p)$ for the group element immediately
after position $p$.

\Needspace{7\baselineskip}
Each negative letter $-a$ contributes the factor $\dot s_a^{-1}$,
where $\dot s_a=z_a(0)$. Let $K(p)$ be the product of these factors
in word order through position $p$, with the empty product equal
to the identity. The \textbf{chamber minor} is
\[
 X_p=\Delta_{\omega_{a_p},\omega_{a_p}}
             \bigl(K(p)^{-1}F(p)^{-1}\bigr).
\]
A letter with label $b\ne a_p$ leaves this coefficient unchanged,
since the corresponding copy of $SL_2$ fixes both the highest-weight
vector and the covector extracting its coefficient. Thus we obtain
the same value anywhere in the chamber. We index the chamber
by its left endpoint $p$. In the positive word, suppose that
the letter $i$ at $p$ belongs to block $k$. Its next occurrence
belongs to block $k+1$. The chamber contains the boundary between the
blocks, where $F=g_{k+1}$, so $X_p=Q_{i,k+1}$.

In rank one, inserting a negative letter where $F=g_k$ divides
a chamber into two. The chamber immediately to its left carries
$Q_k=(g_k^{-1})_{11}$ and the one to its right carries
\mbox{$P_k=(\dot s_1g_k^{-1})_{11}$}. Moving the negative letter one
place to the left exchanges $Q_k$ with $P_{k-1}$, precisely the
mutation at the end of Subsection~\ref{intro:rank-one}.

In general we read the negative letters in order and omit their
signs. If the corresponding simple reflections give a shortest
expression for the longest Weyl group element $w_0$, we call
the resulting seed a \textbf{full seed}. On its cluster torus
the minors determine the initial value~$W_0$.
We give the exchange matrices for
the principal seeds in Sections~\ref{sec:spectral-quiver}
and~\ref{sec:fixed-principal} and for the full seeds in
Sections~\ref{sec:framed} and~\ref{sec:fixed-signed}.

Each seed reached by finitely many mutations, including the
initial seed, gives a chart on which all mutable variables are
nonzero. Our bi-infinite seeds have only mutable variables.
When we restrict to a finite interval of the lattice in the
proofs, we freeze the boundary minors and keep them as
polynomial coefficients, so they may vanish \cite{OQY}.

\enlargethispage{1.45\baselineskip}
The \textbf{cluster algebra} $\OrdCl$ is generated over the
polynomial ring in the frozen variables by the variables of
all these clusters. A single polynomial may involve variables
from different clusters. The \textbf{upper cluster algebra} $\U$
consists of rational functions regular on every chart. In each
cluster they are Laurent polynomials in the mutable variables
with polynomial coefficients in the frozen ones.

Each mutation involves division. After several mutations one
might expect sums to occur in the denominator. The \emph{Laurent
phenomenon} asserts that every cluster variable can be written
in any cluster with only a monomial in mutable variables in the
denominator. Thus $\OrdCl\subseteq\U$.

We call the charts and algebras \emph{principal} or \emph{full}
according to the initial seed. For a given difference equation,
the choice between the two seeds depends on which solution data
we wish to retain. To distinguish the two classical limits we
must also specify the difference equation itself.

\subsubsection{Diagram automorphisms and the two classical limits}
\label{intro:diagram-actions}

Here we explain how to obtain the two difference equations from
a simply laced group and a symmetry of its Dynkin diagram. We
then determine the shifts in the Miura ratios and describe the
cluster algebras of both seeds.

We write $q_{\mathrm{FR}}$ and $t_{\mathrm{FR}}$ for the two
deformation parameters of the $W$-algebra to distinguish them
from the geometric shift $q$. In simply laced type the equation
\eqref{intro:forward-recurrence}, in which each simple root occurs
once at every step, suffices for both classical limits. When
root lengths differ, this untwisted equation gives the limit
$q_{\mathrm{FR}}\to1$. To obtain the limit $t_{\mathrm{FR}}\to1$,
we combine the shift with a permutation of the simple roots.

Every nonsimply laced finite simple type can be obtained from a
simply laced group $\widetilde G$ by taking the fixed group of a
suitable Dynkin diagram automorphism. For instance, the reversal
of the diagram of type $A_{2n-1}$ gives a fixed group of type
$C_n$. We write $\rho$ for the lift of the diagram automorphism
to $\widetilde G$ which preserves the pinning. Thus $\rho$
permutes the elementary factors according to
$\rho(z_i(t))=z_{\rho(i)}(t)$. For the automorphisms considered
here the vertices in each orbit are pairwise nonadjacent, so the
corresponding pinned copies of $SL_2$ commute.

We write $G$ for the group in which the universal $q$-Wronskian
takes values and $\sigma$ for the automorphism of $G$ applied
at each step. The distinction between the two constructions
lies in how we use $\rho$.

In the \textbf{untwisted construction}, we take
$G=(\widetilde G^\rho)^\circ$, the identity component of the
subgroup fixed by $\rho$, and set $\sigma=1$. Each orbit of
simple roots of $\widetilde G$ gives a simple root of $G$.
We use \eqref{intro:forward-recurrence} in $G$, with one
Steinberg factor for each of its simple roots.

In the \textbf{automorphism-twisted construction}, we retain the
simply laced group $G=\widetilde G$ and set $\sigma=\rho$.
How does this change the action of the connection on flags?
Since $\sigma$ preserves the pinning, it acts on flags by
$\sigma(gB_+)=\sigma(g)B_+$. We can therefore apply $\sigma$
to $F_+(u)$ before multiplying by $A(u)$.
Writing $\eta\in\mathbb C^\times$ for the multiplier of the
spectral variable in one step, we obtain the twisted connection
\[
 F_+(u)\longmapsto A(u)\sigma(F_+(u))
\]
from the fiber at $u$ to the fiber at $\eta u$.

After two steps the flag is
$A(\eta u)\sigma(A(u))\sigma^2(F_+(u))$. Each factor $z_i(t)$
of $A(u)$ contributes the factor $z_{\sigma(i)}(t)$ to
$\sigma(A(u))$. Under further iterations its index runs through
the orbit of $i$. This is why we use one simple root from each
orbit in the oper condition.

For example, let $\rho$ interchange the vertices $1$ and $3$
of $A_3$. In the fixed group $Sp_4$ the Steinberg factor for the
orbit $\{1,3\}$ is the product $z_1(t)z_3(t)$ when viewed in
$SL_4$. In the automorphism-twisted construction we work in
$SL_4$ itself and use only $z_1(t)$ for this orbit. The next
application of $\sigma$ sends this factor to $z_3(t)$.

In general, let $J$ be an ordered list of representatives of the
$\sigma$-orbits on the simple roots of $G$, and let $s_i$ be
the simple reflection corresponding to $i$. A twisted connection,
equipped with a flag $F_+(u)$ in each fiber, is a
\textbf{$(G,\eta,\sigma)$-oper} if the relative position of
$F_+(\eta u)$ and $A(u)\sigma(F_+(u))$ is the Weyl group element
\[
 c=\prod_{i\in J}^{\longrightarrow}s_i.
\]
We consider these opers in the Steinberg normal form
\[
 A(u)=\prod_{i\in J}^{\longrightarrow}z_i(t_i(u)).
\]
The connection preserves a second flag $F_-$ if
$A(u)\sigma(F_-(u))=F_-(\eta u)$. Where the flags are transverse,
writing $F_-(u)=U(u)B_-$ gives $M(u)=U(\eta u)^{-1}A(u)\sigma(U(u))\in B_-$.
The product for $M(u)$ now contains one factor $P_i(a_i(u))$
for each $i\in J$.

As in \eqref{intro:meromorphic-connection}, we seek a meromorphic
change of trivialization $W(u)$ that replaces $A(u)$ by the
Cartan twist $Z$ and keeps $\sigma$ fixed. Applying $W(\eta u)$
after the step $g\mapsto A(u)\sigma(g)$ must give the same
result as applying $W(u)$ first and then taking the step
$g\mapsto Z\sigma(g)$. Thus for every $g\in G$ we require
\[
 W(\eta u)A(u)\sigma(g)=Z\sigma(W(u)g).
\]
Since $\sigma(W(u)g)=\sigma(W(u))\sigma(g)$, cancelling the
common right factor $\sigma(g)$ gives
\[
 A(u)=W(\eta u)^{-1}Z\sigma(W(u)).
\]
We call such a $W$ a \textbf{universal $(G,\eta,\sigma)$-Wronskian}.
Since $\sigma$ preserves $B_-$ and $Z\in H$, the flag
$F_-(u)=W(u)^{-1}B_-$ again defines a Miura structure. Indeed,
$A(u)\sigma(F_-(u))=W(\eta u)^{-1}Z B_-=F_-(\eta u)$.

One step multiplies the spectral variable by $\eta$. If $\sigma$
has order $d$, then after $d$ steps every simple root is back
in its original position and the spectral variable has changed
from $u$ to $qu$, where $q=\eta^d$. For $\sigma=1$ we have
$\eta=q$ and $J$ lists all the simple roots of $G$. We recover
the untwisted $(G,q)$-oper and its universal $q$-Wronskian.
For $\rho=1$ the two constructions coincide.

The terms \emph{untwisted} and \emph{automorphism-twisted} refer
to the action of $\sigma$ in the difference equation. In either
case we allow an arbitrary Cartan twist $Z\in H$.

\enlargethispage{1.2\baselineskip}
Both constructions lead to the same form of the lattice equation.
Along the orbit of $u_0$ under $u\mapsto\eta u$, we set
$u_j=\eta^j u_0$, $W_j=W(u_j)$ and $\vartheta_{i,j}=t_i(u_j)$.
Then \eqref{intro:forward-recurrence} generalizes to
\[
 W_{j+1}^{-1}Z\sigma(W_j)
   =\prod_{i\in J}^{\longrightarrow}z_i(\vartheta_{i,j}).
\]
As before, we can study this equation on the integer lattice
without assuming a meromorphic realization. For fixed $Z$ and
$\sigma$, we may choose $W_0$ and the Steinberg parameters
$\vartheta_{i,j}$, $i\in J$, $j\in\mathbb Z$, independently.
They determine the entire sequence $(W_j)_{j\in\mathbb Z}$,
which we call a \emph{discrete universal $q$-Wronskian} in
either construction. The same description of the three rings
applies with $S=\mathbb C[\vartheta_{i,j}:i\in J,\ j\in\mathbb Z]$.

\Needspace{11\baselineskip}
To identify the classical $W$-algebra obtained in each construction,
we need the root system that labels its fundamental characters.
In the untwisted construction this is the root system of the
fixed group. Its simple roots are the restrictions of ambient
simple roots to the fixed torus. Its simple coroots are the
sums of the ambient simple coroots in each $\rho$-orbit.

In the automorphism-twisted construction the fundamental characters
are labelled by the \emph{orbit-sum root system}, whose simple
roots are the sums of the ambient simple roots in each orbit.
In the ambient Cartan matrix the rows are indexed by coroots
and the columns by roots. For the fixed group we sum the rows
in each orbit and retain one column per orbit. For the orbit-sum
root system we interchange the roles of rows and columns.
Since the ambient matrix is symmetric, the two Cartan matrices
are transposes when indexed by the same orbits. In types $G_2$
and $F_4$ the numbering for the fixed group orders the orbits
differently.

Each nonsimply laced type occurs once in each of the last two
columns of Table~\ref{intro:foldings}. For type $B_n$, for
instance, the automorphism-twisted construction uses the simply
laced group of type $A_{2n-1}$, while the untwisted construction
uses the fixed group of type $B_n$ in $D_{n+1}$. The column
$J$ gives the ordered representatives for the automorphism-twisted
construction.
\newcounter{introtable}
\renewcommand{\theintrotable}{\thesection.\arabic{introtable}}
\begin{center}
\begin{minipage}{\linewidth}
\centering
\refstepcounter{introtable}\label{intro:foldings}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{ccccc}
\toprule
Type of $\widetilde G$ & $\rho$ & $J$ & Orbit sums & Fixed group\\[-2pt]
 & & & \small (automorphism-twisted) & \small (untwisted) \\
\midrule
$A_{2n-1}$ & $a\mapsto 2n-a$ & $(1,\ldots,n)$ & $B_n$ & $C_n$\\
$D_{n+1}$ & $(n\ \ n+1)$ & $(1,\ldots,n)$ & $C_n$ & $B_n$\\
$E_6$ & $(1\ 6)(3\ 5)$ & $(1,2,3,4)$ & $F_4$ & $F_4$\\
$D_4$ & $(1\ 3\ 4)$ & $(1,2)$ & $G_2$ & $G_2$\\
\bottomrule
\end{tabular}
\par\smallskip{\small Table~\theintrotable. Diagram automorphisms and the two associated root systems.\par}
\end{minipage}
\end{center}
Here $n\ge2$. In type $D_{n+1}$ the two end nodes $n,n+1$
are attached to $n-1$. In type $E_6$ the chain is
$1,3,4,5,6$, with $2$ attached to $4$.

\Needspace{11\baselineskip}
\paragraph{Principal minors and the shifts in the Miura ratios.}
We now return to the cluster coordinates of
Subsection~\ref{intro:seed-geometry}. In the untwisted equation
we absorbed the Cartan twist into the lattice coordinates by
multiplying $W_j$ on the left by $Z^{-j}$. How does this
normalization change when $\sigma$ acts at each step?

Following the constant connection $g\mapsto Z\sigma(g)$ in both
directions from the identity gives torus elements $R_j$ satisfying
\[
 R_0=1,\qquad R_{j+1}=Z\sigma(R_j).
\]
For $j>0$ this gives
\[
 R_j=Z\sigma(Z)\cdots\sigma^{j-1}(Z).
\]
We remove this accumulated Cartan factor by multiplying $W_j$
on the left by $R_j^{-1}$. For $\sigma=1$ this recovers the
normalization above, since $R_j=Z^j$. In the reversed lattice
order $j=-k$, the inverse group coordinate and the normalized
principal minor for any simple root $a$ of $G$ are
\[
 g_k=W_{-k}^{-1}R_{-k},\qquad
 Q_{a,k}=\Delta_{\omega_a,\omega_a}(g_k^{-1}).
\]

Removing $R_j$ also simplifies the action of $N_-$ on $R_j^{-1}W_j$.
Replacing $W_0$ by $h^{-1}W_0$ with $h\in N_-$ and keeping the
Steinberg parameters fixed sends $R_j^{-1}W_j$ to
$\sigma^j(h)^{-1}R_j^{-1}W_j$. Since $\sigma$ preserves $N_-$,
the principal minors remain invariant in both constructions.

Although the equation relates consecutive sites, the two minors
in a Miura ratio can lie several sites apart. Why does this happen?

In inverse coordinates the step from site $-k-1$ to site $-k$
takes the form
\[
 g_k\sigma(g_{k+1})^{-1}
 =\prod_{i\in J}^{\longrightarrow}z_i(\theta_{i,k}),
 \qquad \theta_{i,k}=\vartheta_{i,-k-1}.
\]
The ordered list $J$ is the same at every step. To join the
blocks into a single word, we need the final group element of
one block to be the initial value of the next. Applying
$\sigma^k$ to the equation for block $k$ gives
\[
 \sigma^k(g_k)\sigma^{k+1}(g_{k+1})^{-1}
 =\prod_{i\in J}^{\longrightarrow}z_{\sigma^k(i)}(\theta_{i,k}).
\]
Thus the successive blocks of the positive word have labels
\[
 \ldots,\ \sigma^{-1}(J),\ J,\ \sigma(J),\ \sigma^2(J),\ \ldots\,.
\]

Let $O_i$ be the orbit of $i$ under $\sigma$ in the diagram of
$G$, and write $o_i=|O_i|$. The label $\sigma^k(i)$ in block $k$
next occurs in block $k+o_i$. At the beginning of block $k$ its
minor is $Q_{i,k}$, since $\sigma^k$ acts on both the group
element and the label. Passing a letter with a different label
leaves this minor unchanged. The chamber to the left of the
letter $\sigma^k(i)$ therefore carries $Q_{i,k}$. The chamber
to its right extends to the next occurrence of this label and
carries $Q_{i,k+o_i}$.

To see why the quotient is a Miura variable, we project the
lower triangular representative of this step to the torus as
in Subsection~\ref{intro:seed-geometry}. Since
$\omega_i(\sigma(h))=\omega_{\sigma^{-1}(i)}(h)$ for $h\in H$,
the $i$th coordinate is $Q_{\sigma^{-1}(i),k+1}/Q_{i,k}$.
The numerator is the minor of label $\sigma^k(i)$ at the
boundary between blocks $k$ and $k+1$, since
$\sigma^{k+1}(\sigma^{-1}(i))=\sigma^k(i)$. This boundary lies
in the chamber to the right of the letter in block $k$, so
$Q_{\sigma^{-1}(i),k+1}=Q_{i,k+o_i}$.

We denote the Miura variable by $Y_{i,s}$. To match the spectral
labels of $q$-characters we increase $s$ by two for each forward
step in $j$. Since $k=-j$ for the sites, on the torus of principal
minors we have
\begin{equation}\label{intro:cl-ratios}
 Y_{i,s}=\frac{Q_{i,k+o_i}}{Q_{i,k}},
 \qquad s=-2k+\xi_i,\qquad i\in J.
\end{equation}
The integer $\xi_i$ fixes the origin of the spectral labels at
node $i$. As $k$ varies we use precisely the labels
$s\equiv\xi_i\pmod 2$. For adjacent nodes $i,i'$ with $i$
preceding $i'$ in the chosen order, we take
$\xi_{i'}-\xi_i=-1$ in the untwisted construction.
For adjacent orbits in the automorphism-twisted construction
the corresponding difference is $-\min(o_i,o_{i'})$.
These differences determine the origins up to a common shift,
since the diagram is a tree.

In the automorphism-twisted construction the shifts depend on
the orbit sizes. In the fixed group $\sigma=1$, so each $O_i$
is a singleton regardless of the size of the original $\rho$-orbit.
Here unequal root lengths enter the $QQ$-relations through the
powers of neighboring minors. A double or triple bond can give
the square or cube of a minor at a single site.

\Needspace{7\baselineskip}
We return to the involution of $A_3$ that interchanges $1$ and
$3$ and fixes $2$. In the automorphism-twisted construction with
$J=(1,2)$ the successive blocks of the positive word alternate,
\[
 \ldots,\ (1,2),\ (3,2),\ (1,2),\ (3,2),\ \ldots .
\]
The label $1$ occurs in every other block and $2$ in every block,
so $o_1=2$ and $o_2=1$. We can see the two-site shift directly.
The factors $z_1$ and $z_2$ in $g_k\sigma(g_{k+1})^{-1}$ fix the
highest-weight vector of weight $\omega_3$. Hence
\[
 Q_{3,k}=\Delta_{\omega_3,\omega_3}\bigl(\sigma(g_{k+1})^{-1}\bigr)
        =Q_{1,k+1}.
\]
Since $\omega_1(\sigma(h))=\omega_3(h)$ for $h\in H$, projecting
the lower triangular representative $M$ to the torus as in
Subsection~\ref{intro:seed-geometry} gives
\[
 a_1(u_{-k-1})=\frac{Q_{3,k+1}}{Q_{1,k}}
              =\frac{Q_{1,k+2}}{Q_{1,k}}.
\]

\Needspace{7\baselineskip}
Choosing $\xi_1=0$ gives $\xi_2=-1$. In the spectral notation
of \eqref{intro:cl-ratios} the two Miura variables are
\[
 Y_{1,-2k}=\frac{Q_{1,k+2}}{Q_{1,k}},\qquad
 Y_{2,-2k-1}=\frac{Q_{2,k+1}}{Q_{2,k}}.
\]
Thus in the automorphism-twisted construction for $SL_4$, where
the orbit sums have type $B_2$, the two Miura ratios involve shifts
of two sites and one site, respectively. In the untwisted construction
for the fixed group of type $C_2$, both ratios use the shift
$k\mapsto k+1$.

In either construction the minors $Q_{i,k}$ with $i\in J$ give
the principal seed. To form a full seed we insert negative
letters as in Subsection~\ref{intro:seed-geometry}. In the
automorphism-twisted construction we insert the negative letters
for the roots of one orbit together. Their order within the orbit
is immaterial, since the corresponding reflections commute.

\Needspace{9\baselineskip}
\paragraph{Regularity and generation by cluster variables.}
The Miura ratios are defined on the initial cluster torus,
where all principal minors are nonzero. A mutation can give
a new chart containing points where one of these minors vanishes.
For each of the two seeds we can now ask whether a rational
function regular on every cluster chart extends to the entire
space, including points that lie in no chart. If so, can we
express every such function as a polynomial in cluster variables?

\Needspace{12\baselineskip}
\begin{theorem}[Cluster algebras of universal $q$-Wronskians]
\label{intro:cluster-rings}
The following statements hold for the untwisted construction in
every finite simple type and for each automorphism-twisted
construction in Table~\ref{intro:foldings}.

\textup{(i) The full seed.}
The cluster algebra and the upper cluster algebra both equal the
full coordinate ring $\mathcal R$ of universal $q$-Wronskians.

\textup{(ii) The principal seed.}
The upper cluster algebra equals the decorated coordinate ring
$\mathcal R^{N_-}$. This ring is finite as a module over the
principal cluster algebra and is its integral closure in their
common field of fractions.

The principal cluster variables generate $\mathcal R^{N_-}$
in untwisted simply laced type, in all four
automorphism-twisted families and in untwisted types $B_n$ and
$C_n$. Generation fails in untwisted type $G_2$ and remains
open in untwisted type $F_4$.
\end{theorem}

For untwisted simply laced groups, part~\textup{(i)} and the
description of the principal upper cluster algebra in
part~\textup{(ii)} follow from the results on $(G,c)$-bands
\cite[Theorems~5.3 and~6.11, Corollary~5.25]{FL}.

For the principal seed, generation of the decorated ring was
also known in untwisted type~$A$ \cite[Remark~6.15]{FL}.

The type~$A$ example in \cite[\S6.6]{KZToroidal} suggested
a link between $q$-Wronskians and cluster structures on
Grothendieck rings of representations of quantum affine algebras.
This link enters our proof of generation in types $D$ and $E$.
We compare the description of the decorated ring via shifted
Yangians \cite{KLLPW} with the cluster structure on the
representation ring of shifted quantum affine algebras
\cite{HShifted,HLCategoryO}.

We extend the results for both seeds to all four
automorphism-twisted families. For untwisted nonsimply laced
groups we prove part~\textup{(i)} and identify the decorated ring
with the principal upper cluster algebra. For the principal
seed we also establish generation in types $B_n$ and $C_n$,
finite normalization in types $G_2$ and $F_4$, and failure of
generation in type $G_2$.

\Needspace{10\baselineskip}
The following table summarizes the results for the principal seed.
Here \emph{finite normalization} refers to the finite extension
in Theorem~\ref{intro:cluster-rings}\textup{(ii)}.
\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.42\linewidth}>{\raggedright\arraybackslash}p{.54\linewidth}@{}}
\toprule
Construction & Principal cluster algebra\\
\midrule
Untwisted, simply laced group & Equals the decorated ring\\
Automorphism-twisted (Table~\ref{intro:foldings}) & Equals the decorated ring\\
Untwisted, fixed group $B_n$ or $C_n$ & Equals the decorated ring\\
Untwisted, fixed group $G_2$ & Strict subalgebra with finite normalization\\
Untwisted, fixed group $F_4$ & Finite normalization. Equality is open.\\
\bottomrule
\end{tabular}
\end{center}
For regularity of the Poisson bracket it suffices to identify
the \emph{upper} cluster algebras. A bracket preserving the
Laurent ring of every cluster preserves their intersection.
By Theorem~\ref{intro:cluster-rings} it is therefore regular even
outside the cluster charts. The two exceptional fixed groups
illustrate the separate question of generation by cluster variables.

To study these cases we first consider functions of $W_0$ alone.
In the $i$th fundamental representation let $\phi_i$ be the
covector extracting the highest-weight component. As the input
vector $v$ varies, the functions $W_0\mapsto\phi_i(W_0v)$ form
a space $F_{\omega_i}$ of matrix coefficients of degree $\omega_i$.
Here the degree records the highest weight of the representation.
Allowing polynomial dependence on the Steinberg parameters gives
the entire degree-$\omega_i$ component $F_{\omega_i}\otimes S$
of the decorated ring.

For the fixed group of type $G_2$ we number the long root $1$
and the short root $2$. These correspond to the central vertex
and the three outer vertices of $D_4$, respectively. In~the~seven-dimensional
representation of highest weight $\omega_2$,
we take a nonzero vector $v_0$ of weight zero and set
$X_0=\phi_2(W_0v_0)$. The principal cluster algebra omits
$X_0$ but contains $X_0^2$ and $tX_0$ for every Steinberg
parameter $t$ belonging to the short root.

Write $\OrdCl$ for the principal cluster algebra. The element
$tX_0$ is divisible by $t$ in the decorated ring. In $\OrdCl$,
an equality $tX_0=tY$ would give $Y=X_0$ by cancellation,
contrary to $X_0\notin\OrdCl$. Thus $tX_0$ represents a nonzero
element of $\OrdCl/t\OrdCl$. Its square vanishes in this quotient
since $(tX_0)^2=t^2X_0^2$ and $X_0^2\in\OrdCl$. Hence the
divisor $t=0$ in $\operatorname{Spec}\OrdCl$ is nonreduced.

As an $S$-module, the quotient $\mathcal R^{N_-}/\OrdCl$ is generated
by the class of $X_0$. Its annihilator is the ideal generated by
all the short-root parameters. Thus the rings coincide after
we invert any one of these parameters. The decorated ring is
finite as a module over $\OrdCl$, although $\OrdCl$ is not a
finitely generated $S$-algebra.
Corollary~\ref{cor:ordinary-g2-exact-consequences} also determines
the conductor, the largest ideal of the decorated ring contained
in $\OrdCl$.

For the fixed group of type $F_4$ we number the roots in the order
$\{2\},\{4\},\{3,5\},\{1,6\}$ of the $E_6$ orbits.
Here the principal cluster variables generate the decorated ring
if and only if the principal cluster algebra is finitely generated
over $S$. Both conditions are equivalent to the inclusion of the three
spaces $F_{\omega_2},F_{\omega_3},F_{\omega_4}$ in the principal
cluster algebra (Proposition~\ref{prop:exc-f4-remaining}).
Their dimensions are $1274$, $273$, and $26$, respectively.
In the $26$-dimensional representation it remains to decide
whether the principal cluster algebra contains the two-dimensional
space of zero-weight coefficients. It contains all products of two
such coefficients, as in the $G_2$ example.

For the $N_-$-invariant functions of $W_0$ alone,
Lemma~\ref{lem:ordinary-anchor} gives a finite seed with the
boundary minors at both ends frozen. In type $F_4$ its cluster
algebra contains no nonzero element of the two-dimensional
zero-weight space in degree $\omega_4$
(Theorem~\ref{thm:ordinary-exceptional-anchor-proper}).
On the full lattice, mutations can involve additional sites
and their Steinberg parameters. Whether the principal cluster
variables generate the decorated ring in this case remains open.

In every type, including untwisted $G_2$ and $F_4$, the upper
cluster algebras thus suffice to study regularity. Once we know
that the Poisson bracket preserves $\mathcal R$ and $\mathcal R^{N_-}$,
does it also preserve the subring $S$ of Steinberg parameters?

\subsection{The Poisson bracket and the classical difference \texorpdfstring{$W$}{W}-algebra}

In this subsection we construct a Poisson bracket on the space of
discrete universal $q$-Wronskians. We then determine the bracket it
induces on the Steinberg parameters and identify the resulting
classical difference $W$-algebra.

Why start with the principal minors when the Miura formulas involve
only their ratios? In rank one, replacing $Q_k$
by $cQ_k$ and $P_k$ by $c^{-1}P_k$ preserves the determinant and
every Miura ratio. The bracket of the Miura ratios alone cannot determine
the component of a Hamiltonian vector field along this rescaling.
The bracket of the principal minors supplies the missing information.

The rescaling in rank one comes from the Cartan action
$W_0\mapsto h^{-1}W_0$, $h\in H$, with the Steinberg parameters
fixed. In higher rank we use this action and a second torus
action to specify the coefficients $\Lambda_{pq}$ of
$\{X_p,X_q\}=\Lambda_{pq}X_pX_q$. For the second action we mark
a gap in the word to the left of all negative letters and multiply
the group element $F$ at that gap on the left by an element of
$H$. We denote the weights of the chamber minor $X_p$ under the
first and second actions by $\lambda_p$ and $\mu_p$, respectively.

We can read both weights from the word. Let $u_p$ be the product
of the reflections at negative letters up to and including
position $p$. To the
right of the gap, $v_p$ is the product at positive letters from
the gap through $p$. To the left, $v_p$ is the inverse of the
product at positive letters strictly after $p$ and before the
gap. All products are taken in word order. The two weights are
$\lambda_p=-u_p\omega_{a_p}$ and $\mu_p=-v_p\omega_{a_p}$.

The minus signs come from the dual representation. The covector
$\phi_{a_p}$ extracting the highest-weight component has weight
$-\omega_{a_p}$. To obtain $X_p$ we apply $F(p)K(p)$ to this
covector in the dual representation and evaluate the result on
the highest-weight vector. The negative letters act through
$K(p)$ and the positive letters determine $F(p)$.

We pair the weights using the invariant form of $G$ for which
short roots have squared length two. Moving the reference gap
multiplies all the $v_p$ on the left by the same Weyl group
element, so the pairings $(\mu_p,\mu_q)$ are independent of
the gap. In the simply laced group
$\widetilde G$ each simple root has squared length two, and the
sum of the roots in a $\rho$-orbit of size $m$ has squared length $2m$.

Compatibility with the exchange matrix $B$ ensures that the
bracket remains log-canonical under mutation. We call the
indices of the seed coordinates \emph{vertices}. With the
mutable vertices first, the compatibility condition is
\[
 B^{\mathsf T}\Lambda=(\Delta\mid 0),
\]
where $\Delta$ is a positive diagonal matrix indexed by the
mutable vertices. This \textbf{compatibility diagonal} fixes the normalization
of the bracket in each construction.

How does this bracket act on the Steinberg parameters?
On the rank-one torus, for $s=-2k+\xi_1$, the two ratios
in the scalar equation give
\[
 \theta_k=\frac{Q_{k+1}}{Q_k}+\frac{Q_{k-1}}{Q_k}
         =Y_{1,s}+Y_{1,s+2}^{-1}.
\]
The expression on the right is the fundamental $\mathfrak{sl}_2$
$q$-character. In higher rank we again substitute the Miura ratios
\eqref{intro:cl-ratios} into the fundamental $q$-characters to
obtain the Steinberg parameters. For an untwisted nonsimply laced
group we first fold the simply laced characters by identifying
the variables at nodes of the same $\rho$-orbit for each spectral
label \cite{Miura}.

In the Laurent ring of the Miura variables $Y_{i,s}$ with
$s\equiv\xi_i\pmod 2$, we consider the algebra generated by these
characters and their shifts by even integers. With the Poisson
bracket described below, this is the lattice realization of the
\textbf{classical difference $W$-algebra}. The Miura formulas
identify its generators with those of $S$. Computing the bracket
of two characters in the Miura variables gives a Laurent polynomial
in those variables. We must show that it is a polynomial in the
characters and their shifts alone.

For the Miura ratios the log-canonical coefficients depend on the
two nodes and the difference of the spectral labels. We encode
these coefficients in rational matrices, called kernels, to compare
the bracket with difference Drinfeld--Sokolov reduction. The
Cartan matrix $C=(C_{ij})$ and its diagonal symmetrizer
$D=\operatorname{diag}(d_i)$ depend on which root system we use.
In the automorphism-twisted construction $C$ is the Cartan
matrix of the orbit sums and $d_i=o_i$.
In the untwisted construction $C$ is the Cartan matrix of $G$
and $(\alpha_i,\alpha_i)=2d_i$ for its simple roots. Thus $d_i$
can be greater than one even though $o_i=1$.
For an auxiliary variable $z$ and an integer $m$, the notation
$[m]_z=(z^m-z^{-m})/(z-z^{-1})$ gives the two deformed Cartan
matrices and their rational kernels as
\[
 \begin{aligned}
 C^+(z)_{ii}&=z^{d_i}+z^{-d_i},
 & C^+(z)_{ij}&=[C_{ij}]_z\quad(i\ne j),\\
 C^-(z)&=C+(z+z^{-1}-2)I,\\
 H^+(z)&=\operatorname{diag}(z^{d_i}-z^{-d_i})\,C^+(z)^{-1},
 & H^-(z)&=(z-z^{-1})D\,C^-(z)^{-1}.
 \end{aligned}
\]
Here $I$ is the identity matrix. The signs $+$ and $-$ distinguish
the automorphism-twisted and untwisted constructions, respectively.

To obtain the bracket of the lattice variables $Y_{i,s}$, we use
both Laurent expansions of the rational kernel. With $\iota_0$
and $\iota_\infty$ denoting expansion at zero and infinity,
respectively, the coefficients of the bracket are
\[
 \Omega^\pm_{ij}(a)
 =[z^a]\frac{\iota_0 H^\pm_{ij}(z)+\iota_\infty H^\pm_{ij}(z)}2.
\]
Here $[z^a]$ extracts the coefficient of $z^a$ for $a\in\mathbb Z$.
The two expansions account for both directions on the lattice and
fix the normalization for comparison with the chamber minors.

For the bracket of the chamber minors we use half the skew form
of \cite{BZ}. We call the bracket \emph{regular}
if it preserves the full coordinate ring. This ring contains
the matrix entries of $W_0$ as well as the Steinberg parameters,
so regularity alone would still allow the bracket of two
parameters to depend on $W_0$.

\Needspace{22\baselineskip}
\begin{theorem}[From $q$-Wronskians to the classical difference $W$-algebra]
\label{intro:cl-main}
For the untwisted construction in every finite simple type and
for each automorphism-twisted construction in
Table~\ref{intro:foldings}, the space of discrete universal
$q$-Wronskians carries a regular Poisson bracket compatible with
cluster mutation. The ring $S$ generated by the Steinberg parameters
is a Poisson subalgebra of $\mathcal R$. Thus the bracket of two
Steinberg parameters is independent of the initial matrix $W_0$
and is a polynomial in the parameters at finitely many lattice sites.

\textup{(i) The bracket on minors.}
For chamber minors $X_p,X_q$ of a full seed, with $p<q$ in the
signed word, we have
\[
 \{X_p,X_q\}
   =\tfrac12\bigl((\mu_p,\mu_q)-(\lambda_p,\lambda_q)\bigr)X_pX_q.
\]
The bracket preserves the decorated coordinate ring of
$N_-$-invariants. Among brackets compatible with the full seed,
it is uniquely determined by its values on all pairs of principal
minors and its compatibility diagonal. The diagonal entry at a
mutable vertex labelled $i$ is $d_i$ in the untwisted construction
and $1$ in the automorphism-twisted construction.

\textup{(ii) The bracket on $q$-oper coefficients.}
With this bracket $S$ realizes the classical difference $W$-algebra
on the lattice. The Miura formulas express its generators as
Laurent polynomials in the ratios \eqref{intro:cl-ratios} of
shifted principal minors. These ratios satisfy
\[
 \{Y_{i,r},Y_{j,s}\}=\Omega^\pm_{ij}(s-r)Y_{i,r}Y_{j,s},
\]
with $+$ for the automorphism-twisted construction and $-$ for
the untwisted construction.

\textup{(iii) The Hamiltonian action.}
Every polynomial $f$ in finitely many Steinberg parameters acts
on the full coordinate ring by the derivation $X_f=\{f,-\}$.
The induced variation of every $W_j$ is regular even where a
principal minor vanishes. The derivation $X_f$ vanishes identically
if and only if $f$ is constant.
\end{theorem}

Why does part~\textup{(i)} specify the brackets of the principal
minors themselves? Let $\beta$ be a skew bilinear form on the
weight lattice of $G$. For functions $f,g$ of weights $\lambda,\mu$
under $W_0\mapsto h^{-1}W_0$, $h\in H$, we can add
$\beta(\lambda,\mu)fg$ to their bracket without changing
the compatibility diagonal (Lemma~\ref{lem:tr-horizontal-correction}).
This can change the brackets of principal minors, since $Q_{i,k}$
has weight $-\sigma^k\omega_i$. The two minors in each Miura
ratio, however, have the same weight because $\sigma^{o_i}$
fixes $\omega_i$. The ratio has weight zero,
so its bracket with every function is unchanged
(Proposition~\ref{prop:tr-Miura-insensitivity}).

We can now interpret the action of a Hamiltonian $f\in S$
on the three coordinate rings. Its action on $S$ determines the
variation of the equation coefficients from those coefficients
alone. On $\mathcal R^{N_-}$ it also gives the variation of the
principal minors. On $\mathcal R$ it determines $X_f(W_0)$ and
hence the variation of every $W_j$. In the untwisted case this
gives the variation of the initial solution matrix $W_0^{-1}$.

\Needspace{11\baselineskip}
In rank one, the bracket of neighboring coefficients and the action
of $\theta_k$ on the corresponding principal minor are
\[
 \{\theta_k,\theta_{k+1}\}=1-\theta_k\theta_{k+1},
 \qquad
 \{\theta_k,Q_k\}=\tfrac12(Q_{k+1}-Q_{k-1}).
\]
On the initial cluster torus both identities follow from the
Miura formula by the product rule, since
$\{Q_{\ell},Q_{\ell+m}\}=-\tfrac12 Q_{\ell}Q_{\ell+m}$ for $m=1,3$ and
$\{Q_{\ell},Q_{\ell+2}\}=0$. By regularity they hold on the full space
of universal $q$-Wronskians. In the example of
Subsection~\ref{intro:rank-one}, where $Q_{-1}=1$, $Q_0=0$ and
$Q_1=-1$, the second identity gives $X_{\theta_0}(Q_0)=-1$.
Thus the Hamiltonian vector field is transverse to the divisor
$Q_0=0$ at this point, even though the Miura expression for
$\theta_0$ is undefined there.

The first identity gives the negative of the bracket of neighboring
generators of the lattice Virasoro algebra \cite[(6.4)]{FRSTS}.
For the equation $\phi_{n+2}+u_n\phi_{n+1}+\phi_n=0$ with
periodic potential in \cite[(28), (44)]{MarshallSTS}, we have
$u_n=-\theta_{n+1}$. Our bracket on neighboring coefficients is
$-\tfrac12$ times the bracket of the corresponding potentials there.

To see why the bracket closes on $S$, we return to the character
formulas for the Steinberg parameters. The key is to consider
the product of characters before taking the classical limit.
In the automorphism-twisted case we lift the fundamental characters
to a quantum character algebra whose product becomes commutative
when its deformation parameter $\nu$ equals one. The commutator
of two such lifts is divisible by $\nu-1$
\emph{in the quantum character algebra itself}. Indeed, this
algebra has a basis whose elements specialize to linearly
independent products of fundamental characters. Since the
commutator specializes to zero, each coefficient in its basis
expansion is divisible by $\nu-1$
(Lemma~\ref{alg:character-specialization-kernel}). At $\nu=1$
the quotient gives, up to a constant factor, the Poisson bracket.
The bracket is therefore a polynomial in fundamental characters
and their shifts. For~the~untwisted construction we take orbit
averages of the simply laced characters and restrict the rescaled
bracket to the torus fixed by $\rho$
(Proposition~\ref{alg:character-poisson}).

The character description also leads to an intrinsic
characterization of the image of $S$ in the Laurent ring of
Miura variables. For each $i\in J$ there is a
\textbf{screening derivation} $S_i^\pm$
from the Laurent ring to a module over that ring. It vanishes on $Y_{j,r}$
for $j\ne i$ and sends $Y_{i,r}$ to $Y_{i,r}s_{i,r}$, where
the $s_{i,r}$ are generators of the module.

In rank one the two constructions agree. We write $Y_r=Y_{1,r}$
and $s_r=s_{1,r}$. The relation $s_{r+2}=Y_rY_{r+2}s_r$ between
successive generators makes the two terms in the Miura formula
cancel under the screening,
\[
 S_1^\pm(Y_r+Y_{r+2}^{-1})
   =Y_rs_r-Y_{r+2}^{-1}s_{r+2}=0.
\]
In higher rank the relations among the module generators
depend on the Cartan matrix and the Miura shifts, as in
\eqref{alg:screening-target}. The common kernel of the screenings
is the polynomial algebra generated by the fundamental characters
with highest monomials $Y_{i,s}$, using folded characters in the
untwisted nonsimply laced case \cite{FM,FHR}. Substituting
\eqref{intro:cl-ratios} identifies this kernel with $S$
(Theorem~\ref{alg:character-input}).

The rational kernels $H^+$ and $H^-$ describe the two classical limits
of the deformed $W$-algebra \cite{FR,FHR}.
Expressing the generators in Miura variables whose logarithms
have constant Poisson brackets gives a \emph{free-field realization}.
With the normalization above, the limit $t_{\mathrm{FR}}\to1$
gives $H^+$ for the automorphism-twisted construction and
$q_{\mathrm{FR}}\to1$ gives $H^-$ for the untwisted construction.

The two brackets agree in simply laced type. For a fixed
nonsimply laced root system, no invertible Laurent-polynomial
change of the logarithmic Miura variables intertwines the two
kernels, even up to constant rescaling. The determinant of such
a change is a unit $az^m$, so its values at $z$ and $z^{-1}$ have
constant product. The ratio $\det H^-(z)/\det H^+(z)$ would then
be constant, whereas it tends to $1$ at $z=1$ and to
$\prod_i d_i>1$ at infinity (Proposition~\ref{alg:branch-obstruction}).

\Needspace{5\baselineskip}
\subsection{Formal currents and Hamiltonian actions on universal \texorpdfstring{$q$}{q}-Wronskians}

In this subsection we pass from lattice variables to formal
currents and compare their Poisson bracket with the one obtained
by difference Drinfeld--Sokolov reduction. We then describe the
induced Hamiltonian action on universal $q$-Wronskians and, in
rank one, on the roots of a polynomial.

\subsubsection{Formal currents and their Fourier modes}

Here we explain how the same rational kernel determines the
bracket on the lattice and the bracket on Fourier modes. We
then compare the two classical limits with reduction and show
in rank one how a Hamiltonian can change the normalization of
a principal current even though that factor cancels from its
Miura ratio.

So far we have assigned a separate variable to each lattice site.
To compare with reduction we need the coefficients of the
difference equation as functions of a spectral variable.
For $q_{\mathrm{FR}}\to1$, \cite[Conjecture~3]{FR} predicts that
the limiting Poisson algebra agrees with the reduced algebra
and that the free-field realization agrees with the difference
Miura map. This comparison was known in type $A_\ell$ and was
checked in type $C_2$ \cite[\S4.3 and Appendix~B]{FR}. The
relation between folding and reduction is discussed in
\cite[Sections~4.4--4.5]{FHR}. To make the comparison in every
finite simple type, we substitute formal series for the Miura
variables in the character formulas.

A \textbf{formal current} is a generating series such as
$T_i(u)=\sum_{n\in\mathbb Z}T_i[n]u^{-n}$. Its coefficients
$T_i[n]$ are called modes. A lattice site and a Fourier mode play
different roles. The lattice bracket uses the half-sum of the
two Laurent expansions of $H^\pm$. For the Fourier modes we
work over $\mathbb C(v)$
and evaluate the rational matrix $H^\pm(z)$ at $z=v^n$.
Here $v=q_{\mathrm{FR}}$ in the $t_{\mathrm{FR}}\to1$ limit and
$v=t_{\mathrm{FR}}$ in the $q_{\mathrm{FR}}\to1$ limit.
Only the kernel is evaluated at a point. The currents remain
formal series.

\enlargethispage{1.5\baselineskip}
In the free-field realization the Miura currents have the form
\[
 Y_i(u)=\kappa_i\exp\left(\sum_{n\ne0}y_i[n]u^{-n}\right),
 \qquad i\in J,
\]
where the $y_i[n]$ are logarithmic modes. The factor $\kappa_i$
records the contribution of the Cartan twist $Z$ to the Miura
ratio $Q_{i,k+o_i}/Q_{i,k}$ in \eqref{intro:cl-ratios}. Indeed,
$Q_{i,k}$ is the principal minor of $R_{-k}^{-1}W_{-k}$. Since
$R_{j+1}=Z\sigma(R_j)$ and $\sigma^{o_i}$ fixes $\omega_i$, we obtain
\[
 \kappa_i=\frac{\omega_i(R_{-k})}{\omega_i(R_{-k-o_i})}
          =\prod_{a\in O_i}\omega_a(Z).
\]
For $\sigma=1$ we have $\kappa_i=\omega_i(Z)$. We treat the
$\kappa_i$ as independent invertible variables.

For each $i$ we translate all spectral labels in its fundamental
character by the same integer so that the highest monomial
becomes $Y_{i,0}$. When $\xi_i$ is odd, this places the character
in the other parity component, obtained by shifting every label
by one. For example, in the twisted $A_3$ calculation above,
$Y_{2,-1}$ becomes $Y_{2,0}$. Substituting $Y_j(v^su)$ for
$Y_{j,s}$ gives the \textbf{fundamental current} $T_i(u)$.
Translating every label by $m$ amounts to replacing $u$ by
$v^m u$, so we can choose the spectral origin separately for
each current. In the untwisted nonsimply laced case we use
the folded character.

To compare these currents with the difference equations of
Subsection~\ref{intro:diagram-actions}, we relate $v$ to the
geometric shift $\eta$. One forward step in $j$ decreases $k$
by one, so the spectral label $s=-2k+\xi_i$ in
\eqref{intro:cl-ratios} increases by two. The argument $v^su$
is therefore multiplied by $v^2$, and we take $\eta=v^2$.
For $d=\operatorname{ord}(\sigma)$ the shift after $d$ steps is
$q=\eta^d=v^{2d}$. In particular, $q=v^2$ in the untwisted case.

In rank one the two-term character of $\theta_k$
in \eqref{intro:cl-scalar} gives
\[
 T(u)=Y(u)+Y(v^2u)^{-1}.
\]
The rational kernel is
$H(z)=(z-z^{-1})/(z+z^{-1})$. With the formal
delta series $\delta(x)=\sum_{n\in\mathbb Z}x^n$, the bracket is
\[
 \{T(u),T(w)\}
 =\left(\sum_{n\in\mathbb Z}H(v^n)(w/u)^n\right)T(u)T(w)
   +\delta(v^{-2}w/u)-\delta(v^2w/u).
\]
The two delta series record contributions at the shifts $w=v^2u$
and $w=v^{-2}u$. With $q=v^2$, our Miura formula agrees with
\cite[(2.15)]{FRSTS} and our bracket is the negative of the one in
\cite[(2.14)]{FRSTS}. The kernel term and the difference of the two
delta series give compatible Poisson brackets
\cite[Example~5.13]{DSKVW}.

\Needspace{12\baselineskip}
In every type the bracket contains a kernel term and finitely
many \textbf{contact terms}. Each contact term is a formal delta
function at a specified relative shift multiplied by a polynomial in shifted
fundamental currents.

The kernel term explains the need for a completion. In the bracket
of two modes with indices $a,b$, it contributes products of the form
$T_i[a-n]T_j[b+n]$ summed over all integers~$n$. We give a positive
mode of index $m$ Fourier weight $m$ and all nonpositive modes
Fourier weight zero. Up to weight $D$, a term can contribute only
if both $a-n\le D$ and $b+n\le D$. Thus only the finite interval
$a-D\le n\le D-b$ enters each truncation. At each Fourier weight
we allow only polynomial dependence on the nonpositive modes.

We write $\widehat{\mathcal W}$ for the closure of the algebra
generated by the fundamental modes $T_i[n]$ in this completion.
The free-field bracket on $\widehat{\mathcal W}$ is determined
by the bracket of the logarithmic Miura modes,
\[
 \{y_i[n],y_j[m]\}=H_{ij}(v^n)\delta_{n,-m},
 \qquad n,m\ne0,
\]
where $H=H^+$ or $H^-$ and the twist parameters $\kappa_i$ are
central in the Miura algebra.

\enlargethispage{1.5\baselineskip}
How does this bracket arise from $q$-opers? For
$q_{\mathrm{FR}}\to1$ we use the untwisted difference
Drinfeld--Sokolov reduction of Semenov-Tian-Shansky and
Sevostyanov \cite{SS}. For $t_{\mathrm{FR}}\to1$ we incorporate
the automorphism $\sigma$ into the reduction. In both cases we
compare the brackets by expressing the Steinberg parameters
in terms of Miura currents.

In rank one we take $\xi_1=0$. Substituting $a(u)=Y(u)$ and
$q=v^2$ in the difference Miura formula of
Subsection~\ref{intro:seed-geometry} gives
$t_1(u)=Y(u)+Y(v^2u)^{-1}$. This is precisely the fundamental
current $T(u)$ obtained from the two-term character.

In arbitrary rank we use the same spectral labels as in
\eqref{intro:cl-ratios}. The lower triangular matrix and its
Steinberg representative are related by
\[
 M(u)=\prod_{i\in J}^{\longrightarrow}P_i\bigl(Y_i(v^{\xi_i}u)\bigr),
 \qquad
 A(u)=U(v^2u)M(u)\sigma(U(u))^{-1}.
\]
Thus the Cartan coordinates of $M$ are $a_i(u)=Y_i(v^{\xi_i}u)$
for $i\in J$ and $a_j(u)=1$ at the remaining nodes.

To carry out the reduction we use formal expansions around a generic
constant value of the Miura currents, with finitely many Fourier
modes at each degree in the expansion parameter. We call the
series representing the $i$th coefficient in Steinberg normal
form the $i$th \emph{Steinberg current}. We choose its spectral
origin so that the highest monomial of its Miura expression is
$Y_{i,0}$ before substitution, hence $Y_i(u)$ afterwards.

The expansion near a generic constant current lets us compute
the reduced bracket on the logarithmic Miura modes and compare
it with the free-field bracket. We then use the completion in
positive Fourier weight to compare the algebras generated by the
Steinberg modes and the fundamental modes.

\Needspace{20\baselineskip}
\begin{theorem}[The two classical limits from $q$-opers]
\label{intro:classical-limits}
We work over $\mathbb C(v)$ near a generic constant value of the Miura
currents,
allow the Cartan twist to vary and use the shift $u\mapsto v^2u$.
We reverse the sign of the Poisson bracket obtained by difference
Drinfeld--Sokolov reduction.

With this convention the reduction recovers the Poisson algebra
of fundamental currents in both classical limits of the deformed
$W$-algebra \cite{FR}. The difference Miura map pulls the $i$th
Steinberg current back to $T_i(u)$. On Fourier modes it induces
a Poisson isomorphism from the completed algebra generated by
the modes of the Steinberg currents onto $\widehat{\mathcal W}$.

The brackets on the logarithmic Miura modes have the following kernels.
\[
\begin{array}{@{}c@{\qquad}c@{\qquad}l@{\qquad}c@{}}
\textup{Limit} & v & \textup{Reduction} & \textup{Kernel at mode }n\\
\hline
 q_{\mathrm{FR}}\to1 & t_{\mathrm{FR}} & \textup{Untwisted} & H^-(v^n)\\
 t_{\mathrm{FR}}\to1 & q_{\mathrm{FR}} & \textup{Automorphism-twisted} & H^+(v^n)
\end{array}
\]
The untwisted result holds in every finite simple type. The
automorphism-twisted result holds for the four families in
Table~\ref{intro:foldings} and for $\sigma=1$ in simply laced type.

In each case the modes $T_i[n]$, including the zero modes, are
algebraically independent over $\mathbb C(v)$. As a commutative
algebra, $\widehat{\mathcal W}$ is the completion of their polynomial
algebra in positive Fourier weight.
\end{theorem}

For $q_{\mathrm{FR}}\to1$ the theorem gives the comparison proposed
in \cite[Conjecture~3]{FR} for fundamental currents, with one
qualification. Our shift is $t_{\mathrm{FR}}^2$, whereas the
conjecture uses $t_{\mathrm{FR}}^{r^\vee}$. The lacing number
$r^\vee$ is the ratio of the squared lengths of long and short
roots, with $r^\vee=1$ in simply laced type. The shifts agree
for $r^\vee=2$. For $r^\vee=1$ or $3$ the comparison of spectral
normalizations requires a separate argument.

\Needspace{7\baselineskip}
Through the isomorphism of Theorem~\ref{intro:classical-limits},
a Hamiltonian in $\widehat{\mathcal W}$ determines a variation
of the coefficients of the difference equation. How does it
change the normalization of a solution? In rank one we introduce
the principal current $\mathsf Q(u)$, the formal analogue of the
principal minor $\mathcal Q(u)$ of Subsection~\ref{intro:rank-one},
by writing
\[
 Y(u)=\kappa\frac{\mathsf Q(v^{-1}u)}{\mathsf Q(vu)},\qquad
 \mathsf Q(u)=\rho\exp\left(\sum_{n\ne0}p[n]u^{-n}\right).
\]
Here $\kappa$ is the multiplier $\zeta$ of that subsection,
$\rho$ is the normalization factor of $\mathsf Q(u)$, and
$p[n]$, $n\ne0$, are its logarithmic Fourier modes.
With $\xi_1=0$ the principal entry of the formal universal
$q$-Wronskian is $W_{11}(u)=\mathsf Q(v^{-1}u)$. Thus
$\mathsf Q(u)$ is the principal entry of $W(vu)$, and the
coefficient of the step ending at $vu$ is $t_1(q^{-1}vu)=T(v^{-1}u)$.
Substituting the expression for $Y$ into
$T(v^{-1}u)=Y(v^{-1}u)+Y(vu)^{-1}$ gives
\[
 T(v^{-1}u)\mathsf Q(u)=\kappa\mathsf Q(v^{-2}u)
                       +\kappa^{-1}\mathsf Q(v^2u).
\]
This is the $TQ$-relation of Subsection~\ref{intro:rank-one}
written for formal currents. We absorb the twist into the scalar
solution by setting $Q_k=\kappa^k\mathsf Q(q^{-k}u)$. With
$u_*=v^{-1}u$ as the base argument of the Miura and fundamental
currents, we obtain
\[
 Q_{k+1}/Q_k=Y(q^{-k}u_*),\qquad \theta_k=T(q^{-k}u_*).
\]
Since $q=v^2$, both spectral labels are $-2k$, as required by
\eqref{intro:cl-ratios} with $\xi_1=0$.

The factor $\rho$ cancels from $Y$ and hence from $T$. In the
Poisson algebra of principal currents, $\rho$ commutes with
every $p[n]$ and satisfies
\[
 \{\kappa,\rho\}=-\tfrac12\kappa\rho.
\]
Thus a Hamiltonian $f$ formed from $T$ preserves $\kappa$ and
acts on $\rho$ by $\{f,\rho\}=-\tfrac12\kappa\rho\,\partial_\kappa f$.
We differentiate with respect to $\kappa$ with all the $p[n]$
held fixed and only then set $\kappa$ to its prescribed value
$\kappa^0$.

\subsubsection{Reconstruction and the fixed-twist Hamiltonian action}

Here we first determine how much of each principal current we
can recover from the fundamental currents at a fixed twist.
We then explain how a Hamiltonian acts on the normalization
factors that cancel in the Miura ratios. Finally, we reconstruct
the universal $q$-Wronskian from the principal currents and
describe the induced Hamiltonian action.

\paragraph{Principal currents at a fixed twist.}
For the currents, \emph{fixing the twist} means prescribing the
value $\kappa_i^0$ of $\prod_{a\in O_i}\omega_a(Z)$ for each
$\sigma$-orbit $O_i$. The normalization factors $\rho_i$ of the
principal currents remain free.

For either construction the principal currents and their Miura
ratios are
\[
 \mathsf Q_i(u)=\rho_i\exp\left(\sum_{n\ne0}p_i[n]u^{-n}\right),
 \qquad
 Y_i(u)=\kappa_i
   \frac{\mathsf Q_i(v^{-o_i}u)}{\mathsf Q_i(v^{o_i}u)},
 \qquad i\in J.
\]
The three families of currents are related by
\[
 \underbrace{(\mathsf Q_i)_{i\in J}}_{\text{principal currents}}
  \xrightarrow{\ \text{shifted ratios at fixed }\kappa\ }
 \underbrace{(Y_i)_{i\in J}}_{\text{Miura currents}}
  \xrightarrow{\ \text{character formulas}\ }
 \underbrace{(T_i)_{i\in J}}_{\text{fundamental currents}} .
\]
Multiplying any $\mathsf Q_i(u)$ by a nonzero constant leaves
all the $Y_j(u)$ and hence all the $T_j(u)$ unchanged. Thus even
complete knowledge of the fundamental currents cannot determine
the factors $\rho_i$. Can we recover the principal currents
up to these factors?

The first map loses only the normalization factors. Indeed,
taking logarithms gives
\[
 y_i[n]=(v^{no_i}-v^{-no_i})p_i[n],\qquad n\ne0.
\]
Since $v^{no_i}-v^{-no_i}$ is invertible over $\mathbb C(v)$,
we can recover each $p_i[n]$ from $y_i[n]$. It remains to
recover the $y_i[n]$ from the fundamental modes $T_j[m]$.

The second map is nonlinear, since the character formulas
involve products of shifted Miura currents and their inverses.
We first consider infinitesimal variations of the constant
currents $Y_j(u)=\kappa_j$. A multiplicative shift sends $u^{-n}$ to a
scalar multiple of itself, so the linearization acts separately
on each Fourier mode. For $n\ne0$ the matrix $M_n(\kappa)$ of
the linearized Miura map in mode $n$ satisfies
\[
 \delta T_i[n]=\sum_j M_n(\kappa)_{ij}\,\delta y_j[n].
\]
At $n=0$, $M_0(\kappa)$ is the Jacobian of the constant character
values with respect to $\log\kappa_j$. For example, in rank one
$T(u)=Y(u)+Y(v^2u)^{-1}$ gives
$M_n(\kappa)=\kappa-\kappa^{-1}v^{-2n}$, including at $n=0$.
A twist is \emph{nonresonant} for the Miura map in mode $n$
if $M_n(\kappa)$ is invertible.

The matrices $M_n$ for $n\ne0$ describe variations at fixed
twist. The matrix $M_0$ describes variations of the twist itself.
To invert the nonlinear map at fixed twist, we first keep the
terms of least Fourier weight in each $T_i[n]$, $n\ne0$. They
are linear in the $y_j[n]$ with matrix $M_n$, up to a polynomial
in modes of smaller absolute index. Inverting these triangular
systems is the first step in recovering all the Miura modes
in the completion (Lemma~\ref{cur:initial-miura} and
Theorem~\ref{cur:inverse}).

Even at a fixed twist the zero modes $T_i[0]$ can vary. Products
of modes of opposite indices contribute to the constant term.
For example, if $x,z$ are formal variables, the coefficient
of $u^0$ in $\kappa\exp(xu+zu^{-1})$ begins with
$\kappa(1+xz+\cdots)$.

If two Hamiltonians agree at the prescribed twist, do they
induce the same motion of the principal currents? In the
rank-one algebra containing both $\kappa$ and $\rho$, the
function $\kappa-\kappa^0$ vanishes at the chosen twist but
changes the normalization, since
\[
 \left.\{\kappa-\kappa^0,\rho\}\right|_{\kappa=\kappa^0}
   =-\tfrac12\kappa^0\rho.
\]

In arbitrary rank the \textbf{algebra of principal currents} is
the completion in positive Fourier weight of the polynomial
algebra in the modes $p_i[n]$, $i\in J$, $n\ne0$, over
$\mathbb C(v)[\kappa_i^{\pm1},\rho_i^{\pm1}:i\in J]$.
As in rank one, the twist parameters Poisson commute with the
$p_i[n]$ and pair with the normalization factors under the
bracket \eqref{cur:principalbracket}. How we fix the twist
depends on whether we wish to retain these factors.

If we retain the $\rho_i$, we specialize $\kappa$ directly to
$\kappa^0$. Every Hamiltonian in $\widehat{\mathcal W}$ preserves
the twist, so its vector field restricts to this level. The
rank-one calculation shows why the full Poisson bracket does
not descend to the specialized algebra.

To retain only the information in the Miura ratios, we first
take invariants under the \textbf{normalization torus}. It acts
by independent rescalings
\[
 \mathsf Q_i(u)\longmapsto\lambda_i\mathsf Q_i(u),
 \qquad \lambda_i\in\mathbb C^\times,\quad i\in J.
\]
It sends $\rho_i$ to $\lambda_i\rho_i$ and fixes $\kappa_i$
and $p_i[n]$. In the invariant algebra the $\rho_i$ disappear
and the $\kappa_i$ are central. Setting $\kappa=\kappa^0$ now
gives a Poisson quotient, the \textbf{reduced oscillator algebra}.
This is the algebra of functions of the $p_i[n]$, $n\ne0$,
completed in positive Fourier weight. It describes the principal
currents up to independent constant rescalings.

Two Hamiltonians that agree at the prescribed twist induce the
same motion of the $p_i[n]$. Their actions on the $\rho_i$ can
still differ, since these actions involve first derivatives with
respect to the twist parameters. If two functions vanish at the chosen
twist, the product rule shows that all first derivatives of
their product vanish there as well. This explains why the
square of the ideal of functions vanishing at the chosen twist
appears in part~\textup{(ii)} below.

\Needspace{20\baselineskip}
\begin{theorem}[Principal currents at a fixed twist]
\label{intro:fixed-twist}
In either construction every Hamiltonian $f\in\widehat{\mathcal W}$
preserves the twist. Its vector field therefore defines a derivation
$D_f$ on the algebra of principal currents at any fixed twist
$\kappa^0\in(\mathbb C(v)^\times)^J$. Let $I_{\kappa^0}$ be the
closed ideal of elements of $\widehat{\mathcal W}$ that vanish
at this twist.

\textup{(i) Recovery up to rescaling.}
Suppose that the linearized Miura map $M_n(\kappa^0)$ is invertible
for every $n\ne0$. Then the nonzero fundamental modes determine
each principal current $\mathsf Q_i(u)$ up to its constant factor
$\rho_i$. Specialization induces a Poisson isomorphism from
$\widehat{\mathcal W}/I_{\kappa^0}$ onto the reduced oscillator algebra.
Each zero mode $T_i[0]$ becomes a series in the nonzero
fundamental modes.

\textup{(ii) Hamiltonian action on the principal currents and their
normalization factors.}
Suppose in addition that $M_0(\kappa^0)$ is invertible.
The restriction of $f$ to $\kappa=\kappa^0$ determines the
motion of the logarithmic modes $p_i[n]$. The motion of the
normalization factors $\rho_i$ also depends on the first
derivatives of $f$ with respect to the $\kappa_j$, taken with
the $p_i[n]$ fixed. More precisely,
\[
\begin{aligned}
 D_f p_i[n]=0\ \text{for all }i,\ n\ne0
   &\quad\Longleftrightarrow\quad f\in\mathbb C(v)+I_{\kappa^0},\\
 D_f\mathsf Q_i(u)=0\ \text{for all }i
   &\quad\Longleftrightarrow\quad f\in\mathbb C(v)+I_{\kappa^0}^2.
\end{aligned}
\]
The first equivalence requires only the hypothesis of
part~\textup{(i)}. The additional condition on $M_0(\kappa^0)$
enters the second equivalence, which includes the motion of
the normalization factors.
\end{theorem}

The example $\kappa-\kappa^0$ used the larger algebra containing
the twist variable. The same effect occurs inside $\widehat{\mathcal W}$.
Under the hypotheses of part~\textup{(ii)}, let $\Phi_i$ be the series
expressing $T_i[0]$ in the nonzero fundamental modes at the chosen
twist. Before specializing the twist we form the Hamiltonian
\[
 f_i=T_i[0]-\Phi_i\bigl((T_j[n])_{j\in J,\,n\ne0}\bigr).
\]
It vanishes at $\kappa=\kappa^0$. By
Theorem~\ref{intro:classical-limits} the modes are independent
before specialization, so $\partial f_i/\partial T_i[0]=1$.
The same derivative of any element of $I_{\kappa^0}^2$ vanishes
at $\kappa^0$. Thus $f_i$ fixes all the $p_j[n]$ and changes at
least one $\rho_j$.

\paragraph{Reconstruction of the universal $q$-Wronskian.}
Suppose now that the principal currents, including their
normalization factors, are given. Can we reconstruct the entire
universal $q$-Wronskian?

In Subsection~\ref{intro:seed-geometry} we saw that the principal
minors on the lattice remain unchanged when we vary the initial
value along an $N_-$-orbit. Wherever Gauss decomposition is
defined, we can choose the lower unipotent factor at one site
and then follow it along the lattice. What
becomes of this freedom when we require the universal
$q$-Wronskian to be a formal series in the spectral variable?

We first choose a Cartan twist $Z\in H$ satisfying
$\prod_{a\in O_i}\omega_a(Z)=\kappa_i^0$ for every $i\in J$.
In the untwisted case these conditions determine~$Z$, since the
fundamental weights form a basis of the character lattice of $H$.
For a nontrivial $\sigma$, the products need not determine the
individual factors. In the $A_3$ example of
Subsection~\ref{intro:diagram-actions}, $\omega_2(Z)=\kappa_2^0$ and
$\omega_1(Z)\omega_3(Z)=\kappa_1^0$, so $\omega_1(Z)$ can still
be chosen freely.

\Needspace{9\baselineskip}
With this choice of $Z$ we seek a formal solution of
\[
 (\tau W)A=Z\sigma(W),\qquad \tau f(u)=f(\eta u),\quad \eta=v^2,
\]
where $A$ is in Steinberg normal form. The Gauss decomposition
\[
 W=n_-hU^{-1},\qquad n_-\in N_-,\quad h\in H,\quad U\in N_+,
\]
separates the reconstruction into three steps. The Miura ratios
determine the lower triangular representative $M$, and its
reduction to Steinberg normal form determines $U$. We use the
principal currents with their prescribed normalizations and the
chosen twist $Z$ to construct $h$. It then remains to find $n_-$.

Since $n_-\in N_-$, substituting the Gauss decomposition into
the difference equation and projecting to the torus gives
$\pi_H(M)=(\tau h)^{-1}Z\sigma(h)$. In the untwisted case we take
$\omega_i(h(u))=\mathsf Q_i(v^{\xi_i-1}u)$. Then
\[
 \omega_i\bigl((\tau h)^{-1}Zh\bigr)
 =\kappa_i^0\,\frac{\mathsf Q_i(v^{\xi_i-1}u)}
                     {\mathsf Q_i(v^{\xi_i+1}u)}
 =Y_i(v^{\xi_i}u)=a_i(u).
\]
In the automorphism-twisted case we iterate the torus equation
along each orbit. In the $A_3$ example let $h_a(u)=\omega_a(h(u))$.
Since $\sigma$ interchanges $1$ and $3$, and $\xi_1=0$, the
choice of $h_1$ and the equation at node $3$ give
\[
 h_1(u)=\mathsf Q_1(u),\qquad h_3(v^2u)=\omega_3(Z)h_1(u).
\]
At node $1$ we therefore obtain
\[
 \omega_1(Z)\frac{h_3(u)}{h_1(v^2u)}
 =\kappa_1^0\frac{\mathsf Q_1(v^{-2}u)}{\mathsf Q_1(v^2u)}
 =Y_1(u).
\]
Both the product $\kappa_1^0=\omega_1(Z)\omega_3(Z)$ and the
shift through two sites thus come from the same orbit.

To reconstruct $W$ we must multiply formal series in $u$.
In a product of principal currents, the indices of the modes
$p_i[n]$ in each monomial determine the power of $u$. If the positive indices in a monomial
sum to $d$ and the negative indices sum to $-e$, the monomial
occurs with $u^{e-d}$. We allow a polynomial in the modes for
each pair $(d,e)$. Each pair has only finitely many decompositions
as a sum of two pairs of nonnegative integers, so multiplication
is well defined.

\Needspace{24\baselineskip}
The invertibility conditions for the two reconstruction problems
concern different maps. In Theorem~\ref{intro:fixed-twist} the
matrices $M_n(\kappa^0)$ for $n\ne0$ govern recovery of the principal
currents up to rescaling, and $M_0(\kappa^0)$ enters the analysis
of the action on their normalization factors. Once the principal
currents are given, recovery of $n_-$ depends on the action of
$Z$ and $\sigma$ on the negative root spaces.

\Needspace{18\baselineskip}
\begin{theorem}[Reconstruction of the universal $q$-Wronskian]
\label{intro:wronskian-lift}
Let $\mathsf Q_i(u)$, $i\in J$, be the principal currents at
the twist $\kappa^0$ and $Y_i(u)$ their Miura ratios. We fix
$Z\in H$ with $\prod_{a\in O_i}\omega_a(Z)=\kappa_i^0$ for
every $i\in J$. We work in the algebra of formal series
\eqref{cur:balanced} with $\tau f(u)=f(\eta u)$, $\eta=v^2$.

With the factors $P_i$ of Subsection~\ref{intro:seed-geometry} we form
\[
 M(u)=\prod_{i\in J}^{\longrightarrow}P_i\bigl(Y_i(v^{\xi_i}u)\bigr).
\]
Let $A$ be its Steinberg normal form and $U\in N_+$ the change
of trivialization taking $M$ to $A$. We take $h\in H$ from the
principal currents as above, using
\eqref{cur:torus-origin}--\eqref{cur:toruscover} for a general
orbit. Thus
\[
 M=(\tau U)^{-1}A\sigma(U),\qquad
 \pi_H(M)=(\tau h)^{-1}Z\sigma(h).
\]
If $\operatorname{Ad}_Z\sigma-\eta^{-n}\operatorname{id}$ is
invertible on $\mathfrak n_-=\operatorname{Lie}(N_-)$ for
every $n\in\mathbb Z$, including zero, there is a unique formal
loop $n_-$ in $N_-$ for which
\[
 W=n_-hU^{-1},\qquad (\tau W)A=Z\sigma(W).
\]
The Hamiltonian action of $\widehat{\mathcal W}$ on the Steinberg
coefficients lifts to the Fourier coefficients of $W$ and
preserves this equation with $Z$ fixed.
\end{theorem}

To see where the invertibility condition comes from, we
substitute $W=n_-hU^{-1}$ into the difference equation and use
the two identities for $M$. This leaves
\[
 (\operatorname{Ad}_Z\sigma)(n_-)
   =(\tau n_-)(\tau h)M\sigma(h)^{-1}Z^{-1}.
\]
We assign to the root space of $-\sum_i b_i\alpha_i$ the height
$\sum_i b_i$ of the opposite root. The operator
$\operatorname{Ad}_Z\sigma$ preserves this grading, and Lie
brackets add heights. We can therefore solve for $\log n_-$ in
order of increasing height, since the nonlinear terms involve
only lower heights. On the coefficient of $u^{-n}$ the shift
$\tau$ acts by $\eta^{-n}$. At each height we thus invert the
restriction of the operator in Theorem~\ref{intro:wronskian-lift}.

In rank one we can now see what became of the freedom to change
the companion solution. Let $Z=\operatorname{diag}(\kappa,\kappa^{-1})$.
If $W$ and $\widetilde W$ solve the same equation with the same
$h$ and $U$, their ratio lies in $N_-$. Thus
\[
 \widetilde W(u)=
 \begin{pmatrix}1&0\\c(u)&1\end{pmatrix}W(u).
\]
Substitution gives $c(qu)=\kappa^{-2}c(u)$. On the lattice we
have $c_{j+1}=\kappa^{-2}c_j$ and can choose $c_0$ arbitrarily.
Since $g_0=W_0^{-1}$, this replaces $P$ by $P-c_0Q$ and leaves
$Q$ fixed. For a formal series $c(u)=\sum_{n\in\mathbb Z}c[n]u^{-n}$
the equation gives
\[
 (q^{-n}-\kappa^{-2})c[n]=0\qquad(n\in\mathbb Z).
\]
If $\kappa^2\notin q^{\mathbb Z}$, every coefficient vanishes.
Thus the nonresonance condition removes precisely the freedom
to change the companion that we had on the lattice.

In rank one this condition also has a direct interpretation
in Theorem~\ref{intro:fixed-twist}. Since $q=v^2$, we have
$M_n(\kappa)=\kappa-\kappa^{-1}q^{-n}$. Replacing $n$ by $-n$
shows that invertibility of $M_n(\kappa)$ in every mode,
including zero, is equivalent to the same condition
$\kappa^2\notin q^{\mathbb Z}$.

\subsubsection{Commuting Hamiltonians and a separate action on polynomial roots}

Here we first construct commuting Hamiltonians at a fixed twist
and describe their action on the reconstructed universal
$q$-Wronskian. We then consider principal currents polynomial
in $u^{-1}$ and construct a separate action on their roots
in rank one.

We began with the commuting flows of the KdV hierarchy on the
coefficients of a differential operator. For difference opers,
Theorems~\ref{intro:fixed-twist} and~\ref{intro:wronskian-lift}
suggest a similar question. Can we find commuting flows with
an explicit action on the principal currents and hence on the
universal $q$-Wronskian?

In the reduced oscillator algebra we write
\[
 p_i(u)=\log\bigl(\mathsf Q_i(u)/\rho_i\bigr)
       =\sum_{n\ne0}p_i[n]u^{-n}.
\]
For each $n>0$ the bracket pairs the modes $p_i[n]$ nondegenerately
with the modes $p_j[-n]$. Suitable linear combinations
$p_i^\ast[n]$ of the negative modes give canonical pairs
\[
 \{p_i[n],p_j^\ast[m]\}=\delta_{ij}\delta_{nm},
 \qquad n,m>0.
\]
The Hamiltonian $I_{i,n}=p_i[n]p_i^\ast[n]$ generates opposite
rescalings within this pair,
\[
 \{I_{i,n},p_i[n]\}=-p_i[n],\qquad
 \{I_{i,n},p_i^\ast[n]\}=p_i^\ast[n],
\]
and fixes every other pair. Thus the $I_{i,n}$ Poisson commute.
In fact, the completed algebra generated by the $I_{i,n}$ is
maximal Poisson commutative in the reduced oscillator algebra
(Proposition~\ref{cur:modecentralizer}).

We now combine the $I_{i,n}$ so that their fields act by
differences of spectral shifts. With $\eta=v^2$ we set
\[
 \mathcal I_\ell
   =\sum_{n>0}(\eta^{\ell n}-\eta^{-\ell n})
            \sum_{i\in J}I_{i,n},\qquad \ell\ge1.
\]
The term of frequency $n$ has positive Fourier weight $n$, so
the sum converges in the completion. The resulting Hamiltonians
are algebraically independent and Poisson commute. Since the
shift $u\mapsto\eta^\ell u$ multiplies $u^{-n}$ by $\eta^{-\ell n}$,
the two opposite rescalings give
\[
 \{\mathcal I_\ell,p_i(u)\}
     =p_i(\eta^\ell u)-p_i(\eta^{-\ell}u).
\]

Under the nonresonance hypothesis of Theorem~\ref{intro:fixed-twist}\textup{(i)},
the $\mathcal I_\ell$ belong to the image of the completed
algebra of fundamental currents at the chosen twist. The reduced Hamiltonians
determine the motion of the $p_i[n]$. To determine the motion
of the $\rho_i$, we lift the same quadratic expressions to
the algebra of principal currents. They are independent of the
$\kappa_i$ and $\rho_i$, so their fields fix both the twist
and the normalization factors.

Under the hypotheses of Theorem~\ref{intro:wronskian-lift}
these flows give commuting formal evolutions of the universal
$q$-Wronskian with $Z$ fixed. Identifying them with a local
difference KdV hierarchy would require a separate argument.

Do the commuting flows preserve polynomiality in $u^{-1}$?
In rank one $\eta=q$. Since our lift fixes $\rho$, the variation
of $\mathsf Q$ is $\mathsf Q$ times the variation of $p$.
Evaluating at $\mathsf Q(u)=1-x/u$ with $x\ne0$ and writing
$z=x/u$, we obtain
\[
 \{\mathcal I_\ell,\mathsf Q(u)\}
   =(1-z)\log\frac{1-q^{-\ell}z}{1-q^\ell z}.
\]
We expand the logarithm at $z=0$. If the variation were
polynomial in $z$, the logarithm would be a rational function
with a possible pole only at $1$. Its derivative has simple poles
at $q^\ell$ and $q^{-\ell}$, distinct from each other and from
$1$ since $q$ has infinite order. Thus even the infinitesimal
variation of a linear polynomial has infinitely many nonzero
coefficients.

\Needspace{10\baselineskip}
\enlargethispage{1.4\baselineskip}
\paragraph{Hamiltonian motion of polynomial roots.}
Which relations among the modes express polynomiality?
In rank one we take $\kappa^2\notin q^{\mathbb Z}$, fix $\rho=1$
and write, for $N\ge1$,
\[
 \mathsf Q(u)=\prod_{a=1}^N(1-x_a/u).
\]
The $x_a$ are the roots of the monic polynomial $u^N\mathsf Q(u)$.
Expanding the logarithm gives
\[
 p[n]=-\frac1n\sum_{a=1}^N x_a^n,\qquad p[-n]=0,\qquad n>0.
\]
We can relate the motion of different power sums by applying the
same monomial vector field to every root. For $s\ge0$ we set
$\delta_s x_a=x_a^{s+1}$ and obtain
\[
 \delta_s p[n]=-\sum_{a=1}^N x_a^{n+s}=(n+s)p[n+s].
\]
For $s>0$ this motion couples different Fourier modes.
The canonical pairs give the corresponding Hamiltonians in
the reduced oscillator algebra,
\[
 F_s=-\sum_{n\ge1}(n+s)p[n+s]p^\ast[n],\qquad
 \{F_s,p[n]\}=(n+s)p[n+s].
\]
The variations of the negative modes are linear combinations of
negative modes, so they vanish on the polynomial family.
The power sum calculation now shows that the Hamiltonian fields
preserve the defining relations and induce
\[
 \delta_s=\sum_{a=1}^N x_a^{s+1}\partial_{x_a},\qquad s\ge0.
\]
As in the example following Theorem~\ref{intro:fixed-twist}, a
Hamiltonian can vanish on a family and still move its points.
There the Hamiltonian vanished upon fixing the twist. Here
each $F_s$ vanishes because $p^\ast[n]=0$ on the polynomial
family. The bracket differentiates $p^\ast[n]$ before we set it
equal to zero.

The fields $\delta_s$ generally do not commute. They satisfy the Witt relations
\[
 [\delta_r,\delta_s]=(s-r)\delta_{r+s},\qquad r,s\ge0.
\]
To describe the action on the coefficients of $\mathsf Q$,
let $e_j$ be the $j$th elementary symmetric polynomial in the
$x_a$ and set $e_{N+1}=0$. For $s=1$ we obtain
\[
 \delta_1e_j=e_1e_j-(j+1)e_{j+1},\qquad 1\le j\le N.
\]
This polynomial expression remains regular when roots coincide.

To recover the variation of the universal $q$-Wronskian we
choose a lift fixing $\rho$. Write $R(u)=-W_{21}(vu)$ for
the companion of $\mathsf Q(u)=W_{11}(vu)$. The difference
equation determines the second column from the first,
\[
 W(vu)=
 \begin{pmatrix}
 \mathsf Q(u)&-\kappa^{-1}\mathsf Q(qu)\\
 -R(u)&\kappa R(qu)
 \end{pmatrix}.
\]
How does $R$ vary with $\mathsf Q$? The condition $\det W(vu)=1$
gives the $QQ$-relation
\[
 \kappa\mathsf Q(u)R(qu)-\kappa^{-1}\mathsf Q(qu)R(u)=1.
\]
Dividing by $\mathsf Q(u)\mathsf Q(qu)$ gives an equation for
$R/\mathsf Q$ with multiplier $\kappa q^{-n}-\kappa^{-1}$ on
$u^{-n}$ for $n\ge0$. Thus the same condition
$\kappa^2\notin q^{\mathbb Z}$ as in the rank-one example after
Theorem~\ref{intro:wronskian-lift} gives a unique formal companion
at infinity. Differentiating at fixed $\kappa$ determines the
variation of $R$ from that of $\mathsf Q$.

How is this motion related to the Bethe equations? For the
nondegenerate polynomial solutions of the $QQ$-system
in \cite{FKSZ,KZ}, the roots of the principal polynomials are
Bethe roots. Their behavior in the infinite-twist limit is
studied in \cite{TropicalQQ}. Here we require only $\mathsf Q$
to be polynomial. The companion may be an infinite series,
and the equation coefficients vary with the roots. Thus the
$\delta_s$ need not preserve a prescribed system of Bethe equations.

\subsection{Characters, screenings, and scalar Baxter equations}

In this subsection we express principal minors in terms of formal
characters. We show how changes of the initial value give rise
to extended screening operators and a Lie algebra action. We then
determine the least order of the universal scalar Baxter equations
and explain how the screenings generate their solutions.

The Hamiltonians of the preceding subsection can change the
Steinberg parameters. We now return to the lattice and vary the
initial matrix $W_0$ while keeping all these parameters fixed.
The Miura ratios forget the normalization of the principal minors.
In rank one even the entire sequence $Q$ leaves us free to replace
the companion $P$ by $P+cQ$. How can a character
formula retain both the normalization and the choice of companion?

The character formulas express the Steinberg parameters as
Laurent polynomials in the Miura ratios in every finite simple
type. In the untwisted nonsimply laced case the characters are
folded. For simply laced $G$, with $\sigma=1$ or one of the
automorphisms in Table~\ref{intro:foldings}, we extend these formulas
to the full coordinate ring of universal $q$-Wronskians. To do so, we identify
the generalized minors of a full seed with the normalized character
series of \cite{GHL1,GHL2}. This embeds the full coordinate
ring in a ring of formal characters. On the cluster torus the
principal minors record the normalizations, and the additional
minors distinguish initial values with the same principal minors.

To compare the lattice and character formulas, we write the
spectral labels multiplicatively. Fix $a\ne0$ and take $v$ of
infinite multiplicative order. In this character realization we
may choose $v$ independently of the geometric shift $\eta$.
The lattice variable $Y_{i,s}$
in \eqref{intro:cl-ratios} corresponds to the character variable
$Y_{i,b}$ with $b=av^s$ and $s=-2k+\xi_i$.

The factorization of $Y_{i,b}$ mirrors the ratio of two shifted
principal minors. Its factors are expressed in terms of
\textbf{$\ell$-weights}, collections of Cartan-current eigenvalues.
The elementary $\ell$-weight $\Psi_{i,b}$ has component $1-bz$
at node $i$ and $1$ elsewhere, where $z$ is the formal variable
of the Cartan current. Its ordinary weight is zero.
We record ordinary weights separately by symbols $[\lambda]$
with $[\lambda][\mu]=[\lambda+\mu]$. Let $\varpi_i$ be the
$i$th fundamental weight for the Cartan matrix $C$ of the
character formula. The spectral variable of weight $\varpi_i$ is
\[
 Y_{i,b}=[\varpi_i]\Psi_{i,bv^{-d_i}}\Psi_{i,bv^{d_i}}^{-1}.
\]

In the character construction under consideration, the matrices
$W_j$ take values in a simply laced group $G$, so $o_i=d_i$.
The two arguments in the factorization suggest assigning to
$Q_{i,k}$ the argument $av^r$ with $r=s+d_i$. We write
$\mathcal E_\sigma$ for the character map and $X_{i,r}$ for the
image of the principal minor,
\[
 \mathcal E_\sigma(Q_{i,k})=X_{i,r}
   =\left[-\frac{r\varpi_i}{2d_i}\right]\Psi_{i,av^r}.
\]
Replacing $k$ by $k+d_i$ decreases $r$ by $2d_i$. Taking the
ratio of the two images therefore sends $Q_{i,k+d_i}/Q_{i,k}$
to $Y_{i,av^s}$, including its weight factor $[\varpi_i]$.
Thus the character map retains the normalization of $Q_{i,k}$
and still sends the Steinberg parameters to the fundamental
$q$-characters.

The image of each principal minor is a single monomial, but
other minors of a full seed can give infinite series. The
completion here uses ordinary representation weights. At each
weight we allow only finitely many monomials. All the weights
must be obtained from a finite set by subtracting nonnegative
integral combinations of simple roots. After adjoining the
characters $[\lambda]$ for
$\lambda\in\sum_i(2d_i)^{-1}\mathbb Z\varpi_i$ to the full
coordinate ring, the embedding has dense image in the completed
character ring of Theorem~\ref{thm:characters}.

\paragraph{From Miura ratios to extended screenings.}
On the Laurent ring of Miura variables, each screening takes
values in its own module. How can we form Lie brackets of such
operators? The $q$-Miura construction
\cite[Lemma~9.2 and Proposition~10.5]{Miura} embeds these modules
in a common field of rational functions on universal $q$-Wronskians.
For each simple root $b$ of $G$ we vary the initial value by
$W_0\mapsto x_b(t)^{-1}W_0$, where $x_b(t)$ is the pinned positive
root subgroup. Let $\partial_b$ denote differentiation at $t=0$
with all Steinberg parameters fixed. The screening on the Miura
variables at $i$ is realized by $\sum_{b\in O_i}\partial_b$.
These derivations of the common field satisfy the Serre relations
by the group action \cite[Corollary~10.4]{Miura}.

For $SL_2$ this change of initial value multiplies every $g_k$
on the right by $\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)$.
By \eqref{intro:rank-one-matrix},
\[
 \partial_1Q_k=P_k,\qquad \partial_1P_k=0.
\]
Thus the screening produces the companion solution of the same
scalar equation.

How does the change of initial value act on the individual
variables $X_{i,r}$? Its action on the ratios
$Y_{i,av^{r-d_i}}=X_{i,r-2d_i}/X_{i,r}$ leaves this question
open, since rescaling every variable in one string $r+2d_i\Z$
by the same constant preserves the ratios.

In rank one the answer amounts to finding the character
expansion of $P_k$. On the principal torus the determinant
identity gives
\[
 \frac{P_k}{Q_k}-\frac{P_{k+1}}{Q_{k+1}}
   =\frac{1}{Q_kQ_{k+1}}.
\]
These differences determine $P_k/Q_k$ up to an additive constant,
corresponding to $P\mapsto P+cQ$. The expansion of the initial
value in Subsection~\ref{sec:char-tail} fixes this constant by
requiring the image of $P_{k+h}/Q_{k+h}$ to tend to zero
coefficientwise as $h\to\infty$. Write $X_r=\mathcal E_1(Q_k)$
with $r=-2k+\xi_1+1$. Increasing $k$ by one decreases $r$ by two.
Summing the differences therefore gives
\[
 \mathcal E_1(\partial_1 Q_k)=\mathcal E_1(P_k)
    =X_r\sum_{h\ge0}\frac{1}{X_{r-2h}X_{r-2h-2}}.
\]
Successive summands have ordinary weights differing by
$-2\varpi_1=-\alpha_1$, so the sum belongs to the completion
described above.

In higher rank we similarly differentiate each principal minor
and expand the result in decreasing weights. For the derivative
$\sum_{b\in O_i}\partial_b$ this gives the values of the
\textbf{extended screening} $\mathsf S_i$ on the individual
$X_{j,r}$, as in \eqref{eq:char-ext-screen}. We extend by the
Leibniz rule and act term by term on series with spectral labels
bounded above. The $i$th Cartan operator counts the total exponent
of the $X_{i,r}$ in each monomial. Do these operators also
recover the derivatives of the other minors when we apply them
term by term to their character expansions?

Let $\mathfrak g=\operatorname{Lie}G$
and let $\mathfrak a$ be the Lie algebra with Cartan matrix $C$
used in the character formula. With the same orbit labels as $C$,
the fixed Lie algebra $\mathfrak g^\sigma$ has Cartan matrix
$C^{\mathsf T}$. It is therefore the Langlands dual $^L\mathfrak a$
of $\mathfrak a$. We work on the single spectral component
\[
 V=\{(i,-2k+\xi_i+d_i):i\in J,\ k\in\Z\}.
\]
Let $\mathcal B_V$ be the image of the full coordinate ring
$\mathcal R$ under $\mathcal E_\sigma$, and let $\mathcal D_V$
be the algebra obtained from $\mathcal B_V$ by inverting the
$X_{i,r}$ for $(i,r)\in V$. We use the same symbol
$\mathcal E_\sigma$ for the map after localization.

To match the sign convention for the screenings we compose the
geometric action with the Chevalley involution. The derivatives
along the positive simple root subgroups then represent the
negative simple generators, and the Cartan generators change sign.

\Needspace{24\baselineskip}
\begin{theorem}[Extended screenings and Lie algebra symmetry]
\label{intro:screening-symmetry}
Let $G$ be simply laced. Take $\sigma=1$ with any Coxeter ordering
or one of the automorphism-twisted constructions in
Table~\ref{intro:foldings}. Fix $a,v\in\C^\times$ with $v$ of
infinite multiplicative order.

\textup{(i) Extended screenings.}
For every regular function $f$ on the space of universal
$q$-Wronskians, and also after inverting the principal minors,
\[
 \mathsf S_i\big(\mathcal E_\sigma(f)\big)
     =\mathcal E_\sigma\!\left(\sum_{b\in O_i}\partial_b f\right).
\]
On both $\mathcal B_V$ and $\mathcal D_V$ the extended screenings
and the Cartan operators represent the negative Borel subalgebra
of $^L\mathfrak a$. In particular,
\[
 (\operatorname{ad}\mathsf S_i)^{1-C_{ji}}\mathsf S_j=0
 \qquad(i\ne j).
\]

\textup{(ii) The full Lie algebra action.}
Differentiation along the opposite root subgroups, summed over
each orbit, extends this action to $^L\mathfrak a$. The individual
root operators before summation give an action of $\mathfrak g$.
On each algebra these actions are related by restriction along
\[
 \mathfrak b_-({}^L\mathfrak a)\ \subseteq\
 {}^L\mathfrak a=\mathfrak g^\sigma\ \subseteq\ \mathfrak g .
\]

\textup{(iii) Regularity and invariants.}
An element of $\mathcal D_V$ belongs to $\mathcal B_V$ precisely
when it lies in a finite-dimensional $\mathfrak g$-submodule.
The $\mathfrak g$-invariants in both algebras are the polynomials
in the fundamental $q$-characters with highest monomials
$Y_{i,av^{r-d_i}}$ for $(i,r)\in V$,
\[
 \mathcal B_V^{\mathfrak g}=\mathcal D_V^{\mathfrak g}
   =\C[\mathcal E_\sigma(\theta_{i,k}):i\in J,\ k\in\Z].
\]
\end{theorem}

Theorems~\ref{thm:char-horizontal} and~\ref{thm:char-action}
give the proof. With the completion and the choice of fractional
powers of $v$ specified in Appendix~\ref{app:char-screen}.1,
$\mathcal B_V$ and $\mathcal D_V$ lie in the character image
of the complexified Grothendieck ring of category~$\mathcal O$
for the quantum affine Borel algebra.

The construction of a Lie algebra action on this ring by
Frenkel and Hernandez was reported in \cite[\S8.5]{FL}, where
their work was listed as forthcoming.

The order of the two indices in $C_{ji}$ is essential.
For example, triality of $D_4$ gives type $G_2$. With label $1$
for the outer orbit and $2$ for the central node, part~\textup{(i)}
gives
\[
 (\operatorname{ad}\mathsf S_1)^4\mathsf S_2=0,\qquad
 (\operatorname{ad}\mathsf S_2)^2\mathsf S_1=0 .
\]

For $\sigma=1$ the same change of initial value acts by right
translation on $(G,c)$-bands. Subsection~\ref{sec:bands-screen}
identifies the resulting action with those of \cite{FL,KLLPW}
on the common coordinate ring.

Two qualifications are important. First, the invariants in
part~\textup{(iii)} are taken under the ambient Lie algebra on
one spectral component. A nontrivial folding gives additional
invariants under $\mathfrak g^\sigma$. For several components,
the same description applies if each component has its own
$\mathfrak g$-action. A diagonal action can have extra invariants
even in rank one. On the Laurent ring in
the $Y$-variables alone, the common kernel of the screenings
recovers the earlier characterization of the $q$-character ring
\cite{FM}.

Second, the domain matters for the opposite root operators.
The Borel action extends to series in the $X_{i,r}^{\pm1}$ satisfying
the weight conditions above and having a common upper bound on
the spectral labels (Theorem~\ref{thm:char-horizontal}).
On this larger ring, choosing a position in the ordered sequence
of simple root factors gives a full $\mathfrak g$-action.
Its opposite root operators cannot agree with the geometric ones
on $\mathcal B_V$. Without the spectral bound, even the
screenings on Laurent polynomials admit no linear extension to
all such series satisfying the Cartan relations with the usual
coefficientwise Cartan action
(Propositions~\ref{prop:char-extension} and~\ref{prop:char-obstructions}
in Appendix~\ref{app:char-screen}).

\paragraph{Lattice translation and scalar Baxter equations.}
The geometric action of Theorem~\ref{intro:screening-symmetry}
varies the initial value while fixing the Steinberg parameters.
To construct the scalar equations we also need lattice translation,
which shifts the parameters along with the minors. In both constructions, including
the untwisted construction for nonsimply laced $G$, the translation
$T^*$ sends $Q_{i,k}$ to $Q_{i,k+1}$ and preserves the principal
and full cluster algebras and their upper cluster algebras.
It~acts~on the matrices $W_j$ by
$T^*W_j=R_jR_{j-1}^{-1}W_{j-1}$. On a full seed we realize
translation by finitely many mutations followed by a relabeling,
which may move infinitely many vertices. More generally, any
finite mutation sequence that restores the full exchange matrix
after relabeling induces a Poisson automorphism of the corresponding
upper cluster algebra (Theorem~\ref{cls:poisson}).

When $G$ is simply laced, we can see the shift directly in
$\mathcal E_\sigma(Q_{i,k})=X_{i,r}$. Translation replaces $r$ by
$r-2$, so it sends $av^r$ to $av^{r-2}$ and multiplies the weight
factor by $[\varpi_i/d_i]$. This extra factor cancels in the ratio
$Q_{i,k+d_i}/Q_{i,k}$. Thus translation sends $Y_{i,av^s}$
to $Y_{i,av^{s-2}}$.

How does translation act on the derivatives that give the
screenings? Differentiating \eqref{eq:tr-semidir} gives
\[
 T^*\partial_b(T^*)^{-1}=\partial_{\sigma(b)}.
\]
Thus an orbit sum commutes with translation, although an
individual derivative can change from one site to the next.
In rank one, for instance,
$\partial_1Q_{k+j}=(T^*)^j P_k$ for every $j$.
We will ask when this remains true in higher rank.

We first determine which linear relations among successive
translates of a principal minor depend only on the Steinberg
parameters. In rank one, the upper
right entry of the matrix identity in \eqref{intro:rank-one-matrix}
gives the scalar equation \eqref{intro:cl-scalar} for $Q_k$.
In a general representation, finite-dimensional linear algebra
eliminates the other components of the solution and gives
a scalar relation for a prescribed principal coordinate. We call
these relations scalar \textbf{Baxter equations}.

The character formula expresses a Steinberg parameter as a Laurent
polynomial in ratios of shifted minors. A scalar Baxter equation
gives a linear relation among translates of a single minor with
coefficients rational in the Steinberg parameters. In rank one,
clearing the denominator in the Miura formula gives precisely
this linear relation. Both descriptions reflect the relation
between transfer-matrix eigenvalues and shifted $Q$-functions
\cite{BLZq,FH}. In type $C$, all fundamental $q$-characters
occur among the coefficients of a single factorized difference
operator \cite{KOSY}. Here we fix a principal minor and ask for
the least possible order of a scalar difference equation that
it satisfies.

\Needspace{10\baselineskip}
For a scalar equation written in forward shifts, the order is the
largest number of successive shifts in a term with nonzero
coefficient. The least possible order depends on which coefficients
we allow. In rank one, equation
\eqref{intro:cl-scalar} at $k+1$ and the relation obtained by taking a
ratio wherever $Q_k\ne0$ are
\[
 Q_{k+2}-\theta_{k+1}Q_{k+1}+Q_k=0,
 \qquad
 Q_{k+1}=r_kQ_k,\quad r_k=\frac{Q_{k+1}}{Q_k}.
\]
The second-order equation holds for every choice of initial
values $Q_k,Q_{k+1}$. Even with all the $\theta_j$ fixed, the
ratio $r_k$ varies with these values when $Q_k\ne0$. The
first-order relation therefore uses information about the
particular solution.

\enlargethispage{\baselineskip}
\Needspace{7\baselineskip}
We call a scalar relation \textbf{universal} if it holds for
every initial value $W_0\in G$ with the Steinberg parameters
independent and its coefficients belong to the field
$\mathbb F=\operatorname{Frac}S$ of rational functions in the
$\theta_{i,k}$, $i\in J$, $k\in\mathbb Z$.

For a dominant weight $\lambda$, a nonnegative integral combination
of fundamental weights, let $V_G(\lambda)$ be the irreducible
representation of highest weight $\lambda$. If $v_\lambda$ is a
highest-weight vector, the principal coordinate $Q_{\lambda,k}$
is the coefficient of $v_\lambda$ in $R_{-k}^{-1}W_{-k}v_\lambda$.
In particular, $Q_{\omega_i,k}=Q_{i,k}$.

We evaluate $Q_{\lambda,k}$ in the same representation
$V_G(\lambda)$ at every site. Its weight under the Cartan action
$W_0\mapsto h^{-1}W_0$, however, can vary with $k$. Indeed, this
action multiplies $R_{-k}^{-1}W_{-k}$ on the left by
$\sigma^{-k}(h)^{-1}$, so $Q_{\lambda,k}$ has weight
$-\sigma^k\lambda$.

The Cartan action fixes the Steinberg parameters and hence every
element of $\mathbb F$. Since distinct characters of $H$ are
linearly independent, the terms of each weight in a universal
linear relation must sum to zero separately.

To find a relation involving $Q_{\lambda,k}$, we may therefore
consider just the translates of the same weight. The smallest
positive shift preserving this weight has length
\[
 e_\lambda=\min\{e>0:\sigma^e\lambda=\lambda\}.
\]
We measure the order of the equation in shifts of $e_\lambda$
lattice sites. In the untwisted construction $e_\lambda=1$ for
every dominant weight. For a fundamental weight $\lambda=\omega_i$,
the shift length is the orbit size $o_i$ that appeared in the
Miura ratios \eqref{intro:cl-ratios}.

The rank-one equation has order two, the dimension of the defining
representation of $SL_2$. In higher rank, linear dependence gives
an equation of order at most $\dim V_G(\lambda)$. Can the
order be smaller when we follow just one coordinate?

\Needspace{14\baselineskip}
\begin{theorem}[Minimal order of a universal Baxter equation]
\label{intro:baxter}
Let $\lambda$ be a dominant weight of $G$ and $e=e_\lambda$
the size of its $\sigma$-orbit. Counting $k\mapsto k+e$ as one
shift, the least order of a universal scalar equation for
$Q_{\lambda,k}$ over $\mathbb F$ is $N=\dim V_G(\lambda)$.
This holds in the untwisted construction in every finite simple
type and in each of the automorphism-twisted constructions
in Table~\ref{intro:foldings}.

More precisely, over the field $\mathbb F$ of rational functions
in the independent Steinberg parameters, the $N$ functions
\[
 Q_{\lambda,k},\ Q_{\lambda,k+e},\ \ldots,\ Q_{\lambda,k+(N-1)e}
\]
are linearly independent. There is a unique tuple
$a_0,\ldots,a_{N-1}\in\mathbb F$ such that
\[
 Q_{\lambda,k+Ne}+\sum_{j=0}^{N-1}a_j(\theta)Q_{\lambda,k+je}=0
\]
for every initial matrix $W_0$. For a fundamental weight
$\lambda=\omega_i$, finitely many cluster mutations, linear
elimination and polynomial arithmetic give the coefficients.
\end{theorem}

To see how the shift length and the order of the equation depend
on the construction, we return to the $A_3$ example of
Subsection~\ref{intro:two-seeds}. The diagram automorphism $\rho$
interchanges the nodes $1$ and $3$ and fixes $2$.

In the untwisted construction the universal $q$-Wronskian takes
values in the fixed group $Sp_4$, so the dimension formula uses
representations of $Sp_4$. Here $\sigma=1$, and each shift advances
the lattice index by one. The defining representation has dimension
four, so the Baxter equation expresses $Q_{1,k+4}$ as a linear
combination of
\[
 Q_{1,k},\quad Q_{1,k+1},\quad Q_{1,k+2},\quad Q_{1,k+3}.
\]

In the automorphism-twisted construction the universal
$q$-Wronskian takes values in $SL_4$, and $\sigma=\rho$ acts at
every lattice step. We evaluate $Q_{1,k}$ in the defining
representation $V_{SL_4}(\omega_1)$ at every site. Since $\sigma$
interchanges $\omega_1$ and $\omega_3$, the Cartan weights of
successive minors alternate between $-\omega_1$ and $-\omega_3$.
The forward translates of the same weight as $Q_{1,k}$ thus occur
at every other site,
\[
 Q_{1,k},\quad Q_{1,k+2},\quad Q_{1,k+4},\quad
 Q_{1,k+6},\quad Q_{1,k+8},\quad\ldots .
\]
The same shift by two occurs in the Miura ratio
$Y_{1,-2k}=Q_{1,k+2}/Q_{1,k}$.

The defining representation of $SL_4$ also has dimension four.
By Theorem~\ref{intro:baxter}, the first four terms of this sequence
are linearly independent over $\mathbb F$, and the fifth is a
linear combination of them. The equation has the form
\[
 Q_{1,k+8}+a_3(\theta)Q_{1,k+6}+a_2(\theta)Q_{1,k+4}
         +a_1(\theta)Q_{1,k+2}+a_0(\theta)Q_{1,k}=0.
\]
Thus the equation for $Q_{1,k}$ has order four in both constructions.
Four shifts advance the index by four in the untwisted construction
and by eight in the automorphism-twisted construction.

For the second fundamental weight, both constructions use shifts
by one lattice site, since $\rho$ fixes $\omega_2$. The orders
now differ. For $SL_4$ the second fundamental representation is
the exterior square of the defining representation. For $Sp_4$
it is the kernel of contraction with the symplectic form on this
exterior square. Hence
\[
 \dim V_{Sp_4}(\omega_2)=5,\qquad
 \dim V_{SL_4}(\omega_2)=6.
\]
The universal Baxter equation for $Q_{2,k}$ therefore has order
five in the untwisted construction and order six in the
automorphism-twisted construction.

Returning to an arbitrary dominant weight $\lambda$, we write
$e=e_\lambda$ and denote by $D=(T^*)^e$ the shift through $e$
lattice sites,
\[
 DQ_{\lambda,k}=Q_{\lambda,k+e}.
\]
Theorem~\ref{intro:baxter} gives a universal equation of least
order in $D$. How does this equation determine all other universal
scalar relations for $Q_{\lambda,k}$?

The shift $D$ acts on the coefficients as well. It induces the
automorphism $\tau_e$ of $\mathbb F$ given by
$\tau_e(\theta_{a,n})=\theta_{a,n+e}$. Thus $Df=\tau_e(f)D$ for
$f\in\mathbb F$. We write a scalar difference operator as a
polynomial in $D$ with its coefficients on the left. The unique
monic operator of least order annihilating $Q_{\lambda,k}$ is
\[
 L_{\lambda,k}=D^N+\sum_{j=0}^{N-1}a_j(\theta)D^j.
\]
Right division of any universal annihilator by $L_{\lambda,k}$
gives zero remainder, since a nonzero remainder would annihilate
$Q_{\lambda,k}$ and have order less than $N$. Thus every such
annihilator over $\mathbb F$ is a composition $ML_{\lambda,k}$
in which $L_{\lambda,k}$ acts first.
Clearing denominators in $L_{\lambda,k}$ and removing the common
factor of the coefficients gives a
\textbf{primitive} polynomial representative, unique up to
a nonzero complex scalar.

Why are the first $N$ translates independent? Write $\rho_\lambda$
for the representation and $\phi_\lambda$ for the covector
extracting the highest-weight coefficient. Since $\sigma^e$
fixes $\lambda$, there is a unique intertwiner $S_e$ such that
\[
 S_e\rho_\lambda(g)S_e^{-1}=\rho_\lambda(\sigma^e(g)),
 \qquad S_ev_\lambda=v_\lambda .
\]
In the product $g_k\sigma^e(g_{k+e})^{-1}$ the intermediate
group elements cancel between consecutive steps. Thus this
product of $e$ successive Steinberg matrices, with the appropriate
powers of $\sigma$ applied, depends only on the parameters.
Combining it with $S_e$ and the shift of the coefficients
gives the semilinear map
\[
 F(w)=\rho_\lambda\bigl(g_k\sigma^e(g_{k+e})^{-1}\bigr)
       S_e\tau_e(w)
 \quad\text{on } V_G(\lambda)\otimes_{\C}\mathbb F.
\]
Here $\tau_e$ acts on the coefficients of $w$, so
$F(fw)=\tau_e(f)F(w)$ for $f\in\mathbb F$. Iterating the
matrix equation gives
\[
 Q_{\lambda,k+je}
   =\phi_\lambda\bigl(\rho_\lambda(g_k^{-1})F^jv_\lambda\bigr),
 \qquad j\ge0 .
\]
As $W_0$ varies, $g_k^{-1}=R_{-k}^{-1}W_{-k}$ ranges over $G$.
By irreducibility the covectors $\phi_\lambda\rho_\lambda(g_k^{-1})$
span the dual representation. Thus a relation among the translates
valid for every $W_0$ is precisely a relation among the vectors
$F^jv_\lambda$.

\Needspace{8\baselineskip}
As soon as an iterate of the highest vector is a linear combination
of the preceding iterates, their span is stable under $F$. It
therefore suffices to show that the iterates span the representation.
For a sufficiently long segment consisting of whole periods of
the simple-root word, the products of Steinberg factors send the
highest vector to a spanning family as the parameters vary
(Lemma~\ref{allbax:spanning-block}).
Successive segments of the same length have independent parameters.
We can therefore choose the parameters in each segment so that
the next iterate lies outside the span of those already chosen.
The determinant of the resulting $N$ equally spaced iterates is
nonzero at this specialization and hence over $\mathbb F$.
By the stability argument, the first $N$ consecutive iterates
are already independent, and so are the first $N$ translates
of $Q_{\lambda,k}$.

\paragraph{Generating solutions by screenings.}
The same freedom to vary $W_0$ gives a way to construct solutions.
Let $\mathbb L=\mathbb F(G)$ be the field of rational functions
in the initial value $W_0$ over $\mathbb F$. A solution sequence
$(y_j)_{j\in\Z}$ in $\mathbb L$ satisfies
\[
 y_{j+N}+\sum_{\ell=0}^{N-1}\tau_e^j(a_\ell)y_{j+\ell}=0
 \qquad(j\in\Z).
\]
The sequence $y_j=Q_{\lambda,k+je}$ is one such solution.
Since the coefficients are independent of $W_0$, differentiating
it in any simple root direction gives another. Among the iterated
derivatives, including the original sequence, we can choose a
basis of $N$ solutions over $\mathbb L$. In the character realization
each $\partial_b$ acts by the corresponding individual screening.

Which of these sequences are the successive translates
$(D^jy)_{j\in\Z}$ of a single rational function $y\in\mathbb L$?
We may multiply a solution sequence term by term by any fixed
element of $\mathbb L$. To preserve the form $(D^jy)_{j\in\Z}$
for a nonzero solution, this multiplier must be fixed by $D$.
With independent Steinberg parameters, $\mathbb L^D=\C$
(Lemma~\ref{lem:char-constants}).

The shift $D=(T^*)^e$ permutes the simple root derivatives
according to $\sigma^e$. Theorem~\ref{thm:char-bax-basis}
identifies the space of rational solutions over $\C$ with the
covectors $\psi\in V_G(\lambda)^*$ satisfying $\psi S_e=\psi$.
The solution associated with $\psi$ is
$\psi\bigl(\rho_\lambda(g_k^{-1})v_\lambda\bigr)$. For instance, in the twisted $A_3$
example with $\lambda=\omega_2$, five independent solutions of
the sixth-order equation arise from rational functions in this
way. The sixth sequence requires the additional factor $(-1)^j$.

We can account for this periodic factor by letting the shift interchange
two copies of the rational function field. In general, we take
$\operatorname{ord}(\sigma^e)$ copies of the field and let the
shift act by $D$ on the entries and cyclically permute the copies.
Over this difference ring every covector gives a solution, and we
recover all $N$ independent solutions
(Theorem~\ref{thm:char-bax-basis}\textup{(iii)}).

Since the sums of simple root derivatives over diagram orbits
commute with the shift, applying them to a rational solution
again gives a rational solution. Can we obtain all rational
solutions by applying these sums repeatedly to one principal
minor? For the same involution of $A_3$ and $\lambda=2\omega_2$,
the equation has order $20$. Its rational solution space has
dimension $15$, and the orbit sums generate a subspace of
dimension $14$. The missing solution is a quadratic polynomial
in solutions of the fundamental equation for $\omega_2$.

This example suggests using the fundamental equations together.
In fact it suffices to apply powers of a single derivation
$\mathscr D=\sum_{i\in J}\sum_{b\in O_i}\partial_b$ and to
allow lattice translates. Let $2\rho^\vee$ be the sum of the
positive coroots of $G$ and put
$M_i=\langle\omega_i,2\rho^\vee\rangle$.
Theorem~\ref{bax:folded-generation} gives
\[
 \mathcal R=\C[\mathscr D^r Q_{i,k}:i\in J,\ k\in\Z,\ 0\le r\le M_i].
\]
Each generator solves the corresponding fundamental equation at
its own site. Although we use only the representatives $i\in J$,
the identity
$Q_{\sigma^s(i),k}=Q_{i,k+s}$ for $0\le s<o_i$ in
\eqref{eq:orbit-minors} gives the minors for every simple root.

To see why these generators suffice, fix $k$. Applying powers
of $\mathscr D$ to the principal minors at $k$ gives a family
of matrix coefficients of $g_k^{-1}$ obtained from highest-weight
vectors. At suitable earlier sites we recover the corresponding
coefficients for lowest-weight vectors. By
Lemma~\ref{bax:opposite-flags} the two families together generate
$\C[G]$. We can therefore recover every regular function of
$g_k^{-1}$ at every site. The products $g_k\sigma(g_{k+1})^{-1}$
then give all the Steinberg parameters.

In particular, every rational solution in
Theorem~\ref{thm:char-bax-basis}\textup{(ii)} is a polynomial in
the displayed generators, since it is a matrix coefficient of
$g_k^{-1}$. Here we use the independence of the Steinberg
parameters. Completeness for coupled Baxter systems attached to
arbitrary quantum affine representations remains a separate question.

Subsection~\ref{allbax:cyclicity} proves the order formula and
these assertions about solutions. How can we compute the
coefficients of the equation? For an arbitrary dominant weight
we compute them from the Cartan matrix in
Subsection~\ref{allcoeff:construction}. For fundamental weights
the cluster exchanges recover the required Steinberg parameters
with their prescribed scalar normalizations
(Theorem~\ref{allcl:main}). Again \eqref{eq:orbit-minors} lets us
restrict the construction to $i\in J$.

In types $A$, $D$ and $E$ we arrange the variables of the
principal seed in columns, one for each simple root. We root
the Dynkin diagram at the node of the prescribed minor and
order each parent before its children. In the mutation sequence
of Subsections~\ref{bax:ade-sweep} and~\ref{bax:rooted-relations},
the last mutation in each column gives a $TQ$-relation.
Further exchanges may be needed to eliminate the auxiliary
functions. For the middle node of $A_3$, the functions in these
relations, with the Steinberg parameters as coefficients, span
a space of dimension at most four over $\mathbb F$, whereas the
scalar equation has order six. Subsection~\ref{bax:a3:section} gives the additional
exchanges. Subsection~\ref{bax:b2:section} treats the long-root
minor $Q_{1,k}$ in the automorphism-twisted $A_3$ example, whose orbit
sums have type $B_2$.

The order calculation used the independence of the Steinberg
parameters. Specializing them can lower the order even when we
retain the entire family of solutions. In the untwisted $SL_4$
example with Coxeter order $2\prec1\prec3$, the universal
equation for the middle principal minor $Q_{2,k}$ has order six.
Now consider a specialization commuting with the lattice shift
for which $\theta_{1,k}=\theta_{3,k}$. Since the two outer
factors commute, their product is fixed by the diagram
automorphism. Each step therefore belongs to $Sp_4$.
The translates of the highest vector in $\bigwedge^2\mathbb C^4$
stay in the five-dimensional $Sp_4$-representation of highest
weight $\omega_2$ described above. This bounds the order by
five even for arbitrary initial data in $SL_4$.
Corollary~\ref{bax:a3:specialization} gives exact order five
when the common outer parameter $\theta_{1,k}=\theta_{3,k}$ is
nonzero in the difference field and order four when it vanishes
identically. Neither case imposes a further condition on
$\theta_{2,k}$.

\subsection{The differential limit and cluster coordinates on oper jets}

Here we return to differential opers. We first explain how they
arise as limits of difference equations and how to recover the
Taylor coefficients of an oper from cluster coordinates.
We then construct a universal $q$-Wronskian from a differential
equation at a fixed spectral shift.

The scalar equations above relate successive translates of a
principal coordinate. To study the limit in type $A$, we return
to the whole column of which it is an entry. When the shift
tends to the identity, under what conditions do the shifted
columns recover a differential oper?

In rank one we replaced a solution and its derivative by two
consecutive values. To reverse this passage, we keep the first
value and divide the difference of the two values by the step
in the logarithmic coordinate. In higher rank successive divided
differences recover higher derivatives. In type $A$ we write
$z$ for the multiplicative variable and start with a column
$s_\epsilon(z)$ regular in $\epsilon$, a step $z\mapsto e^\epsilon z$,
and a determinant-one twist
$Z_\epsilon=1+\epsilon Z^{(1)}+O(\epsilon^2)$. Successive columns
are obtained by iterating $s(z)\mapsto Z_\epsilon^{-1}s(e^\epsilon z)$.
In the logarithmic coordinate $x=\log z$ the limiting covariant
derivative is $\nabla=d/dx-Z^{(1)}$. The divided differences are
regular in $\epsilon$ and specialize at $\epsilon=0$ to the
successive covariant derivatives of $s_0$. In dimension
$N$ we require $s_0,\nabla s_0,\ldots,\nabla^{N-1}s_0$ to form
a basis. After local determinant normalization, the next
derivative gives the scalar differential oper.

What replaces the lattice values of the coefficients in the
differential setting? At a chosen point we record the value of
each oper coefficient and all its successive
derivatives. These data form the jets of the oper. For a pinned
simple group we choose a local coordinate and a principal
$\mathfrak{sl}_2$-triple. These choices give the Drinfeld--Sokolov
representative on the chart where the coefficients of the
negative simple root vectors are invertible.

We construct cluster coordinates directly on the algebra of
oper jets. To recover the jets from a solution matrix we compare
its values at two nearby points, removing the Cartan twist so
that the comparison is independent of the initial matrix. We
normalize the resulting matrix to be the identity when the
variable oper coefficients vanish. The principal $\mathfrak{sl}_2$-triple
specifies which Taylor coefficients of the logarithm of its
upper unipotent factor to combine. Exponentiating these
combinations gives an ordered sequence of elements of $N_+$
(Subsection~\ref{subsec:jet-relative}).

For each $L$ the coordinate functions of the first $L$ elements
generate a polynomial subalgebra of the algebra of oper jets.
Conversely, every jet is a polynomial in these coordinates for
some $L$. Generalized minors give compatible cluster charts as
$L$ increases, so the entire jet algebra carries a locally
finite cluster structure (Theorem~\ref{thm:dif-cluster}).

Lifting these coordinates to the difference equation requires
a regular family of matrices in the normalization of
Proposition~\ref{prop:dif-chart}. For each fixed $L$, finitely
many samples of such a family suffice to lift the coordinates
of the first $L$ elements (Corollary~\ref{cor:dif-minor-lift}).
It remains open which families of the original lattice data
admit this normalization.

Can we also recover the Poisson bracket on oper jets by taking
the limit of the brackets of the minors? In rank one, the
determinant of a column and its first divided difference is
normalized to one. Two consecutive sampled columns therefore
have determinant $\epsilon$. Multiplying each column by
$\epsilon^{-1/2}$ gives four successive columns $v_0,\ldots,v_3$
with $\det(v_j,v_{j+1})=1$. The neighboring coefficients
$\theta_1=\det(v_0,v_2)$ and $\theta_2=\det(v_1,v_3)$ both
tend to $2$. Yet in increasing lattice order their bracket
$1-\theta_1\theta_2$ tends to $-3$. Since $\epsilon$ is central,
a regular specialization would give zero for the bracket of
the limiting constants.

In coordinates tending to the oper coefficient and its first
derivative, multiplying the bracket by $\epsilon^5$ gives a
regular limit. This is an ordinary Poisson bracket on two
coordinates (Proposition~\ref{prop:dif-pole}). We describe
the Drinfeld--Sokolov Poisson vertex bracket on the full jet
algebra separately, via the differential Miura transformation.
In rank one, the formula $V=-h'-h^2$ from the opening example
gives the classical Virasoro bracket from the free-field bracket
on $h$.

There is a second way to relate differential equations to
universal $q$-Wronskians. This time the shift is fixed.
In the correspondence between ordinary differential equations
and integrable models (ODE/IM), the $Q$-functions arise as
coefficients relating distinguished
bases of solutions \cite{MRV1,MRV2}. The bilinear relations among
these functions have a counterpart in the Grothendieck ring of
representations of a quantum affine Borel subalgebra
\cite{FHOpers}.

Here the shift acts on the spectral parameter $u$ of the differential
equation. The Frobenius basis at the regular singular point and
the sectorial basis at the irregular singular point determine the
central connection matrix
$C(u)=Y_{\mathrm{Frobenius}}^{-1}Y_{\mathrm{sectorial}}$.
It is independent of the differential variable. Comparing the
action of one spectral step $u\mapsto\eta u$ in these two bases
gives a difference equation for $C(u)$.

For the differential families of \cite{QDE,TwistedQDE}, the
asymptotic analysis in the sectorial basis gives
\[
 C(\eta u)^{-1}Z\sigma(C(u))\in\Sigma_c\,h_c(u)
\]
under the analytic and normalization hypotheses of those papers.
Here $Z\in H$ is constant, and $\sigma=1$ in the untwisted cases.
For nontrivial $\sigma$ the formula compares the two bases
after a single step $u\mapsto\eta u$, before the full shift
$u\mapsto qu$. The factor $h_c(u)\in H$ accounts for the
difference between the lift of $c$ determined by the asymptotics
and the fixed lift used in the Steinberg section $\Sigma_c$.

The same algebraic argument applies to any meromorphic $G$-valued
function satisfying this condition on a domain stable under the
shift and its inverse. Along the lattice, we remove the factors
$h_c(\eta^j u)$ by right multiplication by torus elements. We
choose the multiplier at $j=0$ to be the identity. The resulting
universal $q$-Wronskian then has initial value $C(u)$.

For the choices of $G,\sigma$ and $J$ in
Theorem~\ref{intro:cluster-rings}\textup{(i)}, this gives cluster
coordinates for the central connection matrix itself. For every
$F\in\mathbb C[G]$, the function $F(C(u))$ is a polynomial in
finitely many cluster variables of the full seed and its mutations,
evaluated on the normalized sequence. The coefficients are Laurent
polynomials in the values of torus characters on the factors
$h_c(\eta^j u)$ (Corollary~\ref{cor:src-central-connection}).

\enlargethispage{1.9\baselineskip}
\paragraph{Organization of the paper.}
Part~1 establishes Theorem~\ref{intro:cluster-rings} on the full
and decorated coordinate rings. After the preliminaries in
Sections~\ref{sec:frames} and~\ref{sec:iva-cluster-conventions},
Section~\ref{sec:principal} identifies the initial cluster torus
in both constructions. We study simply laced groups with or without
a diagram automorphism in Sections~\ref{sec:spectral-quiver}--\ref{sec:framed}
and the fixed groups in
Sections~\ref{sec:fixed-principal}--\ref{sec:exceptional-principal}.
Section~\ref{sec:sources} treats central connection matrices,
and Section~\ref{sec:explicit-exchanges} lists the exchange formulas.

Part~2 begins with the character formulas for the Steinberg
parameters. Section~\ref{sec:characters} extends the character map
to the full coordinate ring and identifies the infinitesimal changes
of the initial value with extended screenings
(Theorem~\ref{intro:screening-symmetry}).
In Sections~\ref{alg:setup}--\ref{alg:canonical-section}
we construct the Poisson bracket and recover the classical difference
$W$-algebra (Theorem~\ref{intro:cl-main}). We use the upper cluster
algebras of Part~1 to prove regularity of the bracket.
Sections~\ref{sec:translation} and~\ref{cls:poisson-section}
study its symmetries, including spectral translation.

In Sections~\ref{alg:ds-section}--\ref{cur:completion} we recover
both classical limits by difference Drinfeld--Sokolov reduction
(Theorem~\ref{intro:classical-limits}).
Sections~\ref{cur:fixedtwist} and~\ref{cur:frames} describe the
Hamiltonian action at a fixed twist on principal currents and formal
universal $q$-Wronskians (Theorems~\ref{intro:fixed-twist}
and~\ref{intro:wronskian-lift}). Section~\ref{sec:baxter-operators}
determines the minimal order of universal scalar Baxter equations
(Theorem~\ref{intro:baxter}). It describes their solutions and
proves polynomial generation by the fundamental solutions, their
screenings and their translates (Theorems~\ref{thm:char-bax-basis}
and~\ref{bax:folded-generation}).

In Part~3 we use divided differences to recover differential Wronskians
(Section~\ref{sec:dif-confluence}) and construct cluster coordinates
on local oper jets (Section~\ref{sec:dif-jets}).
Appendices~\ref{app:ordinary-generation}, \ref{app:exceptional-principal}
and~\ref{app:baxter-operators} supply auxiliary proofs for
Sections~\ref{sec:ordinary-generation}, \ref{sec:exceptional-principal}
and~\ref{sec:baxter-operators}, respectively.
Appendix~\ref{app:char-screen} treats the character completions and
determines which Lie algebra actions extend to larger rings of series.

\section*{Acknowledgments}

The author is partially supported by NSF grant DMS-2526435
(formerly DMS-2203823) and by the Simons Foundation through its
Travel Support for Mathematicians program.

\paragraph{Use of AI tools.}
The original ideas underlying this work are due to the author.
ChatGPT (GPT-6) was used as a research assistant to discuss and explore
these ideas, investigate possible approaches, and address mathematical
and technical questions. Its assistance also extended to the formulation
of mathematical arguments, the preparation and refinement of the
exposition, and the proofreading of the manuscript. The author takes
full responsibility for the mathematical content and conclusions of the paper.

\part{Cluster coordinates of universal \texorpdfstring{$q$}{q}-Wronskians}

In this part we construct cluster coordinates on the space of
discrete universal $q$-Wronskians. Let $G$ be a simple simply
connected complex algebraic group and fix an element $Z$ of a
maximal torus $H$ of $G$. A discrete universal $q$-Wronskian is a
sequence of group elements $W_j\in G$, $j\in\mathbb Z$, subject to
a condition on each pair of consecutive elements.

In the untwisted case we require that
\[
 W_{j+1}^{-1}ZW_j
\]
be a product of elementary factors taken in a prescribed order.
There is one factor for each simple root of $G$, and each factor
depends on a single scalar parameter. As the parameters vary,
the products form the Steinberg section. We also
consider a construction in which a diagram automorphism $\sigma$
acts at each step. In this case we replace the expression above by
\[
 W_{j+1}^{-1}Z\sigma(W_j)
\]
and use one simple root from each orbit of $\sigma$ in the
Steinberg product.

The parameters of these products, together with the initial group
element $W_0$, determine the entire sequence. Suppose that in each
fundamental representation of $G$ we choose a highest-weight vector
$v$ and retain only the coefficient of $v$ in $W_jv$. This coefficient
is the corresponding principal minor of $W_j$. Can we recover all
the parameters from these minors? How much of $W_0$ do they determine?

We first answer these questions when the principal minors are
invertible. The reconstruction uses ratios of minors. To understand
what happens when some of the minors vanish, we use cluster algebras
to study regular functions on the entire space of universal
$q$-Wronskians. We consider both the full coordinate ring and its
subring of invariants under a maximal unipotent subgroup.

\section{Root data and universal \texorpdfstring{$q$}{q}-Wronskians}\label{sec:frames}\label{sec:folded-setup}

In this section we construct the Steinberg sections used in the
two cases described above and define the corresponding spaces of
universal $q$-Wronskians. We then determine their coordinate rings
and relate the defining equations to difference connections and
opers. Finally, we show how to recover the Steinberg parameters
from the lower triangular representatives of these connections.

\subsection{Steinberg products and the two uses of a diagram automorphism}

Here we fix the root data and introduce the elementary factors of
the Steinberg product. We then explain how a diagram automorphism
gives rise to two different constructions, one in the ambient group
and the other in its fixed subgroup.

We choose opposite Borel subgroups $B_+=HN_+$ and $B_-=HN_-$
containing $H$, with unipotent radicals $N_+$ and $N_-$.
In the root system $\Phi$ of $G$, the Borel $B_+$ determines
the positive roots $\Phi_+$. We index the simple roots $\alpha_a$, their coroots
$\alpha_a^\vee$, and the fundamental weights $\omega_a$ by a set
$\widehat I$ of size $r=\operatorname{rank}G$. Our convention for
the Cartan matrix is
\[
 \widehat A_{ab}=\langle\alpha_b,\alpha_a^\vee\rangle,\qquad
 \langle\omega_a,\alpha_b^\vee\rangle=\delta_{ab}.
\]
The Weyl group $W(G)=N_G(H)/H$ has simple reflections $s_a$ and
longest element $w_0$. Since $G$ is simply connected, the fundamental
weights form a basis of the character lattice $P(G)=X^*(H)$.

A pinning chooses a parametrization $x_a$ of each positive simple
root subgroup. With the chosen coroots it determines homomorphisms
$\varphi_a:SL_2\to G$. We use
\[
 x_a(z)=\varphi_a\begin{pmatrix}1&z\\0&1\end{pmatrix},\quad
 y_a(z)=\varphi_a\begin{pmatrix}1&0\\z&1\end{pmatrix},\quad
 \dot s_a=\varphi_a\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
The derivatives $e_a,f_a$ of $x_a,y_a$ at zero are the positive and
negative simple root operators. We use the elementary factors
\begin{equation}\label{eq:elementary}
 z_a(t)=x_a(t)\dot s_a=\varphi_a\begin{pmatrix}t&-1\\1&0\end{pmatrix},
 \qquad
 P_a(t)=y_a(t^{-1})\alpha_a^\vee(t)
       =\varphi_a\begin{pmatrix}t&0\\1&t^{-1}\end{pmatrix}.
\end{equation}
We form the Steinberg products from the $z_a(t)$, with $t$
arbitrary. The factors $P_a(t)$ belong to $B_-$ and require $t$
to be a unit. They will give the lower triangular representatives
of the connections considered below.

An automorphism $\sigma$ preserving the pinning permutes the simple
roots and satisfies $\sigma(x_a(t))=x_{\sigma(a)}(t)$, with the same
rule for $y_a$ and $\dot s_a$. In particular,
$\sigma(z_a(t))=z_{\sigma(a)}(t)$.
We write $A_j=W_{j+1}^{-1}Z\sigma(W_j)$ for the Steinberg product
at step $j$. Combining two consecutive steps gives
\[
 A_{j+1}\sigma(A_j)=W_{j+2}^{-1}Z\sigma(Z)\sigma^2(W_j).
\]
Thus a factor $z_i(t)$ of $A_j$ occurs as $z_{\sigma(i)}(t)$ in
$\sigma(A_j)$. As we compose more steps, successive powers of
$\sigma$ bring in every label in the orbit of $i$.

We choose one representative $i$ of each orbit $O_i$ of $\sigma$
on the simple roots and write $o_i=|O_i|$. We order the
representatives in a list $J=(i_1,\ldots,i_\ell)$ and write
$i\prec j$ if $i$ precedes $j$ in $J$. Every $A_j$ uses this
same list $J$. The corresponding word $c=s_{i_1}\cdots s_{i_\ell}$
is reduced, that is, of minimal length, since no letter occurs
twice. For any reduced expression $w=s_{a_1}\cdots s_{a_s}$ the
braid relations imply that the lift
$\dot w=\dot s_{a_1}\cdots\dot s_{a_s}$ depends only on $w$.

Replacing the simple reflections in $c$ by the corresponding
factors $z_i(t)$ gives the \emph{Steinberg product}
$z_{i_1}(t_1)\cdots z_{i_\ell}(t_\ell)$. As the parameters vary
independently, these products form the \emph{Steinberg section}
$\Sigma_c$.

We call the construction \emph{untwisted} when $\sigma=1$. In this
case $J$ lists all simple roots in any order, so $c$ is a
Coxeter element. Its order is the Coxeter number. The Dynkin diagram
admits a bipartition into two sets of pairwise nonadjacent vertices.
A bipartite Coxeter word lists the two sets consecutively.
When \(\sigma=1\), \(I=\widehat I\) denotes the simple-root index set.
The Cartan entries and edge multiplicities are
\[
 a_{ij}=\langle\alpha_j,\alpha_i^\vee\rangle,\qquad
 m_{ji}=-a_{ji}\quad(j\ne i).
\]
In the untwisted case $G$ may have roots of two lengths.
For $\sigma\ne1$ we take $G$ simply laced, so all its roots
have the same length.

Table~\ref{tab:root-data} lists the four families of simply laced
groups $\widetilde G$ and nontrivial pinning-preserving
automorphisms $\rho$ that we use. Each pair gives two constructions.
In the \emph{automorphism-twisted} construction we take
$G=\widetilde G$ and $\sigma=\rho$. In the untwisted construction
we work in the fixed group $G=\widetilde G^\rho$ with $\sigma=1$.

The first column of the table gives the type of the root system whose simple
roots are the sums of the simple roots in each $\rho$-orbit.
The third gives the type of the fixed group. The column $J$ gives
the ordered representatives used in the twisted cluster construction.
To read the last column, let
$\sigma^kJ$ denote the list obtained by applying $\sigma^k$ to
each entry of $J$ in order. The integer $m$ gives the number
of successive lists $J,\sigma J,\ldots,\sigma^{m-1}J$ whose
concatenation is a reduced expression for the longest element
$w_0$ of the ambient Weyl group. The same value of $m$ works for
any ordered choice of one representative per orbit.

\begin{center}
\begin{tabular}{lllllr}
\toprule
Orbit sums&Type of $\widetilde G$&Fixed type&$\sigma=\rho$&$J$&$m$\\
\midrule
$B_n$&$A_{2n-1}$&$C_n$&$a\mapsto2n-a$&$(1,\ldots,n)$&$2n-1$\\
$C_n$&$D_{n+1}$&$B_n$&$(n\ n+1)$&$(1,\ldots,n)$&$n+1$\\
$F_4$&$E_6$&$F_4$&$(1\ 6)(3\ 5)$&$(1,2,3,4)$&$9$\\
$G_2$&$D_4$&$G_2$&$(1\ 3\ 4)$&$(1,2)$&$6$\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:root-data}
\par\smallskip{\small Table~\thetable. Groups and ordered orbit representatives.}
\end{center}
In the two classical families $n\ge2$. The leaves $n,n+1$ in
$D_{n+1}$ are attached to $n-1$, including $D_3=A_3$. In $E_6$ the
chain $1$--$3$--$4$--$5$--$6$ has $2$ attached to $4$. In $D_4$
the central vertex is $2$.

Suppose first that $G$ is simply laced and that $\sigma$ is one
of the automorphisms in Table~\ref{tab:root-data} or the identity.
The vertices in each orbit $O_i$ are pairwise nonadjacent.
We denote the root system of the orbit sums by $\mathfrak a$.
In comparing the two systems in this subsection, we reserve $C$
for the Cartan matrix of $\mathfrak a$ and write $a$ for the
Cartan matrix of the fixed group. The symmetrizing integers $d_i$
for $C$ and the entries of its symmetrization $\kappa$ are given by
\begin{equation}\label{eq:quantum-cartan}
 d_i=o_i=|O_i|,\qquad C_{ij}=\sum_{b\in O_j}\widehat A_{b,i},
 \qquad \kappa_{ij}=d_iC_{ij}.
\end{equation}
Indeed, the automorphism preserves $\widehat A$, and
\(\kappa_{ij}=\sum_{a\in O_i,b\in O_j}\widehat A_{ab}\) is symmetric
in $i,j$. If each ambient root has squared length two, then the
orbit sum $\sum_{a\in O_i}\alpha_a$ has squared length $2d_i$.
The Cartan entries of these sums are therefore $C_{ij}$. In the
four rows of the table the corresponding symmetrizers are
$(2,\ldots,2,1)$, $(1,\ldots,1,2)$, $(2,1,2,1)$ and $(3,1)$.
The $F_4$ chain in this numbering is $1$--$3$--$4$--$2$.
For the identity automorphism, $C=\widehat A$ and every $d_i=1$.
We denote the weight and coweight lattices of $C$ by $P_{\mathfrak a}$
and $P_{\mathfrak a}^{\vee}$.

We now pass to the untwisted construction in the fixed group.
Let $\widetilde A$ be the Cartan matrix of $\widetilde G$.
In all four cases $G=\widetilde G^\rho$ is connected and its maximal
torus is the fixed torus of the ambient pinning \cite[\S5.1]{GLSBGeneral}.
Let $\widetilde O_i$ denote the $\rho$-orbit of the ambient
simple root $i$. The pinned $SL_2$ subgroups at its vertices
commute, since the vertices are pairwise nonadjacent. Evaluating
their homomorphisms on the same element of $SL_2$ and multiplying
gives the corresponding simple-root homomorphism of $G$.
The simple root of $G$ is the restriction of any ambient
simple root in $\widetilde O_i$, and its coroot is the sum
of the ambient coroots in $\widetilde O_i$. The sum now runs
over the coroot index. Thus, with the same orbit labels, the
Cartan matrices are transposes,
\[
 a_{ij}=\sum_{a\in\widetilde O_i}\widetilde A_{a,j}=C_{ji}.
\]
For a representative $j$ the restricted ambient fundamental weight
$\widetilde\omega_j$ pairs to $\delta_{ij}$ with the $i$th fixed
coroot. The restrictions therefore give all fundamental weights of
the fixed root system, so this connected group is simply connected.
In particular, the inclusion of the fixed group sends $z_i(t)$ to
the product of the ambient factors $z_a(t)$ for $a\in\widetilde O_i$.
The same ambient orbits thus index the two Cartan matrices.

In the classification of affine root
systems \cite[Chapter~4]{Kac}, \cite[Table~1]{MRV2}, these four
foldings give the dual pairs
\[
 B_n^{(1)}\leftrightarrow A_{2n-1}^{(2)},\quad
 C_n^{(1)}\leftrightarrow D_{n+1}^{(2)},\quad
 F_4^{(1)}\leftrightarrow E_6^{(2)},\quad
 G_2^{(1)}\leftrightarrow D_4^{(3)}.
\]

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Setting & Group and automorphism & Cartan notation\\
\midrule
Automorphism-twisted construction & \(G=\widetilde G,\ \sigma=\rho\) & \(\widehat A=\widetilde A\)\\
Orbit root system & Orbit sums in \(\widetilde G\) & \(C_{ij},\ \kappa_{ij}=d_iC_{ij}\)\\
Untwisted construction in the fixed group & \(G=\widetilde G^\rho,\ \sigma=1\) & \(a_{ij}=C_{ji}\)\\
\bottomrule
\end{tabular}
\end{center}
The identity $a_{ij}=C_{ji}$ compares entries with the same orbit
labels. For $F_4$ and $G_2$ the two numberings in
Table~\ref{tab:exceptional-orbits} differ. If $P$ takes coordinates
in the order used for $C$ to coordinates in the fixed-group order,
then the matrices in these numberings satisfy $a=PC^{\mathsf T}P^{-1}$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Type & Labels for \(C\) & Fixed-group labels for \(a\)\\
\midrule
\(F_4\) & \(\{1,6\},\{2\},\{3,5\},\{4\}\) &
          \(\{2\},\{4\},\{3,5\},\{1,6\}\)\\
\(G_2\) & \(\{1,3,4\},\{2\}\) & \(\{2\},\{1,3,4\}\)\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:exceptional-orbits}
\par\smallskip{\small Table~\thetable. Exceptional orbit labels for the orbit sums and the fixed group.}
\end{center}

In the fixed group the Steinberg product contains one factor for
every simple root. Each $\rho$-orbit $\widetilde O_i$ of ambient
roots labels a single simple root of the fixed group. Since
$\sigma=1$ on this group, all its $\sigma$-orbits have size
$o_i=1$, even when the symmetrizing integers of its Cartan
matrix are unequal.

For example, let $\widetilde G$ have type $D_4$. The automorphism
$\rho=(1\ 3\ 4)$ permutes the three outer vertices and fixes the
central vertex $2$. In the twisted construction we take
$\sigma=\rho$ and $J=(1,2)$. Each $A_j$ has the form
$z_1(t)z_2(t')$, with parameters that may vary with $j$.
Composing three consecutive steps gives the product
\[
 A_{j+2}\,\sigma(A_{j+1})\,\sigma^2(A_j).
\]
Its three factors have label lists $J=(1,2)$, $\sigma J=(3,2)$
and $\sigma^2J=(4,2)$, respectively. The central label occurs
in every list and each outer label occurs in exactly one.
In the fixed group of type $G_2$, the
two orbits label the two simple roots. Both roots occur at every
step because $\sigma=1$ on this group.

We return to the ambient group $G=\widetilde G$ with
$\sigma=\rho\ne1$. To determine how many successive lists of
simple roots give a reduced expression for $w_0$, we recall the
following result.

\begin{citedresult}\textup{\cite[Theorem~2.2(1)]{FO}}
\label{input:twisted-coxeter-power}
Let $\sigma$ be a nontrivial automorphism in Table~\ref{tab:root-data},
$d$ its order and $h^\vee$ the dual Coxeter number of the root
system of the orbit sums. Choose one simple reflection from each
$\sigma$-orbit and let $c$ be their product in any order. For
$m=dh^\vee/2$ we have
\begin{equation}\label{eq:fr-root-block}
 (c\sigma)^m=w_0\sigma^m=-1,\qquad
 c\,\sigma(c)\cdots\sigma^{m-1}(c)=w_0.
\end{equation}
The first identity holds on the real span of the roots of $G$.
The concatenation of the words in the second product is a reduced
expression for $w_0$.
\end{citedresult}

\begin{lemma}\label{lem:fr-root-block}
For any ordered list $J$ of one representative per orbit and the
corresponding $m$ in Table~\ref{tab:root-data}, the $m$ consecutive lists
\[
 \sigma^kJ,\ \sigma^{k+1}J,\ \ldots,\ \sigma^{k+m-1}J
\]
give a reduced expression for $w_0$ for every $k\in\mathbb Z$.
In particular, $N=|\Phi_+|=m\ell$, where $\ell$ is the length of $J$.
\end{lemma}
\begin{proof}
In the order of Table~\ref{tab:root-data}, the dual Coxeter numbers
are $2n-1,n+1,9,4$ and the orders of the automorphisms are $2,2,2,3$.
Thus $dh^\vee/2$ gives the four entries $2n-1,n+1,9,6$ in the
last column. Proposition~\ref{input:twisted-coxeter-power} gives
the reduced expression for $k=0$. Applying $\sigma^k$ preserves
length and fixes $w_0$.
\end{proof}

In the $D_4$ example the six lists give two copies of
$(1,2,3,2,4,2)$. In each twisted case, $m$ will bound the number
of preceding steps needed to recover the Steinberg parameters at
a given step.

From now on $G$ denotes the group in which the universal
$q$-Wronskian takes values. Unless otherwise specified, we allow
either $\sigma=1$ in any finite simple type or a nontrivial
$\sigma$ as in Table~\ref{tab:root-data}. We write $a\in\widehat I$
for an arbitrary simple-root label of $G$ and $i\in J$ for the
chosen representative of its orbit.

\subsection{Highest weights and generalized minors}

In this subsection we define generalized minors and explain how
their signs depend on the choice of Weyl group representatives.
We then check the signs in the fundamental minor identity and
characterize the open Gauss cell by the nonvanishing of the
principal minors.

For a dominant weight $\lambda\in P(G)_+=\sum_a\mathbb N\omega_a$,
the irreducible representation $V(\lambda)$ has a fixed
highest-weight vector $v_\lambda$. The coefficient covector
$\phi_\lambda$ takes value one on $v_\lambda$ and vanishes on the
other weight spaces.
For a reduced expression $w=s_{a_1}\cdots s_{a_s}$ we use a second
lift $\widehat w=\dot s_{a_1}^{-1}\cdots\dot s_{a_s}^{-1}$, obtained
by inverting the individual factors in their original order. The
braid relations make this lift independent of the reduced expression.
For $u,v\in W(G)$ the extremal weights $u\lambda$ and $v\lambda$
determine the generalized minor
\begin{equation}\label{eq:highest-minors}
 \Delta_{u\lambda,v\lambda}(F)
 =\phi_\lambda(\widehat u^{-1}F\widehat v\,v_\lambda),\qquad F\in G.
\end{equation}
For $u=v=1$ this is the \textbf{principal minor}
$\Delta_{\lambda,\lambda}$. In particular,
$\Delta_{\omega_a,\omega_a}$ is the principal fundamental
minor of weight $\omega_a$.
The stabilizer of $\lambda$ is generated by the simple reflections
$s_a$ with $\langle\lambda,\alpha_a^\vee\rangle=0$. Their lifts fix
both $v_\lambda$ and $\phi_\lambda$. Factoring $u$ and $v$ through
the minimal representatives of their stabilizer cosets therefore shows
that the minor depends only on the two weights.

The elementary factors $z_a(t)=x_a(t)\dot s_a$ of the Steinberg
section use the representatives $\dot s_a$, whereas
\eqref{eq:highest-minors} uses $\widehat s_a=\dot s_a^{-1}$.
For example, on the highest-weight vector of $V(\omega_a)$ we have
\[
 \dot s_a v_{\omega_a}=f_av_{\omega_a},\qquad
 \widehat s_a v_{\omega_a}=-f_av_{\omega_a}.
\]
To avoid extra signs in calculations with Steinberg products, we
also define generalized minors using the representatives $\dot w$.
We indicate this choice by a dot on $\Delta$ and write
\begin{equation}\label{eq:section-minors}
 \dot{\Delta}_{u\lambda,v\lambda}(F)
 =\phi_\lambda(\dot u^{-1}F\dot v\,v_\lambda),\qquad F\in G.
\end{equation}
Since $\dot s_a^2=\alpha_a^\vee(-1)$, the representatives $\dot w$
and $\widehat w$ differ by a product of coroots evaluated at $-1$.
Thus for each dominant weight $\lambda$ there are signs
$\varepsilon_\lambda(w)$ such that
\[
 \dot w v_\lambda=\varepsilon_\lambda(w)\widehat w\,v_\lambda.
\]
Replacing $\widehat v$ by $\dot v$ multiplies the column vector
in \eqref{eq:highest-minors} by $\varepsilon_\lambda(v)$.
Replacing $\widehat u$ by $\dot u$ multiplies the row covector
by $\varepsilon_\lambda(u)^{-1}$. Hence
\begin{equation}\label{eq:minor-sign-dictionary}
 \dot{\Delta}_{u\lambda,v\lambda}
 =\varepsilon_\lambda(u)^{-1}\varepsilon_\lambda(v)
 \Delta_{u\lambda,v\lambda}.
\end{equation}
On the diagonal the signs cancel. In particular, the two conventions
give the same principal minors.

Conjugation by a single torus element also relates the two choices
of representatives. We choose \(h\in H\) with
\(\alpha_a(h)=-1\) for all \(a\). Such an element exists because
the simple roots span a finite-index sublattice
of \(X^*(H)\) and characters on that sublattice extend to
\(X^*(H)\) over \(\C^\times\). On each simple root subgroup,
conjugation by \(h\) sends \(x_a(t)\) to \(x_a(-t)\) and
\(\dot s_a\) to \(\dot s_a^{-1}\). Thus \(h\dot w h^{-1}=\widehat w\).
In the minor, the \(h\) on the covector and the \(h^{-1}\) on
the vector cancel by the highest-weight normalization, giving
\begin{equation}\label{eq:conjugation-of-minor-lifts}
 \Delta_{u\lambda,v\lambda}(hFh^{-1})
    =\dot{\Delta}_{u\lambda,v\lambda}(F).
\end{equation}
The convention using \(\dot s_a\) is that of \cite[\S1.4]{FZ}.
The following identity expresses a $2\times2$ determinant of
generalized minors in one fundamental representation as a product of
principal minors in the neighboring fundamental representations.

\begin{citedresult}\textup{\cite[Theorem~1.17]{FZ}} 
\label{input:fundamental-minor-identity}
For \(i\in\widehat I\), the minors of \eqref{eq:highest-minors} satisfy
\[
 \Delta_{\omega_i,\omega_i}\Delta_{s_i\omega_i,s_i\omega_i}
 -\Delta_{s_i\omega_i,\omega_i}\Delta_{\omega_i,s_i\omega_i}
 =\prod_{j\in\widehat I\setminus\{i\}}\Delta_{\omega_j,\omega_j}^{-\widehat A_{ji}}
 \qquad\text{on }G.
\]
\end{citedresult}

In the lift convention of \cite{FZ}, this is the specialization
with both Weyl-group elements equal to the identity.
By \eqref{eq:minor-sign-dictionary}, changing the lift leaves
both diagonal minors unchanged and gives inverse sign factors to
the two off-diagonal minors. Their product is therefore unchanged.
The principal minors also detect whether a group element admits
a Gauss decomposition.

\begin{proposition}\label{prop:principal-gauss}
Multiplication identifies \(N_-\times H\times N_+\) with the open
locus of \(G\) on which all the principal fundamental minors are
nonzero. Over a commutative complex algebra, a point admits this
factorization precisely when these minors are units.
\end{proposition}
\begin{proof}
By the Bruhat decomposition and the description of the open
cell \cite[Theorems~21.73 and~21.84]{MilneAG}, multiplication
identifies \(N_-\times H\times N_+\) with the open cell \(B_-B_+\).
We recall how the principal minors distinguish this cell
\cite[Corollary~2.5]{FZ}. On \(B_-\dot w B_+\), the principal minor of weight
\(\omega_i\) is a nonzero torus factor times its value at \(\dot w\).
Indeed, \(B_+\) acts by a character on the highest-weight line, and
\(B_-\) acts by a character on the line of the coefficient covector.
Since \(\dot w v_{\omega_i}\) has weight \(w\omega_i\), the minor
is nonzero precisely when \(w\omega_i=\omega_i\). Only \(w=1\)
fixes every fundamental weight.

Thus the common nonvanishing locus and the Gauss cell \(N_-HN_+\)
have the same complex points. As open subschemes of a complex
variety they coincide. A point over a commutative complex algebra
factors through this open subscheme precisely when the value
of each defining minor is a unit.
\end{proof}

\subsection{The lattice equation and the full and decorated coordinate rings}\label{subsec:wr-rings}

In this subsection we define the lattice equation for a universal
$q$-Wronskian and solve it in both directions from an arbitrary
initial value $W_0$. We then determine the full coordinate ring
and its subring of functions unchanged by $W_0\mapsto h^{-1}W_0$
for $h\in N_-$ with all Steinberg parameters fixed.

For the ordered list $J$ the Steinberg section is
\begin{equation}\label{eq:section}
 \Sigma_c=\{z_{i_1}(t_1)\cdots z_{i_\ell}(t_\ell):
                  (t_1,\ldots,t_\ell)\in\mathbb A^\ell\}.
\end{equation}
More generally, let $w=s_{a_1}\cdots s_{a_s}$ be a reduced
expression. Moving the pinned lifts to the right in
$z_{a_1}(t_1)\cdots z_{a_s}(t_s)$ gives coordinates on
$U_w\dot w$, where $U_w=N_+\cap\dot wN_-\dot w^{-1}$.
The roots $s_{a_1}\cdots s_{a_{p-1}}\alpha_{a_p}$, $1\le p\le s$,
are precisely the positive roots that $w^{-1}$ sends to negative roots.
Multiplication of their one-parameter subgroups in this order gives
affine coordinates on $U_w$. Separating these roots from the positive
roots that $w^{-1}$ sends to positive roots gives a further isomorphism
\[
 (U_w\dot w)\times N_+\longrightarrow N_+\dot wN_+,\quad
 (b,n)\longmapsto bn.
\]
Indeed, for $b\in U_w\dot w$ we have $\dot w^{-1}b\in N_-$.
The Gauss factors of $\dot w^{-1}bn$ are therefore $\dot w^{-1}b$,
$1$ and $n$. They recover $b$ and $n$ regularly by
Proposition~\ref{prop:principal-gauss}. This gives root-subgroup
coordinates on $N_+\dot wN_+$ \cite{Steinberg,FZ}.

For $w=c$ the factorization above shows that every element of
$N_+\dot cN_+$ can be written uniquely as $bn$ with $b\in\Sigma_c$
and $n\in N_+$. Thus $\Sigma_c$ meets each orbit of right
multiplication by $N_+$ in exactly one point. At each lattice
step we take $A_j$ in $\Sigma_c$.

The lattice construction requires no numerical choice of $q$.
If one step corresponds to the spectral shift
$u\mapsto\eta u$ with $\eta\in\mathbb C^\times$, then
$d=\operatorname{ord}(\sigma)$ steps restore all the simple-root
labels and send $u$ to $qu$, where $q=\eta^d$.

We fix the \textbf{Cartan twist} $Z\in H(\mathbb C)$ independently
of $\sigma$. We compare the group-valued difference equation
$S_{j+1}=A_j\sigma(S_j)$ with the equation obtained by replacing
every $A_j$ by $Z$. The solution of the constant equation with
initial value $1$ is the sequence $(R_j)$ in $H$ given by
\begin{equation}\label{eq:Cartan-cocycle}
 R_0=1,\qquad R_{j+1}=Z\sigma(R_j)\quad(j\in\mathbb Z).
\end{equation}
\begin{definition}[Universal $q$-Wronskian]\label{def:frame}
Over a commutative complex algebra $\mathbf{k}$, a
\textbf{universal $q$-Wronskian in Steinberg form} is a sequence
of group elements $W_j\in G(\mathbf{k})$ such that
\begin{equation}\label{eq:highest-frame}
 A_j=W_{j+1}^{-1}Z\sigma(W_j)
=\prod_{i\in J}^{\longrightarrow}z_i(\vartheta_{i,j})
 \in\Sigma_c(\mathbf{k})\qquad(j\in\mathbb Z).
\end{equation}
The arrow indicates the order in $J$. The
\textbf{Steinberg parameters}, also called \textbf{section parameters},
are the coordinates $\vartheta_{i,j}$ of $A_j$ on $\Sigma_c$.
We denote the functor of these sequences by
$\Wr_\sigma^{\mathrm{full}}(Z)$. For $a\in\widehat I$, the
principal fundamental minors in the forward convention are
\begin{equation}\label{eq:highest-Q}
 Q^+_{a,j}=\Delta_{\omega_a,\omega_a}(W_j).
\end{equation}
\end{definition}

Varying $W_0$ and the Steinberg parameters independently gives the
space of universal $q$-Wronskians. A sequence over $\mathbf{k}$ is
a point of this space and may satisfy additional relations.
(In the terminology of \cite[Definition~9.1]{Miura}, such a point
is a \emph{discrete universal Wronskian} even when the initial
value and parameters are prescribed.)

The elements $W_j$ relate the two group-valued equations.
The sequence $S_j=W_j^{-1}R_j$ solves the equation with
coefficients $A_j$. Indeed, \eqref{eq:Cartan-cocycle} and
\eqref{eq:highest-frame} give
\[
 S_{j+1}=W_{j+1}^{-1}Z\sigma(R_j)
         =A_j\sigma(S_j),\qquad S_0=W_0^{-1}.
\]
We read $(S_j)$ in reverse order so that the new step indices
increase from left to right in a product of successive Steinberg
factors. The site $j$ has index $-j$. The step joining $j$ to
$j+1$ now runs from $-j-1$ to $-j$, so its index is $-j-1$.
For instance, $W_0$ remains at site zero, but the step with
coefficient $A_0$ has index $-1$. We therefore write
\[
 \theta_{i,k}=\vartheta_{i,-k-1},\qquad
 \vartheta_{i,j}=\theta_{i,-j-1}.
\]
Once the Steinberg parameters are fixed, $W_0$ determines every
$W_j$. The following proposition describes the effect of changing
$W_0$ to $h^{-1}W_0$ while keeping the parameters fixed.

\begin{proposition}\label{prop:frame-ring}
The map $W\mapsto(W_0,(A_j)_{j\in\mathbb Z})$ identifies
$\Wr_\sigma^{\mathrm{full}}(Z)$ with $G\times\Sigma_c^{\mathbb Z}$.
Its regular functions involve only finitely many coordinates, and
its \textbf{full coordinate ring} is
\begin{equation}\label{eq:ring}
 \R_\sigma=\mathbb C[G]\otimes
    \mathbb C[\theta_{i,k}:i\in J,\ k\in\mathbb Z].
\end{equation}
Changing the initial group value defines a right action of $G$, the
\textbf{horizontal action}, by
\begin{equation}\label{eq:highest-horizontal}
 (\mathcal H_h W)_j=R_j\sigma^j(h)^{-1}R_j^{-1}W_j .
\end{equation}
The \textbf{decorated coordinate ring} is the algebra $\InvRing_\sigma=\R_\sigma^{N_-}$
of functions fixed by the horizontal action of the maximal unipotent
subgroup $N_-$. With invariance under left multiplication on $G$
indicated by a left superscript, we have
\begin{equation}\label{eq:invariant-rings}
 \InvRing_\sigma={}^{N_-}\mathbb C[G]\otimes\mathbb C[\theta_{i,k}],\qquad
 \R_\sigma^G=\mathbb C[\theta_{i,k}].
\end{equation}
\end{proposition}
\begin{proof}
The two identities
\[
 W_{j+1}=Z\sigma(W_j)A_j^{-1},\qquad
 W_j=\sigma^{-1}(Z^{-1}W_{j+1}A_j)
\]
reconstruct a unique sequence from \(W_0\) and the independently
chosen \(A_j\in\Sigma_c\). To recover \(W_j\) we use only the
coefficients on the finite interval between \(0\) and \(j\).
All operations are regular and commute with changes of the
base algebra, so the reconstruction gives the inverse
isomorphism of functors. The section coordinates of
\eqref{eq:section} then give \eqref{eq:ring}.

The horizontal action of \(h\in G\) on \(W_j\) uses the factor
\(D_j=R_j\sigma^j(h)^{-1}R_j^{-1}\). Its recurrence follows from
\eqref{eq:Cartan-cocycle} and reads \(D_{j+1}=Z\sigma(D_j)Z^{-1}\).
Consequently
\[
 (D_{j+1}W_{j+1})^{-1}Z\sigma(D_jW_j)
     =W_{j+1}^{-1}Z\sigma(W_j)=A_j.
\]
In the product coordinates the change thus fixes every section
parameter and sends \(W_0\) to \(h^{-1}W_0\). This verifies the
right action law. Since the parameters are independent, invariance
of a polynomial in them amounts to invariance of each coefficient
in \(\mathbb C[G]\). Taking \(N_-\)-invariants gives the first
identity in \eqref{eq:invariant-rings}. For the full group, left
translation is transitive on \(G\), so each coefficient is constant.
\end{proof}

We call $\Spec\InvRing_\sigma$ the \textbf{decorated space}.
The contribution of the initial value $W_0$ to its coordinate ring
is the ring of regular functions on the basic affine space
$N_-\backslash G$. The spectrum of this latter ring is the affine
closure of the homogeneous space.

Why do the principal minors belong to the decorated ring?
The coefficient covector $\phi_\lambda$ is fixed by $N_-$, and the highest-weight vector
$v_\lambda$ is fixed by $N_+$. Hence
\begin{equation}\label{eq:row-column-invariance}
 \Delta_{\omega_a,v\omega_a}(n_-F)=\Delta_{\omega_a,v\omega_a}(F),
 \qquad
 \Delta_{u\omega_a,\omega_a}(Fn_+)=\Delta_{u\omega_a,\omega_a}(F).
\end{equation}
For $n\in N_-$, the element $R_j\sigma^j(n)^{-1}R_j^{-1}$ in
\eqref{eq:highest-horizontal} belongs to $N_-$, since $\sigma$
preserves $N_-$ and $H$ normalizes it. By
\eqref{eq:row-column-invariance}, changing $W_0$ to $n^{-1}W_0$
with the Steinberg parameters fixed therefore preserves every
$Q^+_{a,j}$.

Thus the principal minors can determine $W_0$ at most up to left
multiplication by $N_-$. When all these minors are units, do they
recover both the coset $N_-W_0$ and every Steinberg parameter?

In rank one, left multiplication by $N_-$ preserves the first row,
and right multiplication by $N_+$ preserves the first column. For
\(F=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in SL_2\),
the coset $N_-F$ is determined by its nonzero first row
$(a,b)$, and $FN_+$ by its nonzero first column $(a,c)$. In this case
$N_-\backslash G\simeq\mathbb A^2\setminus\{0\}$ and the left
invariant ring is $\mathbb C[a,b]$.

The algebraic Peter--Weyl decomposition gives
\begin{equation}\label{eq:basic-affine}
 \C[N_-\backslash G]:={}^{N_-}\mathbb C[G]=\bigoplus_{\lambda\in P(G)_+}F_\lambda,
 \qquad F_\lambda=\mathbb C\phi_\lambda\otimes V(\lambda).
\end{equation}
The tensor $\phi_\lambda\otimes v$ represents
$F\mapsto\phi_\lambda(Fv)$. As $v$ varies in $V(\lambda)$,
these coefficients form the \textbf{highest row} of $V(\lambda)$.
Each coefficient has weight $-\lambda$ under evaluation at
$h^{-1}F$, $h\in H$. The right weight of a coefficient
is its weight under \(F\mapsto Fh\). Thus \(F_\lambda[\mu]\) denotes
the subspace of coefficients with \(v\) of weight \(\mu\), and in
particular \(F_\lambda[0]\) is the zero-weight coefficient space.
We call $\lambda$ the \textbf{dominant degree} of $F_\lambda$ and
give every section parameter degree zero. Multiplication of the
summands of dominant degrees $\lambda$ and $\mu$ is the Cartan
product, the projection of $V(\lambda)\otimes V(\mu)$ onto
$V(\lambda+\mu)$.
Since the Cartan product is surjective, the fundamental spaces
$F_a=F_{\omega_a}$ for $a\in\widehat I$ generate $\C[N_-\backslash G]$ \cite[\S2]{GLSFlags}.
The horizontal weight of a homogeneous element of dominant degree
$\lambda$ is therefore $-\lambda$.

\Needspace{10\baselineskip}
To study the complement of the Gauss cell we need to know how the
principal minors factor in the full coordinate ring.

\begin{citedresult}[Factorization and fundamental minors]
\label{input:prime-fundamental-minors}
For a simply connected complex semisimple group \(G\), the
coordinate ring \(\mathbb C[G]\) is a unique factorization domain
with units \(\mathbb C^\times\). Each generalized minor between
extremal lines of a fundamental representation is prime in this ring.
\end{citedresult}

The generalized minors are irreducible by \cite[\S2.3]{BFZ}.
Since \(\mathbb C[G]\) is a unique factorization domain, they
are prime. The proofs of Corollary~4.8 and Theorem~5.20 in
\cite{FL} recall the assertions about factorization and units,
respectively.

These properties persist in the full coordinate ring. Each element
belongs to a polynomial ring over \(\mathbb C[G]\) in finitely many
Steinberg parameters. A prime in this ring remains prime when we
adjoin the remaining parameters, since the quotient is a polynomial
ring over a domain.

\subsection{Reversing the lattice index and normalizing the principal minors}\label{subsec:inverse-group-coordinates}

In this subsection we express the lattice equation and the
horizontal action in the coordinates $g_k=S_{-k}$. We then
compute the normalized principal minors and describe a second
torus action when $\sigma=1$.

The coordinate $g_k$ belongs to the site $j=-k$. The step
joining $g_k$ and $g_{k+1}$ has forward index $j=-k-1$.
At this index the equation $S_{j+1}=A_j\sigma(S_j)$ reads
$g_k=A_{-k-1}\sigma(g_{k+1})$. Writing $a_k=A_{-k-1}$, we
obtain for two consecutive steps
\[
 g_k=a_k\sigma(a_{k+1})\sigma^2(g_{k+2}).
\]
We continue to write $\mathcal H_h$ for the horizontal action
of $h\in G$ defined in \eqref{eq:highest-horizontal}.

\begin{proposition}\label{prop:highest-dictionary}
For fixed $Z$, the mutually inverse regular maps
\begin{equation}\label{eq:frame-dictionary}
 g_k=W_{-k}^{-1}R_{-k},\qquad W_j=R_jg_{-j}^{-1}
\end{equation}
identify the space of universal $q$-Wronskians in
Definition~\ref{def:frame} with the space of sequences
$g_k\in G(\mathbf{k})$ such that
$g_k\sigma(g_{k+1})^{-1}\in\Sigma_c(\mathbf{k})$ for every $k$.
The corresponding Steinberg products satisfy
\begin{equation}\label{eq:frame-recurrence}
 a_k=g_k\sigma(g_{k+1})^{-1}
    =A_{-k-1}=\prod_{i\in J}^{\longrightarrow}z_i(\theta_{i,k}).
\end{equation}
In these coordinates the horizontal action and the normalized
principal minors are
\begin{align}
 (\mathcal H_h g)_k&=g_k\sigma^{-k}(h),\label{eq:horizontal-action}\\
 Q_{a,k}&=\omega_a(R_{-k})^{-1}Q^+_{a,-k}=q_a(g_k),
 &q_a(F)&=\Delta_{\omega_a,\omega_a}(F^{-1}).\label{eq:highest-Q-dictionary}
\end{align}
The invariant rings are identified by
\begin{equation}\label{eq:invariant-dictionary}
 {}^{N_-}\mathbb C[G_{W_0}]\otimes\mathbb C[\theta]
 \simeq \mathbb C[G_{g_0}]^{N_-}\otimes\mathbb C[\theta],
\end{equation}
where the subscripts name the group coordinate and $\mathbb C[\theta]$
denotes the polynomial ring in \eqref{eq:ring}.
\end{proposition}
\begin{proof}
The expressions in \eqref{eq:frame-dictionary} are regular and
inverse to one another by group inversion. Substitution gives
\[
 g_k\sigma(g_{k+1})^{-1}
 =W_{-k}^{-1}\bigl(R_{-k}\sigma(R_{-k-1})^{-1}\bigr)
       \sigma(W_{-k-1})
 =W_{-k}^{-1}Z\sigma(W_{-k-1}),
\]
which is \(A_{-k-1}\). Changing \(W_0\) to \(h^{-1}W_0\)
changes \(S_0\) to \(S_0h\). Since the \(A_j\) are fixed,
\(S_{j+1}=A_j\sigma(S_j)\) gives \(S_j\sigma^j(h)\) as the new
solution at every site. At \(j=-k\) this gives
\eqref{eq:horizontal-action}.
Since \(\phi_{\omega_a}\circ R_{-k}^{-1}
=\omega_a(R_{-k})^{-1}\phi_{\omega_a}\) on \(V(\omega_a)\),
the identity \(g_k^{-1}=R_{-k}^{-1}W_{-k}\) gives
\eqref{eq:highest-Q-dictionary}.
At \(g_0=W_0^{-1}\), left multiplication of \(W_0\) by \(h^{-1}\)
becomes right multiplication of \(g_0\) by \(h\). Taking \(N_-\)-invariants
gives \eqref{eq:invariant-dictionary}.
\end{proof}

\Needspace{16\baselineskip}
Table~\ref{tab:coordinate-dictionary} records both conventions for
the group elements, the Steinberg parameters and the minors.
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}p{.70\linewidth}@{}}
\toprule
Notation & Definition and role\\
\midrule
$W_j$ & The group value of the universal $q$-Wronskian at forward index $j$.\\[3pt]
$R_j$ & The accumulated Cartan factor, with $R_0=1$ and $R_{j+1}=Z\sigma(R_j)$.\\[3pt]
$g_k=W_{-k}^{-1}R_{-k}$ & The inverse group coordinate at reversed index $k$.\\[3pt]
$A_j$ and $a_k$ & The same Steinberg product in the two conventions, $a_k=A_{-k-1}$.\\[3pt]
$\vartheta_{i,j}$ and $\theta_{i,k}$ & The same section parameter, with $\vartheta_{i,j}=\theta_{i,-j-1}$.\\[3pt]
$Q^+_{a,j}$ & The principal generalized minor of $W_j$.\\[3pt]
$Q_{a,k}$ & The normalized principal minor $\omega_a(R_{-k})^{-1}Q^+_{a,-k}=q_a(g_k)$.\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:coordinate-dictionary}
\par\smallskip Table~\thetable. Forward and inverse coordinates.
\end{center}
The normalization removes the prescribed Cartan factor from the
principal minors. At the initial index \(R_0=1\), so the only
change in the group coordinate is inversion. This accounts for
the switch from left to right invariants in
\eqref{eq:invariant-dictionary}.

To follow a principal minor through a product of elementary factors,
it is convenient to work in the dual representation. For \(F,K\in G\)
the definition of \(q_a\) gives
\begin{equation}\label{eq:signed-highest-dictionary}
 q_a(FK)=\Delta_{\omega_a,\omega_a}(K^{-1}F^{-1}).
\end{equation}
In the dual representation \(V(\omega_a)^\vee\), the covector
\(v_a^-=\phi_{\omega_a}\) is a lowest vector of weight
\(-\omega_a\), and evaluation on \(v_{\omega_a}\) is its
coefficient covector \(\phi_a^-\).
The dual action gives $q_a(F)=\phi_a^-(Fv_a^-)$ and hence
\[
 q_a(FK)=\phi_a^-\bigl(F(Kv_a^-)\bigr).
\]
Thus right multiplication by $K$ replaces $v_a^-$ by $Kv_a^-$.
The functions $f_\phi(g)=\phi(gv_a^-)$, with
$\phi\in (V(\omega_a)^\vee)^*$, form exactly the space $F_a$ at $W_0=g^{-1}$.

When $\sigma=1$ we have $R_j=Z^j$, and the equation for the inverse
group coordinates $g_k$ becomes
\begin{equation}\label{eq:ordinary-band}
 g_k=W_{-k}^{-1}Z^{-k},\qquad
 g_kg_{k+1}^{-1}=\prod_{i\in J}^{\longrightarrow}z_i(\theta_{i,k}).
\end{equation}
With $S=\mathbb C[\theta_{i,k}:i\in I,\ k\in\mathbb Z]$, we denote the
full and decorated coordinate rings in this case by $\mathcal R_G$ and
$\InvRing_G$. Equations
\eqref{eq:ring} and \eqref{eq:basic-affine} give
\begin{equation}\label{eq:ordinary-rings}
 \mathcal R_G=\mathbb C[G]\otimes S,\qquad
 \InvRing_G=\C[N_-\backslash G]\otimes S=\bigoplus_{\lambda\in P(G)_+}F_\lambda\otimes S .
\end{equation}
The first tensor factor in $\InvRing_G$ records the coset
$N_-W_0$. Its degree-zero summand consists of constants, so the
degree-zero subalgebra of $\InvRing_G$ is $S$.

Any $g_k$ may serve as the
initial group element because \eqref{eq:ordinary-band} expresses
a change of initial index in either direction by a finite product
of regular factors. Horizontal right multiplication acts in the
same way at each index.

There is also a commuting action of $H$, which we call the
\textbf{left torus action}. For $h\in H$ it sends
$g_k$ to $c^{-k}(h)g_k$, where the Weyl group acts on $H$ by
$w(h)=\dot w h\dot w^{-1}$. At $g_0$ the horizontal action
is right multiplication by $h$ and the second action is left
multiplication by $h$. At $W_0=g_0^{-1}$ the two actions give
$h^{-1}W_0$ and $W_0h^{-1}$, respectively. Thus a coefficient
in $F_\lambda[\mu]$ has horizontal weight $-\lambda$ and weight
$-\mu$ under the left torus action.

To compute the action on the Steinberg parameters, we use the identity
\[
 Tz_i(t)=z_i(\alpha_i(T)t)s_i(T)\qquad(T\in H).
\]
Moving $T=c^{-k}(h)$ through the ordered factors of
$g_kg_{k+1}^{-1}$ leaves $c^{-1}(T)=c^{-(k+1)}(h)$ on the right
and multiplies the parameter of the $p$th factor by
$(s_{i_1}\cdots s_{i_{p-1}}\alpha_{i_p})(T)$.
In particular each section parameter is a weight vector for this
second torus.

\Needspace{9\baselineskip}
\subsection{Difference connections and opers}\label{subsec:oper-reductions}

In this subsection we define difference connections, opers and
Miura structures. We explain the normalization involved in passing
from an oper to the lattice equation \eqref{eq:highest-frame}.
We then recall how central connection matrices of differential
equations give rise to this equation with an additional Cartan factor.

A \textbf{difference algebra} here is a commutative complex algebra $\mathbf{k}$ with a
complex-algebra automorphism $\tau$. A typical example is the field of rational
functions in $u$, with $\tau f(u)=f(\eta u)$ for
$\eta\in\mathbb C^\times$. We use $\sigma$ for the action of the
pinned group automorphism on $G(\mathbf{k})$, and $\tau$ for the action on
coefficients. The two actions commute. In a trivialization, a
$(G,\tau,\sigma)$-connection is given by an element
$A\in G(\mathbf{k})$. A change of trivialization by $n\in G(\mathbf{k})$
replaces $A$ by $\tau(n)^{-1}A\sigma(n)$.

A Borel reduction is a choice of a flag in $G/B_+$ or $G/B_-$ in
each fiber, locally represented by a group element modulo that
Borel subgroup. Both $\tau$ and $\sigma$ act on flags by acting
on a representative, since they preserve $B_+$ and $B_-$.

For a $B_+$-reduction $F_+=gB_+$ we compare the flag $\tau(F_+)$
at the next site with the image $A\sigma(F_+)$ of the current
flag. We call $F_+$ an \textbf{oper reduction} if these two flags
have relative position $c$, that is, if
\[
 \tau(g)^{-1}A\sigma(g)\in B_+\dot c B_+ .
\]
For $SL_2$ over a field this means that the two lines are distinct.
Over a general coefficient algebra the two line subbundles must be
complementary, or equivalently, distinct in every geometric fiber.
A connection together with an oper reduction is an \textbf{oper}.
When $\tau f(u)=f(\eta u)$, it is a $(G,\eta,\sigma)$-oper for
$\sigma\ne1$ and a $(G,q)$-oper with $q=\eta$ for $\sigma=1$.

In a trivialization in which the oper flag is $B_+$, the condition
is $A\in B_+\dot c B_+$. To compare it with \eqref{eq:highest-frame},
we first isolate the torus factor. Since $H$ normalizes $N_+$,
we have $A\in N_+\dot c hN_+$ for some $h\in H(\mathbf k)$.
The factorization following \eqref{eq:section} identifies $h$
with the middle factor in the Gauss decomposition of $\dot c^{-1}A$,
so $h$ is unique. A change of trivialization by $t\in H(\mathbf k)$
replaces $h$ by $\bigl(c^{-1}(\tau(t))\bigr)^{-1}h\sigma(t)$.
To make this factor equal to $1$ we must therefore solve
\[
 \tau(t)=c\bigl(h\sigma(t)\bigr)
 \qquad\text{in }H(\mathbf k).
\]

For example, take $G=SL_2$, $\sigma=1$, $\mathbf k=\mathbb C(u)$
and $\tau f(u)=f(\eta u)$. For $h=\diag(u,u^{-1})$ and
$t=\diag(a,a^{-1})$ this would give $a(u)a(\eta u)=u^{-1}$.
The left-hand side has even order at zero and the right-hand
side has order $-1$, so no rational solution exists.

On a two-sided lattice without a periodicity condition, however,
we can choose the torus element at one site and determine the
others successively in both directions. This distinction will
matter when we consider central connection matrices.

For a connection over $\mathbf k$ we impose the additional condition
$A\in N_+\dot cN_+$. Changes of trivialization in $N_+$ preserve
this condition. Within this cell each $N_+$-gauge orbit has a
unique representative in $\Sigma_c$, as we prove in the next
subsection. We use $A$ for this representative in what follows.

A \textbf{Miura structure} is an additional $B_-$-reduction
$F_-$ preserved by the connection, so $A\sigma(F_-)=\tau(F_-)$.
Transversality to the oper flag $B_+$ means that
$F_-\in N_+B_-/B_-$. On this locus we have $F_-=UB_-$
for a unique $U\in N_+$. In the trivialization adapted to both
flags the connection is represented by
\[
 M=\tau(U)^{-1}A\sigma(U)\in B_-\cap N_+\dot cN_+.
\]
Thus $M$ and $A$ represent the same connection in two different
trivializations. Recovering $A$ from $M$ amounts to finding the
unique $U\in N_+(\mathbf k)$ for which $\tau(U)M\sigma(U)^{-1}$
belongs to $\Sigma_c$.

A separate question is whether a change of trivialization takes
$A$ to the prescribed constant $Z$. Writing $n=\mathscr W^{-1}$,
we seek $\mathscr W\in G(\mathbf{k})$ such that
\begin{equation}\label{eq:difference-frame}
 A=\tau(\mathscr W)^{-1} Z\sigma(\mathscr W)\in\Sigma_c(\mathbf{k}).
\end{equation}
For the spectral shift $u\mapsto\eta u$ we call $\mathscr W$
a universal $(G,\eta,\sigma)$-Wronskian if $\sigma\ne1$, and
a universal $(G,q)$-Wronskian if $\sigma=1$ and $q=\eta$.
Since $Z\in H$ and $\sigma$ preserves $B_-$, the flag
$F_-=\mathscr W^{-1}B_-$ satisfies
$A\sigma(F_-)=\tau(F_-)$ and gives a Miura structure.

This flag is transverse to $B_+$ precisely when
$\mathscr W^{-1}\in N_+B_-$, or equivalently
$\mathscr W\in N_-HN_+$. By Proposition~\ref{prop:principal-gauss},
this holds exactly when all principal fundamental minors of
$\mathscr W$ are units.

Suppose $\mathscr W$ and $A$ are meromorphic on a domain stable
under multiplication by $\eta$ and $\eta^{-1}$. Set
$W_j(u)=\mathscr W(\eta^j u)$ and $A_j(u)=A(\eta^j u)$.
Evaluating \eqref{eq:difference-frame} at $\eta^j u$ gives
\[
 W_{j+1}(u)^{-1}Z\sigma(W_j(u))=A_j(u)\in\Sigma_c .
\]
This is \eqref{eq:highest-frame} over the field of meromorphic
functions. At any $u_0$ where all the evaluations are defined,
it gives a sequence of complex group elements along the orbit
of $u_0$. In Definition~\ref{def:frame} the initial value and
the Steinberg parameters are free. We do not require the lattice
sequence to arise from a single meromorphic function.

For simply laced $G$ and $\sigma=1$, the inverse coordinates
of \eqref{eq:frame-recurrence} satisfy $g_kg_{k+1}^{-1}\in\Sigma_c$.
This is the defining condition of a $(G,c)$-band
\cite[Definition~1.1]{FL}. In simply laced type the generalized
minors of $\mathscr W$ realize the $Q$-functions of the oper--$QQ$
correspondence of \cite{FKSZ}, as established in \cite{KZ}.
The $QQ$-relations express a difference of two products of shifted
minors at one vertex of the Dynkin diagram as a product of minors
at neighboring vertices.

In type $A$ the correspondence extends to infinite rank.
For toroidal $q$-opers, translation along the $A_\infty$ Dynkin
diagram is coupled to a rescaling of the spectral parameter
\cite[Sections~9--10]{KZToroidal}. These opers enter the study of
three-dimensional mirror symmetry for instanton moduli spaces
\cite{KZMirror}.

\paragraph{Central connection matrices.}
A universal $q$-Wronskian gives a lattice sequence along a spectral
orbit. How can a family of differential equations depending on $u$
produce such a sequence?

For the families considered here, the local
expansion at the regular singular point fixes the Frobenius basis
\(Y_{\mathrm{Frobenius}}\). The asymptotics in a sector at the
irregular singular point fix the sectorial basis
\(Y_{\mathrm{sectorial}}\). On their common domain both bases solve
the same differential equation, so the \textbf{central connection
matrix} $C(u)=Y_{\mathrm{Frobenius}}^{-1}Y_{\mathrm{sectorial}}$
is independent of the differential variable. In the representation of highest weight
$\omega_i$, the minors $\Delta_{w\omega_i,\omega_i}(C(u))$ are the
coefficients of $C(u)v_{\omega_i}$ along the extremal lines in
the chosen bases. The coefficient for $w=1$ is the principal minor.

For these families a rotation of the differential variable relates
the solutions at $u$ and $\eta u$. In the Frobenius frame the
map from $u$ to $\eta u$ acts by $g\mapsto Z\sigma(g)$ with $Z\in H$
constant. In the sectorial frame it acts by
$g\mapsto\mathscr M(u)\sigma(g)$. Changing frames before or after
this step gives
\[
 C(\eta u)\mathscr M(u)=Z\sigma(C(u)).
\]
The asymptotics of the sectorial solutions determine the form
of $\mathscr M(u)$, as we recall below.

\begin{proposition}[Central connection matrices in Steinberg form]
\label{prop:central-connection}
Consider one of the following differential families, with the analytic
hypotheses and normalizations of the indicated references.
\begin{enumerate}[label=\textup{(\roman*)}]
\item An ADE family as in \cite[Theorem~6.19\textup{(i)}]{QDE}.
\item An automorphism-twisted family as in
\cite[Proposition~9.6 and Theorem~9.8]{TwistedQDE}.
\item An untwisted family of type $B_n,C_n,F_4$ or $G_2$ as in
\cite[Theorem~13.1]{TwistedQDE}.
\end{enumerate}
Let $C(u)$ be the central connection matrix, $\eta$ the spectral
multiplier for one step and $\sigma$ the corresponding diagram
automorphism, with $\sigma=1$ in the untwisted cases. For the Weyl
group element $c$ determined by the sectorial normalization, there
are a constant $Z\in H$ and a meromorphic lift $s_{\mathrm{as}}(u)$
of $c$ in $N_G(H)$ such that
\begin{equation}\label{eq:central-transport}
 \mathscr M(u)=C(\eta u)^{-1}Z\sigma(C(u))
       \in U_c\,s_{\mathrm{as}}(u),\qquad
 U_c=N_+\cap\dot c N_-\dot c^{-1}.
\end{equation}
\end{proposition}

In cases \textup{(i)} and \textup{(iii)}, one step is a full turn
and $\eta=q$. In case \textup{(ii)}, \eqref{eq:central-transport}
describes the one-step $(\eta,\sigma)$-connection with $Z=Z_0$
in the notation of \cite[(9.13), (9.16)]{TwistedQDE}. The shifted
monodromy for a full turn is the composite of
$d=\operatorname{ord}(\sigma)$ such steps, with spectral multiplier
$q=\eta^d$ and Cartan factor $Z_0\sigma(Z_0)\cdots\sigma^{d-1}(Z_0)$.

From here on we use only \eqref{eq:central-transport}. The same
argument thus applies to any meromorphic $G$-valued function $C(u)$
satisfying this condition on a domain stable under multiplication
by $\eta$ and $\eta^{-1}$.

The lift $s_{\mathrm{as}}(u)$ can depend on $u$, while
\eqref{eq:highest-frame} uses the same pinned lift $\dot c$ at every
step. Since both lifts represent $c$, we can write
\[
 s_{\mathrm{as}}(u)=\dot c\,h_c(u),\qquad
 h_c(u)=\dot c^{-1}s_{\mathrm{as}}(u)\in H.
\]
For example, the lift $h_{\mathrm{as}}(u)\dot c$ in
\cite[(6.40)]{QDE} gives $h_c(u)=c^{-1}(h_{\mathrm{as}}(u))$
when the pinned lifts agree. Since $U_c\dot c=\Sigma_c$, the
sequence $W_j(u)=C(\eta^j u)$ satisfies
\[
 W_{j+1}(u)^{-1}Z\sigma(W_j(u))\in\Sigma_c h_c(\eta^j u)
 \qquad(j\in\mathbb Z).
\]
We may now use a separate torus element at each site. In
Section~\ref{sec:sources} we show how right multiplication by
these elements removes the factors $h_c(\eta^j u)$ and rescales
the Steinberg parameters. Keeping $W_0(u)=C(u)$ fixed allows us
to apply the cluster description of the full coordinate ring
directly to the original connection matrix.

\Needspace{9\baselineskip}
\subsection{Unipotent reduction to Steinberg form on the lattice}\label{subsec:unipotent-normalization}

In this subsection we recover the Steinberg representative $A$
from the lower triangular representative $M$ of a Miura oper.
We first factor the elements of $L_c=B_-\cap N_+\dot cN_+$.
We then solve the normalization problem on the two-sided lattice
and show that only finitely many steps enter the solution at each
site. Finally, we deduce the corresponding result over a difference
algebra.

\Needspace{5\baselineskip}
Over any commutative complex algebra $\mathbf k$, each element
of $L_c(\mathbf k)$ has a unique factorization of the following form.
\[
 L_c(\mathbf k)=
 \left\{\prod_{i\in J}^{\longrightarrow}P_i(t_i)
            \ \middle|\ t_i\in\mathbf k^\times\right\}.
\]

For arbitrary units $t_i$ we use $z_i(t_i)=P_i(t_i)x_i(-t_i^{-1})$ to write
\[
 \prod_{i\in J}^{\longrightarrow}z_i(t_i)
 =\left(\prod_{i\in J}^{\longrightarrow}P_i(t_i)\right)n_+,
 \qquad n_+\in N_+(\mathbf k).
\]
For $i\ne j$ the subgroup $x_i$ commutes with $y_j$, so moving
$x_i$ past $P_j$ only rescales its parameter. This proves the
displayed identity. The product of the $P_i(t_i)$ therefore lies
in $N_+\dot cN_+$ and, since each factor belongs to $B_-$, in $L_c$.

Conversely, write $l\in L_c(\mathbf k)$ uniquely as $l=bn$ with
$b\in\Sigma_c(\mathbf k)$ and $n\in N_+(\mathbf k)$, using the
factorization following \eqref{eq:section}. Write $t_i$ for the
parameter of $z_i$ in $b$. For $i\in J$, every factor to the
right of $z_i(t_i)$ fixes $v_{\omega_i}$. In rank one we have
$z_i(t_i)v_{\omega_i}=t_i v_{\omega_i}+f_iv_{\omega_i}$.
The factors to the left also fix $v_{\omega_i}$, and they change
weights only by combinations of the simple roots other than
$\alpha_i$. Thus the second term gives no highest-weight component.
It follows that the $i$th principal minor of $b$ is $t_i$.
For $a\notin J$ every factor fixes $v_{\omega_a}$ and the
corresponding minor is one.

Right multiplication by $n$ preserves these minors. On $l\in B_-$
the $i$th principal minor is $\omega_i([l]_0)$, where $[l]_0$ is
the image of $l$ under $B_-\to H$. Hence the minors determine
the $t_i$ and each $t_i$ is a unit. The displayed identity now
shows that $l$ and $\prod_{i\in J}^{\longrightarrow}P_i(t_i)$
differ by right multiplication by an element of $N_+$.
They coincide since both belong to $B_-$ and $B_-\cap N_+=1$.

This factorization concerns a single group element. On the lattice
we must use the same change of trivialization on the two steps
meeting at a site. To express $M=\tau(U)^{-1}A\sigma(U)$ in the
reversed order of \eqref{eq:frame-recurrence}, we index $U$ by
the site and $M$ by the step. Thus we set
\[
 u_k=\tau^{-k}(U),\qquad M_k=\tau^{-k-1}(M).
\]
Applying $\tau^{-k-1}$ to the formula for $M$ gives
\[
 u_kM_k\sigma(u_{k+1})^{-1}=\tau^{-k-1}(A)\in\Sigma_c .
\]

More generally, given any two-sided sequence
$M_k\in N_+\dot cN_+$, we seek $u_k\in N_+$ such that
$u_kM_k\sigma(u_{k+1})^{-1}\in\Sigma_c$ for every $k\in\mathbb Z$.
The Steinberg parameters at a given step can depend on several
consecutive terms of the sequence.

For one elementary factor $b\in N_+\dot s_aN_+$ and $p\in N_+$,
we factor the product $pb$ as
\[
 pb=z_a(t)p',\qquad p'\in N_+,
\]
with $t$ and $p'$ uniquely and regularly determined by $p$ and $b$.
The outgoing factor $p'$ becomes the input to the next step.
The key observation is that after a reduced expression for $w_0$
the outgoing factor is independent of the initial $p$.
For $\sigma\ne1$, Lemma~\ref{lem:fr-root-block} supplies such
an expression. For a Coxeter word with $\sigma=1$ we use the
following result.

\begin{citedresult}\textup{\cite[Lemma~2.6.4 and the discussion following it, Lemma~2.6.6(5)]{STW}}
\label{input:ordinary-coxeter-prefix}
Let $c$ be a Coxeter word in an irreducible finite Weyl group
with Coxeter number $h$. By interchanging commuting letters,
one can transform the word $c^h$ into the concatenation of two
reduced expressions for $w_0$. If $c$ is bipartite and $h$ is
even, $c^{h/2}$ is itself a reduced expression for $w_0$.
\end{citedresult}

In fact, $h-1$ copies of $c$ suffice to obtain a reduced expression
for $w_0$ at the beginning of the word. From both words in
Proposition~\ref{input:ordinary-coxeter-prefix} we delete the last
occurrence of each simple reflection. This operation respects
commutations, since identical letters retain their relative order.
It leaves $c^{h-1}$ on one side. On the other, every simple
reflection occurs in the second expression for $w_0$, so the
first remains intact.

For the least such number $L_{\min}$ of copies, we therefore have
\[
 \lceil h/2\rceil\le L_{\min}\le h-1.
\]
Indeed, $c^h$ has twice the length of a reduced expression for $w_0$.
Bipartite words attain the lower bound when $h$ is even.

\Needspace{11\baselineskip}
\begin{lemma}
\label{lem:normalization-reduced-segment}
For a commutative complex algebra \(\mathbf k\) and a reduced
word \(s_{a_1}\cdots s_{a_d}\) for \(w\), let
\(b_j\in(N_+\dot s_{a_j}N_+)(\mathbf k)\). Starting with
\(p\in N_+(\mathbf k)\), the successive elementary factorizations
above give the rightmost unipotent factor \(n\) in
\[
 p b_1\cdots b_d=bn,\qquad
 b\in(U_w\dot w)(\mathbf k),\quad n\in N_+(\mathbf k).
\]
If \(w=w_0\), the factor \(n\) is independent of \(p\).

In any word, two consecutive factors whose labels correspond to
distinct commuting simple reflections can be refactored in the
opposite order. This preserves their product and the outgoing
unipotent factor for every incoming \(p\).
\end{lemma}

\begin{proof}
Applying the elementary factorization successively to
$b_1,\ldots,b_d$ and multiplying the identities gives
\[
 p b_1\cdots b_d=z_{a_1}(t_1)\cdots z_{a_d}(t_d)p'.
\]
Since the word is reduced, the root-subgroup factorization
following \eqref{eq:section} puts the product of the \(z_{a_j}(t_j)\) in
\(U_w\dot w\). Uniqueness of the factors in \((U_w\dot w)N_+\)
therefore identifies \(p'\) with the outgoing factor obtained by
factoring the entire product at once.

For \(w=w_0\) we have \(U_{w_0}=N_+\). Writing
\(b_1\cdots b_d=v\dot w_0v'\) with \(v,v'\in N_+\), we obtain
\[
 p b_1\cdots b_d=(pv)\dot w_0v'.
\]
Thus the outgoing factor is \(v'\) for every \(p\).

For the local assertion, consider consecutive positions $j,j+1$
with distinct labels $a=a_j$ and $a'=a_{j+1}$ such that
$s_as_{a'}=s_{a'}s_a$. Factoring their product gives
\[
 b_j b_{j+1}=z_a(t)z_{a'}(t')n
             =z_{a'}(t')z_a(t)n,\qquad n\in N_+.
\]
The second equality uses commutativity of the two pinned $SL_2$
subgroups. We replace the two inputs by $z_{a'}(t')$ and
$z_a(t)n$. For every incoming $p$, uniqueness of the factorization
of $p b_j b_{j+1}$ for the common Weyl group element $s_as_{a'}$
gives the same outgoing unipotent factor in both orders. Only
the two-letter word needs to be reduced.
\end{proof}

Applying $\sigma^k$ at step $k$ makes the outgoing factor
$\sigma^{k+1}(u_{k+1})$ the incoming factor at the next step.
For $M_k\in(N_+\dot cN_+)(\mathbf k)$ we set
$\widetilde M_k=\sigma^k(M_k)$. The factorization
\[
 p\,\widetilde M_k=b\,\mathcal F_k(p),\qquad
 b\in\sigma^k(\Sigma_c),\qquad \mathcal F_k(p)\in N_+(\mathbf k)
\]
defines a regular map $\mathcal F_k$ from $N_+$ to itself.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:normalization-finite-composite}
For $\sigma=1$, let $c$ be any Coxeter word and take $L=h-1$.
If $c$ is bipartite and $h$ is even, one may also take $L=h/2$.
For a nontrivial $\sigma$ in Table~\ref{tab:root-data}, let $c$ be
any ordered product of one simple reflection per orbit and take
$L=m$ from that table.

For every commutative complex algebra $\mathbf k$ and every
two-sided sequence $M_k\in(N_+\dot cN_+)(\mathbf k)$, the composite
\[
 \mathcal F_{k-1}\circ\cdots\circ\mathcal F_{k-L}:
 N_+(\mathbf k)\longrightarrow N_+(\mathbf k)
\]
is constant for every $k$. Its value depends regularly on
$M_{k-L},\ldots,M_{k-1}$.
\end{lemma}
\begin{proof}
The $\ell$ successive labels in $\sigma^kJ$ form one block.
We factor $\widetilde M_k=bn$ with $b\in\sigma^k(\Sigma_c)$ and
$n\in N_+$. Expanding $b$ in the letters of this block and incorporating $n$
into the last factor expresses $\mathcal F_k$ as the composite
of the $\ell$ elementary maps of
Lemma~\ref{lem:normalization-reduced-segment} in that order.

If $\sigma\ne1$, Lemma~\ref{lem:fr-root-block} shows that any
$L=m$ consecutive blocks give a reduced expression for $w_0$.
For $\sigma=1$, Proposition~\ref{input:ordinary-coxeter-prefix}
and the argument following it show that, for the stated choices
of $L$, we can commute letters in $L$ consecutive blocks until
the word begins with a reduced expression for $w_0$.
Lemma~\ref{lem:normalization-reduced-segment} shows that these
commutations preserve the outgoing factor. In either case the
factor after the $w_0$ prefix is independent of the input, so
the remaining letters act on a fixed element of $N_+$. Evaluating
the composite at $1$ gives its common value by regular operations
on $M_{k-L},\ldots,M_{k-1}$.
\end{proof}

In the untwisted simply laced case, existence and uniqueness of
the Steinberg representative on the lattice were established in
\cite[Theorem~33]{FLIntro} and \cite[Theorem~4.9]{Miura}.
The extension to the other untwisted types is discussed in
\cite[Remark~41]{FLIntro}. For the twisted data of
\cite[Proposition~7.3]{Miura}, the proof by a filtration of the
positive roots also gives polynomial dependence on $m$ consecutive
steps.

Lemma~\ref{lem:normalization-finite-composite} gives a uniform
way to bound the number of steps in both constructions. We now
show that the factors determined by the preceding $L$ steps at
each site fit together to give a unique two-sided sequence.

\begin{theorem}[Finite dependence of the normalizing factors]\label{thm:normalization-input}
Let $\mathbf{k}$ be a commutative complex algebra. If $\sigma=1$,
let $c$ be any Coxeter word for $G$. For a nontrivial $\sigma$
in Table~\ref{tab:root-data}, let $J$ be any ordered list of one
representative per orbit and let $c$ be the corresponding product
of simple reflections.

Every two-sided sequence $M_k\in(N_+\dot c N_+)(\mathbf k)$
admits a unique two-sided sequence $u_k\in N_+(\mathbf k)$
satisfying
\begin{equation}\label{eq:normalization-input}
 u_k M_k\sigma(u_{k+1})^{-1}\in\Sigma_c(\mathbf{k})\qquad(k\in\mathbb Z).
\end{equation}
For $L$ as in Lemma~\ref{lem:normalization-finite-composite},
$u_k$ is a regular function of $M_{k-L},\ldots,M_{k-1}$.
The Steinberg parameters at step $k$ are regular functions of
these elements and $M_k$.

Suppose that $M_j=\prod_{i\in J}^{\longrightarrow}P_i(t_{i,j})$
with $t_{i,j}\in\mathbf{k}^\times$ for every $j$. For every
regular function $f$ on $N_+$, the value $f(u_k)$ is a Laurent
polynomial in the $t_{i,j}$ with $k-L\le j<k$. The Steinberg
parameters at step $k$ are Laurent polynomials in the $t_{i,j}$
with $k-L\le j\le k$. The construction is functorial in
$\mathbf{k}$ and commutes with translation of the lattice index.
\end{theorem}

\begin{proof}
Write $a_k=u_kM_k\sigma(u_{k+1})^{-1}$ for the desired Steinberg
product. With $p_k=\sigma^k(u_k)$ and $\widetilde M_k=\sigma^k(M_k)$,
the condition \eqref{eq:normalization-input} becomes
\[
 p_k\widetilde M_k=\sigma^k(a_k)p_{k+1},\qquad a_k\in\Sigma_c.
\]
Thus \(p_{k+1}=\mathcal F_k(p_k)\). By
Lemma~\ref{lem:normalization-finite-composite}, the last $L$
steps determine \(p_k\) independently of \(p_{k-L}\). We set
\[
 p_k=(\mathcal F_{k-1}\circ\cdots\circ\mathcal F_{k-L})(1).
\]
To check compatibility on overlapping intervals, we compare two
inputs to the constant composite
$\mathcal F_k\circ\cdots\circ\mathcal F_{k-L+1}$. The input
$\mathcal F_{k-L}(1)$ gives $\mathcal F_k(p_k)$, and the input
$1$ gives $p_{k+1}$. These outputs agree. Every solution has
the same \(p_k\), since it evaluates the defining composite at
its own \(p_{k-L}\). Thus $u_k=\sigma^{-k}(p_k)$ is the unique
solution of \eqref{eq:normalization-input}.

The lemma gives regularity in the $L$ preceding inputs.
Computing $a_k$ requires just one additional input, $M_k$.
For $M_k\in L_c$,
substitution of the factors $P_i(t)$ gives Laurent
polynomials in their parameters. Regular factorization commutes with
extension of the base algebra. Uniqueness identifies the
normalization of a translated sequence with the translated
normalization, proving the final assertion.
\end{proof}

The two-sided lattice is essential for uniqueness. On a lattice
beginning at $k_0$ we can choose $u_{k_0}$ freely and determine
each subsequent factor by the same factorization. By
Lemma~\ref{lem:normalization-finite-composite}, all choices give the
same $u_k$ for $k\ge k_0+L$.

\Needspace{10\baselineskip}
For $G=SL_2$ we omit the simple-root subscript in
\eqref{eq:elementary} and write $M_k=P(t_k)$ with $t_k$ a unit
and $u_k=x(\beta_k)$. The lower right entry of
$u_kM_ku_{k+1}^{-1}$ is $t_k^{-1}-\beta_{k+1}$. Its vanishing gives
$\beta_{k+1}=t_k^{-1}$, and hence
\[
 u_kP(t_k)u_{k+1}^{-1}
 =\begin{pmatrix}t_k+t_{k-1}^{-1}&-1\\1&0\end{pmatrix}
 =z(t_k+t_{k-1}^{-1}).
\]
Thus the change of trivialization at site $k$ uses only the preceding
step, while the Steinberg parameter at step $k$ also uses the
current one.

We return to a single connection over a difference algebra.
Under the hypotheses of \cite[Proposition~11.1]{Miura}, the
Steinberg representative exists and is unique even when the
prescribed lift of $c$ varies with the base point. For the fixed
lift $\dot c$ we also record how many translates of the connection
determine the normalizing factor. By uniqueness on the lattice,
shifting the connection shifts the entire sequence of normalizing
factors.

\Needspace{10\baselineskip}
\begin{corollary}[Steinberg representatives over a difference algebra]
\label{cor:normalization-difference}
Let $(\mathbf k,\tau)$ be a difference algebra, with $c$ and $\sigma$
as in Theorem~\ref{thm:normalization-input}. For every
$M\in(N_+\dot cN_+)(\mathbf k)$ there is a unique $U\in N_+(\mathbf k)$
such that
\[
 A=\tau(U)M\sigma(U)^{-1}\in\Sigma_c(\mathbf k).
\]
For $L$ as in Lemma~\ref{lem:normalization-finite-composite}, $U$ is
a regular function of $M,\tau(M),\ldots,\tau^{L-1}(M)$, and $A$
is a regular function of these elements and $\tau^L(M)$.
\end{corollary}
\begin{proof}
We apply Theorem~\ref{thm:normalization-input} to $M_k=\tau^{-k-1}(M)$.
Since $M_{k+1}=\tau^{-1}(M_k)$, translation of the lattice and
application of $\tau^{-1}$ give the same sequence of inputs.
By functoriality and uniqueness, $u_{k+1}=\tau^{-1}(u_k)$.
Thus $u_k=\tau^{-k}(U)$ with $U=u_0$. At $k=-1$ the condition
\eqref{eq:normalization-input} gives $\tau(U)M\sigma(U)^{-1}\in\Sigma_c$.
Conversely, any such $U$ gives a normalizing sequence
$u_k=\tau^{-k}(U)$, so it is unique. The $L$ inputs determining
$u_0$ are $M_{-L},\ldots,M_{-1}$, that is, $\tau^{L-1}(M),\ldots,M$.
Applying $\tau$ to $U$ in the formula for $A$ introduces at most
one further shift.
\end{proof}

\Needspace{13\baselineskip}
\section{Cluster algebras with polynomial coefficients}\label{sec:iva-cluster-conventions}

In this section we introduce cluster mutation through the example of
$SL_2$. We then compare the cluster algebra with the upper cluster
algebra and explain why we keep the boundary minors as polynomial
coefficients on finite intervals. Finally, we study the effect of
mutation on torus weights and the role of diagram automorphisms.

In Section~\ref{sec:frames} we described the full and decorated
coordinate rings in terms of an initial group element and the
Steinberg parameters. We first ask whether the principal minors
generate the field of fractions of the decorated ring. If they do,
which additional functions do we need to generate the ring itself?

For $G=SL_2$ we write $Q_k=Q_{1,k}=q_1(g_k)$ and
$\theta_k=\theta_{1,k}$. The principal minor $Q_k$ is the bottom
right entry of $g_k$. By \eqref{eq:elementary} and
\eqref{eq:ordinary-band},
\[
 g_k=\begin{pmatrix}\theta_k&-1\\1&0\end{pmatrix}g_{k+1}.
\]
The second row of $g_k$ is the first row of $g_{k+1}$, so the
right column of $g_k$ is $(Q_{k-1},Q_k)^t$. Comparing the top
right entries gives
\[
 Q_k\theta_k=Q_{k-1}+Q_{k+1}.
\]

Any $g_k$ can serve as the initial group element. Its second column
varies freely in the punctured plane, independently of the Steinberg
parameters. Right multiplication by $N_-$ fixes this column and adds
a multiple of it to the first. For a fixed nonzero second column,
all first columns giving determinant one form a single orbit.
Thus $SL_2/N_-$ is the punctured plane, whose regular functions
extend across the origin. By \eqref{eq:invariant-dictionary} the
decorated ring is
\[
 \InvRing_{SL_2}=\C[Q_{k-1},Q_k]\otimes\C[\theta_j:j\in\Z].
\]
The scalar equation expresses each $Q_j$ as a polynomial in
these generators. Conversely, where $Q_j\ne0$ we can solve
for $\theta_j$.
On each interval $[m,n]$ with $n\ge m+2$, the change of coordinates
\[
 (Q_m,Q_{m+1},\theta_{m+1},\ldots,\theta_{n-1})
 \ \longleftrightarrow\ (Q_m,Q_{m+1},\ldots,Q_n)
\]
is therefore birational. Hence the $Q_j$ are algebraically
independent and generate the fraction field of the decorated ring.

If $Q_k=0$, the scalar equation reduces to $Q_{k+1}=-Q_{k-1}$.
Varying $\theta_k$ alone with $g_k$ fixed then leaves every
$Q_j$ unchanged, since the other equations do not involve
$\theta_k$. Thus $\theta_k$ cannot be a polynomial in the $Q_j$.

Replacing $Q_k$ by $\theta_k$ gives another system of rational
coordinates. What happens if we next exchange $Q_{k+1}$? The
identity $Q_{k+1}\theta_{k+1}=Q_k+Q_{k+2}$ still holds, but
$Q_k$ is no longer among our coordinates.

\subsection{Seeds, exchange matrices, and mutation}\label{subsec:cluster-mutation}

In this subsection we encode the exchange relations in a matrix. We
then apply the matrix mutation rule to compute two successive
exchanges in the $SL_2$ example.

A \textbf{seed of geometric type} $\Sigma$ consists of vertices,
coordinates, and an exchange matrix. In this section $I$ denotes
the finite or countable set of vertices. It has a distinguished
subset $I_{\mathrm{mutable}}$ of
\emph{mutable} vertices. The remaining vertices,
$I_{\mathrm{frozen}}=I\setminus I_{\mathrm{mutable}}$, are \emph{frozen}.
A mutation replaces the coordinate at one mutable vertex.
The frozen coordinates can occur in an exchange relation but
are never exchanged. The coordinates $(x_i)_{i\in I}$ are algebraically independent over
$\C$. Their rational function field $\C(x_i:i\in I)$ is the ambient
field. Even when $I$ is infinite, each element involves only finitely
many coordinates. To realize such a seed in a given function field,
the proposed coordinates must be algebraically independent and
generate the field.

The extended exchange matrix
$\widetilde B=(b_{ij})_{i\in I,\ j\in I_{\mathrm{mutable}}}$
has integer entries, one row per vertex and one column per mutable
vertex. Both indices of \(b_{ij}\) refer to seed vertices, whereas
those of \(\kappa_{ij}\) in \eqref{eq:quantum-cartan} refer to root
labels. We require the seed to be \emph{locally finite}, that is,
each row and column has only finitely many nonzero entries. The square
submatrix on the mutable vertices is \emph{skew-symmetrizable},
meaning that there are positive integers $d'_i$ such that
$d'_i b_{ij}=-d'_j b_{ji}$ for all mutable $i,j$. In particular
$b_{ii}=0$.

When the mutable submatrix is skew-symmetric, we can record the
matrix by a \textbf{quiver}, a directed graph in which several
arrows may join the same two vertices. For each mutable $j$,
a positive entry
$b_{ij}$ records $b_{ij}$ arrows from $i$ to $j$, and a negative entry
records $-b_{ij}$ arrows from $j$ to $i$. This convention also
determines the arrows incident to a frozen vertex. Arrows between
two frozen vertices play no role. For two mutable vertices $i,j$
of a skew-symmetrizable seed, the absolute values $|b_{ij}|$ and
$|b_{ji}|$ may differ. They give the multiplicities in the
exchange columns at $j$ and $i$, respectively.

We write $[a]_+=\max(a,0)$. At a mutable vertex $k$ the
\textbf{exchange polynomial} $\mathsf E_k$ determines the new
coordinate $x'_k$ by
\begin{equation}\label{eq:iva-mutation}
 x_kx'_k=\mathsf E_k,\qquad
 \mathsf E_k=\prod_{i\in I}x_i^{[b_{ik}]_+}
          +\prod_{i\in I}x_i^{[-b_{ik}]_+}.
\end{equation}
An empty product is $1$. Each monomial has finite support, and the
two monomials have no common variable. In particular neither involves
$x_k$, since $b_{kk}=0$. In a quiver the first product takes
one factor $x_i$ for each incoming arrow $i\to k$ and the second
one factor $x_i$ for each outgoing arrow $k\to i$.

Mutation at $k$ replaces $x_k$ by $x'_k=\mathsf E_k/x_k$, keeps all
other coordinates and replaces the matrix by
\[
 b'_{ij}=\begin{cases}
 -b_{ij},&i=k\ \text{or}\ j=k,\\
 b_{ij}+[b_{ik}]_+[b_{kj}]_+-[-b_{ik}]_+[-b_{kj}]_+,
      & i\ne k,\ j\ne k .
 \end{cases}
\]
Mutation preserves local finiteness. Outside row and column $k$,
an entry can change only if both $b_{ik}$ and $b_{kj}$ are
nonzero. There are only finitely many such pairs $(i,j)$, and
the entries in row and column $k$ merely change sign.

For a quiver, each path $i\to k\to j$ of length two contributes
a new arrow $i\to j$. If the two steps have multiplicities $r$
and $s$, this gives $rs$ arrows. We then reverse all arrows
incident to $k$ and cancel opposite arrows in pairs. We omit
arrows between frozen vertices.

Mutation negates column $k$ and interchanges the two monomials of
$\mathsf E_k$. Neither involves $x_k$, so a second mutation at $k$
recovers $x_k=\mathsf E_k/x'_k$ and restores $\widetilde B$.
Thus mutation is a birational involution. The new variables are
algebraically independent and generate the same field. We follow
Fomin and Zelevinsky \cite{FZFoundations,BFZ} and impose local
finiteness as in \cite[\S2.1]{Qin}.

\Needspace{14\baselineskip}
\paragraph{Two successive exchanges for $SL_2$.}
A \textbf{principal seed} has principal generalized minors as
its initial variables. For $SL_2$ its vertices are the $Q_j$,
$j\in\Z$, all mutable, with arrows $Q_{j+1}\to Q_j$.
For the exchanges at $k$ and $k+1$ we retain the four vertices
from $Q_{k-1}$ to $Q_{k+2}$ and freeze the endpoints.
Rectangles mark frozen vertices and circles mark mutable ones.
The rows follow the vertices from left to right. The columns
are indexed by $k,k+1$.
\begingroup
\tikzset{
  four sites/.style={x=2.16cm,y=1cm,every node/.style={font=\small}},
  endpoint/.style={rectangle,draw=black!70,fill=black!5,inner sep=4pt,minimum width=1.16cm,minimum height=.78cm},
  interior/.style={circle,draw=black!78,inner sep=1pt,minimum size=1.08cm},
  exchange/.style={-{Stealth[length=1.9mm]},draw=black!80,line width=.65pt,shorten >=1pt,shorten <=1pt},
  path arrow/.style={exchange,draw=black!65!teal,line width=1pt}
}
\[
 \vcenter{\hbox{\begin{tikzpicture}[four sites]
   \node[endpoint] (a) at (0,0) {$Q_{k-1}$};
   \node[interior] (x) at (1,0) {$Q_k$};
   \node[interior] (y) at (2,0) {$Q_{k+1}$};
   \node[endpoint] (b) at (3,0) {$Q_{k+2}$};
   \draw[exchange] (b) -- (y);
   \draw[exchange] (y) -- (x);
   \draw[exchange] (x) -- (a);
 \end{tikzpicture}}}
 \qquad\qquad
 \makebox[2em][r]{$\widetilde B$}=\left(\begin{array}{rr}
 -1&0\\0&-1\\1&0\\0&1
 \end{array}\right).
\]
The first column gives $Q_k\theta_k=Q_{k+1}+Q_{k-1}$, so mutation
at $k$ replaces $Q_k$ by $\theta_k$. The path
$Q_{k+1}\to Q_k\to Q_{k-1}$ creates the curved arrow.
Both arrows at $k$ reverse direction.
\[
 \vcenter{\hbox{\begin{tikzpicture}[four sites]
   \node[endpoint] (a) at (0,0) {$Q_{k-1}$};
   \node[interior] (x) at (1,0) {$\theta_k$};
   \node[interior] (y) at (2,0) {$Q_{k+1}$};
   \node[endpoint] (b) at (3,0) {$Q_{k+2}$};
   \draw[exchange] (a) -- (x);
   \draw[exchange] (x) -- (y);
   \draw[exchange] (b) -- (y);
   \draw[path arrow] (y) to[bend right=36] (a);
 \end{tikzpicture}}}
 \qquad\qquad
 \makebox[2em][r]{$\widetilde B'$}=\left(\begin{array}{rr}
 1&-1\\0&1\\-1&0\\0&1
 \end{array}\right).
\]
The arrows into $Q_{k+1}$ now come from $\theta_k$ and
$Q_{k+2}$. The only outgoing arrow leads to $Q_{k-1}$. Thus
mutation at $k+1$ replaces $Q_{k+1}$ by the variable $X_k$ given by
\[
 Q_{k+1}X_k=\theta_k Q_{k+2}+Q_{k-1}.
\]
The path through $Q_{k+1}$ from $\theta_k$ to $Q_{k-1}$ adds
an arrow that cancels the opposite arrow. The other path joins
two frozen vertices. Reversing the arrows at $k+1$ gives
\[
 \vcenter{\hbox{\begin{tikzpicture}[four sites]
   \node[endpoint] (a) at (0,0) {$Q_{k-1}$};
   \node[interior] (x) at (1,0) {$\theta_k$};
   \node[interior] (y) at (2,0) {$X_k$};
   \node[endpoint] (b) at (3,0) {$Q_{k+2}$};
   \draw[exchange] (y) -- (x);
   \draw[exchange] (y) -- (b);
   \draw[path arrow] (a) to[bend left=36] (y);
 \end{tikzpicture}}}
 \qquad\qquad
 \makebox[2em][r]{$\widetilde B''$}=\left(\begin{array}{rr}
 \phantom{-}0&1\\0&-1\\1&0\\0&-1
 \end{array}\right).
\]
\endgroup
To identify $X_k$, we use the original relations at $k$ and $k+1$. They give
\[
 \theta_k Q_{k+2}+Q_{k-1}
 =\theta_k(\theta_{k+1}Q_{k+1}-Q_k)
       +\theta_k Q_k-Q_{k+1}
 =(\theta_k\theta_{k+1}-1)Q_{k+1}.
\]
Mutation at $k+1$ in the initial seed would give $\theta_{k+1}$.
After mutation at $k$ it gives
\[
 X_k=\theta_k\theta_{k+1}-1=(g_kg_{k+2}^{-1})_{11}.
\]
The last equality follows by multiplying the two elementary matrices.

Reversing every arrow in this example leaves both exchange
relations unchanged. In general, replacing $\widetilde B$ by
$-\widetilde B$ interchanges the two monomials at each vertex
and commutes with matrix mutation. Relabeling the variables,
rows and columns together also preserves the exchange formula.
A field isomorphism identifying two initial seeds up to these
changes therefore identifies the variables after every finite
sequence of corresponding mutations.

\subsection{Cluster algebras, upper cluster algebras, and neighboring charts}

Here we define the cluster algebra using the variables obtained by
mutation. We then compare it with the upper cluster algebra, whose
elements are regular in every cluster chart.

The exchanges that produced $\theta_k$ and $X_k$ involved division,
yet both functions are regular on the space of universal
$q$-Wronskians. More generally, suppose a rational function is
regular in every cluster chart. Does it extend to the whole
space? Can we express it as a polynomial in the initial variables
and those obtained by mutation?

The mutable variables of a seed form a \emph{cluster}. Each is a
\emph{cluster variable}. Together with the frozen variables they
form the \emph{extended cluster}. A cluster monomial is a product
of nonnegative powers of variables from a single cluster.

We write $\Sigma'\sim\Sigma$ if $\Sigma'$ can be reached from
$\Sigma$ by finitely many mutations. The coefficient ring is
polynomial in the frozen variables. This choice allows boundary
minors to vanish on the charts of a finite interval.

\begin{definition}\label{def:cluster-rings}
For a seed $\Sigma$, the \textbf{cluster algebra} $\OrdCl(\Sigma)$ is
generated over $\C[x_f:f\in I_{\mathrm{frozen}}]$ by the variables in
all clusters reachable from $\Sigma$. The Laurent ring of a reachable
seed $\Sigma'$ with mutable variables $y_i$ is
\[
 \mathcal L(\Sigma')=
 \C[x_f:f\in I_{\mathrm{frozen}}][y_i^{\pm1}:i\in I_{\mathrm{mutable}}].
\]
The \textbf{cluster chart} of $\Sigma'$ is the affine scheme
with coordinate ring $\mathcal L(\Sigma')$. The \textbf{upper
cluster algebra} is the intersection in the ambient field
\[
 \U(\Sigma)=\bigcap_{\Sigma'\sim\Sigma}\mathcal L(\Sigma').
\]
\end{definition}
A rational function belongs to $\U(\Sigma)$ precisely when it is
regular on every cluster chart. For a finite seed each chart is a
product of a torus in the mutable coordinates and an affine space
in the frozen coordinates.

For example, on the interval of three vertices
$a=Q_{k-1}$, $x=Q_k$, $b=Q_{k+1}$ we freeze $a$ and $b$.
The only exchange is $xx'=a+b$, with $x'=\theta_k$. There
are just two charts, one with $x\ne0$ and one with $x'\ne0$.
The function $1/x$ is regular on the first. On the second it
equals $x'/(a+b)$ and has a pole along $a+b=0$. Thus a Laurent
polynomial in one cluster need not belong to the upper cluster
algebra.

For cluster variables such apparent poles cancel. To see how,
we return to the four-vertex example in
Subsection~\ref{subsec:cluster-mutation}. In the last quiver
the only arrow at $\theta_k$ is $X_k\to\theta_k$. A further
mutation at $k$ gives
\[
 \frac{X_k+1}{\theta_k}
 =\theta_{k+1}
 =\frac{Q_k+Q_{k+2}}{Q_{k+1}}.
\]
In the initial coordinates, division by $\theta_k$ appears to
introduce $Q_{k-1}+Q_{k+1}$ in the denominator. This factor
cancels because $X_k+1=\theta_k\theta_{k+1}$. This cancellation illustrates the \emph{Laurent phenomenon}.

\begin{citedresult}\textup{\cite[Theorems~3.3.1 and~3.3.6]{FWZIntro}}
\label{input:laurent-phenomenon}
For a finite seed of geometric type, every variable obtained by
mutation is Laurent in the mutable variables and polynomial in the
frozen variables of every reachable seed.
\end{citedresult}

This gives $\OrdCl(\Sigma)\subseteq\U(\Sigma)$ for finite seeds.
For a locally finite seed, consider a cluster variable and a
reachable chart. One finite mutation sequence produces the
variable, and another produces the chart. Starting from the same
initial seed, we retain the vertices mutated in either sequence,
their initial neighbors and the vertex of the chosen variable.
We freeze all retained vertices at which neither sequence mutates.

Every omitted row is zero on the retained mutable columns. The
mutation formula preserves these zeros at each step, so both
sequences give the same variables in the finite seed as in the
ambient seed. Proposition~\ref{input:laurent-phenomenon} now
expresses the chosen variable as a Laurent polynomial in the
mutable coordinates of the finite chart and a polynomial in its
frozen coordinates. Since the latter are unchanged coordinates
of the ambient chart, this expression belongs to its Laurent ring.
The chart was arbitrary, proving the inclusion.

A field isomorphism identifying two seeds up to relabeling or
reversal also identifies their cluster algebras and upper cluster
algebras, since it preserves the generators and every Laurent chart.

To decide whether a Laurent polynomial remains regular after
one mutation, we can test its coefficients for divisibility.
The Laurent rings before and after mutation at $k$ have a common
subring $D_k$ consisting of Laurent polynomials in the mutable
variables other than $x_k$, with coefficients polynomial in the
frozen variables. The exchange polynomial $\mathsf E_k$ lies
in $D_k$. An element of the initial
Laurent ring has a unique expansion $\sum_m a_m x_k^m$ with $a_m\in D_k$.
Under $x_k=\mathsf E_k/x'_k$, the terms with $m\ge0$ are Laurent in
$x'_k$ over $D_k$. For $d>0$ the coefficient of $(x'_k)^d$ is
$a_{-d}/\mathsf E_k^d$, with no contribution from any other term.
Consequently the expression lies in both Laurent rings precisely
when $\mathsf E_k^d\mid a_{-d}$ in $D_k$ for every $d>0$. Replacing each
term $a_{-d}x_k^{-d}$ by $(a_{-d}/\mathsf E_k^d)(x'_k)^d$ gives
\begin{equation}\label{eq:cluster-neighbor-charts}
 D_k[x_k^{\pm1}]\cap D_k[(x'_k)^{\pm1}]=D_k[x_k,x'_k].
\end{equation}
In the three-vertex example $D_k=\C[a,b]$ and the exchange
$Q_k\theta_k=Q_{k-1}+Q_{k+1}$ gives $x'=(a+b)/x$. Thus
\eqref{eq:cluster-neighbor-charts} identifies both the cluster
algebra and the upper cluster algebra with
\[
 \C[a,b,x,x']/(xx'-a-b).
\]
The point $a=1$, $b=-1$, $x=x'=0$ lies on the hypersurface
$xx'=a+b$, but neither chart contains it. Nevertheless, every
element of the intersection in \eqref{eq:cluster-neighbor-charts}
is regular there. In particular, $x'=\theta_k$ has a well-defined
value at this point even though the quotient
$(Q_{k-1}+Q_{k+1})/Q_k$ is undefined.

Why do the two charts suffice in this example? Although the
second chart misses some points of the divisor $x=0$, it
contains its generic point. Regularity on that chart therefore
rules out a pole along the divisor. The same argument applies
to each mutable variable under the hypotheses below.

The \textbf{initial upper bound} is the intersection of the
initial Laurent ring with all Laurent rings obtained by one
mutation from the initial seed. As in Definition~\ref{def:cluster-rings},
we invert only the mutable variables in each chart.

\begin{lemma}[Regularity from the first exchanges]
\label{lem:regularity-first-mutations}
Suppose that the ambient field of a seed $\Sigma$ is contained
in $\operatorname{Frac}R$, where $R$ is a unique factorization
domain over $\C$. Assume that all initial variables lie in $R$
and that the mutable ones are pairwise nonassociate primes in $R$.
For each mutable $k$, suppose that the variable $x'_k$ obtained
by mutating the initial seed at $k$ lies in $R$ and that
$x_k\nmid x'_k$. Then every element of the initial upper bound
belongs to $R$. In particular, $\U(\Sigma)\subseteq R$.
\end{lemma}

\begin{proof}
For \(f\) in the initial upper bound, the initial Laurent expansion
has a denominator involving only finitely many mutable primes.
For each such prime \(x_k\), the other mutable primes are
nonassociate to \(x_k\), and \(x'_k\) lies outside \((x_k)\)
by hypothesis. Every variable inverted in the adjacent chart is
thus a unit in \(R_{(x_k)}\), so
\(f\in R_{(x_k)}\), or equivalently
\(\operatorname{ord}_{x_k}(f)\ge0\).
Unique factorization in \(R\) cancels every possible prime in
the denominator, so \(f\in R\).
\end{proof}

For the bi-infinite principal seed $\Sigma$ of $SL_2$, we have
seen that $\InvRing_{SL_2}$ is a polynomial ring in
$Q_{j-1},Q_j$ and all the $\theta_i$, for any choice of $j$.
It is therefore a unique factorization domain. Each $Q_j$ is
prime and does not divide its exchange partner $\theta_j$.
The $Q_j$ are algebraically independent and hence pairwise
nonassociate, since the only units are nonzero constants.
Lemma~\ref{lem:regularity-first-mutations} gives
$\U(\Sigma)\subseteq\InvRing_{SL_2}$.

Conversely, mutating the initial seed at $j$ gives $\theta_j$
for every $j$. Thus the initial variables and their first
exchanges generate the decorated ring. Together with the
Laurent phenomenon this gives
\[
 \OrdCl(\Sigma)=\U(\Sigma)=\InvRing_{SL_2}.
\]
In higher rank the two cluster algebras can differ. For instance,
in untwisted type $G_2$ there are functions regular on every chart
of the principal seed that cannot be written as polynomials in its
cluster variables (Theorem~\ref{thm:ordinary-global-g2}).

To pass to a finite interval, we need to know that a Laurent
polynomial belonging to the field generated by the retained
variables can be written using those variables alone. For a
family $(y_i)_{i\in I}$ of algebraically independent coordinates
over a field $K$ and any $I_0\subseteq I$,
\begin{equation}\label{eq:laurent-restriction}
 K[y_i^{\pm1}:i\in I]\cap K(y_j:j\in I_0)=K[y_j^{\pm1}:j\in I_0].
\end{equation}
Indeed, the Laurent monomials in the variables with indices in
$I\setminus I_0$ are linearly independent over $K(y_j:j\in I_0)$.
Only the constant monomial in these variables can contribute
to an element of this field.

\subsection{Finite intervals and the upper bound}

In this subsection we give a condition ensuring that mutations
in the interior of a finite interval agree with those in the
bi-infinite seed. We then compare the two upper cluster algebras
and explain the role of the polynomial boundary coefficients.

Why did we freeze the endpoints in the four-vertex example?
In the bi-infinite chain, exchanging $Q_{k-1}$ would require the omitted
minor $Q_{k-2}$. The exchanges at $k$ and $k+1$ involve only the
four displayed vertices, even after any sequence of mutations at
these two sites. Freezing an endpoint excludes mutation there.
Its coordinate remains an independent polynomial variable and
may vanish.

More generally, let $I_n\subseteq I$ be finite and choose
$I_n^{\mathrm{mut}}\subseteq I_n\cap I_{\mathrm{mutable}}$.
The \emph{finite restriction} $\Sigma_n$ retains the rows indexed
by $I_n$ and the columns indexed by $I_n^{\mathrm{mut}}$.
Its mutable vertices are those in $I_n^{\mathrm{mut}}$. We freeze
the remaining vertices in $I_n$ and call them boundary vertices.
The mutable columns are \emph{complete} if they retain every
nonzero entry of the corresponding ambient columns, that is, if
\begin{equation}\label{eq:iva-good-subseed}
 b_{ik}=0\qquad(i\notin I_n,\ k\in I_n^{\mathrm{mut}}).
\end{equation}
As in the proof of $\OrdCl(\Sigma)\subseteq\U(\Sigma)$, these
zeros persist under mutations at vertices in
$I_n^{\mathrm{mut}}$. Hence each such sequence gives the same
variables in $\Sigma_n$ and in $\Sigma$. The boundary variables
are initial ambient variables, so
$\OrdCl(\Sigma_n)\subseteq\OrdCl(\Sigma)$.

The initial upper bound in Lemma~\ref{lem:regularity-first-mutations}
involves only the initial chart and its neighbors. For finite seeds
the following rank condition allows us to replace this intersection
by the intersection over all reachable charts.
\begin{citedresult}\textup{\cite[Proposition~1.8 and Corollary~1.9]{BFZ}}
\label{input:finite-upper-bound}
For a finite seed with invertible frozen variables and an extended
exchange matrix of full column rank, the upper bound is invariant
under mutation and equals the upper cluster algebra.
\end{citedresult}

We apply this result to a bi-infinite seed in which all vertices
are mutable. To test a function along a finite sequence of
mutations, we can work on a sufficiently large interval and
temporarily invert its boundary variables. They are mutable in
the bi-infinite seed and remain unchanged along this sequence.

In the other direction, a function on a finite interval must
also be Laurent after a boundary vertex $b$ is mutated in the
bi-infinite seed. This explains why we keep the boundary variables
as polynomial coefficients. For $d\geq 0$ the power $x_b^d$
becomes $\mathsf E_b^d/(x'_b)^d$, whereas $1/x_b$ becomes
$x'_b/\mathsf E_b$ and can have a pole where the exchange
polynomial $\mathsf E_b$ vanishes.

\begin{lemma}[Reduction to finite restrictions]\label{lem:cluster-window-upper}
Suppose that every vertex of $\Sigma$ is mutable. Assume that
for each finite set $S$ of vertices there is a finite restriction
whose mutable set contains $S$, whose mutable columns are complete,
and whose extended exchange matrix has full column rank.

\textup{(i)} A rational function belongs to $\U(\Sigma)$ if and
only if it is Laurent in the initial cluster and in each cluster
obtained from it by one mutation. Thus $\U(\Sigma)$ equals the
initial upper bound.

\textup{(ii)} For every finite restriction $\Sigma_0$ with
complete mutable columns,
\[
 \U(\Sigma_0)\subseteq\U(\Sigma),
\]
where the frozen variables of $\Sigma_0$ are polynomial coefficients.
\end{lemma}
\begin{proof}
For \textup{(i)}, the necessity follows from the definition of
$\U(\Sigma)$. Conversely, suppose that $f$ belongs to the initial
upper bound. For any finite mutation sequence, the hypothesis gives
a finite restriction with complete mutable columns and full column
rank whose mutable vertices include all the mutated vertices and
all indices in the initial Laurent expression for $f$. The field
of the restriction contains $f$ and is preserved by mutations at
its mutable vertices. After any one such mutation of the initial seed,
$f$ is Laurent in the ambient coordinates. By
\eqref{eq:laurent-restriction}, its expansion involves only the
current variables of the restriction.
Thus \(f\) belongs to the upper bound of the restricted seed
with its boundary variables inverted. By
Proposition~\ref{input:finite-upper-bound}, it remains Laurent
after the prescribed sequence. Completeness of the mutable
columns ensures that the exchanges agree with the ambient ones.
The boundary variables remain unchanged and are mutable in the
ambient seed, so their inverses also belong to its Laurent ring.
As the sequence was arbitrary, $f\in\U(\Sigma)$.

For \textup{(ii)}, suppose $f\in\U(\Sigma_0)$. Its initial
expansion is Laurent in the mutable variables of $\Sigma_0$ and
polynomial in its boundary variables. After a mutation at an
interior vertex, the Laurent expansion in the restricted seed
remains valid in the ambient seed by completeness of the mutable
columns. At a boundary vertex $b$, substitution of
$x_b=\mathsf E_b/x'_b$ in the initial expansion introduces only
powers of $x'_b$ in the denominator. A mutation outside the
restriction leaves the initial expansion unchanged. Thus $f$
lies in the ambient initial upper bound, which equals
$\U(\Sigma)$ by \textup{(i)}.
\end{proof}

\subsection{Weights and coefficients under mutation}

In this subsection we derive the mutation rules for torus weights
and polynomial degrees. We then explain how sign coherence for
principal coefficients controls specified frozen rows during a
mutation sequence.

In the untwisted case the two torus actions of
Subsection~\ref{subsec:inverse-group-coordinates} assign weights
to the initial minors. When does every mutation produce another
weight vector? More generally, suppose that each initial variable
$x_i$ has weight $\lambda_i$ in an abelian group. The two monomials
in \eqref{eq:iva-mutation} have the same weight precisely when
\begin{equation}\label{eq:cluster-weight-balance}
       \sum_i b_{ik}\lambda_i=0.
\end{equation}
If this holds for every mutable column, the new variable has weight
\begin{equation}\label{eq:cluster-mutated-degree}
 \lambda'_k=-\lambda_k+\sum_i[b_{ik}]_+\lambda_i
      =-\lambda_k+\sum_i[-b_{ik}]_+\lambda_i,\qquad \lambda'_j=\lambda_j\quad(j\ne k).
\end{equation}
The numerator has the common weight of the two monomials, and
division by $x_k$ subtracts $\lambda_k$. Substituting
\eqref{eq:cluster-mutated-degree} in the matrix mutation rule gives
$\sum_i b'_{ij}\lambda'_i=0$ for each $j$. Indeed, for $j\ne k$ the
corrections from the rows $i\ne k$ contribute $b_{kj}$ times the
common monomial weight. This cancels the change in row $k$.
For $j=k$ the column merely changes sign. Thus the grading extends
to every cluster. In particular, if a torus acts on the ambient field
and the initial variables are eigenfunctions with these weights, so
is every mutated variable. Evaluation at a torus element rescales
each variable by its character. The weight balance guarantees that
the two exchange monomials acquire the same scalar.
For example, if all $Q_j$ have the same weight, the relation
$Q_k\theta_k=Q_{k-1}+Q_{k+1}$ gives $\theta_k$ weight zero.

For an exchange to be homogeneous, its two monomials must have
the same weight. A different rule applies when we restrict the
variables to a one-parameter family and take their degrees as
polynomials in $t$. The two monomials can then have different
degrees. Suppose that $x_k,x'_k$ and all variables occurring in
the exchange monomials $M_+,M_-$, including frozen variables,
restrict to nonzero polynomials in a real parameter $t$. If the
monomials have equal degree, assume that their leading terms do
not cancel. Taking degrees in $x_kx'_k=M_++M_-$ then gives
\[
 \deg_t x'_k=\max\{\deg_t M_+,\deg_t M_-\}-\deg_t x_k .
\]
One sufficient condition for noncancellation along a finite mutation
sequence is that all initial coordinates used in the computation,
including frozen coordinates, be positive for sufficiently large
$t$. Mutation preserves positivity at each such $t$, so whenever
the two monomials restrict to polynomials, both have positive
leading coefficients.

We next ask which frozen variables occur in each of the two
monomials. If the entries of an exchange column on a selected
set of frozen rows are all nonnegative or all nonpositive, at
most one of the two monomials contains variables from this set.
For a particular choice of frozen rows, this property persists
under mutation.

For a finite skew-symmetrizable matrix $B$, the seed with
\emph{principal coefficients} has initial extended exchange matrix
$\binom{B}{\mathrm{Id}}$, with one frozen variable per mutable vertex.
Here \emph{principal} describes the coefficient matrix. In a
principal seed for universal $q$-Wronskians, the word refers to the
minors used as initial variables.
In any reachable seed, the restriction of a mutable exchange column
to the rows that initially formed the identity block is called
its $c$-vector. The following property is called \emph{sign coherence}.

\begin{citedresult}\textup{\cite[Theorem~1.7]{DWZII}, \cite[Proposition~5.6]{FZIV}} 
\label{input:principal-coefficient-signs}
For a finite skew-symmetric seed with principal coefficients, the
entries of every $c$-vector after any sequence of mutations are all
nonnegative or all nonpositive.
\end{citedresult}

Suppose now that in a finite skew-symmetric seed some of the
frozen rows are distinct rows of the identity matrix. We complete
these selected rows to an identity block by adjoining the missing
rows. Each frozen row mutates using only that row and the mutable
matrix. We may therefore ignore the other frozen rows when
applying Proposition~\ref{input:principal-coefficient-signs}.
After any mutation sequence, the entries in each column on the
rows of this block are all nonnegative or all nonpositive. The
same holds on the selected rows.

We may also specialize a frozen variable to $1$. Its factors
disappear from the exchange monomials, and deleting its row
commutes with matrix mutation. More generally, an assignment
of chart coordinates in a commutative $\C$-algebra defines an
evaluation of the Laurent ring whenever the mutable coordinates
map to units.

\subsection{Folding seeds by simultaneous mutations in diagram orbits}\label{subsec:diagram-orbits}

Here we explain how identifying variables in the same diagram
orbit can give different multiplicities at the two ends of an
edge. We then give conditions under which simultaneous mutations
in an orbit induce a single mutation of the folded seed, and
prove the formulas for mutable and frozen rows.

The order-three automorphism of $D_4$ in Table~\ref{tab:root-data}
permutes the three outer vertices and fixes the center. We orient
all three arrows toward the center, identify the outer variables
with $y$ and write $x$ for the central variable. Mutation at the
center gives $xx'=y^3+1$. At any one outer vertex the exchange
in the same initial quiver is $yy'=x+1$. The three outer mutations
commute because no two outer vertices are adjacent. After the
identification they give the same new variable $y'$.

The center has three outer neighbors, whereas each outer vertex
has only one neighbor. Thus the two exchanges are described by
a single matrix with one vertex for each orbit. With the outer
orbit first, this \emph{folded exchange matrix} is
\[
 \bar B=\begin{pmatrix}0&3\\-1&0\end{pmatrix}.
\]
The term \emph{valued} refers to the two multiplicities attached
to an edge, here $3$ and $1$. With the outer orbit still first,
the relatively prime positive integers that skew-symmetrize
$\bar B$ are $(d'_1,d'_2)=(1,3)$. In \eqref{eq:quantum-cartan}
the orbit sizes $(d_1,d_2)=(3,1)$ symmetrize the Cartan matrix
of the orbit sums. The reversal comes from summing over the
row orbit in the exchange matrix and over the column orbit
in the Cartan matrix.

In general, suppose that a finite group $\Gamma$ acts on a locally
finite quiver, preserving the exchange matrix and the sets of
mutable and frozen vertices. We assign one variable $y_O$ to
each orbit $O$ by identifying the variables $x_i$ for $i\in O$.
Their exponents in each exchange monomial add. We therefore sum
over the rows of $O$ in a single representative column of a
mutable orbit $P$. The folded matrix has entries
\begin{equation}\label{eq:cluster-folded-column}
        \bar b_{OP}=\sum_{i\in O}b_{ij},\qquad j\in P .
\end{equation}
The sum is independent of $j\in P$ by equivariance. On the
mutable part, skew-symmetry gives
$|P|\bar b_{OP}=-|O|\bar b_{PO}$. Thus we can take
$d'_O=|\Gamma|/|O|$ as the skew-symmetrizing integers. The
matrix $\bar B$ and the independent variables $y_O$ define the
\emph{folded seed}, with one mutable vertex for each mutable orbit.

When does mutation of this seed at $P$ agree with mutation at
all the vertices of $P$ in the original seed? We use two
conditions. First, no arrow joins two vertices of $P$. Mutation
at one vertex of $P$ then leaves every other column in $P$
unchanged, so these mutations commute. We call their product
the \emph{orbit mutation} at $P$.

Second, for each mutable column $j$ and each row orbit $O$,
including a frozen orbit, the entries $b_{ij}$ with $i\in O$
are all nonnegative or all nonpositive. This prevents cancellation
in \eqref{eq:cluster-folded-column}. Indeed, after we identify
$x_i=y_O$ for $i\in O$, the
exponent of \(y_O\) in the positive monomial at \(j\in P\) is
\[
       \sum_{i\in O}[b_{ij}]_+
          =\left[\sum_{i\in O}b_{ij}\right]_+
          =[\bar b_{OP}]_+ .
\]
Reversing the signs gives the same identity for the negative
monomial. Thus the exchanges at all vertices in $P$ specialize to
a single folded exchange.

Since no arrows join vertices of $P$, the matrix corrections
through these vertices add. For a row orbit $O\ne P$, a mutable
column orbit $P'\ne P$, and $j\in P'$, equivariance makes the
inner sum below independent of $p$. Applying the sign condition
first to $O$ and then to $P$ gives
\[
 \sum_{p\in P}\left(\sum_{i\in O}[b_{ip}]_+\right)[b_{pj}]_+
       =[\bar b_{OP}]_+[\bar b_{PP'}]_+ .
\]
The negative products have the same formula with both signs reversed.
The row and column at $P$ merely change sign. Hence folding after the
simultaneous mutations gives the matrix obtained by mutation at $P$
in the folded seed.

We call the original seed with its group action an \emph{unfolding}
of the folded seed if, for each mutable orbit, the orbit mutation
is defined and induces the corresponding mutation of the folded
seed under the identification of variables. The unfolding is
\textbf{stable} if both conditions above hold for every mutable
orbit initially and after every finite sequence of orbit mutations.
The sign condition includes the frozen rows at every step.

We now return to the rank-one calculation. Once we invert the
principal minors, which of them give independent coordinates on
the decorated space in higher rank?

\section{Principal minors and the initial cluster torus}\label{sec:principal}

In this section we identify the initial cluster torus of the
decorated space in the untwisted and automorphism-twisted
constructions. Its coordinates are the invertible normalized
minors $Q_{i,k}$, with one sequence for each $\sigma$-orbit of
simple roots. We first recover the lower triangular Miura matrices
from ratios of these minors. We then reconstruct the universal
$q$-Wronskian up to the horizontal action of $N_-$.

We write $a\in\widehat I$ for an arbitrary simple-root label and
$i\in J$ for the chosen representative of its orbit. We begin by
comparing the sequences of minors belonging to the same orbit.
In the inverse coordinates of \eqref{eq:frame-dictionary}, the
normalized principal minors of \eqref{eq:highest-Q-dictionary} are
\begin{equation}\label{eq:principal-minors}
 Q_{a,k}=\omega_a(R_{-k})^{-1}\Delta_{\omega_a,\omega_a}(W_{-k})
        =q_a(g_k).
\end{equation}
By \eqref{eq:horizontal-action}, the horizontal action of $n\in N_-$
sends $g_k$ to $g_k\sigma^{-k}(n)$. This multiplies $g_k^{-1}$
on the left by an element of $N_-$, so \eqref{eq:row-column-invariance}
shows that the minors $Q_{a,k}$ are invariant.

To see when a given minor changes, we follow it through the
individual factors of the Steinberg product. We set
$h_k=\sigma^k(g_k)$. Applying $\sigma^k$ to
\eqref{eq:frame-recurrence} gives
\[
 h_kh_{k+1}^{-1}=\prod_{i\in J}^{\longrightarrow}
 z_{\sigma^k(i)}(\theta_{i,k}).
\]
Thus the same group element $h_{k+1}$ occurs at the end of one
step and the beginning of the next. The ordered labels of step
$k$ form the block $\sigma^kJ$ of a bi-infinite word $\mathbf j$.
The label $\sigma^k(i)$ in block $k$ next occurs in block $k+o_i$,
where $o_i=|O_i|$. When $\sigma=1$, every simple root occurs
in every block, even in a group with roots of two lengths.

We number the letters consecutively, so the $b$th letter of
block $k$ has position $p=k\ell+b$ and label $j_p=\sigma^k(i_b)$,
where $1\le b\le\ell$. We write $F_p$ for the group element at
the cut immediately after letter $p$. In particular $F_{k\ell}=h_k$.
The intermediate group elements satisfy
\begin{equation}\label{eq:flat-chain}
 F_{p-1}=z_{j_p}(\vartheta_p)F_p,\qquad
 \vartheta_{k\ell+b}=\theta_{i_b,k}=\vartheta_{i_b,-k-1},\qquad
 \mathbf j=(\ldots,\sigma^{-1}J,J,\sigma J,\ldots).
\end{equation}
For $x\in G$, the horizontal action $g_k\mapsto g_k\sigma^{-k}(x)$
sends $h_k$ to $h_kx$. Since the elementary factors are unchanged,
it acts by the same right multiplication $F_p\mapsto F_px$ at
every cut.

If $j_p\ne a$, the rank-one subgroup for $j_p$ fixes the
highest-weight vector in $V(\omega_a)$. Hence
$q_a(F_{p-1})=q_a(F_p)$. For $i\in J$ and $0\le s<o_i$,
the label $\sigma^{k+s}(i)$ does not occur in blocks
$k,\ldots,k+s-1$. Its minor is therefore constant from $h_k$
to $h_{k+s}$. Since $q_{\sigma(a)}(\sigma(F))=q_a(F)$, we obtain
\begin{equation}\label{eq:orbit-minors}
 Q_{\sigma^s(i),k}
 =q_{\sigma^{k+s}(i)}(h_k)
 =q_{\sigma^{k+s}(i)}(h_{k+s})
 =Q_{i,k+s}.
\end{equation}
Thus the sequences for the representatives $i\in J$ determine
the minors for every simple root.

We can now identify the minor attached to each interval of
the word. Suppose that $u<v$ are consecutive positions of the
label $a=\sigma^k(i)$, with $v$ in block $k$. Then $q_a(F_r)$
is constant for $u\le r<v$. This range contains the cut $k\ell$,
so the common value is $q_a(h_k)=Q_{i,k}$. On the next interval
the value is $Q_{i,k+o_i}$.

For the $D_4$ automorphism $\sigma=(1\ 3\ 4)$ of
Subsection~\ref{subsec:diagram-orbits}, we take $J=(1,2)$.
Equation~\eqref{eq:orbit-minors} gives $Q_{3,k}=Q_{1,k+1}$ and
$Q_{4,k}=Q_{1,k+2}$. The label $\sigma^k(1)$ next occurs three
blocks later, so the two intervals on either side of this letter
carry $Q_{1,k}$ and $Q_{1,k+3}$.

When the minors are units, dividing the value on the right of a
letter by the value on its left gives the corresponding Miura
parameter. In this example it is $Q_{1,k+3}/Q_{1,k}$.

\Needspace{9\baselineskip}
\begin{lemma}[Miura matrices from principal minors]\label{lem:principal-gauss-miura}
Let $(W_j)$ be a universal $q$-Wronskian over a commutative
complex algebra. Suppose that $Q_{i,k}$ is a unit for every
$i\in J$ and $k\in\Z$. Then each $g_k$ factors uniquely as
$u_kb_k$, with $u_k\in N_+$ and $b_k\in B_-$. In the
trivialization given by the $u_k$, the connection matrices
$a_k$ of \eqref{eq:frame-recurrence} take the lower triangular
Miura form
\begin{equation}\label{eq:miura-ratios}
 M_k:=u_k^{-1}a_k\sigma(u_{k+1})
    =b_k\sigma(b_{k+1})^{-1}
    =\prod_{i\in J}^{\longrightarrow}P_i\!\left(\frac{Q_{i,k+o_i}}{Q_{i,k}}\right).
\end{equation}
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:principal-gauss}, Gauss decomposition of
$g_k^{-1}$ exists precisely when its fundamental principal minors
are units. By \eqref{eq:orbit-minors}, it suffices to invert the
$Q_{i,k}$ with $i\in J$. Inverting the Gauss factors gives the
unique factorization $g_k=u_kb_k$. Since $R_{-k}\in H$, the
Miura flag of Subsection~\ref{subsec:oper-reductions} at site
$-k$ is $W_{-k}^{-1}B_-=g_kB_-=u_kB_-$.
Substituting the factorizations of $g_k$ and $g_{k+1}$ into
\eqref{eq:frame-recurrence} gives
\[
 M_k=u_k^{-1}a_k\sigma(u_{k+1})=b_k\sigma(b_{k+1})^{-1}
       \in B_-\cap N_+\dot cN_+=L_c .
\]

For $t_k=[b_k]_0\in H$, we have $\omega_a(t_k)=Q_{a,k}^{-1}$.
The torus component of $M_k$ is $t_k\sigma(t_{k+1})^{-1}$. Thus
\[
 \omega_a([M_k]_0)=\frac{Q_{\sigma^{-1}(a),k+1}}{Q_{a,k}}
 =\begin{cases}
 Q_{i,k+o_i}/Q_{i,k}, & a=i\in J,\\
 1, & a=\sigma^s(i),\quad 0<s<o_i .
 \end{cases}
\]
In the first case $\sigma^{-1}(i)=\sigma^{o_i-1}(i)$, so
\eqref{eq:orbit-minors} at site $k+1$ with $s=o_i-1$ gives
$Q_{\sigma^{-1}(i),k+1}=Q_{i,k+o_i}$. In the second case both
minors equal $Q_{i,k+s}$. By the factorization of $L_c$ in
Subsection~\ref{subsec:unipotent-normalization}, the values
$\omega_i([M_k]_0)$ for $i\in J$ are the parameters in
\eqref{eq:miura-ratios}.
\end{proof}

By Lemma~\ref{lem:principal-gauss-miura}, the ratios determine
all $M_k$. Since $u_kM_k\sigma(u_{k+1})^{-1}=a_k\in\Sigma_c$,
Theorem~\ref{thm:normalization-input} then determines all the
upper unipotent factors $u_k$. The minors also determine $t_0$,
since \eqref{eq:orbit-minors} gives
\[
 \omega_{\sigma^s(i)}(t_0)=Q_{i,s}^{-1}
 \qquad (i\in J,\ 0\le s<o_i).
\]
It remains to choose the lower unipotent factor
$n=t_0^{-1}b_0\in N_-$.

Let $\mathcal M$ be the multiplicative set generated by the
$Q_{i,k}$ for $i\in J$ and $k\in\Z$. For either coordinate
ring $A=\R_\sigma$ or $A=\InvRing_\sigma$, a point of
$\Spec(A[\mathcal M^{-1}])$ over a commutative complex algebra
$\mathbf k$ is a point of $\Spec A$ at which every $Q_{i,k}$
takes a value in $\mathbf k^\times$. This description applies
even though we invert infinitely many minors.

\begin{lemma}[Reconstruction from principal minors]\label{lem:principal-torus-reconstruction}
The map
\[
 \Spec(\R_\sigma[\mathcal M^{-1}])
 \longrightarrow (\mathbb G_m)^{J\times\Z}\times N_-,
 \qquad
 (g_k)\longmapsto\big((Q_{i,k})_{i\in J,\,k\in\Z},t_0^{-1}b_0\big)
\]
is an isomorphism of affine schemes. The horizontal action of
$h\in N_-$ fixes the torus factor and sends $n$ to $nh$ on
the second factor.
\end{lemma}

\begin{proof}
We start with an arbitrary family of units
$(Q_{i,k})_{i\in J,\,k\in\Z}$ in a commutative complex algebra
$\mathbf k$ and an element $n\in N_-(\mathbf k)$.
Equation~\eqref{eq:orbit-minors} defines $Q_{a,k}$ for each
simple-root label $a\in\widehat I$. Since the fundamental weights
form a basis of $X^*(H)$, there is a unique $t_k\in H(\mathbf k)$
with $\omega_a(t_k)=Q_{a,k}^{-1}$ for every $a$.

We define $M_k$ by the product in \eqref{eq:miura-ratios}.
This product lies in $L_c$ by
Subsection~\ref{subsec:unipotent-normalization}. The character
calculation in the proof of Lemma~\ref{lem:principal-gauss-miura}
gives $[M_k]_0=t_k\sigma(t_{k+1})^{-1}$.
Theorem~\ref{thm:normalization-input} determines the unique
sequence $u_k\in N_+(\mathbf k)$ such that
$u_kM_k\sigma(u_{k+1})^{-1}\in\Sigma_c(\mathbf k)$.

Starting with $b_0=t_0n$, we determine the remaining factors
$b_k\in B_-(\mathbf k)$ by
\[
 b_{k+1}=\sigma^{-1}(M_k^{-1}b_k)\quad(k\ge 0),\qquad
 b_k=M_k\sigma(b_{k+1})\quad(k<0).
\]
Projecting these identities to $H$ gives the same equations
for $[b_k]_0$ as for $t_k$, with the same initial value $t_0$.
Thus $[b_k]_0=t_k$ at every site. It follows that $g_k=u_kb_k$
has the prescribed minors and satisfies \eqref{eq:frame-recurrence}.

By Theorem~\ref{thm:normalization-input}, $u_k$ depends regularly
on a finite interval of matrices $M_s$. The formulas for $b_k$
use only the steps between $0$ and $k$ and the initial value
$t_0n$. Thus each $g_k$ depends regularly on $n$ and on finitely
many prescribed units and their inverses.

Gauss factorization recovers $t_0^{-1}b_0=n$ from the reconstructed
sequence. Conversely, if we start with a sequence $(g_k)$,
uniqueness in Theorem~\ref{thm:normalization-input} ensures
that we recover the original factors $u_k$. The initial value
$b_0$ then determines all $b_k$. Since the Gauss factors
are regular on this locus, the two maps are regular and mutually
inverse. Finally, $g_0\mapsto g_0h$ for $h\in N_-$ sends
$b_0=t_0n$ to $t_0nh$ and preserves the minors. This gives the
asserted right translation on the second factor.
\end{proof}

Returning to the original coordinates, we obtain the answers to
the two questions at the beginning of this part. When all the
principal minors are units, they recover every Steinberg
parameter and determine $W_0=g_0^{-1}$ precisely up to left
multiplication by $N_-$. Passing to invariants gives the following
description of the decorated coordinate ring after localization.

\begin{proposition}[The initial cluster torus]\label{prop:principal-torus}
The normalized principal minors $Q_{i,k}$ with $i\in J$ and
$k\in\Z$ are algebraically independent and generate the fraction
field of the decorated coordinate ring $\InvRing_\sigma$.
More precisely,
\begin{equation}\label{eq:principal-torus}
 \InvRing_\sigma[\mathcal M^{-1}]=\mathbb C[Q_{i,k}^{\pm1}:i\in J,\ k\in\mathbb Z].
\end{equation}
\end{proposition}

\begin{proof}
Lemma~\ref{lem:principal-torus-reconstruction} identifies the
minors with independent torus coordinates. Right translation is
transitive on \(N_-\), so functions invariant under this action
are precisely the Laurent polynomials on the torus factor.
Taking invariants commutes here with localization. Indeed, every
denominator in \(\mathcal M\) is invariant and \(\R_\sigma\) is
a domain, so a fraction is invariant exactly when its numerator
is invariant. This identifies the Laurent ring with
\(\InvRing_\sigma[\mathcal M^{-1}]\), proving \eqref{eq:principal-torus}.
Taking fraction fields gives
$\Frac\InvRing_\sigma=\C(Q_{i,k}:i\in J,\ k\in\Z)$.
\end{proof}

To express the Miura parameters in terms of the original minors
of $W_j$, we substitute \eqref{eq:principal-minors} into
\eqref{eq:miura-ratios} and set $j=-k$. This gives
\begin{equation}\label{eq:highest-miura-ratio}
 \frac{Q_{i,o_i-j}}{Q_{i,-j}}=\omega_i(R_j R_{j-o_i}^{-1})\,
                   \frac{Q^+_{i,j-o_i}}{Q^+_{i,j}}.
\end{equation}
Iterating \eqref{eq:Cartan-cocycle} over $o_i$ steps and using
$\sigma^{o_i}(\omega_i)=\omega_i$, we obtain
\[
 \omega_i(R_jR_{j-o_i}^{-1})=\prod_{a\in O_i}\omega_a(Z).
\]
Thus the Cartan twist contributes a factor independent of $j$.

For comparison with the $q$-Miura transformation in
\cite[\S9.2, (9.7)--(9.10)]{Miura}, we temporarily use a superscript
$\mathrm M$ for the notation of that paper. Its torus coordinate
$Q^{\mathrm M}_{i,j}$ is the reciprocal of our normalized minor
at site $-j$. The step from site $j$ to site $j+1$ has index
$-j-1$ in \eqref{eq:frame-recurrence}. Hence
\[
 Q^{\mathrm M}_{i,j}=Q_{i,-j}^{-1},\qquad
 T^{\mathrm M}_{i,-k-1}=\theta_{i,k},\qquad
 q^{\mathrm M}_{i,-k-1}
   =\frac{Q^{\mathrm M}_{i,-k}}{Q^{\mathrm M}_{i,-k-o_i}}
   =\frac{Q_{i,k+o_i}}{Q_{i,k}}.
\]
The last equality recovers the Miura parameter in
\eqref{eq:miura-ratios}. In particular, the untwisted ratio is
$Q_{i,k+1}/Q_{i,k}$.

Proposition~\ref{prop:principal-torus} gives the coordinates of
the principal seed. For a simply laced group $G$, it remains to
determine the exchange matrix for these coordinates.

\section{The spectral quiver of the principal seed for simply laced groups}\label{sec:spectral-quiver}

In this section we determine the exchange matrix of the principal
seed for a simply laced group $G$. We first describe the quiver
in spectral coordinates. We then recover its arrows from the
intervals between consecutive occurrences of each simple-root
label in \eqref{eq:flat-chain} and derive the exchange relation
at $Q_{i,k}$.

For $\sigma=1$ the Coxeter order is arbitrary. For $\sigma\ne1$
we use the ordered representatives of Table~\ref{tab:root-data}.
We write $j\sim i$ if an edge of the Dynkin diagram of $G$ joins
the distinct orbits $O_i$ and $O_j$. Lemma~\ref{lem:fr-root-block}
allows any choice of representatives in the reduced expression
for $w_0$. The formulas for the spectral labels below use a further
property of the representatives in the table. Whenever $j\sim i$,
the representatives $i$ and $j$ are themselves adjacent.

Since $G$ is simply laced, \eqref{eq:quantum-cartan} gives
$d_i=o_i=|O_i|$. For $j\sim i$, let $w_{ij}=-\kappa_{ij}$ be
the number of edges joining the two orbits.
When the orbits have equal size, these edges form a matching.
Otherwise the smaller orbit is a singleton joined to every
member of the larger one. In either case $w_{ij}=\max(d_i,d_j)$.

We call the integer $r=-2k+\epsilon_i$ the \textbf{spectral
label} of $Q_{i,k}$. Advancing one block decreases the label by
two. We choose the \textbf{spectral origins} $\epsilon_i$ so that
for $j\sim i$ every arrow from $Q_{i,k}$ to a minor $Q_{j,t}$
decreases the spectral label by $w_{ij}$. For adjacent $i\prec j$
we take
\[
 \epsilon_j-\epsilon_i=w_{ij}-2d_i.
\]
Since the orbit diagram is a tree, fixing one origin determines
all the others.

If $Q_{i,k}$ has label $r$, then $Q_{i,k+d_i}$ has label
$r-2d_i$. We assign the midpoint $r-d_i=-2k+\xi_i$ to the
Miura ratio $Q_{i,k+d_i}/Q_{i,k}$ in \eqref{eq:miura-ratios}.
Thus $\xi_i=\epsilon_i-d_i$. For adjacent $i\prec j$,
\[
 \xi_j-\xi_i=w_{ij}-d_i-d_j=-\min(d_i,d_j).
\]
In particular, $\xi_j=\xi_i-1$ when $\sigma=1$.
For the four pairs $(G,\sigma)$ with $\sigma\ne1$ we choose
\begin{equation}\label{eq:principal-phases}
\begin{array}{c|c|c}
 \mathfrak a&\epsilon_i&\xi_i=\epsilon_i-d_i\\\hline
 B_n&4-2i&-2(i-1)\ (i<n),\quad -2n+3\ (i=n)\\
 C_n&2-i\ (i<n),\quad 3-n\ (i=n)&-(i-1)\\
 F_4&(2,-1,0,-2)&(0,-2,-2,-3)\\
 G_2&(3,0)&(0,-1).
\end{array}
\end{equation}
The first column gives the type of the root system $\mathfrak a$
of the orbit sums. The elements $W_j$ belong to the simply laced
group $G$. The spectral quiver for $\mathfrak a$
is described in \cite{GHL1} when $\sigma=1$ and in
\cite[\S2.4]{GHL2} for the types in \eqref{eq:principal-phases}.
In our coordinates it has vertex set
$V=\{(i,-2k+\epsilon_i):i\in J,\ k\in\mathbb Z\}$ and arrows
\begin{equation}\label{eq:basic-quiver}
 (i,r)\longrightarrow(j,r+\kappa_{ij})\qquad(\kappa_{ij}\ne0).
\end{equation}
For $i=j$ the shift is $\kappa_{ii}=2d_i$. For $j\sim i$ we have
$\epsilon_j-\epsilon_i\equiv w_{ij}\pmod 2$, so $r-w_{ij}$ has
the required parity at $j$. The variable at each vertex is
\begin{equation}\label{eq:basic-assignment}
 x_{i,-2k+\epsilon_i}=Q_{i,k}.
\end{equation}
All vertices are mutable. We denote the cluster algebra and
the upper cluster algebra of this seed by $\OrdCl_e$ and $\U_e$,
respectively, where $e$ is the identity in the Weyl group
of $\mathfrak a$.

We give every letter of $\mathbf j$ in \eqref{eq:flat-chain} the
sign $+$ and call $\mathbf j$ a \emph{positive word}. To compare
its intervals with the spectral labels, we use the positive-word
case of \cite[(3.1)]{Qin}, with all arrows reversed.

\begin{definition*}[The interval quiver of a positive word]
The vertices are the intervals between consecutive occurrences
of each simple-root label. Between two consecutive intervals with
the same label, the arrow points from the later interval to the
earlier one. For intervals $(u,v)$ and $(u',v')$ whose labels
are adjacent in the Dynkin diagram of $G$, there is an arrow
from the first to the second when $u<u'<v<v'$. There are no
other arrows.
\end{definition*}

The letter of block $t$ corresponding to $j\in J$ is $\sigma^t(j)$.
As in Section~\ref{sec:principal}, the interval ending at this
letter has simple-root label $\sigma^t(j)$ and carries the
minor $Q_{j,t}$.

\begin{lemma}[Intervals crossing the two endpoints]\label{lem:principal-interval-offsets}
Let $(u,v)$ be the interval of $Q_{i,k}$, with simple-root label
$a=\sigma^k(i)$. Fix $j\sim i$, with $i,j$ adjacent representatives
as above. Consider the intervals whose
label $b\in O_j$ is adjacent to $a$. Exactly one crosses $u$ and
exactly one crosses $v$. Their endpoints $(u',v')$ satisfy
$u'<u<v'<v$ and $u<u'<v<v'$, respectively. The two intervals
carry $Q_{j,k+\delta^L_{ij}}$ and $Q_{j,k+\delta^R_{ij}}$,
where
\[
\begin{array}{c|cc}
 &\delta^L_{ij}&\delta^R_{ij}\\ \hline
 i\prec j&-d_i&w_{ij}-d_i\\
 j\prec i&d_j-w_{ij}&d_j.
\end{array}
\]
\end{lemma}
\begin{proof}
The endpoints lie in blocks $k-d_i$ and $k$. The letter from
$O_j$ occupies the same position in each block, so $d_i$ such
letters lie strictly between $u$ and $v$. Among their labels
exactly one, say $b$, is adjacent to $a$. If $d_j=1$, all these
letters have the same label. If $d_j>d_i$, then $d_i=1$ and
the sole intervening letter from $O_j$ is adjacent to $a$.
In the remaining case $d_i=d_j>1$, each label in $O_j$ occurs
once and the matching gives the unique neighbor of $a$.

A crossing requires one endpoint inside $(u,v)$. Thus the
left and right crossings end at the first occurrences of $b$
after $u$ and after $v$, respectively. All intervening intervals
of $b$ lie inside $(u,v)$. If $d_j=1$, the two occurrences are
$d_i$ blocks apart. Otherwise $b$ occurs only once inside $(u,v)$,
so they are $d_j$ blocks apart. Thus
$\delta^R_{ij}-\delta^L_{ij}=w_{ij}$.

If $i\prec j$, then $\sigma^{k-d_i}(j)$ is adjacent to
$a=\sigma^{k-d_i}(i)$ and occurs after $u$ in the same block.
Thus $\delta^L_{ij}=-d_i$. If $j\prec i$, then $\sigma^k(j)$
occurs before $v$ in block $k$ and next in block $k+d_j$, so
$\delta^R_{ij}=d_j$. The difference gives the other offset
in each row.
\end{proof}

In the $D_4$ example of Section~\ref{sec:principal}, with
$\sigma=(1\ 3\ 4)$ and $J=(1,2)$, the interval of $Q_{2,0}$
runs from the central letter $2$ in block $-1$ to the central
letter $2$ in block $0$. Of the three leaves, only $1$ occurs
between them. The two crossing intervals give the arrows
$Q_{1,0}\to Q_{2,0}\to Q_{1,3}$, with spectral labels $3,0,-3$
by \eqref{eq:principal-phases}.

We can now see why the choice of spectral origins works.
In both rows of Lemma~\ref{lem:principal-interval-offsets},
\[
 \delta^L_{ij}+\delta^R_{ij}=\epsilon_j-\epsilon_i,\qquad
 \delta^R_{ij}-\delta^L_{ij}=w_{ij}.
\]
Thus if $Q_{i,k}$ has spectral label $r=-2k+\epsilon_i$, the
left and right crossings have labels $r+w_{ij}$ and $r-w_{ij}$,
respectively.

\begin{proposition}[The principal seed and its exchange relations]\label{prop:principal-seed}
Let $G$ be simply laced. For $\sigma\ne1$ we use the ordered
representatives of Table~\ref{tab:root-data}. The normalized
principal minors $Q_{i,k}$, $i\in J$, $k\in\mathbb Z$, and the
interval quiver of the positive word $\mathbf j$ form a seed in $\Frac\InvRing_\sigma$ with all vertices mutable.
Labeling the vertex of $Q_{i,k}$ by $(i,-2k+\epsilon_i)$
identifies this quiver with the spectral quiver
\eqref{eq:basic-quiver}. For $j\sim i$, the offsets are
\[
 \delta^L_{ij}=\frac{\epsilon_j-\epsilon_i-w_{ij}}{2},\qquad
 \delta^R_{ij}=\frac{\epsilon_j-\epsilon_i+w_{ij}}{2}.
\]
Mutation at $Q_{i,k}$ replaces it by $Q'_{i,k}$ satisfying
\begin{equation}\label{eq:principal-exchange}
 Q_{i,k}Q'_{i,k}
 =Q_{i,k-d_i}\prod_{j\sim i}Q_{j,k+\delta^R_{ij}}
  +Q_{i,k+d_i}\prod_{j\sim i}Q_{j,k+\delta^L_{ij}}.
\end{equation}
\end{proposition}
\begin{proof}
Each letter of $\mathbf j$ ends exactly one interval, and block
$k$ contains one letter for each $i\in J$. The intervals thus
correspond bijectively to the minors $Q_{i,k}$. By
Proposition~\ref{prop:principal-torus}, these minors are
algebraically independent and generate $\Frac\InvRing_\sigma$.

By definition of the interval quiver, the intervals immediately
before and after that of $Q_{i,k}$ on the same simple root give
the arrows
\[
 Q_{i,k+d_i}\longrightarrow Q_{i,k}\longrightarrow Q_{i,k-d_i}.
\]
Both arrows increase the spectral label by $2d_i$.
For $r=-2k+\epsilon_i$ and each $j\sim i$, the left crossing
gives an arrow from $(j,r+w_{ij})$ to $(i,r)$ and the right
crossing an arrow from $(i,r)$ to $(j,r-w_{ij})$. By
Lemma~\ref{lem:principal-interval-offsets} this accounts for
all incident arrows and gives \eqref{eq:basic-quiver}.

The first monomial in \eqref{eq:principal-exchange} is the product
over outgoing arrows, and the second is the product over incoming
arrows. These are the two products of \eqref{eq:iva-mutation} in
reverse order.
\end{proof}

Formula~\eqref{eq:principal-exchange} expresses $Q'_{i,k}$ as a
quotient with denominator $Q_{i,k}$. Does this quotient extend
regularly across $Q_{i,k}=0$?

\section{Regularity after one mutation of the principal seed}\label{sec:regularity}

In this section we prove that each variable $Q'_{i,k}$ obtained by
a single mutation of the principal seed of
Proposition~\ref{prop:principal-seed} is regular even where
$Q_{i,k}=0$. We first relate the numerator of
\eqref{eq:principal-exchange} to two generalized Pl\"ucker identities.
We then prove divisibility by $Q_{i,k}$ and use
Lemma~\ref{lem:regularity-first-mutations} to deduce
$\U_e\subseteq\InvRing_\sigma$.

\subsection{Two Pl\"ucker identities and the spectral \texorpdfstring{$QQ$}{QQ}-relation}

In this subsection we apply the generalized Pl\"ucker identity at
the two ends of the interval carrying $Q_{i,k}$. Both identities
involve the same auxiliary minor. We first eliminate it to recover the exchange
numerator up to a common factor. We then use the identity at the
right endpoint to derive the spectral $QQ$-relation.

For a simple-root label $a$, the principal minor at a cut is
$q_a(F)=\Delta_{\omega_a,\omega_a}(F^{-1})$ by
\eqref{eq:highest-Q-dictionary}. The action of $F$ on
$V(\omega_a)^*$ sends a functional $\eta$ to $\eta\circ F^{-1}$.
Thus we can follow this minor through the successive steps of
\eqref{eq:flat-chain} by letting the elementary factors act on the
dual module.

We take $v_-=\phi_{\omega_a}$ as the lowest weight vector of
$V(\omega_a)^*$ and set $\phi_-(\eta)=\eta(v_{\omega_a})$.
The root string through $v_-$ consists of $v_-$ and $v_+=e_av_-$.
With $\phi_+=\phi_- f_a$, the dual action gives
\[
 v_+=-\phi_{\omega_a}\circ e_a,\qquad
 \phi_+(\eta)=-\eta(f_av_{\omega_a}).
\]
The four matrix coefficients at $F\in G$ are
\[
 q_a=\phi_-(Fv_-),\qquad r_a=\phi_+(Fv_-),\qquad
 t_a=\phi_-(Fv_+),\qquad p_a=\phi_+(Fv_+).
\]
Since $\widehat s_a v_{\omega_a}=-f_av_{\omega_a}$, these are
the minors of $F^{-1}$ in the convention of \eqref{eq:highest-minors}
with respective weight pairs
\[
 (\omega_a,\omega_a),\quad(\omega_a,s_a\omega_a),\quad
 (s_a\omega_a,\omega_a),\quad(s_a\omega_a,s_a\omega_a).
\]
We call $t_a(F)$ the \emph{companion minor} to $q_a(F)$.
Right multiplication by $y_a(c)$ fixes $q_a(F)$ and sends
$t_a(F)$ to $t_a(F)+c\,q_a(F)$, since $f_av_+=v_-$ and
$f_av_-=0$. For $SL_2$, writing the bottom row of $g_k$ as
$(P_k,Q_k)$ gives $q_1(g_k)=Q_k$ and $t_1(g_k)=P_k$.

Since $G$ is simply laced, Proposition~\ref{input:fundamental-minor-identity}
gives
\begin{equation}\label{eq:cover-plucker}
 q_a(F)p_a(F)-r_a(F)t_a(F)=\prod_{b\sim a}q_b(F),
\end{equation}
where $b$ runs over the neighbors of $a$ in the Dynkin diagram of
$G$. By \eqref{eq:elementary}, $z_a(t)^{-1}v_{\omega_a}=-f_av_{\omega_a}$.
Thus $\phi_-z_a(t)=\phi_+$ and
\[
 q_a(z_a(t)F)=r_a(F),\qquad t_a(z_a(t)F)=p_a(F).
\]
For $b\ne a$, the factor $z_b(t)$ fixes $\phi_-$, so left
multiplication by $z_b(t)$ leaves both $q_a$ and $t_a$ unchanged.

Let $u<v$ be consecutive occurrences of $a=\sigma^k(i)$, with $v$
in block $k$. By Section~\ref{sec:principal}, the three successive
intervals with this label carry the principal minors
\[
 L=q_a(F_{u-1})=Q_{i,k-d_i},\qquad
 x=q_a(F_u)=Q_{i,k},\qquad
 R=q_a(F_v)=Q_{i,k+d_i}.
\]
Since no intervening letter has label $a$, the two minors $q_a$
and $t_a$ are constant from $F_u$ to $F_{v-1}$. Thus
$q_a(F_{v-1})=x$ and $t_a(F_u)=t_a(F_{v-1})=:y$.

The product in \eqref{eq:cover-plucker} has one factor for each
neighbor of $a$, while each monomial in \eqref{eq:principal-exchange}
has just one factor from each neighboring orbit. To compare these
products, let $T$ consist of the neighbors of $a$ that occur
strictly between $u$ and $v$. We write
\[
 M_L=\prod_{b\in T}q_b(F_u),\qquad M_R=\prod_{b\in T}q_b(F_v),
 \qquad C_0=\prod_{b\sim a,\ b\notin T}q_b(F_u).
\]
By Lemma~\ref{lem:principal-interval-offsets}, $T$ contains exactly
one label from each neighboring orbit $O_j$. The intervals with
labels in $T$ crossing $u$ and $v$ give, respectively,
\[
 M_L=\prod_{j\sim i}Q_{j,k+\delta^L_{ij}},\qquad
 M_R=\prod_{j\sim i}Q_{j,k+\delta^R_{ij}}.
\]
Thus the exchange numerator in \eqref{eq:principal-exchange} is
$LM_R+RM_L$. The remaining neighbors have the same minors at
both cuts, so their product $C_0$ occurs at both endpoints.

\Needspace{10\baselineskip}
\begin{lemma}[The two endpoint identities]\label{lem:principal-endpoint-cancellation}
With the notation above, the Pl\"ucker identities at $F_u$ and
$F_v$ take the form
\[
 x\,t_a(F_{u-1})-Ly=C_0M_L,\qquad
 Ry-x\,t_a(F_v)=C_0M_R.
\]
Consequently,
\begin{equation}\label{eq:divisor-cancellation}
 C_0(LM_R+RM_L)=
 x\bigl(Rt_a(F_{u-1})-Lt_a(F_v)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
The step at $u$ gives $r_a(F_u)=L$ and $p_a(F_u)=t_a(F_{u-1})$.
At $v$ the corresponding values are $r_a(F_v)=x$ and $p_a(F_v)=y$.
Substitution in \eqref{eq:cover-plucker} gives the two identities.
Multiplication by $R$ and $L$, respectively, followed by addition,
eliminates $y$ and gives \eqref{eq:divisor-cancellation}.
\end{proof}

At $Q_{2,0}$ in the $D_4$ example of Section~\ref{sec:spectral-quiver},
the leaf $1$ gives $M_L=Q_{1,0}$ and $M_R=Q_{1,3}$, while the
other two leaves give $C_0=Q_{1,1}Q_{1,2}$.

The right endpoint identity itself gives the spectral $QQ$-relation.
We give the principal minor and its companion the same spectral
label $r=-2k+\epsilon_i$ as in Section~\ref{sec:spectral-quiver}.
With the origins \eqref{eq:principal-phases} when $\sigma\ne1$,
we write
\[
 x_{i,r}=Q_{i,k},\qquad y_{i,r}=t_i(g_k).
\]

\Needspace{9\baselineskip}
\begin{proposition}[The spectral $QQ$-relation]\label{prop:geometric-spectral-qq}
For $i\in J$ and $k\in\Z$, let $v$ be the position of
$a=\sigma^k(i)$ in block $k$. The intervals labeled $a$ that end
and begin at $v$ have spectral labels $s+d_i$ and $s-d_i$,
respectively, with midpoint $s=-2k+\xi_i$.
For $j\sim i$, let $n_{ij}=-C_{ij}=w_{ij}/d_i$ be the number of
neighbors of $a$ in $O_j$. Then the principal and companion minors satisfy
\begin{equation}\label{eq:geometric-spectral-qq}
 y_{i,s+d_i}x_{i,s-d_i}-y_{i,s-d_i}x_{i,s+d_i}
 =\prod_{j\sim i}\ \prod_{\nu=0}^{n_{ij}-1}
       x_{j,s+n_{ij}-1-2\nu}.
\end{equation}
\end{proposition}
\begin{proof}
Since $\sigma$ preserves the pinning, \eqref{eq:highest-minors}
gives $t_{\sigma(a)}(\sigma(F))=t_a(F)$, just as for $q_a$.
The two intervals contain the cuts $k\ell$ and $(k+d_i)\ell$,
respectively. Evaluating $q_a,t_a$ at $F_{k\ell}=\sigma^k(g_k)$
and $F_{(k+d_i)\ell}=\sigma^{k+d_i}(g_{k+d_i})$ gives
\[
 (x_{i,s+d_i},y_{i,s+d_i})=(x,y),\qquad
 (x_{i,s-d_i},y_{i,s-d_i})=(R,t_a(F_v)).
\]
Thus the left side is $Ry-x\,t_a(F_v)=C_0M_R$ by
Lemma~\ref{lem:principal-endpoint-cancellation}.

Each $O_j$ with $j\sim i$ contributes $n_{ij}$ factors to $C_0M_R$.
By Lemma~\ref{lem:principal-interval-offsets} and the calculation
following it, the factor in $M_R$ has spectral label $s+d_i-w_{ij}$.
If $n_{ij}=1$, this is $s$. Otherwise $d_i=1$ and $d_j=n_{ij}$.
The $n_{ij}$ intervals from $O_j$ containing the cut after $v$ end
in consecutive blocks. Since the labels in $O_j$ occur cyclically,
the sole label from $O_j$ between $u$ and $v$ recurs last. Its
interval contributes to $M_R$ and the others to $C_0$. Moving
back one block increases the spectral label by two. Starting
from the last block, we obtain
$s+1-n_{ij},s+3-n_{ij},\ldots,s+n_{ij}-1$.
\end{proof}

\subsection{Cancellation along the divisor \texorpdfstring{$Q_{i,k}=0$}{Q(i,k) = 0}}

In this subsection we first deduce from \eqref{eq:divisor-cancellation}
that $x=Q_{i,k}$ divides $LM_R+RM_L$ in $\R_\sigma$. We then use
horizontal torus weights to show that $x$ does not divide the
quotient $Q'_{i,k}$. These two facts allow us to apply
Lemma~\ref{lem:regularity-first-mutations} to the principal seed.

\Needspace{9\baselineskip}
\begin{theorem}[Regularity of the principal upper cluster algebra]\label{thm:upper-embedding}
Let $G$ be simply laced. We use either $\sigma=1$ with any Coxeter
order or one of the triples $(G,\sigma,J)$ in
Table~\ref{tab:root-data}. For each $i\in J$ and $k\in\Z$, mutation
of the initial principal seed at $Q_{i,k}$ gives a function
$Q'_{i,k}\in\InvRing_\sigma$ relatively prime to $Q_{i,k}$ in the
full coordinate ring $\R_\sigma$. Consequently,
\[
 \OrdCl_e\subseteq\U_e\subseteq\InvRing_\sigma
 \quad\text{in }\Frac\InvRing_\sigma.
\]
\end{theorem}
\begin{proof}
By the reconstruction in Proposition~\ref{prop:frame-ring}, we may
use $W_{-k}$ as the initial group coordinate and keep all Steinberg
parameters. By \eqref{eq:principal-minors},
\[
 x=Q_{i,k}=\omega_i(R_{-k})^{-1}\Delta_{\omega_i,\omega_i}(W_{-k}).
\]
The first factor is a nonzero scalar. By
Proposition~\ref{input:prime-fundamental-minors} and the paragraph
following it, $x$ is prime in $\R_\sigma$. Distinct initial
variables are nonassociate by algebraic independence
(Proposition~\ref{prop:principal-torus}) and the equality
$\R_\sigma^\times=\C^\times$.

Each factor of $C_0$ belongs to an interval with label different
from $a=\sigma^k(i)$, so by Section~\ref{sec:principal} it is an
initial variable distinct from $x$. Hence $x\nmid C_0$, and
\eqref{eq:divisor-cancellation} gives $x\mid LM_R+RM_L$ in $\R_\sigma$.
The quotient $Q'_{i,k}=(LM_R+RM_L)/x$ is regular and, as a rational
function of the principal minors, invariant under the horizontal
action of $N_-$. Hence $Q'_{i,k}\in\InvRing_\sigma$.

It remains to exclude a second factor of $x$ in the numerator.
By the observation after \eqref{eq:flat-chain}, $h\in H$ acts at
every cut by $F_p\mapsto F_ph$, so $q_b(F_ph)=\omega_b(h)^{-1}q_b(F_p)$.
Thus $x,L,R$ have weight $-\omega_a$, and $M_L,M_R$ have weight
$-\sum_{b\in T}\omega_b$. The exchange gives $Q'_{i,k}$ this same
weight. Its numerator is nonzero by algebraic independence.
If $x\mid Q'_{i,k}$ in $\R_\sigma$, then
$Q'_{i,k}/x$ would be a nonzero regular invariant of weight
$\omega_a-\sum_{b\in T}\omega_b$. Since $a\notin T$, this weight
has coefficient $1$ at $\omega_a$, whereas all horizontal weights
of $\InvRing_\sigma$ are antidominant by \eqref{eq:basic-affine}.
This contradiction proves that $x$ and $Q'_{i,k}$ are relatively prime.

Lemma~\ref{lem:regularity-first-mutations} now applies in $\R_\sigma$.
Every $f\in\U_e$ is regular, and its initial Laurent expansion
is horizontally $N_-$-invariant. Thus $f\in\InvRing_\sigma$.
The inclusion $\OrdCl_e\subseteq\U_e$ follows from
Proposition~\ref{input:laurent-phenomenon} and its finite-support
extension.
\end{proof}

At the long root of the $B_2$ spectral seed we can see directly
why the exchange numerator is divisible by $Q_{1,k}$. Here
$G=SL_4$, $\sigma$ interchanges roots $1$ and $3$, and $J=(1,2)$.
The label $\sigma^k(1)$ occurs in blocks $k-2$ and $k$. Its only
neighbor, $2$, occurs between these two letters, so $C_0=1$.

At a fixed site $k$ write $X=g_k$, $Y=X^{-1}$ and
$m_{ab}=\det X_{\{a,b\},\{3,4\}}$ for $a<b$. The exchange at
$Q_{1,k}=Y_{11}$ is
\[
 Q_{1,k}Q'_{1,k}=Q_{1,k+2}Q_{2,k-2}+Q_{1,k-2}Q_{2,k}.
\]
The complementary minor formula gives $Q_{2,k}=m_{34}$.
Since $\sigma$ preserves the pinning, it sends
$a_j=z_1(\theta_{1,j})z_2(\theta_{2,j})$ to
$\sigma(a_j)=z_3(\theta_{1,j})z_2(\theta_{2,j})$.
Applying \eqref{eq:frame-recurrence} twice and using $\sigma^2=1$ gives
\[
 g_{k-2}=a_{k-2}\sigma(a_{k-1})X,\qquad
 g_{k+2}^{-1}=Ya_k\sigma(a_{k+1}).
\]
Taking the corresponding minors, we obtain
\[
 Q_{1,k+2}=\theta_{1,k}Y_{11}+Y_{12},\qquad
 Q_{1,k-2}=-Y_{14},\qquad Q_{2,k-2}=m_{23}.
\]
Why is the numerator divisible by $Y_{11}$? Since $YX=1$, we have
\[
 0=X_{34}(YX)_{13}-X_{33}(YX)_{14}
  =Y_{11}m_{13}+Y_{12}m_{23}-Y_{14}m_{34}.
\]
The numerator is therefore $Y_{11}(\theta_{1,k}m_{23}-m_{13})$,
so $Q'_{1,k}=\theta_{1,k}m_{23}-m_{13}$ is regular.

To prove the reverse inclusion $\InvRing_\sigma\subseteq\U_e$,
we will compare the principal seed for the twisted word
$(\sigma^kJ)_{k\in\Z}$ with the seed for a repeated Coxeter word
on the same simply laced group.

\section{Polynomial refactorization and changes of cluster seed}
\label{sec:word-changes}\label{sec:fr-blocks}

In this section we compare the twisted and untwisted constructions
on the same simply laced group. We first use local changes of word
to refactor finite blocks while keeping the group elements at both
ends fixed. We then
identify the cluster algebras and upper cluster algebras of the two
bi-infinite words.

The finite word moves also occur in the study of braid varieties
\cite{BraidVarieties} and in the cluster structures on double
Bott--Samelson cells \cite[\S3]{Qin}. For two reduced words of
the same Weyl group element, the corresponding seed changes
identify the abstract cluster algebras \cite[Theorem~3.4]{GHL2}.
The proof in \cite[\S5 and Appendix~A]{GHL2} uses explicit
mutation sequences for braid relations. An alternative reduction
to simply laced type is outlined in \cite[Remark~3.5]{GHL2}.
Since the labels depend on the word and the cuts, our comparison
also keeps track of the group elements and the section parameters
that realize the variables.

\subsection{Chamber minors for words with positive and negative letters}

In this subsection we extend the positive word to a signed word
and define its chamber functions. We then describe the intervals
that index these functions and the exchange matrix determined by
their intersections.

The principal minors of the positive word are invariant under the
horizontal \(N_-\)-action. To obtain functions that can distinguish
points on the same orbit, we allow the vector in a matrix coefficient
to vary. We record the changes of vector by inserting finitely many
negative letters into the positive word of \eqref{eq:flat-chain}.
At position \(p\) the letter \(j_p\) has root \(a_p=|j_p|\) and
sign \(\varepsilon_p=\operatorname{sgn}(j_p)\).

Deleting the negative letters takes the cut immediately after \(p\)
to a cut in the positive word. Let \(F(p)\) be the value of the
chain \eqref{eq:flat-chain} at that cut. Each positive letter records
one step between successive block values \(h_k=\sigma^k(g_k)\) and
\(h_{k+1}\). A negative letter leaves \(F\) unchanged and appends
its inverse lift on the right of the product \(K\) of the previous
inverse lifts. The chamber function at the cut after \(p\) is thus
\begin{equation}\label{eq:fr-signed-functions}
 K(p)=\prod_{\substack{q\le p\\j_q<0}}^{\longrightarrow}
             \dot s_{|j_q|}^{-1},\qquad
 X_p=q_{a_p}\bigl(F(p)K(p)\bigr).
\end{equation}
The product is in increasing order of position and is the identity
before the first negative letter. The highest-weight formula is
\begin{equation}\label{eq:fr-highest-signed}
 X_p=\Delta_{\omega_{a_p},\omega_{a_p}}
           \bigl(K(p)^{-1}F(p)^{-1}\bigr).
\end{equation}
We write \(p^+=\min\{q>p:a_q=a_p\}\). Between the cuts immediately
after \(p\) and immediately before \(p^+\), every letter has root
different from \(a_p\). A positive letter then fixes the lowest
covector and a negative letter fixes the lowest vector. The matrix
coefficient is therefore constant between the two cuts. We index
\(X_p\) by the left endpoint of the interval \((p,p^+)\), whereas
the block index of the principal minor in the positive word is
that of the right endpoint. For example, in the untwisted positive
word, if \(p\) is the occurrence of \(i\) in the step from \(g_k\)
to \(g_{k+1}\), then \(p^+\) lies in the next step and
\(X_p=Q_{i,k+1}\).

For \(p<q\), Qin's signed-word matrix \cite[(3.1)]{Qin} has entries
\begin{equation}\label{eq:fr-signed-matrix}
 b^{\mathrm Q}_{pq}=
 \begin{cases}
 \varepsilon_q,&q=p^+,\\
 \varepsilon_q\widehat A_{a_p a_q},&
     p<q<p^+<q^+,\quad\varepsilon_{p^+}=\varepsilon_q,\\
 \varepsilon_q\widehat A_{a_p a_q},&
     p<q<q^+<p^+,\quad\varepsilon_q=-\varepsilon_{q^+},\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
Skew-symmetry determines the remaining entries. In
\(B=-B^{\mathrm Q}\) a positive entry \(b_{pq}\) gives an arrow
\(p\to q\). In a positive word there is
an arrow \(p^+\to p\). Two intervals on adjacent roots are joined
by \(p\to q\) when \(p<q<p^+<q^+\). Since each root recurs
with bounded gaps, every vertex has finite degree.

At each end of a finite segment we retain the interval of each
root containing the cut. An interval containing both cuts is retained
only once. These variables are frozen for the finite calculation,
so their rows still enter the internal exchange columns. In the
infinite seed the same vertices are mutable.

\subsection{Braid moves and exchanges}

In this subsection we compare exchange matrices and coefficients on
either side of a braid move. We first compute the exchange in $SL_3$
and then extend the identity to $G$ through a rank-two Levi
subgroup.

\begin{citedresult}\textup{\cite[\S3.2(2)--(3)]{Qin}} 
\label{input:signed-word-moves}
For the matrix \eqref{eq:fr-signed-matrix} of a finite signed
word in simply laced type, interchanging two letters of opposite
signs at unequal roots changes only the vertex labels. At the same
root it gives mutation at the interval between the two letters.
A commutation of two same-sign letters gives only a relabeling.
A same-sign braid \(aba\leftrightarrow bab\) at adjacent roots
gives mutation at the single interval internal to the altered
subword and a relabeling. Boundary intervals are matched by their
root and cut, and the matrix rule includes their rows.
\end{citedresult}

Reversing all the letter signs reverses the matrix, and matrix
reversal commutes with mutation. The same matrix rule therefore
applies to negative braids. For the chamber functions, the following
restriction property reduces both signs to the same pinned
rank-two subgroup.

For adjacent roots \(a,b\) in a simply laced diagram, let \(L\)
be the Levi subgroup generated by \(H\) and the root subgroups for
\(\pm\alpha_a,\pm\alpha_b\). Write \(U^+\) and \(U^-\) for the
unipotent radicals of the opposite standard parabolics with Levi
factor \(L\).

\begin{lemma}\label{lem:signed-coefficients-levi}
For \(M=u_+lu_-\in U^+LU^-\), \(g,h\in L\) and \(i\in\{a,b\}\)
we have
\[
 q_i(gMh)=q_i(glh).
\]
Fix finitely many coefficients \(c_\nu(M)=q_{i_\nu}(g_\nu M h_\nu)\)
with \(g_\nu,h_\nu\in L\) and \(i_\nu\in\{a,b\}\).
Suppose a polynomial identity over \(\C\) in these coefficients
is homogeneous separately in the two families \(i_\nu=a\) and
\(i_\nu=b\). If it holds on \([L,L]\simeq SL_3\), it holds on \(G\).
\end{lemma}
\begin{proof}
The group $L$ normalizes $U^+$ and $U^-$, so
\[
 gMh=(gu_+g^{-1})(glh)(h^{-1}u_-h).
\]
The first factor fixes the lowest coefficient covector and the last
fixes the lowest-weight vector. This gives $q_i(gMh)=q_i(glh)$.
The two lowest weights pair with the simple coroots of the
derived group as $(-1,0)$ and $(0,-1)$. Their lowest-weight
vectors therefore generate its two fundamental modules.
We can write $l=zl_0$ with $z$ central in $L$ and $l_0\in[L,L]$.
The center acts on the two modules by characters $\chi_a,\chi_b$,
so $c_\nu(zl_0)=\chi_{i_\nu}(z)c_\nu(l_0)$. Every term of a
polynomial of bidegree $(d_a,d_b)$ acquires the same factor
$\chi_a(z)^{d_a}\chi_b(z)^{d_b}$. Vanishing on $[L,L]$ thus
implies vanishing on $L$. By the first assertion the polynomial
then vanishes on $U^+LU^-$, and by regularity it vanishes on the
closure of this dense subset, namely $G$.
\end{proof}

For a braid of either sign put \(M=F_{\rm right}K_{\rm left}\in G\),
using the two cuts at the ends of the braid. By
Lemma~\ref{lem:signed-coefficients-levi} we can check the following
coefficient identities on the pinned \(SL_3\). There \(M_{ij}\)
denotes an entry of \(M\) and \(D_{I,J}\) its minor with rows \(I\)
and columns \(J\) in increasing order.

\begin{lemma}
\label{lem:signed-word-rank-two-exchanges}
For adjacent simply laced roots \(a,b\), the positive braid
\(aba\leftrightarrow bab\) satisfies
\begin{equation}\label{eq:fr-polynomial-braid}
 z_a(u)z_b(v)z_a(w)=z_b(w)z_a(uw-v)z_b(u).
\end{equation}
The old and new internal functions satisfy the exchanges
\[
 \begin{aligned}
 \text{negative braid}\qquad
 D_{23,13}M_{32}&=D_{23,23}M_{31}+D_{23,12}M_{33},\\
 \text{positive braid}\qquad
 D_{13,23}M_{23}&=D_{23,23}M_{13}+D_{12,23}M_{33}.
 \end{aligned}
\]
The factors on the right are the functions at the endpoint cuts. The two
identities hold for the corresponding matrix coefficients in \(G\).
\end{lemma}

\begin{proof}
Direct multiplication of the pinned matrices
\[
 z_1(t)=
 \begin{pmatrix}t&-1&0\\1&0&0\\0&0&1\end{pmatrix},
 \qquad
 z_2(t)=
 \begin{pmatrix}1&0&0\\0&t&-1\\0&1&0\end{pmatrix}
\]
in the \(SL_3\) subgroup proves \eqref{eq:fr-polynomial-braid}.
The map \((u,v,w)\mapsto(w,uw-v,u)\) is a polynomial involution.
Thus a positive braid preserves the endpoint group elements for every
choice of the surrounding letters. For a negative braid the
inverse reflection lifts satisfy the same braid relation, so the
negative prefix at the right endpoint is also preserved.

In a negative \(121\leftrightarrow212\) move the inverse lifts act
on the columns of \(M\). They give \(D_{23,13}\) for the old internal
coefficient and \(M_{32}\) for the new one. Expanding the products
of endpoint coefficients gives
\[
 (M_{22}M_{33}-M_{23}M_{32})M_{31}
 +(M_{21}M_{32}-M_{22}M_{31})M_{33}
 =D_{23,13}M_{32}.
\]
For a positive move the elementary factors act on the rows.
The internal coefficients are \(D_{13,23}\) and \(M_{23}\), so
transposing the preceding identity gives the required formula.
In both cases the products on the right pair interval functions
at the two cuts. Their signs follow from the pinned matrices in
\eqref{eq:elementary} and the inverse lifts for negative letters
in \eqref{eq:fr-signed-functions}.

Each term in the two identities contains one fundamental
coefficient for $a$ and one for $b$.
Lemma~\ref{lem:signed-coefficients-levi} therefore extends both
identities from the pinned $SL_3$ subgroup to $G$.
\end{proof}

\begin{lemma}\label{lem:fr-block-chambers}
A finite sequence of commutations, simply laced braid moves among
letters of one sign, and interchanges of adjacent letters of opposite
sign replaces the interval functions by the corresponding mutations
and a relabeling. Mutations take place only at intervals internal to
the changed subword. Functions at its end cuts are fixed. Positive
braids induce polynomial changes of the group coordinates, including
inside a word that is not reduced.
\end{lemma}

\begin{proof}
For nonadjacent roots the elementary factors commute, and each
rank-one subgroup fixes the other root's lowest vector and covector.
Exchanging two such letters merely relabels the intervals.
For a same-sign braid at adjacent roots,
Lemma~\ref{lem:signed-word-rank-two-exchanges} supplies the
exchange identity and the polynomial reparametrization of the
positive factors.
For opposite signs at unequal roots, one letter changes the
matrix on the left and the other changes the vector on the right.
Each fixes the vector or covector used by the other, so their
interchange preserves the interval functions.

For a pair \((+a,-a)\), the adjacent group values satisfy
\(F_0=z_a(t)F_1\). Here \(K\) denotes the negative prefix before the pair.
At the internal cut of the original pair the matrix is \(M=F_1K\),
so the variable is \(q_a(M)\). After the interchange the matrix
at this cut is \(z_a(t)M\dot s_a^{-1}\). The identities
\(\dot s_a^{-1}v_-=v_+\) and \(\phi_-z_a(t)=\phi_+\) identify
its coefficient with \(p_a(M)\). The two outside cuts give
\(r_a(M)\) and \(t_a(M)\). Thus \eqref{eq:cover-plucker} reads
\begin{equation}\label{eq:fr-mixed-flip}
 q_a(M)p_a(M)=r_a(M)t_a(M)+\prod_{b\sim a}q_b(M).
\end{equation}
For the reverse interchange \((-a,+a)\) the same identity exchanges
the roles of \(p_a(M)\) and \(q_a(M)\). In both directions the
functions at the exterior cuts are unchanged.

In each of the three exchanges, the two monomials come from the
positive and negative entries of the mutation column in
\eqref{eq:fr-signed-matrix}. Proposition~\ref{input:signed-word-moves}
identifies the exchange matrix after the move.
To apply the mutation rule for a finite seed we enlarge the interval until
it contains the moved letters and all affected neighbors in its
interior. This retains the rows at the two original cuts.
Outside the larger interval the crossing rule is unchanged,
and the corresponding vertices are not neighbors of the
mutation vertex, so matrix mutation leaves their entries
unchanged as well. Composition gives the claim for any finite
sequence of moves.
\end{proof}

\subsection{Refactorization between two expressions for the longest element}

Here we group the successive translates of $J$ and the repetitions
of a bipartite Coxeter word into blocks representing the longest
element. We then equate the block products to obtain a polynomial
change of parameters that preserves the group elements at both ends.

For the four pairs of Table~\ref{tab:root-data}, the Coxeter number
\(h\) is even. A bipartite Coxeter word \(c_0\) therefore gives
the reduced word \(c_0^{h/2}\) for \(w_0\) by
Proposition~\ref{input:ordinary-coxeter-prefix}. Its length is
\(N=|\Phi_+(G)|\).
For any ordered choice \(J\) of one representative from each orbit,
Lemma~\ref{lem:fr-root-block} gives a reduced expression for \(w_0\)
by concatenating \(m=N/|J|\) consecutive translates of \(J\).
We use the inverse group coordinates \eqref{eq:frame-dictionary}
and suppress the fixed Cartan twist \(Z\) in the notation for the
two spaces.

\begin{proposition}
\label{prop:fr-polynomial-transfer}
Let \((G,\sigma)\) be one of the four pairs in
Table~\ref{tab:root-data}, and let \(J\) be any ordered set of
representatives of the simple-root orbits. In the chain
\(h_k=\sigma^k(g_k)\), place cuts at the values \(h_{bm}\),
\(b\in\Z\). Each block between consecutive cuts has \(N\) letters.
Replacing its word by \(c_0^{h/2}\) while keeping the two endpoint
values fixed gives a horizontal \(G\)-equivariant polynomial
isomorphism
\begin{equation}\label{eq:fr-polynomial-transfer}
 \Phi:\Wr_\sigma^{\mathrm{full}}
       \xrightarrow{\ \sim\ }\Wr^{\mathrm{full}}(G,c_0),
\end{equation}
where the target is the scheme of untwisted universal \(q\)-Wronskians
for \((G,c_0)\). The map preserves \(h_0=g_0\). Each coordinate in either
direction depends on only finitely many coordinates. Pullback
identifies the full coordinate rings and the subrings of horizontal
\(N_-\)-invariants over \(\C\).
\end{proposition}

\begin{proof}
A reduced word \(\mathbf b=(b_1,\ldots,b_N)\) for \(w_0\)
gives the product \(P_{\mathbf b}(t)=z_{b_1}(t_1)\cdots z_{b_N}(t_N)\).
Moving its reflection lifts to the right produces the ordered
root subgroups for the roots
\(s_{b_1}\cdots s_{b_{j-1}}(\alpha_{b_j})\),
\(1\le j\le N\). They enumerate all positive roots, and their
ordered multiplication is a polynomial isomorphism onto \(N_+\).
The final lift \(\dot w_0\) is independent of the reduced word.
Thus \(P_{\mathbf b}\) is a polynomial isomorphism
\(\mathbb A^N\to N_+\dot w_0\). If \(\mathbf d\) is the word
\(c_0^{h/2}\), the unique parameters in the new word are
\(P_{\mathbf d}^{-1}(P_{\mathbf b}(t))\). This transition and its
reverse are polynomial. Equivalently, a sequence of braid moves
joining the two reduced words realizes the transition by
\eqref{eq:fr-polynomial-braid} and commutations.

At each interior cut we recover the new group element by
multiplying the original group element at the right endpoint on the left by
the product of the new factors from that cut to the right end.
At the left endpoint this product is the whole block. Since
\(P_{\mathbf d}(t')=P_{\mathbf b}(t)\), the left endpoint is
also fixed and adjacent blocks agree at their common cut.
Grouping the factors into copies of \(c_0\) gives the untwisted
sequence with \(g_0\) unchanged. The reverse transition recovers
all original factors and intermediate group elements. In either
direction, each output uses only one endpoint group element and
finitely many parameters.

The dependence on the group element at the right endpoint makes
the comparison equivariant. Horizontal right multiplication by \(h'\in G\)
fixes the ratios of successive group elements and hence the block
parameters. It multiplies each reconstructed group element on the
right by \(h'\).
Equivariance of the isomorphism and its inverse now identifies the
horizontal invariant rings as well as the full coordinate rings.
\end{proof}

In the \(D_4\) example with triality, six successive translates of
\(J=(1,2)\) give twelve letters, a reduced word for \(w_0\).
Between \(h_0\) and \(h_6\) the new word consists of three copies
of the four-letter Coxeter word \(c_0\).

\subsection{Simultaneous changes on infinitely many blocks}

Here we justify simultaneous refactorization of the bi-infinite
word. We then identify the finitely many blocks and boundary rows
needed to compare a given Laurent expression and mutation sequence.

A cut interval retains its function during the refactorization,
but its variable may enter an exchange inside a block. We write
\(B_0\) for the intervals containing a cut and \(V_b\) for those
lying entirely inside block \(b\). The set \(D_b\) consists of
\(V_b\) and its neighbors in \(B_0\), whose rows we retain in
the calculation.

\begin{lemma}
\label{lem:locally-finite-block-mutations}
We assume that all vertices of a locally finite seed \(\Sigma\)
are mutable, with partition \(B_0\sqcup\bigsqcup_{b\in I}V_b\).
Each \(V_b\) is finite, and no edge joins two distinct blocks
\(V_b\). Each vertex of \(B_0\) is adjacent to only finitely many
blocks. For each \(b\), the set
\(B_b\subset B_0\) consists of the neighbors of \(V_b\), and
\(D_b=V_b\cup B_b\). Under these hypotheses, a prescribed finite sequence of mutations
and a final relabeling in each \(V_b\), with the boundary labels
fixed, gives a locally finite seed \(\Sigma'\) with the same
rational function field as the original seed \(\Sigma\).
\end{lemma}

\begin{proof}
A mutation in \(V_b\) changes only entries with both indices in
\(D_b\), since every new edge joins two neighbors of the mutation
vertex. In particular, \(V_b\) acquires no neighbors outside
\(D_b\), and mutations in distinct interiors commute. If two
blocks share boundary vertices, both can change entries between
these vertices. Such entries never enter the interior mutation
columns, so the two corrections simply add.

Each boundary vertex belongs to only finitely many \(D_b\), and
each \(D_b\) is finite. Thus every row of the new matrix is
well defined and still has finite support. Each new variable
in \(V_b\) is a rational function of the coordinates in \(D_b\).
Any finite set of new variables already occurs after changing
finitely many blocks, and hence is algebraically independent.
Reversing the change in a single block expresses its original
variables in the new family. The two families therefore generate
the same rational function field.
\end{proof}

A subsequent mutation at a cut vertex can involve several blocks.
Let \(E\) index the variables we want to compare and \(M\) the
vertices at which we intend to mutate. For the latter we need the
complete exchange columns, including the rows of the cut variables.
This explains the two conditions on the choice of blocks below.

\begin{lemma}\label{lem:finite-comparison-of-columns}
Under the hypotheses of Lemma~\ref{lem:locally-finite-block-mutations},
each pair of finite vertex sets \(E\) and \(M\) determines a seed
\(\Sigma_0\) obtained from \(\Sigma\) by making the prescribed changes in precisely the blocks with
\(V_b\cap E\ne\varnothing\) or \(D_b\cap M\ne\varnothing\).
There is a finite set \(J_0\supseteq E\cup M\) with the following
property. After the same finite mutation sequence supported in \(M\)
is applied to \(\Sigma_0\) and \(\Sigma'\), their \(J_0\)-coordinates
coincide. These coordinates are algebraically independent and
generate \(\C(x_j:j\in J_0)\).
\end{lemma}

\begin{proof}
The finite set \(J_0\) consists of \(E\), \(M\),
the selected \(D_b\), and the original neighbors in \(B_0\) of
vertices of \(M\). The \(J_0\)-coordinates of \(\Sigma_0\)
and \(\Sigma'\) coincide, since each interior vertex in \(J_0\)
belongs to a selected block and the boundary variables agree.
The selected changes and their inverses use only coordinates
in \(J_0\), so the common family generates the original
subfield \(K_0=\C(x_j:j\in J_0)\).

The full mutation columns at \(M\) also agree because no omitted
block changes an entry incident to \(M\). Their supports lie in
\(J_0\), which contains all original neighbors of \(M\) as well
as any neighbors added within the selected \(D_b\). Both properties
persist throughout a finite mutation sequence supported in \(M\).
In fact, if \(k\in M\) is mutated, then for \(u,j\ne k\) with
\(j\in M\) the new entry is
\[
 b'_{uj}
 =b_{uj}+[b_{uk}]_+[b_{kj}]_+
           -[-b_{uk}]_+[-b_{kj}]_+ .
\]
If \(u\notin J_0\), then \(b_{uj}=b_{uk}=0\), so no new entry
appears outside \(J_0\). All terms on the right come from columns
\(j\) and \(k\), which agree in both seeds. Entries with index
\(k\) merely change sign. Thus the full columns continue to agree.
The exchange at \(k\) and its inverse use only the common
\(J_0\)-coordinates. Thus the new families on \(J_0\) coincide,
remain algebraically independent and still generate \(K_0\).
\end{proof}

\begin{lemma}\label{lem:fr-finite-support}
Under the hypotheses of Lemma~\ref{lem:finite-comparison-of-columns},
the two seeds, with the vertices of \(B_0\) mutable in both, satisfy
\begin{equation}\label{eq:fr-finite-support}
 \OrdCl(\Sigma')=\OrdCl(\Sigma),\qquad
 \U(\Sigma')=\U(\Sigma).
\end{equation}
These equalities hold even if no single finite mutation sequence
performs all the prescribed changes of blocks.
\end{lemma}

\begin{proof}
For \(f\in\U(\Sigma)\) we fix a finite mutation sequence
\(\tau\) starting at \(\Sigma'\). We apply
Lemma~\ref{lem:finite-comparison-of-columns} with \(M\) the
vertices mutated by \(\tau\) and \(E\) the indices in the
initial Laurent expansion of \(f\) in \(\Sigma\). In particular,
\(f\in K_0=\C(x_j:j\in J_0)\).

The seed \(\tau\Sigma_0\) is reached from \(\Sigma\) by finitely
many mutations and relabelings, so \(f\) is Laurent there.
Since its \(J_0\)-coordinates generate \(K_0\), the restriction
identity \eqref{eq:laurent-restriction} expresses \(f\) using
only these coordinates. They agree with the corresponding
coordinates of \(\tau\Sigma'\). Since \(\tau\) was arbitrary,
\(\U(\Sigma)\subseteq\U(\Sigma')\). The reverse block changes
also have finite incidence, as each acts within the same finite
\(D_b\). They give the opposite inclusion.

For the cluster algebra, a variable at vertex \(v\)
of \(\tau\Sigma'\) requires only \(E=\{v\}\).
Lemma~\ref{lem:finite-comparison-of-columns} realizes the
variable at the same vertex in
\(\tau\Sigma_0\), hence in \(\OrdCl(\Sigma)\). Reversing all
block changes proves the converse inclusion.
\end{proof}

Every simple root occurs in each block of
Proposition~\ref{prop:fr-polynomial-transfer}, so an interval
crosses at most one cut. Intervals in distinct interiors are
disjoint and have no common endpoint. By
\eqref{eq:fr-signed-matrix} no arrow joins such interiors, and
each cut interval meets only its two neighboring blocks.
Lemma~\ref{lem:fr-block-chambers} realizes each block change by
interior mutations and fixes the cut functions. These are exactly
the conditions for \eqref{eq:fr-finite-support}. If a finite
region contains all negative letters, we may include its interior
in \(B_0\) and apply the same argument to the positive blocks
on either side.

\subsection{Independence of the Coxeter ordering in the untwisted case}

In this subsection we show that the cluster and upper cluster
algebras in the untwisted construction are independent of the
Coxeter ordering. We first compare \(h\) repetitions of each Coxeter
word in the positive Artin monoid, where \(h\) is the Coxeter number.
We then refactor all blocks, keeping \(g_0\) fixed.

The positive Artin monoid is generated by symbols indexed by the simple
reflections, with the braid relations and without the relations \(s_i^2=1\).
By the word property, each reduced expression for \(w_0\)
represents the same element \(\Delta\) in this monoid.

\begin{citedresult}\textup{\cite[Lemma~2.6.6(5)]{STW}} 
\label{input:positive-coxeter-powers}
If \(c\) is a Coxeter word and \(h\) is its Coxeter number, then
\(c^h=\Delta^2\) in the positive Artin monoid. The
\(h\)th powers of any two Coxeter words for the same finite Weyl
group are connected by positive braid moves.
\end{citedresult}

\begin{lemma}\label{lem:dec-coxeter}
Suppose that \(G\) is simply laced and that \(c,c'\) are Coxeter
words for its Weyl group \(W(G)\). There is a horizontal
\(G\)-equivariant polynomial isomorphism of the two spaces of
universal $q$-Wronskians that preserves \(g_0\).
Its pullback identifies the cluster algebras and upper cluster
algebras of the principal seeds. Each output coordinate in either direction
depends on only finitely many input coordinates.
\end{lemma}

\begin{proof}
The two \(h\)th powers represent the same element \(\Delta^2\)
of the positive Artin monoid by Proposition~\ref{input:positive-coxeter-powers}.
Thus positive braid moves suffice to pass from \(c^h\) to \((c')^h\)
even though these expressions are not reduced in \(W(G)\).
Both words have \(rh=2|\Phi_+(G)|\) letters, where \(r\) is
the rank. We partition the two bi-infinite words into blocks
of this common length, taking \(g_0\) as a cut. By
Lemma~\ref{lem:fr-block-chambers}, the chosen moves act on each
block by polynomial changes of its factors preserving the block
product. The moves therefore fix both endpoint group elements,
and reconstruction in the interior commutes with common right
multiplication. The reverse moves give the inverse on each
finite block.

Every simple root occurs in every block, so the cut intervals
and the disjoint interiors satisfy the hypotheses of
Lemma~\ref{lem:fr-finite-support}. The resulting equivariant
isomorphism thus identifies both the cluster algebras and the
upper cluster algebras of the two words.
\end{proof}

\paragraph{Independence of the braid moves.}
For fixed cuts, the polynomial isomorphism in
Lemma~\ref{lem:dec-coxeter} is independent of the sequence of
braid moves. Indeed, by Proposition~\ref{input:positive-coxeter-powers}
we may first transform each block into two consecutive reduced
expressions for $w_0$. By the proof of
Proposition~\ref{prop:fr-polynomial-transfer}, each expression
parametrizes $N_+\dot w_0$ uniquely. The block product is therefore
\[
 n_1\dot w_0 n_2\dot w_0
   = n_1(\dot w_0n_2\dot w_0^{-1})\dot w_0^2,
 \qquad n_1,n_2\in N_+ .
\]
The factor in parentheses belongs to $N_-$. Since $N_+\cap N_-=\{1\}$,
the product determines both $n_1$ and $n_2$. The braid moves
are invertible and preserve the product, so the parameters in
any fixed terminal word are uniquely determined as well.

\section{The decorated coordinate ring for simply laced groups}\label{sec:dec-upper}

In this section we first show that the functions Laurent in every
principal cluster chart form the ring of horizontal \(N_-\)-invariants.
We then prove that every such function is a polynomial in cluster
variables. In each case we start with the untwisted construction for
a simply laced group and pass to the prescribed twists by polynomial
refactorization.

\subsection{The upper cluster algebra of the principal seed}\label{subsec:band-identification}

In this subsection we identify the band coordinates of \cite{FL}
with the principal seed. We then check that the identification
extends to every Laurent chart reached by mutation.

Since \(g_0=W_0^{-1}\), inversion carries the left action on
\(W_0\) to the right action on \(g_0\). Thus
\[
 \InvRing_\sigma={}^{N_-}\C[G_{W_0}]
       \otimes\C[\theta_{i,k}:i\in J,\ k\in\Z]
    =\C[G_{g_0}]^{N_-}\otimes\C[\theta_{i,k}:i\in J,\ k\in\Z]
\]
under Proposition~\ref{prop:highest-dictionary}.

Suppose first that \(G\) is simply laced and \(\sigma=1\). In the
band coordinates the unipotent group acting on the right is
\(N_+\). Accordingly, set \(g_s^+=g_s\dot w_0\). Then
\(g_s^+(g_{s+1}^+)^{-1}=g_sg_{s+1}^{-1}\in\Sigma_c\), and
\(\dot w_0^{-1}N_-\dot w_0=N_+\) identifies the two right actions.
Write \(R_c\) for the coordinate ring of the space of these bands
\((g_s^+)_{s\in\Z}\).

To identify the principal minors in the two conventions we need
the opposition involution \(\nu\), defined by
\(w_0\omega_i=-\omega_{\nu(i)}\), and a shift depending on \(i\).
The following gluing identity determines that shift. Here \(h\) is
the Coxeter number. The simple lifts used in \cite[\S2.1]{FL}
are our \(\dot s_i\), so the generalized minors of that paper
are the dotted minors of \eqref{eq:section-minors}.

\begin{citedresult}
\label{prop:external-untwisted-gluing}
For a simply laced \(G\) and any Coxeter word \(c\), let
\(m_i=m_i(c)\) be the least positive integer for which
\(c^{m_i}\omega_i=w_0\omega_i\). This integer exists and satisfies
$2m_i=h+\xi_i-\xi_{\nu(i)}$ with the heights $\xi_i=\epsilon_i-1$
of Section~\ref{sec:spectral-quiver}.
For any band \((b_s)_{s\in\Z}\) with \(b_sb_{s+1}^{-1}\in\Sigma_c\),
\(1\le k\le m_i\) and \(w\in W(G)\), we have
\[
 \dot{\Delta}_{c^k\omega_i,w\omega_i}(b_s)
  =\dot{\Delta}_{c^{k-1}\omega_i,w\omega_i}(b_{s+1}).
\]
\end{citedresult}

The existence of $m_i$ and the gluing identity follow from
\cite[\S5.2 and Proposition~5.11]{FL}. The height in
\cite[Remark~11.1]{KLLPW} is $-\xi$ in our convention.
Right multiplication of the entire band by a fixed group element
preserves $b_sb_{s+1}^{-1}$, so the identity applies both to
$(g_s)$ and to $(g_s^+)$.

Write \(X_{i,s}=\dot{\Delta}_{\omega_i,\omega_i}(g_s^+)\)
for the principal minor in the band coordinates. With \(j=\nu(i)\)
we have
\[
 \begin{split}
 Q_{j,s}=q_j(g_s)
 &=\dot{\Delta}_{w_0\omega_i,\omega_i}(g_s^+)
   =X_{i,s+m_i}.
 \end{split}
\]
Indeed, the displayed extremal minor of \(g_s^+\) evaluates \(g_s\)
between the lowest vector $\dot w_0 v_{\omega_i}$ and its
normalized covector. The lowest weight is \(-\omega_j\), which
gives the first identification. Applying
Proposition~\ref{prop:external-untwisted-gluing} successively
\(m_i\) times moves this row to the principal row at time
\(s+m_i\). For example, in \(A_2\) with \(c=s_1s_2\),
\(\xi_1=0\) and \(\xi_2=-1\), opposition exchanges \(1\) and \(2\).
Since \(h=3\), the shifts are \(m_1=2\) and \(m_2=1\), so
\[
 Q_{2,s}=X_{1,s+2},\qquad Q_{1,s}=X_{2,s+1}.
\]

In general, the spectral label of \(X_{i,t}\) is
\((i,2t-\xi_i)\) in \cite[(44)]{FL}. For \(t=s+m_i\) its
second coordinate is
\[
 2(s+m_i)-\xi_i=h+1-(-2s+\epsilon_j).
\]
Thus opposition and time reversal give the index correspondence
$(j,r)\mapsto(\nu(j),h+1-r)$.
This change of labels reverses every arrow and therefore interchanges
the two summands in each exchange relation.

\begin{citedresult}
\label{prop:external-untwisted-upper}
For a simply laced \(G\) and any Coxeter word \(c\), the subring
\(R_c^{N_+}\) of invariants under simultaneous right translation by
\(N_+\) is the upper cluster algebra of the seed with variables
\(X_{i,s}\) and labels \((i,2s-\xi_i)\). In type \(A\) the cluster
variables of this seed generate \(R_c^{N_+}\).
\end{citedresult}

The presentation in
\cite[\S4.4, Theorem~6.11 and Remark~6.15]{FL} treats the untwisted
case. To extend this presentation to the prescribed
automorphism-twisted cases
we use equivariance for the unipotent invariants and the finite
block comparison for the intersection of Laurent rings.

\begin{theorem}\label{thm:dec-upper}
Let \(G\) be simply laced. Take either \(\sigma=1\) with any
Coxeter ordering or the data \((G,\sigma,J)\) of
Table~\ref{tab:root-data}. The upper cluster algebra of the
principal seed is the decorated coordinate ring,
\(\U_e=\InvRing_\sigma\). If \(G\) has type \(A\), then also
\(\OrdCl_e=\U_e\).
\end{theorem}

\begin{proof}
For \(\sigma=1\), the change \(g_s\mapsto g_s^+=g_s\dot w_0\)
preserves each section matrix and conjugates the right translation group
from \(N_-\) to \(N_+\). Proposition~\ref{prop:external-untwisted-upper}
therefore identifies the decorated ring with the upper cluster algebra of the
seed \((X_{i,s})\), and with its cluster algebra in type \(A\).
Under the correspondence
\(Q_{\nu(i),s}=X_{i,s+m_i}\), the exchange matrices differ by a
simultaneous reversal of arrows. This interchanges the two numerator
monomials in every exchange. Consequently the correspondence identifies
the mutated coordinates and their Laurent rings after every finite
sequence of mutations inside \(\Frac\InvRing_1\).

For $\sigma\ne1$, the polynomial isomorphism of
Proposition~\ref{prop:fr-polynomial-transfer} commutes with the
horizontal \(G\)-action, so its pullback identifies the two
rings of \(N_-\)-invariants. By Lemma~\ref{lem:fr-block-chambers}
each individual block change acts on principal minors by
mutations and relabeling. Lemma~\ref{lem:fr-finite-support}
then identifies the algebras generated by the cluster variables
and the intersections of Laurent rings after all blocks have
been changed. The untwisted case now gives both assertions.
\end{proof}

\subsection{Cluster generation in every simply laced type}
\label{sec:uniform-categorical-descent}

In this subsection we prove that the cluster variables of the
principal seed generate the decorated ring in types \(D\) and \(E\).
We first compare two representation rings for the untwisted
construction. We then extend the result to the prescribed
automorphism-twisted cases by polynomial refactorization.

Theorem~\ref{thm:dec-upper} shows that every regular invariant is
Laurent in every cluster chart. In type \(A\) it also gives a
polynomial expression in cluster variables. To obtain this stronger
conclusion in types \(D\) and \(E\), we use two descriptions of the
same initial minors \(X_{i,s}\). Finite-dimensional shifted quantum
affine modules describe their cluster algebra, while finite-dimensional
shifted Yangian modules describe the decorated ring. We match the
spectral labels of these minors and account for the constant
characters in the multiplicative normalization.

For a category \(\mathscr C\) of finite-length modules, the
\textbf{representation ring} \(K(\mathscr C)\) is freely generated
as an abelian group by the classes of simple modules. A short
exact sequence $0\to U\to V\to W\to0$ gives $[V]=[U]+[W]$.
Multiplication comes from the fusion product in the quantum
affine case and from the tensor product defined by the shifted
coproduct in the Yangian case. In both cases the character of a
product is the product of the characters. We write
$K_{\C}(\mathscr C)=\C\otimes_{\Z}K(\mathscr C)$.

We fix a deformation parameter $v\in\C^\times$ of infinite
multiplicative order. An \(\ell\)-weight is a tuple of rational
functions recording the generalized joint eigenvalues of the
Cartan currents. The highest \(\ell\)-weight gives their
eigenvalues on a highest vector. The \(\ell\)-character is the
formal sum of the \(\ell\)-weights with their multiplicities.

We use the integral spectral component on which the labels at
root \(i\) satisfy \(r\equiv-\xi_i\pmod 2\). The multiplicative
parameter at \((i,r)\) is \(v^r\). In the shifted quantum affine
category the positive prefundamental module at this label is
one-dimensional. Its highest \(\ell\)-weight \(\Psi_{i,v^r}\) has
component \(1-v^rz\) at \(i\), where \(z\) is the formal current
variable, and component \(1\) elsewhere.

For a weight \(\lambda\), the one-dimensional twist \([\lambda]\)
multiplies the \(i\)-th component of an \(\ell\)-weight by
\(v^{\langle\lambda,\alpha_i^\vee\rangle}\). We use the same brackets
for the class of the twist and fix a square root of \(v\) for
half-integral pairings. On the Yangian side we use monic rational
tuples whose zeros and poles have additive integral labels on the
same component.

The height \(\xi_i=\epsilon_i-1\) of Section~\ref{sec:spectral-quiver}
decreases by one from an earlier to a later neighbor in the Coxeter
word. The height \(\xi'\) in
the Bott--Samelson construction of
\cite[Remarks~10.8 and 10.14]{KLLPW} increases by one along the
same edge. We fix the additive constant by \(\xi'_i=-\xi_i\).
For \(r=\xi'_i+2s=2s-\xi_i\), let
\[
 \lambda_{i,r}=\phi_{\omega_i}g_s^+\in V(\omega_i)^*,
 \qquad \lambda_{i,r}(v_{\omega_i})=X_{i,s}.
\]
The covector \(\lambda_{i,r}\) is the row denoted by \(x_{i,r}\)
in that construction. Its additive label \(r\) is also the exponent
of \(v\) in the multiplicative seed of \cite[(44)]{FL}. In this
normalization the initial classes have highest \(\ell\)-weights
\(\overline\Psi_{i,r}=[-r\omega_i/2]\Psi_{i,v^r}\).

\begin{citedresult}[The shifted quantum affine seed]
\label{prop:external-shifted-affine-seed}
In simply laced type, consider the complexified representation
ring of finite-dimensional shifted quantum affine modules on the
chosen integral component. Setting the classes of the constant
one-dimensional twists equal to \(1\) gives the cluster algebra
of the principal spectral quiver. The initial variable at \((i,r)\)
is the image of the normalized positive prefundamental class
with highest \(\ell\)-weight \(\overline\Psi_{i,r}\).

For the simply laced Cartan matrix \(C\), write
\[
 A_{i,r}=[\alpha_i]\prod_{j:C_{ij}\ne0}
  \frac{\Psi_{j,v^{r-C_{ij}}}}{\Psi_{j,v^{r+C_{ij}}}} .
\]
Every \(\ell\)-weight of a simple module on this component is its
highest \(\ell\)-weight times a finite product of the inverse
elementary root monomials \(A_{i,r}^{-1}\).
\end{citedresult}

We use \cite[Theorem~8.10(i)]{HShifted} in the form given in
\cite[\S7.2 and Theorem~9.18]{GHL1}. The extension of scalars
there uses the group algebra of \(\tfrac12 P(G)\). Its
augmentation \([\lambda]\mapsto1\) gives the coefficient-free
cluster algebra. The initial seed and its normalization agree
with \cite[Theorem~4.2, (4-9)]{HLCategoryO} and \cite[(44)]{FL}.
The completed tensor product in \cite[Theorem~8.8]{HShifted}
is needed only for the larger positive category.
The assertion about \(\ell\)-weights follows from
\cite[Theorem~5.11 and (5.14)]{HShifted}.

\begin{citedresult}[Additive and multiplicative spectral parameters]
\label{prop:external-rational-trigonometric}
On the chosen integral spectral component, the rational--trigonometric
comparison matches simple classes in the finite-length categories
of shifted Yangian and shifted quantum affine modules, modulo
constant one-dimensional twists on the quantum affine side. The induced
isomorphism of representation rings preserves the multiplicities in
their \(\ell\)-characters under the factor correspondence
\[
 (u-r)\text{ at }i\quad\longleftrightarrow\quad
 (1-v^r z)\text{ at }i .
\]
In particular the class of the additive
positive prefundamental corresponds to the class of the
multiplicative positive prefundamental modulo twists.
\end{citedresult}

The additive current variable is \(u\). The factor corresponding
to the zero \(u=r\) has multiplicative parameter \(v^r\) and
vanishes at \(z=v^{-r}\). We use the comparison on simple classes
and \(\ell\)-characters in \cite[\S1.1]{KLLPW}, obtained there from
the equivalences for truncated categories. For the one-dimensional
additive module the character consists of a single monic factor
\cite[Examples~4.9 and~4.17]{KLLPW}.

To choose multiplicative representatives, we first show that
the constant in a normalized \(\ell\)-weight is the same
throughout a simple module. This gives a grading that separates
the twists from the coefficient-free cluster algebra.

\begin{lemma}[Constants in normalized highest weights]
\label{lem:cat-root-normalization}
Every rational highest \(\ell\)-weight \(Y\) on the chosen component
can be written uniquely as
\[
 Y=\gamma\prod_{i,r}\overline\Psi_{i,r}^{n_{i,r}},
 \qquad n_{i,r}\in\Z,
\]
where the product is finite and \(\gamma\) is a constant tuple.
This \emph{normalized constant} is the same for every \(\ell\)-weight
of a given simple module.
\end{lemma}

\begin{proof}
In a rational tuple with the prescribed zeros and poles, the divisor
at vertex \(i\) determines the exponent of every factor
\(\overline\Psi_{i,r}\). Removing these factors leaves \(\gamma\),
which can differ from \(Y(0)\) because the factors include twists.
By Proposition~\ref{prop:external-shifted-affine-seed},
it suffices to check that each elementary root monomial has constant
factor \(1\) in the normalized variables. For each permitted spectral
label \((i,r)\), the corresponding root monomial is
\[
 A_{i,r}=[\alpha_i]\prod_{j:C_{ij}\ne0}
  \frac{\Psi_{j,v^{r-C_{ij}}}}{\Psi_{j,v^{r+C_{ij}}}}
 =\prod_{j:C_{ij}\ne0}
  \frac{\overline\Psi_{j,r-C_{ij}}}
       {\overline\Psi_{j,r+C_{ij}}}.
\]
The normalized factors on the right contribute the product of
constants \([\sum_j C_{ij}\omega_j]=[\alpha_i]\). This accounts
for the entire constant factor of the root monomial, leaving
\(1\) in the normalized decomposition.
\end{proof}

\begin{lemma}[Removing constant twists]
\label{lem:cat-twist-factorization}
Let \(K\) be the complexified representation ring of finite-dimensional
shifted quantum affine modules on the chosen integral component and
\(\Gamma\) the group of allowed constant twists. The normalized
constant defines a grading
\(K=\bigoplus_{\gamma\in\Gamma}K_\gamma\).
Writing \(K_1\) for the component of the identity, multiplication
gives an isomorphism \(K_1\otimes_\C\C[\Gamma]\simeq K\).
The augmentation \(\C[\Gamma]\to\C\), \([\gamma]\mapsto1\),
identifies the quotient obtained by setting all twists equal to
\(1\) with \(K_1\). This component is the coefficient-free cluster
algebra on the normalized initial classes.
\end{lemma}

\begin{proof}
The simple classes form a basis of \(K\).
Lemma~\ref{lem:cat-root-normalization} assigns a normalized constant
to each simple class, and the product formula for \(\ell\)-characters makes
this assignment multiplicative. It therefore defines the stated grading.
The class \([\gamma]\) of the one-dimensional module of twist
\(\gamma\) gives \(K_\gamma=[\gamma]K_1\), since multiplication by
\([\gamma^{-1}]\) returns each class to \(K_1\). Thus
\[
 K_1\otimes_\C\C[\Gamma]\longrightarrow K,\qquad
             f\otimes[\gamma]\longmapsto [\gamma]f
\]
is an algebra isomorphism. The augmentation on the second factor
identifies the quotient with \(K_1\). Twisting a simple module
by the inverse of its normalized constant gives the unique
representative of its orbit in \(K_1\). Thus allowing further
constant twists beyond \(\tfrac12 P(G)\) leaves \(K_1\) unchanged.
The normalized initial classes already lie in \(K_1\). Distinct
Laurent monomials in their one-dimensional \(\ell\)-characters
have distinct divisors, so they are linearly independent in
the group algebra of \(\ell\)-weights. Proposition~\ref{prop:external-shifted-affine-seed}
therefore identifies \(K_1\) with the coefficient-free cluster
algebra in these variables.
\end{proof}

\begin{lemma}[The coefficient-free categorical seed]
\label{lem:cat-normalization}
In simply laced type the cluster algebra of the principal
spectral quiver is the complexified representation ring of the
finite-dimensional integral shifted Yangian modules. Under this isomorphism the initial variable
at $(i,r)$ is the positive prefundamental class. In multiplicative
coordinates its normalized highest $\ell$-weight is
$\overline\Psi_{i,r}=[-r\omega_i/2]\Psi_{i,v^r}$.
\end{lemma}

\begin{proof}
Lemmas~\ref{lem:cat-root-normalization} and
\ref{lem:cat-twist-factorization} identify the coefficient-free
cluster algebra on the multiplicative side.
By Proposition~\ref{prop:external-rational-trigonometric}, the
normalized initial classes match under \(r\leftrightarrow v^r\).
The sum of the multiplicities in an \(\ell\)-character is the
dimension of the module, so the comparison preserves finite
dimensionality in both directions. It therefore identifies the
representation rings of finite-dimensional modules on the chosen
integral component and matches their initial classes.
\end{proof}

It remains to identify the initial classes in terms of the band
minors. Recall from Subsection~\ref{subsec:band-identification}
that right \(N_+\)-invariance in the coordinates \(g_s^+\) is
equivalent to horizontal \(N_-\)-invariance in the coordinates
\(g_s\). Thus the ring to be identified is \(R_c^{N_+}\).

\begin{citedresult}[Invariant coordinates and shifted Yangian classes]
\label{prop:external-yangian-invariants}
For a simply laced group and \(\sigma=1\), the coordinate ring
\(R_c\) of the space of bands is isomorphic, equivariantly for the
horizontal action, to the complexified representation ring of the
finite-length integral category of shifted Yangian modules.
On the right \(N_+\)-invariants this gives an isomorphism
\begin{equation}\label{eq:categorical-invariant-descent}
 R_c^{N_+}\xrightarrow{\ \sim\ }K_{\C}(\mathscr C_{\mathrm{shifted}}^{\Z}),
\end{equation}
where \(\mathscr C_{\mathrm{shifted}}^{\Z}\) consists of the
finite-dimensional objects. Evaluating \(\lambda_{i,r}\) on an
extremal vector in \(V(\omega_i)\) gives the minor corresponding to
the chamber module class for that vector. In particular, for
\(r=2s-\xi_i\) the map takes
\(X_{i,s}=\lambda_{i,r}(v_{\omega_i})\) to the class of the
additive positive prefundamental module at \((i,r)\).
\end{citedresult}

The geometric isomorphism and its restriction are
\cite[Remark~10.14, Theorems~11.2 and~11.8, and Corollaries~7.7 and~11.9]{KLLPW}.
The evaluation convention is described in
\cite[Example~4.9, Remark~8.8, Remark~11.1 and (119)]{KLLPW}.
The corresponding multiplicative labeling is given in \cite[(44)]{FL}.

For untwisted groups of types \(D\) and \(E\), the generation
statement below follows by combining these representation-theoretic
results. Proposition~\ref{prop:external-yangian-invariants} identifies
the invariant ring with the representation ring of finite-dimensional
shifted Yangian modules. By Lemma~\ref{lem:cat-normalization},
the latter is a cluster algebra. To obtain generation for the
particular seed of principal minors, we must check that the two
identifications send each \(X_{i,s}\) to the initial class with
the same spectral label.

\begin{theorem}[Cluster generation of the decorated coordinate ring]
\label{thm:dec-ordinary-ADE}\label{thm:dec-ordinary}
Let \(G\) be simply laced. Take either \(\sigma=1\) with any Coxeter
ordering or the data \((G,\sigma,J)\) of Table~\ref{tab:root-data}.
The initial variables of the principal seed, together with all
variables obtained by finite sequences of mutations, generate the
ring of horizontal \(N_-\)-invariants on the space of universal
\(q\)-Wronskians.
In the fraction field of this ring we have
\begin{equation}\label{eq:uniform-ade-ordinary}
 \OrdCl_e=\U_e=\InvRing_\sigma
   ={}^{N_-}\C[G]\otimes\C[\theta_{i,k}:i\in J,\ k\in\Z].
\end{equation}
\end{theorem}

\begin{proof}
Suppose first that \(\sigma=1\). Set \(r=2s-\xi_i\).
Under \eqref{eq:categorical-invariant-descent}, the minor \(X_{i,s}\)
maps to the additive positive prefundamental class at \((i,r)\).
By Lemma~\ref{lem:cat-normalization} this is the initial class
at \((i,r)\) in the coefficient-free seed. The two seeds have
the same spectral exchange matrix, so their variables continue
to correspond after every finite sequence of mutations. Since the
classes obtained this way generate the representation ring, their
preimages generate \(R_c^{N_+}\).
The correspondence
\(Q_{\nu(i),s}=X_{i,s+m_i}\) and Theorem~\ref{thm:dec-upper} give
\(\OrdCl_e=\InvRing_1=\U_e\) in the coordinates for $\sigma=1$.
For $\sigma\ne1$, the equivariant isomorphism of
Proposition~\ref{prop:fr-polynomial-transfer} identifies the invariant
rings. Lemma~\ref{lem:fr-finite-support} identifies the corresponding
cluster algebras and likewise the upper cluster algebras.
The coordinate description of the invariant ring then gives
\eqref{eq:uniform-ade-ordinary}.
\end{proof}

\section{The full coordinate ring for simply laced groups}\label{sec:framed}

In this section we first recall a seed for the full coordinate
ring in the untwisted simply laced case. We then insert negative
letters and compare the resulting chamber functions and exchange
matrix with those of the untwisted seed. This comparison identifies
the full coordinate ring with both the cluster algebra and the
upper cluster algebra in the untwisted and automorphism-twisted cases.

The principal minors are constant along horizontal unipotent orbits.
To recover the initial group element $W_0$ we need coefficients with
varying row and column vectors. Inserting negative letters supplies
these coefficients and divides the word into a finite double word
and two infinite positive tails.

\subsection{The full seed for untwisted universal \texorpdfstring{$q$}{q}-Wronskians}

In this subsection we describe the minors and arrows of the band
seed of \cite{FL}. We then distinguish the cluster structure on a
single group element from that on the whole space of bands.

Fix a Coxeter element \(c\) of \(W(G)\) and write
\(\widetilde c=w_0c^{-1}w_0=s_{j_1}\cdots s_{j_r}\).
We orient each edge of the Dynkin diagram from the root occurring
earlier in this expression for \(\widetilde c\) to the root
occurring later. We choose integers \(\zeta_j\) such that
\(\zeta_l=\zeta_j-1\) along each arrow \(j\to l\). This determines
the heights up to a common additive constant.

Let \(m_j=m_j(c)\) be the integer of
Proposition~\ref{prop:external-untwisted-gluing}. Applying
\(w_0c^{-m_j}\) to \(c^{m_j}\omega_j=w_0\omega_j\) gives
\(\widetilde c^{m_j}\omega_j=w_0\omega_j\).
The labels in column \(j\) are the integers \(r\equiv\zeta_j\pmod 2\).
There are \(2m_j\) central vertices in this column, all evaluated
at \(g_0\). Their labels alternate between the first two rows of
the following table. On the two tails the evaluation matrix varies.
With \(s=(r-\zeta_j)/2\), the minors in the convention of
\eqref{eq:section-minors} are
\begin{equation}\label{eq:fr-FL-functions}
\begin{array}{c|c}
 r &\text{minor at the indicated matrix}\\ \hline
 \zeta_j-4k\quad (0\le k<m_j)
 &\dot{\Delta}_{c^{m_j-1-k}\omega_j,\widetilde c^k\omega_j}(g_0)\\
 \zeta_j-4k-2\quad (0\le k<m_j)
 &\dot{\Delta}_{c^{m_j-1-k}\omega_j,\widetilde c^{k+1}\omega_j}(g_0)\\
 r>\zeta_j &\dot{\Delta}_{w_0\omega_j,\omega_j}(g_{s-1})\\
 r\le\zeta_j-4m_j
 &\dot{\Delta}_{\omega_j,w_0\omega_j}(g_{s+2m_j-1})
\end{array}
\end{equation}
To describe the arrows, we start with the spectral quiver
\eqref{eq:basic-quiver} in simply laced type, with the origins
chosen so that column \(j\) has labels \(v\equiv\zeta_j\pmod 2\).
In this column we insert a vertex immediately below each original
vertex of height \(\zeta_j-2k\), \(0\le k<m_j\). Each insertion
moves all the vertices below it down by two. We count the total
displacement due to insertions at or above \(v\) by
\[
 D_j(v)=2\#\{0\le k<m_j:\zeta_j-2k\ge v\}.
\]
The original vertex at \(v\) now has height \(v-D_j(v+2)\).
If we inserted a vertex just below it, the new vertex has height
\(v-D_j(v)\). We call these the upper and lower vertices at
\(v\), respectively. They coincide when there is no insertion.

Each original vertical arrow now joins the upper vertex at its
initial height to the lower vertex at its terminal height. Each
inclined arrow joins the lower vertex in the first column to the
upper vertex in the second. At every insertion we also draw a
downward arrow from the upper to the lower vertex. Thus the
longest-element quiver for \(\widetilde c\) has the three families
of arrows
\begin{align*}
 (j,v-D_j(v+2))&\longrightarrow(j,v+2-D_j(v+2)),\\
 (j,v-D_j(v))&\longrightarrow(l,v-1-D_l(v+1))
                  &&(j\sim l),\\
 (j,\zeta_j-4k)&\longrightarrow(j,\zeta_j-4k-2)
                  &&(0\le k<m_j).
\end{align*}
In the first two families \(v\) ranges over all integers
\(v\equiv\zeta_j\pmod 2\). The second family uses both orderings
of each adjacent pair. In the notation of
\cite[\S\S4.1.1--4.1.2]{GHL2}, the displacements \(\sigma(j,v)\)
and \(\tau(j,v)\) are \(D_j(v)\) and \(D_j(v+2)\), respectively.
All vertices of this quiver are mutable.

The seed for a single group element has a different boundary
condition. The boundary minors of the open double Bruhat cell
are frozen. Retaining them as polynomial
coefficients allows them to vanish and gives the coordinate
ring of the whole group.

\begin{citedresult}
\label{prop:external-group-ordinary}
For every simply connected simple complex group \(G\), the cluster
algebra and the upper cluster algebra of a double reduced word
for \((w_0,w_0)\) both equal \(\C[G]\)
when both families of frozen minors
\(\dot{\Delta}_{\omega_i,w_0\omega_i}\) and
\(\dot{\Delta}_{w_0\omega_i,\omega_i}\) are retained as
polynomial coefficients.
\end{citedresult}

The upper cluster algebra is \(\C[G]\) in every type
\cite[Theorems~C and~D]{OQY}. For the cluster algebra, Oya proved
the equality outside type \(F_4\) \cite[Theorem~3.1]{Oya}.
Desmet and Dey settled the remaining case by proving that generalized
minors generate \(\C[G]\) \cite[Theorem~A and Corollary~2]{DesmetDey}.

We now return to the entire band. Its two infinite tails allow
mutation at the vertices that would be frozen for a single group
element.

\Needspace{10\baselineskip}
\begin{theorem}[The cluster structure on the space of bands {\cite{FL}}]\label{thm:fr-FL-input}
Let \(G\) be simply laced and \(c\) any Coxeter element. For
\(\sigma=1\), the functions \eqref{eq:fr-FL-functions} with the
longest-element quiver for \(\widetilde c\) form a seed in the
function field of the space of universal \(q\)-Wronskians.
Its cluster algebra and upper cluster algebra both equal the full
coordinate ring \(\C[G]\otimes\C[\theta_{i,k}:i\in\widehat I,\ k\in\Z]\).
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:highest-dictionary}, the sequence
\((g_s)\) is a band with \(g_sg_{s+1}^{-1}\in\Sigma_c\), and
every such band determines a unique universal \(q\)-Wronskian
for the prescribed \(Z\). In \cite[Definition~5.1]{FL} the
height \(\widetilde\xi_j\) and the index \(r_j\) are our
\(\zeta_j\) and \(s=(r-\zeta_j)/2\), after a common translation
of the heights. An insertion at \(v=\zeta_j-2k\) gives the red
and green vertices at \(\zeta_j-4k\) and \(\zeta_j-4k-2\).
Their minors are the first two rows of \eqref{eq:fr-FL-functions}.
The black vertices on the upper and lower tails give the last
two rows, evaluated at \(g_{s-1}\) and \(g_{s+2m_j-1}\),
respectively. The arrow rules above are precisely the insertions
of \cite[Definition~3.1 and \S3.4]{GHL1}. Thus the two seeds
agree. By \cite[Theorem~5.3]{FL} the cluster algebra is the
coordinate ring of the bands, and \cite[Corollary~5.25]{FL}
gives equality with the upper cluster algebra.
\end{proof}

\subsection{Negative-letter insertions and the longest-element quiver}\label{subsec:negative-insertions}

Here we compute the arrows created by a single negative letter. We
then compare insertions of entire orbits with the spectral rule and
show how a reduced word for the longest element of the orbit-sum
Weyl group expands to one for the ambient group.

In the dual-representation convention of
\eqref{eq:fr-signed-functions}, the negative letter changes the
column vector of \(X_p\). The preceding positive letters determine
the evaluation matrix. The arrows depend on the position of the
insertion relative to the intervals for neighboring roots.

\begin{lemma}\label{lem:fr-insertion}
Let \(q=p^+\) before the insertion, and suppose that the letters
at \(p\) and \(q\) are both \(+a\). Assume that every interval on
a neighboring root meeting \((p,q)\) has positive endpoints.
Inserting \(-a\) at \(p<t<q\) changes the arrow \(q\to p\) into
$p\to t\leftarrow q$. For a neighboring interval $(u,v)$, the
arrows incident with $p,t$ are $u\to p$ if $u<p<v$, and $t\to u$
if $u<q<v$. In particular a neighboring interval containing
$(p,q)$ contributes both arrows. Insertions for pairwise
nonadjacent simple roots commute.
\end{lemma}
\begin{proof}
After the insertion the two successive intervals with label \(a\)
are \((p,t)\) and \((t,q)\), with successor signs \(-1\) and \(+1\),
respectively. The successor entries of \eqref{eq:fr-signed-matrix}
therefore give \(p\to t\) and \(q\to t\). For a neighboring
positive interval \((u,v)\), the entries of \(B=-B^{\mathrm Q}\)
at the two new intervals are
\[
 b_{up}=\mathbf 1_{\{u<p<v\}},\qquad
 b_{tu}=\mathbf 1_{\{u<q<v\}} .
\]
If \((u,v)\) contains \(p\), then \(v<t\) gives interlacing
with \((p,t)\) and \(v>t\) gives containment. Both cases yield
\(b_{up}=1\). If \((u,v)\) contains \(q\), the interval interlaces
\((t,q)\) for \(u>t\) and contains it for \(u<t\). Both give
\(b_{tu}=1\), using skew-symmetry in the latter case. All other
orders of endpoints give zero in the corresponding entry.

For nonadjacent simple roots the Cartan entry is zero. Inserting
a letter on one root preserves the order of endpoints on the other
root and its neighbors, so the two insertions commute.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  x=0.94cm,y=0.82cm,
  every node/.style={font=\small},
  interval/.style={line width=0.8pt,draw=black!70},
  next interval/.style={line width=0.8pt,draw=black!44},
  outer/.style={line width=1.05pt,draw=black!65!teal},
  dot/.style={circle,fill,inner sep=1.45pt},
  vertex/.style={circle,draw=black!75,inner sep=0pt,minimum size=5.7mm},
  outer vertex/.style={vertex,draw=black!65!teal,fill=teal!7},
  new vertex/.style={vertex,fill=black!10},
  arrow/.style={-{Stealth[length=1.8mm]},line width=0.65pt,draw=black!75},
  nesting/.style={-{Stealth[length=1.8mm]},line width=1pt,draw=black!65!teal},
  divider/.style={draw=black!20,line width=0.4pt},
]
\draw[divider] (7.32,-2.56) -- (7.32,2.27);
\begin{scope}
  \node[font=\small\bfseries] at (3.3,2.42) {Before insertion};
  \draw[outer] (0.5,1.30) -- node[above=3pt] {root $3$} (6.1,1.30);
  \node[dot,black!65!teal,label=above:$u$] at (0.5,1.30) {};
  \node[dot,black!65!teal,label=above:$v$] at (6.1,1.30) {};
  \draw[interval] (1.62,0.52) -- node[above=3pt] {root $2$} (4.98,0.52);
  \node[dot,label=below:$p$] at (1.62,0.52) {};
  \draw[next interval] (4.98,0.52) -- (6.66,0.52);
  \node[dot,label=below:$q$] at (4.98,0.52) {};
  \node[dot,label=below:$q^+$] at (6.66,0.52) {};
  \node[vertex] (before p) at (1.62,-0.98) {$p$};
  \node[vertex] (before q) at (4.98,-0.98) {$q$};
  \node[outer vertex] (before u) at (3.30,-2.28) {$u$};
  \draw[arrow] (before u) -- (before q);
  \draw[arrow] (before q) -- (before p);
\end{scope}
\begin{scope}[xshift=7.55cm]
  \node[font=\small\bfseries] at (3.3,2.42) {After insertion};
  \draw[outer] (0.5,1.30) -- node[above=3pt] {root $3$} (6.1,1.30);
  \node[dot,black!65!teal,label=above:$u$] at (0.5,1.30) {};
  \node[dot,black!65!teal,label=above:$v$] at (6.1,1.30) {};
  \draw[interval] (1.62,0.52) -- (3.30,0.52) -- (4.98,0.52);
  \node[dot,label=below:$p$] at (1.62,0.52) {};
  \node[dot,label=below:$t$] at (3.30,0.52) {};
  \draw[next interval] (4.98,0.52) -- (6.66,0.52);
  \node[dot,label=below:$q$] at (4.98,0.52) {};
  \node[dot,label=below:$q^+$] at (6.66,0.52) {};
  \node[above=3pt] at (3.30,0.52) {$-2$};
  \node[vertex] (after p) at (1.62,-0.98) {$p$};
  \node[new vertex] (after t) at (3.30,-0.98) {$t$};
  \node[vertex] (after q) at (4.98,-0.98) {$q$};
  \node[outer vertex] (after u) at (3.30,-2.28) {$u$};
  \draw[arrow] (after u) -- (after q);
  \draw[arrow] (after p) -- (after t);
  \draw[arrow] (after q) -- (after t);
  \draw[nesting] (after u) -- (after p);
  \draw[nesting] (after t) -- (after u);
\end{scope}
\end{tikzpicture}
\caption{Inserting the negative letter $-2$ at the fixed root of $A_3$
in the spectral seed of the automorphism-twisted $B_2$ construction.
The bars show the containing root-$3$ interval $(u,v)$ and the root-$2$
interval $(p,q)$, which splits at $t$. The next interval $(q,q^+)$
crosses $(u,v)$ in both panels. The quivers below show all arrows among
the displayed vertices. The two highlighted arrows
$u\to p$ and $t\to u$ come from the nesting of the intervals.}
\label{fig:insertion}
\end{figure}

The order of the orbit insertions is specified by a reduced
expression for \(\overline w_0\), the longest element of the Weyl
group \(\overline W\) of the orbit sums. The inserted letters
themselves are indexed by simple roots of \(G\). Each reflection
indexed by \(i\) contributes one negative letter for each root in
\(O_i\). In the untwisted case these orbits are singletons and
\(\overline w_0=w_0\).

To see how the letters of one orbit fit at a common cut, fix an
initial spectral label \(r=-2k+\epsilon_i\). The \(d_i\) intervals with labels
\(r,r-2,\ldots,r-2(d_i-1)\) end in blocks \(k,\ldots,k+d_i-1\),
one for each simple root in \(O_i\). Their left endpoints lie
in blocks \(k-d_i,\ldots,k-1\). Thus the cut immediately before
the first right endpoint lies in all \(d_i\) intervals. Since
the roots in \(O_i\) commute, their negative letters may be
inserted at this cut in any order.

At a fixed root next to a larger orbit, a neighboring root
can be absent between the endpoints of the interval being split.
Its own interval then contains both endpoints, as in
Figure~\ref{fig:insertion}. The table lists all such containing
intervals by their principal minors and initial spectral labels.
\begin{equation}\label{eq:fr-inactive-table}
\begin{array}{c|c|c}
(\text{type},i)&\text{minor}&\text{label}\\\hline
(B_n,n)&Q_{n-1,k+1}&r\\
(C_n,n-1)&Q_{n,k}&r\\
(F_4,4)&Q_{3,k+1}&r\\
(G_2,2)&Q_{1,k+1},\ Q_{1,k+2}&r+1,\ r-1
\end{array}
\end{equation}
Indeed, just one member of the moving orbit occurs between
successive occurrences of the fixed root. For each of the other
roots in the orbit, the corresponding interval contains both
endpoints. The next occurrences of these roots give the middle
column by \eqref{eq:orbit-minors}, and \eqref{eq:principal-phases}
gives the last column. When the orbits have equal size, each
adjacent root occurs between the endpoints. When the insertion is
on a moving root next to a fixed one, the fixed root also occurs
between the endpoints.
This exhausts the possibilities.

The labels in \eqref{eq:fr-inactive-table} precede all insertions.
For a later insertion we follow each original vertex through the
earlier shifts in its own column. The spectral insertion rule
of \cite[Definition~3.1]{GHL2} can be stated as follows for a
single insertion. Let \(r\) denote the uppermost affected label
in column \(i\). For each \(0\le a<d_i\)
the insertion replaces the vertical arrow
$(i,r-2a-2d_i)\to(i,r-2a)$ by two arrows from its ends into
the new vertex. The inclined arrows out of $(i,r-2a)$ now start
at that vertex. If $d_i=1$ and $C_{ij}=-2$,
the insertion also adds an arrow from $(j,r)$ to $(i,r)$ and one
from the new vertex to $(j,r)$. For $d_i=1$ and $C_{ij}=-3$, the
same two arrows are added for each of $(j,r+1)$ and $(j,r-1)$.
The inserted labels are $r-2d_i-2a$, while the old labels in
column $i$ strictly below $r-2(d_i-1)$ decrease by $2d_i$.

\begin{citedresult}
\label{prop:external-spectral-insertion}
Starting with the principal spectral quiver, apply the spectral
insertion rule to the successive simple reflections of a reduced
word for \(w\in\overline W\) at sufficiently separated decreasing
heights. The resulting cluster algebra depends only on \(w\).
\end{citedresult}

The independence assertion is \cite[Theorem~3.4]{GHL2}. For
\(w=\overline w_0\), a choice of reduced word and separated
heights gives a \emph{longest-element quiver}. The next proposition
identifies the initial matrix for those particular choices.

\begin{proposition}
\label{prop:fr-GHL-seed}
Fix a reduced expression for \(\overline w_0\) and insert the
corresponding orbits of negative letters at decreasing spectral
heights. Suppose the heights are far enough apart that intervals
affected by distinct insertions have no common vertex. In spectral
coordinates the exchange matrix of this signed word is the matrix
of the corresponding longest-element quiver. Its chamber functions
are the \(X_p\) of \eqref{eq:fr-signed-functions}.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:fr-insertion}, the insertion in \(O_i\) splits
one vertical arrow for each of the \(d_i\) commuting roots. A
neighboring interval crossing only the left endpoint keeps its
arrow into the original vertex. For an interval crossing only
the right endpoint, the outgoing arrow now starts at the inserted
vertex. A neighboring interval containing both endpoints contributes
two further arrows. The list \eqref{eq:fr-inactive-table} gives
one such interval at a double edge and two at a triple edge,
hence two and four additional arrows, respectively.

The affected original intervals have labels \(r-2a\) for
\(0\le a<d_i\). The inserted vertices receive the labels
\(r-2d_i-2a\) in the same order, and the original vertices below
\(r-2(d_i-1)\) move down by \(2d_i\). These are exactly the arrow
and label changes of the spectral insertion rule.

For successive insertions the affected intervals are disjoint.
Thus each local calculation uses the same intervals as in the
principal quiver. To express it in the current labels we carry
each endpoint of an arrow along with the preceding relabelings
in its own column. Induction on the prefix of the reduced word
now gives the claimed matrix. The functions at the corresponding
cuts are given by \eqref{eq:fr-signed-functions}.
Proposition~\ref{prop:external-spectral-insertion} makes the
abstract cluster algebra independent of the reduced expression.
\end{proof}

For example, in type \(B_2\) we have \(d_1=2\) and \(d_2=1\).
For a reduced word beginning with \(1,2\), the first
insertion lowers the labels sufficiently far down column \(1\)
by \(2d_1=4\) and leaves column \(2\) unchanged. If the
second insertion is at a sufficiently low original height \(r\)
in column \(2\), the neighboring interval originally labeled
\((1,r)\) now has label \((1,r-4)\). The two additional arrows
therefore run from \((1,r-4)\) to \((2,r)\) and from the new
vertex \((2,r-2)\) to \((1,r-4)\). Separation keeps the affected
intervals disjoint, but the shifts of their labels accumulate in
each column separately, as in \cite[\S\S4.1.1--4.1.2]{GHL2}.

To recover the group element itself, we need a reduced expression
for \(w_0\) in the ambient Weyl group \(W(G)\). We now show that
the negative letters just inserted give such an expression when
their signs are removed.

\begin{lemma}\label{lem:fr-expanded-longest-word}
Expanding every reflection in a reduced word for \(\overline w_0\)
into the commuting reflections of its orbit gives a reduced word for
the ambient longest element \(w_0\). For each pair in
Table~\ref{tab:root-data}, its number of letters is
\begin{equation}\label{eq:fr-added-dimension}
 N=|\Phi_+(G)|=\tfrac{h}{2}\sum_{i\in J}d_i,
\end{equation}
where \(h\) is the common Coxeter number of the two diagrams.
\end{lemma}

\begin{proof}
The fundamental Weyl chamber meets the \(\sigma\)-fixed real
subspace in a chamber whose simple walls are indexed by the
orbits. On this subspace \(s_{O_i}=\prod_{a\in O_i}s_a\) acts
as the reflection in the wall for \(O_i\). A product \(w\) of
these reflections commutes with \(\sigma\), so the roots
\(w\alpha_a\), \(a\in O_i\), all take the same value on a
\(\sigma\)-invariant regular dominant coweight. If appending
\(s_{O_i}\) increases folded length, their sum takes a positive
value there. Hence every \(w\alpha_a\) is positive. Moreover,
\(s_b\alpha_a=\alpha_a\) for distinct \(a,b\in O_i\), so the
preceding letters of the orbit leave this positivity unchanged.
The ambient length therefore increases by \(|O_i|\) at each
such step. This proves by induction that the expansion is reduced.

The product takes a regular point of the fixed dominant chamber
into the fixed antidominant chamber. Both points are regular in
the ambient root system, so the product takes the ambient
dominant chamber to its opposite and equals \(w_0\).
The expanded word consequently has \(N=|\Phi_+(G)|\) letters.
The identity \(|\Phi_+(G)|=h\operatorname{rank}(G)/2\) gives
\eqref{eq:fr-added-dimension}, since \(\sum_i d_i\) is the rank
of \(G\). The common Coxeter numbers are \(2n,2n,12,6\), in
the order of Table~\ref{tab:root-data}.
\end{proof}

\begin{definition*}[The full seed and its cluster algebras]
Consider a signed word whose negative letters, read in order with
the signs removed, form a reduced expression for \(w_0\). In the
automorphism-twisted construction we use the separated orbit
insertions of Proposition~\ref{prop:fr-GHL-seed}, whose expansion
has this property by Lemma~\ref{lem:fr-expanded-longest-word}.

The \textbf{full seed} has one mutable vertex for each position
and exchange matrix \(B=-B^{\mathrm Q}\) from
\eqref{eq:fr-signed-matrix}. We assign the chamber function \(X_p\)
of \eqref{eq:fr-signed-functions} to the variable at \(p\).
Theorem~\ref{thm:framed} verifies that these functions are
algebraically independent and generate the full function field.

The \textbf{full cluster algebra} \(\OrdCl_{\overline w_0}\) is
generated by the variables obtained from this seed by finite sequences
of mutations. The \textbf{full upper cluster algebra}
\(\U_{\overline w_0}\) is the intersection of the corresponding
Laurent rings. Finite subwords retain all boundary rows and use
polynomial frozen coefficients, with the same coefficient convention
as the principal seed. The charts obtained from a full seed by finite
sequences of mutations are called \textbf{full cluster charts}.
\end{definition*}

\subsection{Comparison of chamber minors and arrows with the untwisted full seed}

In this subsection we compare the finite middle word and the two
positive tails with the untwisted full seed. We collect the
negative letters in the middle and compute their matrix
coefficients. We then use the gluing identity to match the tail
functions and check the arrows in the complete exchange matrix.

By interchanging adjacent letters of opposite signs we bring
all negative letters to a single block boundary. We then replace
the positive word by repetitions of a bipartite Coxeter word
\(c_0\), using Proposition~\ref{prop:fr-polynomial-transfer}
for $\sigma\ne1$ and Lemma~\ref{lem:dec-coxeter} for $\sigma=1$.
Within each positive block the negative prefix is constant, so
the changes of positive factors leave its column vector fixed.
A finite sequence of braid moves puts the negative letters in
any prescribed reduced order for \(w_0\), and further interchanges
place them among the positive letters.

For the two color classes \(I_+,I_-\) of the diagram, we write
\(c_0=s_{I_+}s_{I_-}\), where each factor is the product of the
commuting reflections in its class. We take the height
\(\widehat\xi\) to be \(0\) on \(I_+\) and \(-1\) on \(I_-\).
A word adapted to this orientation reflects successively at
vertices with no incoming arrows, reversing the incident arrows
at each step. The table gives our adapted word \(\mathbf a\) and its image under
opposition \(\nu\). The integer \(m_j\) counts the occurrences
of \(j\) in \(\mathbf a\).
Opposition acts on words by applying \(\nu\) to each root label,
and on the Weyl group by the automorphism
\(s_i\mapsto s_{\nu(i)}\).
\begin{equation}\label{eq:fr-adapted-counts}
\begin{array}{c|c|c|c}
 G&m_j&\mathbf a&\nu(\mathbf a)\\\hline
 A_{2b-1},D,E&h/2&c_0^{h/2}&c_0^{h/2}\\
 A_{2b}&b+1\ (j\in I_+),\ b\ (j\in I_-)
        &c_0^b s_{I_+}&s_{I_-}c_0^b
\end{array}
\end{equation}

The next formula for the chamber functions applies in every
finite type. We will also use it for the fixed group.

\begin{lemma}
\label{lem:signed-longest-word-minors}
Let \(G\) be a simply connected simple group. Consider a finite
segment whose positive and negative subwords both give reduced
expressions for \(w_0\), with no negative letters preceding the
segment. Let \(G_*\) be the group value at the right end of the
positive subword. At position \(p\), write \(u\) and \(v\) for the
products of the positive and negative letters through \(p\),
respectively, in word order with signs removed.
For \(j=\nu(|j_p|)\) the chamber function is
\begin{equation}\label{eq:fr-core-minor}
 X_p=\dot{\Delta}_{\nu(u)\omega_j,\,vw_0\omega_j}(G_*).
\end{equation}
\end{lemma}

\begin{proof}
The positive letters strictly after \(p\) form a reduced suffix
with product \(w\), where \(uw=w_0\). Its elementary factors
multiply to an element of \(N_+\dot w\), so
\(F(p)=n\dot w G_*\) for some \(n\in N_+\). The lowest covector
is fixed by \(N_+\), so \(n\) drops out of the coefficient.
For the remaining factors we have
\[
 \dot w_0^{-1}\dot w=\dot{\nu(u)}^{-1},
 \qquad K(p)\dot w_0=\dot{(vw_0)}.
\]
The first equality follows from the length-additive factorization
\(w_0=w\nu(u)\). For the second, \(K(p)=(\dot{v^{-1}})^{-1}\)
and \(w_0=v^{-1}(vw_0)\) is length additive as well. With
\(a=|j_p|\) and \(j=\nu(a)\), the lowest weight of
\(V(\omega_j)\) is \(-\omega_a\). We may therefore use
\(\dot w_0v_{\omega_j}\) and \(\phi_{\omega_j}\dot w_0^{-1}\)
as the lowest vector and its normalized covector. Their reciprocal
normalizations cancel, giving
\[
 X_p=\phi_{\omega_j}
       (\dot w_0^{-1}\dot w\,G_*K(p)\dot w_0v_{\omega_j})
     =\dot{\Delta}_{\nu(u)\omega_j,\,vw_0\omega_j}(G_*).
\]
\end{proof}

\begin{lemma}
\label{lem:fr-middle-word-minors}
The word \(\mathbf a\) of \eqref{eq:fr-adapted-counts} is an adapted
reduced word for \(w_0\) and \(c_0^{m_j}\omega_j=w_0\omega_j\).
For the comparison we use the positive suffix \(\nu(\mathbf a)\)
ending at \(g_0\) and insert a negative copy immediately before
each of its letters.
In the \(t\)-th pair in column \(j\), the weight pairs for the
negative and positive letters, in that order, are
\[
 (c_0^{t-1}\omega_j,\widetilde c_0^{m_j-t}\omega_j),
 \qquad
 (c_0^{t}\omega_j,\widetilde c_0^{m_j-t}\omega_j),
 \qquad \widetilde c_0=w_0c_0^{-1}w_0.
\]
\end{lemma}

\begin{proof}
The word alternates between color classes, so each reflection
is at a vertex with no incoming arrows. We read the products up
to commutations within each color. In the first row \(c_0^{h/2}=w_0\) and opposition
preserves the two colors. In the second row we may reverse the
numbering so that \(s_{I_+}=(1\ 2)(3\ 4)\cdots(2b-1\ 2b)\) and
\(s_{I_-}=(2\ 3)(4\ 5)\cdots(2b\ 2b+1)\). The cycle of \(c_0\)
is \((1,2,4,\ldots,2b,2b+1,2b-1,\ldots,3)\), so
\(c_0^b s_{I_+}\) reverses \(1,\ldots,2b+1\). Its length
\(b(2b+1)\) is \(N\), and opposition exchanges the colors.

Counting occurrences gives the stated \(m_j\). In the second
row, \(w_0\omega_j=c_0^b s_{I_+}\omega_j\) equals
\(c_0^{b+1}\omega_j\) for \(j\in I_+\), since \(s_{I_-}\)
fixes \(\omega_j\). It equals \(c_0^b\omega_j\) for
\(j\in I_-\), since \(s_{I_+}\) fixes \(\omega_j\).
This proves \(c_0^{m_j}\omega_j=w_0\omega_j\) in both rows.

We apply Lemma~\ref{lem:signed-longest-word-minors} with
\(G_*=g_0\). In the signed word, the pair for column \(j\)
has root \(\nu(j)\). Applying opposition to the positive prefix
recovers the prefix of \(\mathbf a\) just before or just after
the \(t\)-th occurrence of \(j\). These two prefixes send
\(\omega_j\) to \(c_0^{t-1}\omega_j\) and \(c_0^t\omega_j\),
respectively, since the other letters of the incomplete Coxeter
word fix \(\omega_j\).

The negative prefix \(v\) already includes the current negative
letter at both positions of the pair. Its complementary suffix
has product \(v^{-1}w_0\) and contains \(m_j-t\) more occurrences
of \(\nu(j)\). Reversing the suffix and applying opposition gives
\(vw_0\), which sends \(\omega_j\) to
\(\widetilde c_0^{m_j-t}\omega_j\). In our pair \((-a,+a)\)
the negative letter changes the vector and the positive letter
changes the evaluation matrix. The column weight therefore stays
fixed through the pair. Exchanging the two sign conventions and
using the label \(j=\nu(a)\) gives the prefix and reversed-suffix
weights of the double word \((i_1,-i_1,\ldots,i_N,-i_N)\)
in \cite[proof of Proposition~5.16]{FL}.
\end{proof}

Write \(P_a(n)\) for the positive occurrence of \(a\) on the step
from \(g_n\) to \(g_{n+1}\), and \(N_a(n)\) for the negative copy
immediately before it, when present. To compare the two spectral
labelings, fix the additive constants by
\[
 \epsilon_a=\widehat\xi_a+2,\qquad
 \zeta_{\nu(a)}=-1-\widehat\xi_a .
\]
The first choice fixes the origin in the positive word and the
second gives heights for \(\widetilde c_0\). If \(r\) is the height
after the middle-word insertions and \(R\) the height in
\eqref{eq:fr-FL-functions}, the correspondence is
\begin{equation}\label{eq:fr-FL-height}
 (a,r)\longmapsto(j,R),\qquad
 j=\nu(a),\qquad R=-r+3-2m_j.
\end{equation}
We check this correspondence on the vertices, their minor functions
and the exchange arrows in turn.

\begin{lemma}\label{lem:fr-comparison-labels}
The positive occurrence \(P_a(n)\) has height
\[
 r=-2n+\widehat\xi_a-2t_a(n),\qquad
 t_a(n)=\max\{0,\min\{m_{\nu(a)},n+m_{\nu(a)}+1\}\}.
\]
For \(-m_{\nu(a)}\leq n\leq-1\), the preceding negative
occurrence \(N_a(n)\) has height \(r+2\).
\end{lemma}

\begin{proof}
Before any insertion the interval beginning at \(P_a(n)\)
carries \(q_a(g_{n+1})\). Its height is
\(-2(n+1)+\epsilon_a=-2n+\widehat\xi_a\).

For \(j=\nu(a)\), the letter \(N_a(n)\) immediately precedes
\(P_a(n)\) exactly when \(-m_j\le n\le-1\). The number of such
insertions through index \(n\) is \(t_a(n)\). Each lowers the
height of the following positive letters in column \(a\) by two.
The inserted letter itself lies two units above the positive
letter that follows it. This gives the labels after the block
and middle-word changes. The original separated insertions carry
the labels of Proposition~\ref{prop:fr-GHL-seed}.

\end{proof}

\begin{lemma}\label{lem:fr-comparison-minors}
Under the change of labels \((a,r)\mapsto(j,R)\) in \eqref{eq:fr-FL-height}, the matrix coefficients of the
middle word and both positive tails equal the functions in
\eqref{eq:fr-FL-functions}.
\end{lemma}

\begin{proof}
We use the notation of Lemma~\ref{lem:fr-comparison-labels},
with \(j=\nu(a)\). The middle word and the central rows of
\eqref{eq:fr-FL-functions} differ at their ends. The last positive
letter in the middle already gives the first upper-tail height,
while the last positive letter on the left tail gives the final
green vertex.

For \(-m_j\le n\le-1\), the image height of \(N_a(n)\) is
\(\zeta_j+4n+4\), in the first row with \(k=-n-1\).
The image height of \(P_a(n)\) is \(\zeta_j+4n+6\).
For \(n<-1\) this is the second row with \(k=-n-2\).
For \(n=-1\) it is \(\zeta_j+2\), in the third row at \(g_0\).
Substituting \(t=n+m_j+1\) in
Lemma~\ref{lem:fr-middle-word-minors} gives the indicated minors.

On the right tail, \(n\ge0\), the full negative prefix is
\(\dot w_0^{-1}\), so
\[
 q_a(g_{n+1}\dot w_0^{-1})
     =\dot{\Delta}_{w_0\omega_j,\omega_j}(g_{n+1}).
\]
Here \(R=\zeta_j+2n+4\), so the third row evaluates the same
minor at \(g_{n+1}\).

On the left tail, \(n<-m_j\), the negative prefix is empty.
To compare the evaluation matrices we use the gluing identity
of Proposition~\ref{prop:external-untwisted-gluing} for \(c_0\),
\begin{equation}\label{eq:fr-gluing}
 \dot{\Delta}_{c_0^k\omega_j,w\omega_j}(g_s)
 =\dot{\Delta}_{c_0^{k-1}\omega_j,w\omega_j}(g_{s+1})
 \qquad(1\le k\le m_j,\ w\in W(G)).
\end{equation}
Starting with \(k=m_j\) and \(w=w_0\), we apply the identity
\(m_j\) times to obtain
\(q_a(g_{n+1})=\dot{\Delta}_{\omega_j,w_0\omega_j}
(g_{n+1+m_j})\). The image height is
\(R=\zeta_j+2n+4-2m_j\). For \(n=-m_j-1\) we obtain
\(R=\zeta_j-4m_j+2\), in the second row of
\eqref{eq:fr-FL-functions} with \(k=m_j-1\). For smaller \(n\)
the fourth row gives the same evaluation index,
since \(s+2m_j-1=n+1+m_j\).

\end{proof}

\begin{lemma}\label{lem:fr-comparison-matrix}
Under the change of labels \((a,r)\mapsto(j,R)\) in \eqref{eq:fr-FL-height}, the signed-word exchange matrix is the
negative of the exchange matrix of the untwisted full seed in
Theorem~\ref{thm:fr-FL-input}.
\end{lemma}

\begin{proof}
We reverse all arrows of \(B=-B^{\mathrm Q}\) and compare the
result with the three families following \eqref{eq:fr-FL-functions}.
We begin with the two families in a single column. Write
\(v=\zeta_j+2s\) for \(s\in\Z\). By definition,
\(D_j(v+2)/2=\max\{0,\min\{m_j,-s\}\}\). Thus the endpoints
of the first family of arrows have heights
\[
 A_j(s)=\zeta_j+2s-2\max\{0,\min\{m_j,-s\}\},\qquad B_j(s)=A_j(s)+2 .
\]
Under the height correspondence, \(P_a(n)\) maps to the vertex
of height \(B_j(n+1)\). The vertex of height \(A_j(s)\) comes
from \(N_a(s-1)\) if present and from \(P_a(s-2)\) otherwise.
The three heights \(v-D_j(v+2)\), \(v+2-D_j(v+2)\) and
\(v-D_j(v)\) are respectively \(A_j(s)\), \(B_j(s)\) and
\(B_j(s-1)\). The reversed successor arrows ending at a positive
letter therefore run from \(A_j(s)\)
to \(B_j(s)\). The remaining arrows in the column are
\(N_a(n)\to P_a(n-1)\), which join successive red and green
vertices.

For adjacent roots \(a\in I_+\) and \(b\in I_-\), their images
\(j=\nu(a)\) and \(l=\nu(b)\) have heights
\((\zeta_j,\zeta_l)=(-1,0)\). The positive letters occur in the
order \(P_a(n),P_b(n),P_a(n+1)\). A negative copy, when present,
immediately precedes its positive letter. The interlacing and
nesting cases of \eqref{eq:fr-signed-matrix} therefore give two
inclined arrows for each \(n\) after reversal.

The arrow from \(P_a(n)\) ends at \(N_b(n)\) if present and
at \(P_b(n-1)\) otherwise. Its image is
\(B_j(n+1)\to A_l(n+1)\). The arrow from \(P_b(n)\) ends at
\(N_a(n+1)\) if present and at \(P_a(n)\) otherwise. Its image
is \(B_l(n+1)\to A_j(n+2)\). These are the inclined arrows of
the untwisted quiver for the two orderings of \((j,l)\). The
choice of endpoint depends only on the presence of the indicated
negative letter, so the calculation covers both ends even when
\(m_j\ne m_l\). The two matrices agree after arrow reversal.
\end{proof}

\begin{proposition}\label{prop:fr-seed-comparison}
For the middle word of Lemma~\ref{lem:fr-middle-word-minors} and
the two positive tails, the map \eqref{eq:fr-FL-height} identifies
all matrix coefficients with the functions of
\eqref{eq:fr-FL-functions}. It takes the signed-word exchange matrix to
the negative of the exchange matrix of the untwisted full seed in
Theorem~\ref{thm:fr-FL-input}.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:fr-comparison-labels} determines the correspondence
on every vertex. Lemma~\ref{lem:fr-comparison-minors} identifies
its matrix coefficient, and Lemma~\ref{lem:fr-comparison-matrix}
identifies every exchange-matrix entry.
\end{proof}

\begin{theorem}[The full coordinate ring in simply laced type]\label{thm:framed}
Let \(G\) be simply laced. Take either \(\sigma=1\) with any
Coxeter ordering or the data \((G,\sigma,J)\) of
Table~\ref{tab:root-data}. For any full seed of
Subsection~\ref{subsec:negative-insertions}, the chamber functions
\eqref{eq:fr-signed-functions} realize the seed in the function
field of the space of universal \(q\)-Wronskians. Its cluster
algebra and upper cluster algebra both equal the full coordinate ring
\begin{equation}\label{eq:framed}
 \OrdCl_{\overline w_0}=\U_{\overline w_0}=\R_\sigma
       =\C[G]\otimes\C[\theta_{i,k}:i\in J,\ k\in\Z].
\end{equation}
For the separated insertions of Proposition~\ref{prop:fr-GHL-seed},
the initial quiver in spectral coordinates is the corresponding
longest-element quiver. For every allowed placement of the
negative letters, the \(X_p\) realize the complexified cluster
algebra of this quiver.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:fr-seed-comparison} identifies the
transformed signed word with the untwisted seed, with the exchange
matrices differing by a simultaneous sign change. Pulling the seed of
Theorem~\ref{thm:fr-FL-input} back by the polynomial isomorphism
therefore gives a seed in the original coordinate field.

We fix a finite family of variables in the original signed word.
To recover them we undo the middle-word changes and the changes
in those tail blocks that contain the chosen intervals or meet
their end cuts. By Lemma~\ref{lem:fr-block-chambers} this requires
only finitely many mutations and permutations. The chosen
variables occur together in the resulting seed and hence are
algebraically independent. Every polynomial relation would
involve a finite family, so the full original family is
algebraically independent as well. In the other direction the
same local changes express each variable of the pulled-back
seed as a rational function of finitely many original variables.
The original variables therefore generate the same field.

The middle-word changes are finite. On each positive tail a cut
variable belongs to at most two successive blocks, and no arrow
joins distinct interiors. Lemma~\ref{lem:fr-finite-support}
therefore identifies the algebras generated by finite mutations
and the intersections of the Laurent rings. By
Theorem~\ref{thm:fr-FL-input} both algebras of the pulled-back seed
equal the full coordinate ring. This proves \eqref{eq:framed}.

For the separated insertions, Proposition~\ref{prop:fr-GHL-seed}
also identifies the initial exchange matrix in spectral
coordinates. In the untwisted case an arbitrary placement can be
changed to a separated one by moving finitely many negative letters
past positive letters. To change the reduced expression, we first
bring the negative letters together and apply braid moves.
Lemma~\ref{lem:fr-block-chambers} realizes these changes by finite
mutations and relabelings, so they preserve both algebras.
\end{proof}

\begin{lemma}\label{lem:finite-principal-signed}
Every finite family of principal minors belongs to the cluster of a suitable full seed.
\end{lemma}
\begin{proof}
The full seed may depend on the chosen finite family.
Translate all negative insertions far enough to the right that
they lie beyond the rightmost endpoint of the chosen intervals.
A translation by a multiple of the period of the positive word
preserves the orbit pattern and the separation of the insertions.
Only finitely many interchanges are needed.
The chamber moves of Lemma~\ref{lem:fr-block-chambers} retain
all boundary rows, so the resulting variables belong to a
single cluster. At each chosen interval the negative prefix is
now empty. Equation~\eqref{eq:fr-signed-functions} identifies
its variable with the prescribed principal minor.
\end{proof}

\section{The principal seed for the fixed subgroup}\label{sec:fixed-principal}
\label{sec:ordinary-folded}

In this section we derive the valued principal seed from the
\(QQ\)-relations in the fixed group. We then identify its upper
cluster algebra with the decorated coordinate ring by proving
regularity and restricting Laurent charts from the simply laced
group.

In the automorphism-twisted construction the universal $q$-Wronskian
took values
in the simply laced group \(\widetilde G\). We now use \(\rho\)
to define the connected fixed group \(G=(\widetilde G^\rho)^\circ\)
and to compare its minors with those of \(\widetilde G\). The
universal \(q\)-Wronskian takes values in \(G\) and its defining
equation has \(\sigma=1\). Each simple root of \(G\) occurs once
at every lattice step. The folded \(QQ\)-system therefore has the
same shift for every fundamental minor, with the Cartan
multiplicities of \(G\) appearing as exponents \cite{FKSZ,FHR}.

\subsection{Restriction of principal minors to the fixed subgroup}

In this subsection we identify the ambient minors that restrict to
the fixed-group principal minors and expand the Coxeter word by
replacing each simple reflection with the commuting reflections
in its orbit. We then verify the two torus gradings of the ambient
cluster variables, which control their weights under restriction
and mutation.

As in the fixed-type column of Table~\ref{tab:root-data}, the
groups of types \(B_n\) and \(C_n\) arise from \(D_{n+1}\) and
\(A_{2n-1}\), respectively.
For each simple-root label \(i\) of \(G\), let \(\widetilde O_i\)
be the corresponding \(\rho\)-orbit of simple roots of \(\widetilde G\).
For \(F_4\) and \(G_2\) we use the fixed-group numbering in
Table~\ref{tab:exceptional-orbits}. In particular, the long
\(G_2\) root has label \(1\) and comes from the central vertex of
\(D_4\). The short root has label \(2\) and comes from the orbit
of the three leaves. Replacing each \(s_i\) in the Coxeter word of
\(G\) by the product of the commuting reflections for
\(a\in\widetilde O_i\) gives a Coxeter word for the ambient group.

The restriction of an ambient principal minor depends only on
the orbit of its label. Indeed, for \(a\in\widetilde O_i\), the ambient fundamental
weight \(\widetilde\omega_a\) restricts to \(\omega_i\). The ambient
highest vector generates an irreducible \(G\)-submodule of highest
weight \(\omega_i\), and the ambient highest covector restricts to
its normalized highest covector. Evaluating the ambient principal
minor on \(G\) thus gives the principal \(G\)-minor.

\begin{proposition}
\label{prop:folded-ADE-inputs}
Every cluster variable obtained from the ambient principal seed
is a regular element of
\(\widetilde{\InvRing}={}^{\widetilde N_-}\mathbb C[\widetilde G]\otimes
\mathbb C[\widetilde\theta]\), where $\widetilde N_-$ is the negative
unipotent radical of the ambient group. Each such variable is
a weight vector for the left torus of
Subsection~\ref{subsec:inverse-group-coordinates} and is homogeneous
for the dominant grading, with degree equal to the negative of its
horizontal torus weight.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:upper-embedding}, each of these variables
lies in the regular invariant ring. For each root
$a$, the principal minor at $(a,k)$ has horizontal weight independent
of $k$. The two initial exchange
monomials use the same root labels with the same multiplicities.
Changing the lattice indices therefore leaves their horizontal
weights equal.

For the left torus calculation, \(c\) and \(\omega_a\) denote the
ambient Coxeter element and fundamental weights. This torus acts on the
inverse group element \(g_k^{-1}\) by right multiplication by
\(c^{-k}(h)^{-1}\), so the principal minor at \((a,k)\) has weight
\(-c^k\omega_a\). The identity
\[
 (1+c)\omega_a=
  \sum_{b\sim a,\ b\prec a}c\omega_b+
  \sum_{b\sim a,\ a\prec b}\omega_b
\]
expresses the weight balance in the initial exchange. Indeed, if $u$ is
the product of the simple reflections preceding $s_a$ in $c$, applying
$u^{-1}$ reduces the identity to
$\omega_a+s_a\omega_a=\sum_{b\sim a}\omega_b$.
In the two exchange monomials of \eqref{eq:principal-exchange} at
$(a,k)$, the difference of the weights is, up to sign,
$c^{k-1}(1-c)$ applied to the difference of the two sides above.
Thus both tori satisfy \eqref{eq:cluster-weight-balance}.
Equation~\eqref{eq:cluster-mutated-degree} preserves both weight
balances at each step of a finite mutation sequence. The Peter--Weyl
decomposition of the regular invariant ring identifies the negative
of the resulting horizontal weight with a dominant weight.
\end{proof}

\subsection{From \texorpdfstring{$QQ$}{QQ}-relations to the valued principal seed}\label{subsec:valued-qq}

In this subsection we derive the \(QQ\)-identity for fundamental
minors at two consecutive indices in the fixed group. We then
eliminate the companion minor common to two such identities to
obtain a regular formula for the first mutation and determine
the corresponding exchange column.

By \eqref{eq:ordinary-band}, we have \(g_k^{-1}=Z^kW_{-k}\).
The two fundamental minors used in the calculation are
\begin{equation}\label{eq:ordinary-QT}
 Q_{i,k}=\Delta_{\omega_i,\omega_i}(g_k^{-1}),
 \qquad Q^-_{i,k}=\Delta_{s_i\omega_i,\omega_i}(g_k^{-1}).
\end{equation}
In the notation of Section~\ref{sec:regularity}, these are
\(Q_{i,k}=q_i(g_k)\) and its companion minor \(Q^-_{i,k}=t_i(g_k)\).
Both use the highest-weight column of \(V(\omega_i)\), but only
the principal minor is invariant under the horizontal \(N_-\)-action.
With \(m_{ji}=-a_{ji}\) for \(j\ne i\), the Coxeter order determines
the index of each factor in the neighboring product
\begin{equation}\label{eq:ordinary-M}
 M_{i,k}=\prod_{j\prec i}Q_{j,k+1}^{m_{ji}}
                     \prod_{i\prec j}Q_{j,k}^{m_{ji}}.
\end{equation}

\begin{proposition}
\label{prop:ordinary-QQ}
For normalized universal \(q\)-Wronskians with \(\sigma=1\), the minors satisfy
\begin{equation}\label{eq:ordinary-QQ}
 Q_{i,k+1}Q^-_{i,k}-Q_{i,k}Q^-_{i,k+1}=M_{i,k}.
\end{equation}
The function
\[
 Q'_{i,k}=Q_{i,k+1}Q^-_{i,k-1}
                    -Q_{i,k-1}Q^-_{i,k+1}
\]
is regular and satisfies
\begin{equation}\label{eq:ordinary-exchange}
 Q_{i,k}Q'_{i,k}
   =Q_{i,k-1}M_{i,k}+Q_{i,k+1}M_{i,k-1}.
\end{equation}
\end{proposition}

\begin{proof}
We apply Proposition~\ref{input:fundamental-minor-identity} with
the Cartan matrix of the fixed group.
In the factorization
$g_{k+1}^{-1}=g_k^{-1}\prod_j^{\longrightarrow}z_j(\theta_{j,k})$
of \eqref{eq:ordinary-band}, the partial products immediately
before and after \(z_i\) are denoted by \(E\) and
\(F=Ez_i(\theta_{i,k})\), respectively. At $F$ we can read the
two columns in the minor identity from consecutive matrices.
Every factor \(z_j\) with \(j\ne i\) fixes \(v_{\omega_i}\). On the
rank-one string, $\widehat s_i v_{\omega_i}=-f_i v_{\omega_i}$ and
$z_i(t)\widehat s_i v_{\omega_i}=v_{\omega_i}$. It follows that
\[
 Fv_{\omega_i}=g_{k+1}^{-1}v_{\omega_i},\qquad
 F\widehat s_i v_{\omega_i}=Ev_{\omega_i}=g_k^{-1}v_{\omega_i}.
\]
It remains to evaluate the neighboring minors at $F$. For
$j\prec i$, the factors after $F$ fix $v_{\omega_j}$, so the
$j$th principal minor of $F$ is $Q_{j,k+1}$. For $i\prec j$,
the factors already included fix $v_{\omega_j}$, giving $Q_{j,k}$.
The identity at $F$ is therefore \eqref{eq:ordinary-QQ}.

The formula for $Q'_{i,k}$ is polynomial in regular coefficients.
Multiplying \eqref{eq:ordinary-QQ} at $k-1$ by $Q_{i,k+1}$
and at $k$ by $Q_{i,k-1}$ produces opposite coefficients of $Q^-_{i,k}$.
Adding the two relations cancels those terms and leaves
$Q_{i,k}(Q_{i,k+1}Q^-_{i,k-1}-Q_{i,k-1}Q^-_{i,k+1})$ on the left,
which proves \eqref{eq:ordinary-exchange}.
\end{proof}

To form the \emph{valued exchange matrix} \(B_G\), we take the
exponents in \(Q_{i,k-1}M_{i,k}\) with positive sign and those
in \(Q_{i,k+1}M_{i,k-1}\) with negative sign. In the simply laced
specialization this reverses all signs relative to
Proposition~\ref{prop:principal-seed}, interchanging the summands
in \eqref{eq:ordinary-exchange}. All vertices
\((i,k)\in I\times\Z\) are mutable. Column \((i,k)\) has entries
\begin{align}
 b_{(i,k-1),(i,k)}&=1,&
 b_{(i,k+1),(i,k)}&=-1,\label{eq:ordinary-matrix}\\
 b_{(j,k),(i,k)}&=m_{ji},&
 b_{(j,k-1),(i,k)}&=-m_{ji}
                           &&(i\prec j),\notag\\
 b_{(j,k+1),(i,k)}&=m_{ji},&
 b_{(j,k),(i,k)}&=-m_{ji}
                           &&(j\prec i),\notag
\end{align}
and all other entries are zero. For any positive integers \(\delta_i\) satisfying
\(\delta_i a_{ij}=\delta_j a_{ji}\), the diagonal matrix with
entry \(\delta_i\) at \((i,k)\) then skew-symmetrizes \(B_G\).
With common orbit labels, the fixed Cartan matrix is the
transpose of the Cartan matrix of the orbit sums in \eqref{eq:quantum-cartan},
so one can take \(\delta_i=\operatorname{ord}(\rho)/|\widetilde O_i|\).
Here the denominator counts ambient roots in a \(\rho\)-orbit.
In the fixed group each Miura ratio involves a shift of one
lattice site because \(\sigma=1\).
In the exceptional cases we use the fixed-group numbering of
Table~\ref{tab:exceptional-orbits}. The cluster and upper
cluster algebras of this seed are \(\OrdCl_G\) and \(\mathcal U_G\),
respectively.

For example, in type \(G_2\), the Cartan matrix
\(A=\left(\begin{smallmatrix}2&-1\\-3&2\end{smallmatrix}\right)\)
and the order \(1\prec2\) give
\[
\begin{aligned}
 Q_{1,k}Q'_{1,k}
   &=Q_{1,k-1}Q_{2,k}^{3}
                   +Q_{1,k+1}Q_{2,k-1}^{3},\\
 Q_{2,k}Q'_{2,k}
   &=Q_{2,k-1}Q_{1,k+1}
                   +Q_{2,k+1}Q_{1,k}.
\end{aligned}
\]
The exponents three and one distinguish the two directions of the
triple edge in the fixed group. The shifts along a root column are
one in both exchanges. In type \(D_4\), triality fixes the central
node and cycles the three outer nodes. The corresponding Miura
shifts are one and three lattice sites.

To write \eqref{eq:ordinary-QQ} as a \(q\)-difference identity,
set \(W_j=W(q^ju)\) and introduce the functions and Cartan factors
\[
 P_i^+(u)=\Delta_{\omega_i,\omega_i}(W(u)),\qquad
 P_i^-(u)=\Delta_{s_i\omega_i,\omega_i}(W(u)),
 \qquad
 \zeta_i=\omega_i(Z),\quad \widehat\zeta_i=(s_i\omega_i)(Z).
\]
At \(k=-1\) the two group elements are \(g_0^{-1}=W(u)\) and
\(g_{-1}^{-1}=Z^{-1}W(qu)\). Multiplying \eqref{eq:ordinary-QQ} by
\(\zeta_i\widehat\zeta_i=\prod_{j\ne i}\zeta_j^{m_{ji}}\) gives
\[
 \zeta_iP_i^+(u)P_i^-(qu)
 -\widehat\zeta_iP_i^+(qu)P_i^-(u)
 =\prod_{j\prec i}\zeta_j^{m_{ji}}
       \prod_{j\prec i}P_j^+(u)^{m_{ji}}
       \prod_{i\prec j}P_j^+(qu)^{m_{ji}}.
\]
This is the folded $QQ$-system for a $(G,q)$-oper in the untwisted construction,
with all prescribed polynomial factors equal to one \cite{FKSZ,FHR}.

\subsection{The initial cluster torus and regularity}

In this subsection we identify the cluster torus of the principal
seed and prove regularity of the first mutated variables. To rule
out poles along each divisor \(Q_{i,k}=0\), we compare the initial
chart with the chart obtained by mutation at \((i,k)\). This places
the upper cluster algebra inside the decorated coordinate ring.

For the fixed group we have \(\sigma=1\), so every orbit is a
singleton. By Proposition~\ref{prop:principal-torus} the minors
\(Q_{i,k}\) are algebraically independent, and inverting them
in \(\InvRing_G\) gives the Laurent ring
\(\C[Q_{i,k}^{\pm1}:i\in I,\ k\in\Z]\).
Each root occurs in the next block, so the Miura coordinates in
\eqref{eq:miura-ratios} are \(Q_{i,k+1}/Q_{i,k}\).

\begin{lemma}\label{lem:ordinary-regular}
One has
\(\OrdCl_G\subseteq\mathcal U_G\subseteq\InvRing_G\).
Each \(Q_{i,k}\) is prime in \(\mathcal R_G\) and is
relatively prime to the variable \(Q'_{i,k}\) obtained by its first mutation.
\end{lemma}

\begin{proof}
In the coordinates of \eqref{eq:ordinary-rings} at index $k$,
the variable $Q_{i,k}$ is a fundamental principal minor in the
group factor. The group coordinate ring modulo this minor is a
domain by Proposition~\ref{input:prime-fundamental-minors}.
Adjoining the independent section parameters preserves this
property, so $Q_{i,k}$ is prime in $\mathcal R_G$. Distinct
initial variables are nonassociate because they are algebraically
independent and the units of $\mathcal R_G$ are constants.

Proposition~\ref{prop:ordinary-QQ} gives a polynomial expression
for $Q'_{i,k}$, hence regularity. The exchange relation expresses
the same variable as a quotient of invariants. Algebraic
independence rules out cancellation in the numerator, so
$Q'_{i,k}$ is a nonzero regular invariant. The horizontal weights are
\[
 \operatorname{wt}(Q_{i,k})=-\omega_i,\qquad
 \operatorname{wt}(Q'_{i,k})=-\sum_{j\ne i}m_{ji}\omega_j .
\]
If $Q_{i,k}$ divided $Q'_{i,k}$ in $\mathcal R_G$, their quotient
would be a nonzero regular invariant of weight
$\omega_i-\sum_{j\ne i}m_{ji}\omega_j$. The positive coefficient
of $\omega_i$ rules out this weight in the Peter--Weyl
decomposition of $\InvRing_G$, whose horizontal weights are all
antidominant. Hence $Q_{i,k}$ and $Q'_{i,k}$ are relatively prime.

By Lemma~\ref{lem:regularity-first-mutations},
\(\mathcal U_G\subseteq\mathcal R_G\). Each element of
\(\mathcal U_G\) is invariant because its initial Laurent
expression uses only principal minors. This gives
\(\mathcal U_G\subseteq\InvRing_G\), and the Laurent
phenomenon gives \(\OrdCl_G\subseteq\mathcal U_G\).
\end{proof}

\subsection{Upper cluster algebras of finite strips}

In this subsection we reduce the Laurent test for horizontal
\(N_-\)-invariants to the initial chart and its first mutations on
finite strips. We then lift the invariants to the ambient simply
laced group and restrict their Laurent expressions to prove that
they lie in \(\mathcal U_G\).

For \(a<b\), the strip from \(a\) to \(b\) consists of the vertices
\((i,k)\) with \(a\le k\le b\), with the two boundary levels frozen.
Every neighbor of an internal vertex occurs in the strip, so the
internal exchange columns agree with those of the infinite seed.
In its Laurent rings we invert the internal variables and keep
the boundary minors polynomial. Each neighboring chart in the
following test is obtained by one mutation of the initial seed.

\begin{lemma}
\label{lem:ordinary-upper-bound}
The global upper cluster algebra is the intersection of the
initial Laurent ring and the Laurent rings obtained by one mutation.
For any finite restriction of the valued principal seed with complete
mutable columns, the upper cluster algebra formed with polynomial frozen
variables is contained in \(\mathcal U_G\).
\end{lemma}

\begin{proof}
We pair each mutable strip vertex $(i,k)$ with the row $(i,k-1)$.
In the order of increasing $k$, followed at each level by the
Coxeter order, these rows and columns form a square minor. By
\eqref{eq:ordinary-matrix}, a nonzero entry in row $(j,\ell-1)$
of column $(i,k)$ requires $\ell\ge k$, and at $\ell=k$ an
off-diagonal entry requires $i\prec j$. The minor is lower triangular
with diagonal entries $1$. The extended strip matrix therefore has
full column rank.

Any finite set of vertices lies in the interior of a sufficiently
large strip. Equation~\eqref{eq:ordinary-matrix} places all nonzero
entries of each interior column in that strip. The first assertion
of Lemma~\ref{lem:cluster-window-upper} therefore identifies the
global upper cluster algebra with the intersection of the initial Laurent
ring and those obtained by a single mutation. The second assertion applies to any
finite restriction with complete mutable columns and polynomial
frozen variables. In particular, if
$b$ is a boundary vertex of a strip, a nonnegative power $x_b^n$ in
an initial Laurent expansion becomes $\mathsf E_b^n/(x'_b)^n$ in the first
global mutation at $b$, where $\mathsf E_b=x_bx'_b$ is the exchange polynomial.
Thus polynomial dependence on $x_b$ supplies the required global
Laurent expression at this boundary.
\end{proof}

It remains to show that every invariant regular function is Laurent
in the initial chart and after each single mutation. For the mutation
at \((i,k)\) we will use the ambient chart obtained by mutating all
vertices \((a,k)\) with \(a\in \widetilde O_i\). Distinct ambient minors can
coincide on \(G\), so restriction is defined here on the relevant
Laurent rings. It suffices to check that the variables inverted in
each chart remain nonzero as functions on the fixed group.

\begin{lemma}
\label{lem:ordinary-first-orbit-descent}
Restriction from the ambient simply laced group maps its decorated
ring onto the decorated ring of the fixed group. The latter lies
in the upper cluster algebra of the valued principal seed.
\[
 \widetilde{\InvRing}\twoheadrightarrow\InvRing_G
 \subseteq\mathcal U_G.
\]
Here $\widetilde{\InvRing}$ is the decorated ring for the expanded Coxeter word.
\end{lemma}

\begin{proof}
For $a\in \widetilde O_i$, the highest vector of the ambient
fundamental module of highest weight $\widetilde\omega_a$
generates a $G$-submodule of highest weight $\omega_i$. The ambient
highest covector takes value $1$ on that vector. Its restriction to
the submodule is thus the normalized highest covector, and varying
the column vector in that submodule gives all fundamental coefficients
of degree $\omega_i$ on $G$. Together these coefficient spaces
generate $ {}^{N_-}\C[G]$ under Cartan multiplication. Since
$\widetilde\theta_{a,k}$ restricts to $\theta_{i,k}$, the restriction
map is also onto the polynomial factor of $\InvRing_G$. This proves
surjectivity.

Each $f\in\InvRing_G$ therefore has a regular lift
$\widetilde f\in\widetilde{\InvRing}$. By
Theorem~\ref{thm:dec-upper}, this lift is Laurent in the ambient
initial cluster and in the cluster reached by mutating the vertices
$\{(a,k):a\in \widetilde O_i\}$. There are no edges between these vertices,
so their mutations commute. By \eqref{eq:cluster-folded-column}, the ambient exchange
monomials restrict to the two monomials of \eqref{eq:ordinary-exchange}. Hence every
mutated variable in the orbit restricts to $Q'_{i,k}$, which is
nonzero, and the variables outside the orbit restrict to the other
initial minors. Restriction consequently extends to a homomorphism
from this ambient Laurent ring to the Laurent ring of the valued
seed after mutation at $(i,k)$. Restriction also maps the initial ambient Laurent ring to the
initial Laurent ring of the valued seed, since each ambient
principal minor restricts to an invertible minor there.

The restricted expressions for $f$ are therefore Laurent in the
initial valued chart and in each chart obtained by a single
mutation at $(i,k)$. Lemma~\ref{lem:ordinary-upper-bound} identifies
the intersection of these Laurent rings with $\mathcal U_G$.
\end{proof}

\begin{theorem}[The principal upper cluster algebra of the fixed group]
\label{thm:ordinary-folded-upper}
Let \(G\) be the connected fixed group of type \(B_n,C_n,F_4\) or
\(G_2\), and take \(\sigma=1\). For every Coxeter ordering the upper
cluster algebra of the valued principal seed is the ring of horizontal
\(N_-\)-invariants on the space of universal \(q\)-Wronskians. Thus
\[
 \OrdCl_G\subseteq\U_G=\InvRing_G
   ={}^{N_-}\C[G]\otimes\C[\theta_{i,k}:i\in I,\ k\in\Z].
\]
\end{theorem}

\begin{proof}
Lemma~\ref{lem:ordinary-first-orbit-descent} gives
\(\InvRing_G\subseteq\mathcal U_G\), and
Lemma~\ref{lem:ordinary-regular} gives
\(\OrdCl_G\subseteq\mathcal U_G\subseteq\InvRing_G\).
The resulting equality gives the displayed invariant ring by
\eqref{eq:ordinary-rings}.
\end{proof}

To decide whether \(\OrdCl_G=\InvRing_G\), we first ask how
to obtain the Steinberg parameters \(\theta_{i,k}\) by mutation.

\section{Steinberg parameters as cluster variables}\label{sec:steinberg-mutations}

In this section we construct finite mutation sequences that produce
the Steinberg parameters. We first show that in simply laced type the
last mutation in column \(i\) gives exactly \(\theta_{i^*,0}\), where
\(w_0\omega_i=-\omega_{i^*}\). We then show that the corresponding
mutation on the connected fixed group gives \(\theta_{i,0}\).

Each Steinberg parameter belongs to the upper cluster algebra, so it
is Laurent in every chart. To prove cluster generation, we need
polynomial expressions in cluster variables. Realizing the
parameters themselves as cluster variables gives such expressions
directly.

\subsection{Mutation sequences for Steinberg parameters in simply laced type}
\label{bax:ade-sweep}

In this subsection we describe a finite sequence of mutations in
the simply laced principal seed. We first compute the entries of
the exchange columns below the upper frozen boundary. We then
identify the final variable in each column using the coordinates
of a band.

Throughout this subsection \(G\) has type \(A\), \(D\), or \(E\),
and \(\sigma=1\). By the convention of
Subsection~\ref{subsec:wr-rings}, horizontal weight \(-\lambda\)
corresponds to dominant degree \(\lambda\). Thus \(Q_{i,k}\) and
\(\theta_{i,k}\) have dominant degrees \(\omega_i\) and \(0\),
respectively. For \(w=\sum_jw_j\omega_j\) we write
\(p(w)=\sum_j[w_j]_+\omega_j\) for its positive part and
\(p(w)_j=[w_j]_+\) for the coefficient of \(\omega_j\).

A Coxeter word \(c=s_{i_1}\cdots s_{i_\ell}\) orders the simple
roots, where \(\ell\) is the rank. The height function \(\xi\)
decreases by one along every edge directed in that order.
We write \(i^*=\nu(i)\) for the opposition involution of
Subsection~\ref{subsec:band-identification}, so
\(w_0\omega_i=-\omega_{i^*}\). The mutations below follow the
reverse Coxeter order. We therefore use the depth \(m_i(c^{-1})\)
in place of \(m_i(c)\) from
Proposition~\ref{prop:external-untwisted-gluing}. Indeed,
\(c^{-s}\omega_i=-\omega_{i^*}\) is equivalent to
\(c^s\omega_{i^*}=-\omega_i\). With \(h\) the Coxeter number,
our notation in this section is
\begin{equation}\label{bax:depths}
 m_i=m_i(c^{-1})=m_{i^*}(c)=\frac{h+\xi_{i^*}-\xi_i}2.
\end{equation}
On an edge
\(i\to j\), one has \(\xi_j-\xi_i=-1\), whereas
\(\xi_{j^*}-\xi_{i^*}\) is \(1\) or \(-1\).
Consequently \(m_j-m_i\) is \(0\) or \(1\).

The finite strip has vertices \((i,k)\) with
\(-m_i\le k\le1\). Its vertices at \(k=-m_i\) and \(k=1\)
are frozen, and the remaining vertices are mutable. The extended
matrix retains the complete mutable columns of the principal seed,
including all nonzero entries in the frozen boundary rows. In
the sign convention of \eqref{eq:iva-mutation}, the vertical entries in
column \((i,k)\) are
\[
 b_{(i,k-1),(i,k)}=1,\qquad
 b_{(i,k+1),(i,k)}=-1.
\]
For each edge with \(i\) preceding \(j\), its other entries in
that column are
\[
 b_{(j,k),(i,k)}=1,\qquad
 b_{(j,k-1),(i,k)}=-1;
\]
the entries for an earlier neighbor follow by skew-symmetry.
We use the orientation of \eqref{eq:ordinary-matrix} throughout
this section.
The bound on the depth difference along an edge puts every
neighbor of a mutable vertex in the strip. An outside row thus
vanishes on the internal columns. At an internal mutation its
correction is zero because the pivot entry in that row is zero.
Induction keeps all internal columns complete.

The finite mutation sequence proceeds in rounds. In round
\(s\ge1\), it visits the roots in reverse order of \(c\).
A root \(i\) with \(s\le m_i\) contributes the block
\begin{equation}\label{bax:sweep-word}
 (i,0),(i,-1),\ldots,(i,-m_i+s),
\end{equation}
and drops out after round \(s=m_i\). The blocks in a given
column decrease in length by one at each round, for a total of
\(\sum_i m_i(m_i+1)/2\) mutations.

For example, take \(c=s_1s_2\) in type \(A_2\) as in
Subsection~\ref{subsec:band-identification}. There
\((m_1(c),m_2(c))=(2,1)\), so \eqref{bax:depths} gives
\((m_1,m_2)=(1,2)\). The first round visits
\((2,0),(2,-1),(1,0)\), and the second visits only \((2,0)\).

\paragraph{The mutation sequence in band coordinates.}
To compare \eqref{bax:sweep-word} with the sequence in
\cite[\S6.1]{FL}, we use the pinning-preserving automorphism of
\(G\) induced by \(i\mapsto i^*\), also denoted by \(\nu\).
We apply it to the band \(g_k^+=g_k\dot w_0\) of
Subsection~\ref{subsec:band-identification}. The resulting band
and its Coxeter element are
\[
 b_k=\nu(g_k\dot w_0),\qquad d=\nu(c)=w_0cw_0,\qquad
 b_kb_{k+1}^{-1}=\nu(a_k)\in\Sigma_d .
\]
The mutation order in \cite[\S6.1]{FL} is therefore given by
\(\widetilde d=w_0d^{-1}w_0=c^{-1}\), and the depth of column \(i\)
is \(m_i(d)=m_{i^*}(c)=m_i\).

For \(\widetilde d\) we can take the heights \(-\xi_i\).
The vertex \((i,k)\) then has spectral coordinate
\(r=2(k+1)-\xi_i\), so the index \(r_i-1\) of
\cite[Proposition~6.2]{FL} is \(k\). The vertical arrows increase
\(r\) by two and the inclined arrows decrease it by one, giving
the entries above. At this vertex the initial variable is
\[
 \dot{\Delta}_{w_0\omega_i,\omega_i}(b_k)
 =\dot{\Delta}_{w_0\omega_{i^*},\omega_{i^*}}(g_k\dot w_0)
 =Q_{i,k}.
\]
The first equality uses the pinning and the second is the
identification in Subsection~\ref{subsec:band-identification}.
The second component of the bidegree in \cite[\S6.1]{FL} agrees
with our dominant degree, since both assign \(\omega_i\) to this
initial variable.

\begin{citedresult}
\label{bax:input-section-sweep}
For the simply laced principal seed, the sequence
\eqref{bax:sweep-word} has the following properties.
Immediately after a vertex in column \(i\) mutates in round
\(s\), its dominant degree is \(p(c^{-s}\omega_i)\).
At the first mutation of that block, the positive entries in its
column are the entry \(1\) at \((i,-1)\) and the entries
\(p(c^{-s}\omega_i)_j\) at the upper frozen vertices
\((j,1)\). At each subsequent mutation in the block, the only
positive entries are those of the two vertical neighbors, both
equal to \(1\).
\end{citedresult}

With the above identification, the degree formula is the second
component of \cite[(35)]{FL}. The positive entries are given by
rules (A) and (B) in the proof of \cite[Lemma~6.9]{FL}.

\paragraph{The remaining entries of the exchange columns.}
For this calculation we omit the upper frozen rows. Their entries
can be recovered from the weight balance in each exchange, since
the variables in those rows have degrees \(\omega_j\), a basis of
the weight lattice. We complete the retained matrix to
a skew-symmetric matrix by adjoining the frozen columns and
setting the initial entries between frozen vertices to zero.
We write its entries as pairings
\(b_{pq}=\langle E_p,E_q\rangle\) of basis vectors indexed by
the retained vertices. At a mutable vertex \(v\), called the pivot,
we change the basis by
\[
 E'_v=-E_v,\qquad E'_p=E_p+[b_{pv}]_+E_v\quad(p\ne v).
\]
The pairings with the pivot change sign. For \(p,q\ne v\) we have
\[
 \begin{aligned}
 \langle E'_p,E'_q\rangle-b_{pq}
   &=[b_{pv}]_+b_{vq}+b_{pv}[b_{qv}]_+\\
   &=[b_{pv}]_+[b_{vq}]_+-[-b_{pv}]_+[-b_{vq}]_+ .
 \end{aligned}
\]
This is the matrix mutation rule of
Subsection~\ref{subsec:cluster-mutation}. No entry between frozen
vertices enters the calculation of a mutable column.
We call the coordinate row of \(E_v\) in the initial basis the
\emph{pivot row}.

\begin{lemma}
\label{bax:sweep-row-operation}
After the upper frozen rows are omitted, the changes of basis
act separately in each root column. In a column of depth \(m\),
let \(e_u\) denote the initial basis vector at level \(-u\) for
\(0\le u\le m\). After \(r\) complete blocks in this column,
\(1\le r\le m\), the basis vector at level \(-u\) is
\begin{equation}\label{bax:sweep-row-formula}
 E_u^{(r)}=
 \begin{cases}
 e_{u+r},&0\le u<m-r,\\
 -\displaystyle\sum_{t=r-1}^{m-1}e_t,&u=m-r,\\
 -e_{m-1-u},&m-r<u<m,\\
 \displaystyle\sum_{t=0}^{m}e_t,&u=m.
 \end{cases}
\end{equation}
At level \(-u\) in round \(s\), the pivot row before mutation is
\(\sum_{t=s-1}^{u+s-1}e_t\).
\end{lemma}

\begin{proof}
The positive entries in a retained column come only from its
vertical neighbors, by Proposition~\ref{bax:input-section-sweep}.
The row operation adds the pivot row to each positive neighbor
row and then negates the pivot row. Consequently the row-basis
changes remain within a root column. A block through
\(0,\ldots,L\) sends
\[
 e_u\longmapsto e_{u+1}\ (u<L),\qquad
 e_L\longmapsto-\sum_{t=0}^{L}e_t,\qquad
 e_{L+1}\longmapsto\sum_{t=0}^{L+1}e_t.
\]
Repeating this operation with the block shortened by one at
each round gives \eqref{bax:sweep-row-formula}. Within round
\(s\), each pivot adds its row to the next one. By the time
the mutation reaches level \(-u\), the pivot row is the sum of
the successive basis vectors \(e_{s-1},\ldots,e_{u+s-1}\).

\end{proof}

\begin{lemma}\label{bax:sweep-row-basis}
At the pivot \((i,-u)\) in round \(s\), the negative entries
of its retained exchange column are exactly \(-1\) at the
same-level vertices \((j,-u)\) with \(j\sim i\).
\end{lemma}

\begin{proof}
The pivot row is \(\sum_{t=s-1}^{u+s-1}e_t\) by
Lemma~\ref{bax:sweep-row-operation}.
Suppose \(j\) follows \(i\) in the Coxeter word. Since the round
proceeds in reverse order, \(j\) has already completed its
\(s\)-th block. Pairing the initial basis vectors of column \(j\)
with the pivot in column \(i\) gives the functional
\[
 f_+(e_t)=\delta_{t,s-1}-\delta_{t,u+s}.
\]
The depth of column \(j\) satisfies \(m_j\in\{m_i,m_i+1\}\), so
\(u\le m_j-s\). Evaluating \(f_+\) on the rows in \eqref{bax:sweep-row-formula}
gives \(-1\) at row \(u\) and zero at every other row. The
same evaluation covers \(u=m_j-s\), when the row is a negative
sum. The positive sum at the frozen boundary has value zero.

If \(j\) precedes \(i\) in the Coxeter word, it has completed
\(s-1\) blocks. The corresponding functional is
\[
 f_-(e_t)=\delta_{t,s-2}-\delta_{t,u+s-1}.
\]
Here \(m_j\in\{m_i,m_i-1\}\) gives
\(u\le m_j-s+1\). Substitution in the same formula again
gives \(-1\) precisely at row \(u\), including its possible
boundary row. For \(s=1\) the neighbor still has its initial
rows, and the formula uses \(\delta_{t,-1}=0\).
There are no entries from nonadjacent root columns. The
within-column tridiagonal block gives only the one or two
positive vertical entries of
Proposition~\ref{bax:input-section-sweep}, so these are all
the negative entries in the retained column.
\end{proof}

We now return to the full strip, including both frozen boundaries,
to identify the variable at level zero at the end of each column.

\begin{corollary}
\label{bax:normalized-endpoints}
The last mutation in column \(i\) of \eqref{bax:sweep-word}
produces \(\theta_{i^*,0}\) at \((i,0)\).
\end{corollary}

\begin{proof}
In the band \((b_k)\), the initial variable at \((i,0)\) is
\[
 \dot{\Delta}_{w_0\omega_i,\omega_i}(b_0)
 =\dot{\Delta}_{d^{m_i}\omega_i,\omega_i}(b_0).
\]
Taking the exponent \(m_i\) in \cite[Lemma~6.9]{FL} shows
that the new variable at this vertex has bidegree
\((\omega_i-d\omega_i,0)\). By \cite[Lemma~6.7]{FL} it is
a scalar multiple of \(\Delta_{\omega_i,\omega_i}(b_0b_1^{-1})\).
For the sequence used here, the proof of
\cite[Proposition~6.5]{FL} gives this identification, and
\cite[Remark~6.16 and the proof of Proposition~8.2]{FL} show
that the scalar is \(1\).
Since \(b_0b_1^{-1}=\nu(a_0)\), the resulting variable is
\[
 \Delta_{\omega_i,\omega_i}(\nu(a_0))
 =\Delta_{\omega_{i^*},\omega_{i^*}}(a_0)
 =\theta_{i^*,0}.
\]
Indeed, in the product \eqref{eq:frame-recurrence} the factors
to the right of \(z_{i^*}(\theta_{i^*,0})\) fix the highest vector
of weight \(\omega_{i^*}\), and those to the left fix its coefficient
covector. The remaining matrix coefficient is \(\theta_{i^*,0}\)
by \eqref{eq:elementary}.
\end{proof}

\subsection{Mutation sequences for Steinberg parameters in the fixed subgroup}

In this subsection we work with the connected fixed group \(G\)
and put \(m=h/2\), where \(h\) is its Coxeter number. We first
identify the upper cluster algebra of the strip \(-m\le k\le0\)
with the ring of \(N_-\)-invariant functions of the initial group element
\(W_0\). We then add level \(1\), making level \(0\) mutable, and
show that the resulting mutations produce the Steinberg parameters
as cluster variables.

The length of the first strip comes from the Coxeter word.
For every Coxeter ordering in the four fixed-group types we have
\[
 c^m=w_0=-1,\qquad
 m=\tfrac12h=\begin{cases}
 n&\text{in types } B_n,C_n,\\
 6&\text{in type }F_4,\\
 3&\text{in type }G_2,
 \end{cases}
\]
and the repeated Coxeter word for \(c^m\) is reduced.
Indeed the characteristic polynomial of
a Coxeter element is \(x^n+1\) in types \(B_n,C_n\),
\(x^4-x^2+1\) in type \(F_4\), and \(x^2-x+1\) in
type \(G_2\).  These follow by multiplying the simple-reflection
matrices for one ordering and using conjugacy of Coxeter elements.
In each case the characteristic polynomial divides \(x^m+1\). The
Cayley--Hamilton theorem therefore gives \(c^m=-1\).
This element sends all positive roots to negative roots and
therefore is \(w_0\). Finally, with \(r=\operatorname{rank}G\)
we have \(rm=|\Phi_+|\), so the displayed expression is reduced.

A minor frozen at the boundary of a finite strip is mutable in
the infinite seed. Mutating it there introduces its vertical
neighbor outside the strip. The next lemma explains why this
extra variable rules out negative powers of the boundary minor.

\begin{lemma}
\label{lem:boundary-laurent-exponents}
If \(x,y\) are algebraically independent over a field \(L\) and
\(x'=(uy+v)/x\) for \(u,v\in L^\times\), the following equality holds
in \(L(x,y)\)
\[
  L[x^{\pm1}]\cap L[y^{\pm1},(x')^{\pm1}]=L[x].
\]
\end{lemma}

\begin{proof}
The exchange polynomial \(\mathsf E=uy+v\) is a nonunit in
\(L[y^{\pm1}]\) because \(u,v\) are nonzero. By the
divisibility test preceding \eqref{eq:cluster-neighbor-charts},
if \(f=\sum_n a_nx^n\) with \(a_n\in L\) lies in both Laurent
rings, then \(\mathsf E^d\) divides \(a_{-d}\) in \(L[y^{\pm1}]\) for
each \(d>0\). Every nonzero element of \(L\) is a unit there,
so \(a_{-d}=0\). Conversely, \(x=\mathsf E/x'\) belongs to the second
Laurent ring and hence so does \(L[x]\).
\end{proof}

Let \(C\) be the strip on levels \(-m,\ldots,0\), with both ends
frozen. Write \(R=\C[N_-\backslash G]\) for the invariant ring of
the initial group element \(W_0\) in \eqref{eq:ordinary-rings}, and let
\(K_C\) be the field generated by the strip minors.

\begin{lemma}
\label{lem:initial-frame-chamber-field}
The variables of \(C\) are the chamber minors of the reduced word
\(c^{-m}\) at \(W_0\), together with the initial fundamental minors.
The two boundary families are the principal and opposite fundamental
minors. These strip variables generate the full invariant field,
\(K_C=\Frac R\).
\end{lemma}

\begin{proof}
For \(0\le t\le m\), reducedness of \(c^{-m}\) gives
\begin{equation}\label{eq:ordinary-anchor-minor}
 Q_{i,-t}=\Delta_{\omega_i,c^{-t}\omega_i}(W_0).
\end{equation}
Indeed \(z_j(t)^{-1}=\dot s_j^{-1}x_j(-t)\). For a suffix \(v\)
of the reduced word extended on the left by \(s_j\),
\(v^{-1}\alpha_j\) is positive. Hence $\dot v^{-1}x_j(-t)\dot v$ belongs to a
positive root subgroup and fixes the highest vector. Equivalently, \(x_j(-t)\) fixes the
extremal vector of weight \(v\omega_i\), so the factor \(z_j(t)^{-1}\)
acts on it as \(\dot s_j^{-1}\). Induction gives the representative
of \(c^{-t}\) in the minor convention \eqref{eq:highest-minors}.

Write \(c=s_{i_1}\cdots s_{i_r}\). In the reduced word
\(c^{-m}=(s_{i_r}\cdots s_{i_1})^m\), the \(t\)th occurrence
of \(i_a\) is in position \(tr+1-a\). The letters to its right
in that block fix \(\omega_{i_a}\). Thus the prefix ending there
sends \(\omega_{i_a}\) to \(c^{-t}\omega_{i_a}\), and its chamber
minor is \(Q_{i_a,-t}\) by \eqref{eq:ordinary-anchor-minor}.
The last occurrences, at \(t=m\), give the opposite fundamental
minors. The principal minors at \(t=0\) form the other boundary.

We first compare the matrices after deleting the rows at \(t=0\).
We use the reduced-word formula of
\cite[Proposition~7.2]{GYIntegral} with all arrows reversed.
In column \((i,-t)\), \(1\le t<m\), the successor of \(i\)
contributes \(1\) at \((i,-t-1)\) and its predecessor contributes
\(-1\) at \((i,-t+1)\) when \(t>1\).
For a neighbor \(j\) of \(i\), the nonzero entries come from
the \(j\)-intervals interlacing with the interval from the
\(t\)th to the \((t+1)\)st occurrence of \(i\). If \(i\prec j\),
then \(j\) precedes \(i\) in each reversed block. The interlacing
intervals start in blocks \(t\) and \(t+1\), giving \(m_{ji}\)
at \((j,-t)\) and \(-m_{ji}\) at \((j,-t-1)\). If \(j\prec i\),
they start one block earlier, giving \(m_{ji}\) at \((j,-t+1)\)
and \(-m_{ji}\) at \((j,-t)\), with the level-zero row omitted. These are exactly the retained entries of
\eqref{eq:ordinary-matrix}, including the frozen rows at level \(-m\).

By \eqref{eq:ordinary-anchor-minor}, \(K_C\subseteq\Frac R\).
The number of strip minors is \(|\Phi_+|+r=\dim R\),
so their algebraic independence makes \(\Frac R\) algebraic
over \(K_C\). By Proposition~\ref{prop:principal-torus} with
\(\sigma=1\), adjoining the principal variables outside the strip embeds \(\Frac R\) in a
purely transcendental extension of $K_C$. Every expression uses
only finitely many variables, and $K_C$ is relatively algebraically
closed in each such extension. Hence $\Frac R=K_C$.
\end{proof}

\begin{lemma}
\label{lem:ordinary-anchor}
The strip \(C\) gives the standard basic-affine seed at \(W_0\).
Its upper cluster algebra \(\U_C\), formed with polynomial frozen
variables, satisfies
\(\U_C=R={}^{N_-}\C[G]\subseteq\U_G\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:initial-frame-chamber-field}, the field of the
basic-affine chamber seed is \(K_C=\Frac R\).
Theorem~\ref{thm:ordinary-folded-upper} puts \(R\) inside
\(\mathcal U_G=\InvRing_G\).

In any seed reached by mutations internal to the strip, every
outside row remains zero on the internal columns, and its entries
in the boundary columns retain their initial values. Indeed, both
assertions hold initially. Each correction in an outside row under
mutation at an internal vertex $k$ contains the entry in its
column $k$, which is zero. It follows that the internal mutations
are the same in the strip and globally. For $f\in R\subseteq
\mathcal U_G$, global Laurentness gives a Laurent polynomial in all current
variables. Since \(f\in K_C\), \eqref{eq:laurent-restriction}
shows that only strip variables occur.

We next check that the boundary variables occur polynomially.
For each boundary vertex \(b\), its vertical neighbor \(y\) just
outside the strip retains the entry \(\pm1\) in column \(b\)
after any internal mutation sequence. In the global exchange at \(b\),
exactly one monomial uses \(y\), with exponent one. The exchange
therefore has the form \(x_bx'_b=uy+v\), with \(u,v\in L^\times\)
for the field \(L\) generated by the current variables other than
\(x_b\) and \(y\). The Laurent expansion of \(f\) before
this mutation uses only strip variables, so \(f\in L[x_b^{\pm1}]\).
Global Laurentness after mutation gives
\(f\in L[y^{\pm1},(x'_b)^{\pm1}]\).
Lemma~\ref{lem:boundary-laurent-exponents} rules out negative
powers of \(x_b\). This holds for every boundary vertex and every
internal mutation chart, proving \(R\subseteq\U_C\).

Conversely, Lemma~\ref{lem:ordinary-upper-bound} gives
$\U_C\subseteq\mathcal U_G=\InvRing_G$.
As $\U_C\subseteq K_C=\Frac R$ and
$\InvRing_G=R[\theta]$, one obtains
$\U_C\subseteq R[\theta]\cap\Frac R=R$.
Together with $R\subseteq\U_C$, this gives the asserted equality
over the polynomial ring in the boundary minors.
\end{proof}

In the first strip the level-zero minors were frozen. To mutate
them and obtain the section parameters, we enlarge the strip to levels
\(-m,\ldots,1\), with both ends frozen. The mutations run through
the simple roots in reverse Coxeter order in each round
\(s=1,\ldots,m\). Within column \(i\), they visit the vertices
\begin{equation}\label{eq:ordinary-sweeps}
 (i,0),(i,-1),\ldots,(i,-m+s).
\end{equation}
This gives \(rm(m+1)/2\) mutations in all. To transfer the
calculation from the simply laced strip to the fixed group, we use
the positive exchange entries in the ambient mutation sequence.

\begin{proposition}
\label{input:ambient-section-sweeps}
For a simply laced Coxeter word \(c_{\mathrm a}\) satisfying
\(c_{\mathrm a}^{m}=w_0\) with reduced concatenation and \(m\ge2\),
the mutation sequence \eqref{eq:ordinary-sweeps} has final variable
at \((a,0)\) equal to \(\theta_{a^*,0}\), where \(a^*\)
is the image of \(a\) under the opposition involution.
The strip has levels \(-m,\ldots,1\) with both ends frozen, and every
round follows reverse Coxeter order.
At the first mutation in column $a$ of round $s$, the positive
entries come from $(a,-1)$ with multiplicity $1$ and from upper
boundary vertices $(b,1)$ with multiplicities
$[\langle c_{\mathrm a}^{-s}\omega_a,\alpha_b^\vee\rangle]_+$.
At each of the subsequent mutations in that column, the only
positive entries are the two vertical neighbors, each with
multiplicity $1$.
\end{proposition}
\begin{proof}
The reduced expression \(c_{\mathrm a}^m=w_0\) has length
\(m\) times the rank, so the ambient Coxeter number is \(2m\).
Since \(c_{\mathrm a}^{-m}=w_0\), each depth \(m_a\) is at most
\(m\). But \eqref{bax:depths} gives \(m_a+m_{a^*}=2m\), so
every depth equals \(m\). Thus \eqref{bax:sweep-word} becomes
\eqref{eq:ordinary-sweeps}. The final variables are given by
Corollary~\ref{bax:normalized-endpoints}, and the positive entries
by Proposition~\ref{bax:input-section-sweep}.
\end{proof}

\begin{lemma}
\label{lem:sweep-ambient-longest-element}
The expanded Coxeter word \(\widetilde c\) satisfies
\(\widetilde c^m=\widetilde w_0\) with reduced concatenation.
For each ambient root \(a\), the first \(t>0\) such that
\(\widetilde c^t\widetilde\omega_a=\widetilde w_0\widetilde\omega_a\)
is \(t=m\).
\end{lemma}

\begin{proof}
The expanded Coxeter word \(\widetilde c\) commutes with \(\rho\).
For the sum \(\lambda=\sum_a\widetilde\omega_a\) of the ambient
fundamental weights, both \(\widetilde c^m\lambda\) and \(-\lambda\)
are \(\rho\)-invariant. Their restrictions to the fixed torus agree,
where \(\operatorname{res}\) denotes restriction of weights
\[
 \operatorname{res}(\widetilde c^m\lambda)
   =c^m\operatorname{res}(\lambda)
   =-\operatorname{res}(\lambda).
\]
Restriction is injective on the invariant subspace, proving
\(\widetilde c^m\lambda=-\lambda\).
The weight is regular dominant, so
\(\widetilde c^m=\widetilde w_0\). This expression is reduced because in each
ambient type the number of positive roots is \(m\) times its rank.
Applying the depth calculation in the proof of
Proposition~\ref{input:ambient-section-sweeps} to the reversed
Coxeter word gives the asserted least positive exponent for
\(\widetilde c\).
\end{proof}

To apply the sign condition of Subsection~\ref{subsec:diagram-orbits},
we must control the frozen rows at level \(1\). For a single orbit
we first make these rows part of an identity matrix. We will undo
these auxiliary mutations before starting \eqref{eq:ordinary-sweeps}.

\begin{lemma}\label{lem:ordinary-sweep-unit-rows}
In the simply laced strip of the expanded word
\(\widetilde c^m=\widetilde w_0\), with both ends frozen at
\(-m\) and \(1\), the mutations
\[
 (a,0),(a,-1),\ldots,(a,1-m)\qquad(a\in O)
\]
for a diagram orbit \(O\) send each frozen row \((a,1)\),
\(a\in O\), to the unit row at \((a,1-m)\) on the mutable columns.
\end{lemma}

\begin{proof}
Fixing one \(a\) in the diagram orbit \(O\), we follow the row
of the upper frozen vertex through the auxiliary mutations at
\(v_0,v_1,\ldots,v_{m-1}\), where \(v_\ell=(a,-\ell)\).
Initially the row of $(a,1)$ has entry $-1$ at $v_0$ and entry
$1$ at $(d,0)$ for each later neighbor $d$ of $a$, and all other
mutable entries vanish. The negative entries of row $v_0$ at
those neighbors cancel the latter entries upon mutation. The
upper boundary row now equals
\[
 \mathbf e_{v_0}-\mathbf e_{v_1}
\]
on the mutable columns, where \(\mathbf e_v\) denotes the
unit row at \(v\) and is taken to be zero when \(v\) is frozen.

For $\ell\ge1$, the mutable negative entries of row $v_\ell$
immediately before its mutation are $-1$ at $v_{\ell-1}$ and,
when present, at $v_{\ell+1}$. The initial
nonvertical negative entry for a later neighbor $d$ is at
$(d,-\ell)$, and for an earlier neighbor it is at $(d,1-\ell)$.
Each cancels with the positive entry in exactly that position
of row $v_{\ell-1}$ when $v_{\ell-1}$ mutates. The positive
nonvertical entries of row $v_\ell$ are at $(d,-\ell-1)$ for
later neighbors and $(d,-\ell)$ for earlier neighbors, whenever
these vertices are mutable. They are precisely the entries needed
for cancellation one level below. Earlier mutations do not
affect row $v_\ell$ before $v_{\ell-1}$ mutates, since no earlier
vertex is incident to it. This proves the row description by
induction. Consequently the upper boundary row after the
mutation at \(v_\ell\) is
\[
              \mathbf e_{v_\ell}-\mathbf e_{v_{\ell+1}},
              \qquad 0\le\ell<m.
\]
At \(\ell=m-1\) this is the unit row at \(v_{m-1}\). Distinct roots of $O$ are nonadjacent,
so mutating in their columns leaves this calculation unchanged.

\end{proof}

\begin{lemma}
\label{lem:ordinary-sweep-frozen-rows}
Consider the simply laced strip of \(\widetilde c^m=\widetilde w_0\)
with levels \(-m\) and \(1\) frozen. At any stage of
\eqref{eq:ordinary-sweeps}, fix a mutable column \(v\) of the
ambient strip and a diagram orbit \(O\). The entries
\(b_{(a,1),v}\), \(a\in O\), are either all nonnegative or all
nonpositive.
\end{lemma}

\begin{proof}
The auxiliary mutations of Lemma~\ref{lem:ordinary-sweep-unit-rows}
give a seed in which the rows \((a,1)\), \(a\in O\), are
distinct unit rows. We complete these rows to an identity block
by adjoining the missing unit rows. This gives the principal
coefficients for the mutable matrix at the auxiliary seed. Each
frozen row mutates using only that row and the mutable matrix,
so the added rows leave the selected rows' updates unchanged.
Proposition~\ref{input:principal-coefficient-signs} applies along
the inverse auxiliary sequence followed by
\eqref{eq:ordinary-sweeps}. At each seed we restrict a mutable
column to the rows that formed the identity block at the auxiliary
seed. In each column, the entries in these rows are either all
nonnegative or all nonpositive. The same holds on the selected rows \((a,1)\).
\end{proof}

For each fixed-group label \(i\), let \(\widetilde O_i\) denote the
corresponding \(\rho\)-orbit of ambient roots. At a fixed level
\(k\) the vertices \((a,k)\) with \(a\in \widetilde O_i\) form an orbit level.
The diagram incidence matrix between \(\widetilde O_i\) and \(\widetilde O_j\)
has entry \(1\) at \((a,b)\) when \(a\in \widetilde O_i\) and \(b\in \widetilde O_j\)
are adjacent, and entry \(0\) otherwise.

\begin{lemma}\label{lem:ordinary-sweep-retained-blocks}
With the upper frozen boundary omitted, the blocks between orbit
levels have the following form initially and after each complete
orbit mutation. They are scalar multiples of the identity for the
same root orbit, scalar multiples of the diagram incidence matrix
for neighboring root orbits, and zero otherwise. For a fixed orbit
\(\widetilde O_i\), the vertices \((a,k)\), \(a\in \widetilde O_i\), are pairwise
nonadjacent when their level is to be mutated. Mutating all of
them before descending to level \(k-1\) gives the same result as
completing the block of one root at a time.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:sweep-ambient-longest-element}, the expanded word
satisfies the hypotheses of Proposition~\ref{input:ambient-section-sweeps}.
Deleting the upper frozen boundary does not affect mutation of
the remaining entries. Initially the blocks have the stated form.

We first follow the individual mutations in the prescribed order.
We claim that no entry ever joins distinct root labels in the
same orbit, even at different levels. This holds initially.
Suppose it holds just before a mutation. Entries incident to the
pivot only change sign. By skew-symmetry, a nonzero correction
between two other vertices requires entries of opposite signs
in the pivot column. Its positive entry is vertical by
Proposition~\ref{input:ambient-section-sweeps}. Thus one of the
two labels must be the pivot label. If the other label were
distinct and in the same orbit, its entry in the pivot column
would be zero by induction. This proves the claim for every
pivot, including those in other orbits.

Consequently the mutations in distinct columns of one orbit
commute throughout that orbit's block. We may group them by
level without changing their exchange columns or the result.

For a complete mutation at one orbit level, the corrections through
its vertices add, since these vertices are pairwise nonadjacent.
Every nonzero correction uses a vertical block on at least one
side. At the start of the orbit mutation this block is a scalar
multiple of the identity. Summing over the intermediate root labels
therefore gives a scalar multiple of the block on the other side.
The blocks incident to the mutated level simply change sign.
This proves the assertion by induction over complete orbit
mutations.
\end{proof}

\begin{lemma}
\label{lem:ordinary-sweep-orbit-folding}
The mutations in \eqref{eq:ordinary-sweeps} lift to commuting
orbit mutations in the expanded simply laced strip, with both
frozen ends retained. In round \(s\), the positive entries
at the first mutation in column \(i\) consist of \(1\) from
\((i,-1)\) and the upper-boundary entries
\begin{equation}\label{eq:ordinary-sweep-boundary}
 [b_{(j,1),(i,0)}]_+
    =[\langle c^{-s}\omega_i,\alpha_j^\vee\rangle]_+ .
\end{equation}
At every subsequent mutation in that column the two positive
entries come from the two vertical neighbors, each with
multiplicity \(1\).
\end{lemma}

\begin{proof}
Lemma~\ref{lem:ordinary-sweep-retained-blocks} determines every
matrix block away from the upper frozen boundary.
The retained blocks have consistent signs, and
Lemma~\ref{lem:ordinary-sweep-frozen-rows} extends this sign
condition to the upper boundary rows. Thus in every mutable
column the entries in each row orbit have consistent signs,
including both frozen boundaries. The two monomials in each
exchange therefore restrict separately to the two monomials
of the valued exchange. By \eqref{eq:cluster-folded-column} and
the mutation calculation following it, the row-orbit sums give
the valued exchange matrix after each orbit mutation. Induction starts
with the initial equivariant matrix and reestablishes
equivariance at each stage, since the mutations within the
next orbit commute.

For \(a\in \widetilde O_i\) the upper entries in the first mutation of
round \(s\) are given by Proposition~\ref{input:ambient-section-sweeps}.
As \(b\) varies in \(\widetilde O_j\), the coroots
\(\widetilde c^s\widetilde\alpha_b^\vee\) form an orbit of positive
coroots or an orbit of negative ones. We may therefore sum before
taking the positive part. Since \(\widetilde\omega_a\) restricts to
\(\omega_i\) and the fixed simple coroot \(\alpha_j^\vee\) is the
sum of the \(\widetilde\alpha_b^\vee\) for \(b\in \widetilde O_j\), we get
\[
 \sum_{b\in \widetilde O_j}
 [\langle\widetilde c^{-s}\widetilde\omega_a,
          \widetilde\alpha_b^\vee\rangle]_+
 =[\langle c^{-s}\omega_i,\alpha_j^\vee\rangle]_+ .
\]
The ambient result gives only the two vertical entries at the
subsequent mutations in the same column. Each of their row sums
is \(1\).
\end{proof}

\begin{example}[The triality exchange]\label{cl:triality-column}
The $G_2$ specialization of \eqref{eq:ordinary-exchange} in
Subsection~\ref{subsec:valued-qq} illustrates how the multiplicities
arise under restriction. The
Coxeter order is $1\prec2$, with vertex $1$ long and vertex $2$
short. In the $D_4$ Dynkin diagram, $b$ denotes the central
vertex and $a_1,a_2,a_3$ the outer vertices. The three entries from an outer level to a central column have the
same sign and absolute value one. The corresponding three variables
therefore occur in the same monomial. Their product restricts to
$Q_{2,k}^3$ on the fixed group. In a column
$(a_\ell,k)$ each exchange monomial contains one central factor.
For all three commuting outer mutations this factor restricts to
$Q_{1,k+1}$ in the first monomial and to $Q_{1,k}$ in the second.

Why does the vertical entry still have multiplicity one? Between two successive levels of the outer orbit the block
is $I_3$ up to sign. For the incidence column
$u=(1,1,1)^{\mathsf T}$ one has $I_3u=u$. Each outer pivot therefore has just one vertical
neighbor at the next level.

At the first mutation in column \(2\), we have
\(c^{-1}\omega_2=\omega_1-\omega_2\) for \(c=s_1s_2\).
Thus \eqref{eq:ordinary-sweep-boundary} contributes one factor
\(Q_{1,1}\) to the positive monomial. Indeed, at \(k=0\) the
second exchange of Subsection~\ref{subsec:valued-qq} reads
\[
 Q_{2,0}Q'_{2,0}=Q_{2,-1}Q_{1,1}+Q_{2,1}Q_{1,0}.
\]
The frozen variables \(Q_{1,1}\) and \(Q_{2,1}\) occur in different
monomials.
\end{example}

\begin{lemma}
\label{lem:ordinary-theta}
The last mutation at \((i,0)\) in \eqref{eq:ordinary-sweeps}
produces \(\theta_{i,0}\). Translating every level by \(k\)
produces \(\theta_{i,k}\) at \((i,k)\). Hence every Steinberg
parameter is a cluster variable of the valued principal seed,
and \(S=\C[\theta_{i,k}:i\in I,\ k\in\Z]\subseteq\OrdCl_G\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:ordinary-sweep-orbit-folding}, the exchange
monomials along \eqref{eq:ordinary-sweeps} are the restrictions
of their simply laced counterparts at every mutation.
By Proposition~\ref{input:ambient-section-sweeps} the final
ambient variable at \((a,0)\) is \(\widetilde\theta_{a^*,0}\).
Opposition preserves each folding orbit \(\widetilde O_i\) because in the
ambient types used here it is the identity or a power of the
folding automorphism. Hence \(a^*\in \widetilde O_i\)
whenever \(a\in \widetilde O_i\). In the expanded Coxeter word,
all factors indexed by \(\widetilde O_i\) have the same parameter
\(\theta_{i,0}\) on the fixed group. Hence the restriction of
\(\widetilde\theta_{a^*,0}\) is exactly \(\theta_{i,0}\).
Translating the finite sequence by \(k\) proves the claim for
\(\theta_{i,k}\).
\end{proof}

To pass from the principal seed to the full seed, we will also
need to change the reduced word of the negative letters. The
following result keeps track of the chamber functions at both ends
of the changed subword.

\begin{citedresult}
\label{input:valued-chamber-moves}
For the chamber coordinates of a finite signed word in any finite
type, a braid move among letters of one sign changes the chamber
seed by mutations and relabeling. The allowed rank-two braid
lengths are $2,3,4,6$. The mutations occur at intervals between
consecutive occurrences of the same root within the changed
subword. Both boundary collections of chamber functions stay fixed
\cite[Propositions~3.7(2) and~3.25(2)]{ShenWeng}.
\end{citedresult}

\section{The full seed for the fixed subgroup}\label{sec:fixed-signed}

In this section we construct the full valued seed for the fixed
group. We then use two finite double words to prove that its
cluster algebra and its upper cluster algebra both equal the
full coordinate ring.

For an untwisted universal $q$-Wronskian, the upper cluster algebra
of the principal seed consists of the horizontal unipotent
invariants. To recover $W_0$ itself, we allow both
extremal lines of a generalized minor to vary.

\subsection{Chamber variables and mixed exchanges in the full seed}
\label{subsec:ordinary-framed}

In this subsection we describe the chamber variables and the valued
exchange matrix for the fixed group. We then derive the mixed
exchanges that move the negative letters through the positive word
while retaining both collections of boundary minors.

Let \(G\) be simply connected of type \(B_n\) or \(C_n\) with
\(n\ge2\), \(F_4\), or \(G_2\). Let \(r\) and \(h\) be its rank and
Coxeter number. Put \(m=h/2\) and \(L=rm=|\Phi_+|\).
A Coxeter ordering determines
\[
 c=s_{i_1}\cdots s_{i_r},\qquad
 \mathbf a=(i_1,\ldots,i_r)^m.
\]
Thus \(\mathbf a\) consists of \(m\) blocks of \(r\) letters each.
Since \(c^m=w_0=-1\) and the length of \(\mathbf a\) is \(L\),
it is a reduced expression for \(w_0\).

We insert \(-\mathbf a\) at the cut \(g_0\) of the positive word
and keep the cut convention of Section~\ref{sec:word-changes}.
For the letter \(j_p\) at position \(p\) write \(a_p=|j_p|\),
\(\varepsilon_p=\operatorname{sgn}(j_p)\) and
\(p^+=\min\{q>p:a_q=a_p\}\). We write \(F(p)\) for the group
element immediately after position \(p\). Deleting the negative
letters recovers the positive word of \eqref{eq:flat-chain}.
If the positive letter at \(p\) belongs to block \(k\) of that
word, then
\[
 F(p-1)=z_{a_p}(\vartheta_p)F(p),\qquad
 \vartheta_p=\theta_{a_p,k}.
\]
A negative letter leaves the group element unchanged, so
\(F(p-1)=F(p)\).

As in Section~\ref{sec:regularity}, let \(v_-\) be the lowest
vector of the dual module \(V(\omega_i)^*\), of weight
\(-\omega_i\), and let \(\phi_-\) be its coefficient covector.
Then
\[
 q_i(F)=\phi_-(Fv_-)=\Delta_{\omega_i,\omega_i}(F^{-1}).
\]
Each negative letter appends its inverse lift on the right of
the preceding product \(K\). The formula for the chamber functions
is the same as in \eqref{eq:fr-signed-functions},
\begin{equation}\label{eq:ordinary-fr-signed-functions}
 K(p)=\prod_{\substack{q\leq p\\j_q<0}}^{\longrightarrow}
              \dot s_{|j_q|}^{-1},\qquad
 X_p=q_{|j_p|}(F(p)K(p)).
\end{equation}
In the inverse coordinates \(H(p)=F(p)^{-1}\), the same function is
\begin{equation}\label{eq:ordinary-fr-highest-signed}
 X_p=\Delta_{\omega_{|j_p|},\omega_{|j_p|}}
                      (K(p)^{-1}H(p)).
\end{equation}
Thus the negative prefix acts on the right of \(F(p)\) and its
inverse acts on the left of \(H(p)\). For two adjacent simple roots
the exchange matrix now uses both Cartan integers of \(G\).
Explicitly, \(B=-B^{\mathrm Q}\), where
\begin{equation}\label{eq:ordinary-fr-signed-matrix}
 b^{\mathrm Q}_{pq}=
 \begin{cases}
 \varepsilon_q,&q=p^+,\\
 -\varepsilon_p,&p=q^+,\\
 \varepsilon_qa_{a_p a_q},
     &p<q<p^+<q^+,\quad\varepsilon_{p^+}=\varepsilon_q,\\
 \varepsilon_qa_{a_p a_q},
     &p<q<q^+<p^+,\quad\varepsilon_q=-\varepsilon_{q^+},\\
 -\varepsilon_pa_{a_p a_q},
     &q<p<q^+<p^+,\quad\varepsilon_{q^+}=\varepsilon_p,\\
 -\varepsilon_pa_{a_p a_q},
     &q<p<p^+<q^+,\quad\varepsilon_p=-\varepsilon_{p^+},\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}

If \(d'_i a_{ij}=d'_j a_{ji}\) with \(d'_i>0\), the diagonal
matrix with entry \(d'_{a_p}\) at position \(p\) skew-symmetrizes
\(B\). For this symmetrizable Cartan matrix we use the rule for
interchanging adjacent letters of opposite signs in
\cite[(3.1) and \S3.2(2)]{Qin} and
\cite[Proposition~3.7(1a)--(1b)]{ShenWeng}.
If their roots are distinct, the interchange only relabels
the vertices. If both roots are \(i\), the interchange mutates
the vertex corresponding to the interval between the two letters.
For a pair at \(p,p+1\) this is vertex \(p\).
The rule holds in our sign convention because
\(\mu_p(-B^{\mathrm Q})=-\mu_p(B^{\mathrm Q})\).

On a finite interval we retain the rows of the frozen variables
at both cuts. For any finite sequence of interchanges in the
bi-infinite word we may take an interval containing the affected
positions and all their initial neighbors. By the argument
following \eqref{eq:iva-good-subseed}, the finite calculation
then gives the complete exchange columns in the bi-infinite word.

\begin{definition*}[The full seed in the untwisted construction]
For \(G\) with \(\sigma=1\), the full seed has exchange matrix
\(B=-B^{\mathrm Q}\) of \eqref{eq:ordinary-fr-signed-matrix} and
independent initial variables indexed by the positions of the word.
All vertices are mutable. We will realize this seed in
\(\Frac\mathcal R_G\) by assigning to each position \(p\) its
chamber function \(X_p\) of \eqref{eq:ordinary-fr-signed-functions}.
Lemma~\ref{lem:ordinary-fr-field} proves the required algebraic
independence and generation of the field. As in
Subsection~\ref{subsec:negative-insertions}, we write
\(\OrdCl_G^{\mathrm{full}}\) and \(\mathcal U_G^{\mathrm{full}}\)
for its full cluster algebra and full upper cluster algebra,
respectively. As before, mutation sequences are finite and frozen
variables in finite subwords are polynomial coefficients.
\end{definition*}

To move the negative insertion along the chain, we use the four
coefficients of the fundamental rank-one string. Writing
\(v_+=e_iv_-\) and \(\phi_+=\phi_-f_i\), we have for \(M\in G\)
\[
 q_i(M)=\phi_-(Mv_-),\quad r_i(M)=\phi_+(Mv_-),\quad
 t_i(M)=\phi_-(Mv_+),\quad p_i(M)=\phi_+(Mv_+).
\]
For a pair \((+i,-i)\) let \(F_0=z_i(t)F_1\) be the group
elements at its two exterior cuts, and let \(K\) be the negative
prefix before the pair. With \(M=F_1K\), the variable between
the letters is \(q_i(M)\). Since \(\dot s_i^{-1}v_-=v_+\) and
\(\phi_-z_i(t)=\phi_+\), the variables of root \(i\) at the left
and right cuts are respectively
\[
 q_i(F_0K)=r_i(M),\qquad q_i(F_1K\dot s_i^{-1})=t_i(M).
\]
Interchanging the letters replaces the internal variable by
\(q_i(F_0K\dot s_i^{-1})=p_i(M)\). Thus
Proposition~\ref{input:fundamental-minor-identity} gives
\begin{equation}\label{eq:ordinary-fr-mixed}
 q_i(M)p_i(M)=r_i(M)t_i(M)
                    +\prod_{j\ne i}q_j(M)^{-a_{ji}}.
\end{equation}
The first monomial consists of the two exterior variables.
For \(j\ne i\) the interval of root \(j\) containing the pair
carries \(q_j(M)\). Its exponent is \(-a_{ji}\) by
\eqref{eq:ordinary-fr-signed-matrix}. This is the exchange in
\cite[Proposition~3.25(1)]{ShenWeng}, with the exterior variables
retained even when they are frozen.

For distinct roots, each simple subgroup fixes the relevant
fundamental extremal vector or covector of the other root. The
interchange then only relabels the functions. A finite sequence of
interchanges moves the negative word along the chain, and the
internal braid mutations of Proposition~\ref{input:valued-chamber-moves}
change its reduced expression. The endpoint functions agree as
regular functions, including at their zeros. The exchange identities
inside the interval are polynomial identities. We use the resulting
quotients only in the rational function field.

\subsection{Finite double words and the rational function field}

Here we identify two finite double words whose chamber minors
recover the group coordinates at different lattice sites. We then
enlarge the intervals by adding positive Coxeter blocks and compute
the resulting function fields and the ranks of the exchange
matrices.

The outer minors on both sides remain polynomial coefficients and
may vanish. This convention is essential when we use the finite
intervals to compute the Laurent intersection for the infinite full
seed.

\begin{citedresult}
\label{input:finite-double-word}
For a simply connected complex simple group \(G\), a double
reduced word for \((w_0,w_0)\) gives a chamber-minor seed for
$\C(G)$ with extended exchange matrix of full column rank
\cite[Proposition~2.6 and Theorem~2.10]{BFZ}. Its $2\operatorname{rank}G$
frozen functions are
$\dot{\Delta}_{\omega_i,w_0\omega_i}$ and
$\dot{\Delta}_{w_0\omega_i,\omega_i}$, for all fundamental indices $i$.
The double-word seeds are
mutation equivalent, and every fundamental generalized minor
$\dot{\Delta}_{u\omega_i,v\omega_i}$ occurs among the extended variables
of at least one such seed
\cite[Lemma~2.2 and Theorem~2.3]{Oya}.
\end{citedresult}

The representatives in \cite[\S2.1]{BFZ} are precisely the
\(\dot s_i\) of \eqref{eq:elementary}. This accounts for the
dotted minors of \eqref{eq:section-minors} in the statement above.

We denote by \(G_{g_k}\) the copy of \(G\) with coordinate \(g_k\).
With the negative block at \(g_0\), we can take
the \(m\) positive blocks immediately preceding it or the \(m\)
immediately following it. The first positive subword runs from
\(g_{-m}\) to \(g_0\), the second from \(g_0\) to \(g_m\).

\begin{lemma}
\label{lem:ordinary-fr-two-cores}
The two intervals
\[
 \Sigma^-=(+\mathbf a,-\mathbf a),\qquad
 \Sigma^+=(-\mathbf a,+\mathbf a)
\]
have complete mutable columns. Their chamber functions and
mutable columns give the double-word seeds of \cite{BFZ} for
\((w_0,w_0)\), with \(2r\) polynomial frozen coefficients.
For \(\Sigma^-\) the cluster algebra and the upper cluster algebra
both equal \(\C[G_{g_0}]\). For \(\Sigma^+\) both equal \(\C[G_{g_m}]\).
\end{lemma}

\begin{proof}
In either interval the positive letters form a reduced word for
\(w_0\). At position \(p\), the Weyl elements \(u\) and \(v\)
are the products of the positive and negative letters through
\(p\), respectively, with signs removed and the order retained.
The right endpoint \(G_*\) of the positive subword is \(g_0\)
for \(\Sigma^-\) and \(g_m\) for \(\Sigma^+\).
Since \(w_0=-1\), opposition is trivial and
Lemma~\ref{lem:signed-longest-word-minors} gives
\begin{equation}\label{eq:ordinary-fr-core}
 X_p=\dot{\Delta}_{u\omega_{|j_p|},\,
                                      vw_0\omega_{|j_p|}}(G_*).
\end{equation}
In the convention of \cite{BFZ} the double word has the opposite signs. Its negative prefix
is $u$, and its reversed positive suffix is
$(v^{-1}w_0)^{-1}=w_0v=vw_0$. The same double-word formula also gives the \(r\) functions
at the initial cut.
Formula~\eqref{eq:ordinary-fr-signed-matrix} gives the extended
double-word matrix up to simultaneous sign reversal. Every interval
crossing either cut corresponds to a retained frozen variable. An
omitted interval therefore lies entirely beyond a cut and neither
overlaps an internal interval nor shares an endpoint with it.
All entries of its row in mutable columns are zero. Restriction
consequently preserves each complete mutable column.

We retain both families of frozen minors of
Proposition~\ref{input:finite-double-word} as polynomial
coefficients. Proposition~\ref{prop:external-group-ordinary}
therefore gives both equalities.
\end{proof}

For integers \(M\le0\le N\), extend \(\Sigma^+\) by \(-M\)
positive Coxeter blocks on the left and \(N\) on the right.
Denote this interval, with the outer root intervals frozen,
by \(\Sigma_{M,N}\). If we move the negative block to the cut
\(g_s\) with \(M\le s\le N\), the \(m\) positive blocks immediately
following it end at \(g_{s+m}\). These right endpoints range from
\(g_{m+M}\) to \(g_{m+N}\), which explains the parameter indices
in the next lemma.

\begin{lemma}
\label{lem:ordinary-fr-window-fields}
The chamber functions of \(\Sigma_{M,N}\) are algebraically
independent and generate the field
\[
 \operatorname{Frac}\!\left(\C[G_{g_m}]\otimes
                  \C[\theta_{i,k}:i\in I,\ m+M\le k<m+N]\right).
\]
\end{lemma}

\begin{proof}
The central double word contributes \(2L+r=\dim G\) variables.
Each of the \(N-M\) additional Coxeter blocks contributes \(r\),
so the total is \(\dim G+r(N-M)\). Put
\[
 R_{M,N}=\mathbb C[G_{g_m}]\otimes
       \mathbb C[\theta_{i,k}:i\in I,\ m+M\leq k<m+N].
\]
We first show that every chamber variable in the interval
belongs to $R_{M,N}$. For the central double word this follows
from \eqref{eq:ordinary-fr-core}. To handle the left tail, we
move from $g_s$ to $g_{s+1}$ using
\begin{equation}\label{eq:ordinary-fr-gluing}
 \dot{\Delta}_{c^t\omega_i,w\omega_i}(g_s)
  =\dot{\Delta}_{c^{t-1}\omega_i,w\omega_i}(g_{s+1}),
       \qquad 1\leq t\leq m.
\end{equation}
Indeed, $g_sg_{s+1}^{-1}$ belongs to the Steinberg section
$\Sigma_c=U_c\dot c$, so $g_s=n\dot c\,g_{s+1}$ for some $n\in U_c$.
For \(1\le t\le m\) the word for \(c^t\) is reduced and begins
with the word for \(c\), so \((\dot c)^t\) represents \(c^t\)
in \eqref{eq:section-minors}. Each root subgroup of
\(U_c=N_+\cap\dot c N_-\dot c^{-1}\) corresponds to a positive root
made negative by \(c^{-1}\). Since \(c\) is a reduced prefix of
\(c^t\), each such root is also made negative by \(c^{-t}\).
Hence \((\dot c)^{-t}n(\dot c)^t\in N_-\).
Since \(N_-\) fixes \(\phi_{\omega_i}\), we obtain
\[
 \phi_{\omega_i}(\dot c)^{-t}n\dot c
   =\phi_{\omega_i}(\dot c)^{-(t-1)}.
\]
This proves \eqref{eq:ordinary-fr-gluing}. With $w=w_0$, successive
applications for $t=m,m-1,\ldots,1$ give
\(q_i(g_s)=\dot{\Delta}_{\omega_i,w_0\omega_i}(g_{s+m})\).
Thus the additional left boundary and tail minors with
\(M\le s<0\) are evaluated at the group elements from \(g_{m+M}\) through
\(g_{m-1}\). On the right the negative prefix is \(\dot w_0^{-1}\),
so the additional minors are evaluated at \(g_{m+s}\)
for \(1\le s\le N\).
All these group elements depend regularly on \(g_m\) and the
parameters in \(R_{M,N}\).

The group element at any intermediate cut can serve as the
initial group element. Each chamber function is therefore nonzero as
a function, since it is a translate of a fundamental minor.
Consequently \eqref{eq:ordinary-fr-mixed} expresses either internal
coefficient rationally in terms of the other and the unchanged
coefficients. Moving the negative block to any cut \(g_s\) with
\(M\le s\le N\) thus preserves the field generated by the chamber
functions of \(\Sigma_{M,N}\). At that cut the double word
\((-\mathbf a,+\mathbf a)\) recovers \(\C(G_{g_{m+s}})\) by
Lemma~\ref{lem:ordinary-fr-two-cores}.

Together these fields generate \(\Frac R_{M,N}\). Indeed, for
$m+M\le k<m+N$ the relative product $g_kg_{k+1}^{-1}$ belongs to
the Steinberg section \(U_c\dot c\). Its polynomial root coordinates
are precisely the parameters in the factorization
\(\prod_i^{\longrightarrow}z_i(\theta_{i,k})\). Thus the chamber
functions generate a field containing \(\C(G_{g_m})\) and every
required parameter. Since the functions belong to \(R_{M,N}\),
their field is exactly
\(\operatorname{Frac}R_{M,N}\). Their number, $\dim G+r(N-M)$,
equals the transcendence degree of this field, so the variables
are algebraically independent.
\end{proof}

\begin{lemma}\label{lem:ordinary-fr-interval-rank}
Every \(\Sigma_{M,N}\) has complete mutable columns and an extended
exchange matrix of full column rank. Every finite set of positions
in the signed word lies in the mutable interior of some \(\Sigma_{M,N}\).
\end{lemma}

\begin{proof}
The extended matrix of the double-word seed has full column rank
by Proposition~\ref{input:finite-double-word}. For each simple-root
label, adding a block at either end introduces a new outer row and
makes the former boundary column mutable. Order the new rows and
these columns by the Coxeter word. When a block is added on the
left, the new row of root \(i\) precedes its successor, the former
boundary vertex of root \(i\). By \eqref{eq:ordinary-fr-signed-matrix}
the diagonal entry of \(B=-B^{\mathrm Q}\) is \(-1\), and an
off-diagonal entry in column \(j\) requires \(j\prec i\).
The block is lower triangular. On the right, the successor is
the new vertex, giving diagonal entry \(1\), and an off-diagonal
entry requires \(i\prec j\). The block is then upper triangular.

The new rows vanish on the old internal columns because those
columns were complete. If \(A\) is a nonsingular maximal
minor of the old matrix and
\(T\) is the triangular block, the enlarged matrix contains a
submatrix of the form
\[
   \begin{pmatrix} A & * \\ 0 & T \end{pmatrix}.
\]
Its determinant is \(\det(A)\det(T)\ne0\).
Induction over the added blocks gives full column rank for every
$\Sigma_{M,N}$.

The successor intervals at the two cuts are retained as frozen
variables, so the internal columns remain complete when a block is
added. Every finite set of positions lies in the interior of
$\Sigma_{M,N}$ once $M$ is sufficiently small and $N$ sufficiently
large.
\end{proof}

We compare the initial Laurent ring and the rings obtained by
one mutation with their counterparts on finite intervals. At each
finite stage we invert only the mutable minors, even if a frozen
boundary minor becomes mutable in a larger interval.

\begin{lemma}
\label{lem:ordinary-fr-field}
The chamber functions \eqref{eq:ordinary-fr-signed-functions} are
algebraically independent and generate \(\Frac\mathcal R_G\), so
they realize the full seed. Its upper cluster algebra is the
intersection of the initial Laurent ring and all Laurent rings
obtained by one mutation. Moreover, the upper cluster algebra of
each finite restriction with complete mutable columns and polynomial
frozen variables embeds in \(\U_G^{\mathrm{full}}\).
\end{lemma}

\begin{proof}
Every finite set of chamber variables occurs among the extended
variables of some \(\Sigma_{M,N}\). By
Lemma~\ref{lem:ordinary-fr-window-fields} these sets are
algebraically independent. The fields of the finite intervals
contain \(\Frac\C[G_{g_m}]\) and together contain every section
parameter, so the chamber variables generate the full field.

Lemma~\ref{lem:ordinary-fr-interval-rank} verifies the hypotheses of
Lemma~\ref{lem:cluster-window-upper}. Its two conclusions give the
description by the initial upper bound and the inclusions of the
upper cluster algebras of the finite subseeds, with polynomial
frozen variables.
\end{proof}

\subsection{Regularity and the full coordinate ring}

In this subsection we prove regularity of the full upper cluster
algebra. We then show that the full cluster variables recover
every group element $g_k$ and generate the full coordinate ring.

For regularity we check primality and coprimality at each first
mutation. The finite double words handle the variables near the
negative insertion, and the principal exchanges handle the positive
tails.

\begin{lemma}\label{lem:ordinary-fr-finite-coprimality}
A mutable initial variable and the variable obtained by its first
mutation are regular and relatively prime in \(\C[G_{g_0}]\) for
\(\Sigma^-\) and in \(\C[G_{g_m}]\) for \(\Sigma^+\).
\end{lemma}

\begin{proof}
The initial variable is a fundamental minor translated by a fixed
normalizer element, and is prime by
Proposition~\ref{input:prime-fundamental-minors}.
At each mutable position of either finite double word,
Lemma~\ref{lem:ordinary-fr-two-cores} gives regularity of the
first mutated variable. If the initial prime \(x\) divided the
mutated variable \(x'\) in the corresponding group ring, the quotient would belong
to the upper cluster algebra of the finite subseed. In the
mutated chart, the exchange
relation gives
\[
 \frac{x'}x=\frac{(x')^2}{M_++M_-},
\]
where the nonzero exchange column makes $M_+$ and $M_-$ distinct
monomials in the independent remaining variables. Their sum
remains a nonunit even after we invert all those variables. Since $x'$ is independent of them, its square has
coefficient $1/(M_++M_-)$ in the displayed quotient. This
coefficient is not Laurent in the remaining variables, a
contradiction. Hence $x$ and $x'$ are coprime in $\C[G]$.
\end{proof}

\begin{lemma}
\label{lem:ordinary-fr-regular}
Every initial chamber variable is prime in $\mathcal R_G$. The
variable obtained by mutation at its vertex is regular and relatively
prime to it, and the algebras satisfy
\[
 \OrdCl_G^{\mathrm{full}}\subseteq
 \mathcal U_G^{\mathrm{full}}\subseteq\mathcal R_G.
\]
\end{lemma}

\begin{proof}
At each elementary position the chamber function is
a fundamental minor translated by a fixed element of the torus
normalizer. Proposition~\ref{input:prime-fundamental-minors}
gives primality in $\mathbb C[G]$. Using the group element at
this position as the free coordinate identifies
$\mathcal R_G$ with a polynomial extension of $\C[G]$. Modulo the
chamber variable it is a polynomial extension of a domain, which
proves primality in $\mathcal R_G$. Algebraic independence and
$\mathcal R_G^\times=\mathbb C^\times$ show that distinct
initial variables are nonassociate.

Index the positive block from \(g_k\) to \(g_{k+1}\) by \(k\).
The last positive block of \(\Sigma^+\) is frozen in that finite
seed and mutable in the full seed. Thus the first exchanges fall
into the following four ranges.
\[
 \begin{array}{ll}
 \text{Position of the exchange}&\text{Seed used for the calculation}\\ \hline
 k\le -m-1 &\text{principal seed with }K=1\\
 -m\le k\le -1&\Sigma^-\text{ at }g_0\\
 \text{negative letters and }0\le k\le m-2&\Sigma^+\text{ at }g_m\\
 k\ge m-1&\text{principal seed with }K=\dot w_0^{-1}
 \end{array}
\]
In the two middle ranges the finite seeds contain every row of the
relevant mutable columns. In the outer ranges, since \(m\ge2\), the
successor intervals in \eqref{eq:ordinary-fr-signed-matrix} involve
only positive letters, with the indicated constant negative prefix \(K\).

Lemma~\ref{lem:ordinary-fr-finite-coprimality} gives regularity
and coprimality in the two middle ranges.
Reduction modulo the initial variable preserves the nonzero image
of the mutated variable after the independent section parameters are adjoined.
For the remaining positions, regularity and
coprimality follow from
Lemma~\ref{lem:ordinary-regular}, pulled back by the polynomial
automorphism $g_k\mapsto g_kK$ with that constant prefix $K$.

Lemma~\ref{lem:regularity-first-mutations} now gives
\(\mathcal U_G^{\mathrm{full}}\subseteq\mathcal R_G\).
The Laurent phenomenon gives the other inclusion in the
statement.
\end{proof}

The comparison on the positive tails extends to any finite sequence
of mutations in the principal seed.

\begin{lemma}\label{lem:ordinary-fr-principal-strip}
A finite mutation sequence in the principal seed can be performed in a
full cluster chart obtained by moving the negative insertion. Each initial
variable in the exchange columns used in the sequence is then a
principal minor, and the two sequences have the same exchange
relations and resulting variables on those columns.
\end{lemma}

\begin{proof}
Let \(S_{\mathrm{mut}}\) be the finite set of positions to be
mutated. We take a positive interval containing \(S_{\mathrm{mut}}\)
and every row meeting one of its columns in the principal seed.
We enlarge the interval by one Coxeter block at each end to
include the predecessors and successors of these positions. By the mixed exchanges \eqref{eq:ordinary-fr-mixed} and
relabelings, we can move the negative letters past the right endpoint.

Throughout this interval the negative prefix is empty. By
\eqref{eq:ordinary-fr-signed-functions}, the interval beginning at
the occurrence of \(i\) in the block from \(g_k\) to \(g_{k+1}\)
carries \(Q_{i,k+1}\). Under this identification the complete
columns of \(B=-B^{\mathrm Q}\) on \(S_{\mathrm{mut}}\) in
\eqref{eq:ordinary-fr-signed-matrix} are the negatives of the
columns in \eqref{eq:ordinary-matrix}. By the argument
following \eqref{eq:iva-good-subseed}, omitted rows stay zero on
these columns throughout the sequence. Reversing all signs merely
interchanges the two monomials in each exchange.
\end{proof}

We now place the negative word at two successive cuts. The finite
double words at these cuts recover the two group elements and hence
the Steinberg parameters between them.

\begin{theorem}[The full coordinate ring for the fixed group]
\label{thm:ordinary-framed}
Let \(G\) be simply connected of type \(B_n\) or \(C_n\) with
\(n\ge2\), \(F_4\), or \(G_2\), and take \(\sigma=1\).
Fix a Coxeter ordering. Suppose the negative letters inserted
into the bi-infinite positive word form a reduced expression
for \(w_0\) when read in order with their signs removed.
For the chamber functions
\eqref{eq:ordinary-fr-signed-functions} and the exchange matrix
\(B=-B^{\mathrm Q}\) of \eqref{eq:ordinary-fr-signed-matrix}, with
all vertices mutable, we have
\begin{equation}\label{eq:ordinary-framed}
 \OrdCl_G^{\mathrm{full}}=
 \mathcal U_G^{\mathrm{full}}=
 \mathcal R_G=
  \mathbb C[G]\otimes\mathbb C[\theta_{i,k}:i\in I,\ k\in\Z].
\end{equation}
\end{theorem}

\begin{proof}
Fix a Coxeter ordering and insert the negative word \(-\mathbf a\)
at the cut corresponding to \(g_0\).
By Lemma~\ref{lem:ordinary-fr-two-cores}, the finite seed
\(\Sigma^-\) has cluster algebra \(\C[G_{g_0}]\) and complete mutable
columns. In type \(F_4\) the key input to
Proposition~\ref{prop:external-group-ordinary} is the theorem of
Desmet and Dey that generalized minors generate \(\C[G]\)
\cite[Theorem~A and Corollary~2]{DesmetDey}.
As observed after \eqref{eq:iva-good-subseed}, the internal
mutations of \(\Sigma^-\) give the same variables in the full seed.
Its frozen minors are also full cluster variables, so
\(\C[G_{g_0}]\subseteq\OrdCl_G^{\mathrm{full}}\).

The mixed exchanges and relabelings of
Subsection~\ref{subsec:ordinary-framed} move the negative word
to the cut at \(g_k\) in finitely many steps. The same argument
gives \(\C[G_{g_k}]\subseteq\OrdCl_G^{\mathrm{full}}\) for every \(k\).
Since multiplication and inversion in \(G\) are regular, the full
cluster algebra contains every regular function on \(G\) evaluated at
\[
 g_kg_{k+1}^{-1}
   =\prod_{i\in I}^{\longrightarrow}z_i(\theta_{i,k}).
\]
The Steinberg section \(\Sigma_c=U_c\dot c\) is closed in the
affine group \(G\), so its coordinates in \eqref{eq:section}
extend to regular functions on \(G\). Hence
\(\theta_{i,k}\in\OrdCl_G^{\mathrm{full}}\) for all \(i,k\).

Since \(g_0=W_0^{-1}\), the ring \(\C[G_{g_0}]\) and the parameters
\(\theta_{i,k}\) generate \(\mathcal R_G\) by
Proposition~\ref{prop:frame-ring}. Together with
Lemma~\ref{lem:ordinary-fr-regular} this gives
\[
 \mathcal R_G\subseteq\OrdCl_G^{\mathrm{full}}
 \subseteq\mathcal U_G^{\mathrm{full}}\subseteq\mathcal R_G.
\]
The braid mutations of Proposition~\ref{input:valued-chamber-moves}
and the mixed exchanges of Subsection~\ref{subsec:ordinary-framed}
relate all reduced words for \(w_0\) and all positions of their
negative letters. They preserve the polynomial boundary coefficients,
so the equality holds for every insertion.
\end{proof}

\section{Generation and finite normalization of the principal cluster algebra}
\label{sec:ordinary-generation}

In this section we prove that in types \(B_n\) and \(C_n\) the
cluster variables in all seeds reachable from the principal seed
generate the decorated ring. We then
recover the adjoint coefficients in types \(G_2\) and \(F_4\)
and prove that in all four types the decorated ring is the
finite normalization of the principal cluster algebra.

In the proof of Theorem~\ref{thm:ordinary-framed} both extremal
lines of a generalized minor could vary. The principal seed uses
only minors invariant under the horizontal unipotent action.
By Theorem~\ref{thm:ordinary-folded-upper} the principal upper
cluster algebra contains precisely the invariant regular functions.
Which of these functions are polynomials in the cluster variables
obtained from the principal seed?

For simply laced groups, with or without a prescribed diagram
automorphism, Theorem~\ref{thm:dec-ordinary} gives equality with
the decorated ring. For the fixed groups, we study the matrix
coefficients in each fundamental representation. Changes of cut
allow us to recover entire Weyl orbits of coefficients.
Appendix~\ref{apx:a-weyl} gives the proofs concerning these
changes of cut, and Appendix~\ref{apx:a-lifts} treats the
homogeneous lifts used to find a coefficient in each orbit.

\subsection{Weyl translates of matrix coefficients at the initial group element}
\label{sec:ordinary-classical}\label{subsec:ordinary-prefix}

In this subsection we first change the Coxeter order while keeping
the initial group element fixed. We then move the initial cut and show how
to recover a reflected coefficient from a given coefficient and
coefficients of larger weight norm.

Throughout this section,
\(G\) is the simply connected fixed group, and we use a Coxeter word
for \(G\). As in Section~\ref{sec:ordinary-folded},
we write \(H_k=g_k^{-1}=Z^kW_{-k}\), so \(H_0=W_0\). With
\(S=\C[\theta_{i,k}]\), the rings in \eqref{eq:ordinary-rings} are
\[
 \underbrace{R=\C[N_-\backslash G]}_{\text{basic affine ring}},
 \qquad
 \underbrace{\InvRing_G=R\otimes S}_{\text{decorated ring}},
 \qquad
 \underbrace{\mathcal R_G=\C[G]\otimes S}_{\text{full ring}}.
\]
As in Subsection~\ref{subsec:wr-rings}, the dominant degree
\(\lambda\) labels a whole summand \(F_\lambda\) of \(R\). A weight \(\mu\)
inside that summand can be zero even when \(\lambda\ne0\).

Lemma~\ref{lem:ordinary-theta} puts \(S\) in \(\OrdCl_G\).
The summands \(F_{\omega_i}\) in fundamental degrees generate \(R\) by Cartan
multiplication. Thus cluster generation is equivalent to
\(F_{\omega_i}\subseteq\OrdCl_G\) for each simple root \(i\).

The argument uses two changes of coordinates. We can change the
Coxeter order while keeping the initial group coordinate fixed.
Moving the cut past a single letter then multiplies the group
coordinate by a section factor or its inverse. By choosing the
direction of the move, we obtain a reflected coefficient plus
terms of strictly larger squared weight norm. Descending induction
on this norm recovers an entire orbit of weight spaces when
the stabilizer translates of one vector span its weight space.
The finite chamber changes are those of
Proposition~\ref{input:valued-chamber-moves}, with polynomial
boundary minors.

\begin{lemma}[Changing the Coxeter order with the initial group coordinate fixed]
\label{lem:ordinary-coxeter}
In each of the types \(B_n,C_n,F_4,G_2\), the spaces of normalized
untwisted universal $q$-Wronskians for any two Coxeter orderings
are related by a polynomial,
horizontal-\(G\)-equivariant isomorphism fixing \(g_0\). Its pullback
identifies their principal cluster algebras and upper cluster algebras.
Each output coordinate, in either direction, depends on only finitely
many input coordinates.
\end{lemma}

The order independence allows us to change the first simple root
before moving the initial cut. To track the effect on a coefficient,
we use the dual module \(V=V(\Lambda)^*\) of a dominant weight
\(\Lambda\), with lowest vector \(v_-\) of weight \(-\Lambda\).
We normalize \(v_-\) to take the value \(1\) on the chosen highest
vector of \(V(\Lambda)\). For \(\phi\in V^*=V(\Lambda)\), put
\(f_\phi(g)=\phi(gv_-)\). At \(g_0=W_0^{-1}\), duality gives
\[
 f_\phi(g_0)=\phi(W_0^{-1}v_-)=v_-(W_0\phi).
\]
Thus these coefficients form the highest row \(F_\Lambda\), and
the weight of a weight vector \(\phi\) is the right weight of its
coefficient in the convention of Subsection~\ref{subsec:wr-rings}.

We measure squared norms with a Weyl-invariant positive definite
inner product. To act on the weight spaces we lift Weyl elements
to the torus normalizer. Two lifts of the same element differ on
a given weight space by a scalar, the value of a torus character.
Thus the invariant subspaces of a weight stabilizer are independent
of the lifts.

\begin{lemma}[Rotation of a principal seed]
\label{lem:ordinary-cut-seed}
For a Coxeter word beginning with \(i\), moving that letter to the
end and moving the initial cut across its section factor gives a
polynomial coordinate isomorphism. Write \(Q^{\rm rot}_{j,k}\)
for the principal minor after rotation. Pullback sends
\(Q^{\rm rot}_{i,k}\) to \(Q_{i,k+1}\) and \(Q^{\rm rot}_{j,k}\)
to \(Q_{j,k}\) for \(j\ne i\). It preserves the complete exchange
columns and their Cartan multiplicities.
\end{lemma}

\Needspace{8\baselineskip}
\begin{lemma}[Changing the cut and reflecting a weight]
\label{lem:ordinary-norm}
For a weight \(\lambda\) of \(V^*\), put
\[
 K_\lambda=\{\phi\in V^*_\lambda:f_\phi(g_0)\in\OrdCl_G\}.
\]
Suppose \(K_\mu=V^*_\mu\) for every weight \(\mu\) with
\(\|\mu\|^2>b\). If \(\|\lambda\|^2=b\), then every representative
\(\dot w\) of \(w\in W\) in the torus normalizer satisfies
\(\dot w K_\lambda=K_{w\lambda}\).
\end{lemma}

\begin{corollary}[One generating coefficient per Weyl orbit]
\label{cor:ordinary-cyclic}
For a dominant weight $\Lambda$, we use the notation $V=V(\Lambda)^*$.
If in each Weyl orbit of weights of $V^*$ there are
a weight $\lambda$ and a vector $\phi\in V^*_\lambda$ such that
$f_\phi(g_0)\in\OrdCl_G$ and the translates of $\phi$ under the
stabilizer of $\lambda$ span $V^*_\lambda$,
then $f_\psi(g_0)\in\OrdCl_G$ for every $\psi\in V^*$.
\end{corollary}

\subsection{Lifting unipotent minors to the principal seed}

Here we compute the least dominant degree in which a unipotent minor
can be lifted to a highest-row coefficient. We then show that these lifts
commute with mutations of the reduced-word seed.

Two weights enter the construction. The dominant degree identifies
the space of highest-row coefficients containing the lift. The right
weight identifies the Weyl orbit within that space. To compute the
least possible dominant degree we use derivatives along the
simple-root subgroups.

For \(0\ne f\in\C[N_+]\), the derivatives along the simple-root
homomorphisms \(x_j\) and their maximal nonzero orders are
\[
 (e_j^\dagger f)(n)=
 \left.\frac{d}{dt}\right|_{t=0}f(x_j(t)n),\qquad
 a_j(f)=\max\{m:(e_j^\dagger)^m f\ne0\}.
\]
A homogeneous lift is a homogeneous left-$N_-$-invariant extension
of \(f\) to \(G\). Its multidegree is ordered componentwise in the
basis of fundamental weights. A least multidegree is therefore at
most the multidegree of every other homogeneous lift.

\begin{citedresult}[Minimal degree of a homogeneous lift]
\label{input:flag-minor-lift}
For a simply connected semisimple group \(G\) and
\(0\ne f\in\C[N_+]\), there is a unique homogeneous
left-$N_-$-invariant lift of $f$ of
least dominant multidegree, and its degree is
$\lambda(f)=\sum_j a_j(f)\omega_j$
\cite[Lemma~5.1 and Remark~5.2, for the full flag variety]{KadhemFlags}.
\end{citedresult}

To lift an exchange, we need the degree of the sum of its two
monomials. The only possible drop in a simple-root degree comes
from cancellation of the leading terms. Total positivity of the
unipotent chamber seed rules out this cancellation.

\begin{citedresult}[Positive coordinates for unipotent chamber seeds]
\label{input:positive-chamber-coordinates}
For a reduced word $(i_1,\ldots,i_N)$ of the longest Weyl element,
the products $x_{i_1}(t_1)\cdots x_{i_N}(t_N)$ with all $t_j>0$
parametrize the same totally positive set $N_{>0}\subset N_+$
for every such word. The standard chamber minors of the
unipotent reduced-word seeds are positive on this set
\cite[Theorem~1.11 and Proposition~2.26]{FZ}.
\end{citedresult}

The homogeneous lifting construction for the full flag variety
\cite[Theorem~5.8]{KadhemFlags} uses these positivity properties to
compute the degrees in each exchange. In the inverse-lift convention,
\(h_*\) denotes a torus element with \(\alpha_j(h_*)=-1\) for
every simple root \(j\), as in \eqref{eq:conjugation-of-minor-lifts}.

\begin{lemma}[Degrees $a_j$ on the conjugate $h_*N_{>0}h_*^{-1}$]
\label{lem:positive-root-degrees}
There is a Zariski-dense subset of \(N_+\) on which the
unipotent chamber variables in the inverse-lift convention are
positive, and which is preserved by \(n\mapsto x_j(-t)n\)
for every \(j\) and \(t>0\). For any two regular functions
\(f,g\) positive on this set, the degrees \(a_j\) in
Proposition~\ref{input:flag-minor-lift} satisfy
\[
 a_j(fg)=a_j(f)+a_j(g),\qquad
 a_j(f+g)=\max\{a_j(f),a_j(g)\}.
\]
\end{lemma}

We now add the principal flag minors \(d_j=\Delta_{\omega_j,\omega_j}\)
as frozen variables. If \(D\) records the degrees of the lifts and
\(B\) is the original exchange matrix, column \(k\) of \(DB\) is
the difference \(P-N\) of the degrees of the two exchange monomials.
The rows \(-DB\) supply precisely the powers of \(d_j\) that bring
both monomials to the componentwise maximum of \(P\) and \(N\).
The following lemma shows that this rule persists under mutation.

\begin{lemma}[Mutation of the added homogeneous rows]
\label{lem:homogeneous-frozen-row-mutation}
Let \(B\) be the extended exchange matrix, with columns indexed by
the mutable vertices. Let \(D_j\) be the degree of the lift of
\(x_j\), for every mutable and original frozen variable. For an
exchange at \(k\) with monomials \(M_+,M_-\), put
\(P=\lambda(M_+)\), \(N=\lambda(M_-)\) and
\(\delta_j=\max(P_j,N_j)\). Then
\[
 \mu_k\binom B{-DB}=\binom{B'}{-D'B'},\qquad
 B'=\mu_kB,\quad D'_k=\delta-D_k,\quad D'_j=D_j\ (j\ne k).
\]
\end{lemma}

\begin{lemma}[Minimal homogeneous lifting in every finite type]
\label{lem:ordinary-minimal-lifting}
For a simply connected semisimple group \(G\), the minimal
homogeneous lifts of the variables of any seed in the mutation class
of a reduced-word unipotent seed on
\(\C[N_+]\), together with the principal flag minors \(d_j\)
as polynomial frozen variables,
form a seed in \(\operatorname{Frac}({}^{N_-}\C[G])\).
This lifting commutes with every finite mutation sequence.
\end{lemma}

To control both extremal indices of a minor, we vary the order
in which the positions of the reduced word enter the seed. We
start at one position and extend the interval by one position
at either end at each step. The following statement is the
classical specialization of the interval-seed and mutation
formulas in \cite[Theorem~7.3(a)--(c)]{GYIntegral}.

\begin{citedresult}[Unipotent interval seeds]
\label{input:unipotent-interval-seeds}
For a reduced word \((i_1,\ldots,i_N)\) of \(w_0\), the prefix products are
\(w_{\le b}=s_{i_1}\cdots s_{i_b}\), with \(w_{\le0}=1\).
For \(1\le j\le k\le N\) with \(i_j=i_k\), the unipotent minor
\[
      \left.\Delta_{w_{\le j-1}\omega_{i_j},\,w_{\le k}\omega_{i_j}}
                                                    \right|_{N_+}
\]
is a variable of an interval seed. Such seeds are obtained from the
reduced-word seed by mutations and relabelings with polynomial
frozen variables. For the displayed minor, there is an order
whose first \(k-j+1\) entries are \(j,j+1,\ldots,k\) and whose
remaining initial segments are intervals.

\end{citedresult}

\begin{lemma}[Reachability of an extremal homogeneous lift]
\label{lem:ordinary-interval-realization}
For a fundamental weight \(\omega_s\) and distinct extremal weights
\(\mu=w\omega_s\), \(\nu=w_0\omega_s\), the minimal homogeneous
lift of \(\Delta_{\mu,\nu}|_{N_+}\) is reached from a homogeneous
reduced-word seed by finitely many mutations with polynomial boundary
minors.
\end{lemma}

\begin{lemma}[The homogeneous seed inside the principal seed]
\label{lem:ordinary-homogeneous-seed}
In types \(B_n,C_n,F_4,G_2\), let \(h\) be the Coxeter number
and \(m=h/2\). Up to simultaneous reversal of the arrows, the
homogeneous chamber seed for the reduced word \(c^{-m}\) is the
strip of Lemma~\ref{lem:ordinary-anchor} at \(W_0\)
on levels \(-m,\ldots,0\), with both boundary levels frozen.
Every finite sequence of mutations at internal vertices computes
the same functions in the global principal seed.
\end{lemma}

\begin{lemma}[Degree and right weight of a lifted minor]
\label{lem:ordinary-arbitrary-prefix}
Let \(\mu=w\omega_s\) and \(\nu=w_0\omega_s\) be distinct.
The minimal homogeneous lift of \(\Delta_{\mu,\nu}|_{N_+}\)
in Lemma~\ref{lem:ordinary-interval-realization} has dominant
degree \(\mu^+\) and right weight \(\mu^+-\mu+\nu\), where
\[
 \mu^+=\sum_j\max\{\langle\mu,\alpha_j^\vee\rangle,0\}\omega_j .
\]
In the four fixed-group types the lift belongs to \(\OrdCl_G\).
In particular, if \(\mu^+=\omega_i\), it is a nonzero element
of \(F_{\omega_i}\cap\OrdCl_G\).
\end{lemma}

Here \(\mu^+\) is the positive part of the fundamental-weight
coordinates of \(\mu\). It may differ from the dominant weight in
\(W\mu\). To see the sign in the right weight, observe that
conjugation by \(h\in H\) gives the restricted minor character
\(\mu-\nu\). A lift of degree \(\mu^+\) and right weight \(\gamma\)
has character \(\mu^+-\gamma\), so \(\gamma=\mu^+-\mu+\nu\).

\subsection{Cluster generation in types \texorpdfstring{$B$ and $C$}{B and C}}
\label{subsec:ordinary-BC-generation}

In this subsection we recover the fundamental coefficient spaces in
types \(B_n\) and \(C_n\). We then deduce that the principal cluster
algebra equals the decorated coordinate ring.

For \(\operatorname{Spin}_{2n+1}\), the nonspin fundamental
representations are exterior powers of the vector representation,
and the spin representation is minuscule. For \(\operatorname{Sp}_{2n}\),
the fundamental representations are primitive exterior powers.
In both types we use the standard orthonormal weight coordinates
\(e_1,\ldots,e_n\). In the spin representation the principal minor
and its Weyl translates already span the entire highest row.
In each of the other representations, we use a unipotent minor to
obtain one coefficient for each nonextremal weight orbit. The
stabilizer action and changes of cut then recover the full row.

For $F_i:=F_{\omega_i}$ at $W_0$, the search for a starting
vector reduces to a calculation with extremal weights. By
Lemma~\ref{lem:ordinary-arbitrary-prefix}, if
\[
 \mu\in W\omega_s,\qquad \mu^+=\omega_i,
\]
then the minimal homogeneous lift of $\Delta_{\mu,-\omega_s}|_{N_+}$ is a
nonzero element of $F_i\cap\OrdCl_G$ of right weight
$\omega_i-\mu-\omega_s$.  Here $w_0=-1$ in both types.
Once we know that all coefficients of larger squared weight
norm lie in the cluster algebra, we can apply the weight
stabilizer to this vector by Lemmas~\ref{lem:ordinary-coxeter}
and~\ref{lem:ordinary-norm}. Irreducibility of the stabilizer
action then gives the spanning condition in
Corollary~\ref{cor:ordinary-cyclic}.

\begin{lemma}[Odd orthogonal exterior weight spaces]
\label{lem:ordinary-B-multiplicities}
For the standard \((2n+1)\)-dimensional representation \(V\) of
\(\operatorname{Spin}_{2n+1}\) and \(1\le k<n\), the weights of
\(\bigwedge^kV=V(\omega_k)\) form one Weyl orbit
at each squared norm $a$, $0\le a\le k$, when
$\|e_j\|^2=1$.  The stabilizer of every weight acts irreducibly
on its weight space.
\end{lemma}

\begin{proposition}[Generation of the decorated coordinate ring in type $B$]
\label{prop:ordinary-B-generation}
For $G=\operatorname{Spin}_{2n+1}$, $n\ge2$, and every Coxeter
ordering,
\[
                 \OrdCl_G=\mathcal U_G=\InvRing_G.
\]
\end{proposition}

In type \(C\), fixing the weight of an exterior basis vector
fixes its unpaired factors. The remaining factors occur in
opposite-weight pairs chosen from the unused indices. Contraction
sums over the ways to remove one such pair. The following calculation
with subsets gives the irreducibility of its kernel, the weight
space in the primitive exterior power.

\begin{lemma}[The kernel of the subset contraction]
\label{lem:subset-permutation-kernel}
For integers \(q\ge2s\ge0\), \(P_s\) is the complex representation
of \(\mathfrak S_q\) with basis \(e_J\) indexed by the \(s\)-element
subsets of a \(q\)-element set; the group acts by permuting that set.
Its contraction is
\(De_J=\sum_{j\in J}e_{J\setminus\{j\}}\).
The map \(D:P_s\to P_{s-1}\) is surjective, and its kernel is
an irreducible \(\mathfrak S_q\)-module of dimension
\(\binom qs-\binom q{s-1}\). For \(s=0\) we use \(P_{-1}=0\) and \(\binom q{-1}=0\).
\end{lemma}

\Needspace{13\baselineskip}
\begin{lemma}[Symplectic primitive exterior weight spaces]
\label{lem:ordinary-C-multiplicities}
Let \(V\) be the standard representation of \(\operatorname{Sp}_{2n}\).
For \(1\le k\le n\), its primitive exterior power is
\[
 V(\omega_k)=\ker\!\left(
  \Lambda:\bigwedge^kV\longrightarrow\bigwedge^{k-2}V\right)
\]
where \(\Lambda\) denotes contraction with the symplectic form and
negative exterior powers are zero. For \(\|e_j\|^2=1\), this module
has one Weyl orbit of weights at each squared norm \(k-2s\),
\(0\le s\le\lfloor k/2\rfloor\).
The stabilizer of every weight acts irreducibly on that weight
space, of dimension
\[
             \binom{q}{s}-\binom{q}{s-1},
             \qquad q=n-k+2s.
\]
The binomial coefficient with lower index $-1$ is zero.
\end{lemma}

For example, in type \(C_n\) take \(k=2\) and \(s=1\).
The weight \(\mu=e_2\in W\omega_1\) has positive part
\(\omega_2\), since \(e_2=\omega_2-\omega_1\).
The lift of \(\Delta_{e_2,-\omega_1}|_{N_+}\) therefore has
degree \(\omega_2\) and right weight \(\omega_2-e_2-\omega_1=0\).
The stabilizer of zero is the whole Weyl group. By
Lemma~\ref{lem:ordinary-C-multiplicities}, the translates of
this one coefficient span the zero-weight space of dimension
\(n-1\).

\begin{proposition}[Generation of the decorated coordinate ring in type $C$]
\label{prop:ordinary-C-generation}
For $G=\operatorname{Sp}_{2n}$, $n\ge2$, and every Coxeter
ordering,
\[
                 \OrdCl_G=\mathcal U_G=\InvRing_G.
\]
\end{proposition}

Appendix~\ref{apx:a-classical} gives the proofs in types \(B_n\)
and \(C_n\).

\subsection{Adjoint coefficients in types \texorpdfstring{$G_2$ and $F_4$}{G2 and F4}}
\label{sec:ordinary-framed-rings}\label{subsec:ordinary-exceptional-adjoint}

In this subsection we construct coefficients of short-root and zero
weight in the adjoint representation of \(G_2\) and \(F_4\). We then
use changes of cut to recover the entire highest row.

The adjoint representation is fundamental in both types. The
extremal minors already give the long-root lines. Two homogeneous
lifts supply one short-root coefficient and one nonzero Cartan
coefficient. Recovering the full highest row then settles the
generation question in this fundamental degree for both
principal cluster algebras.

\begin{proposition}[The complete adjoint coefficient space in type $G_2$]
\label{prop:ordinary-g2-adjoint}
In the numbering with long node $1$ and short node $2$,
\[
 (a_{ij})=\begin{pmatrix}2&-1\\-3&2\end{pmatrix},
 \qquad \dim V(\omega_1)=14,\quad \dim V(\omega_2)=7.
\]
At the initial group coordinate, the principal cluster algebra contains
the full highest-row space of $V(\omega_1)$ and the six nonzero-weight
lines in the highest row of $V(\omega_2)$. It also contains every
section parameter.
\end{proposition}

\begin{remark}[Two exchanges for adjoint coefficients]
\label{rem:ordinary-g2-adjoint-exchanges}
The finite homogeneous seed for \(121212\) has chamber variables
\(x_1,\ldots,x_6\). The last occurrences \(x_5,x_6\) and the
principal minors \(d_1,d_2\) are frozen. Mutation at \(4\),
followed by mutation at \(2\), gives
\[
 x_4y=x_3x_6+x_2x_5,
 \qquad
 x_2z=x_1x_6+d_2y.
\]
The degrees and weights of $y,z$ are
\[
 (\deg y,\operatorname{wt}y)=(\omega_1,-\omega_1+\omega_2),
 \qquad
 (\deg z,\operatorname{wt}z)=(\omega_1,0).
\]
Both exchanges use polynomial boundary minors.
\end{remark}

The common degree places both variables in the adjoint row.
Their right weights distinguish the short-root coefficient $y$
from the nonzero Cartan coefficient $z$.

For type \(F_4\), we specify the two homogeneous lifts for the
nonextremal adjoint weights in an orthonormal basis of the real
weight space. The simple roots are
\[
 \alpha_1=e_2-e_3,\quad \alpha_2=e_3-e_4,\quad
 \alpha_3=e_4,\quad
 \alpha_4=\tfrac12(e_1-e_2-e_3-e_4).
\]
The fundamental weights needed here are
\[
 \omega_1=e_1+e_2,\quad
 \omega_3=\tfrac12(3e_1+e_2+e_3+e_4),\quad
 \omega_4=e_1.
\]
\begin{lemma}[Two nonextremal adjoint coefficients in type \(F_4\)]
\label{lem:ordinary-F4-adjoint-lifts}
The principal cluster algebra contains nonzero coefficients of
degree \(\omega_1\) at right weights \(0\) and
\(\omega_3-\omega_4\).
\end{lemma}

\begin{proposition}[The adjoint coefficient space in type $F_4$]
\label{prop:ordinary-F4-adjoint}
In Bourbaki's numbering the long nodes are $1,2$ and the short
nodes are $3,4$. For every Coxeter ordering the highest-row space
$F_{\omega_1}$ of the adjoint representation at the initial group coordinate
lies in $\OrdCl_{F_4}$.
\end{proposition}

The proofs in both exceptional types are in
Appendix~\ref{apx:a-adjoint}.

\subsection{The decorated ring as the normalization of the principal cluster algebra}
\label{sec:ordinary-normalization}\label{subsec:ordinary-exceptional-scope}

In this subsection we prove that the decorated ring is finite over
the principal cluster algebra. We then identify it with the integral
closure of that algebra.

For finiteness it suffices to recover the extremal coefficients,
even in degrees where generation of the entire highest row is
unknown. In each fixed-group type, changing the cut gives all
these coefficients in every fundamental degree.
These coefficients have no common zero on the projective orbit
of a highest-weight line. The basic affine coordinate ring is
therefore finite over their algebra. Adjoining the independent
section parameters gives the assertion for the decorated ring,
including both exceptional types.

\begin{lemma}[Extremal coordinates on the projective highest-weight orbit]
\label{lem:extremal-coordinates-basepoint-free}
For a fundamental weight \(\omega_i\), we choose a nonzero coefficient
\(e_{i,\mu}\) in each extremal weight line \(\mu\in W\omega_i\).
These coefficients have no common zero on the projective orbit
\(G/P_i\subset\mathbb P(F_{\omega_i}^*)\), where \(P_i\) stabilizes
the highest-weight line in \(F_{\omega_i}^*\).
\end{lemma}

\begin{lemma}[Finiteness over fundamental extremal coefficients]
\label{lem:extremal-coordinates-finite}
For a simply connected complex semisimple group \(G\), the ring
\(R={}^{N_-}\C[G]\) is finite over the subalgebra \(E\) generated by
the extremal coefficients in the fundamental highest rows.
\end{lemma}

Appendix~\ref{apx:a-extremal} gives the proofs of these two lemmas.
We now apply the finiteness result to the principal cluster
algebra. The same finite set of module generators suffices after
adjoining all the section parameters.

\begin{theorem}[Finiteness and normalization of the principal cluster algebra]
\label{thm:ordinary-finite-normalization}
For every Coxeter ordering in types \(B_n,C_n,F_4,G_2\), the
decorated ring \(\InvRing_G=\C[N_-\backslash G]\otimes S\) is a finite
\(\OrdCl_G\)-module. It is the integral closure of the principal
cluster algebra \(\OrdCl_G\) in their common fraction field and
coincides with the upper cluster algebra. Thus
\[
 \overline{\OrdCl_G}^{\,\Frac(\OrdCl_G)}=\InvRing_G=\mathcal U_G.
\]
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:ordinary-norm}, the cluster algebra $\OrdCl_G$
contains every Weyl translate of each principal minor of maximal
weight norm. Thus it contains the extremal coefficient algebra
\(E\) of Lemma~\ref{lem:extremal-coordinates-finite}. In addition,
Lemma~\ref{lem:ordinary-theta} gives $S\subseteq\OrdCl_G$.
Any finite list $r_1,\dots,r_m$ generating $R$ over $E$ then gives
\[
 \InvRing_G=\sum_{a=1}^m(E\otimes S)r_a
             =\sum_{a=1}^m\OrdCl_G r_a.
\]
This proves finiteness over the cluster algebra even though $S$
has countably many variables.

For normality, an element \(x\in\operatorname{Frac}(R)\) integral
over \(R\) is also integral over \(\C[G]\).
The group \(G\) is smooth, so \(\C[G]\) is normal.
Since \(x\in\operatorname{Frac}(\C[G])\), it follows that \(x\in\C[G]\).
As a quotient of two $N_-$-invariants, $x$ is itself invariant,
so $x\in R$.

Normality of $R\otimes S$ reduces to the case of finitely many
parameters. For an integral element of its fraction field, it suffices to retain
the parameters occurring in a numerator and denominator and in
the coefficients of a monic equation for the element. It then lies
in the fraction field of the corresponding polynomial extension
of \(R\) and is integral over that extension. Since a polynomial
ring over a normal domain is normal, the element belongs to this
finite-variable extension.

The normal decorated ring has the principal seed field as its
fraction field. The same holds for $\OrdCl_G$, which contains
the initial variables.
Normality puts every element of that field integral over $\OrdCl_G$
in $\InvRing_G$. Conversely, module finiteness makes every element
of $\InvRing_G$ integral over $\OrdCl_G$.
The equality with $\mathcal U_G$ is
Theorem~\ref{thm:ordinary-folded-upper}.
\end{proof}

\section{The principal cluster algebras in types \texorpdfstring{$G_2$}{G2} and \texorpdfstring{$F_4$}{F4}}
\label{sec:exceptional-principal}

In this section we determine the principal cluster algebra in type
\(G_2\), its conductor and its normalization. We then give criteria
for the cluster variables in all seeds reachable from the principal
seed to generate the decorated ring in type \(F_4\).

In type \(G_2\) let \(X_0\) be a nonzero coefficient of weight zero
in the highest row of the seven-dimensional representation. For
which polynomials \(p\) in the section parameters does \(pX_0\)
belong to the principal cluster algebra? We will show that this holds
exactly when \(p\) vanishes upon setting all short-root parameters
to zero. The answer determines the quotient of the decorated ring
by the principal cluster algebra as a module over the parameter ring.
This quotient also determines the conductor. For a finite extension of
domains $A\subseteq B$, the \emph{conductor} is the annihilator
$\operatorname{Ann}_A(B/A)$, or equivalently the largest ideal
of $B$ contained in $A$.

We first construct these multiples of \(X_0\). For the converse,
we start with the finite strip with both boundaries frozen.
In types \(G_2\) and \(F_4\) its cluster algebra misses the
coefficients of right weight zero in the highest row of the smallest
fundamental representation. Mutations in the bi-infinite seed
can cross either boundary. We lift such sequences to the
simply laced diagrams and use a symmetry of \(D_4\) to exclude
any further multiples of \(X_0\) in type \(G_2\). We deduce the
geometric consequences in Subsection~\ref{subsec:g2-conductor}.
Appendix~\ref{app:exceptional-principal} gives the auxiliary proofs
in the order of the subsections below.

The fixed group \(G\) has type \(G_2\) or \(F_4\). Its
section-parameter ring is \(S=\C[\theta_{i,k}:i\in I,\ k\in\Z]\),
and the basic affine coordinate ring is \(\C[N_-\backslash G]={}^{N_-}\C[G]\).
At the initial group element \(H_0=g_0^{-1}\), we
use the two gradings of Subsection~\ref{sec:ordinary-classical}. The
dominant degree \(\lambda\) selects the highest-row coefficient
space \(F_\lambda=(\C[N_-\backslash G])_\lambda\).
The right torus of \(G\) decomposes that row into weight spaces.
Multiplication maps
\(F_\lambda\otimes F_\mu\) onto \(F_{\lambda+\mu}\).
The principal cluster algebra \(\OrdCl_G\) is generated by the
cluster variables obtained from the principal seed. Its upper cluster algebra is
\(\InvRing_G=S\otimes \C[N_-\backslash G]\) by Theorem~\ref{thm:ordinary-folded-upper}.

\subsection{Products with the zero-weight coefficient in type \texorpdfstring{$G_2$}{G2}}

In this subsection we compute products involving the zero-weight
coefficient of the seven-dimensional representation of \(G_2\). We
then use them to isolate the only dominant degree in which the
principal cluster algebra and the decorated ring can differ.

Proposition~\ref{prop:ordinary-g2-adjoint} supplies the six
nonzero-weight lines in the highest row. We multiply \(X_0\) by
elements of these lines, by adjoint coefficients, and by section
parameters. These products also give the first inclusion needed to
compute the conductor.

With the long root labeled \(1\) and the short root \(2\), the
seven-dimensional representation is \(V(\omega_2)\). Writing \(U\)
for the sum of the six nonzero weight lines, we have
\(F_{\omega_2}=U\oplus\C X_0\).

\begin{proposition}[Generation by the zero-weight coefficient in type $G_2$]
\label{prop:ordinary-g2-remaining}
For a generator \(X_0\) of the zero-weight line in the fundamental
highest-row space \(F_{\omega_2}\) at \(H_0\), one has
\[
 \InvRing_{G_2}=\OrdCl_{G_2}[X_0],\qquad
 \OrdCl_{G_2}=\InvRing_{G_2}
 \quad\Longleftrightarrow\quad X_0\in\OrdCl_{G_2}.
\]
\end{proposition}

We take \(c=s_2s_1\), so the chamber word for
\(c^{-3}\) is \(121212\). By \eqref{eq:ordinary-anchor-minor},
the principal boundary minors and chamber variables of the
homogeneous seed are
\[
 d_i=Q_{i,0},\qquad x_{2t-1}=Q_{1,-t},\qquad x_{2t}=Q_{2,-t}
 \quad(1\le t\le 3).
\]
The odd chamber positions have degree
\(\omega_1\), and the even positions have degree \(\omega_2\).
The symbols \(x_j\) without arguments denote chamber functions,
computed with the inverse Weyl lifts of \eqref{eq:highest-minors}.
As before, \(x_i(t)\) denotes a root-subgroup element.

In a weight basis of the seven-dimensional representation, with
highest vector first, \(E_{ab}\) denotes the matrix unit with its only
nonzero entry equal to one in row \(a\), column \(b\). The raising operators are
\[
 e_1=E_{23}+E_{56},\qquad
 e_2=E_{12}+2E_{34}+E_{45}+E_{67}.
\]
For \(n\in N_+\) acting in this basis, let \(n_{ab}\) denote its
\((a,b)\) entry and \([ij]\) its minor in rows \(1,2\) and
columns \(i,j\).
The lowering operators in this basis are
\[
 f_1=E_{32}+E_{65},\qquad
 f_2=E_{21}+E_{43}+2E_{54}+E_{76},
\]
and \(\dot s_i=\exp(f_i)\exp(-e_i)\exp(f_i)\).

\begin{lemma}[Two exchanges producing a quadratic coefficient]
\label{lem:g2-three-exchanges}
In the homogeneous seed for \(121212\), successive mutations at
positions \(1\) and \(2\) give
\[
 x_1u=d_2^3x_3+d_1x_2^3,\qquad x_2Y=d_2^2x_4+u.
\]
The variable \(Y\) has degree \(2\omega_2\). On
\(n=x_1(t_1)x_2(t_2)\cdots x_1(t_5)x_2(t_6)\), its restriction is
\[
 Y|_{N_+}=-t_2^2t_3-(t_2+t_4)^2t_5.
\]
\end{lemma}

Subtracting \(Y\) from a product of two extremal minors now
recovers a multiple of \(X_0\).

\begin{lemma}[An extremal multiple of the zero-weight coefficient]
\label{rem:ordinary-g2-localization}
Let \(d_2=\Delta_{\omega_2,\omega_2}(H_0)\). For the normalization
\(X_0|_{N_+}=-n_{14}/2\), we have
\[
 d_2 X_0=\Delta_{\omega_2,s_2\omega_2}(H_0)
          \Delta_{\omega_2,s_1s_2\omega_2}(H_0)-Y.
\]
Both terms on the right belong to \(\OrdCl_{G_2}\). Hence
\(d_2X_0\in\OrdCl_{G_2}\) for any generator of the zero-weight line.
\end{lemma}

\begin{proposition}[Products in the coefficient space $F_{\omega_2}$ of $G_2$]
\label{prop:ordinary-g2-seminormalization}
For \(X_0\) as in Proposition~\ref{prop:ordinary-g2-remaining}
and \(U\subseteq F_{\omega_2}\) the sum of the six nonzero
weight lines, one has
\[
 X_0^2,X_0^3\in \OrdCl_{G_2},\qquad U X_0\subseteq \OrdCl_{G_2},\qquad
 \InvRing_{G_2}=\OrdCl_{G_2}+\OrdCl_{G_2} X_0 .
\]
\end{proposition}

It remains to treat products of \(X_0\) with adjoint
coefficients. After Cartan projection we can express each such
product using only nonzero weights in the second factor. The
Casimir operator gives this result whenever the two highest
weights have nonzero inner product.

For $V=V(\lambda)$ and $W=V(\mu)$ we write the Cartan projection
as $m:V\otimes W\to V(\lambda+\mu)$.
The quadratic Casimir operator $\mathsf C$ is formed with dual bases
for the invariant bilinear form that induces $(\ ,\ )$ on weights.
Its tensor cross term is
\[
 \Omega=\tfrac12\bigl(\mathsf C_{V\otimes W}-\mathsf C_V\otimes1
                                  -1\otimes\mathsf C_W\bigr)
\]
and we write $c(\nu)=(\nu,\nu+2\rho)$ for the scalar by which
$\mathsf C$ acts on the irreducible module of highest weight
$\nu$, with $\rho$ half the sum of the positive roots.

\begin{lemma}[Cartan multiplication and a zero-weight space]
\label{lem:ordinary-casimir-zero}
For irreducible modules $V(\lambda)$ and $V(\mu)$ with
$(\lambda,\mu)\ne0$, the decomposition
$V(\mu)=V(\mu)_0\oplus V(\mu)_{\ne0}$ separates the zero-weight
space from the sum of the other weight spaces. Under Cartan
multiplication, every product from $V(\lambda)V(\mu)_0$ is a linear
combination of products from $V(\lambda)V(\mu)_{\ne0}$.
\end{lemma}

The Cartan multiplication calculation handles multipliers of
positive dominant degree. The multipliers of degree zero are
polynomials in the section parameters. To determine which such polynomials
carry \(X_0\) into the principal cluster algebra, we compare the
zero-weight matrix coefficient before and after multiplication
by a single simple-root factor.

\begin{lemma}[Multiplication by a short-root section parameter]
\label{lem:g2-short-parameter-multiples}
For every \(k\in\Z\), the zero-weight matrix coefficient \(X_0\) at \(H_0\)
satisfies \(\theta_{2,k}X_0\in\OrdCl_{G_2}\).
\end{lemma}

\Needspace{11\baselineskip}
\begin{proposition}[Reduction to degree $\omega_2$ in type $G_2$]
\label{prop:ordinary-g2-defect}
With \(S=\C[\theta_{1,k},\theta_{2,k}:k\in\Z]\), the ideals
\[
 \mathfrak a=\{p\in S:pX_0\in\OrdCl_{G_2}\},\qquad
 \mathfrak j=(\theta_{2,k}:k\in\Z)S
\]
satisfy \(\mathfrak j\subseteq \mathfrak a\). The dominant homogeneous components of
\(\OrdCl_{G_2}\) and \(\InvRing_{G_2}\) agree in every degree other than
\(\omega_2\), and
\[
 (\OrdCl_{G_2})_{\omega_2}=(S\otimes U)\oplus \mathfrak a X_0 ,
\]
where \(U\) is the sum of the six nonzero weight lines of
\(F_{\omega_2}\).
\end{proposition}

It remains to prove \(\mathfrak a\subseteq\mathfrak j\).
Can a multiple \(pX_0\) in the principal cluster algebra have a
nonzero image in the decorated ring when all short-root parameters
vanish? We return to this question in Subsection~\ref{subsec:g2-conductor}.

\subsection{Products of zero-weight coefficients in type \texorpdfstring{$F_4$}{F4}}

Here we study the two-dimensional zero-weight space of the smallest
fundamental \(F_4\) representation. We first multiply its
coefficients by adjoint coefficients and then use the Casimir
identity to study products within the zero-weight space.

The first products recover the component of degree
\(\omega_1+\omega_4\). The Casimir identity expresses each product
of two zero-weight coefficients in terms of nonzero-weight
coefficients already in the principal cluster algebra. Thus we can
decide membership of the products independently of membership of
their individual factors.

For this calculation the four fundamental coefficient spaces have
dimensions
\[
       (\dim F_{\omega_1},\dim F_{\omega_2},\dim F_{\omega_3},\dim F_{\omega_4})
                       =(52,1274,273,26).
\]
Proposition~\ref{prop:ordinary-F4-adjoint} puts all of
$F_{\omega_1}$ in $\OrdCl_{F_4}$. For $F_{\omega_4}$, the
$24$ short-root coefficients are extremal, and the remaining
weight space is two-dimensional.

\begin{corollary}[Zero-weight products and the $F_4$-module $F_{\omega_1+\omega_4}$]
\label{cor:ordinary-F4-mixed}
Let \(F_{\omega_4}[0]\) be the two-dimensional zero-weight space
of \(F_{\omega_4}\) in type \(F_4\). Then
\[
 F_{\omega_1+\omega_4}\subseteq\OrdCl_{F_4},\qquad
 uv\in\OrdCl_{F_4}\quad\text{for all }u,v\in F_{\omega_4}[0].
\]
\end{corollary}

\subsection{Finite generation of fundamental components over the parameter ring}
\label{subsec:ordinary-fundamental-finiteness}

In this subsection we study the coefficients obtained by varying the
independent section parameters along a reduced word. We then use
them to characterize finite generation of a fundamental homogeneous
component over the section-parameter ring.

We claim that such a component is finitely generated precisely when
it contains the whole fundamental coefficient space. A finite family
of generators involves only finitely many section parameters. Beyond their last index
we can choose a new block of parameters along a reduced expression
for the longest Weyl group element. The resulting translates
span the fundamental representation. We show that extracting the
coefficients in these independent parameters keeps us inside the
module generated by the original family.

In types $B_n,C_n,F_4,G_2$, concatenating $m=h/2$ copies of the
prescribed Coxeter word $c$ gives the reduced expression for $w_0$
used in this argument. As in
Theorem~\ref{thm:ordinary-finite-normalization},
\[
 S=\C[\theta_{i,k}],\qquad R={}^{N_-}\C[G],\qquad
 S\subseteq\OrdCl_G\subseteq\InvRing_G=S\otimes R,
 \qquad F_{\omega_i}=R_{\omega_i}.
\]
The parameters are indexed by all simple roots and all integer times.

\begin{lemma}[Spanning by coefficients of a reduced word]
\label{lem:ordinary-fresh-block-spans}
For a reduced word $(j_1,\ldots,j_N)$ for $w_0$ and an irreducible
highest-weight module $V(\lambda)$ with highest vector $v_\lambda$,
the coefficient vectors of the polynomial
\[
 z_{j_1}(t_1)\cdots z_{j_N}(t_N)v_\lambda
\]
span $V(\lambda)$ over $\C$, where $z_j(t)=x_j(t)\dot s_j$.
\end{lemma}

In the coefficient extraction below, \(T\) contains the parameters
used by the proposed generators, \(T'\) also includes the intervening
parameters, and \(t\) denotes the new block.

\begin{lemma}[Recovering coefficients from independent parameters]
\label{lem:ordinary-independent-coefficients}
We assume that \(T\subseteq T'\subseteq T'[t]\subseteq S\) are polynomial
extensions of complex algebras, where \(t\) is a finite tuple of
independent variables. Here \(V\) is a finite-dimensional complex
vector space and \(M\subseteq T\otimes_\C V\) is a \(T\)-submodule.
If the image of \(f(t)\in T'[t]\otimes_\C V\) in \(S\otimes_\C V\)
lies in \(S\otimes_T M\), then every coefficient of \(f(t)\) as a
polynomial in \(t\) lies in \(T'\otimes_T M\).
\end{lemma}

\begin{theorem}[Fundamental finite-generation criterion]
\label{thm:ordinary-fundamental-finiteness}
Let \(G\) have type \(B_n,C_n,F_4\) or \(G_2\). For every fundamental
weight \(\omega_i\), the component \((\OrdCl_G)_{\omega_i}\) is
finitely generated over the parameter ring \(S\) if and only if it
contains all coefficients of the highest row \(F_{\omega_i}\) at
\(H_0\). Equivalently,
\[
 (\OrdCl_G)_{\omega_i}\text{ is a finitely generated }S\text{-module}
 \quad\Longleftrightarrow\quad
 (\OrdCl_G)_{\omega_i}=S\otimes F_{\omega_i}.
\]
\end{theorem}

\begin{corollary}[Finite generation over $S$ and equality with the decorated coordinate ring]
\label{cor:ordinary-relative-finiteness}
For each of the four groups,
\[
 \OrdCl_G=\InvRing_G
 \quad\Longleftrightarrow\quad
 \OrdCl_G\text{ is a finitely generated }S\text{-algebra}.
\]
Equivalently, all fundamental homogeneous components are finitely
generated \(S\)-modules. In type \(F_4\), these conditions are
equivalent to finite generation over \(S\) of the components of
degrees \(\omega_2,\omega_3,\omega_4\).
\end{corollary}

\begin{remark}[The span of the initial variables]
\label{rem:ordinary-relative-finiteness-scope}
For a fixed \(i\), consider the \(S\)-span of the initial minors
\(Q_{i,k}\) alone. The same argument with an independent block shows
that if this span is finitely generated over \(S\), it contains
\(F_{\omega_i}\). For \(i=2\) in type \(G_2\) and \(i=4\) in type
\(F_4\) this is impossible. At zero section parameters the initial
minors specialize to extremal coefficients, whose span misses the
zero-weight space.

Mutation can enlarge this span. The \(S\)-span of \emph{all}
cluster variables of degree \(\omega_i\) is
\((\OrdCl_G)_{\omega_i}\), since a monomial of fundamental degree
has only one factor of positive dominant degree.
\end{remark}

Appendix~\ref{apx:b-finite} gives the proofs of the
finite-generation criteria and the assertion about the initial minors.

\subsection{Missing zero-weight coefficients for basic affine seeds with frozen boundaries}
\label{sec:ordinary-finite-anchors}

In the strip with both boundaries frozen, the subspace of right
weight zero in the upper cluster algebra has dimension one in
degree \(\omega_2\) for \(G_2\) and two in degree \(\omega_4\)
for \(F_4\). We prove that the corresponding subspace of the
cluster algebra vanishes in each case. We first test lifts of
extremal minors and then use preprojective modules to treat all
mutation sequences in the strip.

The distinction between the finite and bi-infinite seeds
matters here. In the strip with frozen boundary vertices only
scalars have dominant degree zero. In the bi-infinite seed the
independent section parameters also have degree zero, so products
with these parameters require a separate argument.

\subsubsection{The zero-weight obstruction for lifts of extremal minors}

Here we derive a necessary condition for the construction of
Lemma~\ref{lem:ordinary-arbitrary-prefix} to produce a coefficient
of right weight zero. We then test it in types $G_2$ and $F_4$.

In both types \(w_0=-1\). Write \(\lambda\) for the initial
highest weight and \(\omega=\mu^+\) for the desired degree of the
lift. Since \(\nu=-\lambda\), right weight zero would require
\(\mu=\omega-\lambda\). The equality
\(\|\mu\|^2=\|\lambda\|^2\) then gives
\(2(\omega,\lambda)=(\omega,\omega)\).

\begin{lemma}[Obstruction for lifts of extremal minors]
\label{lem:ordinary-minimal-prefix-limit}
For $\omega$ equal to $\omega_2$ in type $G_2$ or to $\omega_4$ in type
$F_4$, no dominant integral weight $\lambda$ satisfies
$(\omega,\lambda)=\tfrac12(\omega,\omega)$. Consequently the
construction of Lemma~\ref{lem:ordinary-arbitrary-prefix} cannot
produce a nonzero coefficient of right weight zero in $V_G(\omega)$.
\end{lemma}

\subsubsection{Orbit rigidity in the finite basic affine seed}
\label{subsec:ordinary-finite-anchor-obstruction}

In this subsubsection we pass from lifts of extremal minors to
arbitrary cluster variables of the finite seed. We then use rigidity
to exclude the remaining candidates of right weight zero.

Write \(\OrdCl_G^{\mathrm{finite}}\) and
\(\mathcal U_G^{\mathrm{finite}}\) for the cluster algebra and
upper cluster algebra of the strip in Lemma~\ref{lem:ordinary-anchor}.
The superscript refers to the finite set of vertices. With
polynomial frozen variables at both ends, the lemma identifies
\(\mathcal U_G^{\mathrm{finite}}\) with \(\C[N_-\backslash G]\).

The folding group \(\Gamma\) is generated by a triality automorphism
of \(D_4\) or the nonidentity involution of \(E_6\). In \(D_4\),
the central vertex \(2\) corresponds to the long root of \(G_2\)
and the leaves \(\{1,3,4\}\) to the short root. The \(E_6\)
diagram has edges \(1\!-\!3\!-\!4\!-\!5\!-\!6\) and \(2\!-\!4\).
Its orbits \(\{2\},\{4\},\{3,5\},\{1,6\}\) correspond, in order,
to the four nodes of \(F_4\). A tilde on a root or weight refers
to the simply laced diagram.

After setting the frozen principal minors equal to one and adjusting
the pinning signs, we can express the other cluster variables as
characters of preprojective modules. Which modules can give a
variable of the required degree and weight? The degree bounds
the socle of the module. For each remaining candidate we will
find a nonzero extension between diagram translates.

The preprojective algebra has one arrow in each direction along
each edge of the simply laced diagram. At each vertex the signed
sum of paths following an arrow and its reverse is zero. Write
\(S_j\) for the simple module at vertex \(j\) and \(I_j\) for its
injective envelope. For a module \(M\), write \(M_j\) for its
space at vertex \(j\) and \({}^gM\) for the module obtained by
relabeling vertices and arrows by \(g\in\Gamma\).

The socle of \(M\) is the sum of its simple submodules. Its radical
is the intersection of its maximal submodules, and
\(\operatorname{top}M=M/\operatorname{rad}M\) is its largest
semisimple quotient. The \(\Gamma\)-orbit of \(M\) is rigid if
\(\operatorname{Ext}^1(M,{}^gM)=0\) for every \(g\in\Gamma\).
Equivalently, the direct sum of its translates has no self-extensions.

In the preprojective model, we expand a reduced word for the
folded longest element by replacing each reflection with the
commuting reflections in its orbit. The resulting simply laced
word is reduced. For a module $M$, we write $\psi_M$ for the
restriction of its composition-series character from the simply
laced unipotent group to $N_+$. On a product of simple root
subgroups this character is a polynomial in the subgroup parameters.
The exponents of a monomial specify the successive simple factors
of a flag of submodules of \(M\). Read from the socle upward, their
labels follow the subgroup order, each repeated according to its
exponent. The coefficient is the Euler characteristic of the variety
of such flags divided by the product of the factorials of the
exponents \cite[Theorem~4.9 and Notation~4.10]{DemonetCore}.

The folding is admissible when vertices in each diagram orbit are
pairwise nonadjacent and the action preserves an orientation. For
a vertex orbit \(O_i\), the notation \(E_{O_i}^\dagger M\) denotes
the quotient of \(M\) by its maximal submodule supported on \(O_i\).

\begin{citedresult}[Module characters of folded chamber seeds]
\label{prop:cited-folded-chamber-characters}
For an admissible folding of a simply laced Dynkin diagram and a
reduced word of the folded longest element, the folded unipotent
seed is obtained from the simply laced chamber seed of the
expanded word.
The folded exchange matrix is the row-orbit sum of the chamber
matrix for a representative column. The initial variables are the
restrictions of the chamber minors. In the convention with suffix
minors, the standard contravariant module duality gives the
corresponding seed and reverses the quiver. Every cluster variable
of either unipotent seed is $\psi_M$ for a module $M$ whose orbit
sum is rigid
\cite[\S5.4, Proposition~6.1 and Corollary~6.2]{GLSFlags},
\cite[Corollary~4.14, Proposition~4.21, Lemma~4.23, and
Proposition~4.29]{DemonetCore}.

For a module $M$ with rigid orbit, the orbit of
$E_{O_i}^\dagger M$ is rigid. A module with rigid orbit has nonzero
folded character
\cite[Lemma~4.25 and Proposition~4.26(i)]{DemonetCore}.
\end{citedresult}

\begin{lemma}[Specialization to a module character]
\label{lem:folded-character-specialization}
For a cluster variable \(F\) of \(\OrdCl_G^{\mathrm{finite}}\) other
than a frozen principal minor and \(f=F|_{N_+}\), any element \(t\)
of the fixed maximal torus of \(G\) with \(\alpha_i(t)=-1\)
for every simple root satisfies
\[
 f(tnt^{-1})=\psi_M(n)\qquad(n\in N_+)
\]
for a module \(M\) with rigid \(\Gamma\)-orbit.
\end{lemma}

Differentiation under left multiplication by a folded root subgroup
removes initial simple factors in the character's flag expansion.
For a regular function \(f\) on \(N_+\), this differential is
\[
 D_i^\dagger f(n)=
 \left.\frac{d}{du}f(x_i(u)n)\right|_{u=0}.
\]
This is the operator \(e_i^\dagger\) used in the homogeneous lifting
calculation. Its last nonzero iterate records the total socle multiplicity in
the corresponding diagram orbit.

\begin{lemma}[Socle multiplicities along $O_i$ and iterates of $D_i^\dagger$]
\label{lem:orbit-socle-differential}
For a preprojective module \(M\) with rigid diagram orbit and a
vertex orbit \(O_i\), the integer
\(k_i=\sum_{j\in O_i}\dim\operatorname{Hom}(S_j,M)\) satisfies
\[
 (D_i^\dagger)^{k_i}\psi_M
   =k_i!\,\psi_{E_{O_i}^\dagger M}\ne0,\qquad
 (D_i^\dagger)^{k_i+1}\psi_M=0.
\]
\end{lemma}

\begin{lemma}[A bound on the socle from the fundamental degrees]
\label{lem:ordinary-folded-socle-degree}
For a cluster variable \(F\) of \(\OrdCl_G^{\mathrm{finite}}\)
other than a frozen principal minor, we denote its module
from Lemma~\ref{lem:folded-character-specialization} by \(M\). If \(F\) has dominant degree
\(\lambda=\sum_i\lambda_i\omega_i\), then \(M\) satisfies
\[
 \sum_{j\in O_i}\dim\operatorname{Hom}(S_j,M)\leq\lambda_i
 \qquad\text{for every vertex orbit }O_i.
\]
The right weight of \(F\) is
\[
 \operatorname{wt}(F)=
    \lambda-\sum_j(\dim M_j)\operatorname{res}(\widetilde\alpha_j),
\]
where \(\operatorname{res}\) is restriction to the folded torus.
In particular, such a variable of degree $\omega_2$ in $G_2$ comes
from a submodule of one outer $D_4$ injective.  Such a variable of
degree $\omega_4$ in $F_4$ comes from a submodule of $I_1$ or
$I_6$ in Bourbaki $E_6$ numbering.
\end{lemma}

Indeed, the specialized variable belongs to a unipotent seed and
is nonconstant, so \(M\ne0\). A nonzero finite-dimensional module
has nonzero socle. For a fundamental degree the bound permits just
one simple socle factor, at a vertex in the corresponding orbit.
Thus \(M\) embeds in the injective envelope of that simple module.

To list the submodules of these minuscule injectives that give folded
weight zero, we use their heaps. To test rigidity we compute extension
dimensions. The heap of a reduced word is the partially ordered
set of its positions. Its order is generated by placing an earlier
position before a later one whenever their root labels are equal
or adjacent. An order ideal contains every predecessor of each of
its elements.

\begin{citedresult}[Minuscule injectives and extension dimensions]
\label{prop:cited-minuscule-injectives}
For an outer vertex \(j_0\) of \(D_4\) or a vertex
\(j_0\in\{1,6\}\) of \(E_6\), the injective \(I_{j_0}\) is the
heap module of the shortest
Weyl group element taking
$\widetilde\omega_{j_0}$ to $\widetilde w_0\widetilde\omega_{j_0}$,
where \(\widetilde w_0\) is the longest element of the simply laced
Weyl group. The order ideals of its heap index the submodules of
\(I_{j_0}\). For the submodule \(M\) corresponding to an ideal,
\(\dim M_j\) is the number of positions in it labeled \(j\).
Removing a maximal element labeled \(j\) corresponds to taking
the kernel of a simple quotient \(S_j\). For \(M\subseteq I_{j_0}\) and
$\mu=\widetilde\omega_{j_0}-\sum_j(\dim M_j)\widetilde\alpha_j$,
the weight $\mu$ belongs to the minuscule Weyl orbit and the
multiplicity of $S_j$ in the largest semisimple quotient of $M$ is
$\max(0,-\langle\mu,\widetilde\alpha_j^\vee\rangle)$
\cite[Proposition~2.18, Remark~2.19, Lemma~3.10, and Proposition~3.13]{DEKMFHeaps}.

For any two modules $M,N$ of a simply laced Dynkin preprojective
algebra one has
\[
 \dim\operatorname{Ext}^1(M,N)=
    \dim\operatorname{Hom}(M,N)+\dim\operatorname{Hom}(N,M)
    -(\dim M,\dim N),
\]
where \(\dim M=(\dim M_j)_j\) and \(\dim N=(\dim N_j)_j\) are
dimension vectors, and the last term is their symmetric Cartan pairing
\cite[Lemma~3.12]{GLSRigid}.
\end{citedresult}

In the weight crystal of a minuscule representation, deleting a maximal heap element labeled
\(j\) is the raising operator for \(\widetilde\alpha_j\). Its
strings have length at most one, which gives the simple-quotient
multiplicity formula in
Proposition~\ref{prop:cited-minuscule-injectives}.

\begin{lemma}[Submodules of an outer $D_4$ injective with vanishing restricted weight]
\label{lem:d4-zero-weight-classification}
For the outer injective \(I_3\), the submodules whose minuscule
weight restricts to zero on the \(G_2\) torus are precisely the
chains \(1\to2\to3\) and \(4\to2\to3\).
Each chain has a one-dimensional space at every displayed vertex;
its only nonzero arrow maps are those indicated, and its spaces
at the other vertices are zero. Triality carries
this list to the other outer injectives.
\end{lemma}

\begin{lemma}[Extensions between triality translates when the restricted weight is zero]
\label{lem:d4-zero-weight-extensions}
If the minuscule weight of a submodule \(M\) of an outer injective
of \(D_4\) restricts to zero on the \(G_2\) torus, then for each
generator \(\rho\) of triality,
\[
                 \dim\operatorname{Ext}^1(M,{}^\rho M)=1 .
\]
\end{lemma}

\begin{lemma}[Submodules of $I_1$ in type $E_6$ with vanishing restricted weight]
\label{lem:e6-zero-weight-classification}
For a submodule \(M\subseteq I_1\) whose minuscule weight restricts
to zero on the \(F_4\) torus, its weight, dimension vector, and
pairing with its diagram translate belong to the following list:
\[
\begin{array}{c|c|r}
 \mu&\dim M&(\dim M,\sigma\dim M)\\\hline
 (-1,0,0,0,0,1)&(2,1,2,2,1,0)&-2\\
 (0,0,1,0,-1,0)&(1,1,1,2,2,1)&0\\
 (1,0,-1,0,1,-1)&(1,1,2,2,1,1)&0
\end{array}
\]
Weights are in fundamental coordinates, and
\(\sigma=(1\ 6)(3\ 5)\).
\end{lemma}

\begin{lemma}[Extensions between diagram translates in type $E_6$ when the restricted weight is zero]
\label{lem:e6-zero-weight-extensions}
For the diagram involution \(\sigma=(1\ 6)(3\ 5)\) of \(E_6\),
a submodule \(M\) of \(I_1\) or \(I_6\) whose minuscule weight
restricts to zero on the \(F_4\) torus satisfies
\[
               \dim\operatorname{Ext}^1(M,{}^\sigma M)\ge 2 .
\]
\end{lemma}

The nonzero extension groups exclude a cluster variable of the
required degree and weight in either type. In fact, the entire
bidegree is absent from the cluster algebra of the finite seed.
A monomial of fundamental degree can have only one positive-degree
factor, and the degree-zero factors in this seed are scalars.

\begin{theorem}[Strict inclusion for the finite basic affine seeds]
\label{thm:ordinary-exceptional-anchor-proper}
In the strip with both boundaries frozen, the cluster algebra
contains no nonzero coefficient of right weight zero in degree
\(\omega_2\) for \(G_2\) or \(\omega_4\) for \(F_4\). Thus, with
the second subscript denoting right weight,
\[
 (\OrdCl_{G_2}^{\mathrm{finite}})_{\omega_2,0}=0,\qquad
 (\OrdCl_{F_4}^{\mathrm{finite}})_{\omega_4,0}=0.
\]
The upper cluster algebras contain the entire zero-weight spaces,
of dimensions \(1\) and \(2\), respectively. In particular,
\[
 \OrdCl_G^{\mathrm{finite}}\subsetneq\U_G^{\mathrm{finite}}=\C[N_-\backslash G]
 \qquad(G=G_2,F_4).
\]
\end{theorem}

Appendix~\ref{apx:b-obstruction} gives the proofs of the
weight obstruction and the rigidity calculations leading to
Theorem~\ref{thm:ordinary-exceptional-anchor-proper}.

\begin{remark}[The frozen boundary and the bi-infinite sequence]
\label{rem:ordinary-finite-anchor-scope}
In the finite strip only scalars have dominant degree zero. In
the bi-infinite seed the section parameters also have degree zero.
For instance, Lemma~\ref{lem:g2-short-parameter-multiples} puts
\(\theta_{2,k}X_0\) in \(\OrdCl_{G_2}\) for every \(k\).
A mutation sequence can cross either boundary of the strip.
To decide which multiples occur, we must therefore allow
arbitrarily large finite intervals.
\end{remark}

\subsection{Unfolding a finite sequence of mutations}
\label{subsec:ordinary-global-g2}

In this subsection we lift finite mutation sequences for $G_2$ and
$F_4$ to the simply laced seeds for $D_4$ and $E_6$, respectively.
We first construct a reduced-word quiver containing the relevant
positions and their neighbors. We then realize each folded mutation
by commuting mutations along its orbit, keeping all boundary rows.

\subsubsection{Embedding a finite interval in a reduced-word quiver}

Here we embed a finite interval of the seed in a reduced-word quiver.
We then check how the diagram group acts on that quiver.

The difficulty is that the number of positions in
the window can exceed \(\ell(w_0)\), the maximum length of a
reduced word in the finite Weyl group. We therefore enlarge the
diagram and insert auxiliary letters between successive orbit
blocks. This keeps the word reduced while preserving the subquiver
on the original positions, including the boundary rows.

The construction uses the completed preprojective algebra
$\widetilde\Pi$ of a finite connected acyclic non-Dynkin quiver.
This is the completion, in the ideal generated by the arrows,
of the path algebra of the doubled quiver modulo the preprojective
relations. In this subsection \(I_i\) denotes the two-sided ideal
\(\widetilde\Pi(1-e_i)\widetilde\Pi\) associated with the vertex
idempotent \(e_i\). The injective modules of the preceding subsection
will no longer be used. A reduced word \(w=s_{i_1}\cdots s_{i_m}\)
gives the ideal
$I_w=I_{i_1}\cdots I_{i_m}$ and the quotient
$B_w=\widetilde\Pi/I_w$. The full subcategory
$\operatorname{Sub}(B_w)$ consists of submodules of finite direct
sums of $B_w$, with short exact sequences inherited from modules.
For any object $T$, the notation $\operatorname{add}T$ denotes the full
subcategory of direct summands of finite direct sums of $T$.

\Needspace{6\baselineskip}
\begin{citedresult}[Preprojective categories from reduced words]
\label{prop:cited-preprojective-reduced-words}
For the completed preprojective algebra of a finite connected
acyclic non-Dynkin quiver and a reduced word $w$, the product $I_w$
depends only on $w$, and $B_w$ is finite dimensional.
The category $\operatorname{Sub}(B_w)$ is closed under extensions
in the ambient module category and is Frobenius with projective
and injective objects the direct summands of finite sums of $B_w$.
Its stable category, obtained by factoring out maps through those
objects, is $2$-Calabi--Yau. Its extension pairing identifies $\operatorname{Ext}^1(X,Y)$ with
$\operatorname{Ext}^1(Y,X)^*$. The standard cluster-tilting object
$T_w$ has one nonisomorphic indecomposable summand for each
position $k$, given by
$(\widetilde\Pi/I_{s_{i_1}\cdots s_{i_k}})e_{i_k}$.
An object $X$ lies in the additive category generated by $T_w$
exactly when $\operatorname{Ext}^1(T_w,X)=0$. Commuting adjacent
letters leaves this additive category unchanged.

The projective summands are indexed by the last occurrence of
each letter. In the word-quiver convention of \cite[Theorem~III.4.1]{BIRSGlobal},
the quiver on the other summands has the following arrows, with the
projective positions deleted. For a single root label, each occurrence
has an arrow to its predecessor. For two adjacent labels, the subword
on those labels decomposes into maximal constant runs. The last
position of each run has an arrow to the last position of the next,
with multiplicity equal to the number of diagram edges
\cite[Theorem~III.1.9, Proposition~III.1.11, Proposition~III.2.3,
Theorems~III.2.8 and~III.4.1, and Lemma~III.4.2(a)]{BIRSGlobal}.
\end{citedresult}

The word formula describes the stable quiver, in which the
projective-injective summands have been deleted. Orbit mutation
also requires a factorization property for these summands.
A right rigid quasi-approximation of an indecomposable
projective-injective $P$ is a monomorphism $L\to P$ with the
following properties. The sum of the diagram translates of $L$
is rigid, and a projective cover of $L$ has no summand in the orbit
of $P$. If $X$ has rigid orbit sum, every map $X\to P$ without
an invertible component factors through $L\to P$
\cite[Definition~3.17 and Remark~3.18]{DemonetCore}.
A map $X\to P$ has an invertible component if its restriction
to an indecomposable direct summand of $X$ is an isomorphism onto $P$.

Hom-finite means that every morphism space is finite dimensional
over $\C$. The Krull--Schmidt property gives a decomposition of
each object into finitely many indecomposables, unique up to
isomorphism and order.

\begin{citedresult}[Orbit mutation in a Frobenius category]
\label{prop:cited-orbit-mutation}
Let a finite group \(\Gamma\) act by exact functors on a
\(\C\)-linear Hom-finite Krull--Schmidt Frobenius category,
preserving the functorial \(2\)-Calabi--Yau duality on extension
spaces. Let \(T\) be a \(\Gamma\)-stable cluster-tilting object.
Suppose that its endomorphism quiver has no arrows within a
\(\Gamma\)-orbit and that every indecomposable projective-injective
has a right rigid quasi-approximation.

Then \(\operatorname{add}T\) admits successive mutations at orbits
of nonprojective summands. Each orbit mutation is realized by
commuting mutations at its individual summands. In each resulting
quiver there are no arrows within a single orbit. For each mutable
column, all entries in any one row orbit are either nonnegative or
nonpositive, including when the orbit consists of projective-injective
summands.

The folded exchange matrix is obtained by summing over
a row orbit for one representative of each mutable column orbit.
This row sum commutes with mutation. In particular the row-sum
formula includes the rows of projective-injective summands
\cite[Definition~2.46, Proposition~3.5, Lemmas~3.21 and~3.24,
Theorems~3.33 and~3.35, Definition~3.36, \mbox{Remarks~3.37},
Proposition~3.40(i),(ii), and Theorem~3.42]{DemonetCore}.
\end{citedresult}

Lemmas~\ref{lem:enlarged-reduced-word}--\ref{lem:window-in-reduced-word}
construct the category and check the action on its quiver.
Lemmas~\ref{lem:projective-radical-rigidity}--\ref{lem:equivariant-standard-object}
treat the projective summands and the equivariant objects.
We then return to the exchange matrix.

We first append one complete level on the right. No original
position is then the last occurrence of its letter, so even the
boundary positions survive in the stable quiver. The auxiliary
letters inserted between orbit blocks ensure reducedness. Each
occurs only once and has no finite braid relation with any other
letter. Thus braid moves cannot carry an original letter from one
orbit block to another.

\begin{lemma}[A reduced word containing the orbit blocks]
\label{lem:enlarged-reduced-word}
For a finite interval \(W\) of complete levels of the simply laced
seed for \(D_4\) or \(E_6\), the letters are arranged in orbit blocks.
The word \(w\) is obtained by adjoining one complete level and
inserting a distinct new letter fixed by \(\Gamma\) between each
pair of successive blocks. The enlarged diagram has two edges
from each new vertex to every other vertex, with symmetric Cartan
entries \(-2\). This word is reduced, and every position of \(W\)
is followed by another occurrence of its letter.
\end{lemma}

A total ordering of the vertex orbits orients every enlarged edge
from the earlier orbit to the later one, with both parallel arrows
in the same direction. This orientation is acyclic and
\(\Gamma\)-invariant.

\begin{lemma}[Equivariance of the preprojective extension pairing]
\label{lem:equivariant-extension-pairing}
For the enlarged quiver and word of
Lemma~\ref{lem:enlarged-reduced-word}, the diagram action preserves
the extension pairing on \(\operatorname{Sub}(B_w)\).
\end{lemma}

The absence of arrows within a diagram orbit must hold in the
full endomorphism quiver. Checking the stable quiver alone would
leave out the projective summands, even though the stable quiver
suffices to identify the mutation window.

\begin{lemma}[Absence of arrows within a diagram orbit]
\label{lem:window-no-orbit-arrows}
For the enlarged quiver and word of
Lemma~\ref{lem:enlarged-reduced-word}, the endomorphism quiver of
\(T_w\) has no arrows within a \(\Gamma\)-orbit.
\end{lemma}

\begin{lemma}[A finite window in a reduced-word quiver]
\label{lem:window-in-reduced-word}
For any finite interval \(W\) of complete levels of the simply laced
seed for \(D_4\) or \(E_6\), there is an acyclic \(\Gamma\)-invariant
enlarged quiver and a reduced word \(w\) in its Coxeter group with
the following properties.
\begin{enumerate}
\item The action on \(\operatorname{Sub}(B_w)\) preserves \(T_w\) up to
isomorphism and preserves the extension pairing.
\item Every vertex of \(W\), including its boundary, indexes a
nonprojective summand of \(T_w\). The corresponding principal
submatrix of the stable endomorphism quiver is the negative of the
simply laced matrix \eqref{eq:ordinary-matrix} restricted to \(W\).
\item The endomorphism quiver of \(T_w\) has no arrows within a
\(\Gamma\)-orbit.
\end{enumerate}
\end{lemma}

\subsubsection{Projective summands and orbit mutation}

Here we construct the right rigid quasi-approximations required by
Proposition~\ref{prop:cited-orbit-mutation}. We then identify the
cluster-tilting subcategory of equivariant objects.

\begin{lemma}[Rigidity of the diagram orbit of $\operatorname{rad}P$]
\label{lem:projective-radical-rigidity}
For an indecomposable projective-injective \(P\) in the category of
Lemma~\ref{lem:window-in-reduced-word}, its radical \(L\) satisfies
\[
 \operatorname{Ext}^1_{\widetilde\Pi}(L,{}^g L)=0
 \qquad(g\in\Gamma).
\]
The largest semisimple quotient of \(L\) has no constituent in the
orbit of \(\operatorname{top}P\).
\end{lemma}

\begin{lemma}[Radicals of the projective-injective summands]
\label{lem:orbit-radical-approximation}
For an indecomposable projective-injective summand \(P\) in the
category of Lemma~\ref{lem:window-in-reduced-word}, the inclusion
\(L=\operatorname{rad}P\hookrightarrow P\) is a right rigid
quasi-approximation.
\end{lemma}

An equivariant object consists of an object \(V\) and isomorphisms
\(\eta_g:{}^gV\to V\) satisfying
\(\eta_{gh}=\eta_g\circ{}^g\eta_h\) for \(g,h\in\Gamma\).
The forgetful functor \(F\) discards these isomorphisms.
In the other direction the induction functor sends \(V\) to
\(\operatorname{Ind}(V)=\bigoplus_{g\in\Gamma}{}^gV\), with the
equivariant structure given by permuting the summands. We write
\(\operatorname{Ext}^1_\Gamma\) for extensions in the equivariant
category.

\begin{lemma}[The equivariant cluster-tilting subcategory]
\label{lem:equivariant-standard-object}
For the \(\Gamma\)-stable cluster-tilting object \(T_w\), the
equivariant objects whose underlying objects lie in
\(\operatorname{add}T_w\) form the additive category generated by
the summands of \(\operatorname{Ind}(T_w)\). This subcategory is
maximal among rigid subcategories stable under tensoring with
representations of \(\Gamma\).
\end{lemma}

\subsubsection{Restriction to the finite interval}

Here we pass from commuting mutations to the exchange
relations of the folded seed. We then show that restricting the
calculation to a sufficiently large interval preserves those relations.

\begin{lemma}[Orbit sums of exchange columns]
\label{lem:orbit-row-sums}
Let \(b\) be a \(\Gamma\)-invariant exchange matrix. For each row
orbit \(O\) and mutable column orbit \(V\), put
\[
 B_{O,V}=\sum_{i\in O} b_{ia}\qquad(a\in V).
\]
Invariance makes this independent of the representative \(a\).
Fix a mutable orbit \(U\) with no arrows between its vertices.
Assume that for every \(a\in U\) and row orbit \(O\), the entries
\(b_{ia}\) for \(i\in O\) are either all nonnegative or all
nonpositive. Then the commuting mutations in \(U\) induce
matrix mutation of \(B\) at \(U\).
Identification of variables in each orbit identifies the two
exchange monomials separately with the folded exchange monomials.
These assertions apply to frozen as well as mutable row orbits.
\end{lemma}

\begin{lemma}[Restriction to a finite mutation window]
\label{lem:finite-window-mutation-restriction}
Let \(K\) be the set of vertices mutated in a finite sequence.
The full subquiver on any set of vertices containing \(K\) and
all its initial neighbors gives the same retained matrix entries
and exchange monomials as the original quiver at every step.
Boundary vertices outside \(K\) may remain frozen.
\end{lemma}

For a finite interval \(W\), write \(\OrdCl_{G,W}\) for the folded
cluster algebra with both boundary levels retained as polynomial
frozen variables. In the Laurent ring of the initial simply laced
seed, let \(r_W\) send each variable to the folded variable of its
diagram orbit. We restrict this map to the subalgebra
\(\mathcal A_{\mathrm{orb},W}\) generated by the polynomial
boundary variables and the coordinates of seeds reached by
mutating complete orbits of interior vertices. The Laurent
phenomenon ensures that \(r_W\) is defined on all these generators.

To lift a finite sequence of folded mutations, we need the
categorical construction only on an interval containing the
mutated orbits and their initial neighbors.
Lemma~\ref{lem:window-in-reduced-word} realizes this interval
inside a reduced-word quiver and verifies the conditions on the
diagram action. Lemmas~\ref{lem:orbit-radical-approximation}
and~\ref{lem:equivariant-standard-object} supply the required
approximations and the equivariant cluster-tilting subcategory.
Proposition~\ref{prop:cited-orbit-mutation} therefore applies
throughout the sequence. Lemmas~\ref{lem:orbit-row-sums}
and~\ref{lem:finite-window-mutation-restriction} allow us to
return to the original interval without losing the boundary
factors in the exchanges.

\begin{lemma}[Stable unfolding of the infinite seeds]
\label{lem:ordinary-global-unfolding}
The diagram foldings $D_4\to G_2$ and $E_6\to F_4$ give stable
unfoldings of the bi-infinite exchange matrices
\eqref{eq:ordinary-matrix}. More precisely, each mutation lifts to
commuting mutations at all vertices in one diagram orbit. After each
such group of mutations, no arrow joins two vertices of a single
orbit. In every mutable column, the entries in each row orbit are
either all nonnegative or all nonpositive. Summing the matrix entries over a row
orbit for one representative column gives the mutated folded matrix.
These assertions include the frozen rows at both ends of a sufficiently
large finite window. Identifying the initial variables in each orbit
sends the lifted variables to the corresponding folded cluster
variables, with polynomial frozen coefficients throughout.
\end{lemma}

For these window algebras,
\[
 r_W\bigl(\mathcal A_{\mathrm{orb},W}\bigr)=\OrdCl_{G,W}.
\]
Enlarging the window preserves the exchange columns of the
original sequence. Thus the restrictions agree on overlaps and
define a map \(r\) on the union. We obtain
\[
 \mathcal A_{\mathrm{orb}}
    :=\bigcup_W\mathcal A_{\mathrm{orb},W},\qquad
 r\bigl(\mathcal A_{\mathrm{orb}}\bigr)
    =\bigcup_W\OrdCl_{G,W}=\OrdCl_G,
\]
with polynomial frozen coefficients throughout.

Appendix~\ref{apx:b-unfolding} gives the proofs of the unfolding
lemma and the two image equalities.

\subsection{The component of degree \texorpdfstring{$\omega_2$}{omega 2} and the conductor in type \texorpdfstring{$G_2$}{G2}}
\label{subsec:g2-conductor}

In this subsection we determine which parameter multiples of the
zero-weight coefficient \(X_0\) belong to the principal cluster
algebra in type \(G_2\). We use the specialization
proved in Appendix~\ref{apx:b-specialization} to settle this
question and then compute the quotient module, the conductor and
the normalization.

The finite obstruction of
Theorem~\ref{thm:ordinary-exceptional-anchor-proper} applies to both
exceptional types. For the bi-infinite seed we need a symmetry that
persists under every sequence of complete orbit mutations.

In \(D_4\) the folding group is cyclic of order three. The full
diagram group \(\mathfrak S_3\) has the same vertex orbits and
preserves the initial seed, since the three outer reflections
commute. Every complete orbit mutation commutes with this action.
In particular, the transposition exchanging two leaves fixes the
variable at the remaining leaf at every level. In \(E_6\) the only
nontrivial diagram automorphism exchanges the two vertices above
the node of the \(26\)-dimensional \(F_4\) representation
\(V(\omega_4)\). Neither vertex has a nontrivial stabilizer.

As before, \(U\) is the sum of the six nonzero weight lines in
\(F_{\omega_2}\). By Proposition~\ref{prop:ordinary-g2-defect},
it remains to compare the two ideals
\[
 \mathfrak a=\{p\in S:pX_0\in\OrdCl_{G_2}\},\qquad \mathfrak j=(\theta_{2,k}:k\in\Z)S.
\]
The inclusion \(\mathfrak j\subseteq \mathfrak a\) is already
established. For the reverse inclusion, we specialize all short-root
parameters to zero and keep the long-root parameters independent.
At the initial group coordinate the coefficient space then has
the direct-sum decomposition
\[
 (S/\mathfrak j)\otimes F_{\omega_2}
       =\bigl((S/\mathfrak j)\otimes U\bigr)\oplus(S/\mathfrak j)X_0.
\]
The specialization is the composite
\[
 \OrdCl_{G_2}\ \lhook\joinrel\longrightarrow\ \InvRing_{G_2}
          \longrightarrow \InvRing_{G_2}/\mathfrak j\InvRing_{G_2} .
\]
Its kernel on \(\OrdCl_{G_2}\) is
\(\OrdCl_{G_2}\cap \mathfrak j\InvRing_{G_2}\). We can therefore
specialize each cluster variable directly in \(S\otimes \C[N_-\backslash G_2]\).
If the image in degree \(\omega_2\) has no \(X_0\) component,
then every \(p\in\mathfrak a\) vanishes modulo \(\mathfrak j\).
To see how the transposition rules out such a component, we first
determine which weights it fixes in the ambient representation.

\begin{lemma}[Restriction of an outer minuscule weight]
\label{lem:d4-minuscule-weight-restriction}
For a leaf \(i\) of \(D_4\), every weight of the fundamental module
\(V(\widetilde\omega_i)\) fixed by the transposition \(\tau_i\)
of the other two leaves restricts to a nonzero weight on the
\(G_2\) torus.
\end{lemma}

The ambient simply laced decorated ring and its independent
section parameters are
\[
 \InvRing_{D_4}=R_{D_4}\otimes\widetilde S,
 \qquad R_{D_4}={}^{N_-}\C[\operatorname{Spin}_8],
\]
where \(\widetilde S=\C[\widetilde\theta_{a,k}:a=1,2,3,4,\ k\in\Z]\).

\begin{lemma}[The stabilizer of a variable of degree $\omega_2$ in type $G_2$]
\label{lem:exc-stabilizer}
We assume that \(x\) is a cluster variable of degree \(\omega_2\) in the
folded \(G_2\) seed. In a lift of its labeled seed to \(D_4\) by
orbit mutations, each variable \(Y\) lying above \(x\) is at a leaf
\(i\), has dominant degree
\(\widetilde\omega_i\), and is fixed by the transposition
\(\tau_i\) of the other two leaves. Its left-torus weight is
also fixed by \(\tau_i\).
\end{lemma}

At the initial site, inversion changes a left-torus weight in
the \(g_0\) coordinates to its negative as a right-torus weight in
the \(H_0=g_0^{-1}\) coordinates. Being fixed by \(\tau_i\) is
unchanged by this sign.

Setting the three outer parameters to zero at every index
leaves only the central \(D_4\) parameters, which restrict to
the long-root parameters of \(G_2\). Their torus weights are
fixed by every permutation of the leaves. When we expand \(Y\)
in these independent parameters, every nonzero coefficient
therefore has a right weight fixed by \(\tau_i\). Each such
weight restricts to a nonzero \(G_2\) weight.

\begin{lemma}[Specialization in degree $\omega_2$ in type $G_2$]
\label{lem:g2-specialized-fundamental-variables}
If \(x\) is a cluster variable of dominant degree \(\omega_2\) in
the valued principal seed, its image in
\[
   (\InvRing_{G_2}/\mathfrak j\InvRing_{G_2})_{\omega_2}
     =((S/\mathfrak j)\otimes U)\oplus(S/\mathfrak j)X_0
\]
belongs to \((S/\mathfrak j)\otimes U\), where \(X_0\) is any nonzero vector
of the zero-weight coefficient line at \(H_0\).
\end{lemma}

\Needspace{15\baselineskip}
\begin{theorem}[The principal cluster algebra in type $G_2$]
\label{thm:ordinary-global-g2}
Let \(X_0\) span the zero-weight line in \(F_{\omega_2}\) and
let \(U\) be the sum of the six nonzero weight lines. For every
polynomial \(p\in S=\C[\theta_{1,k},\theta_{2,k}:k\in\Z]\),
\[
 pX_0\in\OrdCl_{G_2}
 \quad\Longleftrightarrow\quad
 p\in\mathfrak j,\qquad \mathfrak j=(\theta_{2,k}:k\in\Z)S .
\]
Thus \(\mathfrak a=\mathfrak j\) in
Proposition~\ref{prop:ordinary-g2-defect}, and
\[
 (\OrdCl_{G_2})_{\omega_2}=(S\otimes U)\oplus\mathfrak j X_0 .
\]
The homogeneous components in dominant degrees other than
\(\omega_2\) agree with those of \(\InvRing_{G_2}\). Moreover,
\[
       X_0\notin\OrdCl_{G_2},\qquad
       \OrdCl_{G_2}\subsetneq\U_{G_2}=\InvRing_{G_2}.
\]
\end{theorem}

\begin{proof}
Proposition~\ref{prop:ordinary-g2-defect} reduces the proof to
\(\mathfrak a\subseteq \mathfrak j\). By
Lemma~\ref{lem:g2-specialized-fundamental-variables}, each
cluster variable of degree \(\omega_2\) maps into
\((S/\mathfrak j)\otimes U\).

All cluster generators have nonnegative dominant degree,
and a fundamental weight is not a sum of two nonzero dominant
weights. Since the degree-zero algebra is $S$, the degree-$\omega_2$
cluster variables span $(\OrdCl_{G_2})_{\omega_2}$ over $S$.
For $p\in \mathfrak a$, the image of $pX_0$ therefore belongs to
$(S/\mathfrak j)\otimes U$. By construction it also lies in
$(S/\mathfrak j)X_0$. These two summands intersect trivially,
so $p\bmod \mathfrak j=0$. This proves $\mathfrak a\subseteq \mathfrak j$.
Proposition~\ref{prop:ordinary-g2-defect} gives $\mathfrak j\subseteq \mathfrak a$
and the equality in all other dominant degrees. Since
$S/\mathfrak j=\C[\theta_{1,k}:k\in\Z]$ is nonzero, $1\notin \mathfrak j$ and
$X_0\notin\OrdCl_{G_2}$. The upper cluster algebra equals $\InvRing_{G_2}$
by Theorem~\ref{thm:ordinary-folded-upper}.
\end{proof}

The restriction to complete orbit mutations is essential here.
We also write \(r\) for restriction of regular functions from
the ambient decorated ring. If we allow all ambient mutation paths,
the image of the ambient principal cluster algebra is \(\InvRing_G\), by
Theorem~\ref{thm:dec-ordinary-ADE} and
Lemma~\ref{lem:ordinary-first-orbit-descent}. In triality,
Theorem~\ref{thm:ordinary-global-g2} therefore gives
\[
 r\bigl(\OrdCl_{D_4}\bigr)=\InvRing_{G_2}
       \supsetneq\OrdCl_{G_2}
       =r\bigl(\mathcal A_{\mathrm{orb}}\bigr).
\]
For a complete orbit mutation the transposition merely permutes
the commuting factors. This is what preserves the symmetry used
in the stabilizer argument.

We next describe the effect of the missing coefficient \(X_0\)
on the map of spectra. A finite extension of domains
$A\subseteq B$ is \emph{subintegral} if the
induced map on spectra is bijective and the residue fields agree.
The seminormalization here is the largest intermediate ring in
the normalization that is subintegral over the original ring.

\begin{lemma}[Fibers after adjoining an element whose square and cube lie in the base]
\label{lem:exc-square-cube}
For a domain \(A\) and an element \(x\in\operatorname{Frac}(A)\)
satisfying \(x^2,x^3\in A\), the extension \(A\subseteq B=A[x]\)
is finite and subintegral.
\end{lemma}

\begin{proof}
Since \(x^2\in A\), the elements \(1,x\) span \(B\) over \(A\).
For a prime \(\mathfrak p\) of \(A\), the residue field is
\(K=\kappa(\mathfrak p)\), and \(a,b\) are the images of
\(x^2,x^3\) in \(K\).
Lying over for the integral extension gives a nonzero fiber algebra
\(B\otimes_A K\). It is a quotient of
\[
 K[T]/(T^2-a,T^3-b),\qquad b^2=a^3.
\]
If \(a\ne0\), then \(aT=b\) and the fiber is \(K\). If \(a=0\),
then \(b=0\), and any nonzero quotient of \(K[T]/(T^2)\) has one
prime with residue field \(K\). The primes of the fiber correspond
to the primes of \(B\) above \(\mathfrak p\), with their residue
fields. This proves the assertion for each \(\mathfrak p\).
\end{proof}

\begin{corollary}[The quotient, conductor, and normalization in type $G_2$]
\label{cor:ordinary-g2-exact-consequences}
Let \((\OrdCl_{G_2})_+\) be the sum of the components of nonzero
dominant degree, and let \(\mathfrak c\) be the conductor of
\(\OrdCl_{G_2}\) in \(\InvRing_{G_2}\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item The quotient is a cyclic \(S\)-module concentrated in degree
\(\omega_2\). Writing \(\overline{X_0}\) for the class of \(X_0\), we have
\[
 \InvRing_{G_2}/\OrdCl_{G_2}\simeq(S/\mathfrak j)\overline{X_0},
 \qquad
 \mathfrak c=(\OrdCl_{G_2})_+\oplus\mathfrak j .
\]
\item The support of this module in \(\Spec\OrdCl_{G_2}\) is
\(V(\mathfrak c)\). The coordinate rings of \(V(\mathfrak c)\)
and its scheme-theoretic inverse image in \(\Spec\InvRing_{G_2}\)
are respectively
\[
 \OrdCl_{G_2}/\mathfrak c\simeq S/\mathfrak j,\qquad
 \InvRing_{G_2}/\mathfrak c\simeq(S/\mathfrak j)[\varepsilon]/(\varepsilon^2),
\]
where \(\varepsilon\) is the image of \(X_0\).
The reduced inverse image is the product of the vertex of
\(\Spec \C[N_-\backslash G_2]\) with \(\Spec(S/\mathfrak j)\). At the vertex
all coefficients of positive dominant degree vanish.
\item The extension \(\OrdCl_{G_2}\subsetneq\InvRing_{G_2}\) is subintegral.
Both the normalization and seminormalization of \(\OrdCl_{G_2}\) are
equal to \(\InvRing_{G_2}\).
The component \((\OrdCl_{G_2})_{\omega_2}\) is not a finitely generated
\(S\)-module, and \(\OrdCl_{G_2}\) is not a finitely generated \(S\)-algebra.
\end{enumerate}
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:ordinary-global-g2}, the map
\(p\mapsto pX_0+\OrdCl_{G_2}\) from \(S\) onto
\(\InvRing_{G_2}/\OrdCl_{G_2}\) has kernel \(\mathfrak j\).
Every homogeneous element of \(\OrdCl_{G_2}\) of positive dominant
degree annihilates this quotient, since its product with \(X_0\)
has degree other than \(\omega_2\). In degree zero the annihilator
is \(\mathfrak j\). Hence the conductor, which is the full
annihilator of the quotient, is
\((\OrdCl_{G_2})_+\oplus \mathfrak j\).

Modulo the conductor, \(\InvRing_{G_2}\) has just two surviving
summands, \(S/\mathfrak j\) in degree zero and a free
\(S/\mathfrak j\)-module generated by the class of \(X_0\) in
degree \(\omega_2\). This class has square zero by
Proposition~\ref{prop:ordinary-g2-seminormalization}, giving the
stated quotient rings. Cyclicity of \(\InvRing_{G_2}/\OrdCl_{G_2}\)
identifies its support with the zero locus of its annihilator.
Passing to the reduced inverse image kills \(\varepsilon\), so all
coefficients of positive dominant degree vanish there and only the
long-root parameters remain free.

Propositions~\ref{prop:ordinary-g2-remaining} and
\ref{prop:ordinary-g2-seminormalization} give
\(\InvRing_{G_2}=\OrdCl_{G_2}[X_0]\) and \(X_0^2,X_0^3\in\OrdCl_{G_2}\).
Lemma~\ref{lem:exc-square-cube} proves subintegrality, and
Theorem~\ref{thm:ordinary-finite-normalization} identifies \(\InvRing_{G_2}\)
with the normalization. Therefore the entire normalization is
subintegral over \(\OrdCl_{G_2}\).

Projection of \((\OrdCl_{G_2})_{\omega_2}=(S\otimes U)\oplus \mathfrak j X_0\)
onto the second summand has image isomorphic to \(\mathfrak j\). Any finite
family of elements in \(\mathfrak j\) uses only finitely many short-root
parameters. Setting those parameters to zero annihilates the
family while a short-root parameter at a different index keeps a
nonzero image. The ideal \(\mathfrak j\) is therefore not finitely generated.
This proves the assertion for \((\OrdCl_{G_2})_{\omega_2}\), and
Corollary~\ref{cor:ordinary-relative-finiteness} rules out finite
generation of \(\OrdCl_{G_2}\) as an \(S\)-algebra.
\end{proof}

For finite Mukai blow-ups on the open locus of
\cite[Theorems~11.6 and~11.7]{FeiHuaCox}, the Cox ring is also
the normalization of the cluster algebra. The quotient there
is finite-dimensional over $\C$.
In type $G_2$ the quotient $\InvRing_{G_2}/\OrdCl_{G_2}$ is free
of rank one over $S/\mathfrak j=\C[\theta_{1,k}:k\in\Z]$,
so it is infinite-dimensional over $\C$.

Setting a single short-root parameter equal to zero already
distinguishes the principal cluster algebra from the decorated ring.
For a short-root parameter \(t\), the function \(tX_0\) belongs to
both rings. In the decorated ring it vanishes modulo \(t\).
In the principal cluster algebra its quotient by \(t\) would have
to be \(X_0\), precisely the missing coefficient.

\begin{corollary}[Nonreduced short-root parameter divisors in type $G_2$]
\label{cor:ordinary-g2-reduced-divisor}
For \(t=\theta_{2,k}\) at any \(k\in\Z\), the class of \(tX_0\)
in \(\OrdCl_{G_2}/t\OrdCl_{G_2}\) is nonzero and square-zero.
In particular, the parameter divisor \(t=0\) in the principal
cluster algebra is nonreduced.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:g2-short-parameter-multiples} gives \(tX_0\in\OrdCl_{G_2}\),
and Proposition~\ref{prop:ordinary-g2-seminormalization} gives
\((tX_0)^2=t^2X_0^2\in t\OrdCl_{G_2}\). Cancellation of the nonzero
parameter \(t\) in the domain \(\InvRing_{G_2}\) gives
\[
 tX_0\in t\OrdCl_{G_2}\quad\Longleftrightarrow\quad X_0\in\OrdCl_{G_2} .
\]
By Theorem~\ref{thm:ordinary-global-g2} the right side fails.
Hence the class of \(tX_0\) is nonzero as well as square-zero.

More generally, this argument gives the test
\[
 \OrdCl_{G_2}=\InvRing_{G_2}
 \quad\Longleftrightarrow\quad
 (t)\text{ is radical in }\OrdCl_{G_2}
 \quad\Longleftrightarrow\quad
 \OrdCl_{G_2}/t\OrdCl_{G_2}\text{ is reduced}.
\]
Indeed, if \((t)\) were radical, the square-zero
class would vanish, forcing \(X_0\in\OrdCl_{G_2}\). By
Proposition~\ref{prop:ordinary-g2-remaining} this would give
equality with the decorated ring. Conversely, the quotient of
\(\C[N_-\backslash G_2]\otimes S\) by the independent parameter \(t\)
is a polynomial ring over a domain, hence reduced.
\end{proof}

Thus a single short-root parameter divisor detects the failure
of principal cluster generation in type \(G_2\). In type \(F_4\)
the generation problem remains open.

\subsection{A criterion for cluster generation in type \texorpdfstring{$F_4$}{F4}}
\label{sec:ordinary-F4-question}

Here we specialize the finite-generation criterion of
Subsection~\ref{subsec:ordinary-fundamental-finiteness} to the
bi-infinite principal seed of type \(F_4\). We then identify what
remains to be proved in the smallest fundamental representation.

\begin{proposition}[Three fundamental degrees in type $F_4$]
\label{prop:exc-f4-remaining}
For the untwisted universal \(q\)-Wronskian of type \(F_4\), \(\InvRing_{F_4}\) is the finite normalization of
\(\OrdCl_{F_4}\), and
\[
 \begin{aligned}
 \OrdCl_{F_4}=\InvRing_{F_4}
 &\quad\Longleftrightarrow\quad
 F_{\omega_i}\subseteq\OrdCl_{F_4}\quad(i=2,3,4)\\
 &\quad\Longleftrightarrow\quad
 \OrdCl_{F_4}\text{ is a finitely generated }S\text{-algebra}.
 \end{aligned}
\]
The middle condition requires all three inclusions. For each
\(i=2,3,4\) separately, the inclusion \(F_{\omega_i}\subseteq\OrdCl_{F_4}\)
is equivalent to finite generation of \((\OrdCl_{F_4})_{\omega_i}\)
over the section-parameter ring \(S\).
\end{proposition}

The three tests concern spaces of dimensions \(1274,273,26\),
respectively. The last test illustrates the role of zero weights.
In \(F_{\omega_4}\) the \(24\) nonzero weight lines are extremal.
By Corollary~\ref{cor:ordinary-F4-mixed}, the cluster algebra
contains every product of two elements of the two-dimensional space
\(F_{\omega_4}[0]\) and the entire mixed Cartan component
\(F_{\omega_1+\omega_4}\). The question in degree \(\omega_4\)
is whether the elements of \(F_{\omega_4}[0]\) themselves can be
obtained by allowing mutations in larger intervals. The finite
obstruction alone gives no answer, and the stabilizer argument
that settled \(G_2\) is unavailable here.

\section{Prescribed invertible Cartan factors}

\label{sec:sources}

In this section we normalize prescribed Cartan factors in the
universal \(q\)-Wronskian equations while keeping \(W_0\) fixed.
We then determine the coordinate and cluster algebras of the
family and apply the normalization to central connection matrices.

The cluster descriptions above use the same pinned lift \(\dot c\)
of \(c=s_{i_1}\cdots s_{i_\ell}\) at every step. In
Proposition~\ref{prop:central-connection}, the sectorial asymptotics
give a lift \(s_{\mathrm{as}}(u)=\dot c\,h_c(u)\) that can vary
with the spectral parameter. Along the orbit \(u_j=\eta^j u_0\)
we therefore have a prescribed factor \(h_c(u_j)\) on the right
at each step. We treat these factors as independent torus elements
before specializing them to the given functions of \(u_0\).

\subsection{Normalization by torus multiplication}

In this subsection we solve the normalization equation in both
directions from index zero. Each step involves only torus
operations, so the solution depends regularly on the Cartan
factors. We then move the normalizing element through the ordered
Steinberg section to recover \eqref{eq:frame-recurrence} for the
normalized sequence.

The \emph{parameter scheme for the Cartan factors} is
\[
 \mathscr T=\prod_{k\in\Z}H,
 \qquad B=\C[X^*(H)^{(\Z)}].
\]
Here \(B\) is the coordinate ring of \(\mathscr T\), and
\(X^*(H)^{(\Z)}\) is the group of finitely supported sequences of
characters of \(H\). Thus each element of \(B\) is a Laurent
polynomial involving only finitely many indices. The universal
Cartan element at index \(k\) is denoted by \(\rho_k\in H(B)\).
We index these factors by the same integer \(k=-j-1\) as the
parameter \(\theta_{i,k}=\vartheta_{i,j}\) in the inverse
coordinates. Thus the factor on the step from \(j\) to \(j+1\)
is \(\rho_{-j-1}\). The Cartan twist \(Z\) remains constant, and
the equation becomes
\begin{equation}\label{eq:src-highest-connection}
 W_{j+1}^{-1}Z\sigma(W_j)
 =\left(\prod_{i\in J}^{\longrightarrow}z_i(\vartheta_{i,j})\right)
       \rho_{-j-1}.
\end{equation}
In the inverse coordinates \(g_k=W_{-k}^{-1}R_{-k}\), it has the form
\begin{equation}\label{eq:src-recurrence}
 g_k\sigma(g_{k+1})^{-1}
 =\left(\prod_{i\in J}^{\longrightarrow}z_i(\theta_{i,k})\right)
       \rho_k.
\end{equation}
The horizontal \(G\)-action fixes every \(\rho_k\). The normalization
applies to the untwisted construction in every finite simple type
and to the prescribed automorphism-twisted constructions on simply
laced groups. In each case \(G,J,\sigma\) remain fixed.

We seek a rescaling \(\widetilde g_k=\gamma_k g_k\) with
\(\gamma_0=1\). Moving \(\gamma_k\) past the ordered factors
in \eqref{eq:src-recurrence} leaves \(c^{-1}(\gamma_k)\) on their
right. To remove the extra torus factor, the rescaling at the next
site must therefore cancel \(c^{-1}(\gamma_k)\rho_k\).

\begin{lemma}\label{lem:src-torus-normalization}
There is a unique sequence \(\gamma_k\in H(B)\) satisfying
\begin{equation}\label{eq:src-gauge}
 \gamma_0=1,
 \qquad \sigma(\gamma_{k+1})=c^{-1}(\gamma_k)\rho_k
 \quad(k\in\Z).
\end{equation}
For every \(\lambda\in X^*(H)\), the value
\(\lambda(\gamma_k)\) is a Laurent monomial in characters of
\(\rho_j\) with \(0\leq j<k\) when \(k>0\), and with
\(k\leq j<0\) when \(k<0\).
\end{lemma}

\begin{proof}
The forward equation in \eqref{eq:src-gauge} and the backward equation
\[
 \gamma_k=c\bigl(\sigma(\gamma_{k+1})\rho_k^{-1}\bigr)
\]
determine the sequence from \(\gamma_0=1\). Since \(c\)
and \(\sigma\) act by automorphisms of \(X^*(H)\), each step
expresses a character value as a product of character values and
their inverses. Iteration gives the asserted Laurent monomial for
\(\lambda(\gamma_k)\). Each such monomial is a unit of \(B\), so
every \(\gamma_k\) is a \(B\)-valued point of \(H\).
\end{proof}

For the ordered set \(J=(i_1,\ldots,i_\ell)\), the roots
\[
 \beta_a=s_{i_1}\cdots s_{i_{a-1}}\alpha_{i_a}
 \quad(1\leq a\leq\ell)
\]
record the effect of the preceding reflections on the character
of the \(a\)th root subgroup. This character determines the
rescaling of its section parameter.

\begin{lemma}\label{lem:src-section-normalization}
The substitutions
\begin{equation}\label{eq:src-highest-gauge}
 \widetilde g_k=\gamma_k g_k,
 \qquad \widetilde W_j=W_j\gamma_{-j}^{-1},
 \qquad
 \widetilde\theta_{i_a,k}=\beta_a(\gamma_k)\theta_{i_a,k}
\end{equation}
give a regular isomorphism over \(\mathscr T\) from the family
\eqref{eq:src-recurrence} to the constant family
\(\mathscr T\times\Wr_\sigma^{\mathrm{full}}\). The isomorphism
leaves the parameters \((\rho_k)\) unchanged and commutes with
the horizontal \(G\)-action.
\end{lemma}

\begin{proof}
The elementary identity
\(h z_i(u)=z_i(\alpha_i(h)u)s_i(h)\), applied successively to
the ordered factors, gives
\[
 \widetilde g_k\sigma(\widetilde g_{k+1})^{-1}
 =\left(\prod_{a=1}^{\ell}
 z_{i_a}\bigl(\beta_a(\gamma_k)\theta_{i_a,k}\bigr)\right)
 c^{-1}(\gamma_k)\rho_k\sigma(\gamma_{k+1})^{-1}.
\]
The product \(c^{-1}(\gamma_k)\rho_k\sigma(\gamma_{k+1})^{-1}\)
is \(1\) by \eqref{eq:src-gauge}. The inverse
substitution is
\[
 g_k=\gamma_k^{-1}\widetilde g_k,\qquad
 W_j=\widetilde W_j\gamma_{-j},\qquad
 \theta_{i_a,k}=\beta_a(\gamma_k)^{-1}\widetilde\theta_{i_a,k}.
\]
The characters involved are units of \(B\) by
Lemma~\ref{lem:src-torus-normalization}, so both substitutions are
regular. Under the horizontal action, \(g_k\) is multiplied on the
right and the Cartan parameters remain fixed. This action therefore
commutes with left multiplication by \(\gamma_k\).
\end{proof}

\subsection{Coordinate rings and cluster algebras of the family}

In this subsection we extend the torus normalization to the
coordinate and cluster algebras over the parameter scheme. We then
prove flatness and describe specialization to a prescribed sequence
of Cartan factors.

For the upper cluster algebra we must show that extension by \(B\)
commutes with an infinite intersection of Laurent rings.

\begin{lemma}\label{lem:src-Laurent-intersection}
For a family of \(\C\)-subalgebras \(\mathcal L_\nu\) of a field
\(K\), with intersection \(\mathcal U=\bigcap_\nu\mathcal L_\nu\),
the intersections inside \(B\otimes_\C K\) satisfy
\[
 \bigcap_\nu\bigl(B\otimes_\C\mathcal L_\nu\bigr)
       =B\otimes_\C\mathcal U.
\]
\end{lemma}

\begin{proof}
The characters \(e^\gamma\) of \(\mathscr T\) form a basis of \(B\)
over \(\C\). Each element of \(B\otimes_\C K\) therefore has a
unique finite expansion \(\sum_\gamma e^\gamma f_\gamma\) with
\(f_\gamma\in K\). Membership in \(B\otimes_\C\mathcal L_\nu\)
amounts to \(f_\gamma\in\mathcal L_\nu\) for every \(\gamma\).
Imposing this condition for all \(\nu\) gives precisely
\(f_\gamma\in\mathcal U\) for every \(\gamma\).
\end{proof}

Let \(\Sigma\) be either the principal seed or the full seed of
the normalized family. Over \(B\) we take the pullbacks of its
initial variables by \eqref{eq:src-highest-gauge} and use the same
exchange matrix. The Cartan characters are units in \(B\).
Any frozen boundary minors remain polynomial variables. Denote
the resulting cluster and upper cluster algebras by
\(\OrdCl_B(\Sigma)\) and \(\U_B(\Sigma)\).

\begin{theorem}[The family with prescribed Cartan factors]
\label{thm:src-family}
For either construction, the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The normalization \eqref{eq:src-highest-gauge} identifies
\eqref{eq:src-recurrence} with the constant family
\(\mathscr T\times\Wr_\sigma^{\mathrm{full}}\) over \(\mathscr T\).
It commutes with the horizontal \(G\)-action and fixes \(W_0\).
The full and decorated coordinate rings are respectively
\[
 B\otimes_\C\R_\sigma,
 \qquad B\otimes_\C\InvRing_\sigma.
\]
\item For either normalized seed \(\Sigma\), the same identification
gives
\[
 \OrdCl_B(\Sigma)=B\otimes_\C\OrdCl(\Sigma),\qquad
 \U_B(\Sigma)=B\otimes_\C\U(\Sigma).
\]
\item Both coordinate rings are flat over \(B\). Specialization at
any prescribed sequence in \(H(\C)^\Z\) gives the corresponding
normalized coordinate rings.
\end{enumerate}
\end{theorem}

\begin{proof}
Lemmas~\ref{lem:src-torus-normalization} and
\ref{lem:src-section-normalization} give the equivariant product
isomorphism. A regular function on that product has a unique finite
expansion in the character basis of \(B\), with coefficients in
\(\R_\sigma\). Since the horizontal action fixes these characters,
the function is invariant under \(N_-\) exactly when every
coefficient belongs to \(\InvRing_\sigma\). This proves both
coordinate-ring descriptions.

The product isomorphism identifies the initial variables over \(B\).
Induction on the length of a mutation sequence extends the identification
to every cluster variable, proving the assertion for the cluster
algebra. If a seed has Laurent ring \(\mathcal L_\nu\) over
\(\C\), the product isomorphism identifies its Laurent ring over
\(B\) with \(B\otimes_\C\mathcal L_\nu\). By
Lemma~\ref{lem:src-Laurent-intersection}, extension of scalars
commutes with the intersection of these rings. This proves the
assertion for the upper cluster algebra. Finally, tensoring a complex vector space with \(B\)
produces a free \(B\)-module. This proves flatness, and evaluation
of the characters of \(B\) at a prescribed sequence gives the
corresponding fiber.
\end{proof}

\subsection{Principal minors and changes of the initial index}

In this subsection we compute how normalization changes the
principal minors, the connection matrices $A_j$ and their Steinberg
parameters. Comparing the
normalizations of a sequence and its translate then gives the
criterion for periodicity.

\begin{corollary}\label{cor:src-principal-rescaling}
Let \(o_i\) be the size of the orbit of \(i\) under the automorphism
\(\sigma\) in the equation. The normalized principal minors satisfy
\begin{equation}\label{eq:src-principal}
 \widetilde Q_{i,k}=\omega_i(\gamma_k)^{-1}Q_{i,k},
 \qquad
 \frac{\widetilde Q_{i,k+o_i}}{\widetilde Q_{i,k}}
 =\frac{\omega_i(\gamma_k)}{\omega_i(\gamma_{k+o_i})}
       \frac{Q_{i,k+o_i}}{Q_{i,k}}.
\end{equation}
Here \(o_i=d_i\) in the automorphism-twisted construction, and
\(o_i=1\) in the untwisted construction, even when the symmetrizing
integer \(d_i\) is greater than one. For
\(A_j=W_{j+1}^{-1}Z\sigma(W_j)\) and
\(\widetilde A_j=\widetilde W_{j+1}^{-1}Z\sigma(\widetilde W_j)\),
the forward formulas are
\begin{align}
 \widetilde A_j
 &=\gamma_{-j-1}A_j\sigma(\gamma_{-j})^{-1},&
 \widetilde\vartheta_{i_a,j}
 &=\beta_a(\gamma_{-j-1})\vartheta_{i_a,j},
       \label{eq:src-highest-coefficients}\\
 \widetilde Q^+_{i,j}
 &=\omega_i(\gamma_{-j})^{-1}Q^+_{i,j}.
       \label{eq:src-highest-principal}
\end{align}
In the original coordinates, the exchange relations have
Laurent-monomial coefficients in the prescribed Cartan characters.
\end{corollary}

\begin{proof}
The equality \(\widetilde g_k^{-1}=g_k^{-1}\gamma_k^{-1}\)
multiplies the highest-weight column of weight \(\omega_i\) by
\(\omega_i(\gamma_k)^{-1}\). This gives the first formula in
\eqref{eq:src-principal}, and division at the indicated two indices
gives the second. Substitution of
\(\widetilde W_j=W_j\gamma_{-j}^{-1}\) gives the displayed
formula for \(\widetilde A_j\). The calculation in
Lemma~\ref{lem:src-section-normalization} identifies its section
parameters. The same highest-weight column calculation gives
\eqref{eq:src-highest-principal}. Each rescaling factor is a Laurent
monomial in the Cartan characters, so substitution in an exchange
has the asserted coefficient form.
\end{proof}

Translating the Cartan factors $\rho_k$ by one site gives two
ways to choose the normalizing sequence. Translating the original
sequence gives $\gamma_{k+1}$, with initial value $\gamma_1$.
Solving the normalization equation again for the factors
$\rho_{k+1}$ gives $\gamma'_k$ with $\gamma'_0=1$. Comparing
the two sequences also shows when the normalization inherits
a period of the Cartan factors.

\begin{proposition}\label{prop:src-translation-periodicity}
The sequence \(\gamma'_k\) normalized by \(\gamma'_0=1\) for
the factors \(\rho_{k+1}\) satisfies, with
\(D_k=\gamma'_k\gamma_{k+1}^{-1}\),
\[
 D_0=\gamma_1^{-1},
 \qquad \sigma(D_{k+1})=c^{-1}(D_k).
\]
If the prescribed Cartan factors satisfy \(\rho_{k+p}=\rho_k\)
for all \(k\), with \(p>0\), then the normalization with \(\gamma_0=1\)
satisfies \(\gamma_{k+p}=\gamma_k\) for all \(k\) if and only if
\(\gamma_p=1\).
\end{proposition}

\begin{proof}
The quotient of the equations for \(\gamma'_k\) and
\(\gamma_{k+1}\) cancels \(\rho_{k+1}\) and gives the displayed
recurrence for \(D_k\). Its initial value follows from
\(\gamma'_0=1\). If \(\rho_{k+p}=\rho_k\), the sequences
\(\gamma_{k+p}\) and \(\gamma_k\) satisfy the same two-sided
recurrence. The condition \(\gamma_p=\gamma_0=1\) makes their
initial values equal, so uniqueness in
Lemma~\ref{lem:src-torus-normalization} makes them equal for every
\(k\). The converse follows by evaluating periodicity at \(k=0\).
\end{proof}

\subsection{Specialization to a central connection matrix}

Here we apply the normalization to the central connection matrices
of Proposition~\ref{prop:central-connection}. We then use the
choice \(\gamma_0=1\) to express regular functions of the original
matrix \(C(u)\) in cluster coordinates.

We work over the field of meromorphic functions on a spectral
domain stable under multiplication by \(\eta\) and \(\eta^{-1}\).
The step from \(j\) to \(j+1\) has reversed index \(-j-1\).
Thus, with \(h_c(u)=\dot c^{-1}s_{\mathrm{as}}(u)\), we set
\[
 W_j=C(\eta^j u),\qquad \rho_{-j-1}=h_c(\eta^j u).
\]
By \eqref{eq:central-transport},
\[
 W_{j+1}^{-1}Z\sigma(W_j)\rho_{-j-1}^{-1}
 =\mathscr M(\eta^j u)h_c(\eta^j u)^{-1}\in U_c\dot c=\Sigma_c.
\]
Thus these assignments satisfy \eqref{eq:src-highest-connection}
and define an evaluation of the coordinate ring of the family.

\begin{corollary}\label{cor:src-central-connection}
Let \(C(u)\) be a central connection matrix as in
Proposition~\ref{prop:central-connection} or, more generally, a
meromorphic \(G\)-valued function satisfying
\eqref{eq:central-transport} on a domain stable under the shift
and its inverse. Suppose that the
group, the ordered list \(J\), the automorphism and the full seed
satisfy the hypotheses of Theorem~\ref{thm:framed} or
Theorem~\ref{thm:ordinary-framed}. Then the normalized universal
\(q\)-Wronskian has values
\[
 \widetilde W_j=C(\eta^j u)\gamma_{-j}^{-1},
 \qquad \widetilde W_0=C(u).
\]
For every \(f\in\C[G]\), the meromorphic function \(f(C(u))\) is
a polynomial in finitely many cluster variables of the full seed
and its mutations, evaluated on this sequence. The coefficients
are Laurent polynomials in the values of torus characters on the
factors \(h_c(\eta^j u)\). The principal minors at every index
satisfy \eqref{eq:src-highest-principal}.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:src-family} gives the normalized matrices after
the indicated evaluation. Since \(\gamma_0=1\), the normalized
matrix at \(j=0\) is \(C(u)\). Under the respective hypotheses of
Theorems~\ref{thm:framed} and~\ref{thm:ordinary-framed}, the
cluster variables obtained from the full seed generate the full
coordinate ring. We first express \(f(W_0)\) as a polynomial in
these regular functions and then evaluate it. This avoids division
by an initial minor that may vanish. The formula for the other
principal minors follows from
Corollary~\ref{cor:src-principal-rescaling}. These identities of
meromorphic functions hold wherever the finitely many factors
in the chosen expression are regular.
\end{proof}

\section{Explicit exchanges for the principal spectral seeds}\label{sec:explicit-exchanges}

In this section we compute the factors in the principal exchange
numerators, first for an untwisted simply laced group and then for
each prescribed diagram automorphism. We conclude with the two
exchanges and selected chamber minors for the $B_2$ spectral seed in
$SL_4$.

Throughout this section we use normalized coordinates, with the
extra Cartan factors of Section~\ref{sec:sources} removed.
Corollary~\ref{cor:src-principal-rescaling} gives the rescaling
in the original coordinates. We use the root system of orbit
sums and the ordered representatives of Table~\ref{tab:root-data}.
In particular,
for \(G_2\) the leaves of \(D_4\) have label \(1\) and the central
vertex has label \(2\), reversing the fixed-group numbering.
The tables give the factors \(M_L\) and \(M_R\) in the exchange
\[
 Q_{i,k}Q'_{i,k}=Q_{i,k-d_i}M_R+Q_{i,k+d_i}M_L.
\]
The column \(C_0\) lists the factors common to the two endpoint
products \(C_0M_L\) and \(C_0M_R\) of Section~\ref{sec:regularity}.
They cancel in the exchange. The product \(C_0M_R\) also gives
the right side of the spectral \(QQ\)-relation
\eqref{eq:geometric-spectral-qq}.

To compute the entries we compare two cuts of the word. Block
\(t\) consists of the letters \(\sigma^t(j)\) in the order
prescribed by \(J\). The two occurrences of $a=\sigma^k(i)$
bounding the interval of $Q_{i,k}$ lie in blocks $k-d_i$ and $k$.
For a neighbor \(b\) of \(a\) with orbit representative \(j\), the
indices \(t_L(b)\) and \(t_R(b)\) mark the blocks containing the
first occurrence of \(b\) after the left and right cuts, respectively.
The minor stays constant up to that occurrence, so the values at
the two cuts are $Q_{j,t_L(b)}$ and $Q_{j,t_R(b)}$. Equal indices
give a single factor in $C_0$. For distinct indices, the left
value contributes to $M_L$ and the right value to $M_R$. Only
the first occurrence after each cut matters, even if $b$ occurs
several times between the cuts. At a diagram endpoint we include
only the existing neighbors.

\subsection{Untwisted simply laced types}

Here we locate the neighbors of each simple root in an untwisted
simply laced Coxeter word. We then read off the spectral indices in
the exchange factors.

Between successive occurrences of \(i\), each neighbor \(j\)
occurs exactly once. It lies in block \(k\) if \(j\prec i\)
and in block \(k-1\) if \(i\prec j\). The next occurrence
is one block later in either case. Thus \(C_0=1\) and
\[
 M_L=\prod_{\substack{j\sim i\\ j\prec i}}Q_{j,k}
          \prod_{\substack{j\sim i\\ i\prec j}}Q_{j,k-1},
 \qquad
 M_R=\prod_{\substack{j\sim i\\ j\prec i}}Q_{j,k+1}
          \prod_{\substack{j\sim i\\ i\prec j}}Q_{j,k}.
\]

\subsection{Type \texorpdfstring{$B_n$}{Bn} from the involution of \texorpdfstring{$A_{2n-1}$}{A(2n-1)}}

In this subsection we compute the $B_n$ exchange factors using the
involution of $A_{2n-1}$. We first treat the orbits of length two
and then identify the extra common factor at the fixed middle root.

For \(i<n\) the orbit has length two, so the cuts are two blocks
apart. The preceding neighbor, when present, has labels \(k,k+2\)
at these cuts, and the following neighbor has labels \(k-2,k\).
For example, at \(i=n-1\) the fixed neighbor \(n\) occurs in both
blocks \(k-2\) and \(k-1\) between the two cuts. Its first occurrence
after the left cut lies in block \(k-2\), and its first occurrence
after the right cut lies in block \(k\). This gives \(Q_{n,k-2}\)
and \(Q_{n,k}\).

At the fixed middle root \(n\) the cuts are only one block apart.
One of its two neighbors occurs between them and has labels
\(k,k+2\). The other has label \(k+1\) at both cuts, giving
the common factor in the last row.
At \(i=1\), the convention \(Q_{0,k}=1\) for every \(k\)
gives the empty product at the left endpoint.
\[
\begin{array}{c|c|c|c}
i&M_L&M_R&C_0\\\hline
i<n&Q_{i-1,k}Q_{i+1,k-2}&Q_{i-1,k+2}Q_{i+1,k}&1\\
n&Q_{n-1,k}&Q_{n-1,k+2}&Q_{n-1,k+1}
\end{array}
\]

\subsection{Type \texorpdfstring{$C_n$}{Cn} from the involution of \texorpdfstring{$D_{n+1}$}{D(n+1)}}

In this subsection we compute the $C_n$ exchange factors using the
involution of $D_{n+1}$. We then identify the common factor at the
neighbor shared by the two leaves exchanged by the involution.

Along the fixed part of the diagram successive cuts are one
block apart. At \(n-1\) exactly one leaf occurs between the cuts.
It has labels \(k-1,k+1\), while the other leaf has label \(k\)
at both cuts. At either leaf the cuts are two blocks apart, and
the fixed neighbor \(n-1\) has labels \(k-1,k+1\). The convention
\(Q_{0,k}=1\) for every \(k\) makes an absent left neighbor
contribute the empty product. For \(n=2\),
the first row is empty and the convention omits the factor
indexed by \(n-2\).
\[
\begin{array}{c|c|c|c}
i&M_L&M_R&C_0\\\hline
i<n-1&Q_{i-1,k}Q_{i+1,k-1}&Q_{i-1,k+1}Q_{i+1,k}&1\\
n-1&Q_{n-2,k}Q_{n,k-1}&Q_{n-2,k+1}Q_{n,k+1}&Q_{n,k}\\
n&Q_{n-1,k-1}&Q_{n-1,k+1}&1
\end{array}
\]

\subsection{Type \texorpdfstring{$F_4$}{F4} from the involution of \texorpdfstring{$E_6$}{E6}}

Here we compute the $F_4$ exchange factors using the ordered $E_6$
representatives $1,2,3,4$. We then distinguish the two members of
the orbit $\{3,5\}$ to identify the common factor at root $4$.

The order \(1,2,3,4\) specifies the letters within a block.
The edges of the orbit diagram form the chain
\(1\!-\!3\!-\!4\!-\!2\). In the order of the rows, the orbits are
\(\{1,6\},\{2\},\{3,5\},\{4\}\).
At root \(4\), the fixed neighbor \(2\) has labels $k,k+1$,
while the member of $\{3,5\}$ occurring between the cuts has
labels $k,k+2$. The other member of $\{3,5\}$ has label $k+1$
at both cuts. These three contributions give the last row.
\[
\begin{array}{c|c|c|c}
i&M_L&M_R&C_0\\\hline
1&Q_{3,k-2}&Q_{3,k}&1\\
2&Q_{4,k-1}&Q_{4,k}&1\\
3&Q_{1,k}Q_{4,k-2}&Q_{1,k+2}Q_{4,k}&1\\
4&Q_{2,k}Q_{3,k}&Q_{2,k+1}Q_{3,k+2}&Q_{3,k+1}
\end{array}
\]

\subsection{Type \texorpdfstring{$G_2$}{G2} from triality of \texorpdfstring{$D_4$}{D4}}

In this subsection we compute the $G_2$ factors under triality of
$D_4$. We distinguish the leaf occurring between the central cuts
from the other two leaves, whose next occurrences give the two
common factors.

At a leaf the cuts are three blocks apart, so the central
minor has labels $k-3,k$. At the central vertex \(2\) the cuts
are one block apart. Exactly one leaf occurs between them, and
its minor has labels $k,k+3$. The next occurrences of the other two leaves are in
blocks $k+1$ and $k+2$. Their minors give the two distinct
factors of \(C_0\).
\[
\begin{array}{c|c|c|c}
i&M_L&M_R&C_0\\\hline
1&Q_{2,k-3}&Q_{2,k}&1\\
2&Q_{1,k}&Q_{1,k+3}&Q_{1,k+1}Q_{1,k+2}
\end{array}
\]

\subsection{Two exchanges for the \texorpdfstring{$B_2$}{B2} spectral seed in \texorpdfstring{$SL_4$}{SL4}}\label{sec:explicit-b2}

Here we complete the $B_2$ calculation begun after
Theorem~\ref{thm:upper-embedding}. We compute the neighboring
principal minors and both exchange quotients. We then determine
which rows of the inverse matrix enter the chamber minors when we
insert negative letters.

For \(SL_4\) with ordered orbit representatives \(J=(1,2)\),
the Steinberg matrix is
\[
 a_k=z_1(\theta_{1,k})z_2(\theta_{2,k})=
 \begin{pmatrix}
 \theta_{1,k}&-\theta_{2,k}&1&0\\
 1&0&0&0\\0&1&0&0\\0&0&0&1
 \end{pmatrix}.
\]
The involution is \(\sigma(X)=J_0X^{-\mathsf T}J_0^{-1}\), where
\(J_0\) has antidiagonal entries \(1,-1,1,-1\). At index \(k\)
we write \(X=g_k\), \(Y=X^{-1}\) and
\(m_{ab}=\det X_{\{a,b\},\{3,4\}}\) for \(a<b\).
The vectors \(e_a\) are the standard coordinate columns and
\(X_{a,*}\) is row \(a\) of \(X\). Complementary minors give
\(Q_{1,k}=Y_{11}\) and \(Q_{2,k}=m_{34}\).

\begin{lemma}[Neighboring principal minors]\label{ex:b2-neighbor-values}
The neighboring principal minors are
\[
\begin{aligned}
 Q_{1,k-2}&=-Y_{14},&
 Q_{1,k+2}&=\theta_{1,k}Y_{11}+Y_{12},\\
 Q_{2,k-2}&=m_{23},&
 Q_{2,k-1}&=m_{24},\\
 Q_{2,k+1}&=m_{14}-\theta_{1,k}m_{24}+\theta_{2,k}m_{34}.
\end{aligned}
\]
\end{lemma}

\begin{proof}
Iterating \eqref{eq:frame-recurrence} twice in each direction and
using $\sigma^2=1$ gives
\[
 g_{k-2}=a_{k-2}\sigma(a_{k-1})X,\qquad
 g_{k+2}=\sigma(a_{k+1})^{-1}a_k^{-1}X.
\]
The first column of $\sigma(a_{k+1})$ is $e_1$, so the first
column of $g_{k+2}^{-1}$ is
$Ya_ke_1=Y(\theta_{1,k}e_1+e_2)$. In the other direction,
$\sigma(a_{k-1})^{-1}a_{k-2}^{-1}$ has first column $-e_4$,
giving $Q_{1,k-2}=-Y_{14}$.

For the second principal minor, the lower rows of
$a_{k-2}\sigma(a_{k-1})$ are
$\theta_{2,k-1}e_2^{\mathsf T}-e_3^{\mathsf T}$ and
$e_2^{\mathsf T}$. The multiple of $e_2^{\mathsf T}$ in the first
of these rows drops out of the determinant, leaving $Q_{2,k-2}=m_{23}$.
The involution fixes the second fundamental principal minor.
Thus $Q_{2,k-1}$ is the lower-right \(2\times2\) minor of
$\sigma(a_{k-1})X$, whose lower rows are
$\theta_{1,k-1}X_{2,*}-X_{4,*}$ and $X_{2,*}$.
Likewise $Q_{2,k+1}$ is the lower-right \(2\times2\) minor of $a_k^{-1}X$.
The lower rows of $a_k^{-1}$ are
$(1,-\theta_{1,k},\theta_{2,k},0)$ and $(0,0,0,1)$,
which give the remaining formula.
\end{proof}

\Needspace{14\baselineskip}
In the two exchange quotients, the factors \(Y_{11}\) and \(m_{34}\) cancel.

\begin{proposition}[Regular first mutations]\label{ex:b2-first-mutations}
The first mutations are the regular functions
\[
 Q'_{1,k}=\theta_{1,k}m_{23}-m_{13},\qquad
 Q'_{2,k}=\theta_{2,k}Y_{11}-Y_{13}.
\]
They satisfy
\[
\begin{aligned}
 Q_{1,k}Q'_{1,k}
 &=Q_{1,k+2}Q_{2,k-2}+Q_{1,k-2}Q_{2,k},\\
 Q_{2,k}Q'_{2,k}
 &=Q_{2,k+1}Q_{1,k}+Q_{2,k-1}Q_{1,k+2}.
\end{aligned}
\]
\end{proposition}

\begin{proof}
The first row of \(Y=X^{-1}\) annihilates the last two columns
of \(X\). Contracting it with their exterior product gives
\[
 Y_{12}m_{23}-Y_{14}m_{34}=-Y_{11}m_{13},
 \qquad
 Y_{11}m_{14}+Y_{12}m_{24}=-Y_{13}m_{34}.
\]
Combining these identities with Lemma~\ref{ex:b2-neighbor-values} gives
\[
\begin{aligned}
 Q_{1,k+2}Q_{2,k-2}+Q_{1,k-2}Q_{2,k}
   &=Y_{11}(\theta_{1,k}m_{23}-m_{13}),\\
 Q_{2,k+1}Q_{1,k}+Q_{2,k-1}Q_{1,k+2}
   &=m_{34}(\theta_{2,k}Y_{11}-Y_{13}).
\end{aligned}
\]
Cancelling \(Y_{11}=Q_{1,k}\)
and \(m_{34}=Q_{2,k}\) in the function field gives the stated
formulas. Both quotients extend regularly across the
corresponding divisors since \(Y\) is the adjugate of \(X\).
\end{proof}

We now evaluate the chamber functions of the full seed. At the
cut after position \(p\), let \(Y(p)=F(p)^{-1}\), with \(F(p)\)
and \(K(p)\) as in \eqref{eq:fr-signed-functions}. At the beginning
of block \(k\) this gives \(\sigma^k(g_k)^{-1}\), which can differ
from the matrix \(Y=g_k^{-1}\) used above. For each root \(a\) put
\[
 D_a(p)=\Delta_{\omega_a,\omega_a}\bigl(K(p)^{-1}Y(p)\bigr).
\]
By \eqref{eq:fr-highest-signed}, \(X_p=D_{a_p}(p)\). Multiplication
by \(K(p)^{-1}\) permutes the rows of \(Y(p)\) and determines
their signs.

In the positive word $12\,32\,12\,32\cdots$, the interval starting at
a letter of orbit \(i\) in block $n$ carries $Q_{i,n+d_i}$.
With spectral origins $2,0$, both intervals starting in block
\(n\) have the same label $-2n-2$.

A reflection at the long node inserts the commuting letters
$-1,-3$, and a reflection at the short node inserts $-2$.
In the latter case the other outer-root interval contains both
positive occurrences bounding the insertion. Its two arrows are
the nesting case in Figure~\ref{fig:insertion}. The $B_2$ word
$1212$ therefore gives four blocks \(13\,|\,2\,|\,13\,|\,2\)
in the absolute values of the ambient negative word. At the end
of each block \((-1,-3)\) we record \(D_1(p)\). This is the
variable introduced at the preceding \(-1\), since the negative
letter \(-3\) leaves \(F\) unchanged and left multiplication
by \(\dot s_3\) leaves the first row of \(K(p)^{-1}Y(p)\) unchanged. At the end of a block \((-2)\) we
record \(D_2(p)=X_p\).

\begin{proposition}[Chamber minors along the negative word]\label{ex:b2-signed-minors}
At the four cuts after complete orbit blocks, the chamber minor
\(D_a(p)\) for the indicated root \(a\) is given by
\[
\begin{array}{c|c|l}
 \text{absolute-value prefix}&\text{selected root }a&D_a(p)\\\hline
 13&1&-Y(p)_{21}\\
 132&2&-\det Y(p)_{\{2,4\},\{1,2\}}\\
 13213&1&-Y(p)_{41}\\
 132132&2&\det Y(p)_{\{3,4\},\{1,2\}}
\end{array}
\]
The ambient word $132132$ is a reduced expression for $w_0\in W(A_3)$.
\end{proposition}

\begin{proof}
The word \(132132\) represents \(4321\in S_4\). This permutation
has six inversions, so the word is reduced.

For the order-one minors, the prefixes $13$ and $13213$ give
first rows $-e_2^{\mathsf T}$ and $-e_4^{\mathsf T}$ of $K(p)^{-1}$,
respectively. For the order-two minors, the first two rows of
$K(p)^{-1}$ are $-e_2^{\mathsf T},e_4^{\mathsf T}$ for $132$ and
$-e_4^{\mathsf T},e_3^{\mathsf T}$ for $132132$. Thus the prefix
\(132\) selects the rows \(-Y(p)_{2,*}\) and \(Y(p)_{4,*}\). For
\(132132\) the reversal of rows \(4\) and \(3\) cancels the
minus sign.
\end{proof}

\part{Classical difference \texorpdfstring{$W$}{W}-algebras, currents, and Hamiltonian actions}

In this part we construct a Poisson bracket on universal
\(q\)-Wronskians. We then study its symmetries, compare
the current bracket with difference Drinfeld--Sokolov reduction and
describe the Hamiltonian action on the Wronskians.

The Steinberg parameters describe the difference equation. A
Hamiltonian in these parameters changes the equation. How does it
change a universal \(q\)-Wronskian, including its initial matrix?
We first use the character formulas for the parameters to compute
their Poisson brackets. We then construct a compatible bracket on
the cluster charts and prove that it is regular on the full
coordinate ring. Thus every polynomial in finitely many Steinberg
parameters acts on that ring by a regular derivation.

For currents, the brackets of Fourier modes can involve infinite
sums. We explain how to interpret these sums and when one can
reconstruct the formal universal \(q\)-Wronskian from the
coefficients of the equation and the initial matrix.

Once we have reconstructed a universal $q$-Wronskian, we can
follow the evolution of each of its principal minors. The last
section of this part asks which scalar difference equation such a minor
satisfies for every choice of initial matrix. We determine the
least possible order and construct the equation for a fundamental
minor by finitely many cluster mutations and linear elimination.

\section{Miura ratios, fundamental characters, and screenings}
\label{alg:setup}

In this section we assign spectral labels to the Miura ratios
and define the screening maps. We then identify the common kernel
of these maps and show how its fundamental characters recover the
Steinberg parameters.

The triangular factorization of Section~\ref{sec:principal} and
the normalization of Theorem~\ref{thm:normalization-input} express
each Steinberg parameter as a Laurent polynomial in ratios of
principal minors. Which Laurent polynomials in these ratios come
from polynomials in the Steinberg parameters? We will characterize
them by the simultaneous vanishing of a family of derivations,
called \emph{screenings}.

The root system used to label the characters depends on the
construction. In the automorphism-twisted construction, denoted
by \(+\), we use the sums of simple roots over the orbits of
\(\sigma\). In the untwisted construction, denoted by \(-\), we
use the roots of the group containing \(W_j\). In either case
\(J\) indexes the resulting simple roots. We write
\(C_{ij}=\langle\alpha_i^\vee,\alpha_j\rangle\) for the Cartan
matrix and \(\varpi_i\) for the fundamental weights. The relatively
prime positive integers \(d_i\) satisfy \(d_iC_{ij}=d_jC_{ji}\),
and we normalize the form by \((\alpha_i,\alpha_i)=2d_i\).

The table gives the two conventions for the root data and the
distance between the two lattice sites in a Miura ratio. For a
simply laced group with \(\sigma=1\) the formulas coincide.
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.20\linewidth}>{\raggedright\arraybackslash}p{0.35\linewidth}>{\raggedright\arraybackslash}p{0.35\linewidth}@{}}
\hline
 & Automorphism-twisted \((+)\) & Untwisted \((-)\) \\
\hline
Group $G$ containing $W_j$
 & Simply laced group
 & Finite-type group, including a connected fixed group \\
Pinned automorphism
 & The prescribed diagram automorphism \(\sigma\)
 & \(\sigma=1\) \\
Cartan matrix
 & Orbit-sum matrix \(C\) of \eqref{eq:quantum-cartan}
 & The group's Cartan matrix \(C=(a_{ij})\) \\
Meaning of \(d_i\)
 & Orbit size and symmetrizer of \(C\)
 & Positive relatively prime symmetrizer of \(C\) \\
Miura shift & \(\ell_i^+=d_i\) & \(\ell_i^-=1\) \\
\hline
\end{tabular}
\end{center}
The exceptional labels agree with Table~\ref{tab:exceptional-orbits}.
In particular, for the fixed group of type \(G_2\), root \(1\) is
long and root \(2\) is short.

\subsection{Principal minors and the spectral labels of Miura ratios}\label{subsec:miura-labels}

In this subsection we recall the coordinate rings and the cluster
charts on which we evaluate the characters. We then assign spectral
labels to the Miura ratios.

\begin{corollary}\label{alg:upper-input}
The following statements hold for the untwisted construction in
every finite simple type and for each prescribed automorphism-twisted
construction on a simply laced group.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The full coordinate ring and the ring of horizontal
unipotent invariants are
\[
 \mathcal R=\C[G]\otimes
       \C[\theta_{i,k}:i\in J,\ k\in\Z],
 \qquad
 \mathcal R^{N_-}={}^{N_-}\C[G]\otimes
       \C[\theta_{i,k}:i\in J,\ k\in\Z].
\]
They equal the full and principal upper cluster algebras,
respectively. The chamber variables of the full seed generate
\(\Frac\mathcal R\), and the principal minors generate
\(\Frac(\mathcal R^{N_-})\).
\item Every finite family of principal minors occurs in a common
cluster of the full seed.
\item In the untwisted construction obtained by folding to a fixed
group, restriction from the ambient unipotent-invariant coordinate
ring onto the corresponding invariant ring of the fixed group
is surjective.
\end{enumerate}
\end{corollary}

\begin{proof}
Given the initial group value and the section parameters, the
universal \(q\)-Wronskian equation determines the matrices in both
directions. These free
data give the displayed rings. Theorems~\ref{thm:dec-upper}
and~\ref{thm:ordinary-folded-upper} identify the principal upper
cluster algebra. Theorems~\ref{thm:framed}
and~\ref{thm:ordinary-framed} identify the full upper cluster
algebra. Each upper cluster algebra contains the variables of its
initial seed, which generate its fraction field.

Moving a finite negative word past a finite positive interval
requires only finitely many geometric chamber mutations and
relabelings, with every boundary row retained.
Lemma~\ref{lem:finite-principal-signed} places the chosen
principal minors in a single full cluster for a simply laced group.
For a fixed group, the same conclusion follows by moving the
negative letters past the chosen interval as in the proof of
Lemma~\ref{lem:ordinary-fr-principal-strip}. The mixed exchanges
of Subsection~\ref{subsec:ordinary-framed} retain both boundary
collections.

For the restriction assertion it suffices to lift the free section
parameters and the highest-weight components of the initial
universal \(q\)-Wronskian. These generate the decorated ring, and
Lemma~\ref{lem:ordinary-first-orbit-descent} gives the required
lifts.
\end{proof}

We use the heights \(\xi_i\) of \eqref{eq:principal-phases} in the
automorphism-twisted construction. In the untwisted construction
the order gives \(\xi_j-\xi_i=-1\) for adjacent \(i\prec j\).
Choosing one height fixes the common additive constant.

Let \(v\) be an indeterminate. We work with the Laurent ring
\(\mathcal Y=\C[Y_{i,r}^{\pm1}:i\in J,\,r\in\Z]\) in independent
variables. Each polynomial involves only finitely many of them.
The integer \(r\) labels the multiplicative argument \(av^r\)
for a fixed \(a\ne0\). We separate the labels into two components
\[
 \widehat J_\varepsilon
    =\{(i,r):r\equiv\xi_i+\varepsilon\pmod2\},
 \qquad \varepsilon\in\{0,1\}.
\]
If \(\mathcal Y_\varepsilon\) is the Laurent ring on the variables
with labels in \(\widehat J_\varepsilon\), then
\(\mathcal Y=\mathcal Y_0\otimes_\C\mathcal Y_1\).

For \(r=-2k+\xi_i\), write \(T_{i,r}\) for the Laurent polynomial
representing
\(\theta_{i,k}\) in these variables. With \(\ell_i^+=d_i\) and
\(\ell_i^-=1\), evaluation on the principal chart is the
\emph{Miura substitution}
\begin{equation}\label{alg:miura-ratios}
 Y_{i,r}\longmapsto\frac{Q_{i,k+\ell_i^\pm}}{Q_{i,k}},
 \qquad T_{i,r}\longmapsto\theta_{i,k},
 \qquad r=-2k+\xi_i .
\end{equation}
As \(k\) runs through \(\Z\), these labels exhaust
\(\widehat J_0\). Translating them all by one gives
\(\widehat J_1\). For \((i,r)\in\widehat J_0\) we define
\(T_{i,r+1}\) by replacing each \(Y_{j,t}\) in \(T_{i,r}\)
by \(Y_{j,t+1}\).

Allowing both components gives a polynomial \(T_{i,0}\) for
every \(i\). If \(\xi_i\) is odd, it belongs to the translated
component. For invertible formal currents \(Y_a(u)\), the
substitution \(Y_{a,r}\mapsto Y_a(v^r u)\) in \(T_{i,0}\) gives
the current \(T_i(u)=\sum_{n\in\Z}T_i[n]u^{-n}\) whenever the
products are defined. Here \(r\) is a spectral label and \(n\)
is a Fourier mode. We specify the assumptions on these products
in Subsection~\ref{subsec:finite-contact}.

The following table collects the coordinate and index conventions
used here. The forward and inverse coordinates are related as in
Table~\ref{tab:coordinate-dictionary}.
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}>{\raggedright\arraybackslash}p{.73\linewidth}@{}}
\toprule
Notation & Role and index convention\\
\midrule
$\vartheta_{i,j}$, $\theta_{i,k}$ & Independent section parameters in the forward and inverse conventions, with $\vartheta_{i,j}=\theta_{i,-j-1}$.\\[3pt]
$Q^+_{a,j}$, $Q_{a,k}$ & Forward principal minor and normalized inverse principal minor, related by $Q_{a,k}=\omega_a(R_{-k})^{-1}Q^+_{a,-k}$.\\[3pt]
$T_{i,r}$ & Laurent polynomial representing $\theta_{i,k}$ at spectral label $r=-2k+\xi_i$.\\[3pt]
$\epsilon_i$, $\xi_i$ & In the automorphism-twisted construction, the principal vertex has label $-2k+\epsilon_i$ and the Miura ratio has label $-2k+\xi_i$, with $\xi_i=\epsilon_i-d_i$.\\[3pt]
$d_i$ & Cartan symmetrizer in both constructions. In the automorphism-twisted construction it is also the orbit size.\\[3pt]
$\ell_i^\pm$ & Miura shift length, the distance between the two sites in a ratio.
In the notation of Section~\ref{sec:principal}, this distance is the orbit size $o_i=|O_i|$.
Here $\ell_i^+=d_i$ in the automorphism-twisted construction and $\ell_i^-=1$ in the untwisted construction.\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Laurent polynomials in the spectral variables and screening maps}

In this subsection we give the root monomials for the two
constructions. We then use them to define the screening maps
and their restrictions to each spectral component.

The \emph{root monomials} of the two constructions are
\begin{align}
 A^+_{i,r}
 &=Y_{i,r-d_i}Y_{i,r+d_i}
   \prod_{j\ne i}\prod_{b=0}^{-C_{ji}-1}
           Y_{j,r-C_{ji}-1-2b}^{-1},
          \label{alg:root-monomials}\\
 A^-_{i,r}
 &=Y_{i,r-1}Y_{i,r+1}\prod_{j\ne i}Y_{j,r}^{C_{ji}}.
          \notag
\end{align}
An empty product is \(1\). In the first formula, a Cartan entry
\(-1\), \(-2\), or \(-3\) gives shifts \(0\), \(\{-1,1\}\), or
\(\{-2,0,2\}\), respectively. Both formulas use column \(i\) of
the Cartan matrix. Thus if \(Y_{j,r}\) has weight \(\varpi_j\),
each root monomial has weight \(\sum_j C_{ji}\varpi_j=\alpha_i\).

For example, in type \(G_2\), root \(1\) is long in the numbering
of each construction. It corresponds to the three leaves of
\(D_4\) in the first case and to the central vertex in the second.
Thus
\[
 A^+_{1,r}=\frac{Y_{1,r-3}Y_{1,r+3}}
                    {Y_{2,r-2}Y_{2,r}Y_{2,r+2}},
 \qquad
 A^-_{1,r}=\frac{Y_{1,r-1}Y_{1,r+1}}{Y_{2,r}^{\,3}} .
\]
The three neighboring factors occur at different spectral labels
in the first formula and at the same label in the second.

With the Miura shift length \(\ell_i^\pm\) of
Subsection~\ref{subsec:miura-labels}, the \(i\)th screening target
is the \(\mathcal Y\)-module
\begin{equation}\label{alg:screening-target}
 \mathcal M_i^\pm=
 \left(\bigoplus_{r\in\Z}\mathcal Y\,s_{i,r}\right)
 \bigg/
 \left\langle
    s_{i,r+2\ell_i^\pm}-A^\pm_{i,r+\ell_i^\pm}s_{i,r}
           :r\in\Z\right\rangle_{\mathcal Y}.
\end{equation}
The symbols \(s_{i,r}\) in this equation denote module generators.
The \emph{screening derivation} on \(\mathcal Y\) is
\begin{equation}\label{alg:finite-screening}
 S_i^\pm\colon\mathcal Y\longrightarrow\mathcal M_i^\pm,
 \qquad
 S_i^\pm(f)=\sum_{r\in\Z}
          Y_{i,r}\frac{\partial f}{\partial Y_{i,r}}s_{i,r}.
\end{equation}
The sum is finite because \(f\) has finite spectral support.
In particular, \(S_i^\pm(Y_{j,r})=\delta_{ij}Y_{i,r}s_{i,r}\)
and \(S_i^\pm(Y_{i,r}^{-1})=-Y_{i,r}^{-1}s_{i,r}\).
In rank one the target relation reads
\(s_{i,r+2}=Y_{i,r}Y_{i,r+2}s_{i,r}\). It makes the two terms in
the screening of \(Y_{i,r}+Y_{i,r+2}^{-1}\) cancel.

To restrict a screening to one component we check the parity
of each label in its defining relation. In the twisted case,
every neighbor \(j\) of \(i\) satisfies
\(\xi_j\equiv\xi_i+d_i-C_{ji}-1\pmod2\). Consequently
\(A^+_{i,r+d_i}\in\mathcal Y_\varepsilon\) whenever
\((i,r)\in\widehat J_\varepsilon\). In the untwisted case the
same assertion follows from
\(\xi_j\equiv\xi_i+1\pmod2\) and the formula for
\(A^-_{i,r+1}\). For the screening on \(\mathcal Y_\varepsilon\)
we therefore take the module \eqref{alg:screening-target} over
\(\mathcal Y_\varepsilon\) with just the generators \(s_{i,r}\)
and relations indexed by \(r\equiv\xi_i+\varepsilon\pmod 2\).
The shift \(2\ell_i^\pm\) preserves this parity.

\subsection{Fundamental characters and the common kernel of the screenings}\label{subsec:fundamental-characters}

In this subsection we describe the common kernel of the screenings
in the Laurent polynomial ring. We then identify its generators with
the Steinberg parameters of the universal \(q\)-Wronskian.

In the automorphism-twisted case we write \(\chi^+_{i,r}\) for
the \emph{fundamental character}, the \(q\)-character of the finite-dimensional
type~1 fundamental module \(L(Y_{i,av^r})\) of the untwisted quantum
loop algebra for the Cartan matrix \(C\). A representation is of
type~1 when each Cartan generator \(K_j\) acts semisimply with
eigenvalues in \(v^{d_j\mathbb Z}\). The \(\ell\)-weight monomials
encode the joint generalized eigenvalues of the Drinfeld Cartan
currents. The \(q\)-character is the sum of these monomials, each
weighted by the dimension of the corresponding generalized
eigenspace.

For the untwisted construction in a fixed group, let
\(\widetilde O_i\) be the orbit of the ambient diagram automorphism
corresponding to the simple root \(i\) of the fixed group.
The \emph{folded fundamental character} \(\chi^-_{i,r}\) is the
image of the simply laced fundamental character at any vertex
of \(\widetilde O_i\) under the substitution
\(\widetilde Y_{b,r}\mapsto Y_{i,r}\) for \(b\in\widetilde O_i\)
on each orbit and at every spectral label.
Diagram equivariance makes this independent of the representative.
When $\sigma=1$ and $G$ is simply laced, these are its usual fundamental
characters.

\begin{citedresult}[Fundamental characters and screenings]
\label{alg:finite-character-kernel}
For each construction and either spectral component, the screening
maps \eqref{alg:finite-screening} have common kernel
\[
 \bigcap_{i\in J}\ker(S_i^\pm|_{\mathcal Y_\varepsilon})
   =\C[\chi^\pm_{i,r}:(i,r)\in\widehat J_\varepsilon],
\]
freely generated by the indicated characters. In the full spectral
ring, the individual kernels are
\[
 \ker S_i^\pm
 =\C[Y_{j,r}^{\pm1}:j\ne i,\ r\in\Z]
   \bigl[Y_{i,r}(1+(A^\pm_{i,r+\ell_i^\pm})^{-1}):r\in\Z\bigr].
\]
Each \(\chi^\pm_{i,r}\) has highest monomial \(Y_{i,r}\) with
coefficient \(1\). Every other monomial is \(Y_{i,r}\) times a
finite product of inverse root monomials of the same construction.
\end{citedresult}

The screening characterization for the automorphism-twisted construction is given in \cite[Theorem~5.1]{FM}.
The targets and individual kernels also appear in
\cite[Section~3.3]{FHR}. The folded assertion is
\cite[Theorem~4.3]{FHR}, with the screenings for the untwisted construction defined in
Section~3.4 of that work.

\begin{theorem}[Steinberg parameters and the common screening kernel]
\label{alg:character-input}
On the component \(\widehat J_0\), the Miura substitution
\eqref{alg:miura-ratios} identifies the common kernel of the
screenings with the polynomial algebra
\(\C[\theta_{i,k}:i\in J,\,k\in\Z]\). More precisely, for
\(r=-2k+\xi_i\) the Laurent polynomial representing
\(\theta_{i,k}\) is
\[
 T_{i,r}=
 \begin{cases}
  \chi^+_{i,r} &\text{in the automorphism-twisted construction},\\
  \chi^-_{i,r} &\text{in the untwisted construction}.
 \end{cases}
\]
These characters freely generate the common kernel on
\(\widehat J_0\). Translating all spectral labels by one gives
the corresponding statement on \(\widehat J_1\).
Each \(T_{i,r}\) has highest monomial \(Y_{i,r}\) with coefficient
\(1\). Every other monomial is obtained from it by multiplying
by a finite product of the corresponding inverse root monomials.
\end{theorem}

\begin{proof}
We identify the Laurent polynomial \(T_{i,r}\) in three cases.
For a simply laced group with \(\sigma=1\) the Miura formula holds
for every Coxeter element \cite[Theorem~6.5]{Miura}. For the connected
fixed group it gives the folded character for any ordering of the
orbits \cite[Corollary~6.13]{Miura}. In the automorphism-twisted
case we use \cite[Theorem~7.7]{Miura} with the ordered
representatives of Table~\ref{tab:root-data} and the spectral
origins in \eqref{eq:principal-phases}.

As in Section~\ref{sec:principal}, the step from site \(j\) to
site \(j+1\) in \cite[(9.10)]{Miura} has index \(k=-j-1\) here.
Writing \(U_j=u_{-j}\) for the unipotent factors in
\eqref{eq:miura-ratios}, we recover the Steinberg form
\[
 a_k=u_k M_k \sigma(u_{k+1})^{-1}
       = U_{j+1} M_{-j-1} \sigma(U_j)^{-1}.
\]
Thus \(\theta_{i,k}\) is the Steinberg parameter for the step
ending at \(n=j+1=-k\). The spectral labels in
\cite[(5.5), (7.6)]{Miura} use the initial site \(j\).
With \(av^2\) as the spectral base there, we have
\[
 (av^2)v^{2j+\xi_i}=av^{2n+\xi_i}=av^{-2k+\xi_i}.
\]
This gives the label \(r=-2k+\xi_i\) in \eqref{alg:miura-ratios}
and hence the stated character formulas.

It remains to check that the Miura variables stay algebraically
independent on the principal chart. A monomial relation among the
ratios in \eqref{alg:miura-ratios} would force the exponents for
each \(i\) to be constant along each string of indices with
step \(\ell_i^\pm\). Finite support forces all these
constants to vanish. Distinct Laurent monomials in the ratios thus
give distinct Laurent monomials in the independent principal minors.
The substitution is injective, and
Proposition~\ref{alg:finite-character-kernel} identifies the common
kernel and describes the monomials. The substitution sends its
free generators to the independent parameters \(\theta_{i,k}\).
Translation carries the screening relations to those of the
other component.
\end{proof}

\section{The formal character map for simply laced groups}
\label{sec:characters}

In this section we realize the full coordinate ring of universal
\(q\)-Wronskians by formal characters. An ordered product of simple
root elements determines the negative Gauss factor. We use it to
identify the series on every full seed, compute the images of the
Steinberg parameters and identify the infinitesimal horizontal
action with screening derivations.

Theorem~\ref{alg:character-input} expresses the Steinberg
parameters as Laurent polynomials in ratios of principal minors.
This also holds for untwisted nonsimply laced groups. To recover
the universal $q$-Wronskian from the ratios, we must first fix
the normalization of the principal minors. Even
then, the negative unipotent factor in the Gauss decomposition
of the initial value remains free. We show how the expansion in
decreasing weights determines this factor. This is the step that
allows us to compare the two realizations of the screenings on
the full coordinate ring.

Throughout this section we assume the hypotheses of
Theorem~\ref{thm:framed}. Thus \(G\) is simply laced.
For \(\sigma=1\) we allow any Coxeter ordering. For \(\sigma\ne1\)
we use the pair \((G,\sigma)\) and the ordered representatives in
Table~\ref{tab:root-data}, with the root datum of the orbit sums
given by \eqref{eq:quantum-cartan}.

\subsection{The formal character ring}

Here we pass from integer spectral labels to multiplicative
arguments and enlarge the character ring. We then specify which
infinite sums of monomials are allowed and show why their products
are well defined.

The finite root datum of \(\mathfrak a\) is that of \(G\) when
\(\sigma=1\) and that of the orbit sums in
\eqref{eq:quantum-cartan} when \(\sigma\ne1\). Its weight and coweight lattices,
\(P\) and \(P^\vee\), have respective fundamental bases
\(\varpi_i\) and \(\varpi_i^\vee\). The Cartan matrix \(C\) and
symmetrizing integers \(d_i\) are those of \eqref{eq:quantum-cartan}.

The geometric and character orbits share a lattice index. On the
geometric orbit \(W_j=W(\eta^j u)\), each geometric lattice step
multiplies \(u\) by \(\eta\). After \(d=\operatorname{ord}\sigma\) steps the
simple-root labels return to their starting positions and the
spectral variable has changed from \(u\) to \(qu\), where
\(q=\eta^d\). In the untwisted case \(q=\eta\). For the character
orbit we fix \(a\in\C^\times\). In this section we take \(v\) to be
a complex number of infinite multiplicative order.
At this stage \(\eta\) and \(v\) are independent parameters.
At \(j=-k\) the principal minor \(Q_{i,k}\) of the inverse universal
\(q\)-Wronskian has character argument \(b=av^r\), where
\(r=-2k+\epsilon_i\) and \(\epsilon_i=\xi_i+d_i\).
For \(\sigma\ne1\) the origins are given in
\eqref{eq:principal-phases}, and for \(\sigma=1\) we have
\(\epsilon_i=\xi_i+1\). Thus one step forward in \(j\)
multiplies the geometric argument by \(\eta\) and the character
argument by \(v^2\).

On the chosen orbit the variable \(Y_{i,r}\) of
Section~\ref{alg:setup} becomes \(Y_{i,av^r}\). We now allow
every \(b\in\C^\times\) as an argument of \(Y_{i,b}\) and use
\(\mathcal Y\) for the enlarged Laurent ring in this section.

We use the type~1 modules of
Subsection~\ref{subsec:fundamental-characters} for the untwisted
quantum loop algebra \(U_v(L\mathfrak a)\), including when the
Wronskian construction is automorphism-twisted. In multiplicative
notation the \(q\)-character of a finite-dimensional type~1 module \(V\) is
$\chi_v(V)=\sum_m(\dim V_m)m$, where $V_m$ is the generalized
$\ell$-weight space of monomial $m$. The simple module
\(L(Y_{i,b})\) of highest \(\ell\)-weight \(Y_{i,b}\) is the \(i\)th
fundamental representation at \(b\) \cite{FRqchar,FM}.

The character $[\lambda]$ of weight $\lambda\in P$ satisfies
$[\lambda][\mu]=[\lambda+\mu]$. The \emph{elementary $\ell$-weight} $\Psi_{i,b}$ has
component $1-bz$ at $i$, where $z$ is the formal variable of the
Cartan current, and component $1$ at every other vertex.
These symbols are related by
\begin{equation}\label{eq:char-Y}
 Y_{i,b}=[\varpi_i]\,\Psi_{i,bv^{-d_i}}\Psi_{i,bv^{d_i}}^{-1}.
\end{equation}
The ordinary weights of $[\lambda]$, $\Psi_{i,b}$ and $Y_{i,b}$ are
$\lambda$, $0$ and $\varpi_i$, respectively. Writing $b=av^r$ in the root monomial $A^+_{i,r}$ of
\eqref{alg:root-monomials} gives the monomial of ordinary weight
$\alpha_i$
\begin{equation}\label{eq:char-root-monomials}
 A_{i,b}=
 \frac{Y_{i,bv^{-d_i}}Y_{i,bv^{d_i}}}
 {\displaystyle\prod_{j:C_{ji}=-1}Y_{j,b}
  \prod_{j:C_{ji}=-2}Y_{j,bv^{-1}}Y_{j,bv}
  \prod_{j:C_{ji}=-3}Y_{j,bv^{-2}}Y_{j,b}Y_{j,bv^2}} .
\end{equation}

The Laurent rings $\mathcal Y=\C[Y_{i,b}^{\pm1}]$ and
$\mathcal Y'=\C[P][\Psi_{i,b}^{\pm1}]$ use the same pairs $(i,b)$.
Equation~\eqref{eq:char-Y} gives an inclusion
$\mathcal Y\subset\mathcal Y'$. Indeed, if a Laurent monomial in
the $Y_{i,b}$ maps to $1$, comparing the $\Psi$-exponents in
\eqref{eq:char-Y} shows that its $Y$-exponents are constant along
each string $b v^{2d_i\Z}$. Since each string is infinite, finite
support forces all exponents to vanish.

The positive root cone is $Q_+=\sum_i\Z_{\geq0}\alpha_i$. In the
\emph{completion in decreasing ordinary weights}
$\widetilde{\mathcal Y}_e$, a formal complex sum
of $Y$-monomials has weights in a finite union of translates of
$-Q_+$ and finite support at each weight. The subscript $e$ indicates
the direction of expansion. For any pair of translates, a given
weight in the product fixes the sum of two elements of $Q_+$.
There are only finitely many ways to split that sum, so every
coefficient is well defined. To accommodate normalization factors
we use the lattice $L=\sum_{i\in J}(2d_i)^{-1}\Z\varpi_i$ and
form the ambient ring
\begin{equation}\label{eq:char-ambient}
 \C[L]\otimes_{\C[P]}
       \bigl(\mathcal Y'\otimes_{\mathcal Y}\widetilde{\mathcal Y}_e\bigr).
\end{equation}
Its elements are finite sums of Laurent $\Psi$-monomials times
series in \(Y\), with weight characters in \(L\). For a cutoff
\(\lambda\in L\), truncation retains the ordinary weights
\(\mu\ge\lambda\), meaning \(\mu-\lambda\in Q_+\). Only finitely
many terms remain. We may take a finite list of cutoffs to cover
different cosets of the root lattice. In the closure and density
statements below, approximation means exact agreement of the
coefficients in any prescribed such truncation
\cite[\S\S7.2, 9.1]{GHL2}. Multiplication by a fixed series is
continuous for these truncations. Indeed, for an output cutoff
$\lambda$ and a top $\mu$ of the fixed factor, only input weights
above $\lambda-\mu$ can contribute. Approximating one factor at
a time thus shows that the closure of a subalgebra is a subalgebra.

If \(U\) is a series in inverse root monomials with zero constant
term, each factor of \(U\) lowers the weight by at least one simple
root. Thus only finitely many powers contribute at a given weight, and $\sum_{n\geq0}(-U)^n$
inverts $1+U$.

\subsection{The series attached to a full seed}

In this subsection we state the character identities and assign a
series to each vertex of a full seed. We then show that the
realization is independent of the cuts and the reduced expression.

For $w$ in the Weyl group of $\mathfrak a$, the series
$\mathscr Q_{w,i}(b)$ depends on $w$ only through the coweight
$w\varpi_i^\vee$. We expand it in decreasing ordinary weights,
starting with $\mathscr Q_{e,i}(b)=\Psi_{i,b}$. Whenever right
multiplication by $s_i$ increases the length of $w$, the extended
$QQ$-system of \cite[Theorem~5.6]{FHExtended}
gives
\begin{align}
 &\mathscr Q_{ws_i,i}(bv^{d_i})\mathscr Q_{w,i}(bv^{-d_i})
 -[-w\alpha_i]\mathscr Q_{ws_i,i}(bv^{-d_i})\mathscr Q_{w,i}(bv^{d_i})
 \notag\\[-2pt]
 &\qquad=
 \prod_{j:C_{ij}=-1}\mathscr Q_{w,j}(b)
 \prod_{j:C_{ij}=-2}\mathscr Q_{w,j}(bv)\mathscr Q_{w,j}(bv^{-1})
 \prod_{j:C_{ij}=-3}\mathscr Q_{w,j}(bv^2)
                        \mathscr Q_{w,j}(b)\mathscr Q_{w,j}(bv^{-2}).
 \label{eq:char-QQ}
\end{align}
The relevant grading takes values in the coweight lattice. It is
determined by $\deg_\vee\Psi_{i,b}=\varpi_i^\vee$ and
$\deg_\vee[\lambda]=0$, so $\deg_\vee Y_{i,b}=0$ by \eqref{eq:char-Y}.

\begin{citedresult}[Canonical character series]\label{prop:external-formal-series}
For $v$ of infinite multiplicative order, the canonical family
$\mathscr Q_{w,i}(b)$ satisfies \eqref{eq:char-QQ} with
$\mathscr Q_{e,i}(b)=\Psi_{i,b}$. Each member has integral coefficients
in \eqref{eq:char-ambient} and is homogeneous of coweight degree
$w\varpi_i^\vee$. It has the form $M(1+U)$, with $M$ a Laurent
$\Psi$-monomial and $U$ a series of zero constant term in inverse
root monomials.
\end{citedresult}

We use the identity-chamber expansion of
\cite[\S\S7.3, 8.2, 8.3 and 9.1]{GHL2}, in particular Definition~8.3
and Theorem~8.6 there, with \cite[Theorem~5.6]{FHExtended}.
The family commutes with relabeling of all spectral arguments by a
common multiplier. Indeed the formulas for the simple Weyl operators
involve only shifts by prescribed powers of $v$, products, inverses
and the chamber series $\Sigma$. The multiplier commutes with each
of these operations, fixes the weight characters, and preserves
ordinary weights, hence also the expansions. The factor
$\chi_{w(\varpi_i)}$ in that definition has no spectral argument.

There is a useful uniqueness statement with an explicit support
condition. Compare the canonical family with a second family
which satisfies \eqref{eq:char-QQ}, has the same initial data and
depends on $w$ only through the indicated coweight. Assume that,
before normalization, the weights of each column stay in a fixed
finite union of downward cones as its argument runs along a
spectral string.
Once their entries at $w$ agree, subtract the two equations for
$ws_i>w$ and divide by the two common units at $w$. The quotient
$D(b)$ of the difference at $ws_i$ by $\mathscr Q_{w,i}(b)$ satisfies
\[
 D(b)=[-w\alpha_i]D(bv^{-2d_i}).
\]
The inverses of the canonical entries have weights in $-Q_+$.
A nonzero coefficient would therefore give weights increasing by
$w\alpha_i$ at successive arguments on the right, in contradiction
with the bound. The other columns are unchanged, so induction proves
uniqueness in this class. The canonical family has the uniform
bound zero. This argument uses the bound for the family, beyond
the support condition for each individual entry.

In rank one, for example, put $\Psi_n=\Psi_{1,av^{2n}}$.
Adding $[-n\alpha_1]\Psi_n/(\Psi_0\Psi_{-1})$ to the reflected
entry at $av^{2n}$ for every $n\in\Z$ leaves the relation
unchanged. The two added products cancel. Each correction is
a monomial, yet the weights are unbounded as $n$ tends to
$-\infty$.

Ordinary weight controls which infinite sums are allowed. The
coweight degree records the Weyl translate attached to a chamber.
A third grading will distinguish the images of coordinate functions
from the extra weight characters used in the normalization.

The spectral component of the principal seed is
\(V=\{(i,-2k+\epsilon_i):i\in J,\ k\in\Z\}\).
The relations \eqref{eq:char-QQ} close on this component.
Indeed, take \(b=av^s\) with \(s\equiv\xi_i\pmod 2\).
The two labels \(s\pm d_i\) in column \(i\) have parity
\(\epsilon_i\). For a neighbor \(j\), put \(p=-C_{ij}\).
The factors in column \(j\) have labels \(s+p-1-2\ell\)
for \(0\le\ell<p\).
The parity rule of Section~\ref{alg:setup}, applied with \(i\)
and \(j\) interchanged, gives
\(\epsilon_j=\xi_j+d_j\equiv\xi_i+p-1\pmod 2\).
Thus every factor on the right also has its label in \(V\).
The canonical entries at these labels involve only this component.
Indeed, divide \eqref{eq:char-QQ} by the two entries at $w$ in
column $i$. Iterating the resulting equation for the quotient at
$ws_i$ along decreasing spectral labels gives a sum of
known terms multiplied by $[-nw\alpha_i]$ for $n\ge0$. The remainder
tends to zero by the uniform bound and $w\alpha_i>0$. Starting from
the initial entries, all products and inverses use the same
component, proving the claim by induction.

On monomials in the corresponding $\Psi_{i,av^r}$ and the weight
characters $[\lambda]$, $\lambda\in L$, we define the
\emph{normalization degree} $\nu$ by
\begin{equation}\label{eq:char-Omega}
 \nu(\Psi_{i,av^r})=\frac{r}{2d_i}\varpi_i,
 \qquad \nu([\lambda])=\lambda .
\end{equation}
The three gradings take the following values on the generators
indexed by \((i,r)\in V\) and \(\lambda\in L\).
\[
\begin{array}{lccc}
 & [\lambda] & \Psi_{i,av^r} & Y_{i,av^{r-d_i}} \\ \hline
 \text{ordinary weight} & \lambda & 0 & \varpi_i\\
 \text{coweight degree }\deg_\vee & 0 & \varpi_i^\vee & 0\\
 \text{degree }\nu & \lambda & \dfrac{r}{2d_i}\varpi_i & 0
\end{array}
\]
For \((i,r)\in V\), the two \(\Psi\)-factors of
\(Y_{i,av^{r-d_i}}\) in \eqref{eq:char-Y} have opposite coweight
degrees. Their contribution to \(\nu\) is
\(((r-2d_i)-r)\varpi_i/(2d_i)=-\varpi_i\), which cancels that of
the weight character. Thus on this component the inverse root
monomials have degree zero for both gradings. Every term of
\(M(1+U)\) has the same \(\nu\)-degree as \(M\). The normalization
\(\overline{\mathscr Q}_{w,i}(av^r)=[-\nu(M)]\mathscr Q_{w,i}(av^r)\)
sets that degree to zero without changing the coweight.

In \eqref{eq:char-QQ} the three products, including the weight
character \([-w\alpha_i]\) in the second, are nonzero and
homogeneous for \(\nu\). They must have the same degree, since
otherwise one degree would occur only once in the relation.
Factoring out the weight character of this common degree leaves
the same relation for the normalized series, with coefficient
\(1\) in place of \([-w\alpha_i]\).

The \emph{formal character ring}
$\mathscr K$ is the closed $\C[L]$-subalgebra of
\eqref{eq:char-ambient} generated by $\mathscr Q_{w,i}(av^r)$ for
$(i,r)\in V$ and all $w$. The series are units, and the
$\Psi_{i,av^r}^{\pm1}$ also generate $\mathscr K$ topologically
\cite[Proposition~9.1]{GHL2}. Complex coefficients are admitted
in each finite weight truncation.

We can now specify the series at each vertex of the full seed of
Proposition~\ref{prop:fr-GHL-seed}. For a reduced word
\((i_1,\ldots,i_t)\) of the longest element in the Weyl group
of \(\mathfrak a\), choose decreasing insertion heights
\(r_1,\ldots,r_t\) far enough apart that the affected intervals
are disjoint. The height \(r_m\) is measured in the original
principal quiver, before any downward shifts in that column.
The \(m\)th prefix \(w_m=s_{i_1}\cdots s_{i_m}\) gives a
cumulative shift \(h_m\) and a cut at height \(b_m\), where
\[
 h_m=2d_{i_m}\#\{j:1\leq j\leq m,\ i_j=i_m\},\qquad b_m=r_m-h_m .
\]
For a vertex \((i,r)\) in the resulting quiver, let \(b_m\) be
the lowest cut in column \(i\) at or above \(r\). The chamber
variable at this vertex is assigned the series
\[
 \overline{\mathscr Q}_{w_m,i}(av^{r+h_m}),
 \qquad\text{of coweight degree }w_m\varpi_i^\vee .
\]
If there is no such cut, use \(w_m=e\) and \(h_m=0\).
This is the column renumbering of \cite[Remark~4.22]{GHL2}.

For example, a single insertion in column \(i\) at original height
\(r_1\) gives the cut \(b_1=r_1-2d_i\). At \((i,b_1)\) the series
is \(\overline{\mathscr Q}_{s_i,i}(av^{r_1})\). At a vertex
\((i,r)\) above this cut it is \(\overline{\mathscr Q}_{e,i}(av^r)\).
We must check that changing the cuts or the reduced word gives
the same homomorphism on the cluster algebra. We do this by
constructing the map first on the principal chart and then
evaluating every chamber minor on that chart.

\subsubsection{Reconstruction of the negative Gauss factor}
\label{sec:char-tail}
In this subsection we recover the one factor of the initial matrix
that the principal minors leave free. This also gives a direct
construction of the character map, independently of the mutation
paths between full seeds.

Put $X_{i,r}=[-r\varpi_i/(2d_i)]\Psi_{i,av^r}$ on $V$. These
two-index symbols denote monomials, distinct from the geometric seed
functions $X_p$ of \eqref{eq:fr-signed-functions}. Let $\mathcal A(V)$
consist of series in the $X_{i,r}^{\pm1}$ with weights in a finite
union of translates of $-Q_+$ and with finite support at each weight.
Write $\mathcal A_{\le R}$ for its subring using only labels $r\le R$
and $\mathcal A_{\rm bd}=\bigcup_{R\in\Z}\mathcal A_{\le R}$.
The bound $r\le R$ also applies to variables with negative exponents.
At each ordinary weight only finitely many pairs of terms contribute
to a product. Equality is coefficientwise. Each ring is a domain,
since a real functional positive on simple roots and injective on $L$
selects a largest weight, and the product of the two leading Laurent
polynomials is nonzero.

For $r=\epsilon_i-2k$ let $b(i,r)=\sigma^k i$. Give $X_{i,r}$ the
degree $\omega_{b(i,r)}$ in $P(G)$. Sending $\omega_b$ to
$\varpi_i^\vee$ for $b\in O_i$ recovers $\deg_\vee$ and takes the
simple root at $b$ to $\alpha_i^\vee$, by \eqref{eq:quantum-cartan}.
Each homogeneous series for the finer degree belongs to
\eqref{eq:char-ambient}. Indeed, two monomials of equal degree
differ by a Laurent monomial in $Y$. The exponents of their quotient
sum to zero on each string of labels with fixed $b(i,r)$, and finite
telescoping along the string writes it as a product of successive
ratios $X_{i,r-2d_i}/X_{i,r}$. Factoring off one monomial thus leaves
a series in $Y$ with the required support. Conversely, these
expressions can be compared term by term in the independent
$\Psi$-symbols and weight characters. Formally, the group algebra
of all monomials is free over the group algebra of $Y$-monomials
by choosing a representative of each coset. In particular a
finite sum of series homogeneous for the finer degree is legitimate
in \eqref{eq:char-ambient}. We allow infinitely many degrees in
$\mathcal A(V)$, and distinguish the two rings throughout.

At a letter $p$ of root $b=b(i,r)$ in block $k$, set $s=r-d_i$,
$n_{ij}=-C_{ij}$ for $j\ne i$, and
\[
 m_p=m_{i,s}=
 \frac{\displaystyle\prod_{j\ne i}\prod_{u=0}^{n_{ij}-1}
                 X_{j,s+n_{ij}-1-2u}}
      {X_{i,r}X_{i,r-2d_i}} .
\]
Each neighbor of $b$ contributes its current interval by
Proposition~\ref{prop:geometric-spectral-qq}. Thus $m_p$ has
degree $-\alpha_b$ in $P(G)$ and coweight degree $-\alpha_i^\vee$.
Summing the shifts in the numerator and using $d_i C_{ij}=d_j C_{ji}$
gives $\wt m_p=s\alpha_i/(2d_i)$.

On the principal localization of Lemma~\ref{lem:principal-torus-reconstruction},
write $F_p=u_p t_p n_p\in N_+HN_-$, with one factor in each
subgroup. Every cut admits this factorization because its inverse
principal minors are units. Let $m_p^Q$ denote the same expression
as $m_p$ with $Q_{i,k}$ in place of $X_{i,r}$. We claim
\[
 n_{p-1}=y_b(m_p^Q)n_p .
\]
Indeed $(t_{p-1}n_{p-1})(t_p n_p)^{-1}$ belongs to
$B_-\cap N_+\dot s_b N_+$. It lies in the standard Levi for $b$,
since the intersection of $B_-$ with the corresponding standard
parabolic lies in this Levi. Projecting to the Levi gives a pinned
rank-one matrix with lower left entry one. In the notation of
\eqref{eq:elementary} it is $P_b(t)$ with
$t=q_b(F_p)/q_b(F_{p-1})$. Conjugation by $t_{p-1}^{-1}$ changes
the negative parameter to $t^{-1}\alpha_b(t_{p-1})$. As
$\omega_c(t_{p-1})=q_c(F_{p-1})^{-1}$, this is precisely $m_p^Q$.

By Lemma~\ref{lem:principal-torus-reconstruction} the free
coordinates of this chart are the principal minors and a point
$n_0$ of $N_-$.
We obtain a homomorphism
\[
 \begin{split}
 \Phi:\R_\sigma[\mathcal M^{-1}]&\longrightarrow\mathcal A_{\rm bd},
 \qquad Q_{i,k}\longmapsto X_{i,r},\\
 N_p:=\Phi(n_p)&=\prod_{t>p}^{\longrightarrow}y_{j_t}(m_t).
 \end{split}
\]
Here the subscript on $y$ is the simple-root label in
\eqref{eq:flat-chain}, and the smaller positions occur on the left.
In a faithful triangular realization of $N_-$, a nonzero matrix
term uses a bounded number of strictly triangular factors. Apart
from a finite initial segment, the parameters have weights on
negative simple-root rays, tending to minus infinity in height.
A cutoff therefore sees only finitely many terms. Their weights
lie under finitely many tops since $L/Q$ is finite, where $Q$ here
denotes the root lattice. All spectral labels are bounded above
for a fixed cut. The group identities pass to this limit and the
recursion holds for every $p$. These products also show that
$\Phi$ sends a function of horizontal weight $\lambda$ to a series
of degree $-\lambda$. Indeed $F_p\mapsto F_p h$ conjugates $n_p$
to $h^{-1}n_p h$, and a coordinate of $\log n_p$ at $-\beta$
is evaluated on monomials of degree $-\beta$.

For injectivity, let $f$ be a regular function on $N_-$ with
Laurent coefficients in the principal minors. Choose $l>0$ beyond
the starts of all intervals in the coefficients. Write $n_0$
as the product through $l$ times $n_l$. The first factor translates
$f$ by an invertible change of variables over the Laurent ring of
intervals introduced through $l$.

For $t>l$, $m_t$ is a Laurent monomial in earlier intervals times
the inverse of the variable introduced at $t$. Hence two different
finitely supported sequences of exponents of the $m_t$ give
different monomials even modulo earlier variables through $l$.
Indeed, at the last position where the sequences differ, the
exponents of the newly introduced variable differ. If $\Phi(f)=0$,
each coefficient in the expansion in these tail parameters must
therefore vanish. Restricting to exponent sequences supported
through any $L'>l$ gives the polynomial identity for the finite
product from $l+1$ through $L'$, now with independent parameters.
Every finite word occurs as a subsequence of the infinite tail.
Setting the intervening parameters to zero gives every product of
simple negative root elements. These generate $N_-$, so the
translated function and hence $f$ vanish.

\subsubsection{Identification on every chamber minor}
In this subsection we show that the images of the chamber minors
satisfy the normalized $QQ$-system. We then use translation by a
full period to identify them with the canonical character series.

Write $d=\operatorname{ord}\sigma$ and
let $\mathsf T$ send $X_{i,r}$ to $X_{i,r-2d}$. For a series of
coweight degree $\lambda$ all terms change ordinary weight by
$L_d(\lambda)$, where
\[
 L_d(\varpi_i^\vee)=\frac d{d_i}\varpi_i,\qquad
 L_d(\alpha_i^\vee)=\frac d{d_i}\alpha_i .
\]
The second formula follows by symmetrization and shows that $L_d$
intertwines the Weyl actions. It follows that $\mathsf T$ is invertible on finite sums of
coweight-homogeneous series. We use it only on those sums. A homogeneous series fixed by it
has degree zero or vanishes, by comparing the largest values of the
functional used above. After $d$ blocks the labels in the chain
repeat. In particular $\mathsf T N_p=N_{p+d|J|}$.

Write $\rho$ for the action on functions by right translation of
all the $F_p$. For $w\in W(\mathfrak a)$ expand a reduced word in
the commuting inverse lifts of its orbits and denote the resulting
representative by $\widehat w$. The expansion is reduced by
Lemma~\ref{lem:fr-expanded-longest-word}, applied to a longest word
beginning with the chosen expression. The inverse lifts satisfy
the braid relations. Set
\[
 B_{w,i,r}=\rho(\widehat w)Q_{i,k},\qquad
 Z_{w,i,r}=\Phi(B_{w,i,r}).
\]
For $b=b(i,r)$ the inverse lift at $b$ sends the lowest vector
$v_-$ of Section~\ref{sec:regularity} to $e_bv_-$ in the simple string.
The other lifts of the orbit fix that vector. Thus $B_{s_i,i,r}$
is the companion minor with positive sign. Applying
$\rho(\widehat w)$ to Proposition~\ref{prop:geometric-spectral-qq}
and then applying $\Phi$ gives, for $ws_i>w$,
\[
 Z_{ws_i,i,r}Z_{w,i,r-2d_i}-Z_{ws_i,i,r-2d_i}Z_{w,i,r}
 =\prod_{j\ne i}\prod_{u=0}^{n_{ij}-1}
          Z_{w,j,r-d_i+n_{ij}-1-2u}.
\]
All other columns are unchanged. The product of the reflections
in $O_i$ induces $s_i$ on coweight degrees, since it sends each
$\omega_b$ for $b\in O_i$ to $\omega_b-\alpha_b$ and fixes the
remaining fundamental weights. Hence $Z_{w,i,r}$ has degree
$w\varpi_i^\vee$. On the principal chart the shift of $d$ blocks
sends each $Q_{i,k}$ to $Q_{i,k+d}$ and $n_0$ to $n_{d|J|}$.
Thus $\Phi$ intertwines this shift with $\mathsf T$ on the whole
chart. The shift commutes with the horizontal action, so $\mathsf T Z_{w,i,r}=Z_{w,i,r-2d}$.

Abbreviate $\overline{\mathscr Q}_{w,i}(av^r)$ to $U_{w,i,r}$.
This family obeys the same equations by the normalization above.
It has the same degree and shift rule. Indeed relabeling commutes
with the canonical construction, and replacing each
$\Psi_{i,av^r}$ by $X_{i,r}$ is precisely normalization on a
$\nu$-homogeneous series, with explicit weight characters removed.
In fact on each such monomial this substitution multiplies by
the same character $[-\nu]$. It preserves the required support up
to translation and commutes with relabeling into the $X$ variables.
The geometric series inverse of $1+U$ in the canonical expression
has the same support bounds in ordinary weight. Thus each
normalized entry is a unit in $\mathcal A(V)$.

We prove $Z_{w,i,r}=U_{w,i,r}$ by induction on length. The initial
values agree. Subtracting the two relations and dividing by the
known units gives
\[
 D_r=\frac{Z_{ws_i,i,r}-U_{ws_i,i,r}}{U_{w,i,r}},
 \qquad D_r=D_{r-2d_i}.
\]
Since $d_i\mid d$, this implies $\mathsf T D_r=D_r$. The degree
$-w\alpha_i^\vee$ is nonzero, so $D_r=0$. The comparison takes
place in the full series ring before any spectral bound is assumed
for $U$. The product formula now supplies the bound.

\Needspace{17\baselineskip}
The next theorem gives the geometric realization of the character
embeddings of \cite[Theorem~7.4]{GHL1} and
\cite[Theorems~9.4 and 9.9]{GHL2}. We compare the chamber minors of all these seeds on the same
space of universal $q$-Wronskians.

\begin{theorem}[Formal character realization of the full seed]\label{thm:char-GHL-input}
Consider a full seed with separated insertions as in
Proposition~\ref{prop:fr-GHL-seed}. At \((i,r)\) use the lowest
cut \(b_m\ge r\) in column \(i\), taking \(w_m=e\) and \(h_m=0\)
if there is no such cut. The assignment of
\(\overline{\mathscr Q}_{w_m,i}(av^{r+h_m})\) to the corresponding
chamber variable has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item It extends to an injective homomorphism from the Laurent
ring of the full seed to \(\mathscr K\).
\item Its restriction \(F\) to the cluster algebra is unchanged
when the cuts or reduced word change, using the common geometric
identification of the chamber functions.
\item For every \(w\) in the Weyl group of \(\mathfrak a\) and
every \((i,r)\in V\), the normalized series
\(\overline{\mathscr Q}_{w,i}(av^r)\) is the image of a cluster
variable.
\item The subalgebra generated by the image of \(F\) and
\(\C[L]\) is dense in \(\mathscr K\).
\end{enumerate}
\end{theorem}

\begin{proof}
Consider a vertex of label $(i,u)$ in
Proposition~\ref{prop:fr-GHL-seed}. Delete the negative letters
from its cut, obtaining an interval of original label $(i,r)$.
Each insertion in this column leaves the first copy of a split
interval unchanged and shifts the second copy and lower intervals
by $2d_i$. In detail, since the current uppermost affected label
before the insertion is $b_m+2d_i$, the first copies have
labels $b_m+2d_i-2a$ and the second copies have labels $b_m-2a$
for $0\le a<d_i$. Thus the vertices with the new prefix in this
column start exactly at $b_m$. The other columns retain their
labels. Induction over the separated insertions gives
$r=u+h_m$ with the convention in the statement.

In \eqref{eq:fr-signed-functions}, the positive part of this
interval supplies the row of $Q_{i,k}$ at $r$. Among the inserted
lifts, any factors following the last relevant occurrence of the
column fix its lowest vector. In a partially inserted orbit the
commuting factors for the other roots fix the same vector, so we
may complete or omit that orbit according as the root of the
interval has occurred or has yet to occur. The function is therefore
$B_{w_m,i,r}$. Its image under $\Phi$ is $U_{w_m,i,r}$.

This proves the assigned values for every separated seed. Its
variables are independent by Theorem~\ref{thm:framed} and the
injectivity of $\Phi$. Their images are units in $\mathscr K$.
Localizing at them proves (i). In particular the Laurent
phenomenon puts the image of every regular function in $\mathscr K$. Each geometric seed identifies
the same coordinate ring by Theorem~\ref{thm:framed}, and all
of the functions on that ring have just one image under $\Phi$.
This proves (ii) for the geometric changes of cuts and reduced
words, including all intervening chamber mutations. Indeed at a
single exchange the common nonzero old value and the two numerator
monomials determine the new value in the fraction field.

\smallskip\noindent
\textit{Occurrence and density.}
Fix \(w\) and \((i,r)\in V\). Extend a reduced word for \(w\) to
one for the longest element. If \(i\) occurs in this prefix, let
\(m\) be its last occurrence there. The subsequent reflections
in the prefix fix \(\varpi_i^\vee\), so
\(w_m\varpi_i^\vee=w\varpi_i^\vee\). Choose \(r_m=r\) and separate
the remaining insertions on either side. The vertex at the cut
\(b_m\) has exponent \(b_m+h_m=r\). Since the series depends
only on the coweight and the argument, its value there is
\(\overline{\mathscr Q}_{w,i}(av^r)\). If \(i\) does not occur
in the prefix, then \(w\varpi_i^\vee=\varpi_i^\vee\), and we can
choose all cuts in that column below \(r\). This proves (iii).

Each generator \(\mathscr Q_{w,i}(av^r)\) of the closed algebra
\(\mathscr K\) is therefore a cluster image times a unit of
\(\C[L]\). This proves (iv).
\end{proof}

We call the common restriction the \emph{formal character map}.
In the geometric coordinates of Theorem~\ref{thm:framed} it is
\[
 \mathcal E_\sigma=\Phi|_{\R_\sigma}\colon\R_\sigma
                 \longrightarrow\mathscr K .
\]
It extends to the Laurent ring of each full seed above.

\subsection{Principal minors and the Miura transformation}

The images of the principal minors determine the character map
on the decorated ring by Laurent substitution. Their ratios give
the Miura variables, so Theorem~\ref{alg:character-input} also
gives the images of the Steinberg parameters.

\begin{lemma}\label{lem:char-unital}
For \(i\in J\), \(k\in\Z\) and \(r=-2k+\epsilon_i\), we have
\begin{equation}\label{eq:char-unital-input}
 \mathcal E_\sigma(Q_{i,k})=[-r\varpi_i/(2d_i)]\,\Psi_{i,av^r}.
\end{equation}
\end{lemma}

\begin{proof}
The map of Theorem~\ref{thm:char-GHL-input} on the coordinate ring
is the restriction of $\Phi$. The result is its prescribed value
on the principal chart.
\end{proof}

We now apply the character map to the ratios of principal minors
in \eqref{eq:miura-ratios}. Their images determine those of the
Steinberg parameters by Theorem~\ref{alg:character-input}.

\begin{lemma}\label{lem:char-Miura-values}
For \(r=-2k+\epsilon_i\) and \(\xi_i=\epsilon_i-d_i\), the formal
character map satisfies
\[
 \mathcal E_\sigma(Q_{i,k+d_i}/Q_{i,k})
       =Y_{i,av^{-2k+\xi_i}},
 \qquad
 \mathcal E_\sigma(\theta_{i,k})
       =\chi_v\bigl(L(Y_{i,av^{-2k+\xi_i}})\bigr).
\]
The substitution for the principal minors defines an injection
of their Laurent ring into \(\mathscr K\).
\end{lemma}

\begin{proof}
The step \(k\mapsto k+d_i\) changes the spectral exponent
from \(r\) to \(r-2d_i\). Applying Lemma~\ref{lem:char-unital}
to the numerator and denominator and using \eqref{eq:char-Y}
gives
\[
 \mathcal E_\sigma(Q_{i,k+d_i}/Q_{i,k})
 =[\varpi_i]\frac{\Psi_{i,av^{r-2d_i}}}{\Psi_{i,av^r}}
 =Y_{i,av^{r-d_i}}.
\]
Each principal Laurent variable introduces its own independent
symbol \(\Psi_{i,av^r}\). The normalizing weight characters leave
the exponents of these symbols unchanged, so distinct Laurent
monomials retain distinct exponent vectors. This proves injectivity
on the chart of Proposition~\ref{prop:principal-torus}.

Since \(r-d_i=-2k+\xi_i\), the first formula gives exactly
the Miura substitution of Theorem~\ref{alg:character-input}
with each integer label \(s\) replaced by \(av^s\).
The character formula of that theorem therefore gives the image
of \(\theta_{i,k}\).
For \(\sigma=1\) this is also the discrete Miura identity
of \cite[Theorem~30]{FLIntro}.
\end{proof}

It remains to check whether adjoining the weight characters
introduces relations among the images of the coordinates.
The normalization grading separates the distinct characters.

\begin{lemma}\label{lem:char-scalar-extension}
The homomorphism
\[
 \C[L]\otimes_\C\R_\sigma\longrightarrow\mathscr K,
 \qquad [\lambda]\otimes f\longmapsto[\lambda]\mathcal E_\sigma(f),
\]
is injective and has dense image.
\end{lemma}

\begin{proof}
Given a finite relation
\(\sum_\lambda[\lambda]\mathcal E_\sigma(f_\lambda)=0\),
we express each \(f_\lambda\in\R_\sigma\) as a Laurent polynomial
in a common full seed. The seed images
have normalization degree \(\nu=0\), so all monomials in the
summand indexed by \(\lambda\) have degree \(\nu=\lambda\).
Distinct summands thus have disjoint supports. Each
\(\mathcal E_\sigma(f_\lambda)\) vanishes separately, and
injectivity of \(\mathcal E_\sigma\) gives \(f_\lambda=0\).
Density is the last assertion of Theorem~\ref{thm:char-GHL-input},
since the full cluster algebra is \(\R_\sigma\).
\end{proof}

\Needspace{16\baselineskip}
\begin{theorem}[Character realization of universal \(q\)-Wronskians]\label{thm:characters}
Let \(G\) be simply laced. Take \(\sigma=1\) with any Coxeter
ordering, or \((G,\sigma,J)\) as in Table~\ref{tab:root-data}.
Fix \(a,v\in\C^\times\) with \(v\) of infinite multiplicative order.
The formal character map
\(\mathcal E_\sigma\colon\R_\sigma\longrightarrow\mathscr K\)
is injective. For \(r=-2k+\epsilon_i\) and
\(\xi_i=\epsilon_i-d_i\), it satisfies
\begin{align}
 \mathcal E_\sigma(Q_{i,k})
   &=[-r\varpi_i/(2d_i)]\Psi_{i,av^r},\label{eq:char-principal}\\
 \mathcal E_\sigma(Q_{i,k+d_i}/Q_{i,k})
   &=Y_{i,av^{-2k+\xi_i}},\label{eq:char-ratio}\\
 \mathcal E_\sigma(\theta_{i,k})
   &=\chi_v\bigl(L(Y_{i,av^{-2k+\xi_i}})\bigr).
       \label{eq:char-coefficients}
\end{align}
The second identity is in the localization at the principal minors.
Restriction to $\InvRing_\sigma$ amounts to substitution of the first
formula in its principal Laurent chart. After extending the full
coordinate ring from $\C$ to $\C[L]$, the character map is injective and
has dense image.
\end{theorem}

\begin{proof}
Composing the isomorphism of Theorem~\ref{thm:framed} with the
character map of Theorem~\ref{thm:char-GHL-input} gives the
injection \(\mathcal E_\sigma\). Lemma~\ref{lem:char-unital}
computes the images of the principal minors, and
Lemma~\ref{lem:char-Miura-values} gives the images of the Miura
ratios and the Steinberg parameters. By
Proposition~\ref{prop:principal-torus}, every element of
\(\InvRing_\sigma\) is a Laurent polynomial in the principal
minors. Substituting their images therefore determines
\(\mathcal E_\sigma\) on the decorated ring. Finally,
Lemma~\ref{lem:char-scalar-extension} gives injectivity and
density after adjoining \(\C[L]\).
\end{proof}

In rank one we write $Q_k=Q_{1,k}$ and $\theta_k=\theta_{1,k}$.
The exchange $Q_k\leftrightarrow\theta_k$ of
Subsection~\ref{subsec:cluster-mutation} gives the fundamental
$q$-character directly. Indeed, it expresses the Steinberg
parameter $\theta_k$ as the sum of $Q_{k+1}/Q_k$ and $(Q_k/Q_{k-1})^{-1}$.
For \(b=av^{-2k+\xi_1}\), the ratio formula
\eqref{eq:char-ratio} gives \(Y_{1,b}\) at \(k\) and
\(Y_{1,bv^2}\) at \(k-1\), yielding
\[
 \theta_k=\frac{Q_{k-1}+Q_{k+1}}{Q_k},
 \qquad
 \mathcal E_1(\theta_k)=Y_{1,b}+Y_{1,bv^2}^{-1}.
\]
In all cases considered in this section, we can
rewrite \eqref{eq:char-principal}--\eqref{eq:char-coefficients}
in terms of the forward sequence. The minor at site \(j\) uses
\(k=-j\), whereas the coefficient on the edge from \(j\) to
\(j+1\) uses \(k=-j-1\). Thus
\begin{align}
 \mathcal E_\sigma(Q^+_{i,j})
  &=\omega_i(R_j)
    \left[-\frac{2j+\epsilon_i}{2d_i}\varpi_i\right]
        \Psi_{i,av^{2j+\epsilon_i}},\label{eq:char-highest-principal}\\
 \mathcal E_\sigma\left(\frac{\omega_i(R_j)}{\omega_i(R_{j-d_i})}
                 \frac{Q^+_{i,j-d_i}}{Q^+_{i,j}}\right)
  &=Y_{i,av^{2j+\xi_i}},\label{eq:char-highest-ratio}\\
 \mathcal E_\sigma(\vartheta_{i,j})
  &=\chi_v\bigl(L(Y_{i,av^{2j+2+\xi_i}})\bigr).
       \label{eq:char-forward-coefficient}
\end{align}
The factors in the first two identities come from
$Q^+_{i,j}=\omega_i(R_j)Q_{i,-j}$. In the third identity the lattice
index for \(\vartheta_{i,j}=\theta_{i,-j-1}\) in the Miura
character formula is \(n=j+1\),
which accounts for the extra \(2\) in the exponent.

\subsection{The horizontal action and extended screenings}\label{sec:char-horizontal}

In this subsection we recall the geometric realization of
screenings on Miura ratios in \cite[\S\S9--10]{Miura} and
differentiate the individual principal minors. We then prove
that the character map intertwines the geometric derivations
with the extended screenings on the entire principal localization.

The horizontal action \eqref{eq:horizontal-action} changes the
initial value $g_0=W_0^{-1}$ to $g_0h$ and fixes the Steinberg
parameters. This is right multiplication of $\Xi_0$ in the
notation of \cite[Proposition~10.1]{Miura}. It sends every
$F_p$ in \eqref{eq:flat-chain} to $F_ph$. For $x\in\mathfrak g=\operatorname{Lie}G$ let $D_x$ denote
differentiation along $h=\exp(tx)$ at $t=0$. Put
\[
 K=(G^\sigma)^\circ,\qquad
 e_i^K=\sum_{b\in O_i}e_b,\qquad h_i^K=\sum_{b\in O_i}h_b,
 \qquad h_b=[e_b,f_b].
\]
When $\sigma=1$ we have $K=G$. For a nontrivial automorphism,
the simple roots in each orbit are pairwise orthogonal.
Indexing the simple roots of $K$ by the same orbits as $C$ gives
the Cartan matrix $C^{\mathsf T}$, with the change of numbering
in Table~\ref{tab:exceptional-orbits} for $F_4$ and $G_2$.
Thus $\operatorname{Lie}K$ is the Langlands dual Lie algebra
$^L\mathfrak a$ of the character root datum.

On the component $\widehat J_0$ of Section~\ref{alg:setup},
let $p^*$ denote substitution of the Miura ratios
\eqref{alg:miura-ratios} for the $Y$-variables. We use $S_i^+$
in \eqref{alg:finite-screening}, which also agrees with $S_i^-$
when $\sigma=1$. With the conventions matched at the end of
Section~\ref{sec:principal}, \cite[Lemma~9.2 and Proposition~10.5]{Miura}
gives an embedding $\iota_i$ of the screening module
$\mathcal M_i^+$ into the rational function field of universal
$q$-Wronskians. The scalars act through $p^*$, and
\[
 D_{e_i^K}(p^*f)=\iota_i(S_i^+f)
\]
for each Laurent polynomial $f$ in the $Y$-variables. The
individual $D_{e_b}$ belong to the infinitesimal action of $G$.
Their orbit sums satisfy
\[
 (\operatorname{ad}D_{e_i^K})^{1-C_{ji}}D_{e_j^K}=0
 \qquad(i\ne j)
\]
by \cite[Corollary~10.4]{Miura}. Here the brackets are defined
because all the derivations act on the same field.

To pass from the Miura ratios to individual principal minors, we
need the negative Gauss factor. Indeed, the logarithmic derivative
of $Y_{i,av^{r-d_i}}=X_{i,r-2d_i}/X_{i,r}$ determines only the
difference of two logarithmic derivatives. The ordered product
for $N_p$ in Subsection~\ref{sec:char-tail} determines each of them.
We write
\[
 \mathcal B_V=\Phi(\R_\sigma),\qquad
 \mathcal D_V=\Phi(\R_\sigma[\mathcal M^{-1}])
\]
for the images of the regular ring and its principal localization.

\smallskip\noindent
\textit{Differentiating the principal minors.}
Fix a simple root label $b$ of $G$.
Let $\pi_c:N_-\to\mathbb G_a$ be the additive coordinate with
$\pi_c(y_b(t))=\delta_{bc}t$. At the occurrence $p$ with
$c=b(i,r)$ and $r=\epsilon_i-2k$, we have
\[
 D_{e_b}Q_{i,k}=\delta_{bc} Q_{i,k}\pi_c(n_{p-1}).
\]
Indeed, in $V(\omega_c)^*$ the lowest vector $v_-$ satisfies
$f_ce_cv_-=v_-$ and $e_bv_-=0$ for $b\ne c$. Only the component
of weight $-\alpha_c$ in the action of $n_{p-1}$ can take $e_cv_-$
back to the lowest line. The torus contributes $Q_{i,k}$ and the
positive unipotent factor preserves the lowest coefficient.
Applying $\Phi$ to the derivative replaces $\pi_c(n_{p-1})$ by
\[
 \pi_c(N_{p-1})=\sum_{\substack{t\ge p\\j_t=c}}m_t
              =\sum_{h\ge0}m_{i,r-d_i-2d_i h},
\]
since successive occurrences of $c$ have labels $r-2d_i h$.
The Cartan derivative follows from the degree of $X_{i,r}$ in
$P(G)$. Composing the horizontal action with the Chevalley
involution, we represent the negative simple generator by
$D_{e_b}$ and the Cartan generator by $-D_{h_b}$. The preceding
calculation gives their action on the normalized prefundamental
variables,
\begin{equation}\label{eq:char-ext-screen}
 \begin{aligned}
 \mathsf S^b X_{j,r}
   &=\mathbf 1_{b(j,r)=b} X_{j,r}
         \sum_{h\ge0}m_{j,r-d_j-2d_jh},\\
 \mathsf H^b X_{j,r}&=\mathbf 1_{b(j,r)=b} X_{j,r}.
 \end{aligned}
\end{equation}
These formulas define derivations on Laurent polynomials with
values in $\mathcal A_{\rm bd}$ by the Leibniz rule. The extended
screening $\mathsf S_i$ and the Cartan operator $\mathsf H_i$ are
the sums of $\mathsf S^b$ and $\mathsf H^b$, respectively, over
$b\in O_i$. Thus $\mathsf H_i$ counts the total exponent of the
variables $X_{i,r}$ in each monomial.

\smallskip\noindent
\textit{Action on series.}
To apply \eqref{eq:char-ext-screen} to the images of the other
minors, we must justify termwise differentiation. Fix an upper
bound $R$ on the spectral labels and take $b\in O_i$. On
$\mathcal A_{\le R}$
each term of the logarithmic derivative of a monomial under
$\mathsf S^b$ has weight $u\alpha_i$, where
$u=(r-d_i)/(2d_i)-h$ for some $r\le R$ and $h\ge0$.
Thus $u\le(R-d_i)/(2d_i)$ and $u\in(2d_i)^{-1}\Z$.
The largest new label is at most $R+1$, since each neighbor
contributes labels at most $r-d_i+n_{ij}-1$ and $n_{ij}\le3$.

Fix one of the finitely many fractional parts of $u$ and let
$u_0$ be the largest value with that fractional part allowed by
the bound. A monomial of weight $\nu\in\lambda-Q_+$ contributes
only weights in $\lambda+u_0\alpha_i-Q_+$. To contribute to
weight $\mu$ it must satisfy
$\mu-u_0\alpha_i\le\nu\le\lambda$. This interval is finite.
There are only finitely many monomials at each such weight,
and each contributes only finitely many terms of weight $\mu$.
The same argument applies above any fixed weight cutoff. Hence
$\mathsf S^b$ acts continuously from $\mathcal A_{\le R}$ to
$\mathcal A_{\le R+1}$. Applying the same finiteness argument
to products justifies the Leibniz rule. The Cartan operator
acts coefficientwise without changing any labels.
Each $\mathsf S^b$ has degree $-\alpha_b$ in $P(G)$.

\begin{theorem}[The horizontal action and extended screenings]\label{thm:char-horizontal}
On the principal localization, for every simple root label $b$,
\[
 \mathsf S^b\Phi=\Phi D_{e_b},\qquad
 \mathsf H^b\Phi=-\Phi D_{h_b}.
\]
The identities restrict to the regular ring with
$\Phi=\mathcal E_\sigma$. On the series ring $\mathcal A_{\rm bd}$
with spectral labels bounded above, the individual operators
represent the negative Borel subalgebra of $\mathfrak g$.
Their orbit sums represent the negative Borel subalgebra of
$^L\mathfrak a$.
\end{theorem}

\begin{proof}
The Cartan identity follows from the grading in
Subsection~\ref{sec:char-tail}. The calculation leading to
\eqref{eq:char-ext-screen} proves the screening identity on
each principal minor. By Lemma~\ref{lem:principal-torus-reconstruction}
it remains to check that termwise differentiation gives the
geometric derivative on the coordinates of $n_0$.

\smallskip\noindent
\textit{The negative Gauss factor.}
Differentiating $F_p=u_p t_p n_p$ along $F_p x_b(z)$ at $z=0$ gives
\[
 \Ad(n_p)e_b=(u_p t_p)^{-1}D_{e_b}(u_p t_p)
                  +(D_{e_b}n_p)n_p^{-1}.
\]
The two terms on the right belong to $\mathfrak b_+$ and
$\mathfrak n_-$, respectively. We compute the same projection
onto $\mathfrak n_-$ directly from the ordered product for $N_p$.

The sum $\pi_b(N_p)=\sum_{t>p,\,j_t=b}m_t$ starts at the first
occurrence of $b$ after the cut $p$. By \eqref{eq:char-ext-screen}
it is the logarithmic derivative under $\mathsf S^b$ of the variable
on the $b$-interval at this cut. All other interval variables at the
cut have derivative zero.

Consider the factor at position $t$ with $c=j_t$. If $b=c$, the
two intervals in the denominator of $m_t$ contribute logarithmic
derivatives with sum $\pi_b(N_{t-1})+\pi_b(N_t)=m_t+2\pi_b(N_t)$.
If $b$ is adjacent to $c$, only the interval for $b$ in the numerator
contributes, with logarithmic derivative $\pi_b(N_t)$. In all other
cases the derivative vanishes. Thus, with $\widehat A$ the Cartan
matrix of $G$,
\[
 \mathsf S^b m_t=-\delta_{bc}m_t^2-\widehat A_{bc}m_t\pi_b(N_t).
\]
For $y=y_c(m_t)$ the Chevalley relations give
\[
 \Ad(y)e_b=e_b-\delta_{bc}(m_t h_b+m_t^2 f_b),\qquad
 \Ad(y)h_b=h_b+\widehat A_{bc}m_t f_c .
\]
Using $(\mathsf S^b y)y^{-1}=(\mathsf S^b m_t)f_c$ and
$\pi_b(N_{t-1})=\pi_b(N_t)+\delta_{bc}m_t$, we obtain
\[
 \mathsf S^b y
 =y\bigl(e_b-\pi_b(N_t)h_b\bigr)
  -\bigl(e_b-\pi_b(N_{t-1})h_b\bigr)y .
\]

For $p'>p$ put $N_{p,p'}=\prod_{p<t\le p'}^{\longrightarrow}y_{j_t}(m_t)$.
In the Leibniz rule the terms at each interior cut cancel in pairs,
leaving
\[
 \mathsf S^b N_{p,p'}
 =N_{p,p'}\bigl(e_b-\pi_b(N_{p'})h_b\bigr)
   -\bigl(e_b-\pi_b(N_p)h_b\bigr)N_{p,p'} .
\]
Here $N_{p'}$ still contains all factors beyond $p'$. For fixed $p$
all entries of the partial products lie in a common $\mathcal A_{\le R}$. As
$p'\to\infty$, we have $N_{p,p'}\to N_p$ and $\pi_b(N_{p'})\to0$
by the weight estimates in Subsection~\ref{sec:char-tail}.
Continuity of $\mathsf S^b$ now gives
\[
 (\mathsf S^b N_p)N_p^{-1}=\Ad(N_p)e_b-e_b+\pi_b(N_p)h_b .
\]
The left side lies in $\mathfrak n_-$ because $N_p$ takes values
in $N_-$. Since $e_b-\pi_b(N_p)h_b$ lies in $\mathfrak b_+$,
comparison with the differentiated Gauss decomposition gives
$\mathsf S^b N_p=\Phi(D_{e_b}n_p)$ for every $p$, in particular
for $p=0$. This proves the intertwining identities.

\smallskip\noindent
\textit{The Borel relations.}
On $\mathcal D_V$ the assignment
$f_b\mapsto\mathsf S^b$, $h_b\mapsto\mathsf H^b$ is the differentiated
right action composed with the Chevalley involution. This proves the
Borel relations there, in particular on all Laurent polynomials in
$X$. Every word of length $l$ acts continuously from
$\mathcal A_{\le R}$ to $\mathcal A_{\le R+l}$. Truncating within
the same bound $R$ proves the relations on all of
$\mathcal A_{\rm bd}$. The simple roots in an orbit are orthogonal.
Their Chevalley sums generate the fixed Lie algebra with Cartan entry
$2\delta_{ij}-\#\{b\in O_i:b\sim c\}=C_{ji}$ for $c\in O_j$.
\end{proof}

In particular $[\mathsf H_i,\mathsf S_j]=-C_{ji}\mathsf S_j$
for all $i,j$, and
\[
 (\operatorname{ad}\mathsf S_i)^{1-C_{ji}}\mathsf S_j=0\quad(i\ne j).
\]
For example, under triality of $D_4$ the character type is $G_2$
with $(d_1,d_2)=(3,1)$. Since $C_{12}=-1$ and $C_{21}=-3$,
the relations are
\[
 (\operatorname{ad}\mathsf S_1)^4\mathsf S_2=0,\qquad
 (\operatorname{ad}\mathsf S_2)^2\mathsf S_1=0.
\]
The same relations hold on series involving both parities, with
a common upper bound on the spectral labels. Indeed, every
Laurent monomial factors into its two parity components. The
derivations on the two components commute, so the relations hold
on their products and hence, by continuity, on the series.

Intertwining on the negative Gauss factor also determines the
signs on the nonsimple root coordinates. In $\mathrm{SL}_3$, for example, put
$u=(N_p)_{21}$, $v'=(N_p)_{32}$ and $w=(N_p)_{31}$. The projection
formula in the proof becomes
$\mathsf S^b N_p=(N_p e_b N_p^{-1})_{\rm strictly\ lower}N_p$.
For $e_1=E_{12}$, $e_2=E_{23}$ this yields
\[
 \mathsf S^1v'=w,\qquad \mathsf S^2u=uv'-w,\qquad
 \mathsf S^1w=0,\qquad \mathsf S^2w=-v'w .
\]
Here $w$ uses precisely the ordered pairs of letters $2,1$
in the product after the cut.

We can now identify the embedding $\iota_i$ explicitly on the
character side. Write $Y_{i,s}=Y_{i,av^s}$ with $s=r-d_i$. Then $\mathsf S_i$ kills $Y_{j,t}$ for $j\ne i$ and
\[
 \mathsf S_iY_{i,s}=-Y_{i,s}m_{i,s},\qquad
 m_{i,s+2d_i}/m_{i,s}=A^+_{i,s+d_i}.
\]
The first formula follows by subtraction of two tails, since
$Y_{i,s}=X_{i,r-2d_i}/X_{i,r}$. In the second,
for $p=-C_{ij}>0$ and $l=-C_{ji}$, $d_i p=d_j l$. If $p=1$,
the neighbor quotient telescopes into $l$ inverse $Y_j$ factors at
spacing two. If $p>1$, then $l=1$ and $d_i=1$, so all but the
extreme $X_j$ factors cancel. The denominators give
$Y_{i,s}Y_{i,s+2d_i}$. Thus the elements $-m_{i,s}$ satisfy
the defining relations \eqref{alg:screening-target} of the
screening module. The first formula identifies the images of its
generators under the character map,
\[
 \Phi\big(\iota_i(s_{i,s})\big)=-m_{i,s}.
\]
Indeed, the logarithmic derivative of the corresponding Miura
ratio belongs to the principal localization. The map on the
screening module is injective on each component. Its relations
identify generators within each residue modulo $2d_i$ by units,
giving one free generator for each allowed residue. Their images
have distinct degrees $-\alpha_b$ over the Laurent ring of the $Y$-variables on this component,
since every $Y$ has degree zero in $P(G)$.

\subsection{The full action and its invariants}\label{sec:char-action}
In this subsection we extend the action of the negative Borel
subalgebra by differentiating the opposite simple root subgroups
of $G$. We then use the resulting action to characterize regular
functions and determine the invariant ring.

The full group acts on the space of universal $q$-Wronskians,
but a change of initial value can make a principal minor vanish.
Which functions in the localization remain regular everywhere?
We characterize them as the locally finite part for the Lie
algebra action, that is, the union of the finite-dimensional
$\mathfrak g$-submodules. We work on one spectral component $V$
and write
\[
 \mathcal T_V=\C[\chi^+_{i,r-d_i}:(i,r)\in V]
\]
for the image of the polynomial ring in the Steinberg parameters.

\Needspace{13\baselineskip}
\begin{theorem}[The full Lie algebra action and its invariants]\label{thm:char-action}
On the regular character image $\mathcal B_V$ and its principal
localization $\mathcal D_V$, set
\[
 \mathsf E^b=\Phi D_{f_b}\Phi^{-1},\qquad
 \mathsf E_i=\sum_{b\in O_i}\mathsf E^b .
\]
The operators $\mathsf E_i$ extend the action of
$\mathfrak b_-({}^L\mathfrak a)$ to $^L\mathfrak a$.
This is the restriction of the $\mathfrak g$-action given by
the individual operators $\mathsf E^b,\mathsf H^b,\mathsf S^b$.
The locally finite part of $\mathcal D_V$ for $\mathfrak g$
is exactly $\mathcal B_V$, and
\[
 \mathcal B_V^{\mathfrak g}=
 \mathcal B_V^{\mathfrak b_-(\mathfrak g)}=
 \mathcal D_V^{\mathfrak g}=\mathcal T_V .
\]
\end{theorem}

\begin{proof}
The Chevalley involution gives the Lie brackets, and the quotient
rule gives a Lie algebra action on the localization. We use
translations of rational functions in the ambient field, since
the principal chart need not be stable under the group.
Before localization the
frame and the Steinberg parameters give the ring
$\C[G]\otimes\C[\theta]$ with the action on the first factor.
It is locally finite. Transitivity and \eqref{eq:char-coefficients}
give the regular invariants. In a finite dimensional simple module
a vector of weight zero killed by all lowering operators can be
nonzero only in the trivial representation. This gives the Borel
assertion.

Let $U$ be a finite dimensional stable subspace of the localization.
It is stable under translation by $G$ in the function field.
Indeed, for a simple root subgroup, translation of a basis has Taylor
series at zero given by the exponential of its nilpotent infinitesimal
matrix on $U$. This polynomial identity holds rationally in the
parameter and hence for all translations, using the group law to
avoid any exceptional values. The root subgroups generate $G$.

Clear the finitely many denominators of a basis by one product of
principal minors. For every choice of the Steinberg parameters the
product is nonzero somewhere on the fiber. Each factor is nonzero
somewhere since its own cut can be the identity, and the fiber is
irreducible. The common regular locus of $U$ is translation invariant,
so it contains the entire fiber. This argument takes place over a
finite set of parameters containing all those in the basis and the
denominators. Regularity at all closed points there proves
$U\subset\mathcal B_V$. In particular every invariant belongs to
$\mathcal B_V$.
\end{proof}

For nonsimply laced $\mathfrak a$, Theorems~\ref{thm:char-horizontal}
and~\ref{thm:char-action} identify the orbit sums with the
restrictions of the ambient action along
\[
 \mathfrak b_-({}^L\mathfrak a)
 \ \subset\ {}^L\mathfrak a=(\operatorname{Lie}G)^\sigma
 \ \subset\ \mathfrak g .
\]
The common domains here are $\mathcal B_V$ and $\mathcal D_V$.
On the larger ring $\mathcal A_{\rm bd}$ the same Borel operators
still act. A choice of cut gives a full Lie algebra action there,
but its opposite root operators cannot restrict to the geometric
ones on $\mathcal B_V$ (Propositions~\ref{prop:char-extension}
and~\ref{prop:char-obstructions}).

On the principal chart $\mathsf E^b$ differentiates
$n_0\mapsto n_0y_b(t)$ and fixes every $X$. Since the inverse simple lift sends the lowest vector
to $e_bv_-$ for $b=b(i,r)$, the first reflected minor gives
\[
 P_{i,r}:=\mathsf S_i X_{i,r}=U_{s_i,i,r}.
\]
The simple root string and the longest Weyl group element give
\[
 \mathsf E_iP_{j,r}=\delta_{ij}X_{j,r},\qquad
 \mathsf S_iP_{i,r}=0,\qquad
 \mathsf S_j U_{w_0,i,r}=0 .
\]
Here the expanded longest word takes the lowest vector to a highest
one. Under the individual root operators, each $X_{i,r}$ generates
a fundamental module of $\mathfrak g$. Indeed the
matrix coefficient with a fixed nonzero covector at a free cut gives
a nonzero homomorphism from the simple module, with the action
twisted by the Chevalley involution. Hence iterated derivatives
of $X_{i,r}$ span the entire module, including its nonextremal
weight spaces.

For a nontrivial folding the fixed subgroup $K$ has more
invariants than $G$. The ring $\C[G]^K\otimes\C[\theta]$ strictly
contains $\C[\theta]$ since $G/K$ is affine of positive dimension
by reductivity of $K$. On the Laurent ring in the ratios
$Y_{i,av^{r-d_i}}=X_{i,r-2d_i}/X_{i,r}$ for $(i,r)\in V$, the
orbit screenings still have common kernel $\mathcal T_V$.
Indeed, every Laurent polynomial $f$ in these ratios has degree
zero in $P(G)$ and is killed by all $\mathsf E^b$. The terms
$\mathsf S^b f$ in $\mathsf S_i f$ have distinct degrees
$-\alpha_b$. Hence vanishing of all orbit screenings forces
$\mathfrak g$-invariance. Theorem~\ref{thm:char-action} now gives
the claim, in agreement with Proposition~\ref{alg:finite-character-kernel}
for $S_i^+$ on this component and with \cite[\S\S9--10]{Miura}.

\subsection{Comparison with bands in simply laced type}\label{sec:bands-screen}
In this subsection we express the horizontal action in the
coordinates of $(G,c)$-bands. We then identify the screening
operators with the lowering operators on the common coordinate
ring. The convention in Proposition~\ref{prop:external-untwisted-gluing}
reverses the labels. Here we keep them by using the inverse Coxeter word.

For $\sigma=1$ let $\kappa$ interchange $x_i(t)$ and $y_i(t)$
and invert $H$. The pinned matrices in \eqref{eq:elementary} give
$\kappa(z_i(t))=z_i(t)^{-1}$ and
$\kappa(\dot s_i^{-1})=\dot s_i$. Thus
\[
 B_s=\kappa(g_{-s}),\qquad
 B_sB_{s+1}^{-1}
   =\kappa\big((g_{-s-1}g_{-s}^{-1})^{-1}\big)\in\Sigma_{c^{-1}} .
\]
This is an isomorphism with the band space for the reversed word.
The height $-\epsilon_i$ there gives the label $2s+\epsilon_i$
in \cite[(41)--(42), (44)]{FL}. On $N_+HN_-$ the highest principal minor of
$\kappa(F)$ is $q_i(F)$, by evaluating the torus factor. Density
extends this equality to $G$, whence
\[
 q_i(g_{-s}\widehat w)
 =\dot\Delta_{\omega_i,w\omega_i}(B_s).
\]
In this formula $w$ is any Weyl element and the lifts on the left
are inverse simple lifts in word order. A right translation of
$g_k$ by $x$ is a right translation of $B_s$ by $\kappa(x)$.
Thus the lowering on the band is exactly our $\mathsf S_i$,
including its sign on the first companion.

The band identification in \cite[Remarks~10.14 and 11.1,
(119)--(120), Lemma~11.3 and Theorems~11.2 and 11.5]{KLLPW} uses
the opposite height, here $\epsilon_i$ up to a common shift. Its
row at $2s+\epsilon_i$ is $\phi_{\omega_i}B_s$. Thus the chamber
functions just computed identify the seed, and equivariance and
the Laurent realization identify the actions on the whole algebra.
In the additive spectral notation the substitution on generators
is $\Psi_{i,r}\mapsto X_{i,r}$ and
$Y_{i,r}=\Psi_{i,r-2}/\Psi_{i,r}\mapsto Y_{i,av^{r-1}}$
\cite[(40), (96)--(97) and Theorem~8.16]{KLLPW}.
Equivalently one can make the comparison entirely on chamber
functions, sending each $\dot\Delta_{\omega_i,w\omega_i}(B_s)$ to
$U_{w,i,2s+\epsilon_i}$. This compares the actions on the coordinate
algebras and requires no identification of completed categories.

\section{Rational kernels and Poisson brackets of fundamental characters}
\label{alg:kernels}

In this section we prove that the fundamental characters and their
lattice translates generate a Poisson subalgebra. We then use this
closure property to determine the delta-function terms in the
current bracket.

For the brackets of the Steinberg parameters we return to the
Laurent polynomials of Section~\ref{alg:setup}, with integer
spectral labels \(r\) on the variables \(Y_{i,r}\) and \(v\)
indeterminate. The calculation applies to both constructions,
including the untwisted fixed groups.

The same rational kernel enters two calculations. Its expansions
at zero and infinity give the lattice bracket, while its values on
Fourier modes enter the current bracket. We prove closure on the
lattice by specializing quantum characters and restricting invariant
functions. For currents, subtracting the pairing of the highest
monomials from each monomial pairing leaves a Laurent polynomial.

\subsection{From rational kernels to lattice Poisson brackets}

In this subsection we construct the two rational kernels from the
deformed Cartan matrices. We then define the lattice brackets using the half-sum of their expansions at zero and infinity. The Cartan
identities below determine the normalization and the finite
corrections to highest-monomial pairings.

For either construction, $D=\operatorname{diag}(d_i)$ and the
\emph{deformed Cartan matrices} are
\begin{align}
 C^+(z)_{ii}&=z^{d_i}+z^{-d_i},&
 C^+(z)_{ij}&=[C_{ij}]_z\quad(i\ne j),\label{alg:cartans}\\
 C^-(z)&=C+(z+z^{-1}-2)I,&
 [m]_z&=\frac{z^m-z^{-m}}{z-z^{-1}}.\notag
\end{align}
The associated \emph{Poisson kernels} are
\begin{equation}\label{alg:kernel-definitions}
 L^+=\operatorname{diag}(z^{d_i}-z^{-d_i}),\qquad
 L^-=(z-z^{-1})D,
 \qquad H^\pm=L^\pm(C^\pm)^{-1},\qquad K^\pm=L^\pm C^\pm.
\end{equation}
For a spectral monomial \(M=\prod_{a,r}Y_{a,r}^{m_{a,r}}\), we
encode its \emph{vector of exponents} by
\(\mathbf m(z)=\sum_{a,r}m_{a,r}z^r e_a\). The basis vector \(e_a\)
records the root and the power of \(z\) records the spectral label.
For the root monomial $A^\pm_{i,r}$ in
\eqref{alg:root-monomials}, this vector is \(z^r C^\pm(z)e_i\).

The entries of \(H\) determine the brackets of the \(Y\)-variables.
Since the exponent vectors of root monomials are shifted columns
of \(C(z)\), pairing two root monomials replaces \(H\) by
\(C^THC=K\). Here and below an omitted sign means that
\(C(z),L(z),H(z),K(z)\) all belong to the same construction.
The matrices \(H\) and \(K\) are symmetric and odd under
\(z\mapsto z^{-1}\). Indeed \(C(z)^TL(z)=L(z)C(z)\), while
\(C(z^{-1})=C(z)\) and \(L(z^{-1})=-L(z)\). In particular,
\begin{equation}\label{alg:cartan-identities}
 HC=L,\qquad C^TH=L,\qquad C^THC=K,
 \qquad H(1)=0.
\end{equation}
The last value is the regular value at $z=1$, because $C(1)$ is
the nonsingular finite Cartan matrix. A related Poisson bracket
on root monomials is realized in cluster \(X\)-coordinates in
\cite[Propositions~4.10 and~4.11]{InoueWeyl}.

We write $q_{\mathrm{FR}}$ and $t_{\mathrm{FR}}$ for the two
parameters of the deformed $W$-algebra \cite{FR}.
In the free-field realization, the limit $t_{\mathrm{FR}}\to1$
with $v=q_{\mathrm{FR}}$ gives the kernel $H^+$ of the
automorphism-twisted construction. The limit $q_{\mathrm{FR}}\to1$
with $v=t_{\mathrm{FR}}$ gives the kernel $H^-$ of the untwisted
construction \cite{FR,FHR}. The kernels agree in simply laced type.

For a rational function $R(z)$, $\iota_0R$ and $\iota_\infty R$
denote its Laurent expansions at zero and infinity.  The lattice
normalization is
\begin{equation}\label{alg:lattice-green}
 \Omega_{ij}(a)=[z^a]\frac{\iota_0H_{ij}(z)+\iota_\infty H_{ij}(z)}2,
 \qquad
 \{Y_{i,r},Y_{j,s}\}=\Omega_{ij}(s-r)Y_{i,r}Y_{j,s}.
\end{equation}
We take the coefficient of \(z^a\) in each expansion separately
and average the two numbers. The expansions need no common annulus
of convergence. Because \(H\) is symmetric and odd under inversion, interchanging
the two labels interchanges the expansions and changes the sign.
A bracket of the form $\{X_p,X_q\}=\Lambda_{pq}X_pX_q$ in torus
coordinates is called \emph{log-canonical} when the skew-symmetric
matrix $\Lambda$ is constant. We call $\Lambda$ the
\emph{logarithmic matrix} of the bracket. In
\eqref{alg:lattice-green} its entries are $\Omega_{ij}(s-r)$,
so the Jacobi identity holds.

The Poisson bracket of variables in different spectral components is zero.
Indeed, put \(E=\diag((-1)^{\xi_i})\) and
\(P_\ell=\diag((-1)^{\ell_i^\pm})\). The congruences for the
screening relations in Section~\ref{alg:setup} and the entries
in \eqref{alg:cartans} give
\[
 C(-z)=E C(z) E P_\ell,\qquad L(-z)=L(z)P_\ell.
\]
Since \(H=LC^{-1}\), we obtain \(H(-z)=E H(z) E\). In each
expansion the coefficient of \(z^a\) in \(H_{ij}\) therefore
vanishes unless \(a\equiv\xi_j-\xi_i\pmod 2\). The same holds for
\(\Omega_{ij}(a)\) in \eqref{alg:lattice-green}.

\subsection{Restriction of invariant functions to the fixed subtorus}

In this subsection we restrict invariant functions on the Laurent
torus of the simply laced seed to the subtorus fixed by the diagram
automorphism. We compute the orbit factors in the restricted
bracket and in exchange compatibility, and then verify
that the Steinberg parameters of the simply laced group
restrict to those of the fixed group.

For an admissible folding of order $d$, the vertex orbits are
$O_i$, with $s_i=|O_i|$. The orbit-incidence matrix and the diagonal
matrix of orbit sizes are $P_{ai}=\mathbf1_{a\in O_i}$ and
$S_0=P^TP=\operatorname{diag}(s_i)$.  The fixed-group symmetrizer
is $D=dS_0^{-1}$.  The following elementary restriction calculation
also fixes the scalar normalization.

\begin{lemma}\label{alg:invariant-restriction}
Let a group \(\Gamma\) of order \(d\) permute the coordinates of
a Laurent torus \(\widetilde T\) and preserve its logarithmic
Poisson matrix \(\widetilde\Lambda\). Restriction
\(\C[\widetilde T]^\Gamma\to\C[\widetilde T^\Gamma]\) is
surjective and its kernel is a Poisson ideal in
\(\C[\widetilde T]^\Gamma\). Multiplying the ambient bracket by
\(d\) gives the following logarithmic matrix on the fixed torus, with
\(P\) and \(S_0\) formed from the coordinate orbits as above.
\begin{equation}\label{alg:averaged-bracket}
 \Lambda^-=dS_0^{-1}P^T\widetilde\Lambda P S_0^{-1}.
\end{equation}
\end{lemma}

\begin{proof}
At a fixed point the logarithmic derivatives of an invariant
function $F$ agree on each orbit. Varying $Q_i$ varies all $s_i$
ambient coordinates together, so the chain rule gives
\[
 \left.\frac{\partial F}{\partial\log\widetilde Q_a}\right|_{\mathrm{fixed}}
 =\frac1{s_i}\frac{\partial(F|_{\mathrm{fixed}})}{\partial\log Q_i}
 \quad(a\in O_i).
\]
The derivatives in the two arguments supply the two factors
$S_0^{-1}$ in \eqref{alg:averaged-bracket}. Thus the restricted
bracket depends only on the restrictions of the functions, and the
kernel is a Poisson ideal. Orbit averages of $\widetilde Q_a$ and
$\widetilde Q_a^{-1}$ lift $Q_i$ and $Q_i^{-1}$, proving
surjectivity. The same argument applies on an infinite lattice
because each function involves finitely many coordinates.
\end{proof}

It is essential to choose lifts invariant under the diagram
automorphism. In the entire ambient
Laurent ring the ideal equating the variables in an orbit need
not be Poisson.

Here $\widetilde C(z)$ denotes the deformed Cartan matrix of the simply
laced root system. Counting the neighbors of a fixed vertex in each
orbit gives
\[
 \widetilde C(z)P=P C^-(z)^T,
 \qquad C^-(z)^TS_0^{-1}=S_0^{-1}C^-(z).
\]
Consequently
\begin{equation}\label{alg:folded-kernel}
 dS_0^{-1}P^T\bigl((z-z^{-1})\widetilde C(z)^{-1}\bigr)P S_0^{-1}
 =(z-z^{-1})D C^-(z)^{-1}=H^-(z).
\end{equation}
Here the transpose reflects the fixed-group root datum. The
factor \(d\) converts \(S_0^{-1}\) into the symmetrizer \(D\).
For example, in the automorphism-twisted construction for
\(D_4\) with triality, label \(1\) denotes the sum of the three
outer roots. For the fixed group \(G_2\), label \(1\) denotes
the root at the central vertex and label \(2\) the restriction
of any outer root. Thus \(S_0=\diag(1,3)\) in the fixed-group
order, and \(3S_0^{-1}=\diag(3,1)\).

For a one-step Miura ratio the two minor labels differ from
their midpoint by \(\pm1\). Passing from the minors to their
ratios multiplies the rational symbol by
\((z-z^{-1})(z^{-1}-z)=-(z-z^{-1})^2\).
Applying the same restriction calculation to the symbol
\(-\widetilde C(z)^{-1}/(z-z^{-1})\) for the simply laced
principal minors therefore gives
\[
 -\frac{H^-(z)}{(z-z^{-1})^2}
   =-\frac{D C^-(z)^{-1}}{z-z^{-1}} .
\]

How does folding affect compatibility with mutation? Let
$B=(b_{ik})$ be the extended exchange matrix of a seed, and
let $M_+$ and $M_-$ be the two monomials in
\eqref{eq:iva-mutation}, in the order displayed. Their ratio
is $M_+/M_-=\prod_i x_i^{b_{ik}}$. For a log-canonical
bracket with matrix $\Lambda$ we have
\[
 \{M_+/M_-,x_j\}=(B^T\Lambda)_{kj}(M_+/M_-)x_j.
\]
We call the bracket \emph{compatible} with the seed if, for
every mutable $k$, the ratio has zero bracket with each unchanged
coordinate $x_j$ and $(B^T\Lambda)_{kk}>0$. The positive diagonal
matrix with entries $(B^T\Lambda)_{kk}$ is the
\emph{compatibility diagonal}.

Folding retains every row of each mutable exchange column, including
its boundary rows. If $P_R,P_M$ are the row
and column orbit-incidence matrices, then
$S_R=P_R^TP_R$ and $S_M=P_M^TP_M$ are the corresponding
diagonal matrices of orbit sizes. We choose the sign for which
the compatibility diagonal is positive. For the principal seed,
identifying vertices by their minors gives \(B^-=-B_G\), with
\(B_G\) as in \eqref{eq:ordinary-matrix}. In this convention the
row-orbit identities are
\[
 B^-=P_R^T\widetilde B P_M S_M^{-1},\qquad
 \widetilde B P_M=P_R S_R^{-1}B^-S_M.
\]
If the simply laced bracket has compatibility diagonal equal
to the identity, so that $\widetilde B^T\widetilde\Lambda=E_M$,
then
\begin{equation}\label{alg:folded-compatibility}
 (B^-)^T\Lambda^-=dS_M^{-1}E_M^-.
\end{equation}
Here $E_M$ and $E_M^-$ act as the identity on the retained mutable
indices and vanish on frozen indices. The formula follows by
substituting the intertwining identity into
\eqref{alg:averaged-bracket}.

For orbit mutation to descend by this calculation, we use
arrow-free orbits with entries of one sign between any two
relevant orbits. The mutations within an orbit then commute, and
taking positive and negative parts commutes with summation over
orbits in both the exchange and matrix-mutation formulas.

We also need to identify the section coordinates after restriction.
The pinned embedding of the fixed group satisfies
\[
 \iota(z_i(t))=\prod_{a\in O_i}\widetilde z_a(t).
\]
For invertible \(t\) the same identity holds for \(P_i(t)\)
by \eqref{eq:elementary}. The factors within each orbit commute.
Thus the embedded gauge takes the ambient Miura sequence on the
fixed locus to Steinberg form with $\widetilde\theta_a=\theta_i$
for $a\in O_i$. Uniqueness in Theorem~\ref{thm:normalization-input}
gives $\widetilde T_a|_{\mathrm{fixed}}=T_i$.
By Corollary~\ref{alg:upper-input}, each element of the decorated
coordinate ring for the fixed group has a regular lift. Averaging this lift
makes it invariant. For regular brackets, agreement on the dense
cluster torus of the principal seed therefore determines the
restriction on the entire decorated coordinate ring.

\subsection{Polynomial Poisson brackets of Steinberg parameters}

In this subsection we prove that the Poisson bracket of two
fundamental characters is a polynomial in fundamental characters
and their shifts. We specialize the quantum character algebra for
the automorphism-twisted construction. For the untwisted construction
we then restrict invariant functions to the subtorus fixed by
the diagram automorphism.

On a chosen spectral component, the
polynomial algebra generated by the Steinberg parameters is
\[
 \mathcal W_{\mathrm{lattice}}^\pm
   =\C[T_{i,r}:(i,r)\in\widehat J_\varepsilon]
   =\bigcap_i\ker(S_i^\pm|_{\mathcal Y_\varepsilon}).
\]
The equality is Theorem~\ref{alg:character-input}.

For the automorphism-twisted construction, the skew pairing
of two finitely supported integral columns \(\alpha,\beta\)
on this component is
\[
 \Omega(\alpha,\beta)=
 \sum_{(i,r),(j,t)}\alpha_{i,r}\beta_{j,t}\Omega_{ij}(t-r).
\]
To see why \(2\Omega(\alpha,\beta)\) is integral, write
\[
 C^+(z)\diag(z^{d_i})=I+P(z).
\]
By \eqref{alg:cartans} each diagonal entry of \(P(z)\) is
\(z^{2d_i}\). For \(i\ne j\) with \(C_{ij}<0\) we have
\(-C_{ij}\le d_j\) in finite type, so the powers of \(z\) in
\(z^{d_j}[C_{ij}]_z\) are all positive. Thus
\(P(z)\) has entries in \(z\Z[z]\). Expanding \((I+P(z))^{-1}\)
at zero shows that the coefficients
\(h_{ij}(a)=[z^a]\iota_0 H^+_{ij}(z)\) are integers. Oddness under
inversion gives
\[
 2\Omega_{ij}(a)=h_{ij}(a)-h_{ij}(-a)\in\Z .
\]

The \emph{quantum Laurent algebra} \(\mathcal Y_s\) has a basis
\(\mathbf Y^\alpha\) over \(\C[s^{\pm1}]\), with product
\begin{equation}\label{alg:quantum-torus-normalization}
 \mathbf Y^\alpha\mathbf Y^\beta
      =s^{-2\Omega(\alpha,\beta)}\mathbf Y^{\alpha+\beta}.
\end{equation}
Specialization at \(s=1\) identifies \(\mathbf Y^\alpha\)
with the commutative Laurent monomial \(Y^\alpha\).
Before specialization the generators satisfy
\[
 \mathbf Y_{i,r}\mathbf Y_{j,t}
   =s^{-4\Omega_{ij}(t-r)}\mathbf Y_{j,t}\mathbf Y_{i,r}.
\]

\begin{citedresult}[Quantum-character specialization]
\label{alg:quantum-character-input}
For every finite-type Cartan datum in the automorphism-twisted construction, the algebra
\(\mathcal Y_s\) contains a \(\C[s^{\pm1}]\)-subalgebra
\(\mathcal K_s\) with a basis \(E_s(m)\) indexed by the dominant
monomials \(m=\prod_{i,r}Y_{i,r}^{u_{i,r}}\), where
\(u_{i,r}\geq0\) and the support is finite. Each \(E_s(m)\) is a
Laurent polynomial in the quantum torus \(\mathcal Y_s\) and
specializes to
\[
 E_s(m)|_{s=1}=\prod_{i,r}(\chi^+_{i,r})^{u_{i,r}}.
\]
These specialized elements form a basis of
\(\mathcal W_{\mathrm{lattice}}^+\). Their highest monomial is \(m\), with
coefficient \(1\), and every remaining monomial is obtained from
\(m\) by multiplication by inverse root monomials of the automorphism-twisted construction.
\end{citedresult}

For this standard basis of quantum characters and its specialization we use
\cite{Hernandez} and
\cite[Definition~3.2, Theorem~3.6, and (3.6)]{FHOO}.
The quantization parameter in the latter reference is \(t=s^2\)
in our convention. If
\((C^+(z)^{-1})_{ij}=\sum_n\widetilde c_{ij}(n)z^n\) at zero,
then \(h_{ij}(n)=\widetilde c_{ij}(n-d_i)-\widetilde c_{ij}(n+d_i)\).
The torus commutation exponent in that reference is
\(h_{ij}(-a)-h_{ij}(a)=-2\Omega_{ij}(a)\) for \(t\), and is
therefore \(-4\Omega_{ij}(a)\) for \(s\), as in
\eqref{alg:quantum-torus-normalization}.

The commutator of two quantum characters vanishes at \(s=1\).
To compute the Poisson bracket we must divide this commutator
by \(s-1\) inside the quantum character algebra before specializing.
The next lemma justifies this division.

\begin{lemma}\label{alg:character-specialization-kernel}
The inclusion \(\mathcal K_s\subset\mathcal Y_s\) satisfies
\[
 \mathcal K_s\cap(s-1)\mathcal Y_s=(s-1)\mathcal K_s.
\]
\end{lemma}

\begin{proof}
Every element of \(\mathcal K_s\cap(s-1)\mathcal Y_s\) has a
unique finite expansion \(\sum_m a_m(s)E_s(m)\), with
\(a_m(s)\in\C[s^{\pm1}]\). It specializes to zero in the Laurent
ring. By the linear independence in
Proposition~\ref{alg:quantum-character-input}, every \(a_m(1)\)
vanishes. Thus we can divide each coefficient by \(s-1\) while
remaining in \(\mathcal K_s\). The reverse inclusion follows from
\(\mathcal K_s\subset\mathcal Y_s\).
\end{proof}

\begin{proposition}[Polynomial Poisson brackets of Steinberg parameters]
\label{alg:character-poisson}
For either construction and either spectral component
\(\widehat J_\varepsilon\), the algebra
\(\mathcal W_{\mathrm{lattice}}^\pm\) is closed under the Poisson
bracket \eqref{alg:lattice-green}. Explicitly, for
\((i,r),(j,t)\in\widehat J_\varepsilon\),
\[
 \{T_{i,r},T_{j,t}\}
   \in\C[T_{a,b}:(a,b)\in\widehat J_\varepsilon].
\]
Under the Miura substitution \eqref{alg:miura-ratios}, the bracket
\(\{\theta_{i,k},\theta_{j,l}\}\) is therefore a polynomial in
finitely many Steinberg parameters \(\theta_{a,m}\). In particular,
no denominators in principal minors remain.
\end{proposition}

\begin{proof}
For \(f,g\in\mathcal W_{\mathrm{lattice}}^+\),
Proposition~\ref{alg:quantum-character-input} provides lifts
\(\widetilde f,\widetilde g\in\mathcal K_s\). Their commutator
lies in \(\mathcal K_s\) and specializes to zero in the commutative
Laurent ring. By Lemma~\ref{alg:character-specialization-kernel},
the quotient \([\widetilde f,\widetilde g]/(s-1)\) still belongs
to \(\mathcal K_s\). The value of this quotient at \(s=1\)
is independent of the lifts \(\widetilde f,\widetilde g\), since changing either lift by a multiple of \(s-1\) adds a
commutator to the quotient. The factor \(-1/4\) compensates for
the exponent in \eqref{alg:quantum-torus-normalization}. Indeed,
on the Laurent generators we obtain
\[
 -\frac14\left.
 \frac{[\mathbf Y_{i,r},\mathbf Y_{j,t}]}{s-1}\right|_{s=1}
   =\Omega_{ij}(t-r)Y_{i,r}Y_{j,t}.
\]
The Leibniz rule identifies this specialization with
\eqref{alg:lattice-green} on all Laurent polynomials. Its value on
\(f,g\) is therefore in \(\mathcal W_{\mathrm{lattice}}^+\).

For the untwisted construction, expand each simple reflection
in the chosen Coxeter word into the commuting reflections of its
orbit. Adjacent ambient vertices then occur in the order of their
orbits. We can therefore take \(\widetilde\xi_a=\xi_i\) for
\(a\in O_i\), since these heights decrease by one along every
edge in the chosen order. The diagram automorphism preserves
each spectral component.

The pinned embedding sends \(z_i(t)\) to
\(\prod_{a\in O_i}\widetilde z_a(t)\), so the restriction
calculation above gives
\(\widetilde T_{a,r}|_{\mathrm{fixed}}=T_{i,r}\) for \(a\in O_i\). Thus each \(T_{i,r}\) lifts to the
orbit average of these characters in the same component.
The simply laced case gives a polynomial in ambient characters
for the bracket of two such averages. By
Lemma~\ref{alg:invariant-restriction} and \eqref{alg:folded-kernel},
multiplying this bracket by the order \(d\) of the diagram
automorphism and restricting gives the untwisted bracket. Each character in the polynomial restricts
to a folded character in the chosen component, proving closure.
\end{proof}

\subsection{Polynomial coefficients of the contact terms in the current bracket}\label{subsec:finite-contact}

In this subsection we compute the coefficients of the
delta-function terms in the current bracket, called \emph{contact
terms}. We first prove a polynomial identity on the lattice.
We then evaluate it on currents and establish uniqueness of the
coefficients.

Write \(T_i=T_{i,0}\). For a Laurent monomial \(M\), let \(M(u)\)
denote its value under \(Y_{a,r}\mapsto Y_a(v^ru)\). This sends
\(T_i\) to \(T_i(u)\). We first work with the independent lattice
variables, so no products of infinite series are needed.

The symbols $C,L,H,K$ now refer to one of the two constructions,
and $L_i(z)=L(z)_{ii}$. If $M$ is a monomial of
$T_i$, its vector of exponents has the form
$\mathbf m(z)=e_i-C(z)\mathbf a(z)$ with
$\mathbf a(z)\in\mathbb Z_{\ge0}[z,z^{-1}]^J$. The coefficients
of $\mathbf a$ count the inverse root monomials multiplying the
highest monomial. For a monomial $N$ of $T_j$ we likewise write
$\mathbf n(z)=e_j-C(z)\mathbf b(z)$. Using
$C^TH=HC=L$ and $C^THC=K$ gives
\begin{align}
 \mathbf m(z^{-1})^TH(z)\mathbf n(z)
 &=H_{ij}(z)+F_{M,N}(z),\label{alg:contact-symbol}\\
 F_{M,N}(z)
 &=-L_j(z)a_j(z^{-1})-L_i(z)b_i(z)
   +\mathbf a(z^{-1})^TK(z)\mathbf b(z).\notag
\end{align}
Thus the only term that can have a denominator is the pairing
$H_{ij}$ of the highest monomials. The correction is a Laurent
polynomial and vanishes at \(z=1\).

Write \(T_i=\sum_M c_MM\) and \(T_j=\sum_N c_NN\).
Let \(\tau_b\) translate spectral labels by \(b\), so that
\(\tau_b(Y_{a,r})=Y_{a,r+b}\). For each \(s\in\Z\) define
the lattice coefficient
\[
 \mathsf R_{ij,s}=\sum_{M,N}c_Mc_N[z^s]F_{M,N}(z)\,M\,\tau_{-s}(N).
\]
Under the substitution into currents this becomes
\begin{equation}\label{alg:contact-formula}
 R_{ij,s}(u)=\sum_{M,N}c_Mc_N[z^s]F_{M,N}(z)
                   M(u)N(v^{-s}u).
\end{equation}
We write \(\delta(x)=\sum_{n\in\Z}x^n\) for the formal delta series.

\begin{proposition}[Polynomial coefficients of the contact terms]
\label{alg:finite-contacts}
For either construction the contact terms have the following
properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Polynomial coefficients and finite support in \(s\).}
Each \(\mathsf R_{ij,s}\) is a polynomial in finitely many
\(T_{a,r}\), and only finitely many \(s\) contribute. Consequently,
whenever evaluation is defined, \(R_{ij,s}(u)\) is a polynomial
in finitely many shifted fundamental currents \(T_a(v^ru)\).

\item \emph{Current bracket.}
Let the \(Y_i(u)\) be invertible currents in a topological Poisson
algebra in which the logarithmic modes
\(y_i[n]=[u^{-n}]\log Y_i(u)\) exist, all \(H_{ij}(v^n)\) are
defined and the indicated products converge coefficientwise.
Suppose that the bracket is continuous and
\(\{y_i[n],y_j[m]\}=H_{ij}(v^n)\delta_{n,-m}\).
With \(\mathcal H_{ij}(x)=\sum_{n\in\Z}H_{ij}(v^n)x^n\), we have
\begin{equation}\label{alg:current-exchange}
 \{T_i(u),T_j(w)\}
 =\mathcal H_{ij}(w/u)T_i(u)T_j(w)
       +\sum_s\delta(v^sw/u)R_{ij,s}(u).
\end{equation}

\item \emph{Uniqueness.}
Assume in addition that \(v^s-v^{s'}\) is a unit for every pair
of distinct shifts under consideration. This holds over a field
when \(v\) has infinite multiplicative order. With the rational
kernel fixed, the coefficients \(R_{ij,s}\) are then unique and
satisfy \(R_{ij,s}(u)=-R_{ji,-s}(v^{-s}u)\).
\end{enumerate}
\end{proposition}

\begin{proof}
We first work in the Laurent polynomial ring \(\mathcal Y\).
The order of the exponents in \eqref{alg:lattice-green} reverses
the argument of the symbol. Since $H(z^{-1})=-H(z)$, the
monomial pairing now uses
$\mathbf m(z)^TH(z)\mathbf n(z^{-1})
=H_{ij}(z)-F_{M,N}(z^{-1})$. The two Laurent expansions of the
correction coincide. Hence its coefficient at separation $-s$
enters the lattice bracket with a minus sign. Summing over the
monomials gives
\begin{equation}\label{alg:lattice-contact-bridge}
 \mathsf R_{ij,s}
 =\Omega_{ij}(-s)T_{i,0}T_{j,-s}
      -\{T_{i,0},T_{j,-s}\}_{\mathrm{lattice}}.
\end{equation}
The bracket between the two spectral components vanishes by the parity
calculation following \eqref{alg:lattice-green}. Hence
Proposition~\ref{alg:character-poisson} gives polynomiality of
the right side on the full lattice, even if the two labels lie
in different components. There are only finitely many pairs of
monomials, and each correction \(F_{M,N}\) is a Laurent polynomial.
Thus only finitely many \(s\) occur. Evaluating this finite
identity on currents gives \eqref{alg:contact-formula} as a
polynomial in shifted fundamental currents.

For indeterminate \(v\) the evaluations \(H_{ij}(v^n)\) in
part~\textup{(ii)} are defined for every \(n\). Indeed,
\(C^\pm(1)=C\) has nonzero determinant, and for \(n\ne0\)
the substitution \(z\mapsto v^n\) is injective on Laurent
polynomials. For a scalar specialization of \(v\), the
hypothesis on these evaluations remains in force.

In mode \(n\) a shift \(u\mapsto v^ru\) contributes \(v^{-rn}\) in the first argument. The paired mode
\(-n\) contributes the opposite exponent in the second. The
logarithmic bracket of \(M(u)\) and \(N(w)\) therefore has the
symbol on the left of \eqref{alg:contact-symbol}. Each power
\(z^s\) in the correction gives the series
\(\sum_n v^{sn}(w/u)^n=\delta(v^sw/u)\). Multiplication by this
delta replaces \(N(w)\) by \(N(v^{-s}u)\). Summing over \(M,N\)
gives \eqref{alg:current-exchange}.

For uniqueness, let \(\Delta R_s(u)\) be the difference between
two proposed coefficients for the same kernel and let \(m\) be
the number of distinct shifts in the two expressions together.
Subtracting the two brackets, taking the coefficient of \(w^n\)
and multiplying by \(u^n\) gives
\[
 \sum_s v^{sn}\Delta R_s(u)=0,\qquad 0\le n<m .
\]
The Vandermonde determinant for the nodes \(v^s\) is a product
of units by part~\textup{(iii)}. Hence every \(\Delta R_s(u)\)
vanishes. Interchanging the currents and using skew-symmetry
now gives the stated relation between the coefficients.
\end{proof}

\Needspace{15\baselineskip}
\begin{example}\label{alg:rank-one}
In type \(A_1\) take \(\xi_1=0\). Then
\[
 H(z)=\frac{z-z^{-1}}{z+z^{-1}},\qquad
 T(u)=Y(u)+Y(v^2u)^{-1}.
\]
With \(Y(u)\) first and \(Y(v^2u)^{-1}\) second, and the same
order for the two monomials in \(w\), the matrix of corrections
in \eqref{alg:contact-symbol} is
\[
 \begin{pmatrix}0&1-z^2\\ z^{-2}-1&0\end{pmatrix}.
\]
The two terms at \(s=0\) cancel, so
\[
 \{T(u),T(w)\}
 =\mathcal H(w/u)T(u)T(w)
       +\delta(v^{-2}w/u)-\delta(v^2w/u).
\]
On the backward lattice of independent coefficient variables,
$\theta_k=T_{-2k}$ obeys
$\{\theta_k,\theta_{k+1}\}=1-\theta_k\theta_{k+1}$.
These signs use the same normalization as
\eqref{alg:lattice-green}.
\end{example}

The bracket of consecutive Steinberg parameters in this example
has a direct interpretation in the principal seed. With the
indexing of \eqref{alg:miura-ratios}, the two successive
mutations at $k$ and $k+1$ in Subsection~\ref{subsec:cluster-mutation}
give $\theta_k$ and $X_k=\theta_k\theta_{k+1}-1$. Thus
\[
 \{\theta_k,\theta_{k+1}\}=-X_k.
\]

\section{The canonical Poisson structure on universal \texorpdfstring{$q$}{q}-Wronskians}
\label{alg:canonical-section}

In this section we explain how compatibility preserves the
log-canonical form of the bracket under mutation. We then extend the
bracket from the principal minors to the full seed, prove regularity
and classify the compatible forms with a fixed diagonal.

The brackets computed in Section~\ref{alg:kernels} determine how a
Hamiltonian in the Steinberg parameters changes the coefficients of
the difference equation. How does it change the initial group
element? To answer this question we need a bracket on the full
coordinate ring.

The principal minors provide an intermediate step. We first ask
whether prescribing their pairwise brackets determines a bracket
on the full seed. For a fixed compatibility diagonal,
Theorem~\ref{alg:principal-extension} gives a unique extension.
We then compute the principal brackets that recover the Miura
bracket of Section~\ref{alg:kernels}. Regularity of the extension
will follow from the description of the full coordinate ring as
an upper cluster algebra.

\subsection{Extending compatible Poisson brackets from the principal to the full seed}

In this subsection we first examine a single mutation. We then
extend a compatible bracket by enlarging a finite interval of the
word one letter at a time, keeping the compatibility diagonal fixed.

How does compatibility ensure that the bracket remains
log-canonical after mutation? We write $A=(a_{ik})$ for
the extended exchange matrix and suppose that
$\{x_i,x_j\}=\Lambda_{ij}x_ix_j$ with $\Lambda$ constant.
A mutation at $k$ changes only $x_k$. For the bracket to remain
log-canonical, the ratio $\{x'_k,x_j\}/(x'_kx_j)$ must be
constant for every $j\ne k$.

Writing the exchange as $x_kx'_k=M_++M_-$, we have
\[
 M_\pm=\prod_i x_i^{[\pm a_{ik}]_+},\qquad
 \{M_\pm,x_j\}=c_\pm M_\pm x_j,\qquad
 c_\pm=\sum_i[\pm a_{ik}]_+\Lambda_{ij}.
\]
The Leibniz rule gives
\[
 \frac{\{x'_k,x_j\}}{x'_kx_j}
 =\frac{c_+M_++c_-M_-}{M_++M_-}-\Lambda_{kj},
 \qquad c_+-c_-=(A^T\Lambda)_{kj}.
\]
Compatibility gives $(A^T\Lambda)_{kj}=0$ for $j\ne k$, so
$c_+=c_-$ and the new logarithmic coefficient is the constant
$c_+-\Lambda_{kj}$.
For example, in $Q_k\theta_k=Q_{k+1}+Q_{k-1}$ the two coefficients
are $\Lambda_{k+1,j}$ and $\Lambda_{k-1,j}$. Their equality
ensures that $\{\theta_k,Q_j\}$ is a constant multiple of
$\theta_kQ_j$ for each $j\ne k$.

At $j=k$ the calculation imposes no condition, since $x_k$
leaves the cluster. We prescribe the remaining entries
$(A^T\Lambda)_{kk}=\Delta_{kk}>0$ to fix the normalization.
If $\iota$ is the inclusion matrix of the mutable indices into the
full vertex set, $\iota^T$ selects the mutable coordinates, as
$E_M$ does in \eqref{alg:folded-compatibility}. The compatibility
equation is therefore
\[
 A^T\Lambda=\Delta \iota^T,\qquad\text{or equivalently}\qquad
 \Lambda A=-\iota\Delta.
\]
The finite case with $A$ of full column rank is treated in
\cite[Theorem~1.4]{GSVPoisson}, with the transposed convention
for the exchange matrix. When $A$ is locally finite and all
vertices are mutable, the bracket remains log-canonical after
each single mutation precisely when $\Lambda A$ is diagonal
\cite[Theorem~3.2(i)]{InoueNakanishi}.

To extend the bracket, we restrict the signed word to a finite
interval. Root intervals crossing its cuts give frozen variables,
so every mutable exchange column remains complete. Moving a cut
past one letter makes an old boundary variable mutable and
supplies a new frozen one. We must determine the brackets of this
new variable with the old ones. Throughout this section $\Delta$
skew-symmetrizes the mutable block on the left at each enlargement.

In the valued case we use $B^-=-B_G$ on the principal side, as in
\eqref{alg:folded-compatibility}. With this choice the principal
and full exchange columns agree on a common positive interval.
Reversing the matrix would also reverse the sign of $A^T\Lambda$.

\begin{lemma}\label{alg:boundary-extension}
We start with a compatible pair $(A,\Lambda_0)$, so that
$\Lambda_0A=-\iota\Delta_1$. We adjoin $k$ new frozen vertices
and make $k$ previously frozen vertices mutable. The columns of $J$
are the coordinate vectors of these previously frozen vertices in
the old vertex set, in the order of the new mutable columns.
If the enlarged matrix is
\[
 \widetilde B=\begin{pmatrix}A&C\\0&E\end{pmatrix},
 \qquad E\in GL_k(\mathbb Q),
\]
and its principal part is skew-symmetrized on the left by
$\operatorname{diag}(\Delta_1,\Delta_2)$, there is exactly one
compatible skew extension of $\Lambda_0$, namely
\begin{align}
 Z&=-(\Lambda_0C+J\Delta_2)E^{-1},\notag\\
 Q&=E^{-T}(C^T\Lambda_0C-\Delta_2J^TC)E^{-1},\label{alg:boundary-formula}\\
 \Lambda&=\begin{pmatrix}\Lambda_0&Z\\-Z^T&Q\end{pmatrix}.\notag
\end{align}
If \(\Lambda_0,C,\Delta_2\) have integral entries and \(E\) is
unimodular, the extension is integral.
\end{lemma}

\begin{proof}
We solve separately for the old and newly mutable columns. The
inclusion of the mutable vertices is
$\widetilde \iota=\left(\begin{smallmatrix}\iota&J\\0&0\end{smallmatrix}\right)$.
Multiplication by the two column blocks gives
\[
 \Lambda\widetilde B=
 \begin{pmatrix}
  \Lambda_0A&\Lambda_0C+ZE\\
  -Z^TA&-Z^TC+QE
 \end{pmatrix}.
\]
In the newly mutable columns, the upper block gives
$\Lambda_0C+ZE=-J\Delta_2$, which determines $Z$ since $E$ is
invertible. The lower block then gives $QE=Z^TC$, yielding
\eqref{alg:boundary-formula}. Since $\Delta_2J^TC$ is skew, so
is $Q$. For the old columns we have
\[
 Z^TA=-E^{-T}(C^T\iota\Delta_1+\Delta_2J^TA)=0.
\]
The two terms in parentheses cancel because they come from
opposite blocks of the skew-symmetrized principal matrix. This
verifies the remaining compatibility equations. If $E$ is
unimodular, both inverses in \eqref{alg:boundary-formula} are
integral, proving the last assertion.
\end{proof}

In a finite signed subword the intervals crossing either cut are
frozen. An internal interval has both endpoints between the cuts.
The rows of the same root meeting its exchange column come from
the preceding and following intervals. For adjacent roots, the
intervals may cross or one may contain the other, as in
\eqref{eq:fr-signed-matrix} and \eqref{eq:ordinary-fr-signed-matrix}.
Thus every contributing interval is either internal or retained
at a boundary.
Moving the right cut past a letter of root $a$ closes the old
boundary interval with label $a$ and starts a new one. The
new interval starts after every formerly internal interval ends,
so its row is zero in all the old mutable columns. In the column
just made mutable, that row has the signed successor entry $\pm1$.
The same argument applies at the left cut with the order reversed.
For each simple-root label, distinct incoming and outgoing boundary
intervals remain distinct under enlargement. Thus
Lemma~\ref{alg:boundary-extension} applies with $k=1$ and
$E=(\pm1)$. This is the calculation of \cite[Lemma 4.7]{Qin}
with the diagonal kept explicit.

\begin{lemma}\label{alg:boundary-exhaustion}
Consider a finite interval of positive letters lying to the left
of all negative insertions. Suppose that the mutable columns are
complete and that the incoming and outgoing intervals for each root
are distinct. For the prescribed compatibility diagonal, a compatible
constant logarithmic form on this interval extends uniquely to
the full signed word.
\end{lemma}

\begin{proof}
We fix the compatible form on the given interval and enlarge the
interval by one letter at either end. By the preceding calculation,
Lemma~\ref{alg:boundary-extension} applies with \(E=(1)\) or
\(E=(-1)\). Iteration gives a compatible form on any larger finite
subword.

Conversely, a compatible form on the larger subword restricts along
the same chain, since each deleted row vanishes in all the retained
mutable columns. Uniqueness at each step therefore gives uniqueness
on the larger subword, independently of the order in which we enlarge
the subword. Taking a common
enlargement of two subwords shows that the forms agree on their
overlap. Every pair of variables occurs in such a subword, and each
rational function uses only finitely many variables. The resulting
matrix thus defines the bracket on the full function field.
\end{proof}

\begin{lemma}\label{alg:principal-chart-agreement}
If a compatible bracket on the field of principal minors is first
restricted to a
positive interval as in Lemma~\ref{alg:boundary-exhaustion} and then
extended to the full signed word, the resulting bracket agrees with
the original one on every pair of principal minors. The geometric
chamber mutations used to compare the two presentations preserve
the compatibility diagonal.
\end{lemma}

\begin{proof}
We fix a finite family of principal minors. By
Corollary~\ref{alg:upper-input}(ii) and its proof, we can slide the
negative insertions past both this family and the initial positive interval, including
its boundary intervals. The slide uses finitely many chamber
mutations and relabelings and leaves the initial positive variables
unchanged.

At each mutation the new variable is $(M_++M_-)/X_k$. The
logarithmic pairings of $M_+$ and $M_-$ with any unchanged $X_j$
differ by the pairing of the $k$th exchange column with $e_j$.
Compatibility makes this difference zero for $j\ne k$. Thus the
bracket remains log-canonical, and all pairings between unchanged
variables are preserved. The sign change in column $k$ retains the
same compatibility diagonal by the compatible-pair mutation formula
of \cite{BZ}.

In the new presentation a positive subword contains the initial
interval and the chosen family. The form obtained by mutation
and the prescribed form are both compatible on this subword
and agree on the initial interval.
Boundary uniqueness gives agreement on the entire subword, hence
on every chosen pair.
\end{proof}

\begin{theorem}\label{alg:principal-extension}
Fix a compatibility diagonal \(\Delta\) that skew-symmetrizes the
mutable block at each enlargement. Every log-canonical bracket
compatible with the principal seed for this diagonal extends
uniquely to a log-canonical bracket compatible with the full seed
for the same diagonal.

Restriction from \(\operatorname{Frac}\mathcal R\) to \(\C(Q_{i,k})\)
and extension are inverse affine maps between these spaces of
brackets. After identifying the seeds by the corresponding changes
of chamber coordinates, the extension is independent of the positions
of the negative letters, the reduced expression and the choice of
exhausting intervals.
\end{theorem}

\begin{proof}
We restrict the given bracket on $\mathbb C(Q_{i,k})$ to an initial
positive interval and extend it by Lemma~\ref{alg:boundary-exhaustion}.
Lemma~\ref{alg:principal-chart-agreement} shows that the extension
agrees with the given bracket on every pair of principal minors.
Conversely, the same finite-family
argument makes any bracket compatible with the full seed
log-canonical on principal minors. A positive subword containing the complete column
suffices to check each principal compatibility equation.

Two compatible forms on the full seed that agree on all pairs
of principal minors agree on the initial interval. Boundary
uniqueness then makes them equal everywhere. Changes of chamber
coordinates relating different cuts or reduced words preserve
the bracket on the principal minors. By uniqueness they therefore
identify the two extensions. With the diagonal fixed,
both restriction and extension are affine in the
matrices of log-canonical coefficients.
\end{proof}

\subsection{Normalizing the bracket by its values on principal minors}

Here we verify compatibility of the chamber-weight form and compute
its values on pairs of principal minors. We then compare these
values with the prescribed kernel to fix the normalization of the
bracket.

The two torus weights of a chamber minor provide the data for the
form. To compare it with the kernel at every spectral separation, we
express the pairings through Weyl group products and use the
inverse-Cartan expansion. This comparison also fixes the
torus-degree pairings omitted by the Miura ratios.

Related compatible forms occur on the infinite quivers of
quantum affine representation theory. For the quiver of
\cite{HLCategoryO} such forms were constructed in simply laced
type in \cite[Proposition~6.2.4]{Bittmann} and in all finite types
in \cite{PaganelliBraid}. The simply laced quiver for the longest
Weyl group element in \cite{GHL1} also admits a compatible form.
Its construction and its relation to the quantization in
\cite{Qin} are discussed in \cite[Proposition~4.6 and
Sections~7.1--7.2]{PaganelliShifted}.

Let \(a_p\) be the simple root at position \(p\) in the signed
word. Fix a reference cut before all negative letters. Write \(u_p\)
for the product of the reflections at the negative letters through
\(p\), and \(v_p\) for the product at the positive letters from the
cut through \(p\). Both products are in word order. To the left of
the cut, \(v_p\) is the inverse of the positive product from just
after \(p\) to the cut. The chamber variable \(X_p\) has two torus
weights
\begin{equation}\label{alg:chamber-weights}
 g_p=(\lambda_p,\mu_p)=(-u_p\omega_{a_p},-v_p\omega_{a_p}).
\end{equation}
Indeed, at the cut after \(p\) we have \(X_p=q_{a_p}(F(p)K(p))\)
by \eqref{eq:fr-signed-functions} and
\eqref{eq:ordinary-fr-signed-functions}. The horizontal weight
\(\lambda_p\) records the action \(F(p)\mapsto F(p)h_1\) for
\(h_1\in H\). For the second weight we act on the left by
\(h_2\in H\) at the reference cut. The identity
\(Tz_a(t)=z_a(\alpha_a(T)t)s_a(T)\) gives the action
\(F(p)\mapsto v_p^{-1}(h_2)F(p)\) at the cut after \(p\).

The \textbf{canonical chamber form} is the skew form defined, for
$p<q$, by
\begin{equation}\label{alg:canonical-formula}
 \Lambda^{\mathrm{canonical}}_{pq}
 =\frac12\bigl((\mu_p,\mu_q)-(\lambda_p,\lambda_q)\bigr)
 =\frac12\Lambda^{\rm BZ}_{pq}.
\end{equation}
The pairing is the invariant form for the group \(G\) in which
the universal \(q\)-Wronskian takes values. For an untwisted
fixed group we normalize it by
\((\alpha_i,\alpha_i)=2d_i\), where \(D=\diag(d_i)\) is the
fixed-group symmetrizer. For a simply laced group every simple
root has squared length \(2\). This includes the ambient group
in the automorphism-twisted construction. The notation
\(\Lambda^{\rm BZ}\) refers to the skew form of \cite{BZ}.

\begin{lemma}\label{alg:chamber-compatibility}
The form \eqref{alg:canonical-formula} is compatible on every
finite signed subword with complete mutable columns. Its compatibility
diagonal is the identity for the seed of a simply laced group and $D$
for the untwisted valued seed in the chosen orientation.
\end{lemma}

\begin{proof}
The chamber-weight formula for $\Lambda^{\rm BZ}$ is equivalent
to the local interval formula of \cite[(8.5)--(8.6)]{BZ}.
Indeed, for \(p<q\) twice the entry in \eqref{alg:canonical-formula} is
\[
 \bigl(\omega_{a_p},(v_p^{-1}v_q-u_p^{-1}u_q)\omega_{a_q}\bigr).
\]
If \(q<p^+\), neither intervening product contains \(s_{a_p}\).
Moving the products to the first argument leaves \(\omega_{a_p}\)
fixed in both terms, so the pairing vanishes. For \(q\ge p^+\)
the same cancellation allows the products to start at \(p^+\).

To represent the incoming intervals of a finite subword, we
prepend the last occurrence of each root before the left cut,
keeping these letters in their original order.
The preceding cancellation shows that the incoming intervals
pair to zero with one another and that their pairings with later
intervals are unchanged by shortening the prefix. Their entries
in the internal exchange columns are also unchanged, since the
successive endpoints of the retained intervals have the same
relative order.

In the resulting word the first occurrence of every root
precedes every exchangeable position, since an exchangeable
position must have both a predecessor and a successor of the
same root. Thus condition~(8.8) of \cite[Theorem~8.3]{BZ}
holds. The exchangeable positions index precisely the internal
intervals. Formula~(8.7) there gives \(B=-B^{\mathrm Q}\)
with \(B^{\mathrm Q}\) as in \eqref{eq:fr-signed-matrix} or
\eqref{eq:ordinary-fr-signed-matrix}. The compatibility
diagonal in (8.9) is twice the symmetrizer. The factor \(1/2\) in
\eqref{alg:canonical-formula} gives the claimed diagonal.
\end{proof}

In Lemmas~\ref{alg:principal-weyl-coefficients}--\ref{alg:principal-coefficient-comparison}
we work in the \(+\) construction. The weights \(\omega_i\) belong
to the simply laced group \(G\), with \(i\in J\) an orbit
representative. The matrix \(C^+(z)\) uses the Cartan matrix of
\eqref{eq:quantum-cartan} and the orbit sizes \(d_i=|O_i|\).
Write \(\gamma=c\sigma\), where \(c=\prod_{i\in J}^{\longrightarrow}s_i\).
The principal minor \(Q_{i,k}\) corresponds to the interval ending
at the occurrence of \(\sigma^k(i)\) in block \(k\).

\begin{lemma}\label{alg:principal-weyl-coefficients}
For $k\le l$, the chamber form on principal minors satisfies
\begin{equation}\label{alg:principal-root-formula}
 \Lambda^{\rm BZ}(Q_{i,k},Q_{j,l})
 = (\omega_i,(\gamma^{l-k}-\sigma^{l-k})\omega_j).
\end{equation}
\end{lemma}

\begin{proof}
For $0\le l-k<d_j$ the intervals overlap and
$\gamma^{l-k}\omega_j=\sigma^{l-k}\omega_j$. For larger
separations we translate block $k$ to zero and cancel the common
reflection prefixes. The remaining positive product acts on
$\omega_j$ as $c_{<i}^{-1}\gamma^{l-k}$, where $c_{<i}$ is the
product of the representative reflections preceding $s_i$ in $c$.
Since $c_{<i}$ fixes $\omega_i$, its inverse drops out of the
pairing. Subtracting the negative-prefix term gives
\eqref{alg:principal-root-formula}, including the remaining
overlap case.
\end{proof}

The inverse-Cartan coefficients and their partial sums are defined by
\[
 (C^+(z)^{-1})_{ij}=\sum_m\widetilde c_{ij}(m)z^m,
 \qquad
 F_{ij}(a)=\sum_{b\ge1}\widetilde c_{ij}(a-d_j(2b-1)),
 \qquad \epsilon_i=\xi_i+d_i.
\]
The expansion is at zero, and each displayed partial sum is finite.
We use these sums to compute the half-sum of the expansions at
zero and infinity of the kernel for the brackets of principal minors,
$-(C^+)^{-1}\operatorname{diag}(z^{d_i}-z^{-d_i})^{-1}$.

\begin{lemma}\label{alg:inverse-Cartan-support}
The inverse-Cartan coefficients at nonnegative indices satisfy
\[
 \widetilde c_{ij}(a)=\eta_{ij}(a),\qquad
 \eta_{ij}(a)=
 (\omega_i,\gamma^{(a+\xi_j-\xi_i-d_i)/2}
                      (1-\gamma^{d_j})\omega_j),
\]
where \(\eta_{ij}(a)=0\) when the exponent is not integral.
The function \(\eta_{ij}\) extends to an odd periodic function
on the integers. For the path distance \(h_{ij}\) with edge lengths
\(\min(d_i,d_j)\),
\[
 \widetilde c_{ij}(a)=0\quad(a<d_i+h_{ij}),
 \qquad |\xi_i-\xi_j|\leq h_{ij}.
\]
\end{lemma}

\begin{proof}
The coefficient formula for \(a\ge0\) is
\cite[Theorem~3.8]{FO}. Applying \cite[Lemma~3.9(1)]{FO}
twice gives periodicity of \(\eta_{ij}\) on \(\Z\).
Within one period, \cite[Corollary~3.10(2),(4)]{FO}
identifies the values at opposite residues as negatives of
one another. Thus \(\eta_{ij}\) is odd.

To see the support bound, we write \(C^+(z)\operatorname{diag}(z^{d_i})=I+P(z)\).
On an edge \(a,b\) the least exponent in \(P_{ab}\) is
\(d_b-|C_{ab}|+1=\min(d_a,d_b)\). Thus each walk from \(i\)
to \(j\) in the geometric expansion of \((I+P)^{-1}\) contributes
degree at least \(h_{ij}\). The initial diagonal factor in
\((C^+)^{-1}\) adds \(d_i\). Finally, the heights differ along
each edge by at most its length. Summing along the unique Dynkin
path proves the height inequality.
\end{proof}

\begin{lemma}\label{alg:principal-coefficient-comparison}
For a block separation \(m=l-k\ge0\), put \(x=\epsilon_i-\epsilon_j+2m\).
Then
\[
 F_{ij}(-x)-F_{ij}(x)
 = (\omega_i,(\gamma^m-\sigma^m)\omega_j).
\]
For $Q_{i,0}$ and $Q_{j,m}$ the log-canonical coefficient
obtained by averaging the two Laurent expansions of the kernel
is one half of this value.
\end{lemma}

\begin{proof}
The spectral labels of \(Q_{i,0}\) and \(Q_{j,m}\) are \(\epsilon_i\)
and \(-2m+\epsilon_j\). In the order used in \eqref{alg:lattice-green}
their difference is \((-2m+\epsilon_j)-\epsilon_i=-x\).
In the expansion at zero, multiplication by the geometric series
for the diagonal factor gives $F_{ij}(-x)$ at separation $-x$.
Oddness under inversion gives $-F_{ij}(x)$ at infinity. This
proves the coefficient assertion.

We compare the two sides separately in each residue class of
$m$ modulo $d_j$, using Lemma~\ref{alg:inverse-Cartan-support}.
When $0\le m<d_j$, the height inequality gives
$|x|<d_i+h_{ij}+d_j$. The support bound thus makes both $F_{ij}(x)$
and $F_{ij}(-x)$ zero. The Weyl expression vanishes there too,
because the successive translates of $j$ before its next
representative are fixed by the intervening representative reflections.

For the induction, the definition gives
$F_{ij}(a+2d_j)-F_{ij}(a)=\widetilde c_{ij}(a+d_j)$ by shifting
the summation index. The increment of $F_{ij}(-x)-F_{ij}(x)$ when
$m$ increases by $d_j$ is therefore
\[
 -\widetilde c_{ij}(t)-\widetilde c_{ij}(-t),\qquad
 t=x+d_j=2m+\xi_i-\xi_j+d_i.
\]
For $t\ge0$ this is $-\eta_{ij}(t)$ by the inverse-Cartan
coefficient formula. If $t<0$, then $-t\le h_{ij}-d_i$, so both
coefficients and $\eta_{ij}(t)$ vanish by the support bound and
oddness. In the Weyl expression the term containing
$\sigma^{m}$ is unchanged because $\sigma^{d_j}\omega_j=\omega_j$,
and the remaining increment is
$-(\omega_i,\gamma^m(1-\gamma^{d_j})\omega_j)$.
This is exactly $-\eta_{ij}(t)$. The initial values and these
increments agree in all residue classes modulo $d_j$.
\end{proof}

\begin{theorem}\label{alg:canonical-lattice}
For either construction define the bracket on the full chamber chart by
\[
 \{X_p,X_q\}=\Lambda^{\mathrm{canonical}}_{pq}X_pX_q,
\]
with coefficients given by \eqref{alg:canonical-formula}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item This bracket is compatible with mutation and restricts to a
regular Poisson bracket on both \(\mathcal R\) and \(\mathcal R^{N_-}\).
Its compatibility diagonal is \(I\) for a simply laced seed and \(D\)
for the untwisted valued seed in the orientation of
\eqref{alg:folded-compatibility}.
\item On the Miura ratios \eqref{alg:miura-ratios} it induces
\eqref{alg:lattice-green} on the chosen spectral component.
\item Among compatible brackets with this diagonal, its values on
all pairs of principal minors determine it uniquely.
\end{enumerate}
\end{theorem}

\begin{proof}
Lemma~\ref{alg:chamber-compatibility} gives compatibility on each
finite interval containing the complete column under consideration.
For the \(+\) construction, Lemmas~\ref{alg:principal-weyl-coefficients} and
\ref{alg:principal-coefficient-comparison} show that on pairs of principal
minors the entries of $\tfrac12\Lambda^{\rm BZ}$ agree with
the coefficients of the prescribed kernel. Taking a Miura ratio in each argument multiplies
this kernel on the left by $-L^+$ and on the right by $L^+$,
giving \(H^+\). For a simply laced group with \(\sigma=1\)
the two constructions coincide.

For an untwisted fixed group \(G\), we compare the chamber form
\eqref{alg:canonical-formula} with the bracket obtained by
restriction from the simply laced group \(\widetilde G\).
Let \(d\) be the order of the folding automorphism and
\(s_i=|O_i|\). In the invariant subspace of the ambient weight
space the fundamental weight \(\omega_i\) of \(G\) is represented
by
\[
 \bar\omega_i=\frac1{s_i}\sum_{a\in O_i}\widetilde\omega_a .
\]
Indeed, the simple coroot of \(G\) is the sum of the ambient
coroots in \(O_i\), so these averages pair with the simple
coroots as the fundamental weights do. The simple root of
\(G\) is represented by the average of the roots in \(O_i\).
They are mutually orthogonal, so this average has squared
length \(2/s_i\) in the ambient form. Since \(d_i=d/s_i\),
the form for \(G\) is \(d\) times the restricted ambient form.

The product of the commuting reflections in \(O_i\) acts on the
invariant subspace as the simple reflection of \(G\) at \(i\).
Thus the expanded Coxeter element \(\widetilde c\) acts there
as \(c\). We compare the two forms on a positive interval to
the left of all negative insertions as in
Lemma~\ref{alg:boundary-exhaustion}. Let \(\Lambda^G_{ik,jl}\)
be the coefficient of the chamber form on \(Q_{i,k},Q_{j,l}\)
in this interval and \(\widetilde\Lambda_{ak,bl}\) the
corresponding ambient coefficient. For \(k\le l\) put \(m=l-k\).
Cancelling the common reflection prefixes in
\eqref{alg:canonical-formula} as in the proof of
Lemma~\ref{alg:principal-weyl-coefficients} with \(\sigma=1\)
gives
\[
 \begin{aligned}
  2\Lambda^G_{ik,jl}
   &=\bigl(\omega_i,(c^m-1)\omega_j\bigr)_G\\
   &=d\bigl(\bar\omega_i,(\widetilde c^{\,m}-1)
                                 \bar\omega_j\bigr)_{\widetilde G}\\
   &=\frac{2d}{s_i s_j}
     \sum_{a\in O_i,\,b\in O_j}\widetilde\Lambda_{ak,bl}.
 \end{aligned}
\]
The last equality uses \eqref{alg:principal-root-formula} for
\(\widetilde G\). Skew-symmetry gives the comparison for \(k>l\).

This is exactly \eqref{alg:averaged-bracket} on the initial
interval. The restricted principal bracket has diagonal \(D\)
by \eqref{alg:folded-compatibility} and induces \(H^-\) on the
one-step Miura ratios by \eqref{alg:folded-kernel}.
By Theorem~\ref{alg:principal-extension} this principal bracket
extends to the full seed. Its extension and the chamber form
agree on the initial interval and have the same diagonal, so
Lemma~\ref{alg:boundary-exhaustion} identifies them on the full
seed. The uniqueness assertion in both constructions follows
from Theorem~\ref{alg:principal-extension}.

Compatibility makes every mutation chart log-canonical, so each
Laurent ring is closed under the bracket. The intersection of these
rings is therefore Poisson. Corollary~\ref{alg:upper-input}
identifies the intersection for full cluster charts with $\mathcal R$
and that for principal charts with the decorated ring. This proves
regularity on both rings.
\end{proof}

The regularity theorem also completes the passage from the ambient
simply laced construction to the untwisted fixed-group construction.
For an admissible folding, the corresponding decorated coordinate
rings are $\widetilde{\InvRing}$ and $\InvRing_G$.

\begin{corollary}\label{alg:regular-invariant-restriction}
For an admissible folding to a fixed group, with pinned automorphism
$\rho$ of order $d$, restriction in the untwisted construction is a surjective Poisson homomorphism
\[
 \bigl(\widetilde{\InvRing}^{\langle\rho\rangle},
                   d\{\ ,\ \}_{\mathrm{canonical}}\bigr)
 \longrightarrow
 \bigl(\InvRing_G,\{\ ,\ \}_{\mathrm{canonical}}^{-}\bigr).
\]
Its kernel is a Poisson ideal in the diagram-invariant subalgebra.
\end{corollary}

\begin{proof}
Corollary~\ref{alg:upper-input} identifies the upper cluster algebras
of the principal seeds with the decorated coordinate rings and gives the
surjective regular restriction.  Averaging a lift over the diagram
group makes it invariant without changing its restriction.  The
canonical brackets are regular on these rings by
Theorem~\ref{alg:canonical-lattice}.

The restricted matrix on the dense principal Laurent chart is
\(dS_0^{-1}P^T\widetilde\Lambda P S_0^{-1}\) by
Lemma~\ref{alg:invariant-restriction}. The comparison on principal
minors in the proof of Theorem~\ref{alg:canonical-lattice}
identifies this matrix with that of the canonical bracket for
\(G\). Equality of regular functions
on this dense chart implies equality in the decorated coordinate
ring, so restriction is Poisson.
\end{proof}

\begin{corollary}\label{alg:regular-action}
Polynomials in finitely many Steinberg parameters act on
\(\mathcal R\) by regular Hamiltonian derivations. More precisely,
the assignment
\(f\mapsto X_f=\{f,-\}\) induces an injective Lie algebra homomorphism
\[
 \mathcal W_{\mathrm{lattice}}^\pm/\C
   \longrightarrow \operatorname{Der}_{\mathrm{Pois}}(\mathcal R).
\]
Each \(X_f\) preserves the principal field \(\C(Q_{i,k})\) and its
subfield generated by the Miura ratios.
\end{corollary}

\begin{proof}
Theorem~\ref{alg:canonical-lattice} gives regularity,
Proposition~\ref{alg:character-poisson} gives closure, and Jacobi
gives \([X_f,X_g]=X_{\{f,g\}}\). The principal field is Poisson,
and \eqref{alg:miura-ratios} and \eqref{alg:lattice-green} show that
the Miura ratios generate a Poisson subfield containing \(f\).
Only finitely many principal minors occur in \(f\), so its
logarithmic gradient \(u_{i,k}=Q_{i,k}\,\partial f/\partial Q_{i,k}\)
has finite support. If \(f\) commutes with every principal minor,
then \(\Lambda u=0\) on the principal chart. Applying
\(B^T\) gives \(\Delta u=0\) by compatibility.
All diagonal entries are nonzero, so $u=0$. The function is
constant in $\mathbb C(Q_{i,k})$, hence also in
$\mathcal W_{\mathrm{lattice}}^\pm$ by injectivity of the
Miura map.
\end{proof}

\subsection{Classification of Poisson brackets with a fixed compatibility diagonal}

In this subsection we classify compatible brackets with a fixed
diagonal. We first identify the quotient by the exchange columns
with the lattice generated by the pairs of chamber weights. We then
describe the remaining freedom in the bracket by skew forms on this
lattice.

Each principal minor carries its full torus degree, whereas the
Miura ratios record only differences of degrees. This distinction
explains why the uniqueness statement specifies the bracket on all
pairs of principal minors.

For a fixed exchange matrix $B$, two compatible forms with
the same diagonal differ by a skew form $R$ satisfying $RB=0$
(cf.~\cite[Theorem~3.8(i)]{InoueNakanishi} in infinite rank).

Here $r=\operatorname{rank}G$. In the automorphism-twisted
construction this is the rank of the ambient simply laced group.
We write $P$ and $Q_{\mathrm{root}}$ for the weight and root
lattices of $G$. The free
abelian group on the chamber variables and the lattice of possible
weight pairs are, respectively,
\[
 V=\bigoplus_p\mathbb Ze_p,
 \qquad
 L=\{(\lambda,\mu)\in P\oplus P:
                         \lambda-\mu\in Q_{\mathrm{root}}\}.
\]

We view \(B\) as a map from finitely supported integer columns
to \(V\). A degree assignment gives the two monomials of each
exchange the same degree precisely when it kills each exchange
column. Every such assignment therefore factors through
\(V/\operatorname{im}B\), the \emph{universal grading lattice}.
The form \(R\) descends to this quotient in both arguments.

\begin{lemma}\label{alg:exchange-column-quotient}
In a finite signed subword with complete mutable columns and two
distinct boundary intervals for each simple-root label, the exchange
columns span a primitive sublattice and their cokernel is free of
rank $2r$. One-letter enlargements induce isomorphisms on these
cokernels. The quotient $V/\operatorname{im}B$ for the full signed
word is free of rank $2r$.
\end{lemma}

\begin{proof}
The finite subword has $2r$ boundary intervals. Selecting the
successor row $p^+$ for each mutable interval $p$ gives a square
submatrix. We order its columns by their right endpoints $p^+$ and
the selected rows in the same order. An interval starting strictly
after the right endpoint of a column is disjoint from the column
interval and cannot be its successor. Thus the submatrix is upper
triangular with signed successor coefficients $\pm1$ on the
diagonal. This unimodular minor proves primitivity. The cokernel
has rank $2r$, the number of rows left unselected.

Each one-letter enlargement adds one coordinate and one relation.
The coefficient of the new coordinate in this relation is $\pm1$,
so we can eliminate it integrally without changing the cokernel.
Exhaustion by such enlargements gives the same free rank-$2r$
quotient for the full word.
\end{proof}

\begin{lemma}\label{alg:chamber-degree-generators}
The degree map $g:V\to L$, defined by $e_p\mapsto g_p$, is
surjective and satisfies $gB=0$.
\end{lemma}

\begin{proof}
Every \(g_p\) lies in \(L\) since the Weyl group acts trivially on
\(P/Q_{\mathrm{root}}\). We first check the horizontal weight in
column \(p\) of root \(a=a_p\). Write \(\lambda_b(t)=-u_t\omega_b\)
and let \(\lambda_b(t-)\) denote its value just before letter \(t\).
Put \(\delta_t=1\) for a negative letter and \(0\) otherwise, so
\(\varepsilon_t=1-2\delta_t\). Denote the Cartan matrix of \(G\)
by \(\widehat A\).

For \(b\sim a\) the rows of root \(b\) contribute
\[
 (-\widehat A_{ba})\bigl(\delta_{p^+}\lambda_b(p^+-)
                              -\delta_p\lambda_b(p-)\bigr).
\]
To see this, divide the coefficients of these rows by
\(-\widehat A_{ba}\) in \eqref{eq:fr-signed-matrix} or
\eqref{eq:ordinary-fr-signed-matrix}, using \(B=-B^{\mathrm Q}\).
If no \(b\)-letter lies strictly between \(p\) and \(p^+\), the
single interval meeting both cuts has coefficient
\(\delta_{p^+}-\delta_p\) and constant weight across the cuts.
Otherwise let \(q_1,\ldots,q_m\) be the intervening \(b\)-letters,
\(\gamma_0=\lambda_b(p-)\) and \(\gamma_j=\lambda_b(q_j)\).
Then \(\gamma_m=\lambda_b(p^+-)\). The weighted sum after division is
\[
\begin{aligned}
 &(1-\delta_p-\delta_{q_1})\gamma_0+
 \sum_{j=1}^{m-1}(\delta_{q_j}-\delta_{q_{j+1}})\gamma_j
 +(\delta_{q_m}+\delta_{p^+}-1)\gamma_m\\
 &\qquad=-\delta_p\gamma_0+\delta_{p^+}\gamma_m+
 \sum_{j=1}^m(1-\delta_{q_j})(\gamma_{j-1}-\gamma_j).
\end{aligned}
\]
The last sum vanishes because \(\lambda_b\) changes only at
negative \(b\)-letters. This proves the claimed contribution.

The two rows of root \(a\) contribute
\(-\varepsilon_p\lambda_a(p-)+\varepsilon_{p^+}\lambda_a(p^+)\).
At each negative \(a\)-letter we use
\[
 s_a\omega_a=-\omega_a-\sum_{b\ne a}\widehat A_{ba}\omega_b.
\]
At a positive one the horizontal weight is unchanged. Substitution
at the two endpoints, using \(\lambda_a(p^+-)=\lambda_a(p)\),
gives precisely the negative of the sum over \(b\sim a\).
Reversing all signs interchanges the two reflection products and
negates the exchange matrix. The same local calculation therefore
gives balance for the second weight, proving \(gB=0\).

To prove surjectivity, take a finite positive subword before the
negative insertions containing every root. Normalize the incoming
positive product to the identity. This amounts to a common Weyl
action on the second component, which preserves \(L\) since the
action is trivial modulo \(Q_{\mathrm{root}}\). The
incoming degrees $(-\omega_a,-\omega_a)$ generate the diagonal
copy of $P$. At the first occurrence $p$ of each root $a$, the
outgoing degree differs from the incoming one by
$(0,v_{p-1}\alpha_a)$. In first-occurrence order, each
$v_{p-1}\alpha_a$ is $\alpha_a$ plus an integral combination of
earlier simple roots. These differences therefore generate
$0\oplus Q_{\mathrm{root}}$, which together with the diagonal
copy of $P$ generates $L$.
\end{proof}

\begin{proposition}\label{alg:degree-lattice}
The degree map $e_p\mapsto g_p$ induces
\begin{equation}\label{alg:degree-isomorphism}
 V/\operatorname{im}B\simeq L.
\end{equation}
For the compatibility diagonal of Theorem~\ref{alg:canonical-lattice},
every compatible form has a unique expression
\[
 \Lambda_{pq}=\Lambda^{\mathrm{canonical}}_{pq}+S(g_p,g_q),
\]
where \(S\) is a skew form on \(L\otimes\C\). Conversely every such
\(S\) gives a compatible form. For any other fixed diagonal admitting
a compatible form, the same description holds with one such form
in place of \(\Lambda^{\mathrm{canonical}}\).
\end{proposition}

\begin{proof}
Lemmas~\ref{alg:exchange-column-quotient}
and~\ref{alg:chamber-degree-generators} give a surjection between
free rank-$2r$ lattices, hence the displayed isomorphism.
The difference of two compatible forms is skew and annihilates
every exchange column in both arguments. It therefore descends
uniquely to a skew form on the quotient. Conversely every skew
form on the quotient preserves compatibility.
\end{proof}

The space of compatible forms thus has dimension $\binom{2r}{2}$.
It suffices to prescribe the pairings among the $2r$ variables
given by the incoming and first outgoing intervals for each simple-root label.
Their degrees form the basis constructed in the proof of
Lemma~\ref{alg:chamber-degree-generators}. Keeping the lattice $L$
retains the integral normalization, since its index in $P\oplus P$
can exceed one. The effective torus is
$(H\times H)/\{(z,z^{-1}):z\in Z(G)\}$. A skew form $S$ adds a
regular bivector with constant coefficients in the commuting
infinitesimal fields of this torus.

\section{Spectral translation and character covariance}
\label{sec:translation}

Spectral translation shifts the labels of the principal seed.
On a full seed it acts by finitely many chamber mutations followed
by a relabeling. We determine which torus corrections preserve
translation and how it acts on formal characters.

We choose the direction of translation using \(g_k=W_{-k}^{-1}R_{-k}\).
Advancing \(k\) by one lowers the forward index \(j=-k\) by one
and the spectral label by two. In the \(W_j\) coordinates we must
also account for the Cartan factor \(R_j\). On the character side
the shift of the spectral argument changes the normalization.
We will compute the compensating weight character.

The geometric translation and the horizontal torus corrections
apply to the untwisted construction in every finite simple type and
to all the prescribed automorphism-twisted constructions. For the
character realization of the full coordinate ring we assume the
hypotheses of Section~\ref{sec:characters}.

\subsection{Translation of universal \texorpdfstring{$q$}{q}-Wronskians and full seeds}

In this subsection we compute translation in the $W_j$ and $g_k$
coordinates for the full seeds of Theorems~\ref{thm:framed}
and~\ref{thm:ordinary-framed}. We move the finitely many negative
insertions across one positive block and then translate the
vertex labels. These chamber mutations show that translation
preserves the cluster and upper cluster algebras.

On points we put \((Tg)_k=g_{k+1}\). Recall that
\(a_k=\prod_{i\in J}^{\longrightarrow}z_i(\theta_{i,k})\).
Solving \(a_k=g_k\sigma(g_{k+1})^{-1}\) for \(g_{k+1}\)
gives the pullback on functions
\begin{equation}\label{eq:tr-generators}
 T^*g_0=\sigma^{-1}(a_0^{-1}g_0),\qquad
 T^*\theta_{i,k}=\theta_{i,k+1},\qquad T^*Q_{i,k}=Q_{i,k+1}.
\end{equation}
Conversely $(T^*)^{-1}g_0=a_{-1}\sigma(g_0)$ and $(T^*)^{-1}$ sends
$\theta_{i,k}$ to $\theta_{i,k-1}$. Both substitutions are regular on the full
coordinate ring. In forward coordinates \(W_j=R_jg_{-j}^{-1}\),
where \(R_0=1\) and \(R_{j+1}=Z\sigma(R_j)\). Thus
\begin{equation}\label{eq:tr-highest-frame}
 T^*W_j=R_jR_{j-1}^{-1}W_{j-1},\qquad
 T^*Q^+_{i,j}=\omega_i(R_jR_{j-1}^{-1})Q^+_{i,j-1}.
\end{equation}
The factor $R_jR_{j-1}^{-1}=\sigma^{j-1}(Z)$ records the change
of normalization. The reversal of the index also gives
$T^*\vartheta_{i,j}=\vartheta_{i,j-1}$ for the Steinberg parameters
in forward coordinates.

\begin{lemma}\label{lem:tr-signed-chambers}
For each full seed of Theorem~\ref{thm:framed} or
Theorem~\ref{thm:ordinary-framed}, translation across one positive
block is realized by finitely many chamber mutations followed by
a relabeling. The same holds for its inverse.
\end{lemma}

\begin{proof}
We first consider the full seeds of Theorem~\ref{thm:framed}.
A positive block has \(\ell=|J|\) letters. We index cuts by
positions in the positive word, so translation carries the
insertions at a cut \(p\) to the cut \(p+\ell\).
Since the matrices at positive block boundaries are
\(\sigma^k(g_k)\), translating one block and factoring its
positive letters gives
\[
 T^*F(p)=\sigma^{-1}\bigl(F(p+\ell)\bigr),\qquad
 T^* q_b(F(p)K(p))
     =q_{\sigma(b)}\bigl(F(p+\ell)\sigma(K(p))\bigr).
\]
The second equality uses \(q_b(\sigma^{-1}(g))=q_{\sigma(b)}(g)\).
Within each negative orbit, \(\sigma\) permutes commuting letters,
so commutations restore their original order. Starting with the
rightmost cut and proceeding to the left lets each insertion cross
its \(\ell\) positive letters without changing the order of the
insertions. A crossing of distinct roots preserves the chamber
functions. A crossing of equal roots gives the exchange
\eqref{eq:fr-mixed-flip}. An insertion for \(O_i\) consists of
the commuting negative letters of that orbit. Only one of them
meets its positive counterpart in the block. For example, in
\(D_4\) with triality the three negative letters for \(\{1,3,4\}\)
together give one mutation. By Lemma~\ref{lem:fr-block-chambers}
these moves also give the exchange matrix of the translated seed.

For the untwisted fixed groups of Theorem~\ref{thm:ordinary-framed},
$\sigma=1$ and a positive block contains each simple root once.
The shift $g_k\mapsto g_{k+1}$ translates the positive cuts by one
block. By \eqref{eq:ordinary-fr-signed-functions}, its pullback on
chamber variables therefore moves the negative word to the next
cut, preserving the order of its letters. We move these letters
one at a time, starting with the rightmost. A negative letter
$-i$ crosses each positive letter once. At a crossing with $+j$
for $j\ne i$ the chamber functions are unchanged up to relabeling.
At the unique crossing with $+i$, the mixed exchange
\eqref{eq:ordinary-fr-mixed} mutates the internal chamber variable.
Its neighboring exponents $-a_{ji}$ are those of the fixed group.

All these crossings lie in a finite interval, which we enlarge to
include every row meeting a mutated column. The mixed moves of
Subsection~\ref{subsec:ordinary-framed} apply with both boundary
collections retained. They give the exchange matrix
$B=-B^{\mathrm Q}$ of the new word, with $B^{\mathrm Q}$ as in
\eqref{eq:ordinary-fr-signed-matrix}. The columns outside the
enlarged interval are unchanged. Translating
the labels now identifies the two seeds. In the fixed group each
insertion is a single negative letter, so there is one mutation
per letter. In both constructions the reverse sequence realizes
the inverse translation.
\end{proof}

\Needspace{13\baselineskip}
\begin{theorem}[Translation of universal \(q\)-Wronskian coordinates]\label{thm:tr-spectral}
The shift \((Tg)_k=g_{k+1}\) induces a regular automorphism of
\(\mathcal R\) and of \(\mathcal R^{N_-}\). For the seeds of
Theorems~\ref{thm:framed} and~\ref{thm:ordinary-framed}, \(T^*\)
preserves both cluster algebras and both upper cluster algebras.

On the principal seed \(T^*Q_{i,k}=Q_{i,k+1}\), so the spectral
label \(r=-2k+\xi_i+\ell_i^\pm\) of the minor decreases by two,
where \(\ell_i^+=d_i\) and \(\ell_i^-=1\). On the full seed
\(T^*\) acts by the mutations and relabeling of
Lemma~\ref{lem:tr-signed-chambers}.

On the full ring, translation and the horizontal \(G\)-action
give an action of \(G\rtimes_\sigma\Z\). For
\((\mathcal H_h g)_k=g_k\sigma^{-k}(h)\) the conjugation relation is
\begin{equation}\label{eq:tr-semidir}
 T^* \mathcal H_h^* (T^*)^{-1}=\mathcal H_{\sigma(h)}^* .
\end{equation}
Thus \((T^*)^{\operatorname{ord}\sigma}\) commutes with the action
of \(G\).
\end{theorem}

\begin{proof}
The equality \(T^*Q_{i,k}=Q_{i,k+1}\) in
\eqref{eq:tr-generators} sends \((i,r)\) to \((i,r-2)\).
For the simply laced groups and choices of $\sigma$ in
Theorem~\ref{thm:framed}, the entries of
the principal exchange matrix depend on the root labels and the
differences of spectral indices. For the fixed groups, shifting
all lattice indices by one preserves each entry of
\eqref{eq:ordinary-matrix}. Thus translation relabels the principal
seed in either case. For the full seed, Lemma~\ref{lem:tr-signed-chambers}
realizes translation and its inverse by finite mutations and
relabelings. Translation and its inverse therefore permute the
charts reached by finite mutation sequences. For each seed they
preserve both the cluster algebra and the upper cluster algebra.

The horizontal action satisfies
\[
 (T\mathcal H_h g)_k=g_{k+1}\sigma^{-(k+1)}(h)
           =(\mathcal H_{\sigma^{-1}(h)}Tg)_k.
\]
Taking pullbacks and replacing \(h\) by \(\sigma(h)\) gives
\eqref{eq:tr-semidir}, the defining conjugation relation of the
stated semidirect product. After \(\operatorname{ord}\sigma\)
iterations this conjugation is the identity on \(G\). Moreover,
\(\sigma(N_-)=N_-\), so translation also preserves the decorated
coordinate ring.
\end{proof}

There is also the forward shift of the matrices,
\((\mathsf F W)_j=W_{j+1}\). In inverse coordinates it differs
from \(T^{-1}\) by the horizontal action of \(Z^{-1}\) in
\eqref{eq:horizontal-action}. We obtain
\[
 (\mathsf Fg)_k=g_{k-1}\sigma^{-k}(Z^{-1}),\qquad
 \mathsf F=\mathcal H_{Z^{-1}}\circ T^{-1},\qquad
 \mathsf F^*=(T^*)^{-1}\mathcal H_{Z^{-1}}^* .
\]
These identities follow on substituting $W_{-k+1}=R_{-k+1}g_{k-1}^{-1}$.

\subsection{Horizontal weights of chamber minors under translation}

In this subsection we determine how translation acts on the
horizontal weights in \eqref{alg:chamber-weights}. We then identify
weights in the same \(\sigma\)-orbit and compare the resulting
degrees with the coweights of the character series.

A function \(f\) has \emph{horizontal weight} \(\deg f=\lambda\in P(G)\)
if \(\mathcal H_h^* f=\lambda(h)f\) for every \(h\in H\). As in
\eqref{alg:chamber-weights}, \(a_p\) is the root at position \(p\)
and \(u_p\) is the product of the negative reflections through \(p\)
in word order.

\begin{lemma}[Horizontal weights and translation]\label{lem:tr-neighbor-weight-sum}
In either construction the initial weights are
\begin{equation}\label{eq:tr-fine-degrees}
 \deg Q_{i,k}=-\sigma^k\omega_i,\qquad
 \deg\theta_{i,k}=0,\qquad
 \deg X_p=-u_p\omega_{a_p}.
\end{equation}
For every homogeneous \(f\) we have \(\deg(T^*f)=\sigma(\deg f)\).
\end{lemma}

\begin{proof}
The formula for \(X_p\) is the first component of
\eqref{alg:chamber-weights}. For \(Q_{i,k}\) the right factor at
\(g_k\) is \(\sigma^{-k}(h)\), giving weight \(-\sigma^k\omega_i\).
The Steinberg parameters are invariant under the horizontal action
of \(G\). Finally, \eqref{eq:tr-semidir} gives
\(\mathcal H_h^*T^*f=T^*\mathcal H_{\sigma^{-1}(h)}^*f\), which proves the assertion
about translation.
\end{proof}

\begin{lemma}[Homogeneity of the exchanges]\label{lem:signed-column-weight-balance}
Every exchange in the principal or full seed and in any seed
obtained by finitely many mutations is homogeneous for the
horizontal weights.
\end{lemma}

\begin{proof}
For the initial full seed, the first component of
Lemma~\ref{alg:chamber-degree-generators} gives
\(\sum_q b_{qp}\deg X_q=0\) for every column \(p\).
Taking only positive letters gives the same balance for the
principal seed. Formula~\eqref{eq:cluster-mutated-degree} assigns
the new variable its weight and preserves the balance after
mutation. The claim follows by induction.
\end{proof}

By Lemma~\ref{lem:tr-neighbor-weight-sum}, translation permutes the
fundamental weights. The quotient of \(P(G)\) by the differences
\(\sigma\lambda-\lambda\) is called the lattice of coinvariants.
On this lattice translation acts trivially.

\begin{proposition}\label{prop:tr-gradings}
Let \(G\) be simply laced and take the orbit data of
Section~\ref{sec:characters}. Write \(P^\vee\) for the coweight
lattice of \(\mathfrak a\). The isomorphism
\begin{equation}\label{eq:tr-quotient-lattice}
 P(G)/(\sigma-1)P(G)\ \xrightarrow{\ \sim\ }\ P^\vee,\qquad
 [\omega_b]\longmapsto\varpi_i^\vee\quad(b\in O_i)
\end{equation}
takes the weight of a chamber variable with coweight label
$w\varpi_i^\vee$ to \(-w\varpi_i^\vee\).
\end{proposition}

\begin{proof}
The automorphism \(\sigma\) permutes the fundamental-weight basis,
so its coinvariants have one basis element per orbit \(O_i\). For
\(a\in O_i\), formula~\eqref{eq:quantum-cartan} gives
\([\alpha_a]=\sum_{j\in J} C_{ij}[\omega_j]\) in the quotient.
Under \eqref{eq:tr-quotient-lattice} this is the simple coroot
\(\alpha_i^\vee\) of the root datum of the orbit sums. Hence
the product of the commuting reflections in \(O_i\) acts on
the quotient by the corresponding simple reflection. Even
inside an insertion block, the other reflections in the orbit of
a letter \(b\) fix \(\omega_b\), so the same computation applies.
It sends \(-u_p\omega_{a_p}\) to the negative of the indicated
coweight.
\end{proof}

Each element of the horizontal torus multiplies every cluster
variable by a scalar and hence preserves every Laurent chart.
It follows from the expression for $\mathsf F^*$ that forward
translation also preserves the cluster and upper cluster algebras.

\subsection{Translation-invariant changes of the horizontal Cartan bracket}

In this subsection we determine which changes of the horizontal
Cartan bracket preserve spectral translation. We compute the invariant forms and those that descend to the
quotient weight lattice. We then recover the correction from
finitely many brackets of principal minors. The same statements hold in every finite
type when \(\sigma=1\).

Among the forms in Proposition~\ref{alg:degree-lattice} we now vary
only the pairing of the first components of \(g_p\). A skew form
\(S_H\) on \(P(G)\otimes\C\) defines the \emph{horizontal torus correction}
\begin{equation}\label{eq:horizontal-torus-correction}
 \{f,g\}_{S_H}=\{f,g\}_{\mathrm{canonical}}+S_H(\lambda,\mu)fg,
 \qquad \deg f=\lambda,\quad \deg g=\mu,
\end{equation}
extended bilinearly to finite sums of homogeneous functions.
Equivalently, the extra term is a constant skew combination of the
commuting horizontal Cartan derivations. It is therefore specified
by an element of \(\bigwedge^2\mathfrak h\).

\begin{lemma}\label{lem:tr-horizontal-correction}
The bracket \eqref{eq:horizontal-torus-correction} is a regular
Poisson bracket on the full and decorated coordinate rings. It is
compatible with every full or principal cluster chart and has the
same compatibility diagonal as the canonical bracket. The canonical
bracket is invariant under \(T^*\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:signed-column-weight-balance}, the added
coefficient form annihilates every exchange column in both
constructions. By Proposition~\ref{alg:degree-lattice}, the
corrected bracket is log-canonical and
Poisson on every chart. Intersecting the Laurent rings of the full
cluster charts gives the full coordinate ring. The corresponding
intersection for the principal seed gives the decorated coordinate
ring. Thus the bracket is regular on both rings.

For fixed \(i,j\), the ratio
\(\{Q_{i,k},Q_{j,l}\}_{\mathrm{canonical}}/(Q_{i,k}Q_{j,l})\)
depends only on \(l-k\). Hence translation preserves the canonical
bracket on the principal minors. On a
full seed translation is a finite chamber change followed by
relabeling, by Lemma~\ref{lem:tr-signed-chambers}. These changes
preserve compatibility and its diagonal. Uniqueness in
Theorem~\ref{alg:principal-extension} therefore makes the translated
full bracket equal to the canonical one.
\end{proof}

\Needspace{11\baselineskip}
\begin{proposition}\label{prop:tr-Cartan-invariance}
The bracket \eqref{eq:horizontal-torus-correction} is invariant
under \(T^*\) if and only if
\begin{equation}\label{eq:sigma-invariant-cartan}
 S_H(\sigma\lambda,\sigma\mu)=S_H(\lambda,\mu)
 \qquad(\lambda,\mu\in P(G)).
\end{equation}
For such a form, the correction to the principal logarithmic matrix is
\begin{equation}\label{eq:principal-periodic-correction}
 \Delta\Lambda_{(i,k),(j,l)}
 =S_H(\sigma^k\omega_i,\sigma^l\omega_j)
 =S_H(\omega_i,\sigma^{l-k}\omega_j).
\end{equation}
It is periodic in the difference \(l-k\).
\end{proposition}

\begin{proof}
Translation sends a horizontal weight \(\lambda\) to
\(\sigma\lambda\) and preserves the canonical bracket
by Lemma~\ref{lem:tr-horizontal-correction}. Thus
\eqref{eq:sigma-invariant-cartan} suffices for invariance of the
corrected bracket, and testing on principal variables shows that
it is necessary on all pairs of their weights. As \(i\) ranges
over orbit representatives and \(0\leq k<|O_i|\), the weights
\(-\sigma^k\omega_i\) form the basis of $P(G)$ consisting of the
negatives of the fundamental weights. This tests the condition on all
of \(P(G)\). Substitution of these weights gives the first equality
in \eqref{eq:principal-periodic-correction}, and simultaneous
\(\sigma\)-invariance gives the second. The finite order of
\(\sigma\) proves periodicity.
\end{proof}

Translation invariance requires simultaneous invariance in both arguments.
Descent to the quotient lattice requires the stronger condition
\(S_H((\sigma-1)\lambda,\mu)=0\) for every \(\lambda,\mu\).

\begin{proposition}\label{prop:tr-Cartan-dimensions}
The following table gives the dimension of the space of
translation-invariant corrections \eqref{eq:horizontal-torus-correction}
defined by skew forms on the horizontal weights. The last column
gives the dimension of the subspace of forms descending to
\(P(G)/(\sigma-1)P(G)\).
\[
\begin{array}{c|c|c}
\text{construction}
 &\dim(\bigwedge^2\mathfrak h)^\sigma
 &\text{dimension after descent}\\\hline
\text{untwisted, rank }r&\binom r2&\binom r2\\
\begin{gathered}\text{automorphism-twisted}\\B_n\text{ on }A_{2n-1}\end{gathered}&(n-1)^2&\binom n2\\[3pt]
\begin{gathered}\text{automorphism-twisted}\\C_n\text{ on }D_{n+1}\end{gathered}&\binom n2&\binom n2\\[3pt]
\begin{gathered}\text{automorphism-twisted}\\F_4\text{ on }E_6\end{gathered}&7&6\\[3pt]
\begin{gathered}\text{automorphism-twisted}\\G_2\text{ on }D_4\end{gathered}&2&1
\end{array}
\]
\end{proposition}

\begin{proof}
For an involution, a nonzero wedge of two eigenvectors is invariant
precisely when their eigenvalues agree. The invariant skew
tensors thus form
\(\bigwedge^2\mathfrak h_+\oplus\bigwedge^2\mathfrak h_-\),
of dimension \(\binom{r_+}{2}+\binom{r_-}{2}\), where
\(r_\pm=\dim\mathfrak h_\pm\). Counting fixed vectors and transposed
pairs in the simple coroot basis gives \((r_+,r_-)=(n,n-1)\), \((n,1)\),
and \((4,2)\) for \(A_{2n-1}\), \(D_{n+1}\), and \(E_6\),
respectively.
For triality, the eigenspaces of \(1,\zeta,\zeta^2\) have dimensions
\(2,1,1\), where \(\zeta^3=1\) and \(\zeta\ne1\). The
invariant tensors consist of \(\bigwedge^2\mathfrak h_1\) and
\(\mathfrak h_\zeta\wedge\mathfrak h_{\zeta^2}\), of total
dimension \(1+1=2\). A form descending to the quotient lattice
annihilates all nontrivial eigenspaces and retains only
\(\bigwedge^2\mathfrak h^\sigma\). This gives the final column.
The untwisted case uses \(\sigma=1\).
\end{proof}

For example, take \(h_i=\alpha_i^\vee\), dual to the fundamental
weights. Triality cyclically permutes \(h_1,h_3,h_4\) and fixes
\(h_2\). A basis of the invariant skew tensors is
\[
 (h_1+h_3+h_4)\wedge h_2,
 \qquad h_1\wedge h_3+h_3\wedge h_4+h_4\wedge h_1.
\]
The first tensor descends to the coinvariants. For the second
tensor \(S_H\), however,
\(S_H(\omega_1-\omega_3,\omega_3)=1\), while
\([\omega_1-\omega_3]=0\). This accounts for the extra dimension
in the triality case.

\Needspace{10\baselineskip}
\begin{corollary}\label{cor:tr-principal-determination}
Within the family \eqref{eq:horizontal-torus-correction}, the
coefficients of the logarithmic brackets on the finite set
\[
 \{Q_{i,k}:i\in J,\ 0\leq k<|O_i|\}
\]
determine \(S_H\) uniquely. When \(\sigma=1\), each \(O_i\) is the
singleton \(\{i\}\). Agreement with the canonical brackets on this set is
equivalent to \(S_H=0\).
\end{corollary}

\begin{proof}
The horizontal weights of the principal minors \(Q_{i,k}\) with
\(i\in J\) and \(0\leq k<|O_i|\) form the basis
$(-\omega_a)_{a\in\widehat I}$ of $P(G)$. For each pair of
these minors, subtracting the canonical bracket from the corrected
bracket and dividing by the product of the minors gives the
value of \(S_H\) on the corresponding basis vectors. These values
are precisely the entries of the skew matrix of \(S_H\).
\end{proof}

Although the brackets of principal minors determine \(S_H\),
passing to Miura ratios loses all information about \(S_H\).
This is a consequence of invariance under the horizontal torus.

\begin{proposition}\label{prop:tr-Miura-insensitivity}
A rational function invariant under the horizontal torus has the
same bracket with every rational function before and after the
correction \eqref{eq:horizontal-torus-correction}. In particular,
the correction vanishes whenever either argument is a Steinberg
parameter \(\theta_{i,k}\), a Miura ratio from the automorphism-twisted construction
\(Q_{i,k+d_i}/Q_{i,k}\), a Miura ratio from the untwisted construction
\(Q_{i,k+1}/Q_{i,k}\), or any rational function of these variables.
\end{proposition}

\begin{proof}
Every horizontal Cartan derivation annihilates an invariant
function. The added bivector consequently vanishes when either
argument is invariant. The Steinberg parameters have weight zero.
For a Miura ratio in the automorphism-twisted construction, its weight is
\[
 -\sigma^{k+d_i}\omega_i+\sigma^k\omega_i=0,
\]
while for a ratio in the untwisted construction the same equality uses \(\sigma=1\)
and shift length \(1\). Rational functions of these invariants are
invariant as well.
\end{proof}

In the untwisted construction for type \(A_2\), the form
\(S_H(\omega_1,\omega_2)=t\) therefore gives
\[
 \{Q_{1,k},Q_{2,l}\}_t
 =\{Q_{1,k},Q_{2,l}\}_{\mathrm{canonical}}+tQ_{1,k}Q_{2,l}
 \qquad(k,l\in\Z),
\]
with zero correction for pairs of minors with the same simple-root
label. For every \(t\) the bracket is translation-invariant and
compatible with mutation. A single bracket, that of \(Q_{1,0}\)
and \(Q_{2,0}\), determines \(t\).

More generally, even the action of all Steinberg Hamiltonians on
all principal minors leaves the horizontal correction undetermined.
The pairwise brackets of the finite family of minors in
Corollary~\ref{cor:tr-principal-determination} determine it uniquely.

\subsection{Translation of the character series}

In this subsection we compare spectral substitution on character
series with translation of universal \(q\)-Wronskians under the
hypotheses of Section~\ref{sec:characters}. We then compute the change in the normalization degree and use it to correct the substitution
so that the character map intertwines the two translations.

By Proposition~\ref{prop:external-formal-series},
$\mathscr Q_{w,i}(b)$ is homogeneous of coweight degree
$w\varpi_i^\vee$. The normalization uses a weight character of
coweight degree zero, so it preserves this coweight. Together with
Proposition~\ref{prop:tr-gradings}, this identifies the formal
coweight with the negative of the geometric quotient weight.
Even after adjoining the weight characters, each cluster function
has only finitely many homogeneous components for this grading.

The \emph{spectral substitution} $\tau_s$ sends
$\Psi_{i,av^r}$ to $\Psi_{i,av^{r+s}}$ and fixes the weight
characters. It preserves the chosen spectral component when $s$ is
even. To see why translation needs a correction, take
\(r=-2k+\xi_i+d_i\). By \eqref{eq:char-principal},
\[
\begin{aligned}
 \tau_{-2}\mathcal E_\sigma(Q_{i,k})
   &=[-r\varpi_i/(2d_i)]\Psi_{i,av^{r-2}},\\
 \mathcal E_\sigma(Q_{i,k+1})
   &=[-(r-2)\varpi_i/(2d_i)]\Psi_{i,av^{r-2}}.
\end{aligned}
\]
Substitution changes the argument and leaves the prefactor fixed.
The missing multiplier is \([\varpi_i/d_i]\). Here brackets
\([\lambda]\) denote weight characters, whereas the brackets in
\eqref{eq:tr-quotient-lattice} denote classes of weights.

Write \(L_\nu=\sum_i(2d_i)^{-1}\Z\varpi_i\) for the lattice of
normalization degrees in \eqref{eq:char-Omega}. The additive map
\(\beta:P^\vee\to L_\nu\) given by
\(\beta(\varpi_i^\vee)=\varpi_i/d_i\) records the change of
normalization under a decrease of the spectral exponent by two.
For a function \(f\) of
homogeneous coweight degree $\delta$, the corrected operator is
\begin{equation}\label{eq:tr-normalized-shift}
 \widehat\tau_{-2}(f)=[\beta(\delta)]\,\tau_{-2}(f),
\end{equation}
with linear extension to finite sums of homogeneous components.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:tr-series-normalization}
For even \(s\), spectral substitution on a normalized series satisfies
\[
 \tau_s(\overline{\mathscr Q}_{w,i}(av^r))
 =\left[\frac{s}{2}\beta(w\varpi_i^\vee)\right]
       \overline{\mathscr Q}_{w,i}(av^{r+s}).
\]
\end{lemma}

\begin{proof}
When \(m\) is a weight character or a generator \(\Psi_{i,av^r}\),
the definitions of \(\nu,\beta,\tau_s\) give
\[
 \nu(\tau_s m)-\nu(m)=\tfrac{s}{2}\beta(\deg_\vee m).
\]
By additivity, the identity holds for every monomial on the
component when \(s\) is even. The common relabeling property
of the canonical construction following
Proposition~\ref{prop:external-formal-series} gives
\(\tau_s\mathscr Q_{w,i}(av^r)=\mathscr Q_{w,i}(av^{r+s})\).
The leading term has coweight \(w\varpi_i^\vee\), so applying
the monomial identity to it gives the stated normalization factor.
\end{proof}

\Needspace{11\baselineskip}
\begin{corollary}\label{cor:tr-character}
On the image of the full cluster algebra and its extension by
\(\C[L_\nu]\), the operator \(\widehat\tau_{-2}\) is an automorphism and
\begin{equation}\label{eq:tr-character-covariance}
 \mathcal E_\sigma T^*=\widehat\tau_{-2}\mathcal E_\sigma .
\end{equation}
The same covariance holds on the decorated ring via its principal
chart. On $Y$-characters it is the spectral substitution $\tau_{-2}$.
\end{corollary}

\begin{proof}
On the principal chart, \eqref{eq:tr-normalized-shift} sends
$X_{i,r}$ to $X_{i,r-2}$. To see its effect on the remaining
coordinates, write $\ell=|J|$. By \eqref{eq:flat-chain},
$T^*F_p=\sigma^{-1}(F_{p+\ell})$, first at block boundaries and
then at intermediate cuts. In the product of
Subsection~\ref{sec:char-tail} we have
$\widehat\tau_{-2} m_t=m_{t+\ell}$ and $j_{t+\ell}=\sigma(j_t)$.
Consequently
\[
 \widehat\tau_{-2}N_p
 =\prod_{t>p}^{\longrightarrow}y_{j_t}(m_{t+\ell})
 =\sigma^{-1}(N_{p+\ell}).
\]
Each matrix entry has only finitely many coweight degrees, so the
weight corrections pass through the product coefficientwise.
Uniqueness of the Gauss factors now gives the identity on $n_0$
as well as on the principal minors. This proves covariance on the
localized chart and hence on both rings. In degree $\delta$ the
inverse is $[-\beta(\delta)]\tau_2$. The correction is trivial
on weight characters and on $Y$-variables.
\end{proof}

In particular, by \eqref{eq:tr-semidir} and
Theorem~\ref{thm:char-horizontal}, on the character image we have
\[
 \widehat\tau_{-2}\mathsf S^b\widehat\tau_{-2}^{-1}
     =\mathsf S^{\sigma b}.
\]
Thus each orbit sum commutes with one lattice step. An individual
derivation commutes with a shift through the length of its orbit.
This distinction will determine which solutions of a scalar Baxter
equation are translates of a single rational function in
Subsection~\ref{allbax:cyclicity}.

\section{Poisson invariance when the exchange matrix is restored up to relabeling}
\label{cls:poisson-section}

In this section we study finite sequences of mutations that restore
the exchange matrix after relabeling. We prove that the resulting
transformations preserve the canonical Poisson bracket. We then
show that they fix each of the two ends of the graph of the seed.

\subsection{Finite mutation sequences, relabeling, and the universal grading}
\label{cls:returns}

Here we define the groups of finite returns and describe their
action on the universal grading. We then express the canonical
bracket in terms of the ordered chamber weights.

Spectral translation gives the first example. On the principal
seed it simply shifts the labels. On the full seed
Lemma~\ref{lem:tr-signed-chambers} realizes it by finitely many
mutations and a relabeling. Why should every transformation of this
kind preserve the canonical bracket? Compatibility alone leaves the
freedom described in Proposition~\ref{alg:degree-lattice}. We will
use the degrees occurring arbitrarily far along the word to rule
out a change of bracket.

\begin{definition}\label{cls:strict-definition}
A \textbf{finite return} is a finite sequence of mutations followed by
a permutation of the entire vertex set which identifies the terminal
exchange matrix with the initial exchange matrix.  If \(X'\) and \(B'\)
are the terminal variables and matrix before relabeling, our convention
is
\[
 \phi(X_p)=X'_{\pi(p)},\qquad
 B_{pq}=B'_{\pi(p),\pi(q)}.
\]
The groups \(\Gamma_{\mathrm{principal}}\) and \(\Gamma_{\mathrm{full}}\)
consist of the resulting field automorphisms of the principal and
full seeds, respectively. A return \emph{has finite support} if
it fixes all but finitely many initial variables.
\end{definition}

Finiteness of a return refers to the number of mutations. For
instance, translation of the principal seed uses no mutations and
moves every vertex. It is a finite return with infinite support.

All vertices are mutable in the infinite seed. Freezing exterior
vertices for a finite calculation retains their independent
variables and their full exchange rows. Thus the return identity in
Definition~\ref{cls:strict-definition} includes entries with both
indices exterior. The groups exclude matrix reversal and infinite
mutation sequences.

Write \(P=P(G)\) for the weight lattice of the group containing
the universal \(q\)-Wronskians. In the automorphism-twisted case
this is the ambient simply laced group. We use the grading lattice
of Proposition~\ref{alg:degree-lattice},
\[
 L=\{(\lambda,\mu)\in P\oplus P:\lambda-\mu\in Q_{\mathrm{root}}\},
 \qquad L_{\mathbb R}=P_{\mathbb R}\oplus P_{\mathbb R}.
\]
At position \(p\) with root \(a_p\) use the negative and positive
reflection products \(u_p,v_p\) of \eqref{alg:chamber-weights}.
The vertex degree and the symmetric form on \(L_{\mathbb R}\) are
\begin{align}
 g_p&=(-u_p\omega_{a_p},-v_p\omega_{a_p}),\label{cls:degree}\\
 b((\lambda,\mu),(\lambda',\mu'))
  &=\tfrac12\bigl((\mu,\mu')_0-(\lambda,\lambda')_0\bigr).
                                                        \label{cls:bform}
\end{align}
Here \((\, ,\, )_0\) is the invariant weight form used in
\eqref{alg:canonical-formula}, with the same normalization in the
fixed-group case. Theorem~\ref{alg:canonical-lattice} gives
\begin{equation}\label{cls:ordered-form}
 \Lambda_{pq}=b(g_p,g_q)\quad(p<q).
\end{equation}
Left and right refer to word order. The spectral exponents decrease
as the block index increases. For the principal seed \(u_p=1\)
everywhere. For the full seed \(u_p=1\) sufficiently far to the left
and \(u_p=w_0\) sufficiently far to the right.

We now use the grading by pairs of weights. Put
\(g'_p=\deg X'_{\pi(p)}\). The mutated degrees satisfy the column
relations for \(B'\). Since \(b'_{\pi(p),\pi(q)}=b_{pq}\), we have
\(\sum_p b_{pq}g'_p=0\) for each \(q\). Thus \(e_p\mapsto g'_p\)
factors through the quotient \eqref{alg:degree-isomorphism},
giving \(A_\phi g_p=g'_p\). For the principal seed the same
description of the quotient follows by taking the all-positive
word. The successor rows still give a triangular minor, and the
incoming and first outgoing degrees generate \(L\).
Applying the argument to the inverse return shows that
\(A_\phi\) is an automorphism of \(L\).

\subsection{Recurring degrees and invariance of the Poisson bracket}
\label{cls:one-tail}

In this subsection we give a criterion for Poisson invariance using
a spanning family of degrees that recur along one tail. We then
verify the criterion for our seeds and use the signs of the pairings
to distinguish the two ends.

The ordered formula \eqref{cls:ordered-form} expresses the bracket
along a tail in terms of chamber degrees. Sufficiently far along
either tail of our positive words, the degrees repeat periodically
while the chamber variables remain algebraically independent.

The reason for allowing a finite set of test variables is that
a return can replace a single variable by a Laurent polynomial.
To compute its bracket with a distant variable we need the tail
formula for all variables in that polynomial at once.

The graph of a seed has an edge between $p$ and $q$ whenever
\(b_{pq}\ne0\). Its \emph{ends} are equivalence classes of one-sided
infinite simple paths. Two paths are equivalent if, after deletion
of any finite vertex set, their tails lie in the same connected component.

\begin{lemma}[A criterion using the degrees at one end]\label{cls:one-tail-lemma}
Let the graph of a locally finite seed be connected with two ends,
called left and right. Suppose all vertices are mutable. Let
\(L\) be the universal grading lattice, \(g_p\) the vertex degrees
and \(\Lambda\) the coefficient matrix of a compatible log-canonical
bracket. Assume the following.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The compatibility diagonal takes finitely many values, all of
the same nonzero sign.
\item There is a symmetric bilinear form \(b\) on \(L_{\mathbb R}\)
such that for every finite set \(F\) of vertices and all \(p\in F\),
\[
 \Lambda_{pq}=
 \begin{cases}
   b(g_p,g_q),& q\text{ sufficiently far to the right},\\
  -b(g_p,g_q),& q\text{ sufficiently far to the left}.
 \end{cases}
\]
The two cutoffs may depend on \(F\) and are uniform for \(p\in F\).
\item Each member of a finite spanning set of \(L_{\mathbb R}\)
occurs as a vertex degree arbitrarily far to the right.
\end{enumerate}

Under these hypotheses, every finite return \(\phi\) preserves the bracket.
Its grading action satisfies
\[
 b(A_\phi x,A_\phi y)=\varepsilon b(x,y),
 \qquad
 \varepsilon=
 \begin{cases}
  1,&\phi\text{ preserves the ends},\\
 -1,&\phi\text{ interchanges the ends}.
 \end{cases}
\]
\end{lemma}

\begin{proof}
Local finiteness ensures that a finite mutation word alters only
finitely many matrix entries. After we remove the endpoints of the
altered edges, the original and terminal graphs agree. They thus
have canonically identified ends, and the relabeling \(\pi\)
induces a permutation of the two ends. After relabeling, the
compatibility diagonal is a permutation \(\Delta'\) of the original diagonal \(\Delta\).
Both skew-symmetrize \(B\), so their entrywise ratios agree along each
edge. Connectedness gives \(\Delta'=c\Delta\). The common sign
gives \(c>0\), and comparison of the least absolute values in the
common finite set of entries gives \(c=1\).

The logarithmic bracket matrix \(\Lambda^\phi\) of the returned
variables thus has the same compatibility diagonal as \(\Lambda\).
Their difference \(K\) satisfies \(B^{\mathsf T}K=KB=0\).
Factoring through the universal grading gives
\[
 K_{pq}=s(g_p,g_q)
\]
for an alternating bilinear form \(s\) on \(L_{\mathbb R}\).
We will pair the returned variables with distant variables unchanged
by mutation. This will express \(s\) as a difference of symmetric
forms.

For an arbitrary vertex \(p\), let \(F\) consist of \(p\) and the indices of
all initial variables occurring in the Laurent expansion of
\(\phi(X_p)\). This set is finite because the return uses finitely
many mutations. Each monomial in the expansion has degree
\(A_\phi g_p\).

For a degree \(y\) in the recurring family, there is a sequence \(q_\nu\)
tending to the right with \(g_{q_\nu}=y\). Eventually
\(\pi(q_\nu)\) lies outside the mutation support, so
\(\phi(X_{q_\nu})=X_{\pi(q_\nu)}\) has degree \(A_\phi y\).
For this same \(F\), the right tail formula applies to
\(q_\nu\), and the formula on the image end applies to
\(\pi(q_\nu)\), for all sufficiently large \(\nu\).
The original logarithmic coefficient is \(b(g_p,y)\).
By the Leibniz rule every monomial in \(\phi(X_p)\) pairs with
\(X_{\pi(q_\nu)}\) with the same logarithmic coefficient
\(\varepsilon b(A_\phi g_p,A_\phi y)\). Summing the monomials
and subtracting the original coefficient gives
\[
 s(g_p,y)
  =\varepsilon b(A_\phi g_p,A_\phi y)-b(g_p,y).
\]
The vertex degrees span the first argument, and the recurring
family spans the second. The equality therefore holds on the
entire lattice. The left side is alternating, and the right side
is symmetric. Both vanish in characteristic zero.
\end{proof}

\begin{lemma}\label{cls:recurring-degree-basis}
For either seed and for each of its two ends, there is a finite
spanning set of \(L_{\mathbb R}\) whose members occur as vertex
degrees arbitrarily far toward that end. The spanning sets at
the two ends may differ.
\end{lemma}

\begin{proof}
The positive word is periodic. Its Weyl product over one period
has finite order, so a multiple of the period repeats every degree
in either sufficiently remote tail. At a cut in the right tail of
the full signed word, the first components of the incoming degrees
are \(-w_0\omega_a\). In the left tail, and on both tails of the
principal word, they are \(-\omega_a\). In each case they span the
first factor of \(L_{\mathbb R}\).

At the first occurrence of each root after the cut, the outgoing
degree differs from the incoming one by \((0,V\beta_a)\), where
\(V\) is the positive prefix at the cut and the \(\beta_a\) form
a triangular root basis in first-occurrence order. These
differences span the second factor, proving the claim.
\end{proof}

\begin{lemma}\label{cls:tail-pairing-sign}
For two vertices \(p,q\) in one sufficiently remote tail,
\(b(g_p,g_q)\leq0\). At consecutive occurrences \(q=p^+\) of
one root \(a\), the value is
\(-\tfrac12(\omega_a,\alpha_a)_0<0\).
\end{lemma}

\begin{proof}
Constancy of the negative prefix in a sufficiently remote tail gives
\[
 b(g_p,g_q)
  =\tfrac12\bigl((\omega_{a_p},w\omega_{a_q})_0
                         -(\omega_{a_p},\omega_{a_q})_0\bigr)
  \leq0
\]
for \(w=v_p^{-1}v_q\). The inequality follows because a dominant
weight minus any Weyl translate is a nonnegative sum of simple roots.
For \(q=p^+\), all intervening reflections fix \(\omega_a\),
so \(w^{-1}\omega_a=s_a\omega_a=\omega_a-\alpha_a\).
The pairing is therefore \(-(\omega_a,\alpha_a)_0/2<0\).
Such pairs occur arbitrarily far out.
\end{proof}

\begin{theorem}\label{cls:poisson}
For the untwisted construction in finite simple type and for each
prescribed automorphism-twisted construction on a simply laced
group, every finite return \(\phi\) preserves the canonical Poisson
bracket. It induces a regular Poisson automorphism of
\(\mathcal R^{N_-}\) for the principal seed and of \(\mathcal R\)
for the full seed. It fixes each end of the graph of the seed,
and \(A_\phi\) is an isometry of the form \(b\) in \eqref{cls:bform}.
\end{theorem}

\begin{proof}
The successor edges join the occurrences of each simple root in
a two-sided path. To see how these paths are connected, restrict
either periodic tail to two adjacent roots \(a,b\). Both recur
indefinitely. Let \(p,q\) be the last positions in two successive
runs of \(a\)'s and \(b\)'s, respectively. Then
\(p<q<p^+<q^+\), so \eqref{eq:fr-signed-matrix} or
\eqref{eq:ordinary-fr-signed-matrix} gives an edge between \(p\)
and \(q\). Such edges occur arbitrarily far along either tail.
Since the Dynkin diagram is connected, so is the graph of the seed.

After deletion of any finite set of vertices, all vertices
sufficiently far to the right still lie in one component, and the
same holds on the left. These are the only possible ends, since
only finitely many vertices lie between the two tails. Periodicity
bounds the gaps between consecutive occurrences of each root,
and hence the lengths of all edges. The finite insertion of
negative letters in the full word changes only finitely many
such gaps. Deleting an interval wider than the maximum edge length
therefore separates the two tails. Both seeds have exactly two ends.

For every finite set of vertices we can choose a cut to its right
and another to its left. The ordered formula
\eqref{cls:ordered-form} and skew-symmetry give the two required
signs beyond the respective cuts.
Lemma~\ref{cls:recurring-degree-basis} supplies the recurring
spanning degrees. Up to a fixed common sign, the compatibility
diagonal is \(1\) in an ambient simply laced seed and the positive
Cartan symmetrizer in the valued seed of the untwisted construction. Hence
Lemma~\ref{cls:one-tail-lemma} gives Poisson invariance.

If the return interchanged the ends, there would be consecutive
occurrences of one root far enough to the right that their images
lie in the left tail outside the mutation support. By
Lemma~\ref{cls:tail-pairing-sign} the original pair has strictly
negative pairing. The sign change of \(b\) would give the images
strictly positive pairing. They need not be consecutive, but the
same lemma gives a nonpositive pairing for every pair sufficiently
far to the left. Thus each end is fixed and \(A_\phi\) is an isometry.

A return permutes the entire family of mutation charts and therefore
preserves the upper cluster algebra.  By Corollary~\ref{alg:upper-input}, returns of
the principal seed act regularly on the decorated coordinate ring,
and returns of the full seed act regularly on the full coordinate
ring.
\end{proof}

\section{Difference Drinfeld--Sokolov reduction}
\label{alg:ds-section}

In this section we recover the Poisson kernels of
Section~\ref{alg:kernels} by difference Drinfeld--Sokolov reduction.
We first treat the untwisted case. We then construct and reduce
a Poisson bracket on the coset \(LG\sigma\) of the loop group
for each prescribed nontrivial automorphism \(\sigma\).

The cluster construction gives a bracket on universal \(q\)-Wronskians
and hence on the Steinberg parameters. A second way to obtain a
bracket on these parameters is to reduce a bracket on difference
connections. To compare the two, we pull the reduced bracket back
to the Miura variables. In these coordinates the comparison amounts
to computing a matrix of rational functions, one entry for each
pair of simple-root labels.

\subsection{Formal loops and the Fourier convention}\label{subsec:ds-formal-loops}

Here we specify the coefficientwise formal loop domain for nonlinear
reduction. We then explain how a difference operator determines the
sign of its Fourier bracket.

We now relate the parameters \(\eta\) and \(v\) that were independent
in Section~\ref{sec:characters}. The shifts on loop arguments are
\(Sf(u)=f(vu)\) and \(T=S^2\). Thus the geometric step is
\(\eta=v^2\), and the \(d\)-step iterate for \(d=\operatorname{ord}\sigma\)
has shift \(q=\eta^d\). In particular, \(q=v^2\) in the untwisted
case. Here \(T\) acts on the loop argument, whereas in
\eqref{eq:tr-generators} it translates the inverse lattice index.

For the nonlinear calculation we work in the formal neighborhood
of a generic constant Miura loop. Scalar entries belong to
\(\C(v)[u,u^{-1}][[\varepsilon]]\), with the coefficient field
extended by the generic constant parameters as needed. At each
degree in \(\varepsilon\) only finitely many Fourier modes occur,
and their range may depend on the degree. Multiplication, inversion
about an invertible constant loop, root projections and rational
Cartan operators regular on the relevant modes preserve this
domain. For a
subgroup $K$ of $G$ or a Lie subalgebra $\mathfrak k$ of
$\mathfrak g=\operatorname{Lie}G$, we write $LK$ or $L\mathfrak k$
for the corresponding formal loops.

The order of operations matters at the constant mode. We first
invert $T-\sigma$ in the rational function field in $T$ and combine
the factors of the reduced tensor. Only after the pole at $T=1$
has canceled do we evaluate the tensor on loops. Thus every
coefficient in the constant-term pairing and the tensor identities
is a finite sum. The calculation requires neither an analytic
inverse nor a topology on all bilateral Fourier series.

We use the constant-term pairing, with
\(\operatorname{CT} f=[u^0]f\), so that \(S^*=S^{-1}\).
We consider functions whose differentials are represented by
gradients for this pairing in the formal loop domain. For
\(y_i(u)=\sum_n y_i[n]u^{-n}\), the gradients of \(y_i[n]\) and
\(y_j[-n]\) are \(e_i u^n\) and \(e_j u^{-n}\). An operator
\(J(S)\) acting on the second gradient is therefore evaluated at
\(v^{-n}\). In particular,
\begin{equation}\label{alg:operator-mode-sign}
 \{F,G\}=\operatorname{CT}(\delta F)^TJ(S)\delta G
 \quad\Longrightarrow\quad
 \{y_i[n],y_j[m]\}=J_{ij}(v^{-n})\delta_{n,-m}.
\end{equation}
Since $H(z^{-1})=-H(z)$, the mode kernel $H(v^n)$ in
Proposition~\ref{alg:finite-contacts} corresponds to the operator
$-H(S)$ acting on the gradient $\delta G$ of the second argument
in $\{F,G\}$.
In the untwisted calculation below the reduction operator acts on
the \emph{first} gradient, on which \(T\) has eigenvalue \(v^{2n}\).

We denote the reduced bracket by
\(\{\ ,\ \}_{\mathrm{opposite}}\). After the change of spectral
origins \(a_i(u)=Y_i(v^{\xi_i}u)\), which we call \emph{rephasing},
its mode kernel is \(-H^\pm(v^n)\) in the two constructions.
We therefore reverse the overall sign to match
Proposition~\ref{alg:finite-contacts}(ii), independently of which
gradient the operator acts on.

\subsection{The untwisted reduction}

In this subsection we use the Coxeter factorization of the Cartan
matrix to compute the untwisted reduced tensor. We then use the
spectral heights to identify its variables with the prescribed
Miura currents.

For $G$ of arbitrary finite simple type, we write $C=L_0+U_0$, where
$L_0$ and $U_0$ are lower and upper triangular, respectively, with
diagonal entries one. The Steinberg section uses \(c=s_1\cdots s_r\).
In the fundamental-weight basis the matrix of $c$ and the Gram
matrix of the invariant form are
\begin{equation}\label{alg:ordinary-coxeter}
 C_c=-L_0U_0^{-1},\qquad \Gamma=DC^{-1}.
\end{equation}
For the first formula, the product of the simple-reflection matrices
$I-Ce_ie_i^T$ sends the $j$th column of $U_0$
to minus the $j$th column of $L_0$.  The second follows from
$C^T\Gamma=D$.

In \cite[\S1, (1.1)]{SS} the gauge action on the cell
\(LN_+\dot s^{-1}LN_+\) is \(L\mapsto\tau(n)Ln^{-1}\).
Thus \(s=c^{-1}\), with \(\dot s=\dot c^{-1}\), and \(\tau=T\).
Our lower Miura representative \(\prod_i^{\longrightarrow}P_i(a_i)\)
from Subsection~\ref{subsec:unipotent-normalization} has torus
projection \(h=\prod_i\alpha_i^\vee(a_i)\), so \(a_i=\omega_i(h)\).
The auxiliary variable \(x\) in \cite[Lemma~4.9]{SS} satisfies
\(h=x\,s(x)^{-1}\).

On the Cartan quotient the left and right gradients agree.
With \(U=(1-sT)^{-1}\), the Cartan parts of \(r_+\) and \(r_-\)
in \cite[(2.8)]{SS} are \(U\) and \(sTU\). Since \(s\) commutes
with \(T\), the operator acting on the first gradient is
\[
 r_++r_--Tr_+-r_-T^{-1}
  =(1+sT-T-s)U=(1-T)(1-s)(1-sT)^{-1},
\]
as in \cite[Proposition~4.6, (4.1)]{SS}.

\begin{proposition}\label{alg:ds-ordinary}
For the untwisted reduction in any finite simple type put
\(b_i[n]=[u^{-n}]\log a_i(u)\) and \(y_i[n]=[u^{-n}]\log Y_i(u)\).
Before sign reversal the bracket is
\[
 \{b_i[n],b_j[m]\}_{\mathrm{opposite}}
     =K_{c,ij}(v^{2n})\delta_{n,-m},
\]
where
\begin{equation}\label{alg:ordinary-raw-kernel}
 K_c(z)=(1-z)D(U_0+zL_0)^{-1}.
\end{equation}
Choose heights \(\xi_j=\xi_i-1\) along every edge with \(i<j\)
and set \(a_i(u)=Y_i(v^{\xi_i}u)\). Then
\[
 \{y_i[n],y_j[m]\}_{\mathrm{opposite}}
       =-H^-_{ij}(v^n)\delta_{n,-m}.
\]
After sign reversal the Miura pullbacks of the Steinberg currents
satisfy the fundamental-current bracket \eqref{alg:current-exchange}.
\end{proposition}

\begin{proof}
The gradient of \(b_i[n]\) is \(\omega_i u^n\). Applying the
operator to this first gradient sets \(T=z=v^{2n}\).
Moving \(s=c^{-1}\) to the second weight in the invariant pairing
replaces it by \(c\). Thus the reduced mode kernel is
\[
 \Gamma(1-z)(I-C_c)(I-zC_c)^{-1}.
\]
Using \eqref{alg:ordinary-coxeter}, one has
$I-C_c=CU_0^{-1}$ and
$I-zC_c=(U_0+zL_0)U_0^{-1}$, which give
\eqref{alg:ordinary-raw-kernel}.

The Dynkin diagram is a tree, so the heights exist. We now use
$z$ for the eigenvalue of $S$, so that $T$ has eigenvalue $z^2$.
For $V(z)=\operatorname{diag}(z^{-\xi_i})$, entrywise comparison
gives
\[
 U_0+z^2L_0=zV(z)C^-(z)V(z)^{-1}.
\]
The diagonal is $1+z^2$. On each edge $i<j$, the exponent
$1-\xi_i+\xi_j$ above the diagonal is zero, and the exponent
below it is two. Inverting this identity gives
$K_c(z^2)=-V(z)H^-(z)V(z)^{-1}$. Since
$b_i[n]=v^{-\xi_i n}y_i[n]$, the change to the $y$-modes cancels
the two diagonal factors. The generalized Miura map is Poisson
by \cite[Theorem 4.10]{SS}. After reversing the sign we have the
mode bracket of Proposition~\ref{alg:finite-contacts}(ii) with
kernel \(H^-\). By Theorem~\ref{alg:character-input} the Steinberg
pullbacks are the fundamental characters, so that proposition
gives their current bracket.
\end{proof}

For $A_1$, the first mode before sign reversal gives
$(1-q)/(1+q)$, whereas $H^-(v)=(v^2-1)/(v^2+1)$. This displays
both the sign and the relation $q=v^2$.

For the untwisted construction we take $q_{\mathrm{FR}}\to1$ with
$v=t_{\mathrm{FR}}$, so our geometric shift is $q=t_{\mathrm{FR}}^2$.
The shift in \cite[Conjecture~3]{FR} is $p=t_{\mathrm{FR}}^{r^\vee}$
(see also \cite[Section~4.5]{FHR}). Here the lacing number
$r^\vee$ is the ratio of the squared lengths of long and short
roots, with $r^\vee=1$ in simply laced type. The shifts agree
for $r^\vee=2$. For $r^\vee=1$ or $3$, comparing the two
spectral normalizations requires a separate argument.

\subsection{A Poisson bracket on the coset \texorpdfstring{$LG\sigma$}{LG sigma}}

In this subsection we construct the bracket on the coset $LG\sigma$
using a Lagrangian splitting of the quadratic double. We then prove
the Jacobi identity and verify that both unipotent gauge groups are
admissible subgroups of the Poisson--Lie gauge group.

Here $G$ is simply laced and $\sigma$ acts pointwise on loops by the
pinned automorphism of $G$. We regard $LG\sigma$ as a coset in
\(LG\rtimes\langle\sigma\rangle\). The automorphism preserves the
invariant pairing, but it need not preserve the operator \(r\)
used to define the bracket. We will use the invariant pairing
on the double to prove Jacobi directly on the coset.

In the simple-coroot basis the invariant form has matrix
\(A=\widehat A\). On loops we use
\(\langle x,y\rangle=\operatorname{CT}(x(u),y(u))\).
We recall the automorphisms and ordered representatives \(J\) from
Table~\ref{tab:root-data}, now listing the orbit sizes explicitly.
We write $o_i$ for the size $d_i=|O_i|$ of the orbit in the
automorphism-twisted construction.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Orbit-sum type & $\sigma$ & $J$ & $(o_i)$\\
\midrule
$B_n$ & $j\mapsto2n-j$ & $(1,\ldots,n)$ & $(2,\ldots,2,1)$\\
$C_n$ & $(n\ n+1)$ & $(1,\ldots,n)$ & $(1,\ldots,1,2)$\\
$F_4$ & $(1\ 6)(3\ 5)$ & $(1,2,3,4)$ & $(2,1,2,1)$\\
$G_2$ & $(1\ 3\ 4)$ & $(1,2)$ & $(3,1)$\\
\bottomrule
\end{tabular}
\end{center}
The $E_6$ edges are $13,34,45,56,24$. Vertex $2$ is central in
$D_4$, and vertices $n,n+1$ are terminal in $D_{n+1}$. The
reflection and shift operators are
\[
 r_i=I-e_iA_{i,*},\qquad c=\prod_{i\in J}r_i,\qquad
 \gamma=c\sigma,\qquad \Theta=\gamma^{-1}T.
\]
The product $c$ uses one representative per orbit and need not be
a Coxeter element of $G$. To invert $1-\Theta$ on nonzero modes,
we use that $v$ is indeterminate and $\gamma$ has finite order.

\Needspace{6\baselineskip}
On the constant mode \(T=1\), so we need to invert
\(1-\gamma^{-1}\). By Proposition~\ref{input:twisted-coxeter-power},
equation~\eqref{eq:fr-root-block} gives \(\gamma^m=-I\) with
\(m=2n-1,n+1,9,6\), respectively, in the four cases of the table
(see also \cite[Theorem~7.1]{Miura}). Thus \(1\) is not an
eigenvalue of \(\gamma\). For \(\sigma=1\) the same conclusion
holds because a finite Coxeter element has no nonzero fixed vector.

Let \(P_+,P_0,P_-\) be the projections in the triangular decomposition
of \(L\mathfrak g\) onto \(L\mathfrak n_+,L\mathfrak h,L\mathfrak n_-\),
respectively. Set
\[
 r_+=P_++(1-\Theta)^{-1}P_0,\qquad
 r_-=-P_-+\Theta(1-\Theta)^{-1}P_0,\qquad
 r=\tfrac12(r_++r_-).
\]
Then $r_+-r_-=I$, $r_+^*=-r_-$, and $[T,r]=0$.
For left and right gradients defined by
$dF(e^{tX}L)/dt|_0=\langle\nabla F,X\rangle$ and
$dF(Le^{tX})/dt|_0=\langle\nabla'F,X\rangle$, the bracket before
sign reversal is
\begin{align}
 \{F,G\}_{\mathrm{opposite}}(L)
 ={}&\langle r\nabla F,\nabla G\rangle
    +\langle r\nabla'F,\nabla'G\rangle\notag\\
 &-\langle Tr_+\nabla'F,\nabla G\rangle
    -\langle r_-T^{-1}\nabla F,\nabla'G\rangle.
 \label{alg:ds-bracket}
\end{align}
On the identity component this is the standard factorizable
difference bracket~\cite[(2.8)]{SS}.

The quadratic double is the direct sum
$\mathfrak d=L\mathfrak g\oplus L\mathfrak g$ with pairing
$\langle\!\langle(a,b),(a',b')\rangle\!\rangle
=\langle a,a'\rangle-\langle b,b'\rangle$.
A Lagrangian splitting here means a decomposition into two Lie
subalgebras, each equal to its orthogonal complement for this pairing.
It converts the triangular operators into an identity that controls
Jacobi on the group-valued currents.

\begin{lemma}\label{alg:ds-manin-splitting}
The diagonal subalgebra and
$\mathfrak l^*=\{(r_+x,r_-x):x\in L\mathfrak g\}$ form a
Lagrangian splitting of the quadratic double
$L\mathfrak g\oplus L\mathfrak g$.  Its skew operator is
\[
 \begin{gathered}
 R_{\mathfrak d}=\begin{pmatrix}r&-r_+\\r_-&-r\end{pmatrix},\\
 [R_{\mathfrak d}x,R_{\mathfrak d}y]
 -R_{\mathfrak d}([R_{\mathfrak d}x,y]+[x,R_{\mathfrak d}y])
 =-\tfrac14[x,y].
 \end{gathered}
\]
\end{lemma}

\begin{proof}
The triangular factorization gives the decomposition
\[
 \mathfrak d=\delta L\mathfrak g\mathbin{\dot+}\mathfrak l^*.
\]
The second summand consists of pairs $(X_++h,-X_-+\Theta h)$,
where $X_\pm\in L\mathfrak n_\pm$ and $h\in L\mathfrak h$.
It is a Lie subalgebra because brackets in either Borel have zero
Cartan projection. Only the Cartan entries contribute to the
pairing, and their contributions cancel by
$\Theta^*\Theta=1$. The diagonal is isotropic as well.
For a pair $(a,b)$, subtracting $(r_+x,r_-x)$ with $x=a-b$
leaves a diagonal pair, since $r_+-r_-=I$. This proves the
direct sum and hence maximal isotropy of both summands.
The corresponding skew operator is
\[
 R_{\mathfrak d}=\tfrac12(P_{\mathfrak l^*}-P_{\delta L\mathfrak g})
       =\begin{pmatrix}r&-r_+\\r_-&-r\end{pmatrix}.
\]

The operator acts by $1/2$ on $\mathfrak l^*$ and by $-1/2$ on
the diagonal. For two elements in one summand their bracket lies
in the same summand. For a mixed pair the two terms inside
$R_{\mathfrak d}$ cancel. Both cases give $-\tfrac14[x,y]$.
\end{proof}

An \textbf{admissible subgroup} of the Poisson--Lie gauge group
is one whose Lie algebra annihilator is closed under the dual
Lie bracket. This is the criterion used here to obtain a bracket
on invariant functions.

\begin{lemma}\label{alg:ds-jacobi}
Equation~\eqref{alg:ds-bracket} defines a Poisson bracket on
$LG\sigma$.  The gauge action of the identity component is a
Poisson action for its factorizable Poisson--Lie structure,
and $LN_+$ and $LN_-$ are admissible subgroups.
\end{lemma}

\begin{proof}
The group \(LG\times LG\) acts by \((a,b)\cdot L=T(a)Lb^{-1}\).
The infinitesimal action of its Lie algebra \(\mathfrak d\) sends
\((x,y)\) to \((Tx)L-Ly\). The minus sign in the second summand
of the double pairing gives the action gradient
\((T^{-1}\nabla F,\nabla'F)\). Pairing \(R_{\mathfrak d}\) with
these gradients gives \eqref{alg:ds-bracket}.
The operator identity of Lemma~\ref{alg:ds-manin-splitting} implies
that contracting the Schouten square with three gradients gives a
scalar multiple of the invariant trilinear form
\((x,y,z)\mapsto\langle\!\langle x,[y,z]\rangle\!\rangle\).
At \(L=l\sigma\), with \(\operatorname{Ad}_L=\operatorname{Ad}_l\circ\sigma\),
the infinitesimal stabilizer is
\[
 \{(T^{-1}\operatorname{Ad}_Lx,x):x\in L\mathfrak g\}.
\]
This graph is a Lagrangian Lie subalgebra, since $T$ and
$\operatorname{Ad}_L$ preserve both the pairing and the Lie bracket.
Each action gradient annihilates the stabilizer and therefore lies
in its orthogonal complement, which is the stabilizer itself.
The bracket of two such gradients pairs to zero with the third.
Thus the Schouten square projects to zero. The argument applies
on the coset $LG\sigma$ because the pinned automorphism
preserves the invariant form.

For covariance, let \(r_{\mathfrak d}\) be the bivector corresponding
to \(R_{\mathfrak d}\), and write \(a_L(d)=d\cdot L\) for the orbit
map. The bivector of \eqref{alg:ds-bracket} is
\(\Pi(L)=(da_L)_1 r_{\mathfrak d}\). Since
\(a_{d\cdot L}(e)=a_L(ed)\) and \(d\cdot a_L(e)=a_L(de)\), we get
\[
 \Pi(d\cdot L)-d_*\Pi(L)
  =(da_L)_d\bigl((R_d)_*r_{\mathfrak d}-(L_d)_*r_{\mathfrak d}\bigr),
\]
where \(R_d,L_d\) are right and left translations on the double.
The difference in parentheses is the multiplicative Poisson
bivector on the double. Indeed its two translates commute, and
the Schouten squares cancel by the invariance of the trilinear
form above.

For \(d=(h,h)\), right translation back to the identity gives
\(R_{\mathfrak d}-\operatorname{Ad}_dR_{\mathfrak d}\operatorname{Ad}_d^{-1}\).
Since \(r_\pm=r\pm I/2\), the identity terms cancel. The image of
\((x,y)\) is a diagonal pair with both entries equal to
\[
 (r-\operatorname{Ad}_h r\operatorname{Ad}_h^{-1})(x-y).
\]
This is the Poisson--Lie structure on the diagonal gauge group
for our sign convention. Differentiating at the identity gives
the dual bracket \(-[rx,y]-[x,ry]\) under the invariant pairing.
The annihilators of \(L\mathfrak n_\pm\) identify with
\(L\mathfrak b_\pm\). Each is closed under this bracket because
\(r\) preserves each Borel. Hence both unipotent subgroups are
admissible.
\end{proof}

\subsection{The oper cell and its Miura chart}

Here we prove that the invariant Hamiltonian fields are tangent to
the oper cell. We then identify the lower-Borel Miura chart and show
that the bracket on it is independent of the ambient extensions.

For \(w=\dot c\sigma\) the oper cell is \(\mathcal M=LN_+wLN_+\).
Writing \(L=M\sigma\) with \(M\in LN_+\dot cLN_+\), we have
\[
 T(U)LU^{-1}=\bigl(T(U)M\sigma(U)^{-1}\bigr)\sigma
 \qquad (U\in LN_+).
\]
The formal loop coefficient algebra of
Subsection~\ref{subsec:ds-formal-loops} is a difference algebra
with \(\tau=T\). By Corollary~\ref{cor:normalization-difference}
there is a unique \(U\in LN_+\) for which
\(T(U)M\sigma(U)^{-1}\) takes values in \(\Sigma_c\).
Thus each gauge orbit has a unique representative \(A\sigma\)
with \(A\) a loop in the Steinberg section. The corresponding
statement for sequences is \cite[Proposition~7.3]{Miura}.

Identifying tangent vectors by \(\delta L\mapsto\delta L\,L^{-1}\),
we write the gauge directions as
\(TX-\operatorname{Ad}_L X\), \(X\in L\mathfrak n_+\).

\begin{lemma}\label{alg:ds-cell-tangency}
For every $LN_+$-invariant function, its Hamiltonian vector field
under \eqref{alg:ds-bracket} is tangent to $\mathcal M$.
\end{lemma}

\begin{proof}
Write \(a=\nabla F\), \(\mathcal A=\operatorname{Ad}_L\) and
\(Z_F=a-T\mathcal A^{-1}a\). The differential along a gauge direction
is \(\langle T^{-1}Z_F,X\rangle\). Gauge invariance thus gives
\(Z_F\in L\mathfrak b_+\). The Hamiltonian
operator in the first argument of \eqref{alg:ds-bracket}
factors as
\begin{equation}\label{alg:tangent-factorization}
 K_La=r_+Z_F-\mathcal A r_-T^{-1}Z_F.
\end{equation}
For \(L=n_1wn_2\), right multiplication by \(L^{-1}\) identifies
the tangent space of the cell with
\(L\mathfrak n_++\operatorname{Ad}_{n_1w}L\mathfrak n_+\).
Since \(Z_F\) lies in the upper Borel, its root part in
\eqref{alg:tangent-factorization} contributes only to the first
summand. For the Cartan part we can replace
$\mathcal A$ by $\gamma$ modulo this tangent space. Indeed, for
a Cartan vector $h$, $\operatorname{Ad}_{n_2}h-h$ lies in
$L\mathfrak n_+$ and hence contributes to the second summand
after conjugation by $n_1w$. The remaining difference
$\operatorname{Ad}_{n_1}\gamma h-\gamma h$ lies in the first
summand. With $U=(1-\Theta)^{-1}$, the Cartan contribution
modulo the tangent space is therefore zero by
$U-\gamma\Theta UT^{-1}=0$.
\end{proof}

\begin{lemma}\label{alg:ds-cell}
The intersection of \(\mathcal M\) with \(LB_-\,\sigma\) consists
of the products
\[
 \left(\prod_{i\in J}^{\longrightarrow}P_i(a_i)\right)\sigma.
\]
The pullback of the reduced bracket of two functions to this
intersection can be computed from \eqref{alg:ds-bracket} using
only the Cartan parts of their gradients.
\end{lemma}

\begin{proof}
The factorization follows from
Section~\ref{subsec:unipotent-normalization}, since \(\sigma\)
preserves \(LN_+\). First we check that the bracket on the
quotient is independent of the ambient extensions. At
\(L\in\mathcal M\) let \(V_L=T_L\mathcal M\) and let \(D_L\)
be the tangent space to the gauge orbit. The calculation in
Lemma~\ref{alg:ds-cell-tangency} applies to any covector annihilating
the gauge directions. Thus, with \({}^\circ\) denoting annihilators,
\[
 \Pi^\sharp(D_L^\circ)\subseteq V_L,\qquad
 \Pi^\sharp(V_L^\circ)\subseteq D_L,
\]
where the second inclusion follows by skewness. Changing an
extension adds a covector in \(V_L^\circ\), so it does not affect
the bracket with a reduced function.

The cell and \(LB_-\,\sigma\) meet transversely since their tangent
spaces contain \(L\mathfrak n_+\) and \(L\mathfrak b_-\), respectively.
On the cell we take the gauge-invariant pullback of a reduced
function. On \(LB_-\,\sigma\) we extend its restriction to the
intersection by torus projection, retaining the coordinates \(a_i\)
for \(i\in J\). These two functions agree on the intersection.
Transversality gives a local formal extension with both restrictions,
using the root-space splitting at each degree in \(\varepsilon\).
The extension need only be invariant along the gauge orbits in
the cell.

On \(LB_-\,\sigma\) this extension is constant along the lower
unipotent directions. Its gradients therefore lie in
\(L\mathfrak b_-\), so only their Cartan parts contribute to
\eqref{alg:ds-bracket}. This calculation requires no global inverse
to the Miura map.
\end{proof}

\subsection{The Cartan tensor in the automorphism-twisted construction}

In this subsection we eliminate the Cartan directions outside the
representative set and compute the remaining entries on each root
orbit. We then compare the reduced tensor, including its constant
mode, with the deformed Cartan kernel of the automorphism-twisted construction.

Put \(r_G=\operatorname{rank}G\) and \(\ell=|J|\). In the
simple-coroot basis the inclusion \(B:\C^\ell\to\C^{r_G}\)
has columns \(e_i\), \(i\in J\), in the prescribed order.
The upper triangular \(\ell\times\ell\) matrix \(E\) has diagonal
entries one and entries \(E_{ij}=A_{ij}\) for \(i\prec j\) in
\(J\). Direct multiplication of the simple reflections gives
\begin{equation}\label{alg:partial-euler}
 E+E^T=B^TAB,\qquad (I-c)A^{-1}=BE^{-1}B^T.
\end{equation}
To see the second identity in \eqref{alg:partial-euler}, we order
the representatives as \(i_1,\ldots,i_\ell\) and set
$v_k=r_{i_1}\cdots r_{i_{k-1}}e_{i_k}$.
Telescoping the reflection product gives
$(I-c)A^{-1}=\sum_k v_ke_{i_k}^T$. Applying the same calculation
to the prefix ending before $i_k$ gives
$v_k=e_{i_k}-\sum_{a<k}v_a A_{i_a i_k}$.
If $V$ has columns $v_k$, this reads $VE=B$. Consequently
$(I-c)A^{-1}=VB^T=BE^{-1}B^T$, even when $J$ is a proper
subset of the root set.

We now use the full logarithmic Cartan column in the simple-coroot
basis. On \(LB_-\,\sigma\) the \emph{Cartan parts} of the gradients
satisfy $\nabla'=\sigma^{-1}\nabla$, since conjugation by the
lower Borel acts trivially on its Cartan quotient. With
$U=(1-\Theta)^{-1}$ and $r_0=(1+\Theta)/(1-\Theta)$,
the first-argument operator is
\[
 K=r_0/2+\sigma (r_0/2)\sigma ^{-1}-TU \sigma ^{-1}
                  -\sigma \Theta UT^{-1}
   =(T-\sigma )(c\sigma -T)^{-1}(I-c).
\]
To verify the factorization, we expand
$(I-\sigma T^{-1})U(\Theta-T\sigma^{-1})$.
Since $U\Theta=U-I$, the first and last terms combine to
$U-I+\sigma U\sigma^{-1}=r_0/2+\sigma(r_0/2)\sigma^{-1}$.
Now $U=(c\sigma-T)^{-1}c\sigma$ and
$c\sigma(\Theta-T\sigma^{-1})=T(I-c)$. Substitution gives
the last product without interchanging noncommuting factors.
The gradient for the invariant pairing is $A^{-1}\delta F$ in
coroot coordinates. Moving the skew operator to the second
argument gives
\begin{equation}\label{alg:ds-full}
 J_{\rm full}(T)=-KA^{-1}
   =(T-\sigma )(T-c\sigma )^{-1}(I-c)A^{-1}.
\end{equation}

The full tensor has size \(r_G\times r_G\). On the \(\ell\)
representative coordinates we use the following
\(\ell\times\ell\) matrices, with all inverses taken over the
rational function field in \(T\),
\begin{equation}\label{alg:twisted-resolvent}
 J_\sigma(T)=[E+B^TA\sigma(T-\sigma)^{-1}B]^{-1},
 \qquad K_\sigma(T)=J_\sigma(T)^{-1}.
\end{equation}
For the heights \(\xi_i\) of \eqref{eq:principal-phases} we set
\[
 \begin{array}{c|c}
 B_n&\xi_i=-2(i-1)\ (i<n),\quad\xi_n=-2n+3\\
 C_n&\xi_i=-(i-1)\\
 F_4&(0,-2,-2,-3)\\
 G_2&(0,-1)
 \end{array}
 \qquad Q(S)=\operatorname{diag}(S^{\xi_i}).
\]
The inclusion $B$ selects the Cartan coordinates that occur in
the lower Miura chart. We first check that the other coordinates
can be fixed at zero.

\begin{lemma}\label{alg:ds-cartan-elimination}
The full tensor \eqref{alg:ds-full} is
\begin{equation}\label{alg:cartan-elimination}
              J_{\rm full}(T)=B J_\sigma(T)B^T.
\end{equation}
The logarithmic Cartan coordinates outside \(J\) are Casimirs.
On their common zero level the tensor before sign reversal is
\(J_\sigma(T)\).
\end{lemma}

\begin{proof}
By \eqref{alg:partial-euler},
$T-c\sigma =(T-\sigma )+BE^{-1}B^TA\sigma $.  The resolvent identity in
\eqref{alg:ds-full} therefore gives
\[
 J_{\rm full}(T)=B[E+B^TA\sigma (T-\sigma )^{-1}B]^{-1}B^T.
\]
We use the abbreviations $D_T=T-\sigma$ and $M=B^TA\sigma D_T^{-1}B$.
The resolvent step amounts to the identity
\[
 (D_T+BE^{-1}B^TA\sigma )D_T^{-1}B=B E^{-1}(E+M).
\]
Multiplying on the left by $D_T(T-c\sigma)^{-1}$ and on the
right by $(E+M)^{-1}B^T$ gives \eqref{alg:cartan-elimination}
by \eqref{alg:ds-full}. This calculation takes place in the
rational function field. Covectors supported outside the
representative set lie in the kernel of $B^T$, so the corresponding
coordinates are Casimirs. Their common zero level is Poisson and
contains precisely the logarithmic columns $B(\log a_i)_i$ of
the projected lower Miura chart. The induced tensor is therefore
\eqref{alg:twisted-resolvent}.
\end{proof}

\begin{lemma}\label{alg:ds-orbit-entries}
For the four prescribed automorphism-twisted families and the heights above,
\begin{equation}\label{alg:inverse-twisted-kernel}
 K_\sigma(S^2)=Q(S)C^+(S)
       \operatorname{diag}\bigl((S^{o_i}-S^{-o_i})^{-1}\bigr)Q(S)^{-1}.
\end{equation}
\end{lemma}

\begin{proof}
On the orbit of $j$,
\[
 \sigma(T-\sigma)^{-1}e_j
  =\frac{\sum_{a=1}^{o_j}T^{o_j-a}e_{\sigma^a(j)}}{T^{o_j}-1}.
\]
There are no edges within an orbit, so only the term $a=o_i$
contributes to the diagonal of the resolvent term. Adding the
diagonal of $E$ gives $(T^{o_i}+1)/(T^{o_i}-1)$ in $K_\sigma$.
Entries between nonadjacent orbits vanish.

If adjacent orbits have equal size $o$, the edges match their
vertices and only the term $a=o$ contributes for the representatives.
The upper and lower entries are $-T^o/(T^o-1)$ and $-1/(T^o-1)$,
respectively. Their height difference is $o$ and both Cartan
entries are $-1$, as in \eqref{alg:inverse-twisted-kernel}.

If the sizes differ, they are $d,1$ with $d=2$ or $3$.
The fixed vertex is adjacent to every vertex in the other
orbit.  Summing the geometric progression gives $1/(T-1)$
in a column of size $d$, and the same expression is immediate
in the singleton column.  The upper and lower entries are
$-T/(T-1)$ and $-1/(T-1)$.  The corresponding quantum Cartan
entries are $-1$ and $-[d]_S$, and the height difference is
one.  The identity
$[d]_S/(S^d-S^{-d})=1/(S-S^{-1})$ proves
\eqref{alg:inverse-twisted-kernel} on these entries as well.
These cases exhaust the four diagrams and prove the identity.
\end{proof}

\begin{theorem}\label{alg:ds-twisted}
For each of the four families with the ordered representatives
of Table~\ref{tab:root-data}, take the formal loops of
Section~\ref{subsec:ds-formal-loops} and \(T=S^2\). In the
logarithmic \(a_i\)-coordinates of the lower Miura chart the
reduced tensor acting on the second gradient before sign reversal is
\begin{equation}\label{alg:twisted-kernel}
                   J_\sigma(S^2)=Q(S)H^+(S)Q(S)^*.
\end{equation}
This tensor is regular at the constant mode and vanishes there.
Set \(a_i(u)=Y_i(v^{\xi_i}u)\) and \(y_i[n]=[u^{-n}]\log Y_i(u)\).
After sign reversal the logarithmic Miura modes satisfy
\[
 \{y_i[n],y_j[m]\}=H^+_{ij}(v^n)\delta_{n,-m}
 \qquad (m,n\in\Z).
\]
The Miura pullbacks of the Steinberg currents then have the
fundamental-current bracket \eqref{alg:current-exchange}.
For the identity automorphism in simply laced type the same mode
and current formulas hold.
\end{theorem}

\begin{proof}
Lemma~\ref{alg:ds-cartan-elimination} gives the reduced tensor.
Inverting the formula of Lemma~\ref{alg:ds-orbit-entries} yields
\eqref{alg:twisted-kernel}. The inverse tensor is skew-adjoint
because $(\sigma(T-\sigma)^{-1})^*=-I-\sigma(T-\sigma)^{-1}$
in the Cartan form and $E+E^T=B^TAB$.

At $S=1$ the inverse tensor $K_\sigma$ generally has a pole. We
therefore invert the rational matrix in
\eqref{alg:inverse-twisted-kernel} before evaluating it. The
resulting tensor $J_\sigma(S^2)=Q(S)L^+(S)C^+(S)^{-1}Q(S)^{-1}$ is regular there and
vanishes because $C^+(1)=C$ is invertible and $L^+(1)=0$.
This avoids inverting $1-\sigma$ on the invariant Cartan.
The tensor $J_{\rm full}(T)$ of \eqref{alg:ds-full} is likewise
regular at $T=1$ since $1-c\sigma$ is
invertible on the finite Cartan.

Lemmas~\ref{alg:ds-jacobi} and~\ref{alg:ds-cell} justify the
Poisson reduction. Rephasing cancels \(Q(S)\) and \(Q(S)^*\).
By \eqref{alg:operator-mode-sign} the remaining operator gives
\(-H^+(v^n)\) on the paired modes. Reversing the sign yields
the logarithmic mode bracket assumed in
Proposition~\ref{alg:finite-contacts}(ii).
Theorem~\ref{alg:character-input} identifies the Steinberg pullbacks
with the fundamental characters. Applying
Proposition~\ref{alg:finite-contacts}(ii) to these currents gives
\eqref{alg:current-exchange}. For \(\sigma=1\) in simply laced type
the conclusion follows from Proposition~\ref{alg:ds-ordinary},
since \(H^+=H^-\).
\end{proof}

When there are two root lengths, can a change of Miura variables
identify the two brackets? We first consider changes involving
finitely many spectral shifts. We then return to the completion
needed for products of currents.

\section{An obstruction to finite-difference maps between the~two~Miura~brackets}
\label{alg:branch-section}

In this section we compare the matrices \(H^+(z)\) and \(H^-(z)\)
in the Poisson brackets of the logarithmic Miura modes. We fix
the same nonsimply laced finite simple Cartan matrix \(C\) of rank
\(r\), relatively prime symmetrizers \(d_i\), and shift \(Sf(u)=f(vu)\)
in both constructions. We then use the two determinants to rule out a
local transformation of one bracket into the other.

An autonomous finite-difference map expresses the new fields in terms
of finitely many shifts of the old ones, with no explicit dependence
on \(u\). At a constant field its derivative, when it exists, has
the form \(M(S)=\sum_{a=-N}^N M_a S^a\) with constant matrices \(M_a\).
Its adjoint for the constant-term pairing is \(M(S^{-1})^T\).

\begin{proposition}\label{alg:branch-obstruction}
Let \(C\) be a nonsimply laced finite simple Cartan matrix of
rank \(r\). For any nonzero scalar \(c\), there is no \(r\times r\)
Laurent polynomial matrix \(M(z)\) satisfying
\begin{equation}\label{alg:laurent-congruence}
 H^-(z)=cM(z)H^+(z)M(z^{-1})^T.
\end{equation}
The same holds with the signs interchanged. Consequently, an
autonomous finite-difference map differentiable at a constant field
with constant image cannot transform either Poisson bracket into
a nonzero scalar multiple of the other. This conclusion requires
no assumption on the existence of an inverse map.
\end{proposition}

\begin{proof}
Taking determinants in \eqref{alg:laurent-congruence} gives
\[
 R(z):=\frac{\det H^-(z)}{\det H^+(z)}
      =c^r\det M(z)\det M(z^{-1}).
\]
The right-hand side is a Laurent polynomial invariant under
\(z\mapsto z^{-1}\). By \eqref{alg:kernel-definitions}, both
kernels have leading term \(2(z-1)DC^{-1}\) at \(z=1\), so
\(R(1)=1\) after cancellation.
At infinity, $H^-(z)\longrightarrow D$ and
$H^+(z)\longrightarrow I$.  The latter limit follows by the
column normalization
$C^+(z)\operatorname{diag}(z^{-d_i})\longrightarrow I$.
Every off-diagonal exponent is strictly smaller than its
column symmetrizer in the finite Cartan list, including the
triple edge. Thus \(R(\infty)=\prod_i d_i>1\).

A Laurent polynomial with a finite limit at infinity has no positive
powers. Invariance under inversion excludes negative powers as well.
The distinct limits of \(R\) rule out a constant, and the same argument
applies to \(1/R\).

Finally, the Poisson chain rule at a constant field gives
\eqref{alg:laurent-congruence} or its reverse on each regular Fourier
mode, with \(M\) the matrix of the derivative. Since \(v\) has
infinite multiplicative order, equality at all regular \(z=v^n\)
implies the rational identity.
\end{proof}

In rank two, with
$C=\left(\begin{smallmatrix}2&-2\\-1&2\end{smallmatrix}\right)$,
$D=\operatorname{diag}(1,2)$, and $x=z+z^{-1}$, the ratio is
$2(x^2-3)/(x^2-2)$. Its limits as $z\to1$ and $z\to\infty$
are one and two, respectively. The obstruction concerns local
finite-difference equivalence in these logarithmic Miura coordinates.
It leaves open nonlocal correspondences, maps mixing Fourier
modes, and abstract isomorphisms between other realizations.

\section{Completed current algebras}
\label{cur:completion}

In this section we complete the algebra of Fourier coefficients
using the positive modes and prove continuity of the Poisson
bracket. We then prove algebraic independence of the fundamental
modes, invert the Miura map at a prescribed twist and relate the
completed algebra to the common kernel of the screenings.

In Section~\ref{alg:ds-section} the auxiliary parameter
\(\varepsilon\) made each coefficient a finite Fourier sum. We
now allow infinitely many modes. For example, writing
\(T_i(u)=\sum_n T_i[n]u^{-n}\), the coefficient of \(u^{-a}w^{-b}\)
in the kernel term of \eqref{alg:current-exchange} is
\[
 \sum_{l\in\Z}H_{ij}(v^l)T_i[a-l]T_j[b+l].
\]
Even at fixed \(a,b\) this sum can be infinite. As \(l\) tends to
either end of \(\Z\), one of the two indices tends to \(+\infty\).
This suggests measuring the size of the terms by their positive
Fourier indices. The resulting completion serves a different
purpose from the expansion of characters in decreasing representation
weight in Section~\ref{sec:characters}.

\subsection{The topology defined by positive Fourier weight}\label{subsec:positive-fourier}

Here we define the completion by positive Fourier weight. We then
prove continuity of the bracket using the polynomial dependence
of each homogeneous component on the negative modes.

Fix one of the two constructions. We use the coefficient field
\(\Bbbk=\C(v)\) and the index set \(I=J\) of
Section~\ref{alg:setup}. Write \(C(z)=C^\pm(z)\),
\(H(z)=H^\pm(z)\) with the chosen sign in
\eqref{alg:cartans}--\eqref{alg:kernel-definitions}, and
\(C=C(1)\) for the finite Cartan matrix. The formulas also apply
over a field of characteristic zero when \(v\) has infinite
multiplicative order and all denominators being evaluated are
invertible. In particular we require \(C(v^n)\) to be invertible
for every \(n\ne0\).

The Miura currents and the \emph{Heisenberg bracket} of their
nonzero logarithmic modes are
\[
 Y_i(u)=\kappa_i\exp\left(\sum_{n\ne0}y_i[n]u^{-n}\right),
 \qquad
 \{y_i[n],y_j[m]\}=H_{ij}(v^n)\delta_{n,-m}.
\]
The independent invertible $\kappa_i$ are central in the $Y$-algebra.
The nonzero logarithmic modes $y_i[n]$ are called the Miura oscillators.
For $m>0$, the negative and positive coordinates are
$x_{i,m}=y_i[-m]$ and $z_{i,m}=y_i[m]$.
For a monomial \(\prod_{i,m}z_{i,m}^{b_{i,m}}x_{i,m}^{a_{i,m}}\)
its positive and negative oscillator weights are, respectively,
\[
 d=\sum_{i,m}m b_{i,m},\qquad e=\sum_{i,m}m a_{i,m}.
\]
Its Fourier index is \(d-e\). For example, \(z_{i,3}x_{j,2}\)
has weights \((3,2)\) and Fourier index \(1\). We use only \(d\)
to define the filtration.

For a localization \(R\) of
$R_0=\Bbbk[\kappa_i^{\pm1}:i\in I]$, the
\textbf{completion in positive Fourier weight} is
\begin{equation}\label{cur:H}
 \widehat{\mathcal H}_R
 =\prod_{d\ge0}\left(R[x_{i,m}:m>0]
             \otimes_\Bbbk\Bbbk[z_{i,m}:m>0]_d\right),
 \qquad \deg_+z_{i,m}=m.
\end{equation}
Thus $F^D$ consists of the series whose components of degree $d<D$
vanish. All the $x_{i,m}$ have degree zero, but only finitely many
of them occur in any one homogeneous component. Their indices need
not be bounded uniformly in $d$. Likewise, since localization
precedes the product over degrees, the denominators may vary with $d$.

\begin{lemma}\label{cur:continuity}
The polynomial Heisenberg bracket extends uniquely to a jointly
continuous Poisson bracket on \eqref{cur:H}.

The conclusion still holds if we enlarge the coefficient ring
by finitely many invertible variables of weight zero. We require
the enlarged ring to be Poisson, its elements to commute with all
oscillators and the coefficients \(H_{ij}(v^n)\) to remain central.
\end{lemma}

\begin{proof}
For homogeneous components $f_d,g_e$, a term
$(\partial_{z_{i,n}}f_d)(\partial_{x_{j,n}}g_e)$ of output weight
$D$ satisfies $d-n+e=D$, $d\ge n$, and $e\le D$.
Thus only $g_0,\ldots,g_D$ can contribute. The finitely many
variables $x_{j,n}$ in these polynomials bound $n$, and the equality
$d=D+n-e$ then bounds $d$. Interchanging the factors gives the
same conclusion for the other contraction. Zero-mode differentiation
preserves weight, so every output coefficient is a finite sum.

We write $b_g(D)$ for the largest $n$ for which some $x_{j,n}$ occurs in
$g_0,\ldots,g_D$, or zero if none occurs. The same bounds give
\[
 \{F^M,g\}\subset F^{D+1}\quad(M>D+b_g(D)),
 \qquad \{F^M,F^N\}\subset F^{\min(M,N)}.
\]
The first estimate controls the bracket of an increment with a fixed
element, and the second controls the bracket of two increments.
Together they give joint continuity. Antisymmetry and the Leibniz
and Jacobi identities now follow by density of the polynomials.
The filtration ideals need not be Poisson ideals. For example,
$z_{i,D}\in F^D$ for $D>0$, whereas $\{z_{i,D},x_{j,D}\}$ can be a
nonzero scalar.
\end{proof}

For the chosen construction, let $\chi_i=\chi^\pm_{i,0}$ be the
fundamental character of Theorem~\ref{alg:character-input} with
highest monomial \(Y_{i,0}\). Substituting \(Y_{j,a}\mapsto Y_j(v^a u)\)
gives the fundamental current \(T_i(u)=\chi_i(Y)\).

Every monomial of
positive oscillator weight $d$ and Fourier index $n$ has negative
oscillator weight $d-n$.  Writing $\operatorname{val}_+$ for the least weight of a nonzero
component in the grading by positive Fourier weight, with $\operatorname{val}_+(0)=\infty$,
we obtain
\begin{equation}\label{cur:valuation}
 \operatorname{val}_+T_i[n]\ge\max(n,0).
\end{equation}
The same estimate makes the Fourier coefficients of finite products
of shifted currents well defined. In the sum at the beginning of
this section a term can contribute modulo \(F^{D+1}\) only if
\(a-l\) and \(b+l\) are both at most \(D\). Thus
\(a-D\le l\le D-b\), leaving finitely many terms.

In type $A$, the brackets of the deformed $W$-algebra also
admit a description by multiplicative Poisson vertex algebras
\cite[(9.13)--(9.14)]{DSKVW}. Here the estimate
\eqref{cur:valuation} allows us to work directly with the Fourier
coefficients in every finite simple type.

\subsection{Independence of fundamental modes and inversion of the Miura map}

In this subsection we use the highest monomial of each fundamental
field to determine the initial forms of its modes. We then prove
freeness and construct a filtered inverse at twists where the
linearized Miura map is invertible mode by mode.

Write \(\chi_i=\sum_M c_M M\). For
\(M=\prod_{j,a}Y_j(v^a u)^{m_{j,a}}\) put
\(\operatorname{wt}(M)=\sum_{j,a}m_{j,a}\varpi_j\), and for
\(\lambda=\sum_j\lambda_j\varpi_j\) set
\(\kappa^\lambda=\prod_j\kappa_j^{\lambda_j}\).
Setting all nonzero \(y\)-modes to zero gives the value
\(F_i(\kappa)\) of \(T_i(u)\) at the constant Miura current.
The linearization there maps \(\delta y[n]\) to
\(M_n(\kappa)\delta y[n]\), with \(\delta y[0]=\delta\log\kappa\).
Explicitly,
\begin{align}
 F_i(\kappa)&=\sum_{M\in\chi_i}c_M\kappa^{\operatorname{wt}(M)},
                                                        \label{cur:F}\\
 M_n(\kappa)_{ij}
 &=\sum_{M\in\chi_i}c_M\kappa^{\operatorname{wt}(M)}
                \sum_a m_{j,a}v^{-an},
 \qquad D_n=\det M_n.                                  \label{cur:M}
\end{align}

In general \(T_i[0]\) also contains products of oscillators of
opposite indices. For example, the zero coefficient of
\(\kappa\exp(xu+zu^{-1})\) begins with \(\kappa(1+xz+\cdots)\).

A twist is \textbf{nonresonant for the Miura map in the nonzero modes}
when $D_n(\kappa)\ne0$ for every $n\ne0$. Zero-mode inversion additionally
requires $D_0(\kappa)\ne0$. References to a nonresonant twist in this
section mean this invertibility condition for the Miura Jacobian.

Here \(M_0\) is the logarithmic Jacobian of \(F\).
In row \(i\) of every \(M_n\), the highest monomial contributes
\(\kappa_i\delta_{ij}\) in column \(j\). Thus the unique
highest-weight term of \(D_n\) has weight \(\sum_i\varpi_i\)
and coefficient one. All other weights are lower by a nonzero sum
of positive roots. Thus no $D_n$ vanishes identically as a Laurent
polynomial in $\kappa$. For $n=0$ this also proves algebraic
independence of the $F_i$ over $\Bbbk$.

For $f\ne0$, its \emph{initial form} $\operatorname{in}_+ f$ is the
component of degree $\operatorname{val}_+ f$ in the grading of
Subsection~\ref{subsec:positive-fourier}. An injection is
\textbf{strict} if it preserves this valuation. Its image then carries
the filtration induced from the target.

\begin{lemma}\label{cur:initial-miura}
The initial forms of all fundamental modes are algebraically
independent over $\Bbbk$.  After every $D_n$, $n\ne0$, is inverted,
the nonzero-mode initial forms give a graded polynomial coordinate
system over the localized twist ring.
\end{lemma}

\begin{proof}
For \(m>0\) the initial forms are
\begin{align*}
 \operatorname{in}_+T_i[0]&=F_i(\kappa),\\
 \operatorname{in}_+T_i[-m]
   &=\sum_jM_{-m}(\kappa)_{ij}x_{j,m}
       +P^-_{i,m}(\kappa;x_{j,a},a<m),\\
 \operatorname{in}_+T_i[m]
   &=\sum_jM_m(\kappa)_{ij}z_{j,m}
       +P^+_{i,m}(\kappa;z_{j,a},a<m).
\end{align*}
In the initial form of $T_i[-m]$ the positive oscillator weight
is zero, and in that of $T_i[m]$ the negative oscillator weight
is zero. In either case the remaining indices form a partition of
$m$. The only partition containing $m$ is $(m)$ itself, which
accounts for the linear term. All other terms involve smaller indices.

For \(m=1\) the two columns of initial forms are just
\(M_{-1}x_{\bullet,1}\) and \(M_1 z_{\bullet,1}\). At \(m=2\)
the only additional partition is \(1+1\), so the nonlinear terms
involve only the variables of index \(1\).

Over $\Bbbk(\kappa)$ the two triangular systems can therefore be
inverted separately. At step $m$, subtracting the polynomial in the
previously recovered variables and applying $M_{\pm m}^{-1}$ recovers
the variables of index $m$. Any polynomial relation among the
initial forms involves a largest absolute index, so finitely many
steps suffice. Viewing the relation as a polynomial in the nonzero
modes, we find that each coefficient vanishes at $(F_i(\kappa))_i$.
Since $D_0\ne0$ in characteristic zero, the $F_i$ are algebraically
independent and all these coefficients vanish identically.
The argument tests independence over the fraction field, but the
triangular inverse itself requires only the denominators $D_{\pm m}$.
\end{proof}

\begin{theorem}[Independence of the modes when the twist varies]
\label{cur:free}
Let the \(\kappa_i\) be independent invertible variables.
All fundamental modes \(T_i[n]\), including \(T_i[0]\), are
algebraically independent over \(\Bbbk\). The assignment
\(t_i[n]\mapsto T_i[n]\) extends to a strict continuous injection
\begin{equation}\label{cur:Wpresentation}
 \widehat{\mathcal P}
 =\prod_{d\ge0}\left(\Bbbk[t_i[n]:n\le0]
                   \otimes_\Bbbk\Bbbk[t_i[n]:n>0]_d\right)
 \longrightarrow\widehat{\mathcal H}_{R_0},
 \qquad \deg_+t_i[n]=\max(n,0).
\end{equation}
Its image \(\widehat{\mathcal W}\) is the closure of the polynomial
algebra generated by these modes and is a complete Poisson
subalgebra of \(\widehat{\mathcal H}_{R_0}\).
\end{theorem}

\begin{proof}
Estimate \eqref{cur:valuation} defines the continuous map.
By Lemma~\ref{cur:initial-miura}, the first nonzero homogeneous
component of any series has nonzero image in the associated graded
algebra. This proves injectivity and strictness, including in degree
zero. If a sequence in the image converges, its preimages are
therefore Cauchy. Completeness gives a preimage of the limit, so the
image is closed.

In \(\{T_i[a],T_j[b]\}\) the contact term at shift \(s\) contributes
\(v^{-sb}[u^{-a-b}]R_{ij,s}(u)\) by \eqref{alg:current-exchange}.
Proposition~\ref{alg:finite-contacts} gives finitely many such
shifts and polynomial coefficients in shifted fundamental currents.
In every product of modes, including those in the kernel sum,
the indices add to \(a+b\). By \eqref{cur:valuation}, a product
can contribute modulo \(F^{D+1}\) only if the positive indices
sum to at most \(D\). Hence each index lies between \(a+b-D\)
and \(D\). The bracket is therefore a convergent sum of products
of modes and belongs to the closed image. The Leibniz rule and
joint continuity (Lemma~\ref{cur:continuity}) extend this conclusion
to polynomials and then to the completion.
\end{proof}

Brackets of polynomial mode expressions can produce infinite
convergent quadratic sums, so closure uses the completed algebra.
The independence of the zero modes in Theorem~\ref{cur:free}
relies on allowing the twist to vary. If the twist is known,
can we recover every nonzero Miura mode from the nonzero fundamental
modes alone? The answer depends on the matrices \(M_n\) for \(n\ne0\).

For \(m>0\) give \(s_i[m]\) weight \(m\) and \(s_i[-m]\) weight
zero. Write
\[
 \widehat{\mathcal P}_{\ne0,R}
 =\prod_{d\ge0}\left(R[s_i[-m]:m>0]
                 \otimes_\Bbbk\Bbbk[s_i[m]:m>0]_d\right).
\]

\begin{theorem}[Recovery of the nonzero Miura modes]
\label{cur:inverse}
Let \(R\) be a localization of \(R_0\) in which every \(D_n\)
with \(n\ne0\) is invertible. Substitution defines a strict
continuous isomorphism of filtered commutative algebras
\[
 \Psi_R:\widehat{\mathcal P}_{\ne0,R}\longrightarrow
          \widehat{\mathcal H}_R,\qquad
 s_i[n]\longmapsto T_i[n]\quad(n\ne0).
\]
At any scalar twist \(\kappa^0\) satisfying
\(D_n(\kappa^0)\ne0\) for all \(n\ne0\), the same substitution
gives a strict continuous isomorphism, denoted by \(\Psi_{\kappa^0}\),
over the scalar field.
\end{theorem}

\begin{proof}
The triangular calculation of Lemma~\ref{cur:initial-miura} gives
an isomorphism on associated graded algebras over $R$. We construct a
preimage modulo $F^d$ by induction, starting with zero for $d=0$.
Applying the graded inverse to the degree-$d$ part of the error
gives a polynomial correction and hence a preimage modulo $F^{d+1}$.
The sum of these corrections converges to a preimage in the
displayed completion. Preservation of the valuation gives uniqueness
and continuity of the inverse. The same induction on Fourier weight applies
after the stated scalar specialization.
\end{proof}

We can now pass from the comparison of rational kernels in
Section~\ref{alg:ds-section} to the completed Poisson algebras.

\begin{corollary}
\label{cur:completedDS}
Let the twist vary in either construction. Choose the spectral
origins of the Steinberg currents from difference Drinfeld--Sokolov
reduction so that their Miura pullbacks are \(T_i(u)\).
After reversing the reduced bracket, Miura pullback identifies
the algebra generated by their Fourier coefficients, completed
as in \eqref{cur:Wpresentation}, with the Poisson algebra
\(\widehat{\mathcal W}\).
\end{corollary}

\begin{proof}
By Proposition~\ref{alg:ds-ordinary} and Theorem~\ref{alg:ds-twisted},
the operator acting on the second gradient before sign reversal is
\(H(S)\) in the logarithmic Miura variables. Since \(S(u^{-n})=
v^{-n}u^{-n}\) and \(H(z^{-1})=-H(z)\), \eqref{alg:operator-mode-sign}
gives the required mode kernel \(H(v^n)\) after sign reversal.
The Miura formulas of Theorem~\ref{alg:character-input} give the
same fundamental currents. Theorem~\ref{cur:free} makes their
coefficient homomorphism strict and injective, and density gives
uniqueness of its continuous Poisson extension. The identification
of the Miura image with the common kernel of the screenings takes
place in the Laurent polynomial ring in the spectral variables.
The Poisson comparison takes place in the Fourier completion.
\end{proof}

This comparison of the classical Poisson algebras leaves open the
separate question of flat specialization of the full two-parameter
quantum algebra.

\subsection{Screening before completion}

In this subsection we recover the completed algebra of fundamental-current
coefficients from the common kernel of the screenings before
completion. We then show that, at a generic fixed twist, a continuous
$\Bbbk$-linear derivation of the oscillator completion vanishes if
it annihilates the nonzero fundamental modes.

Write \(\mathcal Y=\mathcal Y_0\otimes_\C\mathcal Y_1\) as in
Subsection~\ref{subsec:miura-labels}, and denote the chosen
screenings by \(S_i\). The relations \eqref{alg:screening-target}
preserve the two parities of the generators \(s_{i,r}\).
Consequently the contributions to \(S_i\) from the two spectral
components take values in distinct direct summands. Each must
vanish separately. Put
\(K_\varepsilon=\bigcap_i\ker(S_i|_{\mathcal Y_\varepsilon})\).
Since tensoring over \(\C\) preserves kernels, we obtain
\[
 \bigcap_i\ker S_i
  =(K_0\otimes_\C\mathcal Y_1)\cap(\mathcal Y_0\otimes_\C K_1)
  =K_0\otimes_\C K_1.
\]
Proposition~\ref{alg:finite-character-kernel} therefore identifies
the shifted fundamental characters as generators of the common
kernel in the full ring. We now substitute the shifted Miura
currents and take the closure in \(\widehat{\mathcal H}_{R_0}\).

\begin{proposition}\label{cur:screening}
Let \(\operatorname{ev}_u\) denote the substitution
\(Y_{i,r}\mapsto Y_i(v^r u)\). In either construction,
\[
 \widehat{\mathcal W}
 =\overline{\operatorname{Alg}_{\Bbbk}
    \bigl\{[u^{-n}]\operatorname{ev}_u(f):
       n\in\Z,\ f\in\bigcap_i\ker S_i\bigr\}}.
\]
At a scalar twist \(\kappa^0\) with \(D_n(\kappa^0)\ne0\)
for every \(n\ne0\), any continuous \(\Bbbk\)-linear derivation
from the oscillator completion to a Hausdorff topological module
that annihilates all nonzero fundamental modes vanishes identically.
\end{proposition}

\begin{proof}
Each fundamental character lies in the common kernel, which gives
one inclusion after substitution and passage to Fourier coefficients.
Conversely, every element of the common kernel is a polynomial in the
shifted fundamental characters. After substitution, a tuple
$(n_1,\ldots,n_m)$ of modes in a product of $m$ shifted fundamental
currents can contribute to the coefficient of $u^{-n}$ modulo
$F^{D+1}$ only if $\sum n_a=n$ and
$\sum\max(n_a,0)\le D$. Each $n_a$ is at most $D$, as is the sum
of the other indices. Hence $n-D\le n_a\le D$. The coefficient is
therefore a limit of polynomials in the fundamental modes and
belongs to the closed image.

At such a fixed twist, Theorem~\ref{cur:inverse} makes the
polynomial algebra in the nonzero fundamental modes dense in the
oscillator completion.  A derivation annihilating its generators
vanishes there by Leibniz, and vanishes on the closure by continuity
and the Hausdorff property of its target.
\end{proof}

This explains the order of the two operations. At a generic fixed
twist, a continuous derivation of the kind just considered would
have the entire oscillator completion as its kernel. The screenings
\eqref{alg:finite-screening} act before completion, on the Laurent
polynomial ring, and take values in the quotient modules
\eqref{alg:screening-target}.

\section{Zero modes and fixed-twist Hamiltonian actions}
\label{cur:fixedtwist}

In this section we adjoin the normalization factors of the principal
currents as variables conjugate to the twists. We then prove that
the Hamiltonian action is faithful modulo constants and determine
how the first normal derivatives of a Hamiltonian govern the action
at a fixed twist. Finally, we show that at a nonresonant twist
every continuous tangent vector to the fiber is the value of a
Hamiltonian field.

\subsection{Principal currents and the zero-mode extension}

In this subsection we recover the nonzero modes of the principal
currents from the Miura ratios. We then include the normalization
factors in the Poisson algebra and determine the kernel of the
Hamiltonian action.

Write \(e_i=\ell_i^\pm\) for the Miura shift length in
\eqref{alg:miura-ratios}. Thus \(e_i=d_i\) in the automorphism-twisted
construction and \(e_i=1\) in the untwisted construction.
The \textbf{principal currents} and their Miura ratios are
\[
 \mathsf Q_i(u)=\rho_i\exp\left(\sum_{n\ne0}p_i[n]u^{-n}\right),
 \qquad
 Y_i(u)=\kappa_i
     \frac{\mathsf Q_i(v^{-e_i}u)}{\mathsf Q_i(v^{e_i}u)}.
\]
For \(n\ne0\) the ratio gives
\(y_i[n]=(v^{ne_i}-v^{-ne_i})p_i[n]\). It determines the
\emph{principal oscillators} \(p_i[n]\), but the normalization
factor \(\rho_i\) cancels. To describe how Hamiltonians act on
the current itself we retain \(\rho_i\) as a variable. Pairing
these variables with the twists will give one formula for the
mixed bracket in all modes, including zero.

Set
\[
 E(z)=\operatorname{diag}(z^{e_i}-z^{-e_i}),\qquad
 \mathsf D=\operatorname{diag}(s_i),\qquad
 s_i=\begin{cases}
  1 &\text{in the \(+\) construction},\\
  d_i &\text{in the \(-\) construction}.
 \end{cases}
\]
Then \(y[n]=E(v^n)p[n]\). By \eqref{alg:kernel-definitions}
we have \(H(z)=E(z)\mathsf D C(z)^{-1}\) and
\(C(z)^TE(z)\mathsf D=E(z)\mathsf D C(z)\). The matrices for the
nonzero modes and the zero modes, respectively, are
\begin{equation}\label{cur:J}
 J(z)=-E(z)^{-1}H(z)E(z)^{-1}
     =-\mathsf D C(z)^{-1}E(z)^{-1},\qquad
 G_0=C(1)^{-T}\mathsf D.
\end{equation}
We require \(C(v^n)\) and \(E(v^n)\) to be invertible for
every \(n\ne0\), so \(J(v^n)\) is invertible in those modes.
The constant matrix \(G_0\) is invertible since \(C(1)^TG_0=\mathsf D\).

We form the completed Poisson algebra $\widehat{\mathcal Q}_R$
as in \eqref{cur:H}, using the modes $p_i[n]$ and the coefficient
ring $R[\rho_i^{\pm1}]$. Its brackets are
\begin{equation}\label{cur:principalbracket}
 \{p_i[n],p_j[m]\}=J_{ij}(v^n)\delta_{n,-m},\qquad
 \{\kappa_i,\rho_j\}=-(G_0)_{ij}\kappa_i\rho_j.
\end{equation}
All \(\kappa_i,\rho_i\) Poisson commute with the oscillators, and
\(\{\kappa_i,\kappa_j\}=\{\rho_i,\rho_j\}=0\). The bracket on the
\(y\)-modes has kernel \(H(v^n)\) since \(E(v^{-n})=-E(v^n)\).
Lemma~\ref{cur:continuity} proves continuity of this extension.

\begin{proposition}\label{cur:faithful}
The Poisson center of \(\widehat{\mathcal Q}_{R_0}\) is \(\Bbbk\).
The inclusion of \(\widehat{\mathcal W}\) via the Miura ratios
induces a faithful Lie action of \(\widehat{\mathcal W}/\Bbbk\)
on \(\widehat{\mathcal Q}_{R_0}\) by continuous Hamiltonian
derivations \(D_f=\{f,-\}\). Each \(D_f\) fixes all \(\kappa_i\).
\end{proposition}

\begin{proof}
For each $n\ne0$, bracketing with the oscillators of index $n$
tests the partial derivatives in the oscillators of index $-n$
through the invertible matrix $J(v^n)$. All these derivatives of
a central element vanish, coefficient by coefficient. The element
is therefore a Laurent polynomial in $\kappa$ and $\rho$. The
brackets with the $\kappa_i$ and the $\rho_i$ test the two exponent
vectors of each Laurent monomial through $G_0$ and its transpose.
Since $G_0$ is invertible and the characteristic is zero, only the
constant term survives. This proves faithfulness modulo constants.
The fundamental fields commute with $\kappa$ because they are
independent of $\rho$. Continuity and the Jacobi identity give the
Hamiltonian Lie action.
\end{proof}

\subsection{The bracket of fundamental and principal currents}

Here we compute the mixed bracket of a fundamental current and a
principal current. We then show that the coefficients of its contact
terms extend regularly across the cluster charts.

As in Subsection~\ref{subsec:finite-contact}, the Fourier formula
separates a kernel contribution from finitely many delta functions.
In the mixed bracket this decomposition describes the motion of a
principal minor under a fundamental Hamiltonian.

For \(n\ne0\), pairing \(y[n]=E(v^n)p[n]\) with \(p[-n]\)
gives \(\Gamma(v^n)\), where
\[
 \Gamma(z)=E(z)J(z)=-H(z)E(z)^{-1},\qquad
 C(z)^T\Gamma(z)=-\mathsf D.
\]
Thus \(\Gamma\) is even under \(z\mapsto z^{-1}\) and has
regular value \(\Gamma(1)=-C(1)^{-T}\mathsf D=-G_0\). This is
exactly the logarithmic pairing of \(\kappa_i\) with \(\rho_j\)
in \eqref{cur:principalbracket}. The series
\(\mathcal G_{ij}(x)=\sum_{n\in\Z}\Gamma_{ij}(v^n)x^n\)
therefore includes the zero mode without requiring a value of
\(J\) at \(1\).

Let \(M\) be a monomial of \(\chi_i\) with coefficient \(c_M\).
Write \(A_j(v^r u)\) for the evaluation of the root monomial
\(A^\pm_{j,r}\) in \eqref{alg:root-monomials}. We have
\[
 M(u)=Y_i(u)\prod_{j,r}A_j(v^ru)^{-a_{M;j,r}},\qquad
 a_{M;j}(z)=\sum_r a_{M;j,r}z^r ,
\]
where the \(a_{M;j,r}\) are nonnegative integers of finite support.
For the column \(\boldsymbol a_M(z)=(a_{M;j}(z))_j\), the
exponent vector of \(M\) is
\(\boldsymbol m_M(z)=\mathbf e_i-C(z)\boldsymbol a_M(z)\),
where \(\mathbf e_i\) is the \(i\)th standard basis vector.
Define the contact functions by
\[
 D_{ij;r}(u)=\sum_{M\in\chi_i}c_Ma_{M;j,r}M(u),\qquad
 \mathcal B_{ij;r}(u)=\mathsf Q_j(v^ru)D_{ij;r}(u).
\]
For each of these currents, square brackets $[n]$ denote the
coefficient of \(u^{-n}\).

We also use the lattice versions \(D_{ij;r}\) and
\(\mathcal B_{ij;r}=\mathsf Q_{j,r}D_{ij;r}\) before substituting
currents. In absolute spectral labels the principal minor is
\(\mathsf Q_{j,-2k+\xi_j+e_j}=Q_{j,k}\). For a given character
we translate all labels together so that its highest monomial
has label zero. Thus \(D_{ij;r}=\sum_M c_M a_{M;j,r} M\) uses
labels relative to \(Y_{i,0}\).

\begin{theorem}
\label{cur:TQ}
For either construction the bracket of a fundamental current
with a principal current is the sum of a kernel term and finitely
many delta-function terms. In currents and in modes, respectively,
\begin{align}
 \{T_i(u),\mathsf Q_j(w)\}
 &=\mathcal G_{ij}(w/u)T_i(u)\mathsf Q_j(w)
       +s_j\sum_r\delta(v^{-r}w/u)\mathcal B_{ij;r}(u),
                                                        \label{cur:TQfield}\\
 \{T_i[a],\mathsf Q_j[b]\}
 &=\sum_{n\in\mathbb Z}\Gamma_{ij}(v^n)
                  T_i[a-n]\mathsf Q_j[b+n]
       +s_j\sum_rv^{rb}\mathcal B_{ij;r}[a+b].       \label{cur:TQmode}
\end{align}
The kernel sum in \eqref{cur:TQmode} converges in the topology
defined by positive Fourier weight.

For each term in the contact sum, the lattice function
\(\mathcal B_{ij;r}=\mathsf Q_{j,r}D_{ij;r}\) belongs to the
principal upper cluster algebra. The factor \(D_{ij;r}\) alone
need not be regular.
\end{theorem}

\begin{proof}
\emph{The current bracket.}
Using \eqref{cur:principalbracket} and
\(C(z)^T\Gamma(z)=-\mathsf D\), we obtain
\[
\begin{aligned}
 \{Y_i(u),\mathsf Q_j(w)\}&=\mathcal G_{ij}(w/u)Y_i(u)\mathsf Q_j(w),\\
 \{A_i(u),\mathsf Q_j(w)\}&=-s_i\delta_{ij}\delta(w/u)A_i(u)\mathsf Q_j(w).
\end{aligned}
\]
Both identities include the zero mode. Thus the pairing of a
monomial with a principal current is
\[
 \boldsymbol m_M(z^{-1})^T\Gamma(z)\mathbf e_j
   =\Gamma_{ij}(z)+s_j a_{M;j}(z^{-1}).
\]
Each term $v^{-rn}$ of the Laurent correction at $z=v^n$
contributes $\delta(v^{-r}w/u)$ on Fourier summation. On its
support we can replace $\mathsf Q_j(w)$ by $\mathsf Q_j(v^ru)$,
which gives precisely $\mathcal B_{ij;r}(u)$ after summing over
monomials. Coefficient extraction gives \eqref{cur:TQmode}. Estimate
\eqref{cur:valuation}, also valid for $\mathsf Q_j$, bounds a
contributing index in the kernel sum modulo \(F^{d+1}\) by
\(a-d\le n\le d-b\).

\emph{Logarithmic derivatives.}
First work with the finitely many independent spectral variables
\(Y_{a,t}\) occurring in \(Y_{i,0}\) and in the relevant root
monomials. Set \(x_{j,r}=A_{j,r}^{-1}\) and write
\(T_{i,0}=Y_{i,0}\mathcal P_i(x)\). Differentiating the polynomial
with \(Y_{i,0}\) fixed gives
\(D_{ij;r}=Y_{i,0}x_{j,r}\partial_{x_{j,r}}\mathcal P_i\).
After \(Y_{a,t}\mapsto Y_a(v^t u)\) this reads
\begin{equation}\label{cur:contactderivative}
 dT_i(u)-T_i(u)\,d\log Y_i(u)
      =\sum_{j,r}D_{ij;r}(u)\,d\log A_j(v^ru)^{-1}.
\end{equation}
The highest monomial \(Y_{i,0}\) and the finitely many root monomials
are multiplicatively independent. Indeed, a relation would give
$\lambda\mathbf e_i+C(z)a(z)=0$ for a Laurent polynomial vector
$a(z)$. Multiplying $C(z)$ on the right by
$\operatorname{diag}(z^{e_i})$ gives a matrix tending to $I$ at
zero. Hence $C(z)^{-1}$ tends to zero there and, by inversion
symmetry, at infinity. The Laurent polynomial
$a(z)=-\lambda C(z)^{-1}\mathbf e_i$ vanishes at both ends, so
$a=0$ and $\lambda=0$.

The monomial map from the torus of the \(Y_{a,t}\) to the torus
with coordinates \((Y_{i,0},(x_{j,r}))\) is therefore smooth and
surjective in characteristic zero. Each logarithmic derivative
\(x_{j,r}\partial_{x_{j,r}}\) lifts to a first-order deformation
over \(\Bbbk[\varepsilon]/(\varepsilon^2)\) fixing the highest
monomial. All such lifts give the same variation of \(T_{i,0}\),
which factors through this map.

\emph{Regularity on the lattice.}
The sign of the root pairing changes when we pass from Fourier
modes to lattice labels. Indeed,
\(Y_{i,t}=\mathsf Q_{i,t-e_i}/\mathsf Q_{i,t+e_i}\).
For a principal minor with label \(r\), the two differences of
labels are \(r-t+e_i\) and \(r-t-e_i\). With the coefficient
convention of \eqref{alg:lattice-green}, taking the ratio in
the first argument therefore gives the mixed lattice kernel
\[
 -E(z)J(z)=-\Gamma(z)=C(z)^{-T}\mathsf D.
\]
A root monomial in the first argument multiplies this kernel
on the left by \(C(z^{-1})^T=C(z)^T\), giving \(+\mathsf D\).
Only separation zero contributes. Thus, writing
\(\beta_{ij}(r)=[z^r](\iota_0+\iota_\infty)(-\Gamma_{ij}(z))/2\),
we have
\[
 \{A_{k,s},\mathsf Q_{j,r}\}_{\mathrm{lattice}}
   =s_j\delta_{kj}\delta_{sr}A_{k,s}\mathsf Q_{j,r},\qquad
 \{Y_{i,0},\mathsf Q_{j,r}\}_{\mathrm{lattice}}
   =\beta_{ij}(r)Y_{i,0}\mathsf Q_{j,r}.
\]
The Leibniz rule gives the intrinsic formula
\begin{equation}\label{cur:contactregular}
 \mathsf Q_{j,r}D_{ij;r}
 =\frac{\beta_{ij}(r)\mathsf Q_{j,r}T_{i,0}
                   -\{T_{i,0},\mathsf Q_{j,r}\}_{\mathrm{lattice}}}{s_j}.
\end{equation}
By Theorem~\ref{alg:canonical-lattice}, \(T_{i,0}\), \(\mathsf Q_{j,r}\)
and their lattice bracket belong to the principal upper cluster
algebra. Equation~\eqref{cur:contactregular} proves regularity
of the product \(\mathcal B_{ij;r}\) across all cluster charts.

For example, in rank one with \(\xi_1=0\), writing \(Q_k=Q_{1,k}\)
and $Y_r=Y_{1,r}$, we have $D_{11;1}=Y_2^{-1}=Q_{-1}/Q_0$.
Since $\mathsf Q_{1,1}=Q_0$, the contact coefficient is
\(\mathcal B_{11;1}=Q_{-1}\), even where \(D_{11;1}\) has a pole.
\end{proof}

Each lattice calculation uses only finitely many sites. In the
untwisted construction obtained by restriction to a fixed group,
the chain rule sums the logarithmic root derivatives over an orbit.
The factor \(s_j\) enters separately through the Poisson bracket.

\subsection{Relations among the modes after reduction at a fixed twist}

In this subsection we compare two ways of fixing the twist. We
first keep the normalization factors and then consider the Poisson
algebra obtained by taking invariants before specialization.
We use the filtered Miura inverse to describe the relations among
the fundamental modes in this reduced algebra.

Fix \(\kappa^0\in(\Bbbk^\times)^I\). Direct substitution
\(\kappa=\kappa^0\) in \(\widehat{\mathcal Q}_{R_0}\) gives a
commutative algebra \(\widehat{\mathcal F}_{\kappa^0}\) in which
the factors \(\rho_i\) remain independent. Every \(D_f\) for
\(f\in\widehat{\mathcal W}\) preserves the twist and therefore acts
on this algebra. The full Poisson bracket, however, does not
descend, since
\[
 \left.\{\kappa_i-\kappa_i^0,\rho_j\}\right|_{\kappa=\kappa^0}
     =-(G_0)_{ij}\kappa_i^0\rho_j .
\]
By invertibility of \(G_0\), the Hamiltonian fields of the level
equations span precisely the independent rescalings of the \(\rho_j\).

The \textbf{normalization torus} acts on $\widehat{\mathcal Q}_{R_0}$
by $\rho_i\mapsto\lambda_i\rho_i$ for independent
$\lambda_i\in\mathbb C^\times$, fixing the $\kappa_i$ and the $p_i[n]$.
Taking invariants under these rescalings removes the \(\rho_i\).
The invariant algebra is \(\widehat{\mathcal H}_{R_0}\), written
equivalently in the \(p\) or \(y\) coordinates. The \(\kappa_i\)
are central in this algebra, so specialization now gives the
\emph{reduced oscillator algebra}, a Poisson quotient
\begin{equation}\label{cur:reduction}
 \widehat{\mathcal H}_{\kappa^0}
 =\prod_{d\ge0}\left(\Bbbk[p_i[-m]:m>0]
              \otimes_\Bbbk\Bbbk[p_i[m]:m>0]_d\right).
\end{equation}
Coefficientwise specialization is surjective. Its kernel is the
level ideal generated by the central elements $\kappa_i-\kappa_i^0$.
By the oscillator argument in Proposition~\ref{cur:faithful}, the
center of the quotient is $\Bbbk$.

\begin{theorem}\label{cur:fiberideal}
Assume \(D_n(\kappa^0)\ne0\) for all \(n\ne0\).
Specialization at \(\kappa=\kappa^0\) induces a Poisson isomorphism
\[
 \widehat{\mathcal W}/I_{\kappa^0}
       \ \xrightarrow{\ \sim\ }\ \widehat{\mathcal H}_{\kappa^0},
\]
where \(I_{\kappa^0}\) is the kernel of specialization on
\(\widehat{\mathcal W}\). In this quotient every zero mode is
determined by the nonzero fundamental modes. In the formal
coordinates \(s=(s_j[n])_{j\in I,\,n\ne0}\) of
Theorem~\ref{cur:inverse}, where \(\Psi_{\kappa^0}(s_j[n])=T_j[n]\),
the zero modes are given by
\[
 \Phi_i(s;\kappa^0)
   =\Psi_{\kappa^0}^{-1}(T_i[0]|_{\kappa=\kappa^0})
   \equiv F_i(\kappa^0)\pmod{F^1}.
\]
Write \(t[n\ne0]\) for the family of generators \(t_j[n]\)
with \(n\ne0\) before specialization. In the presentation
\eqref{cur:Wpresentation} the kernel is the closed Poisson ideal
\begin{equation}\label{cur:I}
 I_{\kappa^0}
 =\bigl(t_i[0]-\Phi_i(t[n\ne0];\kappa^0):i\in I\bigr).
\end{equation}
\end{theorem}

\begin{proof}
For $h$ in \eqref{cur:reduction}, Theorem~\ref{cur:inverse}
expresses $\Psi_{\kappa^0}^{-1}(h)$ as a series in the nonzero
modes $s_i[n]$. Replacing each $s_i[n]$ by $t_i[n]$ preserves
the filtration and gives an element of $\widehat{\mathcal P}$
in \eqref{cur:Wpresentation} involving no zero modes. Its image
in $\widehat{\mathcal W}$ specializes to $h$, proving surjectivity.

By Lemma~\ref{cur:initial-miura} and strictness of
\(\Psi_{\kappa^0}\), the degree-zero part of \(\Phi_i\) is
\(F_i(\kappa^0)\). This uses no inverse of \(M_0\).
In \eqref{cur:Wpresentation} we now use the zero-mode coordinates
$c_i=t_i[0]-\Phi_i(t[n\ne0];\kappa^0)$.
The inverse substitution adds $\Phi_i$. Since $\Phi_i$ differs
from a scalar by an element of $F^1$, either substitution at
positive Fourier weight $d$ involves only input components of weights at most
$d$. Each coefficient being substituted is polynomial in the zero modes,
so both substitutions are finite at each weight and continuous.

Identifying the target by the nonzero modes, specialization now
amounts to setting every \(c_i=0\). Each weight component of an element in
the kernel is a polynomial in the $c_i$ with zero constant term.
For a fixed ordering of $I$, each monomial is divisible by the
first $c_i$ that occurs in it. Collecting the quotients for each
$i$ across all weights gives an expression $\sum_i c_i g_i$ in
the same completion. The ideal is closed because specialization is
continuous. It is Poisson because specialization on the invariant
algebra $\widehat{\mathcal H}_{R_0}$ is a Poisson map.
\end{proof}

\subsection{Invariant functions and first normal derivatives}

In this subsection we first find the functions annihilated by all
fundamental Hamiltonians while the twist varies. We then fix the
twist and determine which Hamiltonians act trivially on the reduced
oscillator algebra and which act trivially when we retain the
normalization factors. Finally, we determine the tangent vectors
that these fields realize at a point of the fiber.

The Poisson center in Proposition~\ref{cur:faithful} consists of
the elements commuting with the entire algebra. An invariant of the
Hamiltonian action need only commute with \(\widehat{\mathcal W}\).
To find these invariants we use the localization
\[
 R_{\mathrm{nr}}=R_0[D_n^{-1}:n\in\Z].
\]
We localize each homogeneous component before taking the product
in \eqref{cur:H}. Recall from \eqref{cur:M} that \(D_n=\det M_n\)
is the determinant of the linearized Miura map in mode \(n\).
A twist is \emph{nonresonant in all modes} when all these
determinants, including \(D_0\), are nonzero. We do not
assume that this infinite family of conditions defines a single
Zariski-open set.

\begin{theorem}\label{cur:invariants}
The functions in \(\widehat{\mathcal Q}_{R_0}\) annihilated by every
\(D_f\), \(f\in\widehat{\mathcal W}\), are exactly \(R_0\).
In \(\widehat{\mathcal Q}_{R_{\mathrm{nr}}}\) they are exactly
\(R_{\mathrm{nr}}\).
\end{theorem}

\begin{proof}
Over \(R_{\mathrm{nr}}\), Theorem~\ref{cur:inverse} gives coordinates
\((\kappa,\rho,s[n\ne0])\). In these coordinates the zero modes are
the series
\[
 \Phi_i(s;\kappa)=\Psi_{R_{\mathrm{nr}}}^{-1}(T_i[0])
     \equiv F_i(\kappa)\pmod{F^1}.
\]
Their logarithmic Jacobian at fixed \(s\) satisfies
\[
 N_{ij}(\kappa,s)=\kappa_j\left.\frac{\partial\Phi_i}{\partial\kappa_j}
                  \right|_s\equiv M_0(\kappa)_{ij}\pmod{F^1}.
\]
Since $D_0$ is invertible, $M_0^{-1}N$ differs from the identity
by a matrix with entries in $F^1$. Its inverse is given by a
convergent geometric series. If $a$ commutes with all fundamental
modes, the continuous derivation $\delta=\{a,-\}$ kills every
$s_i[n]$ and satisfies
$0=\delta\Phi_i=\sum_jN_{ij}\kappa_j^{-1}\delta\kappa_j$.
Invertibility of $N$ forces $\delta\kappa=0$, so the zero-mode
bracket makes $a$ independent of $\rho$. As every oscillator is
a convergent expression in $\kappa$ and $s$, the derivation kills
the oscillators as well. Thus $a$ belongs to the localized twist
ring. Conversely, since the fundamental currents are independent
of the $\rho_i$, their Poisson brackets with functions of the twists
vanish. Intersecting the localized invariants with
$\widehat{\mathcal Q}_{R_0}$ gives $R_0$.
\end{proof}

We now fix a twist \(\kappa^0\) nonresonant in all modes.
In the coordinates of the preceding proof, the generators of
\eqref{cur:I} are
\[
 c_i=\Phi_i(s;\kappa)-\Phi_i(s;\kappa^0).
\]
Each of these generators vanishes identically in \(s\) on
the level \(\kappa=\kappa^0\). Its derivatives in the oscillator directions
therefore vanish there. Its derivatives in the directions normal to
the level, obtained by varying the twist, can still be nonzero.

\begin{lemma}\label{cur:normal-directions}
On \(\widehat{\mathcal F}_{\kappa^0}\) the Hamiltonian fields of
the generators \(c_i\) of \(I_{\kappa^0}\) satisfy
\[
 D_{c_i}p_j[n]=0,\qquad
 D_{c_i}\rho_j=-\rho_j\bigl(N(\kappa^0,s)G_0\bigr)_{ij}.
\]
The coefficient matrix \(N(\kappa^0,s)G_0\) is invertible. Hence,
over the fiber algebra, these fields span precisely the tangent
directions to the orbits of the normalization torus.
\end{lemma}

\begin{proof}
The vanishing of the oscillator derivatives proves the first
formula. To compute \(\{c_i,\rho_j\}\) we need the logarithmic
$\kappa$-derivatives of $c_i$ at fixed oscillators. Changing from fixed
oscillators to fixed $s$ introduces only terms containing
$s$-derivatives of $c_i$, which vanish on the level. The remaining
normal derivative is therefore $N(\kappa^0,s)$ from the proof of
Theorem~\ref{cur:invariants}. The formulas follow from
\eqref{cur:principalbracket}. Both $N(\kappa^0,s)$ and $G_0$ are
invertible.
\end{proof}

The reduced algebra records only the restriction of a Hamiltonian
to the level. On the full fiber, the motion of the \(\rho_j\)
also records its first normal derivatives. By the product rule,
a product of two functions vanishing on the level has zero first
normal derivative there. This explains the square of the ideal in
the second statement below.

\begin{theorem}[Hamiltonian actions at a fixed twist]
\label{cur:normaljet}
Assume \(D_n(\kappa^0)\ne0\) for every \(n\in\Z\), including zero.
Let \(I_{\kappa^0}\) be the ideal \eqref{cur:I}. For each
\(f\in\widehat{\mathcal W}\) we have
\[
\begin{aligned}
 D_f=0\ \text{on }\widehat{\mathcal H}_{\kappa^0}
    &\quad\Longleftrightarrow\quad f\in\Bbbk+I_{\kappa^0},\\
 D_f=0\ \text{on }\widehat{\mathcal F}_{\kappa^0}
    &\quad\Longleftrightarrow\quad f\in\Bbbk+I_{\kappa^0}^2.
\end{aligned}
\]
The first equivalence requires only \(D_n(\kappa^0)\ne0\) for
\(n\ne0\). Under the full hypothesis, the only functions in
\(\widehat{\mathcal F}_{\kappa^0}\) annihilated by every \(D_f\)
are scalars.
\end{theorem}

\begin{proof}
By Theorem~\ref{cur:fiberideal} the reduced action vanishes
precisely when the specialization of \(f\) is central in
\(\widehat{\mathcal H}_{\kappa^0}\). This center is \(\Bbbk\),
which proves the first equivalence without a condition on \(D_0\).

If \(D_f\) vanishes on the full fiber, it vanishes in particular on
the reduced algebra. For some scalar \(c\) we can therefore write
\(f-c=\sum_i c_i g_i\). On restriction to the level, every term
$c_iD_{g_i}$ vanishes. By Lemma~\ref{cur:normal-directions},
the logarithmic derivatives of the $\rho_j$ on the fiber satisfy
\[
 \left.\left(\frac{D_f\rho_j}{\rho_j}\right)_j\right|_{\kappa=\kappa^0}
 =-\bigl(g_i|_{\kappa=\kappa^0}\bigr)_i\,N(\kappa^0,s)G_0.
\]
The left side vanishes, and $N(\kappa^0,s)G_0$ is invertible. Hence
each $g_i$ vanishes on the level and $f-c\in I_{\kappa^0}^2$.
Conversely, both terms in the Leibniz rule for a product of two
elements of $I_{\kappa^0}$ vanish on the level. The square is
closed because in the coordinates $(c,s)$ it consists exactly of
series whose monomials all have total $c$-degree at least two.

The fields $D_{c_i}$ force an invariant function on the level to
be independent of all $\rho_j$. By Theorem~\ref{cur:fiberideal}
it is then central in the entire specialized oscillator algebra,
hence scalar.
\end{proof}

\medskip
\noindent\emph{Lifts fixing the normalization factors.}
Under the full hypotheses of Theorem~\ref{cur:normaljet}, each
\(h\in\widehat{\mathcal H}_{\kappa^0}\) has a lift
\(f\in\widehat{\mathcal W}\) such that \(D_f\rho_j=0\) for
every \(j\) on the level \(\kappa=\kappa^0\). Among lifts of this
same \(h\), the class of \(f\) modulo \(I_{\kappa^0}^2\) is unique.

Indeed, Theorem~\ref{cur:fiberideal} gives a lift
\(\widetilde h\in\widehat{\mathcal W}\). On the fiber the logarithmic
derivatives
\[
 b_j(s)=\frac{D_{\widetilde h}\rho_j}{\rho_j}
\]
are independent of $\rho$, as is $\widetilde h$ itself. Adding
$\sum_i c_i g_i$ preserves the restriction $h$ and changes the
row $b=(b_j)_j$ by $-(g_i|_{\kappa=\kappa^0})_i NG_0$. Thus the
unique row of restricted coefficients cancelling $b$ is $b(NG_0)^{-1}$.
Theorem~\ref{cur:fiberideal} lifts each entry of this row. The
corrected Hamiltonian fixes every $\rho_j$ along the entire fiber.
Two such lifts of the same $h$ differ by an element of
$I_{\kappa^0}^2$ by Theorem~\ref{cur:normaljet}, since their
difference has zero restriction. This determines the first normal
derivative of the lift.

We now use these lifts to prescribe the value of a Hamiltonian
field at one point. We do not assume that the Hamiltonian
fields are complete or integrate to a global group action.
A continuous scalar point of an algebra \(A\) is a continuous
\(\Bbbk\)-algebra homomorphism \(x:A\to\Bbbk\), with \(\Bbbk\)
discrete. Let \(\Bbbk_x\) denote the \(A\)-module on which \(a\)
acts by \(x(a)\). The continuous tangent space at \(x\) is
\[
 T_x^{\mathrm{cont}}(A)=
 \operatorname{Der}^{\mathrm{cont}}_{\Bbbk}(A,\Bbbk_x).
\]

\Needspace{11\baselineskip}
\begin{proposition}[Hamiltonian fields and continuous tangent vectors]
\label{cur:tangent-vectors}
Assume that \(J(v^n)\) in \eqref{cur:J} is defined and invertible
for \(n\ne0\) and that \(D_n(\kappa^0)\ne0\) for every
\(n\in\Z\), including zero. At each continuous scalar point \(x\)
of the full fiber the map
\[
 \widehat{\mathcal W}\longrightarrow
 T_x^{\mathrm{cont}}(\widehat{\mathcal F}_{\kappa^0}),
 \qquad f\longmapsto x\circ D_f
\]
is surjective. For the reduced oscillator algebra
\(\widehat{\mathcal H}_{\kappa^0}\) the same conclusion holds
under the conditions on the nonzero modes alone.
\end{proposition}

\begin{proof}
For \(m>0\) the powers of \(p_i[m]\) tend to zero, so
\(x(p_i[m])=0\). Let \(\delta\) be a continuous tangent vector
and write \(p[m]=(p_i[m])_i\) and \(w_m=(\delta p_i[m])_i\)
as columns. Since \(\delta\) kills \(F^M\) for some \(M>0\),
we have \(w_m=0\) for \(m\ge M\).
The velocities of the negative modes are unrestricted, since
each homogeneous component is polynomial in finitely many of them.
The values on the modes and, for the full fiber, on the \(\rho_j\)
determine \(\delta\) by continuity.

To realize the prescribed oscillator velocities, take
\[
 h=\sum_{n\ne0}w_{-n}^{\mathsf T}J(v^n)^{-1}p[n]
         \in\widehat{\mathcal H}_{\kappa^0}.
\]
There are only finitely many terms with \(n<0\), and the terms
with \(n>0\) have positive Fourier weight tending to infinity.
By \eqref{cur:principalbracket}, \(\{h,p_j[m]\}=(w_m)_j\).
Theorem~\ref{cur:fiberideal} lifts \(h\) to
\(\widehat{\mathcal W}\). This proves the assertion for the
reduced algebra without using \(D_0(\kappa^0)\).

For the full fiber choose the lift \(\widetilde h\) fixing all
\(\rho_j\) as above. We can now prescribe their velocities
without changing the oscillator velocities. Indeed, put
\[
 a=\left(\frac{\delta\rho_j}{x(\rho_j)}\right)_j,\qquad
 P=x\bigl(N(\kappa^0,s)G_0\bigr),\qquad
 \lambda=-aP^{-1},
\]
where \(a\) and \(\lambda\) are rows. By
Lemma~\ref{cur:normal-directions}, \(P\) is invertible and the
Hamiltonian \(f=\widetilde h+\sum_i\lambda_i c_i\) has logarithmic
velocities \(-\lambda P=a\) on the normalization factors at \(x\).
Thus \(x\circ D_f=\delta\).
\end{proof}

\section{Reconstructing formal universal \texorpdfstring{$q$}{q}-Wronskians from principal currents}
\label{cur:frames}

In this section we reconstruct a formal universal \(q\)-Wronskian
from its principal currents and a Cartan twist. We then lift
Hamiltonian variations to its matrix entries and construct commuting
flows. We also describe a separate lift on the lattice obtained by
fixing a flag. Finally we return to currents and construct a
rank-one action preserving polynomiality.

We have determined how the principal currents move, including
their normalizations. To recover the remaining matrix entries of
a universal \(q\)-Wronskian we must also solve for a lower
unipotent factor.

\subsection{Formal spectral series and their Hamiltonian derivatives}

Here we define the algebra of series used in reconstruction. We then
introduce a larger convolution algebra in which we can differentiate
the reconstructed series along Hamiltonian fields.

First we specify the Cartan twist \(Z\in H\). Write
\(z_b=\omega_b(Z)\) for each simple root \(b\) of \(G\).
In the untwisted case \(z_i=\kappa_i\). In the twisted case
\(\kappa_i\) fixes only the product of the \(z_b\) in the orbit
\(O_i\). For the universal construction we adjoin independent
Poisson-central units \(z_b\) for \(b\notin J\) and put
\[
 z_i=\kappa_i\left(\prod_{b\in O_i\setminus\{i\}}z_b\right)^{-1}
 \qquad (i\in J).
\]
Thus every \(z_b\) is fixed by the Hamiltonians in
\(\widehat{\mathcal W}\), although \(z_i\) for \(i\in J\) can
have a nonzero bracket with a normalization factor.

Start with the Laurent polynomial ring over \(\Bbbk\) in the
\(\kappa_i,\rho_i\) and the additional \(z_b\), with brackets
\eqref{cur:principalbracket}. Before completing, invert the
determinants needed to solve the equations in the negative root
spaces, specified in \eqref{cur:rootnonres} below. Denote the
resulting ring by \(R_{\mathrm{rec}}\). For reconstruction with
a prescribed scalar twist we may instead specialize the Cartan
coordinates, provided these determinants remain invertible.
As in Section~\ref{cur:fixedtwist}, the Hamiltonian derivations
preserving the twist descend to this specialization.

Write \(R=R_{\mathrm{rec}}\) in the series formulas below and
\(\widehat{\mathcal Q}_{\mathrm{rec}}\) for the completion in
positive Fourier weight of the oscillator algebra over \(R\).
The ring \(R\) already contains \(\rho_i^{\pm1}\). Let \(P_{\pm,d}\)
be the weight-\(d\) part of \(R[p_i[\pm m]:i\in J,\,m>0]\),
giving \(p_i[\pm m]\) weight \(m\) in the respective polynomial
rings. The algebra of \textbf{formal spectral series} is
\begin{equation}\label{cur:balanced}
 \mathscr S_R=
 \prod_{d,e\ge0}(P_{+,d}\otimes_R P_{-,e})u^{e-d}.
\end{equation}
There are only finitely many decompositions of any bidegree $(d,e)$,
so multiplication is well defined. In the coefficient of $u^{-n}$,
fixing $d$ fixes $e=d-n$. Hence this coefficient belongs to
$\widehat{\mathcal Q}_{\mathrm{rec}}$ and has valuation at least $\max(n,0)$.
In particular we can extract the modes of the exponential principal
currents and their inverses, all of which lie in $\mathscr S_R$.
The spectral shift \(\tau f(u)=f(\eta u)\) preserves this ring
for an invertible Poisson-central scalar \(\eta\). We use
\(\eta=v^2\), so \(q=\eta^{\operatorname{ord}\sigma}\).

Differentiation can destroy the relation between bidegree and
spectral exponent in \eqref{cur:balanced}. For \(m>0\), bracketing
\(p_i[m]u^{-m}\) with a suitable \(p_j[-m]\) gives a nonzero
multiple of \(u^{-m}\) by \eqref{cur:principalbracket}.
Its coefficient has bidegree \((0,0)\), so the result is outside
\(\mathscr S_R\). We therefore allow the following larger class
of series when differentiating.

\begin{lemma}\label{cur:differentiateddomain}
The space
\[
 \mathscr L(\widehat{\mathcal Q}_{\mathrm{rec}})
 =\left\{\sum_na_nu^{-n}:a_n\in\widehat{\mathcal Q}_{\mathrm{rec}},
          \ \operatorname{val}_+a_n\longrightarrow\infty
                       \text{ as }n\longrightarrow\infty\right\}
\]
is an algebra under convergent coefficient convolution and contains
$\mathscr S_R$. Every continuous derivation $D$ of
$\widehat{\mathcal Q}_{\mathrm{rec}}$ preserves this algebra when it acts
coefficientwise by
$D(\sum_na_nu^{-n})=\sum_nD(a_n)u^{-n}$.
\end{lemma}

\begin{proof}
Modulo \(F^N\), the decay condition gives a lower bound on the
powers of \(u\). We can therefore multiply in the ordinary
Laurent-series ring \((\widehat{\mathcal Q}_{\mathrm{rec}}/F^N)((u))\). Passing
to the inverse limit gives an associative product. Explicitly,
in $\sum_k a_k b_{n-k}$, the first factor tends to zero as
$k\to+\infty$ and the second as $k\to-\infty$. As $n\to+\infty$,
at least one of $k,n-k$ is at least $n/2$, which gives the required
decay of the product. A continuous coefficient derivation carries
null sequences to null sequences. Its Leibniz rule passes to the
convergent convolution by continuity.
\end{proof}

\subsection{The torus factor and reconstruction by root height}

In this subsection we solve the torus equation for the spectral shifts of the chosen
construction. A finite induction on root height then reconstructs the
negative unipotent factor and specifies the resolvent denominators.

We use the simply connected group $G$ with its chosen pinning,
opposite Borel subgroups $B_\pm$ and pinning-preserving automorphism
$\sigma$. In the untwisted construction $\sigma=1$.

Each Miura ratio $Y_i(u)$ is a unit in $\mathscr S_R$, since both
shifted principal currents in its definition are units.
Using the factors of \eqref{eq:elementary} in the order prescribed
by $J$, we obtain the lower triangular representative
\[
 M(u)=\prod_{i\in J}^{\longrightarrow}P_i\bigl(Y_i(v^{\xi_i}u)\bigr)
 \in L_c(\mathscr S_R).
\]
By Corollary~\ref{cor:normalization-difference} there is a unique
$U\in N_+(\mathscr S_R)$ such that
$A=\tau(U)M\sigma(U)^{-1}\in\Sigma_c(\mathscr S_R)$.
Only finitely many shifts of $M$ enter $U$ and $A$.
By \eqref{alg:miura-ratios} and Theorem~\ref{alg:character-input},
the $i$th Steinberg parameter of $A$ is $T_i(v^{\xi_i}u)$.

It remains to find \(h\in H(\mathscr S_R)\) taking the torus
projection \(\pi_H(M)\) to the constant Cartan twist \(Z\).
The two changes of trivialization satisfy
\begin{equation}\label{cur:Miuranormalizer}
 M=(\tau U)^{-1}A\sigma(U)\in B_-(\mathscr S_R),\qquad
 \pi_H(M)=(\tau h)^{-1}Z\sigma(h).
\end{equation}
Here \(\pi_H:B_-\to H\) is the torus projection. Write
\(h_b(u)=\omega_b(h(u))\), so the \(b\)th coordinate on the right
of the torus identity is \(z_b h_{\sigma^{-1}b}(u)/h_b(\eta u)\).
For an orbit \(O_i\) of size \(o_i\), including \(o_i=1\),
we use the following twist and torus coordinates
\begin{align}
 \kappa_i&=\prod_{a=0}^{o_i-1}z_{\sigma^a i},\label{cur:twist-product}\\
 h_i(u)&=\mathsf Q_i(v^{\xi_i+o_i-2}u),\label{cur:torus-origin}\\
 h_{\sigma^a i}(u)
   &=\left(\prod_{b=1}^a z_{\sigma^b i}\right)
           h_i(\eta^{-a}u),\qquad 1\le a<o_i.       \label{cur:toruscover}
\end{align}
Indeed, \(P_i(a)\) contributes \(a\) to the \(i\)th torus coordinate
and one to every other coordinate. For \(b\notin J\) we must
therefore have \(h_b(\eta u)=z_b h_{\sigma^{-1}b}(u)\).
Iterating gives \eqref{cur:toruscover}. The remaining ratio at
\(i\in J\) becomes
\(\kappa_i h_i(\eta^{1-o_i}u)/h_i(\eta u)\) by
\eqref{cur:twist-product}. The denominator should be
\(\mathsf Q_i(v^{\xi_i+o_i}u)\). Since \(\eta=v^2\), this explains
the shift by \(\xi_i+o_i-2\) in \eqref{cur:torus-origin}. The ratio is
\[
 \kappa_i\frac{\mathsf Q_i(v^{\xi_i-o_i}u)}
                  {\mathsf Q_i(v^{\xi_i+o_i}u)}
       =Y_i(v^{\xi_i}u).
\]
For \(o_i=1\) this gives the untwisted formula
\(h_i(u)=\mathsf Q_i(v^{\xi_i-1}u)\). For the triality orbit
of size three with \(\xi_i=0\), we have \(h_i(u)=\mathsf Q_i(vu)\),
and the two arguments in the ratio are \(v^{-3}u\) and \(v^3u\).
This proves the torus identity in \eqref{cur:Miuranormalizer}.

Give the negative root space
\(\mathfrak g_{-\sum_i b_i\alpha_i}\) height \(a=\sum_i b_i\).
Write \(\mathfrak n_{-,a}\) for the sum of the spaces of height
\(a\). Then \([\mathfrak n_{-,a},\mathfrak n_{-,b}]
\subseteq\mathfrak n_{-,a+b}\). The operator
\(\Phi_a=(\operatorname{Ad}_Z\sigma)|_{\mathfrak n_{-,a}}\)
preserves this grading. The \textbf{root nonresonance condition} is
\begin{equation}\label{cur:rootnonres}
 \det(\Phi_a-\eta^{-n}I)\in R^\times
 \quad\text{for every root height }a\text{ and }n\in\mathbb Z.
\end{equation}
The condition includes $n=0$. For a $\sigma$-orbit $O$ of roots,
the corresponding \emph{root block} is the restriction of
$\operatorname{Ad}_Z\sigma$ to $\bigoplus_{\alpha\in O}\mathfrak g_\alpha$.
Each $\Phi_a$ is a direct sum of the negative-root blocks at height $a$.
If $O$ has length $r$, a full circuit multiplies a root vector by the
product of the root values on $Z$ and the scalar by which $\sigma^r$
acts on its root space. Both factors enter the nonresonance test.

The three invertibility conditions in the construction serve
different purposes. Recovering the principal oscillators from
fundamental modes uses \(D_n(\kappa^0)\ne0\) for \(n\ne0\).
Controlling the normalization factors when lifting a reduced
Hamiltonian also uses \(D_0(\kappa^0)\ne0\).
Once the principal currents are given, reconstructing the negative
unipotent factor uses \eqref{cur:rootnonres}, including \(n=0\).

\begin{theorem}[Reconstruction from principal currents]
\label{cur:reconstruction}
Fix the principal currents, \(\eta=v^2\) and a Cartan twist \(Z\)
satisfying \eqref{cur:twist-product}. Take \(U,A\) from
\eqref{cur:Miuranormalizer} and \(h\) from
\eqref{cur:torus-origin}--\eqref{cur:toruscover}.
Assume \(\Phi_a-\eta^{-n}I\) is invertible over the coefficient
ring for every root height \(a\) and every \(n\in\Z\), including
zero. There exists a unique \(n_-\in N_-(\mathscr S_R)\) such that
\begin{equation}\label{cur:frameequation}
 W=n_-hU^{-1},\qquad (\tau W)A=Z\sigma(W).
\end{equation}
In every finite-dimensional algebraic representation of \(G\),
all Fourier coefficients of the matrix entries of \(W\) belong
to \(\widehat{\mathcal Q}_{\mathrm{rec}}\).
\end{theorem}

\begin{proof}
The torus identity makes
$B=(\tau h)M\sigma(h)^{-1}Z^{-1}$ an element of
$N_-(\mathscr S_R)$.  Equation \eqref{cur:frameequation} becomes
\((\operatorname{Ad}_Z\sigma)(n_-)=(\tau n_-)B\).
Write \(n_-=\exp X\) and \(B=\exp\beta\). Exponential and logarithm are
polynomial inverse maps on the unipotent group and its nilpotent
Lie algebra.  The finite Baker--Campbell--Hausdorff formula at
height $a$ is
\[
 (\Phi_a-\tau)X_a
 =\beta_a+B_a^{\rm BCH}(\tau X_1,\ldots,\tau X_{a-1},\beta_1,\ldots,\beta_{a-1}),
\]
where \(B_a^{\rm BCH}\) is a finite Lie polynomial in the indicated
components. At height one
the equation is $(\Phi_1-\tau)X_1=\beta_1$. At height two the
additional term is $\tfrac12[\tau X_1,\beta_1]$. Since brackets
add heights, a nonlinear term containing $X_a$ has height at least
$a+1$. Thus at height $a$ the entire right-hand side is known.

At bidegree $(d,e)$ the shift acts by $\eta^{e-d}$. By
\eqref{cur:rootnonres} with $n=d-e$, applying
$(\Phi_a-\eta^{e-d}I)^{-1}$ determines $X_{a;d,e}$ without changing
either degree. In particular, the zero-mode condition handles every
diagonal bidegree $d=e$, including $(0,0)$. Each Lie monomial uses
only finitely many decompositions of $(d,e)$ among its factors.
The induction ends at the height of the highest root, yielding
$X$ in $\mathscr S_R$. The same invertible operator rules out a
first height at which two solutions differ. Group operations and
representation matrix coefficients are regular, so extracting
Fourier coefficients gives elements of $\widehat{\mathcal Q}_{\mathrm{rec}}$.
The polynomial reconstruction is performed over the coefficient ring
in which the determinants in \eqref{cur:rootnonres} are units.
\end{proof}

\subsection{The Hamiltonian action on universal \texorpdfstring{$q$}{q}-Wronskians}

In this subsection we differentiate the reconstructed universal
$q$-Wronskian to derive the Hamiltonian variation of $A$
and the Maurer--Cartan identity for the variations of $W$. We then construct commuting
Hamiltonians from pairs of opposite Fourier modes.

The variables \(z_b\) outside \(J\) were chosen Poisson-central.
Every Hamiltonian in \(\widehat{\mathcal W}\) fixes the twists
\(\kappa_i\) by Proposition~\ref{cur:faithful}. Thus
\eqref{cur:twist-product} shows that it fixes the remaining \(z_i\)
as well, and hence the full Cartan twist \(Z\).

\begin{theorem}\label{cur:frameaction}
Let \(W\) be the universal \(q\)-Wronskian reconstructed in
Theorem~\ref{cur:reconstruction}. Each \(H\in\widehat{\mathcal W}\)
acts on the Fourier coefficients of its matrix entries by a
continuous derivation \(D_H=\{H,-\}\). The induced variation
preserves \((\tau W)A=Z\sigma(W)\) at fixed \(Z\) and the
identities between the corresponding generalized minors, including
their \(QQ\)-relations.

For \(H,L\in\widehat{\mathcal W}\) put \(K_H=W^{-1}D_HW\).
In the algebra \(\mathscr L(\widehat{\mathcal Q}_{\mathrm{rec}})\)
of Lemma~\ref{cur:differentiateddomain} the variations satisfy
\begin{align}
 D_HA&=A\sigma(K_H)-(\tau K_H)A,\\
 D_HK_L-D_LK_H+[K_H,K_L]&=K_{\{H,L\}}.             \label{cur:MC}
\end{align}
Every finite family of pairwise commuting Hamiltonians gives
commuting evolutions of \(W\) in formal time variables.
\end{theorem}

\begin{proof}
Lemma~\ref{cur:continuity} gives a continuous derivation $D_H$,
and Lemma~\ref{cur:differentiateddomain} allows us to differentiate
spectral products term by term. Since $D_H$ commutes with the shift
and fixes $Z$, substituting $D_HW=WK_H$ in the derivative of
\eqref{cur:frameequation} and cancelling $\tau W$ gives the first
identity. For the second, $D_H(W^{-1})=-K_HW^{-1}$ gives
$D_HK_L=-K_HK_L+W^{-1}D_HD_LW$. Antisymmetrizing and using
$[D_H,D_L]=D_{\{H,L\}}$ gives the required commutator term.

The identities between generalized minors hold for the same
matrix \(W\), so their derivatives vanish. This applies, for
example, to the spectral \(QQ\)-relation of
Proposition~\ref{prop:geometric-spectral-qq} in the simply laced
setting of that proposition. For finitely many commuting
Hamiltonians, $\exp(\sum t_aD_{H_a})$ is defined coefficientwise
in the time variables. Each time coefficient uses only finitely
many compositions of derivations, so no analytic bounds on the
mode inverses are needed.
\end{proof}

To construct commuting evolutions as in
Theorem~\ref{cur:frameaction}, we use the fact that the bracket
\eqref{cur:principalbracket} pairs only opposite Fourier modes.
We first find commuting Hamiltonians at each frequency and then
combine them so that their fields act by differences of spectral
shifts.

For each \(n>0\) we pair \(p_i[n]\) with a conjugate coordinate
in the reduced oscillator algebra \eqref{cur:reduction}. Write
\[
 p_i^\ast[n]=\bigl(J(v^n)^{-1}p[-n]\bigr)_i,\qquad
 I_{i,n}=p_i[n]p_i^\ast[n].
\]
Here the star labels a conjugate coordinate. The symmetric
invertible matrix \(J(v^n)\) in \eqref{cur:J} pairs \(p[n]\)
with \(p[-n]\). This change of coordinates preserves positive
Fourier weight and gives, for \(n,m>0\),
\[
 \{p_i[n],p_j^\ast[m]\}=\delta_{ij}\delta_{nm},\qquad
 \{p_i[n],p_j[m]\}=\{p_i^\ast[n],p_j^\ast[m]\}=0.
\]

\begin{proposition}\label{cur:modecentralizer}
In the reduced oscillator algebra \eqref{cur:reduction}, the
Hamiltonians \(I_{i,n}\) are algebraically independent and Poisson
commute. Their common Poisson centralizer is the completion of
\(\Bbbk[I_{i,n}:i\in J,\,n>0]\) for \(\deg I_{i,n}=n\).
This completed subalgebra is maximal Poisson commutative in
\(\widehat{\mathcal H}_{\kappa^0}\).
If $D_n(\kappa^0)\ne0$ for every $n\ne0$, it lies in the image of
$\widehat{\mathcal W}$ at the fixed twist $\kappa^0$.
\end{proposition}

\begin{proof}
The field of \(I_{i,n}\) sends \(p_i[n]\) to \(-p_i[n]\)
and \(p_i^\ast[n]\) to \(p_i^\ast[n]\), fixing all other pairs.
This proves commutativity. Distinct monomials in the \(I_{i,n}\)
give distinct monomials in these independent coordinates, proving
algebraic independence.

On a monomial with exponents \(a_{i,n}\) on \(p_i[n]\) and
\(b_{i,n}\) on \(p_i^\ast[n]\), the field of \(I_{i,n}\) has
eigenvalue \(b_{i,n}-a_{i,n}\). Each homogeneous component of the completion
is polynomial, so a common invariant contains only monomials with
$a_{i,n}=b_{i,n}$ for every pair. These are precisely the monomials
in the $I_{i,n}$. At weight $d$ only $n\le d$ occur and each
exponent is at most $d/n$. This gives the stated completion,
which is itself Poisson commutative and hence maximal. The last
assertion follows from Theorem~\ref{cur:fiberideal}.
\end{proof}

We now choose particular sums in this maximal commutative
subalgebra so that their fields act by spectral shifts. With
\(\eta=v^2\) and \(\tau f(u)=f(\eta u)\), set for \(\ell\ge1\)
\begin{equation}\label{cur:spectralH}
 \mathcal I_\ell
   =\sum_{n>0}(\eta^{\ell n}-\eta^{-\ell n})\sum_i I_{i,n}.
\end{equation}
The term of frequency $n$ has weight $n$, so the series belongs
to the centralizer in Proposition~\ref{cur:modecentralizer}. The
field of $\sum_i I_{i,n}$ acts by $-1$ on $p[n]$ and by $1$ on
$p[-n]$. Since $\tau$ multiplies $u^{-n}$ by $\eta^{-n}$, the
series $p_i(u)=\sum_{n\ne0}p_i[n]u^{-n}$ therefore satisfies
\[
 D_{\mathcal I_\ell}p_i=(\tau^\ell-\tau^{-\ell})p_i,\qquad
 p_i(t,u)=\exp\bigl(t(\tau^\ell-\tau^{-\ell})\bigr)p_i(0,u).
\]
Here $t$ is formal. The Hamiltonians are algebraically independent.
Indeed, retaining only the frequencies $1,\ldots,L$ expresses
the first $L$ Hamiltonians as linear combinations of the independent
sums $\sum_i I_{i,n}$. With $z_n=\eta^n$, the coefficient matrix is
$(z_n^\ell-z_n^{-\ell})_{\ell,n=1}^L$. Dividing column $n$ by
$z_n-z_n^{-1}$ leaves in row $\ell$ a monic polynomial of degree
$\ell-1$ in $z_n+z_n^{-1}$. Since $\eta$ has infinite order, each
$z_n-z_n^{-1}$ is nonzero and the $z_n+z_n^{-1}$ are distinct.
The resulting Vandermonde determinant is therefore nonzero.

Before reduction the same sums \eqref{cur:spectralH} in the
\(p_i[\pm n]\) define commuting Hamiltonians in
\(\widehat{\mathcal Q}_{R_0}\). They are independent of \(\kappa\)
and \(\rho\), so their fields fix both by \eqref{cur:principalbracket}.
When \(D_n(\kappa^0)\ne0\) for all \(n\ne0\), their reductions
belong to the specialized image of \(\widehat{\mathcal W}\) by
Theorem~\ref{cur:fiberideal}. The displayed quadratic Hamiltonians
preserve both oscillator weights in \eqref{cur:balanced}. Under the
hypotheses of Theorem~\ref{cur:reconstruction}, applying these
formal flows to \eqref{cur:frameequation} thus gives commuting
evolutions of $W$ with the twist and the normalization of each
principal current fixed.
The construction uses the principal currents and a choice of
positive Fourier modes. Identifying these flows with a local
difference KdV hierarchy would require a separate argument.

\subsection{Lifting the Hamiltonian action while fixing the opposite flag}
\label{subsec:constant-opposite-flag-lift}

In this subsection we return to the lattice and lift the Hamiltonian
action to the initial group matrix by fixing an opposite flag.
We then identify the group with an open set of opposite pairs and
give the rank-one formula.

In Section~\ref{alg:canonical-section} we extended the bracket by
requiring compatibility with the full seed. Here we ask a different
question. Given the motion of \(N_-g\), is there a unique motion of
\(g=W_0\) that keeps \(B_+g\) fixed? The choice of opposite flag
depends on the reference index. We make no identification of this
lift with the action of the canonical bracket on the full seed.
Our convention for the initial matrix gives \(g_0=g^{-1}\) in
the inverse coordinates of \eqref{eq:frame-dictionary}.

The basic affine space $X=N_-\backslash G$ is smooth and quasi-affine.
The flag variety is $\mathcal F=B_+\backslash G$, and the algebra of
Steinberg parameters is $S_0=\Bbbk[\theta_{i,k}:i\in J,\ k\in\Z]$,
where $\Bbbk=\C(v)$ is the coefficient field used for the Hamiltonian action.
The Poisson bracket on the invariant ring defines a Poisson
structure on $X\times\operatorname{Spec}S_0$ in which the bracket of any two regular functions depends on
only finitely many Steinberg parameters. The morphism
\[
 \iota:G\longrightarrow X\times\mathcal F,
       \qquad g\longmapsto(N_-g,B_+g)
\]
is an open immersion onto the pairs for which the flag underlying
the point of $X$ is opposite to the second flag. Indeed,
the stabilizer of $(N_-,B_+)$ under the diagonal right action is
$N_-\cap B_+=\{1\}$, and $\dim X+\dim\mathcal F=\dim G$.
On the opposite locus Gauss decomposition recovers a common
representative of the two cosets regularly. Triviality of the
stabilizer makes this representative unique.

\Needspace{10\baselineskip}
\begin{proposition}\label{lift:constant-flag}
Every Hamiltonian vector field on \(X\times\operatorname{Spec}S_0\)
has a unique lift to \(G\times\operatorname{Spec}S_0\) fixing the
opposite flag \(B_+g\). This lift is regular on the entire group.
Its group component satisfies
\[
                       \delta g\,g^{-1}\in\mathfrak b_+.
\]
The lift is Hamiltonian for the Poisson bracket obtained by
restricting the product of the bracket on
\(X\times\operatorname{Spec}S_0\) and the zero bracket on
\(\mathcal F\) along \(\iota\) on the group factor. The projection
to \(X\times\operatorname{Spec}S_0\) is Poisson. For a polynomial
\(f\) in finitely many Steinberg parameters, the lifted Hamiltonian
field vanishes if and only if \(f\in\Bbbk\).
\end{proposition}

\begin{proof}
The product bracket restricts to a regular Poisson bracket on
the open image of $G\times\operatorname{Spec}S_0$. The projection
to $X\times\operatorname{Spec}S_0$ is Poisson. Since the bracket
on $\mathcal F$ is zero, a Hamiltonian pulled back along this
projection fixes the opposite flag and induces the original
variation of the Steinberg parameters.

Uniqueness follows from the decomposition
\[
                 T_gG=\mathfrak n_-g\oplus\mathfrak b_+g.
\]
The first summand is the kernel of the differential of $G\to X$.
A variation of $g$ fixes the flag $B_+g$ precisely when it belongs
to the second summand. The differential therefore maps
$\mathfrak b_+g$ isomorphically onto $T_{N_-g}X$. Its inverse
gives the unique lift and varies regularly with $g$ because both
summands are algebraic subbundles.

The commutator of two lifted fields also fixes the flag and
projects to the commutator of the original fields. A Steinberg
Hamiltonian acting trivially on the full coordinate ring acts
trivially on its subring of \(N_-\)-invariants, in particular
on every principal minor. The argument of
Corollary~\ref{alg:regular-action} then makes it constant.
\end{proof}

In rank one the group coordinate has the form
$g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$,
$ad-bc=1$. Its image in $N_-\backslash G$ is $(a,b)\ne(0,0)$,
and the opposite flag is $[c:d]$. For a Hamiltonian $f$ in the
invariant ring with $D_fa=A$ and $D_fb=B$, the coefficients
\[
 \alpha=dA-cB,\qquad\beta=-bA+aB
\]
give the lifted field
\[
 D_fg=\begin{pmatrix}\alpha&\beta\\0&-\alpha\end{pmatrix}g,
 \qquad D_fc=-c\alpha,\quad D_fd=-d\alpha.
\]
The first row is $(A,B)$. The second row changes by a common
scalar factor, so $[c:d]$ stays fixed, and the trace-zero matrix
preserves the determinant. No division by $a$ occurs, so the lift
extends across the principal divisor $a=0$.
For example, a Poisson bracket $\{a,b\}=P(a,b)$ on the invariant ring gives
\[
 \begin{array}{lll}
 \{a,b\}=P,&\{a,c\}=Pc^2,&\{a,d\}=Pcd,\\
 \{b,c\}=Pcd,&\{b,d\}=Pd^2,&\{c,d\}=0.
 \end{array}
\]
Taking $f=\theta_{i,k}$ in the formula for the lifted field gives
the brackets of the Steinberg parameter $\theta_{i,k}$ with
$a,b,c,d$.

Every value of the universal $q$-Wronskian is a regular function
of the initial group coordinate $g$ and finitely many
Steinberg coordinates. Differentiating these expressions extends the
action to every $W_j$ and preserves both the defining matrix
equation and the \(QQ\)-relations.

\subsection{Hamiltonian motion of polynomial roots and the rank-one \texorpdfstring{$QQ$}{QQ}-relation}

Here we construct rank-one Hamiltonians that preserve polynomial
principal currents. We then describe their action on the roots
and extend it to the companion determined by the \(QQ\)-relation.

We return to the reduced oscillator algebra in rank one.
Fix \(q=v^2\) and a scalar twist with \(\kappa^2\notin q^\Z\).
Write \(P(u)=\mathsf Q(u)/\rho\). We seek Hamiltonian fields
preserving the family in which \(P(u)\) is a polynomial in
\(u^{-1}\) with constant coefficient \(1\).

The commuting fields of \eqref{cur:spectralH} act separately on
each Fourier mode. Polynomiality imposes relations among them.
For instance, \(P(u)=1-a/u\) with \(a\ne0\) gives
\(p[2]=-p[1]^2/2\). Preserving this relation under
\(D_{\mathcal I_\ell}\) would require
\(q^{-2\ell}-q^{2\ell}=2(q^{-\ell}-q^\ell)\), which is
impossible for \(q\) of infinite order.

To preserve the polynomial family we must allow the modes to
interact. We construct such an action in the oscillator coordinates
and use the fixed-twist Miura inverse to realize its Hamiltonians in
the completed algebra.

In rank one the oscillator pairing \eqref{cur:J} is
\[
 J_n=J(v^n)=-\frac{1}{(v^n-v^{-n})(v^n+v^{-n})}\qquad(n\ne0).
\]
In the $p$ coordinates the linear coefficient of $T[n]$ is
$(v^n-v^{-n})(\kappa-\kappa^{-1}v^{-2n})$. It is nonzero for
$n\ne0$, so by Theorem~\ref{cur:inverse} the nonzero $T$-modes
generate the reduced oscillator completion topologically.

For $s\ge0$, the Hamiltonians are
\begin{equation}\label{cur:WittH}
 F_s=-\sum_{n\ge1}\frac{n+s}{J_n}p[n+s]p[-n].
\end{equation}
Each summand has positive Fourier weight \(n+s\), so the series
converges in the reduced oscillator algebra. By
Theorem~\ref{cur:fiberideal} it belongs to the specialized image of
\(\widehat{\mathcal W}\). Write \(D_s=\{F_s,-\}\).

\begin{lemma}\label{cur:witt-oscillators}
The completed Hamiltonians in \eqref{cur:WittH} satisfy
$\{F_r,F_s\}=(s-r)F_{r+s}$ for $r,s\ge0$.
\end{lemma}

\begin{proof}
Oscillator contraction gives
\[
 D_sp[n]=(n+s)p[n+s],\qquad
 D_sp[-m]=
 \begin{cases}
 -m(J_m/J_{m-s})p[-(m-s)],&m>s,\\
 0,&m\le s.
 \end{cases}
\]
For positive modes these equations give
$[D_r,D_s]p[n]=(s-r)(n+r+s)p[n+r+s]$.
For $m>r+s$, composing the two negative-mode formulas cancels
the intermediate $J$-factors and gives
$[D_r,D_s]p[-m]=-(s-r)m(J_m/J_{m-r-s})p[-(m-r-s)]$.
For $m\le r+s$ each composition on $p[-m]$ vanishes.
Thus $\{F_r,F_s\}-(s-r)F_{r+s}$ commutes with every oscillator.
Nondegeneracy at the fixed twist makes the difference a scalar.
Every contraction in the bracket of the two quadratics leaves one
positive and one negative oscillator, so the constant term is zero.
\end{proof}

\begin{theorem}[Witt action on polynomial principal currents]\label{cur:Witt}
In rank one let \(\kappa^2\notin q^\Z\) and \(N\ge1\).
Write \(e_k\) for the \(k\)th elementary symmetric polynomial
in \(x_1,\ldots,x_N\), with \(e_0=1\) and \(e_{N+1}=0\).
The substitution
\[
 p[-n]\longmapsto0,\qquad
 p[n]\longmapsto-\frac1n\sum_{a=1}^N x_a^n\qquad(n>0)
\]
sends the normalized principal current to
\(P(u)=\prod_{a=1}^N(1-x_a/u)\). It maps the reduced oscillator
algebra onto the graded completion of \(\Bbbk[e_1,\ldots,e_N]\)
for \(\deg e_k=k\) and intertwines \(D_s\) with
\[
 \delta_s=\sum_{a=1}^N x_a^{s+1}\partial_{x_a},\qquad s\ge0.
\]
These derivations preserve the polynomial subring and give a
faithful action there of the Witt subalgebra spanned by
\(x^{s+1}\partial_x\) for \(s\ge0\). In particular,
\[
 [\delta_r,\delta_s]=(s-r)\delta_{r+s},\qquad
 \delta_1e_k=e_1e_k-(k+1)e_{k+1}\quad(1\le k\le N).
\]
\end{theorem}

\begin{proof}
The formula for \(P\) follows by expanding \(\log(1-x_a/u)\).
The substitution preserves the weight of each surviving monomial
and is therefore continuous into the graded completion. Newton's
identities express each \(e_k\) as the image of a homogeneous
polynomial of weight \(k\), proving surjectivity degree by degree.
The identity \(\delta_s\sum_a x_a^n=n\sum_a x_a^{n+s}\) gives
intertwining on positive modes by the calculation in
Lemma~\ref{cur:witt-oscillators}. The negative-mode formula maps
to zero on both sides. By continuity the substitution intertwines $D_s$
and $\delta_s$ on the oscillator completion, so its kernel is
stable under $D_s$.

The commutator relation follows from the same lemma and surjectivity.
The fields \(\delta_s\) commute with permutations of the roots and
preserve the symmetric polynomial ring. In $e_1e_k$, terms with
a repeated index sum to $\delta_1e_k$ and each squarefree monomial
of degree $k+1$ occurs $k+1$ times. This proves the formula for
$\delta_1e_k$. Finally, on setting $x_2=\cdots=x_N=0$, the values
$\delta_s e_1$ become the distinct monomials $x_1^{s+1}$, proving
faithfulness.
\end{proof}

Every \(F_s\) vanishes on the polynomial family since each summand
contains a negative mode. Nevertheless,
\(D_s p[1]=(1+s)p[1+s]\) can be nonzero there. The bracket
differentiates the factor \(p[-1]\) before we set it to zero.
What allows \(D_s\) to act on the quotient is the stability of
the family ideal under \(D_s\), proved above. This ideal imposes
polynomiality and is distinct from the twist ideal \(I_{\kappa^0}\)
of Section~\ref{cur:fixedtwist}.

Since \(\kappa^2\notin q^\Z\) also gives
\(M_0(\kappa)=\kappa-\kappa^{-1}\ne0\), the lifting argument
following Theorem~\ref{cur:normaljet} gives a lift of \(F_s\)
whose field fixes \(\rho\) on the chosen level. It therefore
preserves the normalization \(P(\infty)=1\). For \(N\ge2\) even
the relative positions of the roots can change, since
\(\delta_1(x_a/x_b)=(x_a/x_b)(x_a-x_b)\) for \(x_b\ne0\).
The local flows are
\[
 x_a(t)=e^t x_a(0)\ (s=0),\qquad
 x_a(t)=x_a(0)(1-stx_a(0)^s)^{-1/s}\ (s\ge1),
\]
with the branch equal to one at $t=0$.

\begin{proposition}\label{cur:WittQQ}
Fix \(P(u)=\prod_{a=1}^N(1-x_a/u)\), \(q=v^2\) and
\(\kappa\in\Bbbk^\times\) with \(\kappa^2\notin q^\Z\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item Write \((P(u)P(qu))^{-1}=h(u)=\sum_{n\ge0}h_nu^{-n}\).
Then the series
\[
 S(u)=\sum_{n\ge0}\frac{h_n}{\kappa q^{-n}-\kappa^{-1}}u^{-n},
 \qquad R(u)=P(u)S(u)
\]
give the unique \(R\in\Bbbk[e_1,\ldots,e_N][[u^{-1}]]\)
satisfying
\begin{equation}\label{cur:rankoneQQ}
 \kappa P(u)R(qu)-\kappa^{-1}P(qu)R(u)=1.
\end{equation}
Its constant coefficient is \((\kappa-\kappa^{-1})^{-1}\).
\item At fixed \(q,\kappa\), differentiating \eqref{cur:rankoneQQ}
determines \(\delta_s R\) uniquely for every \(s\ge0\).
\item After specialization to complex parameters and roots with
\(|q|>1\) and \(\kappa^2\notin q^\Z\), the germ \(R\) is
holomorphic on \(|u|>\max_a|x_a|\) and extends meromorphically to
\(\C^\times\), with possible poles only at \(q^{-j}x_a\), \(j\ge1\).
\end{enumerate}
\end{proposition}

\begin{proof}
Substituting $R=PS$ gives
$(\kappa\tau_q-\kappa^{-1})S=h$, where $\tau_qf(u)=f(qu)$.
The operator acts diagonally with the displayed nonzero denominators,
which proves existence and uniqueness. Since \(h_0=1\), the
term \(n=0\) gives the stated constant coefficient.

Differentiating at fixed \(q,\kappa\) gives
\((\kappa\tau_q-\kappa^{-1})\delta_s S=\delta_s h\).
The same multipliers determine \(\delta_s S\), and the product
rule for \(R=PS\) determines \(\delta_s R\). On the oscillator
side this variation is induced by the lift of \(F_s\) fixing
\(\rho\) on the level, as constructed after
Theorem~\ref{cur:normaljet}. A different lift can add an
infinitesimal rescaling of the principal current.

For \(|q|>1\) the reciprocals of the denominators in \(S\)
converge to \(-\kappa\) and are therefore bounded. Cauchy estimates
on each circle of radius greater than $\max_a|x_a|$ give convergence
of $S$ and hence of $R$ throughout the exterior domain. Iteration of
\[
 R(u)=\kappa^2\frac{P(u)}{P(qu)}R(qu)-\frac{\kappa}{P(qu)}
\]
continues $R$ inward. Each step can introduce poles only at zeros
of $P(qu)$ or at the previous poles divided by $q$, so the stated
set is locally finite in $\mathbb C^*$.
\end{proof}

To pass to the scalar equation in Section~\ref{sec:baxter-operators},
we use a matrix whose columns are successive translates.
Put \(Q_+=u^NP\), \(Q_-=u^{-N}R\), \(\zeta=\kappa q^N\), and
\[
 s(u)=\binom{Q_+(u)}{Q_-(u)},\qquad
 Z_c=\operatorname{diag}(\zeta^{-1},\zeta),\qquad
 W_c(u)=[s(u),Z_c s(qu)].
\]
The powers \(u^N,u^{-N}\) account for the factor \(q^N\) in
\(\zeta\). Equation~\eqref{cur:rankoneQQ} gives \(\det W_c=1\).
The first column of \(Z_cW_c(qu)\) is the second column of
\(W_c(u)\). The determinant fixes the coefficient of the first
column in the remaining relation, and the first row gives
\(\Theta(u)\). Thus
\[
 Z_c W_c(qu)=W_c(u)\begin{pmatrix}0&-1\\1&\Theta(u)\end{pmatrix},
 \qquad
 \Theta(u)=\kappa\frac{P(u)}{P(qu)}
       +\kappa^{-1}\frac{P(q^2u)}{P(qu)}=T(vu).
\]

Here the shift is on the opposite side of the equation from
\eqref{cur:frameequation}. To compare the conventions directly, set
\[
 W_f(u)=
 \begin{pmatrix}P(u)&-\kappa^{-1}P(qu)\\-R(u)&\kappa R(qu)\end{pmatrix},
 \qquad Z_f=\operatorname{diag}(\kappa,\kappa^{-1}).
\]
Then \(W_f(u)=\operatorname{diag}(u^{-N},-u^N)\,
W_c(u)\operatorname{diag}(1,-1)\), and \eqref{cur:rankoneQQ}
gives \(\det W_f=1\). Direct substitution gives
\[
 W_f(qu)\begin{pmatrix}\Theta(u)&-1\\1&0\end{pmatrix}
       = Z_f W_f(u).
\]
This is \eqref{cur:frameequation} with normalization \(\rho=1\),
so \(\mathsf Q=P\), and spectral origin \(\xi_1=1\), for which the
Steinberg parameter is \(T(vu)\).

For $|q|>1$ and small complex time the roots remain in a common
disk, so the Cauchy estimates give holomorphic companions and universal
$q$-Wronskians on a common exterior domain. The possible poles of
the meromorphic companion move with the roots. These analytic
properties leave open whether the trivialization is rational
on \(\mathbb P^1\). In the passage to the scalar equation we
write \(W=W_c\) and \(Z=Z_c\).

\section{Scalar Baxter equations, their solutions, and polynomial generation}
\label{sec:baxter-operators}

In this section we determine the least order of a scalar Baxter
equation for the principal coordinate of any dominant integral
weight. We then describe its solutions and show how to express
the rational ones as polynomials in solutions of the fundamental
equations and their translates. For each fundamental weight we also
construct the equation by finitely many cluster mutations and
linear elimination.

In the preceding rank-one example the columns of $W(u)$ are $s(u)$
and $Zs(qu)$. The matrix equation expresses $Z^2s(q^2u)$ as a linear
combination of these columns. Since $Z$ is diagonal, each component
of $s$ satisfies a second-order scalar equation. In higher rank, how
many translates of a prescribed principal coordinate do we need?

We return to the lattice and require a single equation to hold as
the initial group coordinate varies. Its coefficients may depend
rationally on the independent Steinberg parameters. We first
determine the order for every dominant integral weight.

For fundamental weights we give two ways of finding the equation.
The examples of \(A_3\) and automorphism-twisted \(B_2\) show how
additional cluster exchanges supply the auxiliary functions needed
for linear elimination. Subsection~\ref{allcl:construction} gives
the construction in all types. The second method works for any
dominant integral weight. Once the weight, the automorphism
\(\sigma\) and the ordered list \(J\) are fixed, we use the Cartan
matrix to construct the highest-weight representation and compute
the coefficients directly. Appendix~\ref{app:baxter-operators}
contains the auxiliary proofs.

\subsection{The coefficient field, the principal minor, and the lattice shift}
\label{bax:coefficient-field}

In this subsection we fix the coefficient field and specify the
initial data for which a scalar equation must hold. We then define
the step and the order of the equation for a given dominant weight.

The pinned simply connected group \(G\), the pinning-preserving
automorphism \(\sigma\), and the ordered set \(J\) of simple-root
orbit representatives are as in the universal \(q\)-Wronskian
construction. The order of \(\sigma\) is \(d\). In the
\(TQ\)-relations we denote the Steinberg parameters by
\(T_{a,t}=\theta_{a,t}\). The second index here is the lattice
site \(t\). In the character formula for \(T_{i,r}\) the second
index was the spectral label \(r=-2t+\xi_i\). We use the rings
\[
 S_T=\C[T_{a,t}\mid a\in J,\ t\in\Z],
 \qquad K_T=\Frac(S_T).
\]
The elements \(T_{a,t}\) are algebraically independent.
As in \eqref{eq:frame-recurrence}--\eqref{eq:highest-Q-dictionary},
we take the principal minors of \(g_t^{-1}=R_{-t}^{-1}W_{-t}\).
In particular, \(g_0^{-1}=W_0\). The matrices at consecutive sites
satisfy
\begin{equation}\label{bax:independent-recurrence}
 \sigma(g_{t+1}^{-1})=g_t^{-1}a_t,\qquad
 a_t=\prod_{a\in J}^{\longrightarrow}z_a(T_{a,t})=A_{-t-1}.
\end{equation}
The last equality relates the two conventions for numbering the
sites. At any fixed site \(k\), the initial matrix \(g_k^{-1}\)
ranges over \(G\) independently of the Steinberg parameters.
Our identities therefore hold in the function field of \(G\)
over \(K_T\) and specialize wherever their coefficients are defined.

For a dominant weight \(\lambda\), the irreducible representation
\(V_G(\lambda)\), with action \(\rho_\lambda:G\to GL(V_G(\lambda))\),
has highest vector \(v_\lambda\) and highest-weight
coordinate \(\phi_\lambda\), normalized by
\(\phi_\lambda(v_\lambda)=1\).  The corresponding scalar function is
\[
 Q_{\lambda,t}
   =\phi_\lambda\bigl(\rho_\lambda(g_t^{-1})v_\lambda\bigr).
\]
Which translates can occur in a scalar relation over \(K_T\)?
By \eqref{eq:horizontal-action}, \(Q_{\lambda,t}\) has horizontal
Cartan weight \(-\sigma^t\lambda\), whereas \(K_T\) has weight zero.
Terms of distinct weights must therefore cancel separately.
The translates of the same weight as \(Q_{\lambda,k}\) are precisely
those whose indices are congruent to \(k\) modulo the size of the
\(\sigma\)-orbit of \(\lambda\). We put
\[
 e_\lambda
   =\min\{s>0:\sigma^s\lambda=\lambda\},
 \qquad N_\lambda=\dim V_G(\lambda).
\]
Fix the starting site \(k\) and write \(e=e_\lambda\).
The translation \(T^*\) of \eqref{eq:tr-generators} moves each
index forward by one. We use the shift \(D=(T^*)^e\), so that
\(DQ_{\lambda,t}=Q_{\lambda,t+e}\). Its restriction to \(K_T\)
is the automorphism \(\tau_e\) sending \(T_{a,t}\) to \(T_{a,t+e}\).
The ring of scalar difference operators is \(K_T[D;\tau_e]\),
with multiplication determined by \(Df=\tau_e(f)D\) for \(f\in K_T\).

A \emph{universal scalar relation} at \(k\) is an identity
\[
 \sum_{j=0}^n p_j(T)Q_{\lambda,k+je}=0,
 \qquad p_j\in K_T,
\]
valid for every initial matrix \(g_k^{-1}\) over the field of
independent Steinberg parameters. Its order is \(n\) if \(p_n\ne0\),
so the order counts shifts by \(e_\lambda\) lattice sites. Moving
the starting site forward by one applies \(T^*\) to every
coefficient. We write \(L_\lambda\) for the monic operator
\(L_{\lambda,k}\) of least order when the starting site is
understood. Enlarging the coefficient field can
lower the least possible order.

For a fundamental weight \(\lambda=\omega_i\), we write
\(Q_{i,k}=\Delta_{\omega_i,\omega_i}(g_k^{-1})\).
Its dominant degree is \(\sigma^k\omega_i\), but at every site we
evaluate the minor in \(V_G(\omega_i)\). Thus
\(e_i=e_{\omega_i}=o_i\) in the notation of
\eqref{eq:miura-ratios}, and \(N_i=\dim V_G(\omega_i)\).
By \eqref{eq:highest-Q-dictionary},
\[
 Q_{i,k}=\omega_i(R_{-k})^{-1}Q^+_{i,-k}.
\]
Consequently the positive lattice shift corresponds to the inverse
spectral shift together with this Cartan normalization.

\subsection{Cyclicity, minimal order, and solutions of the universal Baxter equation}
\label{allbax:cyclicity}

Here we prove that the first \(N_\lambda\) translates
of the prescribed coordinate are independent over \(K_T\).
A semilinear argument reduces independence of the first iterates
to a spanning question for all iterates. We answer it using
products of simple-root Steinberg factors. The resulting basis of
iterates gives a matrix of initial values for the solutions.
We use it to classify the rational solutions and then show how
the screened fundamental minors generate the coordinate ring.

\Needspace{10\baselineskip}
\begin{lemma}[A semilinear cyclic subspace]\label{allbax:prefix}
Let \(\tau\) be an automorphism of a field \(K\) and \(F\) an
invertible \(\tau\)-semilinear map on a finite-dimensional
\(K\)-space. Thus \(F\) is additive and \(F(au)=\tau(a)F(u)\).
Let \(D\) act by \(F\). For \(v\ne0\), let \(r\) be least such
that \(v,Fv,\ldots,F^rv\) are linearly dependent. Then
\[
 F^rv=\sum_{j=0}^{r-1}b_jF^jv,
 \qquad b_0\ne0.
\]
The span of \(v,\ldots,F^{r-1}v\) is stable under both \(F\) and
\(F^{-1}\), and it equals the span of all integer iterates of \(v\).
The operators annihilating \(v\) form the left ideal generated by
the unique monic operator of least order in \(K[D;\tau]\).
\end{lemma}

\begin{proof}
Minimality of \(r\) makes the displayed monic relation unique.
If \(b_0=0\), applying \(F^{-1}\) would give a dependence among
\(v,\ldots,F^{r-1}v\). The relation makes their span stable under
\(F\), and its nonzero constant coefficient allows us to solve
for \(F^{-1}v\), giving stability under \(F^{-1}\) as well.
For an annihilating operator \(P\), division by the monic operator
\(L\) of least order gives \(P=HL+R\), with
\(\operatorname{ord}R<r\). The remainder still annihilates \(v\),
so independence of the first \(r\) vectors forces \(R=0\).
\end{proof}

We first show that a sufficiently long product of Steinberg factors
sends the highest vector to a spanning family as the parameters vary.
We then use successive products with independent parameters to
obtain a basis from the iterates of a single semilinear map.

For a word \(\mathbf i=(i_1,\ldots,i_m)\), the Bott--Samelson
variety is the iterated quotient of the corresponding minimal
parabolics by \(B_+\). It is projective, and multiplication of the
factors gives a \(B_+\)-equivariant map to \(G/B_+\). On its
dense affine chart this map takes the form
\[
 (u_1,\ldots,u_m)\longmapsto
 z_{i_1}(u_1)\cdots z_{i_m}(u_m)B_+,
 \qquad z_i(u)=x_i(u)\dot s_i
\]
as in \cite[Chapter~18]{AFBottSamelson}.

\begin{lemma}[Spanning by repeated Steinberg factors]
\label{allbax:spanning-block}
For any word containing every simple root there is an integer
\(1\le b\le\ell(w_0)\) with the following property. As the
parameters in \(b\) consecutive copies of the word vary
independently, the images of \(v_\lambda\) under the corresponding
products of Steinberg factors span \(V_G(\lambda)\).
\end{lemma}

\begin{proof}
Take \(b=\ell(w_0)\) and fix a reduced expression for \(w_0\).
Choosing its \(j\)-th letter from the \(j\)-th copy of the given
word realizes this expression as a subword. In the Bott--Samelson
variety of the repeated word, take the corresponding simple
reflection representatives at the chosen positions and the
identity at every other position. The image contains \(\dot w_0B_+\)
and hence, by \(B_+\)-equivariance, the open Bruhat cell.
Since the image is closed, it is all of \(G/B_+\).

The dense affine chart therefore maps to a dense subset of \(G/B_+\).
Under \(gB_+\mapsto [\rho_\lambda(g)v_\lambda]\), its image is dense
in the orbit of the highest-weight line. The resulting vectors
span the same space as the full orbit, which is a nonzero
\(G\)-submodule of the irreducible module \(V_G(\lambda)\).
\end{proof}

The shift by \(e\) lattice steps acts within one representation even when
\(\sigma\lambda\ne\lambda\).  Since \(\sigma^e\lambda=\lambda\),
there is a unique intertwiner \(S_e\) normalized by
\[
 S_e\rho_\lambda(g)S_e^{-1}=\rho_\lambda(\sigma^e(g)),
 \quad S_ev_\lambda=v_\lambda,
 \quad \phi_\lambda S_e=\phi_\lambda.
\]
The normalization also gives \(S_e^{d/e}=1\).  The product
\[
 C_{k,e}=a_k\sigma(a_{k+1})\cdots\sigma^{e-1}(a_{k+e-1})
\]
defines the invertible semilinear map
\begin{equation}\label{allbax:semilinear-model}
 F_e(x)=\rho_\lambda(C_{k,e})S_e\tau_e(x)
 \quad\text{on }K_T\otimes_\C V_G(\lambda).
\end{equation}
Here \(\tau_e\) acts on the coefficients in \(K_T\) and fixes the
vectors of \(V_G(\lambda)\).

\begin{lemma}[Independent universal iterates]
\label{allbax:independent-iterates}
The vectors
\(v_\lambda,F_ev_\lambda,\ldots,F_e^{N_\lambda-1}v_\lambda\)
form a basis over \(K_T\).  Moreover,
\begin{equation}\label{allbax:matrix-coefficient-model}
 Q_{\lambda,k+je}
 =\phi_\lambda\bigl(\rho_\lambda(g_k^{-1})F_e^jv_\lambda\bigr)
 \qquad(j\ge0).
\end{equation}
\end{lemma}

\begin{proof}
Iteration of \eqref{bax:independent-recurrence} gives
\(\sigma^e(g_{k+e}^{-1})=g_k^{-1}C_{k,e}\). The intertwining identities
therefore give \eqref{allbax:matrix-coefficient-model}, first for one
step and then by induction.

The \(d/e\)-th power of \(F_e\) is
\(\rho_\lambda(C_{k,d})\tau_d\).  Its simple-root word contains
every simple root, because the \(\sigma\)-translates of \(J\) cover
the simple roots. If \(b_0\) copies of this full-period word
suffice in Lemma~\ref{allbax:spanning-block}, then \(b=b_0d/e\)
iterations of \(F_e\) cover those \(b_0\) periods. As the parameters vary, the coefficient
matrices of \(F_e^b\) send the highest vector to a spanning family.
Parameters in different blocks of length \(be=b_0d\) are independent.

We use successive blocks of independent parameters to find
a specialization for which
\[
 v_\lambda,F_e^bv_\lambda,
 F_e^{2b}v_\lambda,\ldots,F_e^{(N_\lambda-1)b}v_\lambda
\]
are independent. Suppose we have specialized the first \(j\)
blocks, where \(0\le j<N_\lambda-1\), so that the resulting
\(j+1\) vectors, including \(v_\lambda\), are independent.
Their span is a proper subspace. Pulling it back by the invertible
product of the first \(j\) blocks gives another proper subspace.
By the spanning property, we can specialize the next block so
that it sends \(v_\lambda\) outside this subspace. The next iterate
therefore increases the dimension by one.

Induction gives a specialization with nonzero determinant, so the
determinant of the spaced iterates is a nonzero polynomial in
the universal parameters. Their span over \(K_T\) has dimension
\(N_\lambda\). By Lemma~\ref{allbax:prefix}, the first
\(N_\lambda\) consecutive iterates have the same span.
\end{proof}

\Needspace{23\baselineskip}
Every linear dependence among the vectors \(F_e^jv_\lambda\)
gives a scalar relation by \eqref{allbax:matrix-coefficient-model}.
For the converse we use the freedom to vary the initial matrix \(g_k^{-1}\).

A polynomial coefficient tuple is primitive if its entries have
no common nonconstant factor. At a zero of the leading coefficient
the primitive polynomial identity still holds, although we can
no longer solve it for the last translate by division.

\Needspace{18\baselineskip}
\begin{theorem}[Universal minimal scalar order]
\label{allbax:exact-order}\label{bax:universal-order}
Fix a lattice site \(k\) and a dominant integral weight \(\lambda\).
Set \(N=\dim V_G(\lambda)\) and \(e=e_\lambda\). Over the field
\(K_T\) of independent Steinberg parameters the first \(N\) functions
\[
 Q_{\lambda,k},\quad Q_{\lambda,k+e},\quad\ldots,\quad
 Q_{\lambda,k+(N-1)e}
\]
are linearly independent. The next translate has a unique
expression as a linear combination of these functions over
\(K_T\), valid for every initial matrix \(g_k^{-1}\).
Thus the minimal order in the shift \(D\) is \(N\).

There is a unique monic annihilator of order \(N\),
\[
 L_\lambda=D^N+\sum_{j=0}^{N-1}a_j(T)D^j,
 \qquad a_j(T)\in K_T,\qquad a_0(T)\ne0,
\]
and every universal annihilator of \(Q_{\lambda,k}\) is a left
multiple of \(L_\lambda\).

There is also a polynomial relation
\begin{equation}\label{allbax:primitive-relation}
 \sum_{j=0}^N P_j(T)Q_{\lambda,k+je}=0,
 \quad P_j\in\C[T_{a,t}\mid a\in J,\ k\le t<k+Ne],
 \qquad P_0P_N\ne0,
\end{equation}
whose coefficients have no common nonconstant factor. This
primitive polynomial relation is unique up to a nonzero
constant, and every polynomial relation of order at most \(N\) is
its polynomial multiple.
\end{theorem}

\begin{proof}
The map
\[
 V_G(\lambda)\longrightarrow\C[G],\qquad
 u\longmapsto\bigl[h\longmapsto
   \phi_\lambda(\rho_\lambda(h)u)\bigr]
\]
is injective because its kernel is a \(G\)-submodule and the
map is nonzero on \(v_\lambda\). The injection persists after
extension of scalars to \(K_T\). Lemma~\ref{allbax:independent-iterates}
thus gives independence of the first \(N\) scalar translates and
expresses the next translate in their span. Lemma~\ref{allbax:prefix}
gives the assertions about the monic operator and its constant term.

The \(N\) by \(N+1\) matrix with columns
\(v_\lambda,F_ev_\lambda,\ldots,F_e^Nv_\lambda\) has polynomial
entries in the displayed finite parameter window. The first
\(N\) columns are independent, so the alternating maximal minors
give a nonzero vector spanning the kernel over \(K_T\). Dividing
by their greatest common divisor gives \((P_0,\ldots,P_N)\).
Any polynomial kernel vector is \(f(P_0,\ldots,P_N)\) for some
\(f\in K_T\). In lowest terms, the denominator of \(f\) divides
every \(P_j\) and hence is constant. This proves polynomial
divisibility and uniqueness of the primitive tuple up to a scalar.
\end{proof}

For the untwisted construction in a fixed subgroup, we apply the
theorem with that subgroup as \(G\). The parameters shared within
an orbit do not vary independently in the ambient group. For the
automorphism-twisted construction we use the ambient representation and
count shifts in steps of the orbit size. These choices can give
different orders even when the two root diagrams have the same
underlying edges.

\subsubsection{Scalar solutions and the action of the simple roots}
In this subsection we keep the iterates from the order
calculation and vary the covector that evaluates them.
This gives a full set of scalar solutions. When a diagram
automorphism permutes the simple roots we must also determine
which sequences are translates of a single rational function.

Write $V_\lambda=V_G(\lambda)$, $N=\dim V_\lambda$, $e=e_\lambda$, $m=d/e$ and
$\mathbb L=K_T(G)$, with free group coordinate $g_k^{-1}$. Use
$D=(T^*)^e$ on $\mathbb L$. By a \emph{sequence solution} we mean a
sequence $(y_j)_{j\in\Z}$ in $\mathbb L$ satisfying
\[
 y_{j+N}+\sum_{l=0}^{N-1}\tau_e^j(a_l)y_{j+l}=0\qquad(j\in\Z),
\]
where the $a_l$ are the coefficients in
Theorem~\ref{bax:universal-order}. These solutions form a vector
space over $\mathbb L$ under termwise scalar multiplication. A
\emph{solution in the difference field} is a single $y\in\mathbb L$
with $L_\lambda y=0$. Its sequence has the form $y_j=D^j y$.
Multiplication of such a sequence by a constant of $D$ preserves
this condition. We first determine the constants directly from
the freedom of the Steinberg parameters.

\begin{solutionlemma}[Constants of translation]\label{lem:char-constants}
For every integer $s>0$, the fixed field of $(T^*)^s$ in $\mathbb L$ is $\C$.
\end{solutionlemma}
\begin{proof}
Take a positive multiple $r$ of both $s$ and $d$ for which the
simple reflections in $C_{k,r}$ multiply to the identity. Such a
multiple exists because the word repeats the word for a full
period and the Weyl group is finite. Each period contains every
simple root.

Write $g=g_k^{-1}$. Translation by $r$ takes $g$ to $g C_{k,r}$,
using only parameters at sites $k,\ldots,k+r-1$. Suppose an
invariant rational function uses a parameter at a largest site
$t\ge k$. Its translate depends on a parameter at $t+r$, which
the original function does not use. This dependence cannot disappear
under the change of group coordinate, since right multiplication by
$C_{k,r}$ is invertible over the field omitting that parameter.
The same argument for the inverse shift, whose matrix uses only
sites $k-r,\ldots,k-1$, excludes a smallest site $t<k$.
The function therefore belongs to $\C(G)$.

We are left with right invariance under every value of $C_{k,r}$.
Indeed, after clearing denominators the identity specializes at
every parameter value, since each right translation is invertible.
Let $J_0$ be the subgroup generated by these values. Write the
word as $(i_1,\ldots,i_p)$, put $u_j=s_{i_1}\cdots s_{i_j}$,
$u_0=1$, and set $\beta_j=u_{j-1}\alpha_{i_j}$.
Varying just the $j$th parameter and multiplying on the right by
the inverse of the zero-parameter product gives the root subgroup
for $\beta_j$ inside $J_0$.

For each root $\beta$ in this list, the list also contains $-\beta$.
Indeed $s_{i_j}$ reverses the sign only of
$\pm\alpha_{i_j}$. Thus the sign of $u_j^{-1}\beta$ changes from positive to
negative exactly when $\beta_j=\beta$, and from negative to positive
exactly when $\beta_j=-\beta$. The initial and final signs agree.
Thus $J_0$ contains both root groups for each pair. Starting at the
first letter, conjugate each pair back by the preceding simple
lifts. This gives both simple root groups for $i_j$ and hence
the next lift. Induction gives all simple root groups, so $J_0=G$.
A right invariant rational function on $G$ is constant.
\end{proof}

For a simple label $b$ let $\partial_b$ be the derivative of
\eqref{eq:horizontal-action} along $x_b(t)$. It annihilates the
Steinberg parameters. In the setting of
Theorem~\ref{thm:characters}, $\mathbb L$ identifies with
$\Frac(\mathcal B_V)$, where the subscript denotes the spectral
component of Section~\ref{sec:characters}. By
Theorem~\ref{thm:char-horizontal}, $\partial_b$ corresponds to the
individual screening $\mathsf S^b$ on that image and extends to its
fraction field by the quotient rule. In the untwisted nonsimply
laced case we work directly with the geometric derivatives.

\Needspace{20\baselineskip}
\begin{solutiontheorem}[Scalar solutions]\label{thm:char-bax-basis}
With independent Steinberg parameters, the following statements
hold for the universal scalar operator $L_\lambda$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are $N$ words $W_1,\ldots,W_N$ in the $\partial_b$,
including the empty word, such that
\[
 \big(W_l Q_{\lambda,k+je}\big)_{j\in\Z},\qquad 1\le l\le N,
\]
form a basis of the sequence solutions over $\mathbb L$. Their
determinant at $j=0,\ldots,N-1$ belongs to $K_T^\times$.
\item The map
\[
 \psi\longmapsto \psi\,\rho_\lambda(g_k^{-1})v_\lambda
\]
identifies $\{\psi\in V_\lambda^*:\psi S_e=\psi\}$ with
$\ker_{\mathbb L} L_\lambda$ as complex vector spaces. In
particular every rational solution in this field is a regular
function of $g_k^{-1}$ alone.
\item On the product of $m$ copies of $\mathbb L$ indexed by
$u\in\Z/m\Z$, use diagonal coefficients and
$(\widetilde D z)_u=D(z_{u+1})$. The constants of this product ring are the diagonal scalars.
All solutions of $L_\lambda(\widetilde D)z=0$ are given uniquely by
\[
 z(\psi)_u=\psi S_e^u\rho_\lambda(g_k^{-1})v_\lambda,\qquad
 \psi\in V_\lambda^* .
\]
\end{enumerate}
\end{solutiontheorem}

\begin{proof}
Put $P=\rho_\lambda(g_k^{-1})$, $M=\rho_\lambda(C_{k,e})S_e$
and, in a fixed basis of $V_\lambda$, form the matrix
\[
 B=(v_\lambda,\ F_ev_\lambda,\ \ldots,\ F_e^{N-1}v_\lambda).
\]
It is invertible over $K_T$ by Lemma~\ref{allbax:independent-iterates}.
Let $A$ be the companion matrix with ones just below the diagonal,
last column $(-a_0,\ldots,-a_{N-1})^{\mathsf t}$ and remaining
entries zero. For a row $(y,Dy,\ldots,D^{N-1}y)$, right multiplication
by $A$ computes the next row precisely when $L_\lambda y=0$.
The semilinear recurrence and the frame equation give, respectively,
\[
 M\tau_e(B)=BA,\qquad D(P)=S_e^{-1}PM .
\]
The factor on the left of $P$ is essential. It follows by applying
$\rho_\lambda$ to $\sigma^e(g_{k+e}^{-1})=g_k^{-1}C_{k,e}$.
Consequently the matrix $U=PB$ satisfies
\[
 D(U)=S_e^{-1}UA .
\]

\smallskip\noindent
\textit{Initial values.}
The principal sequence solves the recurrence by translating
its equation at $k$. Each $\partial_b$ annihilates $K_T$, so applying
a fixed word at every site gives another sequence solution. By
\eqref{allbax:matrix-coefficient-model} the initial row of the
principal sequence is $\phi_\lambda U$. Acting on a row $\psi U$
with a constant covector $\psi$ gives
\[
 \partial_b(\psi U)=
 -\psi\,d\rho_\lambda(e_{\sigma^{-k}b})\,U .
\]
Indeed $g_k^{-1}$ is multiplied on the left by
$x_{\sigma^{-k}b}(-t)$. The lowest covector $\phi_\lambda$ is cyclic
under the positive simple root operators of the dual representation.
We may thus choose words, starting with the empty word, which give
a basis of covectors $\psi_l$. Their initial matrix is the product
of the matrix of these covectors, $P$ and $B$. Since $G$ is
semisimple, $\det P=1$, so the determinant is in $K_T^\times$.
Every initial row determines a unique two-sided sequence, since
$a_0\ne0$. This proves (i).

\smallskip\noindent
\textit{A single function and its shifts.}
Write a row of $N$ elements of $\mathbb L$ uniquely as $Y=\psi U$,
now allowing $\psi$ to have entries in $\mathbb L$.
Since $D(U)=S_e^{-1}UA$ and $A$ is invertible,
\[
 D(Y)=YA\quad\Longleftrightarrow\quad D(\psi)=\psi S_e .
\]
The first $N-1$ entries of the row equation enforce the successive
shifts of the first entry, and the last enforces the scalar equation.
Since $S_e^m=1$, we have $D^m(\psi)=\psi$. Lemma~\ref{lem:char-constants}
forces $\psi$ to have constant entries. The remaining condition is
$\psi S_e=\psi$, and the first entry is $\psi P v_\lambda$.
This proves both directions of (ii). The expression is a regular
matrix coefficient of $g_k^{-1}$. In the setting of
Section~\ref{sec:characters} every solution in $\Frac(\mathcal B_V)$
therefore already belongs to $\mathcal B_V$.

\smallskip\noindent
\textit{The cyclic product.}
A constant has components fixed by $D^m$, hence scalar and
all equal. Write $Y_u=\psi_u U$ in each component. The row equation becomes
$D(\psi_{u+1})=\psi_u S_e$. After $m$ steps each $\psi_u$ is fixed
by $D^m$, so all are constant and $\psi_u=\psi_0 S_e^u$.
Taking first entries proves (iii). In particular the diagonal
solutions are exactly those of (ii). For the covectors of (i) we
obtain
\[
 \big(\widetilde D^j z(\psi_l)\big)_0=W_l Q_{\lambda,k+je}
 \qquad(j\in\Z).
\]
Both sides have the same initial row $\psi_l U$ and solve the
same two-sided recurrence.
\end{proof}

When $e=d$, the first entries of the sequences in (i) give a
complex basis in the difference field as well. In general \eqref{eq:tr-semidir} gives
$D\partial_bD^{-1}=\partial_{\sigma^e b}$. In component $u$
the word for $z(\psi_l)_u$ is obtained from $W_l$ by replacing each
$b$ by $\sigma^{-eu}b$, since
$\phi_\lambda S_e^u=\phi_\lambda$ and
$d\rho_\lambda(e_c)S_e^u=S_e^u d\rho_\lambda(e_{\sigma^{-eu}c})$.
Averaging these rotated words
projects the covectors onto the fixed subspace. More explicitly,
if $\psi S_e=\zeta\psi$, then the sequence with initial row
$\psi U$ is
\[
 y_j=\zeta^j D^j\big(\psi P v_\lambda\big),\qquad j\in\Z .
\]
Indeed $\psi D(U)=\zeta^{-1}\psi U A$, so this formula gives exactly
the initial row and all its successive rows. This explains why the
nonfixed covectors need a periodic factor.

\smallskip\noindent
\textit{Two diagram automorphisms.}
Take the flip of $A_3$ and $\lambda=\omega_2$.
Here $e=1$ and $m=2$. In the exterior square let $v_{ab}$ denote
the wedge of the $a$th and $b$th standard vectors. The intertwiner
fixes $v_{12}$ and $v_{13}=f_2 v_{12}$. It exchanges
$v_{23}=f_1v_{13}$ with $v_{14}=f_3v_{13}$, so fixes
$v_{24}=f_3v_{23}=f_1v_{14}$ and $v_{34}=f_2v_{24}$.
Thus five independent solutions belong to $\mathbb L$.
The remaining covector $v_{14}^*-v_{23}^*$ gives the factor
$(-1)^j$. All six initial values are still needed for the sequence
equation.

For triality in $D_4$ the fixed central weight $\omega_2$ gives
the adjoint representation, of dimension $28$. The pinned diagram
automorphism itself is $S_1$. Indeed it preserves the rational
Chevalley form and the highest root line, so the scalar on this
line is a rational cube root of unity, hence one. Its fixed
algebra has type $G_2$ and dimension $14$. The other two eigenspaces
are conjugate and have dimension seven each. Thus $14$ independent solutions belong to $\mathbb L$.
Each remaining eigenspace gives seven sequences with a factor
$\zeta^j$ for one of the two primitive cube roots $\zeta$.

\smallskip\noindent
\textit{Which screenings generate the solutions?}
There is one more distinction in the automorphism-twisted case.
Set $K=(G^\sigma)^\circ$ and take only the sums
$\partial_i^{\rm orb}=\sum_{b\in O_i}\partial_b$. The covectors
obtained from the principal one by words in these sums span
exactly the simple $K$-module generated by $\phi_\lambda$ in
$V_\lambda^*$. Indeed, the orbit sums are unchanged by
$\sigma^{-k}$ and give the positive simple generators of
$\operatorname{Lie}K$ on covectors. The covector $\phi_\lambda$
is killed by the negative generators and has weight
$-\lambda|_{(H^\sigma)^\circ}$. By complete reducibility, its
nonzero projections to simple summands are lowest vectors of
the same weight. They generate one diagonal copy of that simple
module. Since $S_e$ fixes $\phi_\lambda$ and commutes with $K$,
this copy lies in the fixed subspace of (ii).

The orbit sums can generate a proper subspace of the rational
solutions. To see this, we return to the involution of $A_3$ and
take $\lambda=2\omega_2$. Write
$V=\bigwedge^2\C^4$. The module $V_G(2\omega_2)$ is the kernel
of the wedge map
$\operatorname{Sym}^2 V\to\bigwedge^4\C^4$. Indeed the kernel contains
the highest square, and the submodule generated by this vector has
dimension $20$ by the Weyl formula, equal to the dimension of the
kernel. The involution of $V$
above preserves the wedge pairing, as is seen on complementary
pairs. Its symmetric square fixes the highest square and therefore
restricts to the normalized intertwiner. Its fixed space before
taking the kernel has dimension $\binom{6}{2}+1=16$, from the
symmetric squares of the two eigenspaces of dimensions five and
one. The map to the trivial line is surjective on that fixed space.
Hence the field has $15$ independent solutions. The orbit sums
give only $14$, the dimension by the Weyl formula for $K=\mathrm{Sp}_4$
of the module of highest weight twice its second fundamental
weight. Here the restriction of $\omega_2$ pairs with the two
simple coroots $h_1+h_3,h_2$ as $(0,1)$.

One can exhibit the missing solution. For
$\ell=v_{14}^*-v_{23}^*$ it is
\[
 \Big(\ell\,\rho_{\omega_2}(g_k^{-1})v_{12}\Big)^2 .
\]
The line of $\ell$ is $K$-stable as the negative eigenspace and
is trivial since $K$ is connected and semisimple. Thus $\ell^2$
is $K$-invariant and fixed by the intertwiner. Its restriction to
the kernel is nonzero since it takes value one on $v_{14}^2$.
It cannot belong to the nontrivial simple module generated by
the orbit sums. Part (ii) identifies its matrix coefficient with
the displayed solution.

The individual simple root operators therefore suffice to
generate a basis of solution sequences, whereas the orbit sums
can miss rational solutions. Can we recover the missing solution
in this example by multiplying solutions of fundamental equations?
We answer this question in Subsection~\ref{bax:folded-polynomial}.
Both the basis theorem and the polynomial generation theorem
concern universal scalar equations with independent Steinberg
parameters. Generalized Baxter systems attached to arbitrary
quantum loop modules lie outside this setting.

\smallskip\noindent
\textit{Specialization.}
The independence of the Steinberg parameters enters twice.
First, after specialization the matrix $B$ of initial columns
must remain invertible at each shift used in the proof. Indeed, taking determinants in
$M\tau_e(B)=BA$ gives
\[
 (-1)^N a_0=\det(S_e)\,\frac{\tau_e(\det B)}{\det B}.
\]
In particular, a nonsingular window suffices for a forward step.
Its successor controls the backward step.

For an example, work in the untwisted fixed group $\mathrm{Sp}_4$
of the flip above. Use its five-dimensional module with basis
$(w_1,\ldots,w_5)=(v_{12},v_{13},v_{14}+v_{23},v_{24},v_{34})$.
Let $R_j$ be the action of $z_1(p_j)z_3(p_j)z_2(q_j)$ at site
$k+j$, using the ambient pinning. The initial columns of $B$
are $w_1,R_0w_1,\ldots,R_0R_1R_2R_3w_1$. Multiply on the left
by $R_1^{-1}R_0^{-1}$. The first three become $w_5,-w_2,w_1$.
Since
\[
 \begin{aligned}
 R_jw_1&=q_jw_1+p_j^2w_2+p_jw_3+w_4,& R_jw_2&=-w_1,\\
 R_jw_3&=-2p_jw_2-w_3,& R_jw_4&=q_jw_2+w_5,\qquad R_jw_5=-w_2,
 \end{aligned}
\]
the last two reduce by preceding columns to $p_2w_3+w_4$ and
$-p_3w_3$. Each $R_j$ has determinant one, so $\det B=p_3$
and $a_0=-p_4/p_3$. At a numerical evaluation of this finite
window with $p_3\ne0$ and $p_4=0$, the equation determines the
next term but cannot be solved for its first term. Such an evaluation
cannot commute with the shift in a difference field, since an
automorphism cannot send $p_3\ne0$ to $p_4=0$.

Second, the constant field can enlarge even when all these
determinants are nonzero. In $\mathrm{SL}_2$ set all Steinberg
parameters to zero. The first row $(a,b)$ of the inverse frame
then shifts to $(b,-a)$, so the equation is $(D^2+1)y=0$. The
two initial columns $v_{\omega_1},\dot s_1v_{\omega_1}$ form a
basis. Yet $a^2+b^2$ is invariant, and multiplying $a$ by its
successive powers gives infinitely many complex linearly
independent solutions. We now return to independent parameters.

\subsubsection{Polynomial generation by folded screenings}
\label{bax:folded-polynomial}

In this subsection we allow products of solutions of different
fundamental equations and lattice translates of these solutions.
The distinction from taking a linear span already appears in the
example of $2\omega_2$. Write $p_{ab}$ for the coordinates of
$\rho_{\omega_2}(g_k^{-1})v_{12}$. The Pl\"ucker relation gives
\[
 (p_{14}-p_{23})^2
   =(p_{14}+p_{23})^2-4p_{13}p_{24}+4p_{12}p_{34}.
\]
Starting with $p_{12}$, the successive orbit derivatives at the
middle node, the outer orbit, the outer orbit and the middle node
give $-p_{13}$, $p_{14}+p_{23}$, $-2p_{24}$ and $2p_{34}$.
Thus the five functions on the right are solutions of the
fundamental equation for $\omega_2$. Their products recover the
missing solution for $2\omega_2$ at the same site. In general
one site need not suffice. We show that two suitably chosen
sites, with all simple root labels at each, suffice in every
automorphism-twisted case. We also determine exactly when one
site suffices if we allow arbitrary words in the folded screenings.

Use $I_G$ for the simple labels of $G$, put $X_k=g_k^{-1}$ and
write $v_a,\phi_a,\rho_a$ for the fundamental data of $\omega_a$.
Set
\[
 \mathscr D=\sum_{i\in J}\partial_i^{\rm orb}
           =\sum_{a\in I_G}\partial_a,\qquad
 M_a=\langle\omega_a,2\rho^\vee\rangle,\qquad
 \mathcal P_k=\C[\mathscr D^r Q_{a,k}:a\in I_G,\ 0\le r\le M_a],
\]
where $\rho^\vee$ is the half sum of the positive coroots.
We call the orbit sums $\partial_i^{\rm orb}$ \emph{folded
screenings}. In the character realization of
Theorem~\ref{thm:char-horizontal} they correspond to $\mathsf S_i$.
Taking powers of the single operator $\mathscr D$ will suffice. For
$\sigma=1$ each orbit consists of one label. By
\eqref{eq:tr-semidir} the orbit operators commute with $T^*$ and
they annihilate $K_T$. Each indicated generator is therefore a
solution of the corresponding fundamental equation based at its
own site. We write $\C[X_k]$ for the copy of $\C[G]$ consisting of
regular functions of the group coordinate $X_k$. Products of
subalgebras below denote the algebras they generate together.

\begin{solutiontheorem}[Polynomial generation]\label{bax:folded-generation}
For every nontrivial folding in Table~\ref{tab:root-data}, let $m$
be the number of blocks in Lemma~\ref{lem:fr-root-block}. Then
\[
 \mathcal P_{k-m}\mathcal P_k=\C[X_k].
\]
For $\sigma=1$, let $h$ be the Coxeter number. For any Coxeter word one has
$\C[X_k]\subseteq\mathcal P_{k-h+1}\cdots\mathcal P_k$.
In every case
\[
 \R_\sigma
 =\C[\mathscr D^r Q_{i,t}:i\in J,\ t\in\Z,\ 0\le r\le M_i].
\]
In particular, with independent Steinberg parameters every
rational solution in Theorem~\ref{thm:char-bax-basis}\textup{(ii)}
is a polynomial with complex coefficients in screened fundamental
solutions from the indicated sites. Each site here uses all ambient labels.
In terms of the representatives $i\in J$, a site $t$ uses indices
$t+s$ with $0\le s<|O_i|$ by \eqref{eq:orbit-minors}. For $\sigma=1$ all such
solutions at $k$ can already be obtained at $k$ alone if arbitrary
words in the simple derivatives are used.
\end{solutiontheorem}

The proof uses a finite-dimensional fact about opposite flags.
Put $E=\sum_{a\in I_G}e_a$, and take $v_a^+=v_a$ and
$v_a^-=\rho_a(\dot w_0^{-1})v_a$. We suppress representation
symbols on vectors when the module is clear. For $x\in G$ consider
the polynomials
\[
 p_a^\pm(x,t)=\phi_a\big(\exp(tE)xv_a^\pm\big).
\]
Their degrees are at most $M_a$, since $E$ raises the
$2\rho^\vee$-weight by two and the extreme weights for this
grading are $\pm M_a$.

\begin{solutionlemma}[Opposite flags]\label{bax:opposite-flags}
The coefficients of all the $p_a^+(x,t)$ and $p_a^-(x,t)$
generate $\C[G]$ as a $\C$-algebra.
\end{solutionlemma}

\begin{proof}
\textit{Recovery on the open Gauss cell.}
Suppose that $p_a^+(x,0)\ne0$ for every $a$. Then
$x=n_-h_0n_+$ with $n_\pm\in N_\pm$ and $h_0\in H$.
Indeed the nonvanishing of the highest coefficients in the
opposite Bruhat decomposition forces the Weyl element to fix
every fundamental weight. The values at zero are
$\omega_a(h_0)$. They determine $h_0$ and its inverse by Laurent
monomials, since $G$ is simply connected.

Write $n_-=\exp(\sum_{j\ge1}Z_j)$, where $Z_j$ has root height
$-j$. After division by $\omega_a(h_0)$ the $j$th derivative
at zero is $\phi_a(E^j n_- v_a)$. Only total height $-j$ in
$n_-$ contributes. After subtracting terms determined by
$Z_1,\ldots,Z_{j-1}$, we obtain
\[
 \phi_a(E^j Z_jv_a)=
 \omega_a\big((\operatorname{ad}E)^jZ_j\big).
\]
Here $Ev_a=0$ and the final Lie algebra element lies in
$\mathfrak h$. The map $(\operatorname{ad}E)^j$ is injective
from height $-j$ to height zero. Indeed, take the principal
$\mathfrak{sl}_2$-triple with raising element $E$ and semisimple
element $2\rho^\vee$. In each simple summand of the adjoint
module, raising $j$ times is injective on weight $-2j$.
Since the fundamental weights separate $\mathfrak h$, constant
linear left inverses recover every $Z_j$. This recovers $n_-h_0$
and every column $xv_a$ using only the indicated divisions.

\smallskip\noindent
\textit{The second flag.}
If also $p_a^-(x,0)\ne0$ for all $a$, the same computation for
$x\dot w_0^{-1}$ recovers every $xv_a^-$. Thus we know the vectors
\[
 \dot w_0(n_-h_0)^{-1}xv_a^-
     =(\dot w_0n_+\dot w_0^{-1})v_a .
\]
The element in parentheses lies in $N_-$. Applying the first
calculation to its known columns recovers it, and hence $n_+$.
Replacing $x$ by $\exp(sE)x$ simply replaces $t$ by $t+s$.
Consequently, if $A$ denotes the coefficient algebra in the lemma
and $\Delta_s=\prod_a p_a^+(x,s)p_a^-(x,s)$, then
\[
 \C[G]\subseteq A[\Delta_s^{-1}]
\]
inside the function field for every $s\in\C$.

\smallskip\noindent
\textit{Removing the divisions.}
It remains to prove that the $\Delta_s$ generate the unit ideal
in $A$ itself. For this we first show that on the affine cone
over $G[v_a]\subset\mathbb P(V_G(\omega_a))$ the linear forms
$z\mapsto\phi_a(E^rz)$ have only the origin as common zero.
For $z=xv_a$, the curve $\exp(tE)xB_+$ in the projective flag
variety has a limit at infinity, fixed by $\exp(\C E)$ since
translation in $t$ fixes infinity. The only such flag is $B_+$.
In fact, if $b\dot w B_+$ is fixed with $b\in B_+$, then
$\Ad(\dot w^{-1})\Ad(b^{-1})E$ belongs to $\mathfrak b_+$.
Every simple root coefficient of $\Ad(b^{-1})E$ is nonzero,
so $w^{-1}$ sends all simple roots to positive roots and $w=1$.
The limiting line is therefore $[v_a]$, outside the hyperplane
$\phi_a=0$. This proves the assertion for every nonzero vector
on the cone.

It follows that the coordinate ring of each cone is finite over
the subalgebra of these linear forms. Indeed the quotient by their
ideal is finite dimensional by the Nullstellensatz and homogeneity.
Lifting a homogeneous basis and inducting on degree proves module
finiteness. The subalgebra $B$ of $\C[G]$ generated by the full
columns $xv_a^\pm$ is a quotient of the tensor product of the
cone rings, so $B$ is finite over $A$.

Every closed point of $\Spec A$ thus lifts to a closed point of
$\Spec B$. At such a lift no column vanishes. For
$\omega_{a^*}=-w_0\omega_a$, the invariant pairing of $xv_a^+$
and $xv_{a^*}^-$ is a fixed nonzero scalar, an identity in $B$.
If a column polynomial vanished identically at the lift, all the
forms $z\mapsto\phi_a(E^rz)$ would vanish on the corresponding
nonzero column, contrary to what we just proved. Thus at the
original point of $\Spec A$ the product $\Delta_s$ is a nonzero
polynomial in $s$ of degree at most $2\sum_{a\in I_G}M_a$.

Choose any set $S\subset\C$ of $2\sum_{a\in I_G}M_a+1$ distinct
scalars. At every closed point of $\Spec A$ at least one of the
$\Delta_s$ with $s\in S$ is nonzero. Hence these elements generate
the unit ideal in $A$. For $f\in\C[G]$ the local formulas give,
for each $s\in S$, an integer $n_s>0$ with $\Delta_s^{n_s}f\in A$.
The powers $\Delta_s^{n_s}$ still generate the unit ideal, since
no maximal ideal contains them all. Writing
$1=\sum_{s\in S}b_s\Delta_s^{n_s}$ with $b_s\in A$ and multiplying
by $f$ gives $f\in A$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bax:folded-generation}]
By \eqref{eq:horizontal-action}, $\mathscr D$ differentiates
$X_k\mapsto\exp(-tE)X_k$ because $\sigma(E)=E$. Thus
\[
 p_a^+(X_k,t)=\sum_{r=0}^{M_a}\frac{(-t)^r}{r!}\,
                   \mathscr D^r Q_{a,k}.
\]
Applying a power of $\sigma$ to $X_k$ permutes these polynomials
by the pinned identification of the fundamental modules.

In the twisted construction the frame equation gives
\[
 \sigma^m(X_k)=X_{k-m}C_{k-m,m},\qquad
 C_{k-m,m}=n\dot w_0,\quad n\in N_+.
\]
The last factorization follows by moving the lifts to the right
in the reduced word of Lemma~\ref{lem:fr-root-block}. At each
letter the preceding Weyl prefix sends its simple root to a
positive root. In particular
\[
 X_{k-m}v_a=\sigma^m(X_k)\dot w_0^{-1}v_a
\]
since $n^{-1}$ fixes $v_a$. Hence the data at $k-m$ and $k$ are
exactly the two families in Lemma~\ref{bax:opposite-flags} for
$x=\sigma^m(X_k)$. This proves the equality, including the absence
of any coefficients depending on the intermediate Steinberg factors.

For $\sigma=1$ take the preceding $h-1$ blocks. Reversing the
word and using Proposition~\ref{input:ordinary-coxeter-prefix}
and the argument following it shows that commuting adjacent
orthogonal letters produces a reduced suffix for $w_0$. The
positive columns at every letter cut are available from the block
boundaries. Only a letter labelled $a$ can change the column of
$v_a$, and it occurs once per block. In a swap of commuting
letters each intermediate column equals one of the two outside
columns, as the other letter fixes its highest vector. Thus the
screened coefficients at the beginning of the suffix are also
available. The suffix and the endpoint now supply the same two
flags as above.

Once we have recovered all the $X_k$, regularity of inversion
in $G$ gives
the Steinberg products and their parameters by
\[
 a_k=X_k^{-1}\sigma(X_{k+1}),\qquad
 \Delta_{\omega_i,\omega_i}(a_k)=\theta_{i,k}\quad(i\in J).
\]
Indeed the other factors fix the highest vector or the highest
coordinate on the corresponding side. Formula~\eqref{eq:orbit-minors}
reduces the labels to $J$ and is preserved by $\mathscr D$.
This proves the assertion about $\R_\sigma$. On applying
Theorem~\ref{thm:char-horizontal} in its stated setting, the
resulting algebra is the regular character image $\mathcal B_V$.

Finally Theorem~\ref{thm:char-bax-basis}\textup{(ii)} puts each
rational solution in $\C[X_k]$. For $\sigma=1$ the simple
derivatives generate all fundamental covectors at the same site.
The tensor product of the fundamental highest vectors with the
multiplicities of $\lambda$ generates $V_G(\lambda)$. Extending
a covector to this tensor product writes its matrix coefficient
as a polynomial in the fundamental columns, as claimed.
\end{proof}

\smallskip\noindent
\textit{Using only the step of each equation.}
There is a variant over $K_T$ in which the fundamental equations
are all based at $k$. Write $o_a$ for the orbit size of
$\omega_a$ and $N_a=\dim V_G(\omega_a)$. Then
\[
 K_T[G]=K_T\big[
  \mathscr D^r Q_{a,k+jo_a}:
  a\in I_G,\ 0\le j<N_a,\ r\in\{0,M_a\}\big].
\]
Indeed Lemma~\ref{allbax:independent-iterates} expresses the
indicated values, for fixed $a,r$, as the evaluations of the row
$(-1)^r\phi_a E^r\rho_a(X_k)$ on a basis over $K_T$.
Here $\mathscr D$ acts only on $X_k$. In the principal
$\mathfrak{sl}_2$-string through $v_a$, raising $M_a$ times
takes the lowest line to the highest. Hence $\phi_a$ and
$\phi_a E^{M_a}$ are nonzero vectors in the two extreme lines of
the dual module. The recovered rows are therefore the full
opposite columns of $X_k^{-1}$ in the dual fundamental modules.
Lemma~\ref{bax:opposite-flags} gives the assertion by regularity
of inversion. This variant uses every ambient label and may
require division by the initial determinants over $K_T$.

\smallskip\noindent
\textit{Which solutions can be recovered at one site?}
Fix $k$ and use all the ambient labels $a\in I_G$ at this site.
Let $A_{\rm orb}$ be the $\C$-algebra generated by applying arbitrary
words in the folded screenings to the $Q_{a,k}$, including the
empty word. We first allow division and then ask when polynomials
suffice. Throughout, we consider rational solutions in
$\mathbb L=K_T(G)$ with independent Steinberg parameters, as in
Theorem~\ref{thm:char-bax-basis}\textup{(ii)}.

\begin{solutionprop}[Normalization at one site]\label{bax:one-normal}
The normalization of $A_{\rm orb}$ in its fraction field is
$\mathcal C_+=\C[G]^{N_+}$, where $N_+$ acts by right multiplication
on $X_k$. In particular, every rational scalar solution at $k$
belongs to $\Frac A_{\rm orb}$ and is integral over $A_{\rm orb}$.
\end{solutionprop}

\begin{proof}
Write $x=X_k$. By the algebraic Peter--Weyl theorem, $\mathcal C_+$
is spanned by the functions $\psi(xv_\lambda)$ for dominant
$\lambda$. These include all the rational solutions. The tensor
product argument in the proof of Theorem~\ref{bax:folded-generation}
shows that the entries of the fundamental columns $xv_a$ generate
$\mathcal C_+$. The screenings act on the left and preserve the
right $N_+$-invariance of these entries. Thus
$\mathcal P_k\subseteq A_{\rm orb}\subseteq\mathcal C_+$.

Put $\Delta=\prod_{a\in I_G} Q_{a,k}$. The first part of the proof
of Lemma~\ref{bax:opposite-flags} recovers every $xv_a$ from the
coefficients of the $p_a^+$ alone by inverting the $Q_{a,k}$.
Since these coefficients generate $\mathcal P_k$, we have
\[
 \mathcal P_k[\Delta^{-1}]
 =A_{\rm orb}[\Delta^{-1}]
 =\mathcal C_+[\Delta^{-1}].
\]
The three rings therefore have the same fraction field. The
argument on the affine cones in that proof shows that the entries
of each $xv_a$ are integral over the algebra of coefficients of
$p_a^+$. Hence $\mathcal C_+$ is finite over $\mathcal P_k$ and
over $A_{\rm orb}$. Finally, any element of $\Frac\mathcal C_+$
integral over $\mathcal C_+$ lies in $\C[G]$ by normality of $G$
and is right $N_+$-invariant. Thus $\mathcal C_+$ is normal.
\end{proof}

\begin{solutionprop}[Polynomial generation at one site]\label{bax:one-poly}
For a nontrivial folding in Table~\ref{tab:root-data}, the inclusion
\[
 \ker_{\mathbb L} L_\lambda\subseteq A_{\rm orb}
\]
holds for every dominant weight $\lambda$ if and only if $\sigma$
is the spin-node involution of $D_r$, $r\ge3$, including $D_3=A_3$.
\end{solutionprop}

\begin{proof}
\textit{An obstruction in fundamental degree.}
Right multiplication of $x=X_k$ by $H$ gives each screened
$Q_{a,k}$ degree $\omega_a$. Since the fundamental weights freely
generate the monoid of dominant weights, the component of
$A_{\rm orb}$ of degree $\omega_a$ is the linear span of the
screened entries from that column alone. As shown above, this is
the simple $K=(G^\sigma)^\circ$-module generated by $\phi_a$.

For each node in the following table the orbit length $e$ equals
the order of $\sigma$. Hence $S_e=1$ and every covector gives a
rational solution. The last two columns give the dimensions of
the solution space and of the span obtained by folded screenings.
They follow from the Weyl dimension formula for $G$ and $K$.
The simple coroots of $K$ are the sums of the coroots in the
respective orbits, so $\omega_a$ restricts to the fundamental
weight indexed by the orbit of $a$.
\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}llcrr@{}}
\toprule
Type of $G$ & Type of $K$ & Node & Solutions & Folded span\\
\midrule
$A_{2n-1}$, $n\ge3$ & $C_n$ & $2$ & $\binom{2n}{2}$ & $\binom{2n}{2}-1$\\[2pt]
$E_6$ & $F_4$ & $1$ & $27$ & $26$\\
$D_4$ triality & $G_2$ & outer & $8$ & $7$\\
\bottomrule
\end{tabular}
\end{center}
In each row the folded span has codimension one.

\Needspace{7\baselineskip}
\smallskip\noindent
\textit{The spin-node involution.}
Write $G=\mathrm{Spin}(V)$ with $\dim V=2r$. Choose a hyperbolic
basis $u_1,\ldots,u_r,u_1',\ldots,u_r'$ compatible with the
pinning, so that the reflection interchanging $u_r$ and $u_r'$
and fixing the other basis vectors induces $\sigma$. Write
$V=U\oplus\C z$, where $U$ is the fixed hyperplane and $z$ is
a normal vector with $(z,z)=1$. Thus $K=\mathrm{Spin}(U)$.
For $1\le i\le r-2$ take $v_i=u_1\wedge\cdots\wedge u_i$ and write
\[
 q_i=xv_i=p_i+z\wedge b_i,\qquad p_i\in\bigwedge^i U,\qquad
 b_i\in\bigwedge^{i-1}U .
\]
The distinguished covector $\phi_i$ vanishes on
$z\wedge\bigwedge^{i-1}U$. Since $\bigwedge^i U$ is simple for
$K$, the folded words recover all entries of $p_i$. Both half-spin
columns $s_\pm=xv_\pm$ are also recovered in full, since each
half-spin module restricts to the simple spin module of $K$.
Indeed, the $K$-modules generated by the respective highest vectors
have Weyl dimensions $\binom{2r-1}{i}$ and $2^{r-1}$, which
exhaust the indicated spaces.

Contract $q_i$ with any $(i-1)$-form on $U$ extended by zero on
$z$. The result is a vector $w=p+cz$, where $p$ is obtained from
$p_i$ and the scalars $c$ include, up to sign, all entries of
$b_i$. For every $i$ these contractions lie in the common isotropic
plane $x\langle u_1,\ldots,u_{r-2}\rangle$. This plane annihilates
both $s_+$ and $s_-$ under Clifford multiplication $\gamma$.
Indeed, in the exterior algebra of $\langle u_1',\ldots,u_r'\rangle$
the $u_j$ act by contraction and the two highest spinors are
$1$ and $u_r'$. Both are killed by $u_1,\ldots,u_{r-1}$.
The assertion follows by equivariance under $x$.

For any two such contractions $w=p+cz$ and $w'=p'+c'z$, even
from different columns, isotropy and $\gamma(w)s_\pm=0$ give
\[
 cc'=-(p,p'),\qquad c\,s_\pm=-\gamma(z)^{-1}\gamma(p)s_\pm .
\]
Here $\gamma(z)$ is an invertible constant operator on the sum
of the two half-spin modules. Express a solution of weight
$\lambda$ in the tensor product of fundamental columns with
multiplicities given by $\lambda$. The first identity eliminates
pairs of entries of the $b_i$. If there is a spin factor, the
second eliminates any remaining unpaired entry.

If there is no spin factor, $\sigma$ fixes $\lambda$. On the
Cartan component the tensor product of the exterior powers of
the reflection is the normalized intertwiner $S_1$, since it
fixes the highest tensor. By
Theorem~\ref{thm:char-bax-basis}\textup{(ii)} the covector of the
solution is fixed by $S_1$. Extend it to the tensor product and
average the extension over the involution. This preserves its
restriction to the Cartan component. The reflection changes the
sign of each $z\wedge b_i$ and fixes each $p_i$. Only terms with
an even number of entries of the $b_i$ remain, so the first
identity suffices.
\end{proof}

The inclusion in Proposition~\ref{bax:one-poly} can be strict
even in degree $\lambda$. In $A_3$ the two outer fundamental
columns are recovered in full. Their products of degree
$\lambda=\omega_1+\omega_3$ span the dual of the adjoint module
of dimension $15$. The pinned involution fixes the highest root
vector $[e_1,[e_2,e_3]]=[e_3,[e_2,e_1]]$. Hence it is the
normalized intertwiner and the solution space has dimension
$\dim\mathfrak{sp}_4=10$.

\smallskip\noindent
\textit{An obstruction at a fixed node.}
For the middle weight $\omega_4$ of $A_7$ the normalized
intertwiner on $\bigwedge^4\C^8$ sends the basis vector indexed
by $I$ to the one indexed by
$\{1,\ldots,8\}\setminus\{9-i:i\in I\}$. Indeed this permutation
fixes the highest vector and intertwines $f_i$ with $f_{8-i}$,
since each move replaces adjacent indices. A fixed subset chooses
one index from each reflected pair. There are $16$ such subsets,
so the dimension of the rational solution space is $(70+16)/2=43$.
The primitive $\mathrm{Sp}_8$-module generated by the distinguished
row has dimension $70-28=42$.

The missing row is $\Omega\wedge\Omega$, where
$\Omega=\sum_{i=1}^4(-1)^{i-1}u_i^*\wedge u_{9-i}^*$ in the
standard basis. Its nonzero coefficients occur on unions of two
reflected pairs. Passing to the complementary two pairs preserves
the coefficient, since the product of the four signs is $1$.
Thus the intertwiner fixes this row. Its $\mathrm{Sp}_8$-invariance
excludes it from the simple summand of dimension $42$, and its
fundamental degree rules out polynomial recovery at one site.

\smallskip\noindent
\textit{Recovery by a translate.}
For $A_5$ the first row of the table in the proof of
Proposition~\ref{bax:one-poly} gives fifteen independent rational
solutions at $\omega_2$. The folded screenings span the
fourteen-dimensional primitive summand for $\mathrm{Sp}_6$.
Contraction with the symplectic form $\Omega$ gives the missing
coordinate.
Take $J=(1,2,3)$ and let $u_1,u_2$ be the first two standard
vectors. Since
$a_ku_1=\theta_{1,k}u_1+u_2$,
\[
 \Omega(X_ku_1,X_ku_2)=\Omega(X_ku_1,\sigma(X_{k+1})u_1).
\]
Both vectors on the right are obtained by folded words from
$Q_{1,k}$ and $Q_{5,k+1}$, respectively, since the standard
module and its dual remain irreducible under $\mathrm{Sp}_6$.
Here $Q_{5,k+1}=Q_{1,k+2}$ by
\eqref{eq:orbit-minors}. Thus the missing coordinate is bilinear in
screened entries at $k$ and $k+1$.

\subsection{Orders of the Baxter equations for fundamental weights}
\label{allbax:dimension-tables}

Here we list the orders of the fundamental scalar equations, first
for the untwisted construction and then for the prescribed
automorphism-twisted constructions. In each case we specify the root
numbering and the shift used to measure the order.

When $\sigma=1$, the shift in every fundamental scalar equation is
$k\mapsto k+1$.  The classical
diagrams have numerical chain order, with the two spin nodes
\(n-1,n\) attached to \(n-2\) in type \(D_n\).  With
\(\binom mj=0\) for \(j<0\), the orders are
\[
\begin{array}{c|c|c}
G&\text{node}&N_i\\\hline
A_n&1\le i\le n&\binom{n+1}{i}\\
B_n&1\le i<n&\binom{2n+1}{i}\\
B_n&i=n&2^n\\
C_n&1\le i\le n&\binom{2n}{i}-\binom{2n}{i-2}\\
D_n&1\le i\le n-2&\binom{2n}{i}\\
D_n&i=n-1,n&2^{n-1}
\end{array}
\]
The usual ranges are \(n\ge1\) for \(A_n\), \(n\ge2\) for
\(B_n,C_n\), and \(n\ge4\) for \(D_n\).

For \(E_r\), the chain is \(1,3,4,5,\ldots,r\), and node \(2\)
is attached to node \(4\).  In numerical order the dimensions are
\begin{align*}
 E_6&:(27,78,351,2925,351,27),\\
 E_7&:(133,912,8645,365750,27664,1539,56),\\
 E_8&:(3875,147250,6696000,6899079264,
                 146325270,2450240,30380,248).
\end{align*}
For the untwisted constructions we use the fixed-group numbering
of Table~\ref{tab:exceptional-orbits}. In type \(F_4\), nodes \(1,2\)
are long and \(3,4\) are short, giving \((52,1274,273,26)\).
In type \(G_2\), node \(1\) is long and node \(2\) is short,
giving \((14,7)\). All these dimensions follow from the Weyl
dimension formula, with \(\Phi_+^\vee\) the set of positive coroots,
\[
 \dim V_G(\omega_i)=
 \prod_{\beta^\vee=\sum_jc_j\alpha_j^\vee\in\Phi_+^\vee}
 \frac{\sum_jc_j+c_i}{\sum_jc_j}.
\]

In the automorphism-twisted construction we use representations of
the ambient group \(G\). The first column gives the type of the
orbit sums as in Table~\ref{tab:root-data}. In the last two rows
the nodes are the orbit representatives of
Table~\ref{tab:exceptional-orbits} in the indicated order.
\[
\begin{array}{c|c|c|c|c}
\text{Orbit sums}&\text{Ambient type}&\text{Node}&e_i&N_i\\\hline
B_n&A_{2n-1}&1\le i<n&2&\binom{2n}{i}\\
B_n&A_{2n-1}&i=n&1&\binom{2n}{n}\\
C_n&D_{n+1}&1\le i<n&1&\binom{2n+2}{i}\\
C_n&D_{n+1}&i=n&2&2^n\\
F_4&E_6&i=(1,2,3,4)&(2,1,2,1)&(27,78,351,2925)\\
G_2&D_4&i=(1,2)&(3,1)&(8,28)
\end{array}
\]
The automorphisms are, respectively, \(a\mapsto2n-a\), interchange
of the spin nodes \(n,n+1\), \((1\ 6)(3\ 5)\), and
\((1\ 3\ 4)\) with central node \(2\).  The \(F_4\) orbit-labelled
chain is \(1,3,4,2\), with long spectral nodes \(1,3\).  In the
spectral \(G_2\) row, node \(1\) is long and node \(2\) is short.
The connected fixed groups, in table order, are \(C_n,B_n,F_4,G_2\).
For the fixed \(F_4\) the fundamental dimensions in \(E_6\) orbit
order are \((26,52,273,1274)\). For the fixed \(G_2\) the dimensions
in \(D_4\) orbit order are \((7,14)\). Reordering the latter with
the long node first gives the list \((14,7)\) for the untwisted construction in type \(G_2\).
Thus even with the long node first in both lists, the long node
comes from the three leaves of \(D_4\) in the spectral construction
and from the central vertex in the fixed group. The spectral
orders \((8,28)\) count shifts of lengths \((3,1)\), respectively,
whereas both orders for the untwisted construction count unit shifts.

The cyclicity proof uses only independence of the parameters and
coverage of all simple roots by the full-period word. In this section
the untwisted cluster construction covers all finite Dynkin types. For the
automorphism-twisted construction we restrict to the four cases of
Table~\ref{tab:root-data}, in which distinct vertices of a common
orbit are nonadjacent.

Minimality holds over \(K_T\) for the specified coordinate and
shift length. Under specialization the order can drop if the
cyclic determinant vanishes identically in the new coefficient
field. An isolated zero of a coefficient does not imply a change
of rank over that field.

\subsection{From the last exchanges to \texorpdfstring{$TQ$}{TQ}-relations on a rooted Dynkin diagram}
\label{bax:rooted-relations}

Let \(G\) have type \(A\), \(D\), or \(E\) and let \(\sigma=1\).
We use the mutation sequence of Subsection~\ref{bax:ade-sweep}
on a finite strip of the principal seed. The last exchange in
each root column gives a normalized \(TQ\)-relation. Comparing
rooted orientations lets us reindex these relations for a
prescribed principal seed while keeping the target coordinate fixed.

For a prescribed vertex \(o\), the Coxeter word \(c_o\)
orders every parent before its children in the tree rooted at
\(o\). We take \(c=c_o\). Here \(h\) is the Coxeter number and
\(i\mapsto i^*\) is opposition, defined by
\(w_0\omega_i=-\omega_{i^*}\). The heights have the form
\(\xi_i=\xi_o-\operatorname{dist}(o,i)\), so
\eqref{bax:depths} becomes
\begin{equation}\label{bax:rooted-depths}
 m_i=\frac{h+\operatorname{dist}(o,i)
                 -\operatorname{dist}(o^*,i)}2.
\end{equation}
This expression uses invariance of graph distance under opposition.

The root \(o\) determines the initial Coxeter order. To describe
the order in which the columns finish, we root the tree at
\(r=o^*\). In \eqref{bax:sweep-word} column \(i\) finishes in
round \(m_i\), at \((i,0)\). We write \(X_i,Y_i\) for the
\emph{auxiliary cluster variables} at \((i,0),(i,-1)\)
immediately before this last mutation. Thus for different \(i\)
we read these variables at different stages of the sequence.

For \(i\ne r\) the last exchange uses the current variable in
the parent column \(p_r(i)\), which has yet to finish, and the
final variables of the children of \(i\). At \(r\) the upper
frozen variable \(Q_{o,1}\) takes the place of the parent.
We set \(X_{p_r(r)}=Q_{o,1}\).

\begin{lemma}[The common fundamental degree]
\label{bax:rooted-degree}
Every function \(X_i,Y_i,Q_{o,1}\) has dominant degree
\(\omega_o\).
\end{lemma}

\begin{theorem}[Rooted fundamental-degree exchanges]
\label{bax:ade-endpoint-theorem}
Let \(c_o\) be a simply laced Coxeter word rooted at \(o\).
Immediately before the last mutation in column \(i\), let \(X_i\)
and \(Y_i\) be the variables at \((i,0)\) and \((i,-1)\),
respectively. This mutation gives the exchange
\begin{equation}\label{bax:rooted-tq}
 T_{i^*,0}X_i
   =Y_i+X_{p_r(i)}\prod_{j\text{ child of }i}T_{j^*,0}.
\end{equation}
The children and parents in this formula belong to the tree
rooted at \(r=o^*\), with \(X_{p_r(r)}=Q_{o,1}\).
Each child completes its last mutation before its parent does.
For each \(i\) the displayed identity is a
single exchange with its full extended column, including the
frozen rows.
\end{theorem}

For example, in type \(A_2\) with \(c=s_1s_2\) the depths are
\(1,2\), as in Subsection~\ref{bax:ade-sweep}. The initial root is
\(1\) and the final root is \(2\). Column \(1\) finishes first.
Formula~\eqref{bax:rooted-tq} gives the two exchanges
\[
 T_{2,0}X_1=Y_1+X_2,\qquad
 T_{1,0}X_2=Y_2+Q_{1,1}T_{2,0}.
\]

Any vertex can serve as the initial root \(o\). The different final
depths account for the spin vertices exchanged by opposition in odd
type \(D\) and for the nonfixed vertices of \(E_6\).

\Needspace{12\baselineskip}
\begin{proposition}[Reindexing the rooted relations]
\label{bax:orientation-reindexing}
Fix a vertex \(o\) whose principal minor is to be preserved.
Let \(s,t\) be any two simply laced Coxeter orientations, with
height functions \(\xi^s,\xi^t\) decreasing by one along each
oriented edge. Normalize them by \(\xi_o^s=\xi_o^t\). Then
\[
 \delta_i=(\xi_i^t-\xi_i^s)/2\in\mathbb Z,
 \qquad\delta_o=0,
\]
and the assignments
\begin{equation}\label{bax:orientation-map}
 Q^s_{i,k}\longmapsto Q^t_{i,k+\delta_i},\qquad
 T^s_{i,k}\longmapsto T^t_{i,k+\delta_i}
\end{equation}
identify the principal seeds and their Steinberg coordinates.
They commute with the common lattice shift and preserve every
translate of the prescribed principal coordinate \(Q_o\).
In particular, the endpoint \(T^s_{i^*,0}\) becomes
\(T^t_{i^*,\delta_{i^*}}\).
\end{proposition}

The proofs of these three results are in
Appendix~\ref{apx:c-rooted}.

Let \(\ell\) be the rank of \(G\). Over \(K_T\) each rooted
exchange expresses \(Y_i\) in terms of the \(\ell\) functions
\(X_i\) and the single function \(Q_{o,1}\).
The span of all these functions therefore has dimension at most
\(\ell+1\). When \(N_o>\ell+1\), Theorem~\ref{bax:universal-order}
rules out the possibility that this span contains the full shift
orbit of \(Q_o\). To close the system in that fundamental degree,
we need additional exchanges relating auxiliary functions to
their translates.

\subsection{The Baxter equation for \texorpdfstring{$Q_{2,k}$}{Q(2,k)} in type \texorpdfstring{$A_3$}{A3}}
\label{bax:a3:section}

In this subsection we use three mutation paths to obtain a linear
system for the middle fundamental coordinate of \(SL_4\). We then
eliminate the auxiliary entries and determine when the order drops
under specialization.

For \(SL_4\) with \(o=2\), equation~\eqref{bax:rooted-tq} puts
every \(Y_i\) in the \(K_T\)-span of \(X_1,X_2,X_3,Q_{2,1}\).
This space has dimension at most four. By
Theorem~\ref{bax:universal-order} the translates of \(Q_{2,k}\)
span a space of dimension six. We therefore need further exchanges.

The Coxeter order in this subsection is \(2\prec1\prec3\). The two
leaf factors commute, so their relative order is immaterial.
We use the sign convention of \eqref{eq:ordinary-matrix} and
Subsection~\ref{bax:ade-sweep}. Thus the vertical entries are
\[
 b_{(i,k-1),(i,k)}=1,\qquad b_{(i,k+1),(i,k)}=-1.
\]
For an edge \(i\prec j\), the entries in column \((i,k)\) are
\(b_{(j,k),(i,k)}=1\) and \(b_{(j,k-1),(i,k)}=-1\).
Skew-symmetry gives the reverse entries. Reversing all arrows
of \eqref{eq:basic-quiver} leaves the exchange polynomials unchanged.

\subsubsection{The mutation paths}

Here we introduce the auxiliary functions that accompany the
translates of \(Q_{2,k}\). We then use their defining exchanges and
three further mutation paths from a common seed to recover the
Steinberg parameters.

Mutating the initial seed at \((1,k)\) and \((3,k)\) defines
\(U_k,V_k\), respectively, by
\begin{align}
 Q_{1,k}U_k&=Q_{1,k-1}Q_{2,k+1}+Q_{1,k+1}Q_{2,k},
       \label{bax:a3:leaf1}\\
 Q_{3,k}V_k&=Q_{3,k-1}Q_{2,k+1}+Q_{3,k+1}Q_{2,k}.
       \label{bax:a3:leaf3}
\end{align}
The two mutations commute. The next mutation at \((2,k)\)
defines \(W_k\), with complete exchange column
\begin{equation}\label{bax:a3:quadratic}
 Q_{2,k}W_k=Q_{2,k-1}Q_{2,k+1}+U_kV_k.
\end{equation}
The letters \(U_k,V_k,W_k\) in this calculation denote scalar
cluster variables.

We label the last variable of each of the following three paths
by the Steinberg parameter it will give. In
Subsection~\ref{bax:a3:endpoints} we verify the labels by
expressing the variables as minors of \(g_k^{-1}\). The final
exchanges are
\begin{align}
 (1,k),(3,k-1),(2,k):&\qquad
 T_{1,k}Q_{2,k}=U_k+V_{k-1},\label{bax:a3:bridge1}\\
 (3,k),(1,k-1),(2,k):&\qquad
 T_{3,k}Q_{2,k}=V_k+U_{k-1},\label{bax:a3:bridge3}\\
 (1,k-1),(3,k-1),(2,k-1),(2,k):&\qquad
 T_{2,k}Q_{2,k}=Q_{2,k+1}+W_{k-1}.\label{bax:a3:bridge2}
\end{align}
Each list gives the sites in mutation order. Retaining every incident
row in matrix mutation gives the two monomials in each final exchange.
All neighbors required by the three paths lie at levels
\(k-2,\ldots,k+1\). Thus we can work in this finite window and freeze
its unmutated boundary vertices.

To combine \eqref{bax:a3:bridge1}--\eqref{bax:a3:bridge2}, we need
each auxiliary symbol to denote the same rational function on
every path where it occurs. The leaf mutations at different roots
commute before the central mutation, and the first three steps of
the last path define \(W_{k-1}\). This identifies the functions in
the common coordinate field without requiring a cluster containing
them all.

\subsubsection{Identifying the final cluster variables with Steinberg parameters}\label{bax:a3:endpoints}

Here we express the new variables in terms of the six minors
of the first two rows of \(g_k^{-1}\). These are the entries
of the highest row in the middle fundamental representation. We then identify the Steinberg parameters and
verify their lattice indices and normalizations.

In the defining representation, \eqref{bax:independent-recurrence}
reads
\[
 g_{k+1}^{-1}=g_k^{-1} C_k,\qquad
 C_k=z_2(T_{2,k})z_1(T_{1,k})z_3(T_{3,k})
 =\begin{pmatrix}
 T_{1,k}&-1&0&0\\ T_{2,k}&0&-T_{3,k}&1\\ 1&0&0&0\\0&0&1&0
 \end{pmatrix}.
\]
The inverse of \(C_k\) is
\[
 C_k^{-1}=\begin{pmatrix}
 0&0&1&0\\-1&0&T_{1,k}&0\\0&0&0&1\\0&1&-T_{2,k}&T_{3,k}
 \end{pmatrix}.
\]
For \(1\le i<j\le4\), the minor \(p_{ij}\) of \(g_k^{-1}\) has rows
\(1,2\) and columns \(i,j\). Matrix multiplication,
the principal-minor convention \eqref{eq:highest-Q-dictionary},
and the flag Pl\"ucker relations give
\begin{align}
 Q_{2,k-2}&=p_{34},&Q_{2,k-1}&=-p_{24},&Q_{2,k}&=p_{12},
       \label{bax:a3:past-coordinates}\\
 Q_{2,k+1}&=T_{2,k}p_{12}+p_{13},&U_k&=T_{1,k}p_{12}-p_{23},&
 V_k&=T_{3,k}p_{12}-p_{14}.
       \label{bax:a3:state-coordinates}
\end{align}
For example, \(Q_{1,k-1}=-(g_k^{-1})_{12}\), so expansion of
\eqref{bax:a3:leaf1} gives \(U_k=T_{1,k}p_{12}-p_{23}\).
The flag relation for the third principal minor gives the displayed
formula for \(V_k\). Substituting \(g_{k-1}^{-1}=g_k^{-1}C_{k-1}^{-1}\) also gives
\[
 U_{k-1}=p_{14},\qquad V_{k-1}=p_{23},\qquad W_{k-1}=-p_{13}.
\]
For the last identity, the Pl\"ucker equation
\(p_{12}p_{34}-p_{13}p_{24}+p_{14}p_{23}=0\)
reduces the right side of \eqref{bax:a3:quadratic} at \(k-1\)
to \(p_{13}p_{24}\). Since \(Q_{2,k-1}=-p_{24}\), this gives
\(W_{k-1}=-p_{13}\). Substitution in the three final exchanges
identifies the endpoints with the stated normalization.

The ratios \(y_{i,k}=Q_{i,k+1}/Q_{i,k}\) make the relation with
the character realization explicit. Expanding the mutation
quotients gives
\begin{align}
 T_{1,k}={}&y_{1,k}+\frac{y_{2,k}}{y_{1,k-1}}
       +\frac{y_{3,k-1}}{y_{2,k-1}}+\frac1{y_{3,k-2}},
       \label{bax:a3:char1}\\
 T_{3,k}={}&y_{3,k}+\frac{y_{2,k}}{y_{3,k-1}}
       +\frac{y_{1,k-1}}{y_{2,k-1}}+\frac1{y_{1,k-2}},
       \label{bax:a3:char3}\\
 T_{2,k}={}&y_{2,k}+\frac1{y_{2,k-2}}
 +\frac{y_{2,k-1}}{y_{1,k-2}y_{3,k-2}}
 +\frac{y_{1,k-1}}{y_{3,k-2}}
 +\frac{y_{3,k-1}}{y_{1,k-2}}
 +\frac{y_{1,k-1}y_{3,k-1}}{y_{2,k-1}}.
       \label{bax:a3:char2}
\end{align}
By Theorem~\ref{thm:characters} these functions map to the three
fundamental characters with the same labels. The calculation
above identifies the endpoints directly from the exchanges
and \eqref{bax:independent-recurrence}.

Proposition~\ref{bax:orientation-reindexing} with \(o=2\)
takes \(2\prec1\prec3\) to the chain order \(1\prec2\prec3\)
with \((\delta_1,\delta_2,\delta_3)=(1,0,0)\). The reindexing is
\[
 Q^{\mathrm{central}}_{1,k}\longmapsto Q^{\mathrm{chain}}_{1,k+1},
 \qquad Q^{\mathrm{central}}_{2,k}\longmapsto Q^{\mathrm{chain}}_{2,k},
 \qquad Q^{\mathrm{central}}_{3,k}\longmapsto Q^{\mathrm{chain}}_{3,k}.
\]
It preserves complete exchange columns. The ratios in
\eqref{eq:char-ratio} identify the corresponding Steinberg parameters,
so the equations in the chain seed use
\[
 T_{1,k}=T^{\mathrm{chain}}_{1,k+1},\qquad
 T_{2,k}=T^{\mathrm{chain}}_{2,k},\qquad
 T_{3,k}=T^{\mathrm{chain}}_{3,k}.
\]
In particular, the middle coordinate \(Q_{2,k}\) and its translates
are unchanged. We continue the elimination in the order \(2\prec1\prec3\).

\subsubsection{Elimination in the six-dimensional system and drops in order}

Here we express translation by a six-dimensional linear system and
eliminate the two auxiliary entries. We then give a determinant
criterion for the order of the scalar equation to drop under
specialization.

Translation of the first two endpoint exchanges gives
\begin{equation}\label{bax:a3:auxiliary-shift}
 U_{k+1}=T_{1,k+1}Q_{2,k+1}-V_k,\qquad
 V_{k+1}=T_{3,k+1}Q_{2,k+1}-U_k.
\end{equation}
The third endpoint exchange and the quadratic exchange at \(k-1\)
give
\[
 U_{k-1}V_{k-1}
 =T_{2,k}Q_{2,k-1}Q_{2,k}-Q_{2,k-1}Q_{2,k+1}-Q_{2,k-2}Q_{2,k}.
\]
The first two endpoint exchanges give
\(U_{k-1}=T_{3,k}Q_{2,k}-V_k\) and
\(V_{k-1}=T_{1,k}Q_{2,k}-U_k\). Expanding their product in the
preceding identity leaves \(U_kV_k\) as the only quadratic term
in the auxiliaries. The quadratic exchange at \(k\) replaces this
term by \(Q_{2,k}W_k-Q_{2,k-1}Q_{2,k+1}\). The product
\(Q_{2,k-1}Q_{2,k+1}\) now cancels from the two sides.
Substituting \(W_k=T_{2,k+1}Q_{2,k+1}-Q_{2,k+2}\) and cancelling
the common factor \(Q_{2,k}\) in the coordinate domain yields
\begin{equation}\label{bax:a3:linear}
 \begin{aligned}
 Q_{2,k+2}={}&Q_{2,k-2}-T_{2,k}Q_{2,k-1}
              +T_{1,k}T_{3,k}Q_{2,k}\\
             &+T_{2,k+1}Q_{2,k+1}-T_{3,k}U_k-T_{1,k}V_k.
 \end{aligned}
\end{equation}
This is an identity of regular functions, so the resulting equation
also holds where \(Q_{2,k}\) vanishes.

Equations~\eqref{bax:a3:auxiliary-shift} and
\eqref{bax:a3:linear} show that translation acts by a matrix
over \(K_T\) on the vector
\[
 (Q_{2,k-2},Q_{2,k-1},Q_{2,k},Q_{2,k+1},U_k,V_k)^{\mathsf T}.
\]
To eliminate \(U_k,V_k\), we collect the terms involving only
principal coordinates in \eqref{bax:a3:linear} and its next two
translates. This gives the linear forms
\begin{align}
 R_k={}&Q_{2,k+2}-T_{2,k+1}Q_{2,k+1}
       -T_{1,k}T_{3,k}Q_{2,k}\notag\\
      &+T_{2,k}Q_{2,k-1}-Q_{2,k-2},
       \label{bax:a3:R}\\
 S_k={}&R_{k+1}+2T_{1,k+1}T_{3,k+1}Q_{2,k+1},
       \label{bax:a3:S}\\
 H_k={}&R_{k+2}+2T_{1,k+2}T_{3,k+2}Q_{2,k+2}\notag\\
      &-(T_{3,k+2}T_{3,k+1}+T_{1,k+2}T_{1,k+1})Q_{2,k+1}.
       \label{bax:a3:H}
\end{align}
Using \eqref{bax:a3:auxiliary-shift} to express the translated
auxiliary variables in terms of \(U_k,V_k\), we obtain
\[
 \begin{pmatrix}R_k\\ S_k\\ H_k\end{pmatrix}
 =
 \begin{pmatrix}
  -T_{3,k}&-T_{1,k}\\
   T_{1,k+1}&T_{3,k+1}\\
  -T_{3,k+2}&-T_{1,k+2}
 \end{pmatrix}
 \binom{U_k}{V_k}.
\]
The signed two-row minors give a linear relation among the
three rows. To write it we put
\begin{equation}\label{bax:a3:coefficients}
 \Delta_k=T_{3,k}T_{3,k+1}-T_{1,k}T_{1,k+1},\qquad
 \beta_k=T_{3,k}T_{1,k+2}-T_{1,k}T_{3,k+2}.
\end{equation}
The first two rows have determinant \(-\Delta_k\).
This same determinant decides whether the first six translates,
starting at \(k-2\), are independent.

\begin{lemma}[A basis for the middle fundamental coefficient space]
\label{bax:a3:cyclic-state}
The six functions
\[
 (Q_{2,k-2},Q_{2,k-1},Q_{2,k},Q_{2,k+1},U_k,V_k),
\]
defined in
\eqref{bax:a3:past-coordinates}--\eqref{bax:a3:state-coordinates},
form a basis of the \(K_T\)-span of the \(p_{ij}\). They remain
a basis after every specialization of the Steinberg parameters.
In this ordered basis the coordinate vectors of
\(Q_{2,k-2},\ldots,Q_{2,k+3}\) have determinant \(-\Delta_k\).
\end{lemma}

The relation among the three rows eliminates both auxiliary
variables and gives the promised scalar equation.

\begin{proposition}[The middle-coordinate Baxter equation]
\label{bax:a3:scalar}
In the full coordinate ring of untwisted universal \(q\)-Wronskians
for \(SL_4\),
\begin{equation}\label{bax:a3:scalar-equation}
 \Delta_kH_k+\beta_kS_k-\Delta_{k+1}R_k=0.
\end{equation}
This is a primitive polynomial relation supported on
\(Q_{2,k-2},\ldots,Q_{2,k+4}\), with leading coefficient \(\Delta_k\)
and trailing coefficient \(\Delta_{k+1}\). Its universal scalar
order over the field of independent Steinberg parameters is six.
\end{proposition}

A \emph{shift-compatible specialization} here is a \(\C\)-algebra
homomorphism \(\varphi:S_T\to K\) to a difference field \((K,\tau)\),
whose automorphism \(\tau\) fixes \(\C\), such that
\[
 \varphi(T_{a,t+1})=\tau\bigl(\varphi(T_{a,t})\bigr)
 \qquad(a\in J,\ t\in\Z).
\]
We retain the notation \(T_{a,t}\) for the specialized parameters.

The same determinant controls the order in the full specialized
\(\bigwedge^2\)-module.

\Needspace{11\baselineskip}
\begin{corollary}[Specialized orders]
\label{bax:a3:specialization}
For a shift-compatible specialization, the minimal order of a
scalar equation valid for every initial matrix in \(SL_4\) is
determined as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \(\Delta_k\ne0\), the order is six and the equation is
\eqref{bax:a3:scalar-equation}.
\item If \(\Delta_k=0\) and \(T_{1,k}T_{3,k}\ne0\), the order
is five and the equation is
\begin{equation}\label{bax:a3:order-five}
 T_{3,k}S_k+T_{1,k+1}R_k=0.
\end{equation}
\item If \(T_{1,k}=T_{3,k}=0\), the order is four and the
equation is \(R_k=0\).
\end{enumerate}
\end{corollary}

Appendix~\ref{apx:c-examples} gives the proofs of these three results.

When \(\Delta_k=0\), vanishing of either \(T_{1,k}\) or \(T_{3,k}\)
forces the other to vanish, because the shift is an automorphism
of a field. In particular, \(T_{1,k}=T_{3,k}\ne0\) is an order-five
specialization. An isolated zero of \(\Delta_k(u)\) in an analytic
realization does not make it zero in the coefficient field and
therefore does not by itself decrease the order.

\subsection{A scalar equation for \texorpdfstring{$Q_{1,k}$}{Q(1,k)} in the automorphism-twisted \texorpdfstring{$B_2$}{B2} example}
\label{bax:b2:section}

Here we derive three \(TQ\)-relations by seven mutations in the
automorphism-twisted \(B_2\) example. We then eliminate the
auxiliary variables to obtain a scalar equation for the long-root
minor \(Q_{1,k}\) and determine when its order drops under
specialization.

The ambient group is \(SL_4\), the pinned automorphism
\(\sigma\) interchanges simple roots \(1\) and \(3\), and the
ordered orbit representatives are \((1,2)\). The long simple
root of the orbit-sum system \(B_2\) is \(\alpha_1+\alpha_3\).
We evaluate \(Q_{1,k}\) in the defining representation of the
ambient group \(SL_4\). The orbit sizes are
\((e_1,e_2)=(2,1)\), and the offsets of
\eqref{eq:principal-phases} are \((\xi_1,\xi_2)=(0,-1)\).

We seek an equation for the five translates \(Q_{1,k-2+2j}\),
\(0\le j\le4\). We run the same seven mutations twice from
the initial seed, once with starting index \(k\) and once with
starting index \(k+2\). A third path relates the two calculations.

The arrows of the principal spectral quiver are
\[
 Q_{1,k}\longrightarrow Q_{1,k-2},\qquad Q_{1,k}\longrightarrow Q_{2,k},
 \qquad Q_{2,k}\longrightarrow Q_{2,k-1},\qquad Q_{2,k}\longrightarrow Q_{1,k+2}.
\]
We start from the two exchanges of
Proposition~\ref{ex:b2-first-mutations},
\begin{equation}\label{bax:b2:initial}
 \begin{aligned}
 Q_{1,k}Q'_{1,k}&=Q_{1,k-2}Q_{2,k}+Q_{1,k+2}Q_{2,k-2},\\
 Q_{2,k}Q'_{2,k}&=Q_{2,k-1}Q_{1,k+2}+Q_{2,k+1}Q_{1,k}.
 \end{aligned}
\end{equation}

\subsubsection{Seven mutations giving three \texorpdfstring{$TQ$}{TQ}-relations}

Here we record the seven exchanges and then identify the last
three variables by comparison with the fundamental characters.

The seven successive sites
\[
 (Q_{2,k},Q_{1,k+1},Q_{2,k+1},Q_{2,k-1},Q_{1,k},Q_{1,k+2},Q_{2,k})
\]
are labeled by their variables in the initial seed. We denote
the variables created by the first four mutations by
\(Z_k,U_k,Y_k,W_k\), respectively. In particular,
\(Z_k=Q'_{2,k}\) and \(U_k=Q'_{1,k+1}\) in
\eqref{bax:b2:initial}. The last site is a return to the first,
so the final mutation acts on \(Z_k\). The exchanges are
\begin{equation}\label{bax:b2:block}
 \begin{aligned}
 Q_{2,k}Z_k&=Q_{1,k+2}Q_{2,k-1}+Q_{1,k}Q_{2,k+1},\\
 Q_{1,k+1}U_k&=Q_{1,k-1}Q_{2,k+1}+Q_{1,k+3}Q_{2,k-1},\\
 Q_{2,k+1}Y_k&=U_kQ_{1,k+2}+Z_kQ_{2,k+2},\\
 Q_{2,k-1}W_k&=Q_{2,k-2}Z_k+Q_{1,k}U_k,\\
 Q_{1,k}T_{1,k+1}&=Q_{1,k-2}+W_k,\\
 Q_{1,k+2}T_{1,k+2}&=Y_k+Q_{1,k+4},\\
 Z_kT_{2,k+1}&=W_k+Y_k.
 \end{aligned}
\end{equation}
These columns follow by matrix mutation from the displayed quiver.
After the first four steps, the final three sites have no arrows
between them, so those three mutations commute.
For two blocks starting at \(k\) and \(k+2\),
the initial variables
\[
 Q_{1,k-2},\ldots,Q_{1,k+6},\qquad Q_{2,k-2},\ldots,Q_{2,k+4}
\]
contain every initial neighbor of every mutated site. Freezing the
other sites in this window gives the same calculation as in the
infinite seed.

The endpoint labels in \eqref{bax:b2:block} are determined by
expanding the first four quotients. At a general index \(j\),
the two resulting expressions are
\begin{align}
 T_{1,j}={}&\frac{Q_{1,j+2}}{Q_{1,j}}
 +\frac{Q_{1,j-2}Q_{2,j}}{Q_{1,j}Q_{2,j-2}}
 +\frac{Q_{2,j}Q_{2,j-3}}{Q_{2,j-1}Q_{2,j-2}}
 +\frac{Q_{1,j+1}Q_{2,j-3}}{Q_{1,j-1}Q_{2,j-1}}
 +\frac{Q_{1,j-3}}{Q_{1,j-1}},\label{bax:b2:char1}\\
 T_{2,j}={}&\frac{Q_{2,j+1}}{Q_{2,j}}
 +\frac{Q_{1,j+2}Q_{2,j-1}}{Q_{1,j}Q_{2,j}}
 +\frac{Q_{1,j-2}Q_{2,j-1}}{Q_{1,j}Q_{2,j-2}}
 +\frac{Q_{2,j-3}}{Q_{2,j-2}}.\label{bax:b2:char2}
\end{align}
For example, substituting the first two exchanges into the fourth
and then the fifth gives \eqref{bax:b2:char1} at \(j=k+1\).
The sixth exchange gives the same formula at \(j=k+2\).
In the last exchange we combine the two terms containing \(U_k\)
by using
\(Q_{1,k}Q_{2,k+1}+Q_{1,k+2}Q_{2,k-1}=Q_{2,k}Z_k\).
Cancelling \(Z_k\) gives \eqref{bax:b2:char2} at \(j=k+1\).

Under \eqref{eq:char-ratio}, the leading ratios in these formulas
map to \(Y_{1,av^{-2j}}\) and \(Y_{2,av^{-2j-1}}\), respectively.
Including these leading terms, the two expressions give the
fundamental \(q\)-characters \cite{FRqchar}
\begin{align*}
 \chi_v\bigl(L(Y_{1,z})\bigr)={}&Y_{1,z}
 +\frac{Y_{2,zv}Y_{2,zv^3}}{Y_{1,zv^4}}
 +\frac{Y_{2,zv}}{Y_{2,zv^5}}
 +\frac{Y_{1,zv^2}}{Y_{2,zv^3}Y_{2,zv^5}}
 +Y_{1,zv^6}^{-1},\\
 \chi_v\bigl(L(Y_{2,z})\bigr)={}&Y_{2,z}
 +\frac{Y_{1,zv}}{Y_{2,zv^2}}
 +\frac{Y_{2,zv^4}}{Y_{1,zv^5}}
 +Y_{2,zv^6}^{-1}.
\end{align*}
For \eqref{bax:b2:char1} we set \(z=av^{-2j}\) in the first
character and for \eqref{bax:b2:char2} we set \(z=av^{-2j-1}\)
in the second, with \(a,v\) as in Theorem~\ref{thm:characters}.
Injectivity in that theorem identifies the three endpoints
with the Steinberg parameters in \eqref{bax:b2:block},
including their indices and scalar normalization.

\subsubsection{An additional exchange and the scalar equation}

Here we relate the auxiliary variables in two
translates of the seven-mutation calculation. We then use a
determinant of four translates to prove minimality and express the
scalar equation as a polynomial combination of the exchanges.
The same determinant will detect the drop in order.

Starting again from the initial seed, the three sites
\[
 (Q_{2,k},Q_{2,k+2},Q_{1,k+2})
\]
first produce \(Z_k,Z_{k+2}\) and then give
\begin{equation}\label{bax:b2:connector}
 Q_{1,k+2}T_{2,k+2}=Z_k+Z_{k+2}.
\end{equation}
The first two mutations commute. Their variables agree with the
first mutants in the blocks at \(k\) and \(k+2\), and division
of their sum by \(Q_{1,k+2}\) is
\eqref{bax:b2:char2} at \(j=k+2\). Thus this is a third path
involving the same functions as the first two paths.

\begin{lemma}[Four independent translates]
\label{bax:b2:cyclic-state}
The translates by two lattice steps
\[
 Q_{1,k},\quad Q_{1,k+2},\quad Q_{1,k+4},\quad Q_{1,k+6}
\]
are linearly independent over the field of independent Steinberg
parameters.
\end{lemma}

\Needspace{12\baselineskip}
\begin{proposition}[A Baxter equation with shift by two]
\label{bax:b2:scalar}
For the automorphism of \(SL_4\) interchanging \(1\) and \(3\),
the principal minor \(Q_{1,k}\) satisfies
\begin{equation}\label{bax:b2:scalar-equation}
 \begin{aligned}
 0={}&T_{2,k+1}Q_{1,k+6}
 +(T_{2,k+3}-T_{2,k+1}T_{1,k+4})Q_{1,k+4}\\
 &+(T_{2,k+1}T_{2,k+2}T_{2,k+3}
       -T_{2,k+1}T_{1,k+3}-T_{2,k+3}T_{1,k+2})Q_{1,k+2}\\
 &+(T_{2,k+1}-T_{2,k+3}T_{1,k+1})Q_{1,k}+T_{2,k+3}Q_{1,k-2}.
 \end{aligned}
\end{equation}
For the shift \(k\mapsto k+2\), this equation has minimal order
four over \(K_T\), and its polynomial coefficient tuple is primitive.
Identity~\eqref{bax:b2:certificate} expresses the right-hand side
as a polynomial combination of the seven final exchange relations
without any extra multiplier.
\end{proposition}

The two seven-step paths contribute three endpoint exchanges
each, and the connecting path contributes one. Moving all terms
to the left gives the seven polynomials
\begin{align*}
 E_1&=Q_{1,k}T_{1,k+1}-Q_{1,k-2}-W_k,&
 E_2&=Q_{1,k+2}T_{1,k+2}-Y_k-Q_{1,k+4},\\
 E_3&=Z_kT_{2,k+1}-W_k-Y_k,&
 E_4&=Q_{1,k+2}T_{1,k+3}-Q_{1,k}-W_{k+2},\\
 E_5&=Q_{1,k+4}T_{1,k+4}-Y_{k+2}-Q_{1,k+6},&
 E_6&=Z_{k+2}T_{2,k+3}-W_{k+2}-Y_{k+2},\\
 E_7&=Q_{1,k+2}T_{2,k+2}-Z_k-Z_{k+2}.&&
\end{align*}
The combinations \(E_1+E_2-E_3\) and \(E_4+E_5-E_6\) eliminate
the two pairs of auxiliaries \(W_k,Y_k\) and \(W_{k+2},Y_{k+2}\).
After matching the coefficients of \(Z_k\) and \(Z_{k+2}\), we
eliminate both with \(E_7\). Writing \(F_k\) for the right-hand
side of
\eqref{bax:b2:scalar-equation}, we obtain
\begin{equation}\label{bax:b2:certificate}
 F_k=-T_{2,k+3}(E_1+E_2-E_3)
     -T_{2,k+1}(E_4+E_5-E_6)+T_{2,k+1}T_{2,k+3}E_7.
\end{equation}

The seventeen recorded steps belong to three paths, each starting
at the common initial seed. The polynomial identity
\eqref{bax:b2:certificate} shows that the scalar equation remains
valid at zeros of the principal minors. Over \(K_T\) we obtain
the monic operator by dividing by the leading coefficient.

The five terms of the normalized fundamental character in
\eqref{bax:b2:char1} describe a Steinberg parameter of the
automorphism-twisted \(SL_4\) system. The order of the scalar
equation counts the independent translates of the highest-weight
matrix coefficient. Over \(K_T\) the order is four, the
dimension of the defining representation of \(SL_4\).

If \(T_{2,k}\) vanishes under a shift-compatible specialization,
every coefficient of \eqref{bax:b2:scalar-equation} vanishes.
The combination \(E_4+E_5-E_6\) used in the preceding elimination
then gives a lower-order equation directly.

\Needspace{10\baselineskip}
\begin{corollary}[Specialized orders in the twisted \(B_2\) example]
\label{bax:b2:specialization}
For a shift-compatible specialization \(S_T\to(K,\tau)\) as in
Subsection~\ref{bax:a3:section}, consider scalar equations for
\(Q_{1,k}\) in the shift \(k\mapsto k+2\) valid for every initial
group element in \(SL_4\). If \(T_{2,k}\ne0\), the minimal order
is four and \eqref{bax:b2:scalar-equation} has this order.
If \(T_{2,k}=0\), the minimal order is three and the equation is
\[
 Q_{1,k+6}-T_{1,k+4}Q_{1,k+4}-T_{1,k+3}Q_{1,k+2}+Q_{1,k}=0.
\]
\end{corollary}

Appendix~\ref{apx:c-examples} gives the determinant calculation
for Lemma~\ref{bax:b2:cyclic-state} and the proofs of
Proposition~\ref{bax:b2:scalar} and Corollary~\ref{bax:b2:specialization}.

\subsection{A rank criterion for elimination and the minimal monic operator}
\label{bax:closure}

In this subsection we give a rank criterion for eliminating
auxiliary functions from a finite system of exchange identities. We
then compare the resulting scalar operators for the same coordinate
over the same coefficient field.

A \emph{closed linear system} for \(Q_{i,k}\) consists of a column
\(U\) of \(s\) functions and matrices over \(K_T\) satisfying
\[
 (T^*)^{e_i}U=M(T)U,\qquad Q_{i,k}=\ell(T)U.
\]
Here \(T^*\) is the translation of \eqref{eq:tr-generators}.
It shifts the coefficients in the row \(\ell(T)\) as well as
the entries of \(U\). Since the shifted coefficients still
lie in \(K_T\), every forward translate by a multiple of \(e_i\)
lies in the span of the entries of \(U\). Theorem~\ref{bax:universal-order} gives
\begin{equation}\label{bax:state-lower-bound}
 s\ge N_i.
\end{equation}
For a system with finitely many lags we include the lagged
functions in the state before applying this bound. The bound
requires linear equations and a linear observable. It imposes
no such constraint on a nonlinear description of the group-valued
universal \(q\)-Wronskian.

For elimination alone we need less. We take the target column
\(Q=(Q_{i,k+je_i})_{j=0}^{N_i}\), a finite list of auxiliary
functions \(V=(V_1,\ldots,V_m)^{\mathsf T}\), and identities
obtained from the exchanges,
\begin{equation}\label{bax:linear-window}
 R_Q(T)Q+R_V(T)V=0,
 \qquad R=(R_Q\mid R_V).
\end{equation}
The matrices have entries in \(K_T\). No formula for translating
\(V\) is required. Several mutation paths may start at one seed.
We identify two auxiliary functions
on different paths only when they agree as rational functions
in the common universal coordinate field. Every exchange column
retains its frozen rows.

Eliminating the auxiliaries amounts to finding a linear combination
of rows in which their coefficients vanish. The following test
decides whether such a combination gives a nonzero relation.

\begin{proposition}[Rank criterion for eliminating the auxiliary functions]
\label{bax:closure-certificate}
For the identities \eqref{bax:linear-window}, elimination of the
auxiliary functions produces a nonzero scalar relation if and only if
\begin{equation}\label{bax:closure-rank}
 \operatorname{rank}_{K_T}R-\operatorname{rank}_{K_T}R_V=1.
\end{equation}
Equivalently, there is a row \(\Lambda\) over \(K_T\) such that
\(\Lambda R_V=0\) and \(\Lambda R_Q\ne0\). Every nonzero resulting
relation has minimal order \(N_i\), and its primitive polynomial
normalization is the tuple in
Theorem~\ref{bax:universal-order}, up to a nonzero constant.
\end{proposition}

For instance, in \eqref{bax:b2:certificate} the target column
starts at \(k-2\). The three paths supply seven identities
from which we eliminate the six functions \(W_j,Y_j,Z_j\)
for \(j=k,k+2\). We need no closed shift system for these six
functions.

The test assumes that the identities in \eqref{bax:linear-window}
have been established. To verify that the scalar equation follows
from mutations, we can record the exchanges themselves. At step
\(j\), let \(w_j\) be the variable being replaced, \(z_j\) the new
variable and \(M_{j,+},M_{j,-}\) the two monomials of the full
exchange column. Write
\[
 E_j=w_jz_j-M_{j,+}-M_{j,-}.
\]
For a proposed relation \(F=0\) obtained from \(s\) exchanges,
a polynomial identity
\begin{equation}\label{bax:exchange-certificate}
 H^rF=\sum_{j=1}^s C_jE_j,
\end{equation}
expresses \(H^rF\) in the ideal generated by the exchanges. Here
\(H\) is a product of variables inverted during the calculation,
\(r\ge0\), and the \(C_j\) are polynomials. Its image in the
universal coordinate domain gives \(F=0\), since the image of
\(H\) is nonzero. The explicit identity \eqref{bax:b2:certificate}
for the automorphism-twisted construction in type \(B_2\) has \(r=0\).

The same minimal relation has a determinant description. In a basis
of \(V_G(\omega_i)\), with \(v=v_{\omega_i}\), its coefficient columns are
\[
 c_0=v,\qquad c_{j+1}=M_i(T)\tau_{e_i}(c_j),\qquad
 C=(c_0,\ldots,c_{N_i}),
\]
where \(M_i(T)=\rho_{\omega_i}(C_{k,e_i})S_{e_i}\) is the coefficient
matrix of the semilinear shift in \eqref{allbax:semilinear-model}.  If
\(C_{\widehat j}\) omits column \(j\), then
\begin{equation}\label{bax:maximal-minors}
 \widetilde P_j=(-1)^{N_i-j}\det C_{\widehat j},\qquad
 \sum_{j=0}^{N_i}\widetilde P_jc_j=0,\qquad \widetilde P_{N_i}\ne0.
\end{equation}
Dividing the cofactors by \(\widetilde P_{N_i}\) gives the monic
operator over \(K_T\). The primitive coefficients in
\eqref{allbax:primitive-relation} are
\(P_j=\widetilde P_j/\gcd_{\ell}\widetilde P_\ell\), up to a
common nonzero constant. We can therefore recognize the operator
produced by elimination without comparing individual cofactor
expansions.

\begin{proposition}[Recognition of a scalar equation]
\label{bax:recognition}
Every operator \(P\in K_T[D;\tau_{e_i}]\) annihilating the same
universal coordinate \(Q_{i,k}\) has the form \(P=HL_i\), where
\(L_i=L_{\omega_i,k}\) is the monic operator of
Theorem~\ref{bax:universal-order}. If \(P\) is monic of order
\(N_i\), then \(P=L_i\).
\end{proposition}

The proofs of Propositions~\ref{bax:closure-certificate}
and~\ref{bax:recognition} are in Appendix~\ref{apx:c-elimination}.

The cofactors in \eqref{bax:maximal-minors} are polynomials in the
Steinberg parameters. We now give two ways to recover these
parameters. In a meromorphic realization we use matrix coefficients
of \(W\) and \(W^{-1}\). On the principal seed we use finite
mutation paths. In either case we still have to eliminate the
auxiliary functions to obtain an equation for a single minor.

\subsection{A bilinear formula for the Steinberg parameters}
\label{bax:bilinear-reconstruction}

In this subsection we first identify each Steinberg parameter as
a principal minor of the connection matrix. We then compute it
by pairing matrix coefficients of \(W(\eta u)^{-1}\) with those
of \(\sigma(W(u))\).

For fundamental weights, we abbreviate \(v_i=v_{\omega_i}\),
\(\phi_i=\phi_{\omega_i}\), and \(\rho_i=\rho_{\omega_i}\).

\begin{lemma}[A Steinberg parameter as a principal minor]
\label{bax:section-minor-lemma}
For the Steinberg product \(a_k\) of \eqref{bax:independent-recurrence} and
every \(i\in J\),
\begin{equation}\label{bax:section-minor}
 \Delta_{\omega_i,\omega_i}(a_k)=T_{i,k}.
\end{equation}
\end{lemma}

For a meromorphic specialization of the universal \(q\)-Wronskian
with data \((G,\eta,\sigma)\) in the prescribed Steinberg section, the
corresponding notation is
\begin{equation}\label{bax:analytic-section}
 A(u)=W(\eta u)^{-1}Z\sigma(W(u))
     =\prod_{i\in J}^{\longrightarrow}
          x_i(\mathcal T_i(u))\dot s_i.
\end{equation}
Since \(a_k=A_{-k-1}\), the lattice parameter is
\(T_{i,k}=\mathcal T_i(\eta^{-k-1}u)\).
For \(\sigma=\id\) we have \(\eta=q\). In general one full period
has multiplier \(\eta^d\).

We evaluate the principal minor of the product in a weight basis
\((e_\alpha)_{\alpha=1}^{N_i}\) of \(V_G(\omega_i)\) with dual basis
\((e_\alpha^*)\). The list of weights \(\mu_\alpha\) includes each
weight with its full multiplicity. Since \(Z\) is diagonal in
this basis, the pairing uses the two sets of matrix coefficients
\[
 \mathcal Q_{i,\alpha}^{\sigma}(u)
 =e_\alpha^*\bigl(\rho_i(\sigma(W(u)))v_i\bigr),\qquad
 \mathcal Q_i^{\vee,\alpha}(u)
 =\phi_i\bigl(\rho_i(W(u)^{-1})e_\alpha\bigr).
\]

\begin{proposition}[A bilinear formula for the Steinberg parameters]
\label{bax:bilinear-wronskian}
For every \(i\in J\),
\begin{equation}\label{bax:bilinear-formula}
 \mathcal T_i(u)=\sum_{\alpha=1}^{N_i}
 \mu_\alpha(Z)\,
 \mathcal Q_i^{\vee,\alpha}(\eta u)
 \mathcal Q_{i,\alpha}^{\sigma}(u).
\end{equation}
\end{proposition}

Both proofs are in Appendix~\ref{apx:c-elimination}.
The dual coefficients are regular functions of the universal
\(q\)-Wronskian because inversion on the group is regular.
The sum may involve nonextremal weights and entire multiplicity
spaces. Individual summands need not be cluster variables.
For the automorphism-twisted construction, Theorem~\ref{thm:characters}
identifies the same \(\mathcal T_i\) with the normalized fundamental
\(q\)-character on the principal chart. The pairing recovers
one Steinberg parameter. The scalar equation may involve several
translates of several parameters.

\subsection{Finite mutation paths to the Steinberg parameters}
\label{allcl:endpoints}

Here we find a finite mutation path to one translate of each
Steinberg parameter. We then use translation of the principal
seed to obtain all the required lattice indices.

A \emph{normalized mutation path for \(T_{a,0}\)} is a finite
sequence of mutations in the principal seed, with every extended
column retained, whose final variable is \(\gamma_aT_{a,0}\) for
a specified nonzero constant \(\gamma_a\).  The pinned
normalization used here has \(\gamma_a=1\).  Common translation of
the complete seed provides a path for every \(T_{a,t}\).  Paths
for different parameters may end at different seeds.

\subsubsection{Simply laced and valued seeds for the untwisted construction}

Here we recall the finite mutation sequences and compute their
lengths. We then determine the two torus weights of the
intermediate variables in the valued seeds.

For a simply laced Coxeter word \(c\), the depths
\[
 m_i=\min\{m>0:c^{-m}\omega_i=-\omega_{i^*}\}
\]
determine a strip with root-column levels \(-m_i,\ldots,1\),
whose two extreme levels are frozen.  In round \(s\), roots occur
in reverse Coxeter order, and the sites in column \(i\) are
\[
 (i,0),(i,-1),\ldots,(i,-m_i+s)
 \qquad(s\le m_i).
\]
Corollary~\ref{bax:normalized-endpoints} identifies the final
variable in that column with \(T_{i^*,0}\).  The number of mutations
is
\begin{equation}\label{allcl:ade-length}
 \sum_i\frac{m_i(m_i+1)}2
 \le\frac{\operatorname{rank}(G)h(h-1)}2.
\end{equation}
The reindexing in Proposition~\ref{bax:orientation-reindexing}
gives the same calculation for any prescribed principal orientation
and fixes every translate of the chosen principal coordinate.

For the untwisted construction in a connected fixed group of type
\(B_n,C_n,F_4\), or \(G_2\), all columns have the same depth
\(m=h_G/2\), where \(h_G\) is the Coxeter number. Each contributes
\(m+(m-1)+\cdots+1\) mutations. Thus the length is
\begin{equation}\label{allcl:folded-length}
 \frac{\operatorname{rank}(G)m(m+1)}2.
\end{equation}
By Lemma~\ref{lem:ordinary-sweep-orbit-folding} the two ambient
exchange monomials restrict separately under folding, including
the contributions of the frozen rows. Lemma~\ref{lem:ordinary-theta}
then identifies the final variable in column \(i\) with \(T_{i,0}\).
The lengths are \(84\) for \(F_4\) and \(12\) for \(G_2\).

The same calculation determines the weights of every intermediate
variable. Here the
\emph{bidegree} is the pair consisting of left-torus weight and
horizontal-torus weight.  The second entry is the negative of the
dominant degree used earlier.  For a fixed root column \(i\),
\(D_s(t)\) denotes the bidegree at \((i,-m+t)\) after round \(s\).
The identity \(c^m=-1\) holds in the four fixed-group types used in the untwisted
construction.  The initial and upper-boundary bidegrees are
\[
 D_0(t)=(c^t\omega_i,-\omega_i),\qquad
 U_j=(-c\omega_j,-\omega_j)
       =(c^{m+1}\omega_j,-\omega_j).
\]

\begin{lemma}[Bidegrees in the valued seed]
\label{lem:ordinary-sweep-degrees}
Fix a column \(i\) of the valued seed for the untwisted
construction in type \(B_n\), \(C_n\), \(F_4\) or \(G_2\). For \(0\le s,t\le m\), put \(v=\min(s,t)\) and
\(p_j(v)=[\langle c^{-v}\omega_i,\alpha_j^\vee\rangle]_+\). Then
\begin{equation}\label{allcl:intermediate-bidegrees}
 D_s(t)=\left(
 c^{\max(t-s,0)}\omega_i-c^{m-v+1}\omega_i
       +\sum_jp_j(v)c^{m+1}\omega_j,
 -\sum_jp_j(v)\omega_j\right).
\end{equation}
In particular, \(D_m(m)=(\omega_i-c\omega_i,0)\).
\end{lemma}

\subsubsection{Spectral seeds for the automorphism-twisted construction}

Here we use the character formula to find finite mutation paths
in a semi-infinite quiver. We then show that adjoining the frozen
boundary variables preserves the normalization of the character.

As in Theorem~\ref{thm:characters}, the deformation parameter \(v\)
has infinite multiplicative order. The quantum affine algebra is
untwisted, while the universal \(q\)-Wronskian carries the diagram
automorphism \(\sigma\). Sufficiently low spectral translates of
the full fundamental \(q\)-characters occur as cluster variables of
the coefficient-free semi-infinite seed for the symmetrized Cartan
matrix. The column mutations compute Kirillov--Reshetikhin
characters, including the fundamental ones. For each requested
character it suffices to perform finitely many mutations on a finite
portion of the quiver \cite[Section~2.2.3, Theorem~3.1 and
Remark~3.3]{HLKR}.

In the labels of \eqref{eq:basic-quiver}, a vertical column \(\nu\)
is specified by \(i\) and the residue of \(r\) modulo \(2d_i\).
Equivalently, \(k\) is fixed modulo \(d_i\) in
\eqref{eq:basic-assignment}. Thus in the \(B_2\) example the
long root gives two columns. We take the vertices with
\(r+d_i\le0\) and adjoin the first vertex above this cutoff in
each column as a frozen vertex, with variable \(f_\nu\)
\cite[proof of Proposition~6.1]{HLCategoryO}.

We apply the same mutations in the two seeds. Let \(x\) be the
resulting variable in the coefficient-free seed and \(y\) the
corresponding variable in the enlarged seed. Write \(F\) for
the substitution dividing each initial mutable variable by the
frozen variable in its column. Then
\begin{equation}\label{allcl:boundary-lift}
 y=F(x)\prod_\nu f_\nu^{u_\nu},
\end{equation}
where \(u_\nu\) is the degree of \(y\) in column \(\nu\).
Indeed, we give each initial variable in column \(\nu\), including
\(f_\nu\), degree \(\mathbf e_\nu\) in the free abelian group
on the columns.

To check homogeneity, take a mutable vertex \((i,r)\), so
\(r\le-d_i\). For each root \(j\), the retained vertices,
including the first frozen vertex in each column, have labels
\(s\le d_j\) of the prescribed parity. Both vertical neighbors
of \((i,r)\) are present since \(r+2d_i\le d_i\).

For \(j\sim i\) the two neighbors with label \(j\) have spectral
indices \(r-w_{ij}\) and \(r+w_{ij}\), where
\(w_{ij}=|\kappa_{ij}|=\max(d_i,d_j)\). Both are present and
belong to the same column, since
\[
 r+w_{ij}\le d_j,\qquad 2w_{ij}\in 2d_j\Z.
\]
Here \(d_j\) divides \(w_{ij}\) in each of the four families.
Thus for each incoming arrow there is an outgoing arrow to a
vertex of the same degree. The two initial exchange monomials
have equal degree at every mutable vertex.

The grading is preserved by mutation, so \(y\) is homogeneous.
Each ratio in the substitution \(F\) has degree zero, and hence
so does \(F(x)\). Setting every \(f_\nu=1\) identifies the two
calculations. Rescaling each column to make its frozen variable
one now gives \eqref{allcl:boundary-lift}.

To see that \(y\) has neither a zero nor a pole along a frozen
coordinate divisor, we set one frozen variable to zero and assign
positive real values to the other initial variables. At least one
monomial in each exchange omits the chosen frozen variable.
Inductively, the numerator of every mutation is positive and so
is the variable we divide by. Thus the mutant has a finite
nonzero value under this specialization, ruling out a common
factor of the chosen variable in the reduced Laurent numerator.

For a sufficiently low translate of a full fundamental character,
all shifted ratios lie below the frozen boundary. The two variables
in each ratio belong to the same vertical column, so the frozen
factors introduced by \(F\) cancel. Thus \(F(x)\) contains no
boundary variable. It follows that each \(u_\nu=0\), since a
nonzero exponent would force a zero or pole when \(f_\nu=0\).
Thus \(y=F(x)\) with scalar coefficient one. The injective
character correspondence of Theorem~\ref{thm:characters} identifies
this variable with \(T_{a,t}\). Translation by
\eqref{eq:tr-generators} gives every lattice index, including in
types \(F_4\) and \(G_2\).

Existence of these paths gives a terminating search in any
chosen principal convention. At stage \(R\) we enumerate the
mutation words of length at most \(R\) supported at lattice indices
in \([-R,R]\). We compare their rational endpoints exactly with
the normalized target Laurent functions from the character
correspondence. Each desired path has finite length and finite
support, so some stage includes it. Translation then supplies all
indices. For \eqref{allcl:ade-length} and \eqref{allcl:folded-length}
we already have explicit paths and lengths. In the spectral case
we can record the length of a path found by the search, though
termination gives no useful bound on the shortest path.

\subsection{A degree bound and a finite construction of the scalar equation}
\label{allcl:construction}

In this subsection we use normalized mutation paths and a degree
bound to compute the scalar coefficients by finite linear algebra.
We then express a multiple of the resulting relation as a polynomial
combination of the exchanges.

By \eqref{allbax:primitive-relation}, only the Steinberg parameters
at the \(Ne\) sites beginning at \(k\) are needed, where \(N=N_i\)
and \(e=e_i\). Once we bound the degrees of the unknown polynomial
coefficients, we can substitute Laurent expressions for these
parameters and compare finitely many monomials.

We use the split rational form of the pinned group. With
\(F_\lambda\) denoting the rational form of the summand in
\eqref{eq:basic-affine}, the decorated coordinate ring decomposes as
\[
 \mathbb Q[T_{a,t}]\otimes{}^{N_-}\mathbb Q[G]
 =\bigoplus_{\lambda\in P_+}
      \mathbb Q[T_{a,t}]\otimes F_\lambda,
 \qquad \dim F_\lambda=\dim V_G(\lambda).
\]
Restriction to the initial torus of principal minors embeds this
ring into the Laurent polynomial ring in the \(Q_{i,k}\).
The Steinberg parameters have dominant degree zero. The functions
\(Q_{i,k+je}\) all have dominant degree \(\sigma^k\omega_i\)
by \eqref{eq:horizontal-action}. We compute the degree bound in
\(V_G(\omega_i)\), the representation in which we evaluate the
minor at every site. For the given \(i,k\) we put
\begin{equation}\label{allcl:degree-data}
 \begin{gathered}
 N=\dim V_G(\omega_i),\qquad \lambda=\omega_i,\qquad
 \mathcal J=J\times\{k,k+1,\ldots,k+Ne-1\},\\
 m=|\mathcal J|=Ne|J|,\qquad
 M_\lambda=\max_{\beta\in\Phi_+}\langle\lambda,\beta^\vee\rangle,
 \qquad c=e|J|M_\lambda,\qquad
 D_*=\frac{cN(N+1)}2.
 \end{gathered}
\end{equation}
Here \(\deg P_j\) denotes total polynomial degree in the
\(T_{a,t}\). Each shift involves \(e|J|\) simple-root factors of
degree at most \(M_\lambda\) by the root-string bound. Thus the
entries of \(F_e^jv_\lambda\) have degree at most \(cj\).
Taking the determinant with column \(j\) omitted gives the
following estimate.

\begin{lemma}[Polynomial degree bound]\label{allcl:degree-bound}
The primitive scalar relation for \(Q_{i,k}\) can be chosen over
\(\mathbb Q[T_{a,t}:(a,t)\in\mathcal J]\) with
\begin{equation}\label{allcl:minor-degree}
 \deg P_j\le c\left(\frac{N(N+1)}2-j\right)\le D_*
 \qquad(0\le j\le N).
\end{equation}
\end{lemma}

Translating the paths gives a Laurent expression for each
\(T_{a,t}\) with \((a,t)\in\mathcal J\). Choose a finite list
\(x_1,\ldots,x_n\) of independent initial principal variables
containing the \(N+1\) target variables and every initial variable
used by any path, including those that cancel from its final
expression. For each multi-index
\(\alpha\in\mathbb N^{\mathcal J}\) with \(|\alpha|\le D_*\),
the functions
\begin{equation}\label{allcl:search-family}
 T(x)^\alpha Q_{i,k+je},\qquad 0\le j\le N,
\end{equation}
are known Laurent polynomials. A common monomial clears all
denominators. We form a finite matrix over \(\mathbb Q\) with
one column for each pair \((\alpha,j)\) and one row for each
monomial that occurs. A kernel vector groups naturally by \(j\),
giving the coefficients of the polynomials \(P_j(T)\).

\Needspace{9\baselineskip}
\begin{lemma}[Finite calculation of the coefficient tuple]
\label{allcl:finite-linear-search}
Given normalized finite mutation paths for the Steinberg coordinates,
exact rational linear algebra computes a nonzero tuple
\((P_0,\ldots,P_N)\) of degree at most \(D_*\) satisfying
\[
 \sum_{j=0}^N P_j(T)Q_{i,k+je}=0.
\]
Its primitive polynomial normalization has nonzero first and last
coefficients and minimal order \(N\).
\end{lemma}

To obtain an identity of the form \eqref{bax:exchange-certificate},
we record the paths in a common polynomial ring. They share the
initial variables. At step \(j\) let \(w_j\) be the variable being
replaced and \(z_j\) a fresh symbol for the new variable. Thus
\(w_j\) is either an initial variable or a symbol recorded earlier
on the same path. Two mutations at the same site in different
seeds may give different functions.

For \(s\) recorded mutations set
\(A=\mathbb Q[x_1,\ldots,x_n,z_1,\ldots,z_s]\).
Write \(M_j=M_{j,+}+M_{j,-}\) for the sum of the two exchange
monomials at step \(j\) and put
\[
 E_j=w_jz_j-M_j,\qquad
 H=\Bigl(\prod_{a=1}^n x_a\Bigr)\Bigl(\prod_{j=1}^s w_j\Bigr).
\]
Each factor of \(H\) is nonzero as a rational function of the
initial principal minors. Since \(w_j\) and \(M_j\) use only
initial variables and earlier symbols, we can eliminate the
\(z_j\) in reverse order, clearing powers of \(w_j\) at each
step. This procedure determines how large a power of \(H\) suffices
in \eqref{bax:exchange-certificate}. For an ideal
\(\mathfrak b\subseteq A\), its saturation by \(H\) is
\(\mathfrak b:H^\infty=\{F\in A:H^rF\in\mathfrak b\text{ for some }r\ge0\}\).

\begin{lemma}[Saturated ideal of the recorded exchanges]
\label{allcl:graph}
In the polynomial ring \(A\) on the initial variables and the
recorded symbols \(z_j\), evaluation replaces each \(z_j\) by
the rational function obtained at mutation \(j\). Its kernel is
\[
 (E_1,\ldots,E_s):H^\infty.
\]
For every polynomial \(F\) in this kernel, eliminating the
\(z_j\) in reverse order gives \(r\ge0\) and polynomials
\(C_1,\ldots,C_s\) such that
\begin{equation}\label{allcl:polynomial-certificate}
 H^rF=\sum_{j=1}^s C_jE_j.
\end{equation}
For nonzero \(F\) we can take
\[
 r\le (\deg F)\prod_{j=2}^s\max\{2,\deg M_j\},
\]
where all degrees are total degrees in \(A\).
\end{lemma}

Appendix~\ref{apx:c-construction} contains the proofs of
Lemmas~\ref{lem:ordinary-sweep-degrees}--\ref{allcl:graph}.
Combining the mutation paths, the degree estimate and the
elimination of the recorded variables gives the following result.

\Needspace{21\baselineskip}
\begin{theorem}[Finite construction of the fundamental Baxter equations]
\label{allcl:main}
Suppose that \(\sigma=1\) in finite simple type or that we use
one of the four automorphism-twisted constructions of
Table~\ref{tab:root-data}. Fix \(i\in J\) and a lattice site \(k\).
Put \(e=|\langle\sigma\rangle\omega_i|\) and
\(N=\dim V_G(\omega_i)\). A finite calculation by cluster mutations,
rational linear algebra and polynomial arithmetic gives the
following three results.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A scalar equation of minimal order \(N\), with a primitive
tuple of polynomial coefficients
\[
 P_0,\ldots,P_N\in\mathbb Z[T_{a,t}\mid(a,t)\in\mathcal J],
 \qquad P_0P_N\ne0,\qquad \deg P_j\le D_*,
\]
where \(\mathcal J,D_*\) are given in \eqref{allcl:degree-data}.
The equation is
\begin{equation}\label{allcl:scalar}
 \sum_{j=0}^N P_j(T)Q_{i,k+je}=0.
\end{equation}
Dividing by \(P_N\) gives the monic operator of
Theorem~\ref{bax:universal-order}.
\item A polynomial identity \eqref{allcl:polynomial-certificate}.
Here \(F\) is the left side of \eqref{allcl:scalar} with the
Steinberg parameters replaced by the final variables of their
mutation paths. The identity expresses \(H^rF\) as a polynomial
combination of the recorded exchanges.
\item A closed linear system over \(K_T\) on the \(N\) translates
\begin{equation}\label{allcl:state}
 U_k=(Q_{i,k},Q_{i,k+e},\ldots,Q_{i,k+(N-1)e})^{\mathsf T}.
\end{equation}
Every closed linear system over \(K_T\) with \(Q_{i,k}\) as a
linear observable has dimension at least \(N\).
\end{enumerate}
\end{theorem}

\begin{proof}
Subsection~\ref{allcl:endpoints} gives a finite mutation path
to each required Steinberg parameter. In the pinned normalization
the last variable on each path is the parameter itself.
Lemmas~\ref{allcl:degree-bound}
and~\ref{allcl:finite-linear-search} give the primitive tuple
over \(\mathbb Q\). We clear rational denominators and divide by
the common integer content of the coefficients.

Replacing each Steinberg parameter in \eqref{allcl:scalar} by the
symbol recorded at the end of its path gives a polynomial in
the initial variables and the recorded symbols. This polynomial
vanishes when we substitute the rational functions obtained by
mutation.
Lemma~\ref{allcl:graph} expresses a multiple by a power of \(H\)
as a polynomial combination of the recorded exchanges.
The universal coordinate ring is a domain and \(H\) has nonzero image,
so the relation follows without inverting \(H\).

In the companion matrix the ones on the superdiagonal translate
each of the first \(N-1\) entries of \(U_k\) to the next.
The last row \((-P_0/P_N,\ldots,-P_{N-1}/P_N)\) supplies the
remaining translate by \eqref{allcl:scalar}.
The lower bound \eqref{bax:state-lower-bound} proves minimality
among closed linear systems with this scalar coordinate as a
linear observable.
\end{proof}

For \(0\le s<o_i\), equation~\eqref{eq:orbit-minors} gives
\(Q_{\sigma^s(i),k}=Q_{i,k+s}\). Applying the construction at
\(k+s\) supplies the equation for every fundamental node in the orbit.

The bounds in the construction can be recorded before the linear
calculation.  If paths of lengths \(\mu_a\) are used for the base
parameters and \(\mu=\sum_a\mu_a\), all translated paths require
at most \(Ne\mu\) exchanges.  If the maximum number of initial
neighbors of a vertex is \(\Delta\), their initial supports and
the target coordinates involve at most
\[
 n\le(\Delta+1)Ne\mu+N+1
\]
initial variables. A row initially zero at every mutated site
remains zero at those sites throughout the calculation. Thus the
indicated support retains every relevant extended column.

The coefficient matrix for \eqref{allcl:search-family} has
\[
 (N+1)\binom{m+D_*}{D_*}
\]
columns. If \(E\ge1\) bounds the absolute values of all
exponents in the computed Laurent expressions for the Steinberg
parameters, then in each product the
Steinberg factors contribute exponents between \(-D_*E\) and
\(D_*E\), and the principal factor adds one to a single exponent.
Hence there are at most \((2D_*E+2)^n\) distinct monomial rows.
These finite bounds can be large. At node \(4\) of \(E_8\), for
example, the scalar order alone is \(6{,}899{,}079{,}264\).
Efficient formulas and short derivations from exchanges remain
separate questions.

\subsection{Computing the Baxter operator from the Cartan matrix\texorpdfstring{\except{toc}{\newline}}{} and a highest weight}
\label{allcoeff:construction}

In this subsection we fix the ordered set \(J\) and the automorphism
\(\sigma\). We first construct the representation matrices from
the Cartan matrix and a dominant integral weight, including the
full weight multiplicity spaces. We then compute the scalar
operator by exact arithmetic.
In fundamental degree, Proposition~\ref{bax:recognition} identifies
this operator with the one from the cluster construction.

Here \(\lambda\) is an arbitrary dominant integral weight, with
\(e=e_\lambda\) and \(N=N_\lambda\). The arithmetic construction uses the bounds
\[
 M_\lambda=\max_{\beta\in\Phi_+}
                 \langle\lambda,\beta^\vee\rangle,
 \qquad c=e|J|M_\lambda.
\]
Thus the representation construction uses the same degree bound
from root strings for every dominant weight, including weight spaces
of multiplicity greater than one.

In the following calculation \(e_i\) denotes the Chevalley
raising generator. We write \(e=e_\lambda\) for the shift length.
Our Cartan convention is
\(A_{ij}=\langle\alpha_j,\alpha_i^\vee\rangle\), so that
\[
 [e_i,f_j]=\delta_{ij}h_i,\qquad
 [h_i,e_j]=A_{ij}e_j,\qquad [h_i,f_j]=-A_{ij}f_j.
\]
The contravariant form on the highest-weight module is normalized by
\[
 (v_\lambda,v_\lambda)=1,\qquad (f_i u,v)=(u,e_i v).
\]
Its restriction to the real span of lowering words is positive
definite in the compact normalization.  In particular, the rank of
a Gram matrix equals the dimension of the span of its vectors.

Starting with the highest vector, we construct one weight space
at a time in order of increasing lowering height. At height \(m\)
and weight \(\nu\), the candidates are the vectors \(f_jv\) for
\(v\) in the basis already constructed at \(\nu+\alpha_j\).
The raising operators and Gram entries on these candidates follow
from
\begin{align}
 e_i(f_jv)&=f_j(e_iv)+\delta_{ij}
       \langle\operatorname{wt}(v),\alpha_i^\vee\rangle v,
       \label{allcoeff:raising-recursion}\\
 (f_iu,f_jv)&=(u,f_j(e_iv))+
       \delta_{ij}\langle\operatorname{wt}(v),\alpha_i^\vee\rangle(u,v).
       \label{allcoeff:gram-recursion}
\end{align}
The right sides involve only earlier heights, and every entry is
rational. A maximal independent set \(\mathcal I\) of columns of the
Gram matrix \(\mathsf G\) selects a basis among the candidates.
Positivity makes the principal submatrix
\(\mathsf G_{\mathcal I,\mathcal I}\) invertible. The matrix
\(\mathsf G_{\mathcal I,\mathcal I}^{-1}\mathsf G_{\mathcal I,*}\)
then expresses every candidate in that basis.

\begin{lemma}[Finite construction of the highest-weight module]
\label{allcoeff:representation}
The Cartan matrix and a dominant integral weight \(\lambda\) determine
an exact finite algorithm constructing a rational basis of
\(V_G(\lambda)\), the matrices of every \(e_i,f_i,h_i\), and a
lowering word for each basis vector.  The construction includes all
weight multiplicity spaces.
\end{lemma}

Write \(\mathsf E_i,\mathsf F_i\) for the matrices of \(e_i,f_i\), respectively.
The pinned simple-root factors have matrices
\begin{equation}\label{allcoeff:pinned-factors}
 Z_i(t)=\exp(t\mathsf E_i)\exp(\mathsf F_i)\exp(-\mathsf E_i)\exp(\mathsf F_i).
\end{equation}
Every exponential is finite, because
\(\mathsf E_i^{M_\lambda+1}=\mathsf F_i^{M_\lambda+1}=0\).
The reflection in its rank-one fundamental block is
\(\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\),
in agreement with the pinning used to define $z_a(t)$.

The stored lowering words also give the columns of the normalized
intertwiner \(S_e\). For each basis vector, we replace every index
in its word by its \(\sigma^e\)-image and evaluate the new word
on \(v_\lambda\). The equality \(\sigma^e\lambda=\lambda\) ensures
that this prescription is well defined on the module. It gives
\[
 S_e\mathsf E_i=\mathsf E_{\sigma^e i}S_e,\qquad
 S_e\mathsf F_i=\mathsf F_{\sigma^e i}S_e,\qquad S_ev_\lambda=v_\lambda.
\]
The linear factor \(B_k\) of \(F_e=B_k\tau_e\) in
\eqref{allbax:semilinear-model} is therefore
\begin{equation}\label{allcoeff:stride-matrix}
 B_k=\rho_\lambda\bigl(a_k\sigma(a_{k+1})\cdots
          \sigma^{e-1}(a_{k+e-1})\bigr)S_e.
\end{equation}
Each factor on the right is evaluated with the constructed rational
matrices. The columns \(d_j=F_e^jv_\lambda\) are
\[
 d_0=v_\lambda,\qquad
 d_j=B_kB_{k+e}\cdots B_{k+(j-1)e}v_\lambda.
\]

\begin{lemma}[A finite specialization with nonzero determinant]
\label{allcoeff:witness}
For \(N=\dim V_G(\lambda)\),
\[
 \Delta=\det(d_0,\ldots,d_{N-1})
\]
is a nonzero polynomial of degree at most \(D_0=cN(N-1)/2\)
with rational coefficients.  A nonzero value occurs on the finite grid
\(\{0,1,\ldots,D_0\}^{m}\), where \(m\) is the number of Steinberg
parameters occurring in these columns.
\end{lemma}

We choose pivots at a specialization where \(\Delta\ne0\).
These pivots remain nonzero as rational functions, so we can use
the same positions to solve the symbolic system with columns
\(d_0,\ldots,d_{N-1}\) and right side \(-d_N\).

\begin{proposition}[Finite arithmetic construction of scalar coefficients]
\label{allcoeff:operator-construction}
For every dominant weight, a finite exact algorithm constructs the
monic universal scalar operator using rational constants, Steinberg
parameters, addition, multiplication, and inversion.  It also
records the row operations and back substitutions that verify its
column identity. Polynomial numerator--denominator
pairs and the primitive polynomial coefficient tuple are computable
by finite exact arithmetic.
\end{proposition}

Appendix~\ref{apx:c-arithmetic} gives the proofs. Starting from
the Cartan matrix requires no precomputed table of representation
matrices, although the grid and the expanded coefficients can
be large.
The matrix calculation derives the scalar identity from
\eqref{bax:independent-recurrence}. In fundamental degree,
Theorem~\ref{allcl:main} derives the same identity from a finite
family of mutations. Short formulas and compact auxiliary
systems, of the kind displayed in the two examples, require further
information about the individual representation.

\addtocontents{toc}{\protect\Needspace{48pt}}
\part{The differential limit and cluster coordinates on oper jets}

In this part we specify the families of universal $q$-Wronskians and
the normalizations for which the differential limit gives Wronskians
and opers. We then construct cluster coordinates on local oper jets.

In Section~\ref{sec:baxter-operators} the Steinberg parameters at
different lattice sites were independent. To pass to a differential
equation we now relate the sites by sampling a single family
that depends regularly on the step. As the sampling points
coalesce, divided differences of the columns retain the derivatives
that distinguish them.

The choice of basis matters in taking this limit. Even in \(SL_2\)
the Steinberg matrix
\(\left(\begin{smallmatrix}\theta&-1\\1&0\end{smallmatrix}\right)\)
cannot tend to the identity for any choice of \(\theta\).
We therefore specify the normalization in which we take the limit.
For a scalar equation we use the basis of divided differences.
For a first-order system we start in a gauge in which the connection
matrix tends to the identity.

A finite jet records the value of a coefficient and finitely many
derivatives at a point. The full jet algebra retains derivatives of
every order. We construct cluster coordinates on this algebra
directly from the differential oper. To lift them to sampled data,
we work with families regular in the specified gauge.

In rank one we also determine how to rescale the bracket of the
sampled minors to obtain a regular bracket on two jet coordinates.
We describe the Drinfeld--Sokolov Poisson vertex bracket on the
full jet algebra separately.

\section{Coalescing shifts and differential Wronskians}\label{sec:dif-confluence}

In this section we use divided differences to pass from regularly
sampled universal $q$-Wronskians to differential Wronskians. We then
derive the differential minor identities and normalize the limiting
connection.

We write \(z\) for the multiplicative coordinate and \(u=\log z\)
for a local additive coordinate. From now on \(D=\partial_u\)
denotes the derivation. The elementary shift \(E=e^{\epsilon D}\)
translates \(u\) by \(\epsilon\). Its multiplier is \(q=e^\epsilon\)
in the untwisted case. For a diagram automorphism of order \(d\)
we write \(\eta=e^\epsilon\) and \(q=\eta^d\), the multiplier
for a full period.

We work over \(K[[\epsilon]]\), where \(K\) is a differential
field of characteristic zero containing \(\mathbb C\), and
\(D\epsilon=0\).
We may also work over the ring of a formal disk wherever the
indicated determinants are units. This is a local model. Global
conditions such as prescribed monodromy impose further equations.

For these formal \(\epsilon\)-families, regularity means that no
negative powers of \(\epsilon\) occur. The generic fiber is obtained
by inverting \(\epsilon\), and the special fiber by reducing modulo
\(\epsilon\). A determinant over \(K[[\epsilon]]\) is a unit exactly
when its reduction is nonzero in \(K\). Over a formal disk, its
reduction must instead be a unit in the disk ring.

We start with a family regular in this normalization. Whether
one can obtain it from the original discrete matrices
in \eqref{eq:highest-frame} is a separate question.

\subsection{From sampled columns to a scalar oper}

In this subsection we determine the powers of the step that divide
the determinants of coalescing columns. We then use divided
differences to obtain a regular Wronskian matrix and read off the
limiting scalar oper coefficients.

Let \(s_\epsilon\) be a regular column of length \(N\). We obtain
the next column by applying \(E\) and multiplying by
\(Z_\epsilon^{-1}\), where \(Z_\epsilon\) has determinant one
and \(Z_\epsilon=1+\epsilon Z+O(\epsilon^2)\). Here and below
\(Z\) denotes the infinitesimal twist, written \(Z^{(1)}\) in
the introduction. It lies in the Lie algebra, and in the Cartan
case \(Z\in\mathfrak h\). The operator \(T=Z_\epsilon^{-1}E\)
is semilinear, so \(T(gs)=E(g)Ts\) for a scalar \(g\).
The divided difference and its limit are
\[
 \delta_\epsilon=(T-1)/\epsilon,\qquad \nabla=D-Z .
\]
Since \(T=1+\epsilon\nabla+O(\epsilon^2)\), the operator
\(\delta_\epsilon\) preserves regular columns and reduces to
\(\nabla\) at \(\epsilon=0\). This argument uses the assumption
that the twist tends to the identity.

\begin{lemma}\label{lem:dif-columns}
The change from consecutive samples to derivative columns is
triangular. For \(1\leq k\leq N\) it gives
\begin{equation}\label{eq:dif-wedge}
 \epsilon^{-\binom{k}{2}}\bigwedge_{j=0}^{k-1}T^js_\epsilon
   =\bigwedge_{j=0}^{k-1}\delta_\epsilon^j s_\epsilon
   \ \longrightarrow\ \bigwedge_{j=0}^{k-1}\nabla^j s_0 .
\end{equation}
For \(k\) distinct constants \(\alpha_0,\ldots,\alpha_{k-1}\), the
wedge of the columns \(e^{\alpha_j\epsilon D}s_\epsilon\), formed without a Cartan twist,
has, after the same division, reduction
\[
 \frac{\prod_{i<j}(\alpha_j-\alpha_i)}{\prod_{j=0}^{k-1} j!}
       \bigwedge_{j=0}^{k-1}D^js_0 .
\]
\end{lemma}

\begin{proof}
Replacing \(T^js_\epsilon\) by \((T-1)^j s_\epsilon\) adds only
a linear combination of earlier columns and preserves the wedge.
Dividing column \(j\) by \(\epsilon^j\) then divides the wedge
by exactly \(\epsilon^{0+1+\cdots+(k-1)}\), giving
\eqref{eq:dif-wedge}. For general sampling positions, the first
\(j+1\) samples define the operator
\begin{equation}\label{eq:dif-newton}
 B_j=\frac{j!}{\epsilon^j}
   \sum_{\nu=0}^{j}
   \frac{e^{\alpha_\nu\epsilon D}}
        {\prod_{0\leq h\leq j,\ h\neq\nu}(\alpha_\nu-\alpha_h)} .
\end{equation}
The weights in the sum in \eqref{eq:dif-newton} are the leading
coefficients of the Lagrange basis polynomials. The weighted sum
of the values of \(x^m\) therefore extracts its \(x^j\)-coefficient
for \(m\le j\), giving zero for \(m<j\) and one for \(m=j\).
The Taylor expansion of the translations now gives
\(B_j=D^j+O(\epsilon)\) on regular series.
The coefficient of the last sample is
\(j!\epsilon^{-j}/\prod_{h<j}(\alpha_j-\alpha_h)\). The product
of these diagonal entries is the determinant of the change to
divided differences. Passing back to the original wedge gives
the stated Vandermonde factor.
\end{proof}

For untwisted samples \(q^a t^b z\) with \(q=e^\epsilon\) and
\(t=e^{\beta\epsilon}\), the
positions are \(a+\beta b\). Coincident positions on this line
give identical samples and a vanishing Vandermonde determinant.

Where the limiting \(N\)-fold wedge is a unit, the first \(k\)
divided-difference columns extend to a regular basis. Their span
is therefore a direct summand. It is the saturation of the
corresponding forward span with respect to $\epsilon$, since the
two spans agree after inverting $\epsilon$. In other words, a
regular vector belongs to the divided-difference span precisely
when some power of $\epsilon$ times it belongs to the forward
span. Reduction gives the successive osculating spaces spanned
by $s_0,\nabla s_0,\ldots$.

Section~\ref{sec:baxter-operators} follows one matrix coefficient
as the initial matrix varies. Here we follow a column \(s_\epsilon\)
and seek a relation with scalar coefficients that holds in every
row at once. The condition on the limiting Wronskian ensures
that the first \(N\) divided differences form a basis.

\Needspace{17\baselineskip}
\begin{proposition}[The scalar relation in divided differences]\label{prop:dif-scalar}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{Consecutive samples.}
If \(\det(s_0,\nabla s_0,\ldots,\nabla^{N-1}s_0)\) is a unit,
the unique monic scalar relation \(P_\epsilon(T)s_\epsilon=0\)
of order \(N\), written with coefficients on the left, satisfies
\[
 \begin{aligned}
 \epsilon^{-N}P_\epsilon(T)&=
 \delta_\epsilon^N+\sum_{j=0}^{N-1} b_{j,\epsilon}\delta_\epsilon^j,\\
 \left(\nabla^N+\sum_{j=0}^{N-1}b_{j,0}\nabla^j\right)s_0&=0
 \end{aligned}
\]
with all \(b_{j,\epsilon}\) regular.
\item \textup{Distinct sampling positions.}
Let \(\alpha_0,\ldots,\alpha_N\) be distinct constants and take
\(Z_\epsilon=1\). If \(\det(s_0,Ds_0,\ldots,D^{N-1}s_0)\) is a unit,
there are unique regular coefficients \(b_{j,\epsilon}\) such that
\[
 \left(B_N+\sum_{j<N} b_{j,\epsilon}B_j\right)s_\epsilon=0,
\]
where \(B_j\) is given by \eqref{eq:dif-newton}. Reduction gives
the same differential relation with \(\nabla=D\).
\end{enumerate}
\end{proposition}

\begin{proof}
The divided-difference matrix
\(F_\epsilon=(\delta_\epsilon^j s_\epsilon)_{0\leq j<N}\) has unit
determinant by Lemma~\ref{lem:dif-columns}. We take \(b_{j,\epsilon}\)
to be the coordinates of \(-\delta_\epsilon^N s_\epsilon\) in
this basis. They are regular by Cramer's rule, which gives the
numerator of \(-b_{j,\epsilon}\) by replacing column \(j\) with
\(\delta_\epsilon^N s_\epsilon\). Multiplication by \(\epsilon^N\)
makes the relation monic in \(T\). The forward columns are
independent over \(K((\epsilon))\), proving uniqueness.

For arbitrary sampling positions we use \(B_j s_\epsilon\) as the
basis columns and \(B_N s_\epsilon\) as the final column. The
coefficient \(N!\epsilon^{-N}/\prod_{h<N}(\alpha_N-\alpha_h)\)
of the last shift in \(B_N\) is now the factor multiplying the
monic combination of sampled shifts. Reduction gives the stated
differential operator in each case.
\end{proof}

We return to consecutive samples to normalize the determinant.

\begin{lemma}\label{lem:dif-unit-det}
In case \textup{(i)} of Proposition~\ref{prop:dif-scalar}, write
\(F_\epsilon=(s_\epsilon,\delta_\epsilon s_\epsilon,\ldots,
\delta_\epsilon^{N-1}s_\epsilon)\).
After a local choice of an \(N\)th root of the inverse limiting
determinant, there is a unique scalar normalization of \(s_\epsilon\)
with that leading scalar and \(\det F_\epsilon=1\). It gives
\(b_{N-1,0}=0\) and the coefficient of \(T^0\) in \(P_\epsilon(T)\)
is \((-1)^N\).
\end{lemma}
\begin{proof}
For $w=\det F_\epsilon$, semilinearity and \eqref{eq:dif-wedge} show that
multiplying \(s_\epsilon\) by \(g\) multiplies \(w\) by
\(\prod_{j=0}^{N-1}E^j(g)\). With the chosen \(g_0=w_0^{-1/N}\),
the parametrization $g=g_0\exp\phi$ gives
\[
 (1+E+\cdots+E^{N-1})\phi
   =-\log\left(w\prod_{j=0}^{N-1} E^j(g_0)\right).
\]
After the local extension for \(g_0\), the right side lies in
\(\epsilon K[[\epsilon]]\). The operator on the left is
\(N+O(\epsilon)\), so it has a unique formal inverse and determines
\(\phi\) with zero constant term.

The normalized forward determinant is the constant
\(\epsilon^{\binom N2}\). Applying \(T\) to every column preserves
it because \(\det Z_\epsilon=1\). In the expansion of the last
shifted column, only the coefficient of the first original column
contributes to the determinant. Moving this column back to the
first position gives the determinant ratio \((-1)^N\) times the
constant coefficient of \(P_\epsilon\). At \(\epsilon=0\) we have
\(D\det F_0=(\operatorname{tr} Z-b_{N-1,0})\det F_0\).
Since \(\operatorname{tr} Z=0\) and \(\det F_0=1\), the coefficient
\(b_{N-1,0}\) vanishes.
\end{proof}

The column calculation also gives a differential Pl\"ucker
identity. For a diagonal infinitesimal twist \(Z\), row \(j\)
carries \(D+\gamma_j\) with \(\gamma_j=-Z_{jj}\).
The identity holds for arbitrary \(\gamma_j\in K\).
Given scalar functions \(s_j\), let \(W_J\) be the determinant
with ordered row list \(J\) and columns \(0,\ldots,|J|-1\). Its entry in row
$j$ and column $d$ is \((D+\gamma_j)^d s_j\), and
$W_\varnothing=1$. For distinct $a,b$ outside $I$, concatenation
specifies the row order. The \textbf{differential Pl\"ucker
identity} is
\begin{equation}\label{eq:dif-plucker}
 W_{Ia}(D+\gamma_b)W_{Ib}
 -W_{Ib}(D+\gamma_a)W_{Ia}=W_I W_{Iab}.
\end{equation}
This identity appears in \cite[Lemma~3.12]{dZoo}. Applying
$D+\sum_{j\in J}\gamma_j$ to $W_J$ advances one derivative
column at a time. Indeed the added scalar cancels the sum of
the row corrections that arise when we replace $D$ in row $j$
by $D+\gamma_j$. Advancing any column except the last duplicates
its successor. The two-row, two-column Desnanot--Jacobi identity
for $W_{Iab}$, with deletions in the last two rows and columns,
now gives \eqref{eq:dif-plucker}. The common twist from \(I\)
cancels between the two products.

For constant \(\gamma_j\) we can also derive the formula from
the difference identity. Set
\[
 C_J=\det\bigl((e^{\epsilon\gamma_j}E)^a s_j\bigr)_
                  {j\in J,\,0\le a<|J|},\qquad
 C_J^+=e^{\epsilon\sum_{j\in J}\gamma_j}E(C_J).
\]
The triangular change of columns in \eqref{eq:dif-wedge} applies
to each row set without a determinant condition on its twist.
The discrete identity is
\(C_{Ia}C_{Ib}^+-C_{Ib}C_{Ia}^+=C_I^+ C_{Iab}\).
For $k=|I|+1$, the factors on the right have sizes $k-1$ and
$k+1$, so \eqref{eq:dif-wedge} gives a combined power
$\epsilon^{k(k-1)+1}$. Each product on the left has two factors
of size $k$. Their leading terms cancel, supplying the extra
power of $\epsilon$. Division and reduction leave precisely the
first derivatives and twists in the differential identity.

\subsection{The oper condition and differential identities for generalized minors}

In this subsection we use the fundamental representations to
extend the first-order calculation to a general pinned group.
We express the shifted columns in the original basis and
determine the coefficients of the negative simple root vectors
in the first-order term of the resulting matrix. We then derive
differential identities between generalized minors.

We first take \(\sigma=1\). Let \(\mathcal W_\epsilon\) be a
regular \(G\)-valued family and \(Z_\epsilon\in G(K[[\epsilon]])\)
a twist with expansion \(1+\epsilon Z+O(\epsilon^2)\). The forward
matrix of \eqref{eq:difference-frame} is
\(A_{\mathrm{forward}}=E(\mathcal W_\epsilon)^{-1}Z_\epsilon
\mathcal W_\epsilon\). To express the shifted columns in the
original basis we use its inverse. Thus
\(T(\mathcal W_\epsilon)=\mathcal W_\epsilon A_\epsilon\), where
\[
 A_\epsilon=\mathcal W_\epsilon^{-1} Z_\epsilon^{-1}
                E(\mathcal W_\epsilon)=1+\epsilon L+O(\epsilon^2),
 \qquad
 L=\mathcal W_0^{-1}(D\mathcal W_0-Z\mathcal W_0).
\]
The first variation of \(\mathcal W_\epsilon\) cancels against
that of its inverse. As differential operators we have
\(\mathcal W_0^{-1}(D-Z)\mathcal W_0=D+L\).
Inverting the forward matrix reverses its Coxeter word, replacing
the cell for \(c\) by that for \(c^{-1}\), and changes the sign
of its first-order coefficient.

Let \(f_i\) be the pinned negative simple root vectors for \(B_+\).
An \textbf{oper flag} in this convention has a trivialization in
which \(L=b+\sum_i\lambda_i f_i\), with \(b\in\mathfrak b_+\) and
every simple coefficient \(\lambda_i\) a unit. We call this unit
condition transversality.

\Needspace{13\baselineskip}
\begin{proposition}\label{prop:dif-coxeter}
Let $A_\epsilon=1+O(\epsilon)$ be a regular $G$-valued family
lying generically in $B_+\dot c'B_+$ for the Coxeter word
$c'=s_{i_1}\cdots s_{i_r}$. Then $A_\epsilon$ has a unique
factorization
\[
 A_\epsilon=
   \left(\prod_{\nu=1}^r\exp(\epsilon a_{i_\nu}f_{i_\nu})\right)
   b_\epsilon,\qquad
 a_i\in K[[\epsilon]],\quad b_\epsilon\in B_+(K[[\epsilon]]),\ b_0=1.
\]
Over \(K\) its first-order connection is a differential oper
exactly when every \(a_i(0)\) is nonzero. Over the formal disk
each \(a_i(0)\) must be a unit in the disk ring.
Conversely, for every transverse coefficient \(b+\sum_i\lambda_i f_i\)
with \(b\in\mathfrak b_+\), there exists such a family of connection
matrices in the prescribed generic cell having this first-order
coefficient.
\end{proposition}

\begin{proof}
The Gauss chart containing the identity has coordinates in
\(N_-\times B_+\). In the \(N_-\)-chart of the flag variety, the
ordered product of the specified negative simple root groups
maps affine \(r\)-space into the Schubert variety for \(c'\).
Indeed, when all parameters are nonzero, length additivity of
the Bruhat product puts the image in the open cell. The assertion
for all parameters follows by closedness of the Schubert variety.

Abelianization \(N_-\to N_-/[N_-,N_-]\) recovers exactly the
simple-root parameters. The product map is therefore a section
of an affine morphism and hence a closed immersion. Its image has
dimension \(r\), equal to the dimension of the irreducible
intersection of the Schubert variety with the chart, so it fills
that intersection. We use the Coxeter cell and pinning conventions
of \cite{FKSZ,KZ}.

The Gauss factors of \(A_\epsilon\) are regular since the defining
denominators are units at the identity. The equations of the closed
image hold in the fraction field and hence in the power series ring.
The unique lower parameters vanish at zero and therefore have
the form \(\epsilon a_i\). The coefficient of \(\epsilon\) is
\(\sum_i a_i(0)f_i+[\epsilon]b_\epsilon\). With the representatives
\(\dot s_i\) used in \eqref{eq:section-minors}, we have
\(\dot s_i v_i=f_i v_i\). We can therefore recover the
simple-root parameter from the ratio
\[
 \epsilon a_i
   =\frac{\dot{\Delta}_{s_i\omega_i,\omega_i}(A_\epsilon)}
           {\dot{\Delta}_{\omega_i,\omega_i}(A_\epsilon)}.
\]
The upper triangular factor acts on \(v_i\) by the same scalar
in numerator and denominator. To lower the weight by precisely
\(\alpha_i\), only the linear term of the unique \(i\)th simple
factor can contribute. Hence vanishing of the ratio to order
two or higher destroys transversality even if the generic
Bruhat position is correct. Conversely, taking \(a_i=\lambda_i\)
and \(b_\epsilon=\exp(\epsilon b)\) realizes the prescribed
first-order coefficient.
\end{proof}

The forward Miura factors of \eqref{eq:elementary} illustrate the
change of normalization. In the untwisted case their ordered
product acts on the left of a horizontal column. Write
\(P_i(t_i)\) with \(t_i=1+\epsilon h_i+O(\epsilon^2)\).
Conjugation by \(\rho^\vee(\epsilon^{-1})\) in the adjoint
group rescales each \(f_i\) by \(\epsilon\), turning the
lower-left entry \(1\) of \(P_i(t_i)\) into \(\epsilon\).
In this basis we obtain
\[
 A_{\mathrm{forward}}=1+\epsilon L_{\mathrm{forward}}+O(\epsilon^2),
 \qquad L_{\mathrm{forward}}=\sum_i(f_i+h_i\alpha_i^\vee).
\]
The differential connection in this basis is
\(D-L_{\mathrm{forward}}\). Since \(A_\epsilon=A_{\mathrm{forward}}^{-1}\),
the coefficient of \(\epsilon\) in \(A_\epsilon\) is
\(L=-L_{\mathrm{forward}}\). A constant adjoint torus gauge with
\(\alpha_i(t)=-1\) for each \(i\) converts the simple coefficients
\(-1\) of \(L\) to the positive normalization used below.

In the automorphism-twisted chart the forward matrix contains
one such factor for each orbit \(O\), with representative \(i_O\).
For a \(G\)-valued solution \(Y\) the forward equation is
\(EY=A_{\mathrm{forward}}\sigma(Y)\). Here \(\sigma\) acts on
\(G\), while \(E\) translates the argument. After
\(d=\operatorname{ord}(\sigma)\) steps the automorphism disappears
and the multiplier is \(q=\eta^d\). We have \(E^dY=A^{[d]}Y\), where
\[
 A^{[d]}=E^{d-1}(A_{\mathrm{forward}})\,
          \sigma(E^{d-2}(A_{\mathrm{forward}}))\cdots
          \sigma^{d-1}(A_{\mathrm{forward}}).
\]
The product follows by induction from \(E\sigma=\sigma E\).
Since \(E^j=1+O(\epsilon)\) and \(A_{\mathrm{forward}}=1+\epsilon
L_{\mathrm{forward}}+O(\epsilon^2)\), the first-order coefficient
is \(\sum_{k=0}^{d-1}\sigma^k L_{\mathrm{forward}}\).
Each member of an orbit \(O\) occurs \(d/|O|\) times. Dividing
by the total step \(d\epsilon\) therefore gives the average
\[
 \sum_O\frac1{|O|}\sum_{i\in O}
       (f_i+h_{i_O}\alpha_i^\vee)\ \in\ \mathfrak g^\sigma .
\]
For each orbit \(O\), the sum \(f_O=\sum_{i\in O}f_i\) is the
negative simple root vector of \(\mathfrak g^\sigma\) for the
induced pinning, since distinct vertices of \(O\) are nonadjacent.
Its coefficient in the average is \(1/|O|\). The differential
connection is \(D\) minus this average, so every simple lowering
coefficient \(-1/|O|\) is a unit and the oper flag is transverse.

In type \(A_5\), with the involution reversing the Dynkin diagram,
the lowering term in the average is
\((f_1+f_5)/2+(f_2+f_4)/2+f_3\). The orbit sums are the three
pinned lowering directions of the fixed \(C_3\) algebra. The orbit
of the central vertex has size one, which explains its coefficient
in the average.

We now work with a differential oper for a pinned group \(G\).
This can also be the fixed group obtained by the preceding period
calculation. Write \(\mathcal W\) for a solution matrix, taking
\(\mathcal W=\mathcal W_0\) when it comes from a regular family.
What does the oper condition imply for two neighboring extremal
minors of a highest-weight column?

For the pinned highest vector \(v_i\in V(\omega_i)\), the weight
functionals $\ell_i^+,\ell_i^-$ are normalized on $v_i,f_i v_i$,
respectively.  A fixed Weyl lift $\dot w$ defines
\[
 P_{w,i}=\ell_i^+(\dot w^{-1}\mathcal W v_i),\qquad
 R_{w,i}=\ell_i^-(\dot w^{-1}\mathcal W v_i).
\]
These are fundamental extremal minors. In the second expression we use
the lift \(\dot w\dot s_i\) for the second row. This convention fixes the
sign independently of length additivity.  The Cartan convention is
\(C_{ji}=\langle\alpha_j^\vee,\alpha_i\rangle\).

\Needspace{10\baselineskip}
\begin{proposition}[The differential minor identity]\label{prop:dif-qq}
Suppose that
\[
 \mathcal W^{-1}(D-Z)\mathcal W=D+b+\sum_j\lambda_j f_j,
 \qquad b\in\mathfrak b_+(K),\quad \lambda_j\in K,
\]
where \(Z\in\mathfrak h\) is constant. For every Weyl group
element \(w\) and simple root \(i\), the two extremal coefficients
of \(\mathcal Wv_i\) defined above satisfy
\begin{equation}\label{eq:dif-qq}
 P_{w,i}D R_{w,i}-R_{w,i}D P_{w,i}
     +(w\alpha_i)(Z)P_{w,i}R_{w,i}
   =\lambda_i\prod_{j\ne i} P_{w,j}^{-C_{ji}} .
\end{equation}
\end{proposition}

\begin{proof}
In the equation for \(\mathcal Wv_i\), every \(f_j\) with
\(j\ne i\) kills the highest vector, and \(b\) acts on it by
the scalar obtained by evaluating \(\omega_i\) on the Cartan
component of \(b\). The operators on the two extremal rows are
\(D-(w\omega_i)(Z)\) and \(D-(ws_i\omega_i)(Z)\), respectively.
Antisymmetrizing cancels the common scalar from \(b\). The
difference of the two row weights is \(w\alpha_i\), which gives
the twist term on the left of \eqref{eq:dif-qq}.

The right side is \(\lambda_i\) times the coefficient of
\(v_i\wedge f_i v_i\) in
\((\dot w^{-1}\mathcal W)(v_i\wedge f_i v_i)\). The wedge is a
highest-weight vector. Indeed, \(e_j f_i v_i=0\) for \(j\ne i\),
and \(e_i f_i v_i\) is a multiple of \(v_i\), so raising kills
the wedge in either case. Its weight is
\(2\omega_i-\alpha_i=\sum_{j\ne i}(-C_{ji})\omega_j\).
The highest line in a tensor product shows that normalized
highest-weight coefficients multiply under addition of dominant
weights. Their value at \(1\) is one. This gives the exponents
and the constant in \eqref{eq:dif-qq}.
\end{proof}

The proof uses no division by \(\lambda_i\). Transversality
is needed for the oper interpretation. For \(w=1\),
\eqref{eq:dif-qq} is the differential \(qq\)-equation. Its Weyl
translates give the full collection discussed in
\cite[\S\S\,3,5]{dZeitlin} and \cite{dBSZ}. The construction
of superopers on supercurves \cite{SuperCurves} leads to
analogous $qq$-systems for Lie superalgebras \cite{SuperRevisited}.

We can also see the differential identity directly in a minor
of two consecutive columns.

\Needspace{9\baselineskip}
\begin{corollary}\label{cor:dif-qq-transport}
Let \(\mathcal W_\epsilon\) be a regular family with
\(Z_\epsilon=e^{\epsilon Z}\) for a constant \(Z\in\mathfrak h\)
and \(A_\epsilon=\mathcal W_\epsilon^{-1}Z_\epsilon^{-1}
E(\mathcal W_\epsilon)\) as in Proposition~\ref{prop:dif-coxeter}.
In \(V(\omega_i)\) consider the two columns
\[
 \mathcal W_\epsilon v_i,\qquad Z_\epsilon^{-1}E(\mathcal W_\epsilon)v_i .
\]
Their determinant on the two rows defining \(P_{w,i}\) and
\(R_{w,i}\), divided by \(\epsilon\) and reduced modulo
\(\epsilon\), gives \eqref{eq:dif-qq} for \(\mathcal W_0\)
with \(\lambda_i=a_i(0)\).
\end{corollary}
\begin{proof}
The scalars $P_\epsilon,R_\epsilon$ are the two row coefficients of
\(\mathcal W_\epsilon v_i\). For the covariantly shifted column,
the coefficients are
\(e^{-\epsilon(w\omega_i)(Z)}E(P_\epsilon)\) and
\(e^{-\epsilon(ws_i\omega_i)(Z)}E(R_\epsilon)\).
The two-column determinant is
\[
 P_\epsilon e^{-\epsilon(ws_i\omega_i)(Z)}E(R_\epsilon)
 -R_\epsilon e^{-\epsilon(w\omega_i)(Z)}E(P_\epsilon).
\]
After division by \(\epsilon\) and reduction, the first-order
variation of \(\mathcal W_\epsilon\) cancels.
The remaining terms give the left side of \eqref{eq:dif-qq}. The second column equals
\(\mathcal W_\epsilon A_\epsilon v_i\). Since
\(v_i\wedge A_\epsilon v_i =
 \epsilon\lambda_i\,v_i\wedge f_i v_i+O(\epsilon^2)\),
evaluating its leading wedge gives exactly the product in
Proposition~\ref{prop:dif-qq}. This argument uses only the
coefficient \(L\) of \(\epsilon\) in \(A_\epsilon\).
\end{proof}

For \(SL_2\), writing the first column of \(\mathcal W\) as
\((p,r)^T\) and \(Z=\operatorname{diag}(\zeta,-\zeta)\) gives
\(pDr-rDp+2\zeta pr=\lambda_1\), since the right side is
\(\lambda_1\det\mathcal W\). In higher rank the exponents come
from the \emph{column} of the Cartan matrix indexed by \(i\).
In the numbering used here for the untwisted construction in type \(G_2\), node \(1\) is long
and node \(2\) is short, so \(C_{12}=-1\) and \(C_{21}=-3\).
The \(i=1\) equation has \(P_{w,2}^3\) on the right, and the
\(i=2\) equation has \(P_{w,1}\). These multiplicities come from
the highest weight of \(v_i\wedge f_i v_i\) and are independent
of the choice of scalar Wronskian model.

\subsection{Normalizing differential Wronskians in the Drinfeld--Sokolov slice}

In this subsection we fix a representative of each differential
Wronskian class using the principal Drinfeld--Sokolov slice.
We then normalize a family of difference connections under
the larger group of upper triangular gauges.

The minor identity of Proposition~\ref{prop:dif-qq} allows a Cartan
term. The differential Wronskian equation of \cite[(3.3)]{dZeitlin}
requires that term to vanish. Write \(\lambda=(\lambda_i)_i\)
for the list of invertible simple coefficients and put
\(f_\lambda=\sum_i\lambda_i f_i\). The equation is
\[
 \mathcal W^{-1}(D-Z)\mathcal W=D+f_\lambda+Q,
 \qquad Q\in\mathfrak n_+(K).
\]
Equivalently, \((D-Z)(\mathcal Wv_i)=\mathcal W f_\lambda v_i\)
for every \(i\). Indeed, the common stabilizer of the highest
vectors is \(N_+\). Their lines determine \(B_+\), and the
fundamental characters detect its torus.

Each root vector in \([\mathfrak n_+,\mathfrak n_+]\) has height
at least two. It kills \(v_i\), and its commutator with \(f_i\)
either vanishes or lies in a positive root space, so it kills
\(f_i v_i\) as well. Exponentiating shows that right multiplication
by \([N_+,N_+]\) preserves both columns in the displayed equations.
This action defines Wronskian equivalence. The nondegenerate
global correspondence with Miura opers having a prescribed Cartan twist uses the hypotheses
of \cite[Theorem~5.1]{dZeitlin}. Here we use the local equation.

Let \(e=\sum_i c_i e_i\) be the raising element of the principal
triple with \(f=\sum_i f_i\) and \([e,f]=2\rho^\vee\).
For the coefficients \(\lambda_i\) the corresponding raising
element is \(e_\lambda=\sum_i c_i\lambda_i^{-1}e_i\).
In this notation the subscript refers to the simple coefficients
of the differential oper.

\Needspace{11\baselineskip}
\begin{proposition}[A representative in the principal slice]\label{prop:dif-rep}
Fix the coordinate, pinning, twist \(Z\) and invertible coefficients
\(\lambda_i\). In each class of differential Wronskian matrices
under right multiplication by \([N_+,N_+]\), exactly one
representative satisfies
\[
 \mathcal W^{-1}(D-Z)\mathcal W=D+f_\lambda+V,\qquad
 V\in\ker\operatorname{ad}e_\lambda.
\]
It is obtained from any given representative by a finite
differential-rational gauge transformation.
\end{proposition}

Here differential-rational means that the gauge entries are rational
expressions in the connection coefficients and finitely many of
their \(D\)-derivatives.

\begin{proof}
In the principal grading \(\mathfrak g=\bigoplus_d\mathfrak g_d\),
\(\deg f_i=-1\). The adjoint torus identifies the triples for
\(f\) and \(f_\lambda\) pointwise. In an
irreducible principal \(\mathfrak{sl}_2\)-string the top weight line
and the images under lowering from the next higher weight give
\[
 \mathfrak g_d=[f_\lambda,\mathfrak g_{d+1}]
       \oplus(\ker\operatorname{ad}e_\lambda\cap\mathfrak g_d),
 \qquad d\geq0 .
\]
Lowering is injective on every \(\mathfrak g_{d+1}\) in this
range. The Wronskian equation already has zero Cartan part, so
we begin in degree \(d=1\). At each degree \(d\ge1\) the term
to be corrected splits uniquely as \([f_\lambda,Y]+V_d\).
Right multiplication by \(\exp(-Y)\) cancels the bracket in
degree \(d\) by conjugation. The derivative of the gauge has
degree at least \(d+1\), even when the \(\lambda_i\) vary.
Thus every lower degree stays fixed. The gauges start in degree
two and belong to \([N_+,N_+]\).

The grading is finite, so the procedure terminates. Its
projections involve only Laurent monomials in the \(\lambda_i\) and
linear maps for the constant triple. If a second gauge preserved the
slice, its lowest nonzero logarithmic component \(Y\) would have
\([f_\lambda,Y]\) both in the image of lowering and in the complement.
Injectivity gives \(Y=0\). This is the graded gauge argument for
opers \cite[Lemma~2.1]{dFrenkel}, here started one degree higher to
remain in the Wronskian class.
\end{proof}

On the Gauss chart we write \(\mathcal W=b_-n_+\), with
\(b_-\in B_-\), \(n_+\in N_+\), and put
\(q_i=\Delta_{\omega_i,\omega_i}(\mathcal W)\). Since \(n_+\)
fixes \(v_i\), the highest columns of \(\mathcal W\) are those
of \(b_-\). Together they determine \(b_-\) uniquely because
\(B_-\cap N_+=1\).

Once \(Z\) and the \(\lambda_i\) are fixed, the principal minors
\(q_i\) alone determine the simple-root components of \(n_+\)
modulo \([N_+,N_+]\).
The connection in the lower triangular basis belongs to
\(\mathfrak b_-\). To obtain it from \(D+f_\lambda+Q\), we
conjugate by \(n_+\) and add a derivative term of positive degree.
Conjugation by \(n_+\) changes each homogeneous term only in
higher degrees. Thus the strictly negative part remains
\(f_\lambda\), and the Cartan part is
\[
 h=\sum_i h_i\alpha_i^\vee,\qquad
 h_i=D\log q_i-\omega_i(Z),
 \qquad D\log q_i=(Dq_i)/q_i .
\]
Indeed the \(i\)th highest diagonal entry of \(b_-\) is \(q_i\),
and the Cartan part of \(b_-^{-1}Zb_-\) is \(Z\). A right factor
\(\exp(\sum_i h_i e_i/\lambda_i)\) kills \(h\), because
\([f_i,e_i]=-\alpha_i^\vee\). The remaining terms are positive and
Proposition~\ref{prop:dif-rep} determines the higher-degree factors.
The Cartan equation determines the first factor, which agrees
modulo \([N_+,N_+]\) with the degree-one part of \(n_+\).
The procedure therefore recovers a representative of the same
Wronskian class.

\begin{example}
For $SL_3$ with $f=E_{21}+E_{32}$ and
\(Q=aE_{12}+bE_{23}+cE_{13}\), the principal slice has the same
coefficient in positions \(12\) and \(23\), since \(e=2(E_{12}+E_{23})\)
and \(\ker\operatorname{ad}e\) is spanned by \(e,E_{13}\).
The subgroup \([N_+,N_+]\) acting on the right preserves the
Wronskian class. Here its elements are \(n=1+xE_{13}\).
Using \([f,E_{13}]=E_{23}-E_{12}\), the three coefficients after
right gauge by \(n\) are
\[
            a-x,\qquad b+x,\qquad c+Dx.
\]
The first two become equal exactly when \(x=(a-b)/2\).
The remaining highest-root coefficient is then \(c+D(a-b)/2\),
so the derivative of the gauge contributes to the oper coefficient.
\end{example}

We next normalize a family of difference connections order by
order in \(\epsilon\). Here we allow the full upper Borel group
to act. Once the first-order term has been normalized to \(f+V_0\),
a gauge \(1+\epsilon^k X+O(\epsilon^{k+1})\), \(k\ge1\), can first
change the connection matrix at order \(k+1\). The following
lemma describes the linear equation for this correction.

\begin{lemma}\label{lem:dif-linear-gauge}
For a principal triple \((e,2\rho^\vee,f)\), let
\(V_0\in\ker\operatorname{ad}e\). In each principal degree
\(j\ge0\) we project onto \([f,\mathfrak g_{j+1}]\) along
\(\ker\operatorname{ad}e\cap\mathfrak g_j\), as in the proof of
Proposition~\ref{prop:dif-rep}. For \(X\in\mathfrak b_+\), the
simple negative part and these projections of
\[
                         DX+[f+V_0,X]
\]
determine $X$ uniquely. Every prescribed collection of these components
occurs, and its unique preimage is determined by a finite recursion
in principal degree.
\end{lemma}

\begin{proof}
Write \(X=\sum_{j\ge0}X_j\), with \(X_j\in\mathfrak g_j\)
and \(X_0=X_{\mathfrak h}\). For \(f=\sum_i\lambda_i f_i\),
the simple negative part is
\[
 [f,X_{\mathfrak h}]=\sum_i\lambda_i\alpha_i(X_{\mathfrak h})f_i.
\]
Since the simple roots form a basis of $\mathfrak h^*$ and each
$\lambda_i$ is a unit, this determines $X_{\mathfrak h}$. At
principal degree $j\ge0$, the only new term in the image of lowering
is $[f,X_{j+1}]$. The term $DX$ at that degree uses $X_j$, and
$[V_0,X]$ uses smaller-degree components because $V_0$ has positive
principal degree. The direct-sum decomposition in the proof of
Proposition~\ref{prop:dif-rep} therefore determines $X_{j+1}$
uniquely. The grading is finite, so the procedure terminates.
\end{proof}

\Needspace{10\baselineskip}
\begin{proposition}\label{prop:dif-general-slice}
Let \(A_\epsilon\) satisfy Proposition~\ref{prop:dif-coxeter}
with every \(a_i(0)\) a unit. Put \(f=\sum_i f_i\) and choose
the principal triple \((e,2\rho^\vee,f)\). In the order of the
word \(c'=s_{i_1}\cdots s_{i_r}\), set
\(R_\epsilon=\prod_{\nu=1}^r\exp(\epsilon f_{i_\nu})\).
Under the right gauge rule \(A\mapsto n^{-1}AE(n)\), a unique
regular \(B_+\)-gauge in the adjoint group puts \(A_\epsilon\)
in the form
\[
              R_\epsilon\exp(\epsilon V_\epsilon),
       \qquad V_\epsilon\in(\ker\operatorname{ad}e)[[\epsilon]] .
\]
For the simply connected group, the conclusion holds over a local
extension with a fixed lift of the leading torus gauge.
\end{proposition}
\begin{proof}
The leading torus gauge \(t\) acts on each simple lowering
coefficient by \(\lambda_i\mapsto\alpha_i(t)\lambda_i\).
The simple roots form a character basis for the adjoint torus,
so \(\alpha_i(t)=1/\lambda_i\) specifies \(t\) uniquely.
The derivative \(t^{-1}Dt\) is Cartan. We therefore start the
graded elimination of Proposition~\ref{prop:dif-rep} in degree
zero, using degree-one gauges to remove the Cartan term. This
puts the leading connection in the form \(D+f+V_0\).
The \(B_+\)-gauge rule preserves the generic Coxeter cell and
the leading identity, so the unique regular factorization of
Proposition~\ref{prop:dif-coxeter} still applies.

At an induction step, the normalized simple parameters equal one modulo
\(\epsilon^k\) and the image part of the upper coefficient
\(\epsilon^{-1}\log b_\epsilon\) vanishes modulo \(\epsilon^k\),
\(k\geq1\). The logarithm at the identity is a well-defined formal
series in \(\mathfrak b_+\). Multiplying the current gauge on the
right by \(\exp(\epsilon^k X)\) changes the coefficient of
\(\epsilon^{k+1}\) in the transformed matrix \(A_\epsilon\) by
\[
                   D X+[f+V_0,X].
\]
Multiplication of
\(\exp(-\epsilon^kX)A_\epsilon E(\exp(\epsilon^kX))\)
gives this identity because the quadratic terms in \(X\) cancel
to the displayed order.
At this first changed order, the differential of Gauss
factorization at the identity reads the negative and upper
components directly. Lemma~\ref{lem:dif-linear-gauge} first corrects
the simple parameters and then removes the components in the image of
lowering, determining $X$ uniquely.
Each correction agrees with the identity to one higher order in
\(\epsilon\), so their product converges formally. The leading
gauge is unique, and the same calculation at the first order of
disagreement gives uniqueness in the adjoint group.
\end{proof}

The torus factor of this gauge may rescale the images of the
highest weight vectors under the Wronskian matrix. When those
columns are prescribed as part of the discrete data, we must
restrict the gauge group to preserve them.

How much of the solution matrix can we recover from a single
column? In \(SL_N\) a companion slice puts all upper coefficients
in the last column. With \(\lambda_i=1\), the first column \(s\) then
gives the Wronskian matrix \((s,\nabla s,\ldots,\nabla^{N-1}s)\).
This prescription cannot define Wronskians in every finite type.
In the vector representation
of \(D_n\) the principal nilpotent has Jordan type \((2n-1,1)\), as
seen from its two weight-zero vectors and single vectors in principal
degrees \(\pm1,\ldots,\pm(n-1)\). For the oper \(D+f\) with all
Drinfeld--Sokolov coefficients zero, the iterates of a constant
vector \(v\) are \(v,fv,f^2v,\ldots\). They therefore span a space
of dimension at most \(2n-1\).

For a construction valid in every type we will therefore work
with the full solution matrix. Choosing a representative as in
Proposition~\ref{prop:dif-rep} still leaves an initial value
problem. On the disk with \(D=\partial_u\), two solution matrices
for the same differential connection and twist differ on the left
by \(e^{uZ}g e^{-uZ}\) for some constant \(g\in G\). Comparing
the values of the matrix at two nearby points will remove this
dependence and give functions of the oper coefficients and their
derivatives.

\Needspace{10\baselineskip}
\section{Cluster coordinates on local oper jets}\label{sec:dif-jets}

In this section we construct a cluster structure on the polynomial
algebra of local oper jets. We first encode the jets in a sequence
of upper unipotent matrices and obtain cluster coordinates from
generalized minors. We then give a second description for scalar
opers of type \(A\) and lift the coordinates to sampled data.
Finally we distinguish the Poisson brackets on Bott--Samelson
cells, on oper jets and on sampled minors. In rank one we
determine which rescalings of the bracket on sampled minors
give a regular bracket on the oper coefficient and its first
derivative.

The differential identities in Section~\ref{sec:dif-confluence}
hold for each solution matrix. To study algebraic independence
of the coordinates we now let the oper coefficients vary.
Fix the coordinate on the disk, put \(r=\operatorname{rank}G\)
and take the simple negative coefficients to be one. Choose a
homogeneous basis \(p_1,\ldots,p_r\) of \(\ker\operatorname{ad}e\).
Its principal degrees \(m_i\) are the exponents of \(\mathfrak g\).
In the principal slice a local oper has the form
\[
 D+f+U(u),\qquad U(u)=\sum_{i=1}^r u_i(u)p_i .
\]
At a chosen point \(u_*\) we write \(u_i^{(k)}=D^ku_i(u_*)\).
The \textbf{jet coordinate algebra} is
\[
 \mathcal J_G=\mathbb C[u_i^{(k)}:1\leq i\leq r,\ k\geq0],
 \qquad D u_i^{(k)}=u_i^{(k+1)} .
\]
These variables are algebraically independent. Any finite list
of Taylor coefficients for each $u_i$ occurs for a polynomial
on the disk. For those polynomials the formal initial value
problem admits a solution matrix with any prescribed initial
value.

\subsection{Reconstructing oper jets from a solution matrix at two nearby points}\label{subsec:jet-relative}

In this subsection we recover the oper jets by comparing the
solution matrix at \(u\) and \(u+t\). We first eliminate the
choice of initial matrix. We then select Taylor coefficients
whose linear terms contain each jet exactly once. The weight
grading lets us invert the resulting polynomial formulas.

Let \(\mathcal W\) be any solution of
\((D-Z)\mathcal W=\mathcal W(f+U)\) in the slice of
Proposition~\ref{prop:dif-rep} with \(\lambda_i=1\). The solution
depends on its initial value. For fixed \(u\), however, we have
\[
 Y(t)=\mathcal W(u)^{-1}e^{-tZ}\mathcal W(u+t),\qquad
 \partial_t Y(t)=Y(t)\bigl(f+U(u+t)\bigr),\qquad Y(0)=1.
\]
This initial value problem for \(Y\) depends only on the oper.
When \(U=0\) its solution is \(e^{tf}\). We remove this factor
by forming the \textbf{relative transport}
\[
 S(t)=Y(t)e^{-tf}=\mathcal W(u)^{-1}e^{-tZ}\mathcal W(u+t)e^{-tf}.
\]

\Needspace{6\baselineskip}
Since \(S(0)=1\), the Gauss decomposition of \(S(t)\) exists as
a formal series in \(t\). We write \([S(t)]_+\) for its upper
unipotent factor and take the logarithm of this factor,
\[
 H(t)=\log [S(t)]_+ .
\]
The Taylor coefficients of \(H(t)\) determine the jets. We use
the principal grading to select an algebraically independent
set of coordinates among their components.

Under the principal triple each \(p_i\) generates an irreducible
summand with positive-degree basis
\(p_{i,a}=(\operatorname{ad} f)^a p_i\), \(0\leq a<m_i\).
Together these vectors form a basis of \(\mathfrak n_+\). For
each distinct exponent $m$ we project by $\pi_m$ onto the
positive part of its isotypic summand, retaining every copy when
\(m\) is repeated.

In each summand of exponent \(m\) the positive part has dimension \(m\).
We want the first factor to recover the first \(m\) derivatives
of the corresponding field, starting at order zero. The second factor should
recover the next \(m\) derivatives, and so on. The following
calculation explains why we use the coefficients of
\(t^m,t^{2m},\ldots\) in this summand. Write \([t^M]\) for the
Taylor coefficient, including the factorial denominator. For
\(\ell\ge1\) define the \(\ell\)th block by
\begin{equation}\label{eq:dif-block}
 X_\ell=\sum_m\pi_m [t^{\ell m}]H(t),\qquad
 P_\ell=\exp X_\ell\ \in N_+.
\end{equation}

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:dif-transport-symbol}
For \(M\geq1\), \([t^M]H(t)\) is polynomial in the jets of order
at most \(M-1\). With $u_i^{(k)}$ of weight $m_i+1+k$, the principal
degree-\(b\) component has weight \(M+b\). For \(0\leq a<m_i\) and
\(M>a\) its linear part in direction \(p_{i,a}\) is
\[
                 \frac{u_i^{(M-1-a)}}{M\,a!\,(M-1-a)!}.
\]
\end{lemma}

\begin{proof}
Differentiating \(S(t)=Y(t)e^{-tf}\) and using the equation for
\(Y(t)\) cancels the constant term \(f\) and gives
\[
 S^{-1}\partial_t S =\operatorname{Ad}_{e^{tf}}U(u+t),
 \qquad S(0)=1 .
\]
Taylor recursion in a faithful matrix representation determines
the coefficient of \(t^M\) in \(S\) from the derivatives of \(U\)
through order \(M-1\). Gauss factorization requires only inverses
of series with constant term one. At each order their reciprocals
are polynomial in the input coefficients through that order.
The unipotent logarithm is polynomial as well, giving the stated
dependence of the coefficients of \(H(t)\).

To first order in the oper coefficients $u_i$,
\(S-1\) is the integral of \(\operatorname{Ad}_{e^{sf}}U(u+s)\)
from \(s=0\) to \(s=t\) and \(\log[S]_+\) is its positive-degree projection.
The contribution along \(p_{i,a}\) uses \(a\) powers of \(t\)
from the adjoint action and \(M-1-a\) from the Taylor expansion
of \(u_i\). Integration gives the linear term
\begin{equation}\label{eq:dif-linear}
    \frac{u_i^{(M-1-a)}}{M\,a!\,(M-1-a)!},\qquad M>a .
\end{equation}
The weights $\deg u_i^{(k)}=m_i+1+k$ control the nonlinear
terms as well. Rescaling each jet by \(c\) raised to its weight
takes \(S(t)\) to \(\operatorname{Ad}_{\rho^\vee(c)}S(ct)\).
Indeed, the \(a\)th lowered term in the right side has principal
degree \(m_i-a\), and differentiation of \(S(ct)\) supplies
one more factor of \(c\). Gauss factorization and logarithms
commute with this torus action. The degree-\(b\) component of
\([t^M]H(t)\) has weight
\(M+b\), so each nonlinear monomial in that component involves only
variables of strictly smaller weight.
\end{proof}

\Needspace{14\baselineskip}
\begin{theorem}[Polynomial reconstruction of all oper jets]\label{thm:dif-recon}
Let \(\mathcal A_L\subset\mathcal J_G\) be the algebra generated
by the coordinate functions of \(P_1,\ldots,P_L\) in
\eqref{eq:dif-block}. For each \(L\ge1\), pullback by these
matrices is an isomorphism
\[
 \mathbb C[(N_+)^L]\ \xrightarrow{\ \sim\ }\ \mathcal A_L.
\]
The algebras \(\mathcal A_L\) increase with \(L\) and exhaust
the jet algebra,
\[
 \mathcal A_1\subset\mathcal A_2\subset\cdots,\qquad
 \bigcup_{L\ge1}\mathcal A_L=\mathcal J_G .
\]
Every element of \(\mathcal A_L\) involves jets of order at most
\(L\max_i m_i-1\). In particular, each jet is a polynomial in the
coordinates of finitely many \(P_\ell\).
\end{theorem}

\begin{proof}
For \(M=\ell m_i\), the indices \(M-1-a\) cover the interval from
\((\ell-1)m_i\) through \(\ell m_i-1\), once each. As \(\ell\) varies
these intervals partition the nonnegative integers for each \(i\).
The linear terms thus pair the components in \eqref{eq:dif-block}
with the jet generators one to one, with nonzero coefficients.
At each weight the nonlinear terms involve only jets already
recovered at lower weights. Subtracting these terms leaves the
diagonal system \eqref{eq:dif-linear}. Its inverse is polynomial
at each stage, since only finitely many variables have bounded
weight. Exponential and logarithm on a unipotent group are
polynomial inverses. This proves independence of every finite
list and generation by the union.
\end{proof}

\Needspace{11\baselineskip}
For \(SL_2\) take \(f=E_{21}\), \(p_1=e=E_{12}\) and \(U=u_1e\).
The exponent is one. The logarithm of the upper unipotent
factor starts with
\[
 H(t)=t\,u_1e+\tfrac12t^2(Du_1)e+O(t^3).
\]
Indeed, \(e^2=0\) and \([f,e]\) is diagonal, so the commutator
at order two contributes nothing to the upper factor. The first
two blocks are therefore
\[
 P_1=\exp(u_1e),\qquad P_2=\exp\bigl(\tfrac12(Du_1)e\bigr).
\]

In type \(G_2\), \(m_1=1,m_2=5\). The first \(N_+\)
factor supplies six coordinates. Their linear terms are multiples of
\(u_1\) and \(u_2,Du_2,\ldots,D^4u_2\). In the second factor they are
multiples of \(D u_1\) and \(D^5 u_2,\ldots,D^9 u_2\).
Thus the first two blocks \(P_1,P_2\) cover different ranges of
derivative orders for the two fields.

For a common derivative cutoff we use a different finite list.
Put \(m_*=\max_i m_i\) and take all components of
\([t^{\ell m_*}]H(t)\), \(\ell=1,\ldots,L\). In direction
\(p_{i,a}\) the linear term is a nonzero multiple of
\(u_i^{(\ell m_*-1-a)}\). For each $u_i$ these orders fill the
disjoint intervals \(\ell m_*-m_i,\ldots,\ell m_*-1\). We replace
the jets in these intervals by the corresponding components of
\([t^{\ell m_*}]H(t)\) and keep all other jets through order $Lm_*-1$.
By Lemma~\ref{lem:dif-transport-symbol}, each new component is
a polynomial in the jets through this cutoff. Its linear term
is a nonzero multiple of the jet it replaces, and its nonlinear
terms involve only jets of lower weight. Solving in increasing
order of weight therefore recovers every replaced jet in the
same polynomial ring. For the cluster construction we return to
the blocks \(P_\ell\) of \eqref{eq:dif-block}.

\subsection{Seeds of generalized minors and their exchange matrices}

In this subsection we express each unipotent factor \(P_\ell\)
in coordinates associated with a reduced word for \(w_0\).
We then identify the initial cluster variables as generalized
minors and show that adjoining a block preserves the existing
mutable exchange columns.

Concatenating $L$ copies of a fixed reduced expression for $w_0$
gives letters $i_1,\ldots,i_n$, where
\(n=L\ell(w_0)=L\dim N_+\). Each block is reduced, although
the concatenation need not be. For the elementary factors
\(g_k=\exp(x_k e_{i_k})\dot s_{i_k}\) we require their ordered
product in block \(\ell\) to equal \(P_\ell\dot w_0\). By the
factorization following \eqref{eq:section}, this determines the
\(x_k\) uniquely as polynomial coordinates. Indeed, moving
the simple reflections to the right expresses \(P_\ell\) as a
product with one root subgroup factor for each positive root.
In the logarithm, a term of root height \(h\) is its parameter
up to the fixed root-vector normalization, plus a polynomial in
parameters of smaller heights. We recover the parameters in
order of increasing height.

The sequences \((g_1,\ldots,g_n)\) in these coordinates
parametrize the open Bott--Samelson cell for the word. For each
prefix we use the standard Poisson structure and the left Cartan
action on the corresponding cell. A \emph{homogeneous Poisson
prime} here is an irreducible polynomial that is an eigenvector
for this torus and whose principal ideal is preserved by the
bracket. These polynomials identify the chamber minors in the
cluster construction. Keeping the frozen variables polynomial
allows them to vanish.

\begin{lemma}\label{lem:dif-prefix-minors}
The coordinate ring of the affine cell for the concatenated word is a
polynomial ring and equals its cluster algebra with polynomial frozen
variables. The homogeneous Poisson
prime selected at each successive prefix is, up to a nonzero
normalizing constant,
\(Y_k=\Delta_{\omega_{i_k},\omega_{i_k}}(g_1\cdots g_k)\).
\end{lemma}
\begin{proof}
In the coordinates \(x_1,\ldots,x_n\), Elek and Lu describe the
standard Poisson structure on the cell as a symmetric iterated
Poisson Ore extension \cite[Theorem~5.12]{dElekLu}. For \(j<k\),
the bracket \(\{x_j,x_k\}\) is the sum of a constant multiple
of \(x_jx_k\) and a polynomial in \(x_{j+1},\ldots,x_{k-1}\).
We can adjoin the coordinates in either direction. In each
case the polynomial remainders define triangular derivations,
which are locally nilpotent \cite[Remark~5.9]{dElekLu}.

The Goodearl--Yakimov construction groups the homogeneous
Poisson primes into chains. In the recursion of
\cite[Theorem~5.5]{dGY}, the coefficient of \(x_k\) in the
new prime is its predecessor in the chain, or \(1\) at the
start of a chain.

For each prefix the homogeneous Poisson primes are, up to scalars,
the fundamental principal minors of the prefix product indexed by
the letters that occur in it
\cite[Proposition~2.13 and Remark~2.14]{dLMi}.
When we append \(i_k\), only \(Y_k\) depends on \(x_k\).
Since \(g_kv_{i_k}=f_{i_k}v_{i_k}+x_kv_{i_k}\), the coefficient
of \(x_k\) in \(Y_k\) is the principal minor for \(i_k\) of the
preceding product. If \(p\) is the preceding occurrence of \(i_k\), this
minor equals \(Y_p\), since all intervening factors fix
\(v_{i_k}\). At the first occurrence it equals \(1\).
Thus the chains follow successive occurrences of the same
letter, and we can label them by \(\eta_{\mathrm{GY}}(k)=i_k\).

It remains to check the proportionality condition
\cite[(11.5)]{dGY}. We write
\(w_{<j}=s_{i_1}\cdots s_{i_{j-1}}\) and
\(\beta_j=w_{<j}\alpha_{i_j}\). We normalize the invariant form by
\((\alpha_a,\alpha_a)=2d_a\), where the \(d_a\) are the
relatively prime positive integers symmetrizing the Cartan matrix
\(C_{ab}=\langle\alpha_a^\vee,\alpha_b\rangle\).
The coordinate \(x_j\) has weight \(\beta_j\). When the
coordinates are adjoined in reverse order, the Cartan element
at step \(j\) is \(h_j^*=-d_{i_j}w_{<j}\alpha_{i_j}^\vee\)
\cite[(82)--(84)]{dElekLu}. Its eigenvalue on \(x_j\) is
\(\lambda_j^*=\beta_j(h_j^*)=-2d_{i_j}\). Thus for any two
mutable positions \(j,\ell\),
\[
 d_{\eta_{\mathrm{GY}}(j)}\lambda_\ell^*
   =-2d_{i_j}d_{i_\ell}
   =d_{\eta_{\mathrm{GY}}(\ell)}\lambda_j^* .
\]
After rescaling the generators as in \cite[Proposition~9.2]{dGY},
we can apply \cite[Theorem~11.1(d)]{dGY}. The polynomial ring
equals both the cluster algebra and the upper cluster algebra
of this finite seed, with no frozen variable inverted.
\end{proof}

\Needspace{13\baselineskip}
\begin{theorem}[Cluster coordinates on the jet algebra]\label{thm:dif-cluster}
Fix a reduced word for \(w_0\) and concatenate \(L\) copies to
obtain \(i_1,\ldots,i_n\), where \(n=L\ell(w_0)\).
The algebra \(\mathcal A_L\) of Theorem~\ref{thm:dif-recon} is
a cluster algebra with initial variables, up to compatible
nonzero scalar normalizations,
\[
 Y_k=\Delta_{\omega_{i_k},\omega_{i_k}}(g_1\cdots g_k),\qquad
 1\leq k\leq n.
\]
In each finite word the last occurrence of each simple root
is frozen, and we do not invert its variable. All other positions
are mutable. Appending a block makes the previously frozen
positions mutable and preserves every existing mutable exchange
column. These finite seeds give a locally finite cluster structure
on \(\mathcal J_G\).
\end{theorem}

\begin{proof}
Lemma~\ref{lem:dif-prefix-minors} applies to every prefix.
Let \(j^+\) denote the next occurrence of \(i_j\), or \(+\infty\)
if there is none. For a mutable position \(j\) we have
\(j^+<\infty\). With \(C_{ab}=\langle\alpha_a^\vee,\alpha_b\rangle\),
the entries in column \(j\) are
\[
 b_{h j}=
 \begin{cases}
  1 & h^+=j,\\
  -1 & h=j^+,\\
  C_{i_h i_j} & h<j<h^+<j^+,\\
  -C_{i_h i_j} & j<h<j^+<h^+ .
 \end{cases}
\]
All remaining entries are zero. The last inequality includes
\(h^+=+\infty\). The formula and orientation are those of
\cite[Proposition~6.2.3 and Theorem~6.3.1]{dLMat}.
The exchange column is the second argument of the skew form
in \cite[(4.34)]{dLMat} and the first in \cite[(11.6)]{dGY}.
Reversing all arrows gives the latter convention and interchanges
the two terms of each exchange relation.

Appending letters preserves each existing mutable column \(j\).
Its successor \(j^+\) stays fixed, and every new row lies beyond
\(j^+\). If an old successor \(h^+=+\infty\) becomes finite, its
new value still exceeds \(j^+\), leaving all comparisons unchanged.
The scalar normalizations are compatible as well. Once we fix
the scalars at first occurrences, the recursion in
\cite[Proposition~9.2, (9.6)]{dGY} uses only the predecessor and
the intervening positions. Thus each extension preserves the
mutations available in the shorter prefix.

The infinite repeated word has bounded gaps between occurrences
of each letter. The displayed inequalities then give each row
and column only finitely many neighbors. Any finite mutation
sequence fits in a prefix containing all the required successors.
Taking the union and applying Theorem~\ref{thm:dif-recon} proves
the claim.
\end{proof}

\Needspace{12\baselineskip}
For \(SL_2\) we can now continue the calculation of
\(P_1,P_2\). The word consists of two copies of the single simple
reflection. We have
\[
 g_j=\begin{pmatrix}x_j&-1\\1&0\end{pmatrix},\qquad
 x_1=u_1,\qquad x_2=\tfrac12 Du_1 .
\]
The two principal minors are \(Y_1=x_1\) and \(Y_2=x_1x_2-1\).
Only \(Y_1\) is mutable. Its exchange gives
\[
 Y_1Y'_1=1+Y_2,\qquad Y'_1=x_2=\tfrac12 Du_1.
\]
Thus the first mutation replaces the oper coefficient by half
its first derivative. The frozen variable \(Y_2\) may vanish.

\subsection{A scalar chart with ordinary determinants}

Here we give a second construction for \(SL_N\), using ordinary
determinants of derivative columns. We first choose columns that
give polynomial coordinates for the jets of all scalar coefficients
through a common derivative order. We then describe the cluster
exchanges in terms of their Pl\"ucker coordinates.

We use the companion form from the end of
Section~\ref{sec:dif-confluence}. The symbols \(u_j\),
\(0\le j\le N-2\), now denote the coefficients of \(D^j\) in the
scalar equation, indexed by derivative order. For zero Cartan
twist we have
\[
 D^N s+\sum_{j=0}^{N-2}u_jD^js=0,\qquad
 F=(s,Ds,\ldots,D^{N-1}s),\qquad \det F=1.
\]
For instance, the first column in the \(SL_2\) example above
satisfies \(D^2s=u_1s\) at zero twist. The scalar coefficient
\(Q\) of \(D^2+Q\) is therefore the negative of the preceding
slice coefficient \(u_1\).

We express each further derivative
in this basis by $a_m=F^{-1}D^m s$, $m\ge N$. A constant
trace-free twist can be included by using the covariant derivative
basis or removed by a local exponential trivialization. The
absence of \(D^{N-1}s\) from the equation forces the last entry
of \(a_N\) to vanish. Thus the entries of all consecutive new
columns cannot be independent.

\Needspace{11\baselineskip}
\begin{proposition}[Derivative columns as polynomial coordinates]\label{prop:dif-grass}
For \(L\ge1\), take the \(LN\) derivative orders from \(N\) to
\((L+1)N-1\) and omit the multiples of \(N\). The remaining orders are
\[
 \mathcal S=\{hN+b:1\leq h\leq L,\ 1\leq b<N\}.
\]
The \(NL(N-1)\) entries of the columns \(a_m\), \(m\in\mathcal S\),
are polynomial coordinates for the jets \(u_j^{(k)}\) with
\(0\leq j\leq N-2\), \(0\leq k<LN\). The matrix
\([\,I_N\mid a_m:m\in\mathcal S\,]\) identifies this jet space
with the slice \(p_{[1,N]}=1\) of the affine Pl\"ucker cone over
\(\operatorname{Gr}(N,N+L(N-1))\), where $p_J$ denotes the maximal
minor with column set $J$.
\end{proposition}

\begin{proof}
With $\deg u_j^{(k)}=N-j+k$, the entry \(a_{m,i}\) in row \(i\),
numbered from zero, has weight \(w=m-i\). To find its linear
part, we differentiate the scalar equation $m-N$ times.
A term involving \(D^b s\) for \(b\geq N\) already contains one
field and acquires another on reduction to the basis
\(s,Ds,\ldots,D^{N-1}s\). It therefore contributes only nonlinear
terms. In the remaining terms, the binomial formula gives
\(-\binom{w+i-N}{w+j-N}\) as the coefficient of
\(u_j^{(w+j-N)}\). Invalid binomial indices contribute zero.
No derivative order exceeds \(m-N<LN\).

It suffices to invert the linear matrix at each weight, since the
nonlinear terms use strictly smaller weights. For \(2\leq w<N\) the
row values \(m-N\) run from \(1\) to \(w-1\), and the column values
\(w+j-N\) from \(0\) to \(w-2\). The matrix evaluates the polynomials
\(\binom{x}{d}\) of these consecutive degrees at \(w-1\) distinct
points. It is invertible by interpolation. For \(N\leq w\leq LN+1\)
there are \(N-1\) distinct row indices \(i\), and \(j=0,\ldots,N-2\).
With \(b=w-N\), the matrix entries up to sign are
\[
 \binom{b+i}{b+j}=
  \frac{\binom{b+i}{b}}{\binom{b+j}{b}}\binom{i}{j},
\]
so the same interpolation argument applies. In the remaining range
\(LN+2\leq w\leq (L+1)N-1\), the row and column indices both run
from zero to \((L+1)N-1-w\), and the matrix is triangular with
diagonal \(-1\). These cases exhaust all weights. Induction now
recovers all the jets polynomially. The square invertible blocks also
give independence of the selected entries.

The Pl\"ucker slice has the unique normalized matrix representative
\([I_N\mid B]\) with \(B\) arbitrary. Its entries are signed maximal
minors obtained by replacing one initial column. This gives the final
identification and shows that the Pl\"ucker coordinates are determinants
of actual derivative columns, because \(\det F=1\).
\end{proof}

Let \(R\) be the homogeneous coordinate ring of the Grassmannian.
In Scott's cluster structure \cite[Theorem~3]{dScott} the
consecutive minor \(p_0=p_{[1,N]}\) is frozen. Since \(p_0\)
has degree one, the coordinate ring of the slice is
\[
 R/(p_0-1)\ \simeq\ \bigl(R[p_0^{-1}]\bigr)_0 .
\]
The subscript denotes the degree-zero part. The isomorphism
sends the class of a homogeneous element \(f\) of degree \(d\)
to \(f/p_0^d\), and its inverse sets \(p_0=1\). The cluster
and frozen variables generate \(R\), so their normalized images
generate the coordinate ring of the slice.

In each seed we omit \(p_0\), whose normalized image is \(1\).
The remaining normalized variables are algebraically independent,
since adjoining \(p_0\) recovers the original seed by an invertible
monomial change of variables. Homogeneity of the exchange
relations gives the exchanges on the slice. Inverting the
remaining frozen variables gives the corresponding open
localization.

\Needspace{12\baselineskip}
For \(N=2,L=2\) the oper is \(D^2+Q\), and the selected columns
have orders three and five.
\[
 a_3=\binom{-DQ}{-Q},\qquad
 a_5=\binom{4Q\,DQ-D^3Q}{Q^2-3D^2Q}.
\]
They recover \(Q,DQ,D^2Q,D^3Q\) successively. For
\([\,I_2\mid a_3\ a_5\,]\) we have
\[
 p_{13}=-Q,\quad p_{23}=DQ,\quad
 p_{14}=Q^2-3D^2Q,\quad p_{24}=D^3Q-4Q\,DQ .
\]
The \(\operatorname{Gr}(2,4)\) Pl\"ucker identity with \(p_{12}=1\)
gives the exchange \(p_{13}p_{24}=p_{34}+p_{14}p_{23}\).
On this chart it replaces \(-Q\) by \(D^3Q-4Q\,DQ\).

Rectangular seeds give a compatible family for the union. In the usual rectangle
parametrization for fixed \(N\), adjoining columns on the right extends
the grid to the right. The new vertices meet the old grid along its
previous frozen boundary, while the frozen vertex \(p_{[1,N]}\) is
common to all windows. Hence the initial exchange columns of the old
mutable variables are preserved. The same inclusions of rectangular
seeds occur in the graded quantum construction of
\cite[Proposition~5.1 and Theorem~5.2]{dGG}. Specialization at the
common frozen variable preserves the inclusions by homogeneity. With
the orders in \(\mathcal S\) increasing from left to right, the
matrices of Proposition~\ref{prop:dif-grass} extend by appending
columns, exactly as required for these inclusions.

\subsection{Consecutive sites and arbitrary sampling positions}

In this subsection we replace finitely many sampled coefficients
of a scalar difference equation by regular coordinates with
independent jet limits. We first treat consecutive sites. We then
allow a separate list of sampling positions for each coefficient.

We work on the formal disk at \(u=0\), with no Cartan twist.
The reference matrix is the divided-difference matrix \(F_\epsilon\)
of Lemma~\ref{lem:dif-unit-det} at this point. Its reduction
\(F_0(0)\) can be prescribed independently of the coefficient jets.

\begin{lemma}\label{lem:dif-cyclic-jets}
Given arbitrary values of finitely many jets \(D^ju_k(0)\),
\(0\le k\le N-2\), and a matrix \(F_*\in SL_N\), there is a
regular determinant-normalized family with those limiting jets
and \(F_0(0)=F_*\).

As the data vary, regular lifts of algebraically independent
polynomial functions of the jets and \(F_*\) remain algebraically
independent over \(\mathbb C((\epsilon))\). Here the entries of
\(F_*\) are subject to the relation \(\det F_*=1\).
\end{lemma}

\begin{proof}
We choose polynomials $u_k(u)$ with the prescribed Taylor
coefficients. In the vector initial value problem
$D^N s_0=-\sum_{k=0}^{N-2}u_kD^ks_0$, the columns of $F_*$ give
the first $N$ initial derivatives, starting at order zero.
Comparison of successive powers of \(u\) determines a unique
solution in \(\mathbb C[[u]]^N\). Its differential Wronskian
determinant stays equal to one because the coefficient of
\(D^{N-1}\) vanishes. The constant family $s_\epsilon=s_0$
admits the normalization of Lemma~\ref{lem:dif-unit-det} with
leading scalar one. Proposition~\ref{prop:dif-scalar} then
identifies the limiting coefficients with the chosen \(u_k\).

If there were a nonzero polynomial relation over
\(\mathbb C[[\epsilon]]\) among finitely many lifts, dividing
out the largest power of \(\epsilon\) common to its coefficients
and reducing would give a nonzero relation among their reductions.
Over $\mathbb C((\epsilon))$ we first clear the finitely many
denominators. The same argument applies to regular functions of
\(F_*\) on an open chart of \(SL_N\) after inverting the specified
units of the chart.
\end{proof}

For \(P_\epsilon(T)=\sum_{j=0}^{N}c_j T^j\) in the normalized Wronskian basis,
\(c_N=1,\ c_0=(-1)^N\). The coefficients of $(T-1)^N$ are denoted by
\[
 c_j^{(0)}=[T^j](T-1)^N=(-1)^{N-j}\binom Nj.
\]
There are \(N-1\) free coefficients at each site, but their leading
deviations from the \(c_j^{(0)}\) all detect the same field. To
separate the fields we first expand in powers of \(T-1\). To
separate their derivatives we then take differences between sites.
With the coefficients on the left the exact change of basis is
\begin{equation}\label{eq:dif-cyclic-identity}
 P_\epsilon(T)=(T-1)^N+
       \sum_{m=0}^{N-1}\epsilon^{N-m} b_{m,\epsilon}(T-1)^m ,
 \qquad b_{m,\epsilon}=\epsilon^{m-N}
                 \sum_{j=m}^N\binom jm c_j .
\end{equation}
The constant coefficient imposes
\(\epsilon b_{N-1,\epsilon}
=\sum_{s=2}^N(-1)^s\epsilon^s b_{N-s,\epsilon}\).
In particular, the term of order two in $P_\epsilon(T)-(T-1)^N$
is \(\epsilon^2 b_{N-2,0}\,T(T-1)^{N-2}\), with
\(b_{N-2,0}=u_{N-2}\) by Proposition~\ref{prop:dif-scalar}. Hence
\[
 c_j-c_j^{(0)}=
 \epsilon^2 (-1)^{N-1-j}\binom{N-2}{j-1}\,b_{N-2,0}
 +O(\epsilon^3),\qquad 1\leq j<N.
\]
A shift by any fixed number of steps leaves this leading term
unchanged. We therefore take differences of the \(b_{m,\epsilon}\)
obtained from the entire list at each site.

\begin{proposition}\label{prop:dif-consecutive-coeff}
At the \(p\) consecutive sites \(0,\ldots,p-1\) measured from
the reference point, the \(p(N-1)\) free coefficients
\(c_j\), \(1\leq j<N\), can be replaced by
\[
   \left(\frac{E-1}{\epsilon}\right)^h b_{m,\epsilon},
          \qquad 0\leq m\leq N-2,\quad 0\leq h<p .
\]
This is an invertible affine change over \(\mathbb C((\epsilon))\).
The new coordinates are regular on the families of
Lemma~\ref{lem:dif-cyclic-jets} and reduce to the independent
jets \(D^hu_m(0)\). They remain independent jointly with
coordinates of the reference matrix on a rational chart of \(SL_N\).
\end{proposition}
\begin{proof}
The change of coordinates has two invertible stages. At each
site, \eqref{eq:dif-cyclic-identity} is a binomial change of
polynomial basis. Fixing \(c_N,c_0\) fixes the leading coefficient
and determines the omitted \(b_{N-1,\epsilon}\) by the constant-term
relation. For each remaining \(m\), the \(h\)th difference uses
samples \(0,\ldots,h\) with coefficient \(\epsilon^{-h}\) on
the last sample. This triangular change is invertible on the
full window. Since \((E-1)/\epsilon\) reduces to \(D\),
Lemma~\ref{lem:dif-cyclic-jets} gives independence jointly with
the freely prescribed reference matrix.
\end{proof}

When different coefficients of the scalar difference equation are
sampled at different positions, the full list of coefficients at one site may be
unavailable. We then extract regular coordinates from the entire
finite sample vector.

\Needspace{10\baselineskip}
\begin{theorem}[Independent jet limits at arbitrary sampling positions]\label{thm:dif-arbitrary-samples}
For each \(1\le j<N\), choose a finite, possibly empty set
\(A_j\subset\mathbb C\). Different coefficients may be sampled
at the same position. Put \(n=\sum_{j=1}^{N-1}|A_j|\).
An invertible affine change over \(\mathbb C((\epsilon))\)
transforms the \(n\) samples
\[
 e^{\alpha\epsilon D}c_j,\qquad 1\le j<N,\quad \alpha\in A_j,
\]
into \(n\) regular functions whose reductions are algebraically
independent linear combinations of the jets \(D^ku_m\).
The new functions generate a polynomial algebra over
\(\mathbb C[[\epsilon]]\) whose special fiber embeds in
\(\mathcal J_{SL_N}\).
\end{theorem}
\begin{proof}
Rows are indexed by $(j,\alpha)$. Eliminating \(b_{N-1,\epsilon}\)
in \eqref{eq:dif-cyclic-identity} gives
\[
 c_j-c_j^{(0)}=\sum_{s=2}^N M_{js}\epsilon^s b_{N-s,\epsilon},
 \qquad
 M_{js}=[T^j]\left((T-1)^{N-s}+(-1)^s(T-1)^{N-1}\right).
\]
The square matrix \(M\) is nonsingular by the single-site
change in Proposition~\ref{prop:dif-consecutive-coeff}. The Taylor
expansion of the sample vector after subtracting $c_j^{(0)}$ from
each sample of $c_j$ is
\[
 \sum_{s=2}^N\sum_{k\geq0}
     \epsilon^{s+k} v_{s,k}\,D^k b_{N-s,\epsilon},
 \qquad (v_{s,k})_{j,\alpha}=M_{js}\alpha^k/k!.
\]
Every coefficient of a fixed power involves finitely many terms.
A row functional \(\ell\) annihilating every \(v_{s,k}\) is zero.
Indeed, for fixed \(k\),
invertibility of \(M\) forces
\(\sum_{\alpha\in A_j}\ell_{j,\alpha}\alpha^k=0\) for each \(j\).
The Vandermonde matrix at the distinct sampling positions for that \(j\) implies
\(\ell_{j,\alpha}=0\).

We filter the sample space by the spans of the \(v_{s,k}\)
with $s+k\le w$. Extending a basis at each weight gives a basis
adapted to this filtration. A dual vector of weight $w$ kills
every \(v_{s,k}\) of lower weight. It therefore kills the entire
series multiplying that vector, including all higher
\(\epsilon\)-corrections of the lower-weight \(b\)'s.

Applying this functional to the centered sample vector and
dividing by \(\epsilon^w\) therefore gives a regular coordinate.
Its reduction is a linear combination of the \(D^k u_{N-s}\)
with \(s+k=w\). At a fixed weight the matrix of these combinations
on the newly chosen columns is the identity, and different weights
use disjoint sets of jets. Lemma~\ref{lem:dif-cyclic-jets} gives
algebraic independence and the injection on the special fiber.
Both the change of basis and the row rescalings are invertible
over the Laurent series field.
\end{proof}

For \(N=3\), the two polynomials in the coefficient matrix are
\(T^2-T\) and \(2T-T^2\). If \(c_1\) is sampled at \(\alpha\) and
\(c_2\) at \(\beta\), one leading coordinate is \(u_1\). After
subtracting \(c_1^{(0)}\) and \(c_2^{(0)}\) from the respective samples,
their sum divided by \(\epsilon^3\) specializes at \(\epsilon=0\) to
\(u_0+(\beta-\alpha)Du_1\). Coincident sampling positions give
\(u_0\) itself. Distinct positions mix \(u_0\) with the derivative of \(u_1\) while preserving independence from the
first coordinate.

\subsection{Lifting scalar minor coordinates by divided differences}

In this subsection we compare the derivative columns of
Proposition~\ref{prop:dif-grass} with the coefficients at consecutive
sites in Proposition~\ref{prop:dif-consecutive-coeff}. We first
replace derivatives by divided differences. We then show that,
after inverting \(\epsilon\), the selected columns determine the
coefficients at \(LN\) consecutive sites rationally on a dense open set.

In type $A$, the lifted columns are $a_{m,\epsilon}=
F_\epsilon^{-1}\delta_\epsilon^m s_\epsilon$ for the orders of
Proposition~\ref{prop:dif-grass}. The entries are regular by
Proposition~\ref{prop:dif-scalar} and specialize to \(a_m\).
By Lemma~\ref{lem:dif-cyclic-jets}, the algebra generated by
the entries of these finitely many columns is polynomial and flat
over \(\mathbb C[[\epsilon]]\).
The Pl\"ucker exchanges are determinant identities over that algebra.

\Needspace{11\baselineskip}
\begin{proposition}\label{prop:dif-birational}
Fix the normalized matrix \(F_\epsilon\) at the reference point
and invert \(\epsilon\). The \(N-1\) free coefficients at each
of \(LN\) consecutive sites determine the columns
\[
 a_{m,\epsilon}=F_\epsilon^{-1}\delta_\epsilon^m s_\epsilon,
 \qquad m\in\mathcal S,
\]
where \(\mathcal S\) is as in Proposition~\ref{prop:dif-grass}.
Conversely, for generic values of their entries these columns
determine all \(LN(N-1)\) free coefficients by rational formulas.
Thus the two lists generate the same rational function field
over \(\mathbb C((\epsilon))\).
\end{proposition}
\begin{proof}
In coordinates of the normalized reference basis, the sampled
columns are $v_j=F_\epsilon^{-1}T^j s_\epsilon$. The triangular identity
\[
 v_j=\sum_{m=0}^j\binom jm\epsilon^m a_{m,\epsilon}
\]
expresses every column in that reference basis, with
\(a_{0,\epsilon},\ldots,a_{N-1,\epsilon}\) the standard basis.
Every \(N\) consecutive \(v_j\)'s have determinant
\(\epsilon^{\binom N2}\). Conversely, with the first \(N\) columns
fixed, any such continuations are parametrized by the \(N-1\) free
coefficients at each site. Cramer's rule gives the monic scalar
difference equation, and the consecutive determinants fix its
constant coefficient \((-1)^N\). The free coefficients therefore
parametrize an affine space.

The list through \(v_{(h+1)N-1}\), \(1\le h\le L\), has
\(hN(N-1)\) free parameters, as many as the selected entries
in that list. Their independence makes the map to the selected
entries dominant and generically finite. To prove birationality
we recover the omitted columns
\(a_{N,\epsilon},a_{2N,\epsilon},\ldots\) in order.

At step \(h\) we add \(N\) sampled columns
\(v_{hN},\ldots,v_{(h+1)N-1}\). This adds \(N\) consecutive
determinant conditions, one for each new last column. Once the
first \(h-1\) omitted columns have been recovered, the only
unknown is \(a_{hN,\epsilon}\). Each new \(v_j\) is a known
vector plus a scalar multiple of this unknown vector.
By alternation any determinant term using the unknown twice
vanishes. Thus the \(N\) conditions are affine linear in
the \(N\) entries of \(a_{hN,\epsilon}\).

At the generic point this consistent system has full column rank.
Otherwise it would admit a positive-dimensional affine family of
solutions preserving all the nonzero consecutive determinants.
Each solution would give a point of the coefficient space for
this list with the same selected entries, contradicting generic
finiteness. Solving the linear system therefore recovers
\(a_{hN,\epsilon}\) rationally. At \(h=L\) we have recovered
every column and hence the coefficients at all \(LN\) sites.
\end{proof}

\subsection{Lifting the oper normalization with fixed highest-weight columns}

In this subsection we lift the differential normalization in
every finite type while keeping the highest-weight columns fixed.
We first determine the allowed gauges. We then use their Lie
algebra to construct the required gauge order by order in
\(\epsilon\).

Proposition~\ref{prop:dif-general-slice} permits a torus gauge,
which can rescale the highest-weight columns. Here the columns
\(\mathcal W_\epsilon v_i\) are prescribed. Every right
\(N_+\)-gauge fixes them. We ask whether we can reach the same
normal form while also preserving the equations for their shifts.

Fix a Coxeter order and let \(R_\epsilon=\prod_i\exp(\epsilon f_i)\)
in that order. We start with a regular family
\(\mathcal W_\epsilon\) for which
\[
 A_\epsilon=\mathcal W_\epsilon^{-1}e^{-\epsilon Z}
 E(\mathcal W_\epsilon)\in R_\epsilon N_+ .
\]
Equivalently, \(A_\epsilon v_i=R_\epsilon v_i\) for the highest
weight vector \(v_i\) of each fundamental representation.

\Needspace{13\baselineskip}
\begin{lemma}\label{lem:dif-stabilizer}
Over \(K((\epsilon))\) the stabilizer in \(N_+\) of the
condition \(A_\epsilon\in R_\epsilon N_+\) is
\(N_+\cap R_\epsilon N_+R_\epsilon^{-1}\).
The regular elements of its Lie algebra form the module
\[
 \mathfrak s_\epsilon=
 \{X\in\mathfrak n_+[[\epsilon]]\mid
 \operatorname{Ad}_{R_\epsilon^{-1}}X\in\mathfrak n_+[[\epsilon]]\}.
\]
Evaluation at zero induces an isomorphism
\[
 \mathfrak s_\epsilon/\epsilon\mathfrak s_\epsilon
 \ \xrightarrow{\ \sim\ }\ \bigoplus_{j\ge2}\mathfrak g_j .
\]
\end{lemma}
\begin{proof}
A right gauge \(n\in N_+\) replaces \(A_\epsilon\) by
\(n^{-1} A_\epsilon E(n)\). Since \(E(n)\in N_+\), the stated
intersection is exactly the subgroup preserving \(R_\epsilon N_+\).
Substituting \(R_0=1\) in the condition on \(X\) would allow
all of \(\mathfrak n_+\). To determine which elements actually
lift, we consider the map on \(\mathfrak n_+[[\epsilon]]\)
\[
  X\longmapsto \epsilon^{-1}
     \big(\operatorname{Ad}_{R_\epsilon^{-1}}X
                    \bmod\mathfrak n_+\big).
\]
The map is regular because \(R_0=1\). At order zero its Cartan
component on \(\mathfrak g_1\) is \(-[f,\,\cdot\,]\), an isomorphism
onto the Cartan algebra. Thus the Cartan equations alone have
rank \(r\). Over the fraction field the full kernel also has
codimension \(r\). Indeed \(R_\epsilon\) has Bruhat length \(r\),
so the root decomposition gives
\(\dim(N_+\cap R_\epsilon N_+R_\epsilon^{-1})=\dim N_+-r\).
The Cartan equations therefore cut out the full kernel over the
field and hence on regular elements. Solving them for the
\(\mathfrak g_1\) components exhibits the kernel as a graph over
\(\bigoplus_{d\geq2}\mathfrak g_d[[\epsilon]]\). The graph reduces
to that space at zero. Exponentiation lifts every leading
differential Wronskian gauge.

\end{proof}

\Needspace{9\baselineskip}
\begin{proposition}\label{prop:dif-chart}
Let \(\mathcal W_\epsilon\) be a regular family with
\(A_\epsilon v_i=R_\epsilon v_i\) for every fundamental highest
vector \(v_i\). Then \(A_0=1\). There is a unique regular
right gauge in the stabilizer of Lemma~\ref{lem:dif-stabilizer}
that preserves the columns \(\mathcal W_\epsilon v_i\) and sends
\(A_\epsilon\) to
\(R_\epsilon\exp(\epsilon V_\epsilon)\) with
\(V_\epsilon\in(\ker\operatorname{ad}e)[[\epsilon]]\).
At \(\epsilon=0\) this gauge specializes to the right gauge in
\([N_+,N_+]\) of Proposition~\ref{prop:dif-rep} for \(\lambda_i=1\).
\end{proposition}
\begin{proof}
At \(\epsilon=0\) both \(E\) and \(e^{-\epsilon Z}\) act as the
identity, so \(A_0=\mathcal W_0^{-1}\mathcal W_0=1\). Hence
\(\epsilon^{-1}\log(R_\epsilon^{-1}A_\epsilon)\) is regular.
By Lemma~\ref{lem:dif-stabilizer}, the gauge of
Proposition~\ref{prop:dif-rep} lifts to a regular gauge preserving
\(R_\epsilon N_+\). After applying this lift, the constant term
\(V_0\) of the rescaled logarithm lies in the slice. Suppose that
\(\epsilon^{-1}\log(R_\epsilon^{-1}A_\epsilon)\) lies in the
slice through order \(k-1\), with \(k\ge1\).
A correction \(\exp(\epsilon^k X_\epsilon)\) with
\(X_\epsilon\in\mathfrak s_\epsilon\) changes
the order-\(k\) coefficient of the rescaled logarithm by
\(D X+[f+V_0,X]\), where \(X=X_\epsilon\bmod\epsilon\).
Expanding the right gauge transformation through order \(k+1\)
gives this change. The leading correction lies in principal
degrees at least two. Consequently the recursion of
Lemma~\ref{lem:dif-linear-gauge} starts with the image of
lowering in degree one. It determines \(X\) uniquely.
Any lift \(X_\epsilon\) in \(\mathfrak s_\epsilon\) gives the
same correction modulo \(\epsilon^{k+1}\) to the rescaled
logarithm. All these gauges preserve the prescribed columns.

The successive gauge transformations converge formally in
\(\epsilon\). If two limiting gauges differed, their first differing
coefficient would lie in the kernel of the same triangular
isomorphism, a contradiction.
\end{proof}

\Needspace{8\baselineskip}
\begin{corollary}\label{cor:dif-minor-lift}
Let the coefficients of \(U\) in the limiting oper \(D+f+U\)
vary freely on the formal disk. For each \(L\ge1\), the first
\(L\) blocks of Theorem~\ref{thm:dif-recon} admit regular lifts
using finitely many samples of the normalized matrix of
Proposition~\ref{prop:dif-chart}. Their coordinate functions
generate a flat commutative polynomial algebra over
\(\mathbb C[[\epsilon]]\) with special fiber \(\mathcal A_L\).
The chamber minors of the lifted factors satisfy the exchanges
of Theorem~\ref{thm:dif-cluster}.
\end{corollary}

\begin{proof}
With \(\mathcal W_\epsilon\) already in the normalized chart,
we substitute it for \(\mathcal W\) in the definition of \(H(t)\)
in Subsection~\ref{subsec:jet-relative}, obtaining \(H_\epsilon(t)\).
In \eqref{eq:dif-block} we replace \([t^M]H(t)\) by
\[
  \frac{1}{M!\,\epsilon^M}
    \sum_{j=0}^M(-1)^{M-j}\binom Mj H_\epsilon(j\epsilon).
\]
The alternating sum annihilates every power of \(t\) below
\(M\) and takes \(t^M\) to \(M!\,\epsilon^M\). Higher powers
remain divisible by \(\epsilon\) after the indicated division.
The expression is therefore regular and reduces to \([t^M]H\).
For the first \(L\) blocks the largest difference order is
\(L\max_i m_i\). Hence after inverting \(\epsilon\) the formulas
are rational in the samples
\[
 \mathcal W_\epsilon(u+j\epsilon),\qquad
 0\le j\le L\max_i m_i,
\]
since the Gauss denominators are units at the identity and
the unipotent logarithms are polynomial. This bound counts
samples of the normalized matrix. The gauge itself was
constructed order by order.

To see that all leading jets occur, we prescribe
$A_\epsilon=R_\epsilon\exp(\epsilon U(u))$ and solve
\[
 E(\mathcal W_\epsilon)=e^{\epsilon Z}\mathcal W_\epsilon A_\epsilon
\]
for \(\mathcal W_\epsilon\) on a formal disk.
The leading equation is the ordinary initial value problem.
At each subsequent order we identify the tangent space with
the Lie algebra by right translation. A correction of order
\(\epsilon^k\) then acts by multiplication on the left by
\(\exp(\epsilon^k X)\), with \(X\) Lie-algebra valued, so the
corrected matrix remains group-valued. The equation for \(X\)
is linear and inhomogeneous with leading derivative \(D\).
With zero initial value it has a unique Taylor solution and
imposes no condition on \(U\).

Choose polynomial coordinates on each copy of \(N_+\).
Their reductions are independent by Theorem~\ref{thm:dif-recon}.
The reduction argument in the proof of
Lemma~\ref{lem:dif-cyclic-jets} shows that their lifts generate
a polynomial algebra over \(\mathbb C[[\epsilon]]\), hence a
flat one, with special fiber \(\mathcal A_L\). The chamber minors
satisfy the exchanges of Theorem~\ref{thm:dif-cluster} because
these are polynomial identities on the product of the cells.
\end{proof}

\subsection{Poisson brackets on oper jets and rescaling the seed bracket in rank one}

In this subsection we distinguish three Poisson structures.
We first describe the ordinary bracket on the Bott--Samelson
cell and the Drinfeld--Sokolov \(\lambda\)-bracket on oper jets.
We then determine which powers of \(\epsilon\) make the bracket
inherited from the sampled universal \(q\)-Wronskian seed regular
on a two-coordinate chart in rank one.

The commutative lift of Corollary~\ref{cor:dif-minor-lift}
provides regular coordinates. To compare brackets we must also
specify how they act on these coordinates. By
Lemma~\ref{lem:dif-prefix-minors}, the first \(L\) blocks
parametrize an open Bott--Samelson cell. Its standard Poisson
bracket induces an ordinary Poisson bracket on
\(\mathcal A_L\subset\mathcal J_G\).

On the full jet algebra we have the Poisson vertex bracket of
the classical affine principal \(W\)-algebra \cite{dDSKV}.
For a vector space \(V\) write
\[
 \mathcal V(V)=\operatorname{Sym}\Bigl(\bigoplus_{j\ge0}D^j V\Bigr),
\]
where the derivation \(D\) sends the \(j\)th copy of \(V\) to the
next. A Poisson vertex bracket assigns to two elements \(P,Q\)
a polynomial \(\{P_\lambda Q\}\) in a formal variable \(\lambda\)
with coefficients in the differential algebra. With an invariant
nondegenerate form and the level absorbed in the current
normalization, the affine bracket on \(\mathcal V(\mathfrak g)\)
is determined by
\[
 \{a_\lambda b\}=[a,b]+(a|b)\lambda,\qquad a,b\in\mathfrak g.
\]
For \(\mathfrak p=\bigoplus_{j\le0}\mathfrak g_j\) in the principal grading,
the map $\rho(a)=\operatorname{pr}_{\mathfrak p}(a)+(f|a)$
extends uniquely to a differential algebra map \(\mathcal V(\mathfrak g)\to
\mathcal V(\mathfrak p)\). The reduced algebra and its bracket are
\[
 \mathcal W_{\mathrm{DS}}=
 \{P\in\mathcal V(\mathfrak p):
     \rho\{a_\lambda P\}=0\text{ for every }a\in\mathfrak n_+\},
 \qquad
 \{P_\lambda Q\}_{\mathrm{DS}}=\rho\{P_\lambda Q\}.
\]
In the last formula \(P,Q\) use their representatives in
\(\mathcal V(\mathfrak p)\subset\mathcal V(\mathfrak g)\).
By \cite[Theorem~3.14]{dDSKV}, the underlying commutative
differential algebra is isomorphic to
\(\mathcal J_G\), the polynomial algebra in the principal slice
coefficients and their derivatives. The generator in direction
\(p_i\) has principal weight \(m_i+1\). Powers of \(\lambda\)
encode derivatives of the delta distribution. The two derivative
rules are
\[
 \{DP_\lambda Q\}=-\lambda\{P_\lambda Q\},\qquad
 \{P_\lambda DQ\}=(D+\lambda)\{P_\lambda Q\}.
\]

\Needspace{17\baselineskip}
For example, the rank-one differential Miura factorization is
\((D+h)(D-h)=D^2+Q\), with \(Q=-Dh-h^2\). With the
free-current normalization \(\{h_\lambda h\}=\lambda\) and
\(L=-Q/2\), the Leibniz and derivative rules give
\[
 \{L_\lambda L\}=(D+2\lambda)L-\tfrac14\lambda^3 .
\]
Indeed the quadratic against quadratic terms give
\(hDh+\lambda h^2\), the cross terms give
\((D^2h+2\lambda Dh)/2\), and the bracket of the two derivative
terms supplies the cubic term. This is the Virasoro bracket in the chosen free-current normalization.

We turn to the sampled universal \(q\)-Wronskian seed. In rank
one we write \(\theta_k=\theta_{1,k}\) and \(Q_k=Q_{1,k}\).
Here \(Q\) denotes the differential oper coefficient, whereas the
sequence \((Q_k)\) satisfies the scalar difference equation
\[
 Q_{k-1}+Q_{k+1}=\theta_k Q_k
\]
of Subsection~\ref{subsec:cluster-mutation}. To recover \(Q\)
and its first derivative we will need two consecutive samples
of the coefficient \(\theta_k\).

Take \(v_j=\epsilon^{-1/2}T^j s_\epsilon\) with the determinant
normalization of Lemma~\ref{lem:dif-unit-det}. The half-integral
powers combine to give integral powers in each two-column minor.
Adjacent columns have determinant one. Set
\[
 x=\det(v_0,v_2),\qquad y=\det(v_1,v_3),\qquad H=\det(v_0,v_3).
\]
The Pl\"ucker relation gives \(xy=1+H\), and \(y=E(x)\).
In increasing lattice order \(v_{k+1}=\theta_k v_k-v_{k-1}\).
Thus \(x=\theta_1\) and \(y=\theta_2\).

This identity is also a cluster exchange. As in
Subsection~\ref{subsec:cluster-mutation}, the mutations at \(1\)
and then \(2\) in the principal seed give \(x=\theta_1\) and
\(H=X_1=\theta_1\theta_2-1\). The next mutation at \(1\)
replaces \(x\) by \((1+H)/x=y\).

The scalar operator at the first site is \(T^2-xT+1\).
By \eqref{eq:dif-cyclic-identity}, the rescaled coefficient
\(U_\epsilon=(2-x)/\epsilon^2\) is regular and reduces to \(Q\).
One might try to recover a second coordinate by centering \(H\), the
other variable of the same seed. For
\(V_\epsilon=(3-H)/(4\epsilon^2)\), the exchange gives
\[
 V_\epsilon=\tfrac12\big(U_\epsilon+E(U_\epsilon)\big)
    -\tfrac14\epsilon^2 U_\epsilon E(U_\epsilon).
\]
The centered coordinates \(U_\epsilon,V_\epsilon\) therefore
both reduce to \(Q\). To retain the first derivative as well,
we use the difference of the adjacent samples,
\[
 J_\epsilon=\frac{x-y}{\epsilon^3}
      =\frac{x^2-1-H}{\epsilon^3x}
      =\frac{E(U_\epsilon)-U_\epsilon}{\epsilon}
\]
which reduces to \(DQ\). By Lemma~\ref{lem:dif-cyclic-jets},
\(Q\) and \(DQ\) are independent as the oper varies.
Writing the newly chosen sample first reverses the pair
\((x,y)\). This acts by
\[
 (U_\epsilon,J_\epsilon)\longmapsto
 (U_\epsilon+\epsilon J_\epsilon,-J_\epsilon).
\]
Lattice translation, by comparison, advances both samples.

\Needspace{17\baselineskip}
We use the sign convention of Example~\ref{alg:rank-one}.
The simple reflection sends the fundamental weight \(\omega\)
to \(-\omega\), and \((\omega,\omega)=1/2\).
For the principal minors in increasing lattice order,
Lemma~\ref{alg:principal-coefficient-comparison} and
Theorem~\ref{alg:canonical-lattice} therefore give
\[
 \{Q_i,Q_j\}=\frac{(-1)^{j-i}-1}{4}\,Q_iQ_j,\qquad j>i .
\]
Applying the product rule to $\theta_k=(Q_{k-1}+Q_{k+1})/Q_k$
on the principal torus gives
$\{x,y\}=1-xy=-H$, hence $\{H,x\}=Hx$.
Reversing the lattice orientation reverses the sign of the
bracket and leaves the order of its pole unchanged.

On this two-coordinate chart, regularity of the bracket means
that it sends pairs of elements of
\(\mathbb C[[\epsilon]][U_\epsilon,J_\epsilon]\) to that same
algebra. Since \(\epsilon\) is central, such a bracket descends
after reduction modulo \(\epsilon\).

\Needspace{15\baselineskip}
\begin{proposition}[Regular rescalings in rank one]\label{prop:dif-pole}
Let \(\epsilon\) be central and take the seed convention
\(\{H,x\}=Hx\), with \(xy=1+H\). In the independent coordinates
\(U_\epsilon=(2-x)/\epsilon^2\) and \(J_\epsilon=(x-y)/\epsilon^3\)
we have
\[
 \{U_\epsilon,J_\epsilon\}=-\epsilon^{-5}H,\qquad
 H\bmod\epsilon=3.
\]
For \(a\in\mathbb Z\), the bracket \(\epsilon^a\{\cdot,\cdot\}\)
preserves \(\mathbb C[[\epsilon]][U_\epsilon,J_\epsilon]\)
if and only if \(a\ge5\). The induced ordinary bracket on
\(\mathbb C[Q,DQ]\) satisfies \(\{Q,DQ\}=-3\) for \(a=5\)
and vanishes for \(a>5\).
\end{proposition}

\begin{proof}
Since \(y=(1+H)/x\), we have \(\{x,y\}=-H\).
The two changes of scale contribute \(\epsilon^{-2}\) and
\(\epsilon^{-3}\), giving the displayed pole. In these coordinates
\[
 H=(2-\epsilon^2 U_\epsilon)
          (2-\epsilon^2U_\epsilon-\epsilon^3J_\epsilon)-1 .
\]
The constant term is \(3\), so regularity requires \(a\ge5\).
For such \(a\) the bracket of the generators belongs to the
indicated algebra, and the Leibniz rule gives sufficiency.
Its reduction is \(-3\) at \(a=5\) and zero at \(a>5\).
\end{proof}

Changing generators of this regular algebra cannot remove the
pole of the original bracket. More generally, if a specialization
with central step sends \(H,x\) to \(3,2\), regularity would
force \(\{H,x\}\) to reduce to zero, since both limits are
constant. Yet \(Hx\) reduces to six.

The regular ordinary bracket at \(a=5\) is defined on two
coordinates. For the reduced \(q\)-deformed \(W\)-algebra in
type \(A\), the passage to the classical \(W\)-algebra using
renormalized generators is studied in \cite{ChoiSuh}.
Recovering the Drinfeld--Sokolov bracket on the full jet algebra
would also require its entire \(\lambda\)-dependence, including
the cubic term in rank one.

The construction of the coordinates raises a different question.
Corollary~\ref{cor:dif-minor-lift} starts with a regular family
in a prescribed gauge. For which families of lattice data in
\eqref{eq:highest-frame} can one obtain this normalization and
the same differential Wronskian limit starting from the original
discrete matrices?

\appendix

\section{Generation and finite normalization (proofs for Section~\texorpdfstring{\ref*{sec:ordinary-generation}}{13})}
\label{app:ordinary-generation}

In this appendix we prove the auxiliary results of
Section~\ref{sec:ordinary-generation} on changes of cut and
homogeneous lifts for the principal seed. We then use them to
recover the fundamental rows in types \(B_n,C_n\) and the adjoint
row in types \(G_2,F_4\). Finally, we prove that the basic affine
coordinate ring is finite over the algebra generated by the
fundamental extremal coefficients.

\subsection{Changes of cut and Weyl translates}
\label{apx:a-weyl}

In this subsection we first change the Coxeter order while
keeping \(g_0\) fixed. We then move the cut across one simple-root
factor and compute the effect on the coefficients at \(g_0\).
As in Subsection~\ref{sec:ordinary-classical}, we write
\(H_k=g_k^{-1}\), so \(H_0=W_0\).

\begin{proof}[Proof of Lemma~\ref{lem:ordinary-coxeter}]
\textit{Changing the Coxeter order with the initial group coordinate fixed.}\par\nobreak
\noindent
In types \(B_n,C_n,F_4,G_2\) let \(h\) be the Coxeter number and
put \(m=h/2\). For every Coxeter word \(c\), the word \(c^m\)
is a reduced expression for \(w_0\). Thus both bi-infinite words
decompose into blocks for \(w_0\), with a common block boundary
at \(g_0\). For either word, the product of the elementary factors
parametrizes \(N_+\dot w_0\) by the root-subgroup coordinates
described immediately after \eqref{eq:section}. Equating the two
parametrizations of a block product gives a polynomial change of
Steinberg parameters with polynomial inverse. Since the block
product is unchanged, fixing the group coordinate at one endpoint
also fixes it at the other.

The same factorization applies to each rank-two braid, including
those of lengths four and six. At the cut after position \(p\)
with root \(i\), the chamber function in
\eqref{eq:ordinary-fr-highest-signed} is
\(\Delta_{\omega_i,\omega_i}(F(p)^{-1})\), since \(K(p)=1\)
throughout the positive word. These are the minors at the successive
cuts in Proposition~\ref{input:valued-chamber-moves}. Equality of
the two rank-two products fixes the group elements at both end
cuts, so the proposition gives the mutations of the internal
chamber functions and their exchange columns with the boundary
minors fixed.

Every simple root occurs in each block.
Two root intervals internal to different blocks have disjoint endpoints
and cannot interlace. The Cartan multiplicity of an edge affects the
value of an interlacing entry but does not change which intervals
interlace. Thus only intervals meeting a cut can connect its two
sides, and each cut variable has finitely many neighbors.
Lemma~\ref{lem:fr-finite-support} identifies the principal cluster algebras
and their upper cluster algebras under the blockwise change of coordinates. In either direction a
given coordinate involves only finitely many parameters, all in its
block, together with its endpoint group coordinate when needed.
A finite product from the initial group coordinate gives any
endpoint at a finite lattice index. In particular, the change fixes
the common boundary $g_0$. The horizontal action on group coordinates
commutes with changing the root parameters within each block, which
proves equivariance.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ordinary-cut-seed}]
\textit{Rotation of a principal seed.}\par\nobreak
\noindent
For a Coxeter word $iU$ and its rotation $Ui$, the product of the
section factors in $U$ at time $k$ is denoted by $U_k$.
The rotated coordinates are
\[
 g'_k=z_i(\theta_{i,k})^{-1}g_k,\qquad
 \theta'_{i,k}=\theta_{i,k+1},\qquad
 \theta'_{j,k}=\theta_{j,k}\quad(j\ne i).
\]
The relation $g_k g_{k+1}^{-1}=z_i(\theta_{i,k})U_k$ implies
$g'_k(g'_{k+1})^{-1}=U_kz_i(\theta_{i,k+1})$. The inverse change
of coordinates is given by
$\theta_{i,k}=\theta'_{i,k-1}$ and
\(g_k=z_i(\theta'_{i,k-1})g'_k\).

We have \((g'_k)^{-1}=H_kz_i(\theta_{i,k})\). The factor
\(z_i(\theta_{i,k})\) fixes \(v_{\omega_j}\) for \(j\ne i\),
while \(U_k\) fixes \(v_{\omega_i}\). Hence
\[
 (g'_k)^{-1}v_{\omega_i}
   =H_kz_i(\theta_{i,k})U_kv_{\omega_i}
   =H_{k+1}v_{\omega_i}.
\]
The pullback therefore sends \(Q^{\rm rot}_{i,k}\) to
\(Q_{i,k+1}\) and \(Q^{\rm rot}_{j,k}\) to \(Q_{j,k}\) for
\(j\ne i\). This index shift preserves the endpoints of each
elementary root interval, hence also the exchange columns and
their Cartan multiplicities.

\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ordinary-norm}]
\textit{Changing the cut and reflecting a weight.}\par\nobreak
\noindent
By Lemma~\ref{lem:ordinary-coxeter} we can place \(i\) first or
last without changing \(g_0\). Lemma~\ref{lem:ordinary-cut-seed}
then allows us to move the cut across that letter. For
\(f_\phi(g)=\phi(gv_-)\), the dual action gives
\(f_\phi(ag_0)=f_{a^{-1}\phi}(g_0)\). Moving the cut forward
uses \(a=z_i(t)^{-1}\), and moving it back uses \(a=z_i(u)\),
where \(t,u\) are the respective root parameters. Thus if
\(f_\phi(g_0)\in\OrdCl_G\), the algebra contains both
\[
 f_{x_i(t)\dot s_i\phi}(g_0),\qquad
 f_{\dot s_i^{-1}x_i(-u)\phi}(g_0).
\]
Expanding in \(t\) and \(u\), respectively, gives a matrix
coefficient at \(g_0\) for each power.
By Lemma~\ref{lem:ordinary-theta} both parameters belong to
\(\OrdCl_G\).

We write $p=\langle\lambda,\alpha_i^\vee\rangle$. If $p\ge0$, we expand
$x_i(-u)=\exp(-u e_i)$ in the second expression. Its constant term
is $f_{\dot s_i^{-1}\phi}$.
For every $a\ge1$ with $e_i^a\phi\ne0$, the covector
$\dot s_i^{-1}e_i^a\phi$ has weight $s_i(\lambda+a\alpha_i)$,
whose squared norm is
\[
 \|\lambda+a\alpha_i\|^2
   = b+(ap+a^2)\|\alpha_i\|^2>b .
\]
By hypothesis every corresponding coefficient is in $\OrdCl_G$.
Their polynomial multiples can therefore be subtracted inside the
cluster algebra, leaving $f_{\dot s_i^{-1}\phi}$. If $p<0$, the
first coefficient has constant term $f_{\dot s_i\phi}$. Its other
weights $s_i\lambda+a\alpha_i$ have squared norms
$b+(-ap+a^2)\|\alpha_i\|^2>b$, and the same subtraction applies.
Thus either lift of $s_i$ sends $K_\lambda$ into $K_{s_i\lambda}$,
since the lifts differ by a scalar on a weight space. Applying the
same inclusion to $s_i\lambda$ gives equality. Composition over a
word in the simple reflections proves the assertion for every $w$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ordinary-cyclic}]
\textit{One generating coefficient per Weyl orbit.}\par\nobreak
\noindent
We use descending induction on the finite set of squared weight
norms. At norm $b$, the induction hypothesis supplies all
coefficients at larger norms. This condition is vacuous at the
largest norm.
For each orbit at norm $b$, the chosen vector lies in $K_\lambda$
at its representative weight $\lambda$. Lemma~\ref{lem:ordinary-norm}
makes $K_\lambda$ invariant under the stabilizer, so the spanning
hypothesis forces $K_\lambda=V^*_\lambda$. By the same lemma,
this equality holds at every weight in the Weyl orbit.
Descending through all norms proves that $f_\phi\in\OrdCl_G$ for every $\phi\in V^*$.
\end{proof}

\subsection{Homogeneous lifts of unipotent minors}
\label{apx:a-lifts}

\begin{proof}[Proof of Lemma~\ref{lem:positive-root-degrees}]
\textit{Degrees $a_j$ on the conjugate $h_*N_{>0}h_*^{-1}$.}\par\nobreak
\noindent
By \eqref{eq:conjugation-of-minor-lifts}, the chamber minors in the
inverse-lift convention on \(h_*N_{>0}h_*^{-1}\) take the same
positive values as the minors in
Proposition~\ref{input:positive-chamber-coordinates} on \(N_{>0}\).
Subtraction-free mutation makes all cluster monomials positive on
this conjugate locus. The locus is Zariski dense because the positive
factorization coordinates range over a real open set in a rational
chart. To see why left multiplication by \(x_j(-t)\) preserves this
locus for \(t>0\), we use a reduced word for \(w_0\) starting with \(j\).
On \(N_{>0}\), left multiplication by \(x_j(t)\) adds \(t\) to the
first factorization parameter. Conjugation by \(h_*\) reverses the sign.

For a regular function $f$ positive on this locus, the coefficient
of $t^{a_j(f)}$ in $f(x_j(-t)n)$ is the value at $n$ of the
nonzero regular function $(-1)^{a_j(f)}(e_j^\dagger)^{a_j(f)}f/a_j(f)!$.
For generic $n$ in the locus, this is the leading coefficient.
It is positive since $f(x_j(-t)n)>0$ for every $t>0$. Taking $n$
generic for both $f$ and $g$, we see that the leading terms cannot
cancel in the sum. Thus
\[
 a_j(fg)=a_j(f)+a_j(g),\qquad
 a_j(f+g)=\max\{a_j(f),a_j(g)\}.
\]
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:homogeneous-frozen-row-mutation}]
\textit{Mutation of the added homogeneous rows.}\par\nobreak
\noindent
Let \(D\) have as its columns the degrees of the lifts of all
variables of the original seed, including its frozen variables.
Let \(P\) and \(N\) be the degrees of the two exchange monomials \(M_+\) and \(M_-\) at \(k\), and put
\(\delta=\max(P,N)\) componentwise. Since \(DB_{\bullet k}=P-N\),
column \(k\) of the added rows \(C=-DB\) has positive part
\(\delta-P\) and negative part \(\delta-N\).
After mutation, the original matrix becomes \(B'=\mu_k B\), and
the degree matrix \(D'\) has \(D'_k=\delta-D_k\) and
\(D'_j=D_j\) for \(j\ne k\). Substituting the matrix mutation
formula into \(-D'B'\) gives
\[
 \begin{aligned}
 (-D'B')_{\bullet k}&=-C_{\bullet k},\\
 (-D'B')_{\bullet j}
 &=C_{\bullet j}+(\delta-P)[b_{kj}]_+
                    -(\delta-N)[-b_{kj}]_+
                    &&(j\ne k).
 \end{aligned}
\]
Indeed, the contribution from the \(k\)-th degree column changes
by \(\delta b_{kj}\), and the other columns contribute
\(-P[b_{kj}]_++N[-b_{kj}]_+\).
These are exactly the mutation rules for the added frozen rows.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ordinary-minimal-lifting}]
\textit{Minimal homogeneous lifting in every finite type.}\par\nobreak
\noindent
By Proposition~\ref{input:flag-minor-lift}, the multidegree of the
lift of \(f\) is \(\lambda(f)\). For an exchange
\(x_kx'_k=M_++M_-\), the monomials \(M_\pm\) are positive on the
locus of Lemma~\ref{lem:positive-root-degrees}. The degree identities
there give \(\lambda(x_k)+\lambda(x'_k)=\delta\), where
\(\delta_j=\max\{a_j(M_+),a_j(M_-)\}\). With
\(d^\gamma=\prod_j d_j^{\gamma_j}\) for a nonnegative multidegree
and \(\widetilde M_\pm\) the monomials in the lifted variables, the
homogeneous exchange identity is
\[
 \widetilde x_k\widetilde x'_k
  =d^{\delta-\lambda(M_+)}\widetilde M_+
   +d^{\delta-\lambda(M_-)}\widetilde M_- .
\]
Indeed, both sides have degree $\delta$ and restrict to the same
function on $N_+$. Left $N_-$-invariance and homogeneity under $H$
recover the function on the dense cell $N_-HN_+$ from its restriction
to $N_+$.

On $HN_+$, each lift is the product of its restriction to $N_+$
and a character of $H$. Since $G$ is simply connected, the fundamental
characters $d_j|_H$ are algebraically independent and generate the
rational function field of $H$. Over this field, dividing the lifts by
their characters recovers the original seed variables on $N_+$.
It follows that the lifts and the $d_j$ are jointly algebraically
independent and generate the function field of the basic affine space.

Lemma~\ref{lem:homogeneous-frozen-row-mutation} identifies the
powers of the boundary minors with the mutated frozen rows.
The exchanged variable is the minimal lift of \(x'_k\) in the
mutated seed. Induction gives compatibility with every finite
mutation sequence.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ordinary-interval-realization}]
\textit{Reachability of an extremal homogeneous lift.}\par\nobreak
\noindent
Any reduced word for \(w\) extends to a reduced word
\(\mathbf i=(i_1,\ldots,i_N)\) for \(w_0\).
Its initial segment for \(w\) has length \(L=\ell(w)\).
The suffix after position \(L\) contains the letter \(s\), since
otherwise it would fix \(\omega_s\) and give \(\mu=\nu\). If \(j\) and
\(k\) are its first and last occurrences in this suffix, then the
letters in positions $L+1,\ldots,j-1$ and $k+1,\ldots,N$ fix
$\omega_s$. Thus
\[
 w_{\le j-1}\omega_s=w\omega_s,
 \qquad w_{\le k}\omega_s=w_0\omega_s.
\]

The interval order for Proposition~\ref{input:unipotent-interval-seeds}
is
\[
 \sigma=(j,j+1,\ldots,k,j-1,j-2,\ldots,1,k+1,k+2,\ldots,N).
\]
Every initial segment of $\sigma$ is an interval. At stage $k-j+1$,
the two extremal indices in the interval formula are $\mu$ and
$\nu$. Conjugation by $h_*$ translates the formula to the inverse-lift
convention used for the homogeneous chamber seed.

We first pass to the reduced-word seed for \(\mathbf i\) by
rank-two braid moves, including the moves of lengths four and
six in Proposition~\ref{input:valued-chamber-moves}. We then
use the interval order \(\sigma\) above to reach a seed
containing \(\Delta_{\mu,\nu}|_{N_+}\).
Lemma~\ref{lem:ordinary-minimal-lifting} lifts both mutation
sequences and gives the required minimal homogeneous lift.

\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ordinary-homogeneous-seed}]
\textit{The homogeneous seed inside the principal seed.}\par\nobreak
\noindent
Restricting the strip to \(N_+\) sets the principal flag minors
\(d_i=Q_{i,0}\) equal to \(1\). By \eqref{eq:ordinary-anchor-minor}
and the comparison of columns in the proof of
Lemma~\ref{lem:initial-frame-chamber-field}, deleting their rows
gives the unipotent seed of \(c^{-m}\) with all arrows reversed.

Each remaining chamber minor has fundamental degree
$\omega_i$ and restricts to a nonconstant function. Indeed, its
extremal column has weight different from $\omega_i$, so the
minor vanishes at the identity, while some element of $N_+$ moves
that extremal vector to a vector with nonzero highest component.
In the componentwise order on multidegrees, only zero lies strictly
below $\omega_i$, and every function of degree zero is constant.
Hence these chamber minors are the minimal homogeneous lifts.
Let \(B\) be the matrix with the rows at level zero deleted,
and \(D\) the matrix of degrees of these lifts. Since the degrees
of the \(d_i\) form the standard basis, homogeneity forces the
deleted rows to be \(-DB\). Thus the same reversal of arrows
identifies the entire strip with the homogeneous seed.

Every finite sequence of mutations at internal vertices of the
strip gives the same functions in the global seed. Indeed, the
outside rows are initially zero on the internal columns, and
each internal mutation preserves these zero entries by the
exchange-matrix formula.

\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ordinary-arbitrary-prefix}]
\textit{Degree and right weight of a lifted minor.}\par\nobreak
\noindent
Lemmas~\ref{lem:ordinary-interval-realization} and
\ref{lem:ordinary-homogeneous-seed} give reachability and, in the
fixed-group types, membership in the global principal cluster algebra.
Let \(\phi_\mu\) be the extremal row covector and \(v_\nu\)
the lowest vector in \(V(\omega_s)\). The \(\alpha_j\)-string
through the extremal weight \(\mu\) gives
\[
 \max\{a:\phi_\mu e_j^a\ne0\}
       =\max\{\langle\mu,\alpha_j^\vee\rangle,0\}.
\]
For this maximal \(a\), the covector \(\phi_\mu e_j^a\) pairs
nontrivially with some \(n v_\nu\), since these vectors span
\(V(\omega_s)\) as \(n\) ranges over \(N_+\). Thus restriction
to \(N_+\) preserves the last nonzero order of differentiation
along \(x_j\). Proposition~\ref{input:flag-minor-lift} now
gives the degree \(\mu^+\).
Under $n\mapsto hnh^{-1}$, the restricted minor has character
$\mu-\nu$. A homogeneous lift of dominant degree $\mu^+$ and right
weight $\gamma$ has conjugation character $\mu^+-\gamma$.
Equating these two characters gives $\gamma=\mu^+-\mu+\nu$.
\end{proof}

\subsection{Generation in types \texorpdfstring{\(B_n\) and \(C_n\)}{Bn and Cn}}
\label{apx:a-classical}

\begin{proof}[Proof of Lemma~\ref{lem:ordinary-B-multiplicities}]
\textit{Odd orthogonal exterior weight spaces.}\par\nobreak
\noindent
The standard module has a weight basis $v_j,v_{-j},v_0$ in which
the invariant symmetric form pairs opposite weights $e_j,-e_j$
and $v_0$ spans the zero-weight line. A basis wedge whose weight
has $a$ nonzero coordinates uses the prescribed $a$
signed vectors, $s$ opposite pairs among the unused coordinates,
and $v_0$ with multiplicity $\varepsilon\in\{0,1\}$. Thus
\[
                 k=a+2s+\varepsilon,\qquad q=n-a.
\]
For each $0\le a\le k$, the parity of $k-a$ determines
$\varepsilon$ and then $s$. Since $k<n$, there are at least $s$
unused pairs. All signed supports of size $a$ have squared norm $a$
and form one Weyl orbit. For a fixed weight the $s$-subsets $J$ of
the $q$ unused pairs index its basis wedges.

On the unused coordinates, the stabilizer contains a signed
permutation group $W(B_q)$. The sign change at $j$ interchanges
$v_j$ and $v_{-j}$ and sends $v_0$ to $-v_0$, preserving both
the symmetric form and the determinant. It acts on the wedge line
indexed by $J$ by the scalar $(-1)^{\mathbf1_{j\in J}+\varepsilon}$.
The joint characters of the sign changes are distinct for distinct
subsets $J$. A subspace invariant under the sign changes is
therefore a sum of these one-dimensional eigenspaces. Permutations
of the unused coordinates act transitively on the $s$-subsets,
so the only invariant sums are zero and the whole weight space.
Two normalizer lifts of a stabilizing Weyl element differ by a torus
element, which acts on this weight space by a scalar. The conclusion
thus holds for all choices of lifts.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:ordinary-B-generation}]
\textit{Generation of the decorated coordinate ring in type $B$.}\par\nobreak
\noindent
For the simple roots $e_i-e_{i+1}$, $i<n$, and $e_n$, the
fundamental weights are
\[
 \omega_k=e_1+\cdots+e_k\quad(k<n),\qquad
 \omega_n=\tfrac12(e_1+\cdots+e_n).
\]
For each fundamental weight, the initial principal minor gives
one extremal coefficient. These weights have maximal norm in their
modules, so Lemma~\ref{lem:ordinary-norm} gives all their Weyl
translates. In particular this exhausts the minuscule spin
representation \(V(\omega_n)\).
For \(k<n\), the weights used for the nonextremal orbits are
\[
 \mu_{k,a}=\omega_k-\omega_n-\omega_a\qquad(0\le a<k),
 \qquad \omega_0=0.
\]
The \(e\)-coordinates of \(\mu_{k,a}\) are $-1/2$ in positions $1,\ldots,a$,
$+1/2$ in positions $a+1,\ldots,k$, and $-1/2$ thereafter.
Every such signed half-sum belongs to $W\omega_n$.
The expression in fundamental weights gives
$\mu_{k,a}^+=\omega_k$. Lemma~\ref{lem:ordinary-arbitrary-prefix}
therefore gives a nonzero coefficient of degree $\omega_k$ and
right weight
\[
                    \omega_k-\mu_{k,a}-\omega_n=\omega_a.
\]
Together with the extremal coefficients, these give one nonzero
coefficient at each squared norm $0\le a\le k$.
By Lemma~\ref{lem:ordinary-B-multiplicities}, there is one orbit
at each norm, and its weight space is spanned by the stabilizer
translates of any nonzero vector.
Corollary~\ref{cor:ordinary-cyclic} therefore gives all of $F_k$.

The basic affine ring is generated by the fundamental coefficient
spaces under Cartan multiplication. We have obtained every such
space, including the spin space, in $\OrdCl_G$.
Lemma~\ref{lem:ordinary-theta} also puts every independent section
parameter in $\OrdCl_G$, so \eqref{eq:ordinary-rings} gives
$\InvRing_G\subseteq\OrdCl_G$. Lemma~\ref{lem:ordinary-regular}
supplies the other two inclusions.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:subset-permutation-kernel}]
\textit{The kernel of the subset contraction.}\par\nobreak
\noindent
For \(s=0\) the kernel is the one-dimensional trivial representation.
On each level \(P_r\), the operator \(D\) sums over all ways to
delete one element, with \(D=0\) on \(P_0\). Its adjoint \(U\)
in the orthonormal subset bases sums over all one-element extensions.
For \(s\ge1\), both \(DU\) and \(UD\) act on \(P_{s-1}\).
Their common off-diagonal terms exchange an element
of a subset for an element of its complement. The diagonal
coefficients are respectively $q-s+1$ and $s-1$, and hence
\[
 DU-UD=(q-2s+2)\operatorname{id}_{P_{s-1}} .
\]
Here $q\ge2s$ and $UD$ is positive semidefinite, so $DU$ is positive
definite. It follows that $U$ is injective, $D$ is surjective, and
$P_s=U(P_{s-1})\oplus\ker D$ is an orthogonal decomposition into
$\mathfrak S_q$-submodules. The kernel has dimension
$\binom qs-\binom q{s-1}>0$.

An endomorphism of $P_s$ commutes with all permutations precisely
when its matrix entries are constant on the orbits of ordered pairs
of $s$-subsets. Since $q\ge2s$, there are $s+1$ such orbits,
distinguished by intersection size. Starting with the trivial
module $P_0$, we assume inductively that $P_{s-1}$ is a sum of $s$
pairwise nonisomorphic irreducibles. By semisimplicity and Schur's
lemma, the dimension $s+1$ of the commuting algebra of $P_s$ is the
sum of the squares of its irreducible multiplicities. The constituents
of $U(P_{s-1})$ account for $s$ of these dimensions. A repeated
constituent would raise its contribution from $1$ to at least $4$.
Thus $\ker D$ is a single new irreducible, occurring with multiplicity
one.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ordinary-C-multiplicities}]
\textit{Symplectic primitive exterior weight spaces.}\par\nobreak
\noindent
Choose a symplectic basis with \(\langle v_j,v_{-j}\rangle=1\).
For a weight with \(a=k-2s\) specified signed coordinates, write
the fixed unpaired vectors first in the basis wedge, followed by
the \(s\) pairs \(v_j\wedge v_{-j}\) in increasing order of \(j\).
The set of pair indices among the \(q=n-a\) unused coordinates
determines the wedge. Symplectic sign changes on these coordinates
fix the pair wedges, and interchanging two pairs gives no sign.
Contraction deletes one adjacent pair at a time, with the same
sign for every pair. With this convention the contraction is
\[
 D:P_s\longrightarrow P_{s-1},\qquad
 D e_J=\sum_{j\in J}e_{J\setminus\{j\}},
\]
where $P_s$ is the permutation representation on $s$-subsets
of a $q$-element set and $P_{-1}=0$. The case $s=0$ gives a one-dimensional weight space. For $s\ge1$,
the desired multiplicity space is $\ker D$, and $q\ge2s$ since $k\le n$.

Lemma~\ref{lem:subset-permutation-kernel} gives the dimension and
irreducibility under permutations of the unused pairs, and hence
under the full weight stabilizer. Signed permutations act transitively
on signed supports of size \(a\), giving the single Weyl orbit.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:ordinary-C-generation}]
\textit{Generation of the decorated coordinate ring in type $C$.}\par\nobreak
\noindent
In the coordinates with simple roots $e_i-e_{i+1}$ for $i<n$
and $2e_n$, the fundamental weights are
\(\omega_k=e_1+\cdots+e_k\) for \(1\le k\le n\). For \(2\le k\le n\)
and \(1\le s\le\lfloor k/2\rfloor\), we use the longest element
\(w_0^K\) of the parabolic subgroup on \(K=I\setminus\{k\}\).
Its \(A_{k-1}\) factor reverses the first \(k\) coordinates, giving
\[
 \mu=w_0^K\omega_s=e_{k-s+1}+\cdots+e_k.
\]
The consecutive coordinate differences show that the sole positive
simple-coroot pairing of $\mu$ is $1$ at $k$. This includes $k=n$,
where the last coroot is $e_n$. Thus $\mu^+=\omega_k$.
Lemma~\ref{lem:ordinary-arbitrary-prefix} supplies a nonzero
coefficient of degree $\omega_k$ at right weight
\[
 \omega_k-\mu-\omega_s=e_{s+1}+\cdots+e_{k-s},
\]
of squared norm $k-2s$, with the empty sum interpreted as zero.

The initial principal minor supplies the extremal weight at norm
$k$. Together with the coefficients of right weights of squared
norm $k-2s$, this gives one nonzero vector in each orbit of weights of $V(\omega_k)$. The
irreducibility in Lemma~\ref{lem:ordinary-C-multiplicities} implies
that each such vector spans its weight space under the stabilizer.
Corollary~\ref{cor:ordinary-cyclic} therefore gives every coefficient
of $F_k$. For $k=1$ the vector representation is minuscule, so its
initial extremal coefficient already meets the same criterion.
Consequently $\OrdCl_G$ contains all fundamental coefficient spaces
and, by Lemma~\ref{lem:ordinary-theta}, every section parameter.
Cartan multiplication and \eqref{eq:ordinary-rings} give
$\InvRing_G\subseteq\OrdCl_G$, and
Lemma~\ref{lem:ordinary-regular} completes the equality.
\end{proof}

\subsection{Adjoint coefficients in types \texorpdfstring{\(G_2\) and \(F_4\)}{G2 and F4}}
\label{apx:a-adjoint}

\begin{proof}[Proof of Proposition~\ref{prop:ordinary-g2-adjoint}]
\textit{The complete adjoint coefficient space in type $G_2$.}\par\nobreak
\noindent
We label the long root \(1\) and the short root \(2\).
The nonzero weights of \(V(\omega_2)\) are the short roots
\[
 (0,\pm1),\qquad (\pm1,\mp1),\qquad(\pm1,\mp2)
\]
in fundamental-weight coordinates. Each has multiplicity one,
and all six lie in the extremal orbit. Since these weights have
maximal norm, Lemma~\ref{lem:ordinary-norm} carries the principal
minor to all six coefficient lines. In the adjoint representation
$V(\omega_1)$, the extremal orbit consists of the long roots, so
the same argument gives all long-root coefficients.

For the other adjoint weights, Lemma~\ref{lem:ordinary-arbitrary-prefix}
applies at the short node to the roots
\[
 \mu=\omega_1-2\omega_2,
 \qquad \mu'=\omega_1-\omega_2
\]
in $W\omega_2$. Both have positive part $\omega_1$. Since
$w_0\omega_2=-\omega_2$, their minimal homogeneous lifts have
degree $\omega_1$ and respective right weights
\[
 \omega_1-\mu-\omega_2=\omega_2,
 \qquad \omega_1-\mu'-\omega_2=0.
\]
Both lifts are nonzero. Only the long roots have greater norm
than a short root, and we already have their coefficients.
Lemma~\ref{lem:ordinary-norm} therefore carries the lift associated
with $\mu$ to all six short-root lines. With all nonzero weights now accounted
for, the same lemma gives every Weyl translate of the
zero-weight lift associated with $\mu'$.
These translates span a nonzero invariant subspace of the Cartan
subalgebra. The two-dimensional reflection representation is
irreducible, so they span the whole zero-weight space. This
completes the adjoint row.
Lemma~\ref{lem:ordinary-theta} gives the section parameters.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ordinary-F4-adjoint-lifts}]
\textit{Two nonextremal adjoint coefficients in type \(F_4\).}\par\nobreak
\noindent
Both
\[
 \mu_0=\omega_1-\omega_4=e_2,
 \qquad
 \mu_s=\omega_1-\omega_3
       =\tfrac12(-e_1+e_2-e_3-e_4)
\]
are short roots, hence belong to $W\omega_4$.  In the
fundamental-weight basis their positive parts are both
$\omega_1$.  Lemma~\ref{lem:ordinary-arbitrary-prefix}, with
initial highest weight $\omega_4$ and $w_0=-1$, gives nonzero
degree-$\omega_1$ coefficients at the respective right weights
\[
 \omega_1-\mu_0-\omega_4=0,
 \qquad
 \omega_1-\mu_s-\omega_4
   =\omega_3-\omega_4
   =\tfrac12(e_1+e_2+e_3+e_4).
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:ordinary-F4-adjoint}]
\textit{The adjoint coefficient space in type $F_4$.}\par\nobreak
\noindent
The adjoint representation is $V(\omega_1)$.  Its nonzero
weights are the $24$ long and $24$ short roots, each of
multiplicity one. Its zero-weight space is the four-dimensional
Cartan subalgebra. Since the long roots form the extremal orbit and
have maximal norm, Lemma~\ref{lem:ordinary-norm} applied to the
principal minor gives all 24 long-root lines.

The short-root coefficient in Lemma~\ref{lem:ordinary-F4-adjoint-lifts}
has squared norm $1$. All weights of larger squared
norm are long roots of squared norm $2$, so the hypothesis of
Lemma~\ref{lem:ordinary-norm} holds for this lift. Its Weyl
translates span the 24 short-root lines. The cluster algebra now
contains all nonzero-weight spaces.
At weight zero the lemma gives the Weyl translates of the zero-weight
lift. They span a nonzero invariant subspace of the Cartan subalgebra,
which must be the full four-dimensional space by irreducibility of
the reflection representation. The lifting and change-of-cut arguments
apply to every Coxeter ordering.
\end{proof}

\subsection{Finiteness over the algebra of extremal coefficients}
\label{apx:a-extremal}

\begin{proof}[Proof of Lemma~\ref{lem:extremal-coordinates-basepoint-free}]
\textit{Extremal coordinates on the projective highest-weight orbit.}\par\nobreak
\noindent
Let \(H\) be the fixed maximal torus. The common zero locus
\(Z_i\subseteq G/P_i\subseteq\mathbb P(F_{\omega_i}^*)\)
of the \(e_{i,\mu}\) is closed and \(H\)-stable because each
\(e_{i,\mu}\) is a weight vector. If \(Z_i\) contains a point
represented by \(v=\sum_\nu v_\nu\), we can choose a cocharacter
of \(H\) whose pairings with the finitely many weights in the
support of \(v\) are distinct. As the parameter tends to zero,
the image of \([v]\) tends to \([v_{\nu_0}]\), where \(\nu_0\)
has the smallest pairing. This limit lies in \(Z_i\) and is
fixed by \(H\).

The \(H\)-fixed points of \(G/P_i\) are the Weyl translates of
the highest-weight line. Indeed, if \(gP_i\) is fixed, then
\(g^{-1}Hg\subseteq P_i\), and conjugacy of maximal tori in
\(P_i\) gives a representative of \(gP_i\) in the torus normalizer.
On each such line of weight \(-\mu\) in \(F_{\omega_i}^*\),
the extremal coordinate \(e_{i,\mu}\) is nonzero. Hence \(Z_i\)
contains no fixed point and must be empty.

\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:extremal-coordinates-finite}]
\textit{Finiteness over fundamental extremal coefficients.}\par\nobreak
\noindent
A fundamental weight $\omega_i$ determines two graded rings,
\[
 R_i=\bigoplus_{n\geq0}F_{n\omega_i},
 \qquad
 E_i=\C[e_{i,\mu}:\mu\in W\omega_i],
\]
where $F_\lambda$ is the coefficient space in
\eqref{eq:basic-affine} and each $e_{i,\mu}$ is a nonzero
extremal coefficient. Cartan multiplication shows that the
degree-one part generates \(R_i\). In
\(\mathbb P(F_{\omega_i}^{*})\), the variety
\(\operatorname{Proj}R_i\) is the closed orbit \(G/P_i\) of
the highest-weight line in \(F_{\omega_i}^{*}\), with \(P_i\)
its stabilizer.

Lemma~\ref{lem:extremal-coordinates-basepoint-free} gives an empty
common zero locus on this projective orbit.
On the affine cone the common zero locus is therefore the vertex.
By the Nullstellensatz, the ideal $J_i=(e_{i,\mu})R_i$ has
$\sqrt{J_i}=(R_i)_+$. In $R_i/J_i$ the images of a finite set
of degree-one generators are therefore nilpotent. Bounding each
exponent by the corresponding nilpotence index leaves finitely many
monomials spanning the quotient. We choose a homogeneous basis of the
quotient and homogeneous lifts $b_1,\ldots,b_t$ in $R_i$.
For $f\in (R_i)_n$, subtracting a scalar linear combination of
the $b_j$ of degree $n$ gives
\[
 f-\sum_{\deg b_j=n} c_jb_j
       =\sum_{\mu\in W\omega_i} e_{i,\mu} f_\mu,
 \qquad f_\mu\in (R_i)_{n-1}
\]
when $n>0$. In degree zero a lift of the unit already spans the component.
Induction on \(n\) gives \(R_i=\sum_jE_i b_j\), so each element
of \(F_{\omega_i}\) is integral over \(E_i\), hence over \(E\).
The Cartan product \(F_\lambda\otimes F_\mu\to F_{\lambda+\mu}\)
is surjective. Writing a dominant weight as a sum of fundamental
weights therefore shows that the union of the \(F_{\omega_i}\)
generates \(R\). A basis of each of these finitely many spaces
gives a finite set of integral algebra generators, so \(R\)
is a finite \(E\)-module.
\end{proof}

\section{Principal cluster algebras in types \texorpdfstring{$G_2$}{G2} and \texorpdfstring{$F_4$}{F4} (proofs~for~Section~\texorpdfstring{\ref*{sec:exceptional-principal}}{14})}
\label{app:exceptional-principal}

In this appendix we give the auxiliary proofs for
Section~\ref{sec:exceptional-principal}. We first study products of
zero-weight coefficients and finite generation in fundamental
degrees. We then compare the obstruction at one group coordinate
with the restrictions imposed by arbitrary finite mutation sequences
and prove the specialization needed for
Theorem~\ref{thm:ordinary-global-g2}.

\subsection{Products with the zero-weight coefficient in type \texorpdfstring{\(G_2\)}{G2}}
\label{apx:b-g2}

\begin{proof}[Proof of Proposition~\ref{prop:ordinary-g2-remaining}]
\textit{Generation by the zero-weight coefficient in type $G_2$.}\par\nobreak
\noindent
Cartan multiplication generates the basic affine coordinate ring
from $F_{\omega_1}$ and $F_{\omega_2}$. By
Proposition~\ref{prop:ordinary-g2-adjoint}, the whole of the first
space, the six nonzero-weight lines of the second, and all section
parameters lie in $\OrdCl_{G_2}$. The remaining summand of
$F_{\omega_2}$ is $\C X_0$, so adjoining it recovers the entire
decorated ring.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:g2-three-exchanges}]
\textit{Two exchanges producing a quadratic coefficient.}\par\nobreak
\noindent
The first exchange is \eqref{eq:ordinary-exchange} at \((1,-1)\)
for the order \(2\prec1\). With rows ordered as
\((x_1,x_2,x_3,x_4,x_5,x_6,d_1,d_2)\), the first two columns of
\eqref{eq:ordinary-matrix} are
\[
 b_1=(0,-3,1,0,0,0,-1,3)^T,\qquad
 b_2=(1,0,-1,1,0,0,0,-1)^T.
\]
Mutation at \(1\) replaces \(x_1\) by \(u\) and changes \(b_2\)
to \((-1,0,0,1,0,0,0,2)^T\). Thus \(x_2Y=d_2^2x_4+u\).
The degrees of \(u\) and \(Y\) are \(3\omega_2\) and
\(2\omega_2\), respectively.

The first four chamber functions restrict to
\((-[13],n_{13},[36],-n_{16})\), and \(d_1,d_2\) restrict to \(1\).
The signs come from computing the chamber vectors with
\(\widehat s_i=\dot s_i^{-1}\). Equivalently, conjugation by \(h\)
with \(\alpha_i(h)=-1\) converts the direct-lift chamber functions
to the inverse-lift functions. The relative signs on the six chambers
are \((-1,1,1,-1,1,1)\), and the boundary minors are unchanged.
In the two exchanges of the lemma this sign change sends the
direct-lift variables \((u_+,Y_+)\) to \((-u_+,-Y_+)\).

On \(N_+\) the two exchanges give
\(x_1x_2Y=x_1x_4+x_3+x_2^3\).
Multiplying the factors \(x_i(t)=\exp(te_i)\) and substituting
the four chamber minors above gives
\[
 x_1x_4+x_3+x_2^3
   =-x_1x_2\bigl(t_2^2t_3+(t_2+t_4)^2t_5\bigr).
\]
Cancelling the nonzero function \(x_1x_2\) proves the formula
for \(Y|_{N_+}\).

For comparison, after interchanging the long and short root
labels, the mutation sequence for the partial-flag variable
in \cite[Sections~4 and~5.1]{GautamG2} is \(1,3,2\).
The additional exchange is \(x_3v=ux_5+d_1x_4^3\), with the
boundary powers restored by Lemma~\ref{lem:ordinary-minimal-lifting}.
After mutation at \(1\), row \(3\) of the second column is zero.
Thus mutation at \(3\) preserves the entire second column,
including its frozen rows, and leaves every variable in the
exchange at \(2\) unchanged. Both sequences give the same \(Y\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{rem:ordinary-g2-localization}]
\textit{An extremal multiple of the zero-weight coefficient.}\par\nobreak
\noindent
By Lemma~\ref{lem:ordinary-coxeter}, changing the Coxeter order
fixes \(H_0\). We may therefore use \(c=s_2s_1\) and the chamber
word \(121212\). We normalize \(X_0\) by \(X_0|_{N_+}=-n_{14}/2\).
In the coordinates of Lemma~\ref{lem:g2-three-exchanges}, the
two extremal minors and \(X_0\) restrict to
\[
 \begin{aligned}
 \Delta_{\omega_2,s_2\omega_2}|_{N_+}\ &=-n_{12}=-(t_2+t_4+t_6),\\
 \Delta_{\omega_2,s_1s_2\omega_2}|_{N_+}\ &=n_{13}
                         =t_2t_3+(t_2+t_4)t_5,\\
 X_0|_{N_+}&=-\tfrac12 n_{14}=-t_2t_3(t_4+t_6)-(t_2+t_4)t_5t_6.
 \end{aligned}
\]
Thus \((-n_{12})n_{13}-Y|_{N_+}=-n_{14}/2\).
Since \(d_2|_{N_+}=1\), this is the restriction of the identity
\[
 d_2X_0=\Delta_{\omega_2,s_2\omega_2}(H_0)
       \Delta_{\omega_2,s_1s_2\omega_2}(H_0)-Y.
\]
Both sides have degree \(2\omega_2\). Restriction to \(N_+\) is
injective on a fixed homogeneous component, so the equality holds
on the basic affine space. Both extremal minors and \(Y\) belong
to the cluster algebra. Rescaling the generator \(X_0\) preserves
the conclusion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:ordinary-g2-seminormalization}]
\textit{Products in the coefficient space $F_{\omega_2}$ of $G_2$.}\par\nobreak
\noindent
The symbol $u_\mu$ denotes the coefficient of short-root weight $\mu$ in
$F_{\omega_2}$. The invariant quadratic form on the dual
seven-dimensional representation pairs only opposite weights.
It therefore vanishes on the highest-weight line and, by invariance,
on the entire orbit cone. The zero-weight line is orthogonal to all
other weight spaces, so nondegeneracy of the form forces its
restriction to this line to be nondegenerate. The coordinates
on the cone therefore satisfy
\[
 cX_0^2+\sum_{\{\mu,-\mu\}}c_\mu u_\mu u_{-\mu}=0,
 \qquad c\ne0.
\]
Every $u_\mu$ is already in $\OrdCl_{G_2}$, so $X_0^2\in \OrdCl_{G_2}$.

Cartan multiplication from two copies of $F_{\omega_2}$ onto
$F_{2\omega_2}$ is surjective. A product with a factor $X_0$
has weight zero or a short root. Every weight space in $F_{2\omega_2}$
of squared norm greater than $\|\omega_2\|^2$ is consequently
spanned by products $u_\mu u_\nu$ already in $\OrdCl_{G_2}$.
Lemma~\ref{rem:ordinary-g2-localization} gives
$d_2X_0\in\OrdCl_{G_2}$ at short-root weight. The zero-weight line in
$F_{\omega_2}$ is Weyl-stable, so the Weyl translates of $d_2X_0$ are
nonzero scalar multiples of the six products $u_\mu X_0$.
Lemma~\ref{lem:ordinary-norm} now puts all six in $\OrdCl_{G_2}$.
The same quadratic relation, multiplied by $X_0$, gives
\[
 X_0^3=-c^{-1}\sum_{\{\mu,-\mu\}}c_\mu
                         (X_0 u_\mu)u_{-\mu}\in\OrdCl_{G_2}.
\]

By Proposition~\ref{prop:ordinary-g2-remaining},
\(\InvRing_{G_2}=\OrdCl_{G_2}[X_0]\). As \(X_0^2\) belongs to \(\OrdCl_{G_2}\), the
elements \(1,X_0\) generate \(\InvRing_{G_2}\) as an \(\OrdCl_{G_2}\)-module.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ordinary-casimir-zero}]
\textit{Cartan multiplication and a zero-weight space.}\par\nobreak
\noindent
With the Casimir normalization \(c(\nu)=(\nu,\nu+2\rho)\)
fixed immediately before Lemma~\ref{lem:ordinary-casimir-zero},
the eigenvalue of \(2\Omega\) on the Cartan component is
\[
 c(\lambda+\mu)-c(\lambda)-c(\mu)=2(\lambda,\mu).
\]
Consequently $m\Omega=(\lambda,\mu)m$. For $v\in V(\lambda)$ and
$w\in V(\mu)_0$, the terms in $\Omega$ involving dual Cartan bases
kill $v\otimes w$. Each remaining term is a scalar multiple of
$X_\alpha v\otimes X_{-\alpha}w$, where
$X_{\pm\alpha}\in\mathfrak g_{\pm\alpha}$ are root vectors.
Every nonzero second factor has weight $-\alpha$ and lies in
$V(\mu)_{\ne0}$. Thus
\[
 (\lambda,\mu)m(v\otimes w)
   =\sum_\alpha c_\alpha
                     m(X_\alpha v\otimes X_{-\alpha}w).
\]
The scalar $(\lambda,\mu)$ is invertible in $\C$, so division gives
the claimed relation among the products.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:g2-short-parameter-multiples}]
\textit{Multiplication by a short-root section parameter.}\par\nobreak
\noindent
By Lemma~\ref{lem:ordinary-cut-seed} we may move the cut to
any simple-root factor. At each cut,
Proposition~\ref{prop:ordinary-g2-adjoint} puts all six extremal
coefficient lines of \(V(\omega_2)\) in \(\OrdCl_{G_2}\).
The long-root factor fixes the zero-weight vector of the
$7$-dimensional module. For the short root this vector lies in
the three-term $\mathfrak{sl}_2$ string with endpoints $\pm\alpha_2$.
With vectors $v_-,v_0,v_+$ in ascending weight order on this
string, $\dot s_2$ exchanges the endpoint lines and preserves the
middle line. The expansion $z_2(t)=\exp(te_2)\dot s_2$ gives
\[
 \begin{aligned}
 z_2(t)v_0 &= a v_0+b t v_+,\\
 z_2(t)v_+ &= d v_-+e t v_0+f t^2 v_+,
 \end{aligned}
\]
where all five constants are nonzero.

Fix \(k\) and put \(t=\theta_{2,k}\). Let \(B\) be \(H_k\)
multiplied on the right by the factors preceding \(z_2(t)\)
at site \(k\). The matrices immediately before and after this
factor are \(B\) and \(Bz_2(t)\). Write
\(X_\ell(B)=\phi_{\omega_2}(Bv_\ell)\) for \(\ell\in\{-,0,+\}\).
The two endpoint coefficients at both cuts belong to
\(\OrdCl_{G_2}\), as does \(t\). The first identity therefore gives
\[
 X_0(Bz_2(t))\equiv aX_0(B)\pmod{\OrdCl_{G_2}}
\]
in the quotient of \(S\)-modules
\(\InvRing_{G_2}/\OrdCl_{G_2}\). Since \(a\ne0\), we can compare
these classes in either direction. Crossing a long-root factor
leaves \(X_0\) unchanged. Iterating along the finite interval
between \(B\) and \(H_0\) shows that the classes of \(X_0(B)\)
and \(X_0(H_0)\) differ by a nonzero scalar.

The second identity gives
\[
 etX_0(B)=X_+(Bz_2(t))-dX_-(B)-ft^2X_+(B)\in\OrdCl_{G_2}.
\]
Since \(e\ne0\), the class of \(tX_0(B)\) vanishes. Multiplying
the comparison of classes by \(t\in S\) now gives
\(\theta_{2,k}X_0(H_0)\in\OrdCl_{G_2}\) for every \(k\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:ordinary-g2-defect}]
\textit{Reduction to degree $\omega_2$ in type $G_2$.}\par\nobreak
\noindent
Both the space \(U\) of Proposition~\ref{prop:ordinary-g2-seminormalization}
and the adjoint coefficient space \(F_{\omega_1}\) belong to
\(\OrdCl_{G_2}\). Since
$(\omega_1,\omega_2)\ne0$, Lemma~\ref{lem:ordinary-casimir-zero}
gives $F_{\omega_1}X_0\subseteq\operatorname{span}(F_{\omega_1}U)\subseteq \OrdCl_{G_2}$.
Proposition~\ref{prop:ordinary-g2-seminormalization} gives
\(UX_0\subseteq\OrdCl_{G_2}\) and \(X_0^2,X_0^3\in\OrdCl_{G_2}\).

If a monomial in the fundamental coefficients contains
no $X_0$, it lies in $\OrdCl_{G_2}$. The same holds if it contains
at least two copies, since any power of exponent at least two is
a product of $X_0^2$ and $X_0^3$. If it contains exactly one copy
and another positive-degree factor, that factor comes from
$F_{\omega_1}$ or $U$, so its product with $X_0$ again lies in
$\OrdCl_{G_2}$.

Thus the two algebras agree in every dominant degree other than
\(\omega_2\), and the \(S\)-linear map
\[
 S\longrightarrow\InvRing_{G_2}/\OrdCl_{G_2},
 \qquad p\longmapsto[pX_0]
\]
is surjective. Its kernel is the ideal
\(\mathfrak a=\{p\in S:pX_0\in\OrdCl_{G_2}\}\).
Since \(S\otimes U\) lies in \(\OrdCl_{G_2}\), we obtain
\((\OrdCl_{G_2})_{\omega_2}=(S\otimes U)\oplus\mathfrak a X_0\).
Lemma~\ref{lem:g2-short-parameter-multiples} gives
\(\mathfrak j\subseteq\mathfrak a\). The reverse inclusion
requires control of arbitrary finite mutation sequences and is
proved in Theorem~\ref{thm:ordinary-global-g2}.
\end{proof}

\subsection{Products of zero-weight coefficients in type \texorpdfstring{\(F_4\)}{F4}}
\label{apx:b-f4}

\begin{proof}[Proof of Corollary~\ref{cor:ordinary-F4-mixed}]
\textit{Zero-weight products and the $F_4$-module $F_{\omega_1+\omega_4}$.}\par\nobreak
\noindent
Here $U$ denotes the sum of the nonzero-weight spaces in $F_{\omega_4}$. Proposition~\ref{prop:ordinary-F4-adjoint} puts $F_{\omega_1}$ in
$\OrdCl_{F_4}$. The 24 nonzero-weight lines are extremal, so $U$
also lies in this algebra.
Since $(\omega_1,\omega_4)\ne0$, Lemma~\ref{lem:ordinary-casimir-zero}
places the image of $F_{\omega_1}\otimes F_{\omega_4}[0]$ in the span of products
from $F_{\omega_1}U$. Cartan multiplication on
$F_{\omega_1}\otimes(U\oplus F_{\omega_4}[0])$ is surjective onto
$F_{\omega_1+\omega_4}$, giving the first assertion.

For $u,v\in F_{\omega_4}[0]$ the same Casimir calculation with
$\lambda=\mu=\omega_4$ expresses $(\omega_4,\omega_4)uv$ as a sum
of products $(X_\alpha u)(X_{-\alpha}v)$ with scalar coefficients.
Both factors in each nonzero term belong to $U$. Since
$(\omega_4,\omega_4)>0$, it follows that $uv\in\OrdCl_{F_4}$.
\end{proof}

\subsection{Finite generation of fundamental components over the parameter ring}
\label{apx:b-finite}

\begin{proof}[Proof of Lemma~\ref{lem:ordinary-fresh-block-spans}]
\textit{Spanning by coefficients of a reduced word.}\par\nobreak
\noindent
Moving the pinned reflection lifts to the right rewrites the product as
\[
 x_{\beta_1}(\epsilon_1t_1)\cdots
 x_{\beta_N}(\epsilon_Nt_N)\dot w_0,
\]
where $(\beta_1,\ldots,\beta_N)$ orders the positive roots and
$\epsilon_j$ are nonzero pinned constants. Ordered root-subgroup
multiplication gives polynomial coordinates on $N_+$. Applying the
displayed product to $v_\lambda$ therefore gives exactly the
$N_+$-orbit of the lowest-weight vector $\dot w_0v_\lambda$.
The span of the orbit is $N_+$-stable and hence
$\mathfrak n_+$-stable. It contains $\dot w_0v_\lambda$, so by
triangular decomposition it contains
$U(\mathfrak n_+)\dot w_0v_\lambda=V(\lambda)$.

A linear functional annihilates every value of the vector polynomial
precisely when the resulting scalar polynomial vanishes identically
over $\C$, or equivalently when the functional annihilates every
coefficient vector. The two spans have the same annihilator and
hence coincide.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ordinary-independent-coefficients}]
\textit{Recovering coefficients from independent parameters.}\par\nobreak
\noindent
Flatness identifies \(T'\otimes_T M\) with a submodule of
\(T'\otimes_\C V\). In the quotient
\[
 D=(T'\otimes_\C V)/(T'\otimes_T M),
\]
the image of \(f(t)\) belongs to \(D[t]\) and becomes zero in
\(D\otimes_{T'}S\). Setting the variables of \(S\) outside
\(T'[t]\) to zero gives a left inverse to the map
\(D[t]\to D\otimes_{T'}S\). Thus the image already vanishes in
\(D[t]=\bigoplus_{\mathbf n}D\,t^{\mathbf n}\), so every
coefficient of \(f\) belongs to \(T'\otimes_T M\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ordinary-fundamental-finiteness}]
\textit{Fundamental finite-generation criterion.}\par\nobreak
\noindent
If \((\OrdCl_G)_{\omega_i}=S\otimes F_{\omega_i}\), any complex
basis of \(F_{\omega_i}\) generates this component over \(S\).
Conversely, suppose that \((\OrdCl_G)_{\omega_i}\) has finitely
many \(S\)-module generators. Their coordinates in a basis of
\(F_{\omega_i}\) lie in a polynomial subring \(T\) of \(S\)
generated by finitely many section parameters. The \(T\)-span
\(M\subseteq T\otimes F_{\omega_i}\) of these generators satisfies
\[
 (\OrdCl_G)_{\omega_i}=S\otimes_T M\subseteq S\otimes F_{\omega_i},
\]
since $S$ is flat over $T$.

We choose a positive index $a$ beyond all parameter indices occurring
in $T$. We adjoin to $T$ the section parameters used in passing from
$H_0$ to $H_a$, obtaining a polynomial ring $T'$ in finitely many
variables. Iterating $H_{k+1}=H_ka_k$ from $0$ to $a$ gives
$H_a=H_0P$, where $P=a_0\cdots a_{a-1}\in G(T')$.
Both $P$ and its inverse act polynomially on $V(\omega_i)$.

Put \(m=h/2\) and \(N=\ell(w_0)\). Let \(j_1,\ldots,j_N\) be
the letters of the reduced word \(c^m\) for \(w_0\).
By the choice of \(a\), the next \(m\) Coxeter blocks use
parameters \(t=(t_1,\ldots,t_N)\) algebraically independent
over \(T'\). Under the identification
\(F_{\omega_i}\simeq V(\omega_i)\) in \eqref{eq:basic-affine},
the initial minor \(Q_{i,a+m}\) is represented by the vector
\[
 Pz_{j_1}(t_1)\cdots z_{j_N}(t_N)v_{\omega_i}
                  \in T'[t]\otimes F_{\omega_i}.
\]

Since \(Q_{i,a+m}\) is an initial variable of degree \(\omega_i\),
this vector belongs to \(S\otimes_T M\). The unused parameters
make \(S\) a polynomial extension of \(T'[t]\), so
Lemma~\ref{lem:ordinary-independent-coefficients} puts each
coefficient of the polynomial in \(t\) in \(T'\otimes_T M\).

Lemma~\ref{lem:ordinary-fresh-block-spans} and the polynomial
invertibility of $P$ show that these coefficients span
$T'\otimes F_{\omega_i}$ as a $T'$-module.  Hence
$T'\otimes_T M=T'\otimes F_{\omega_i}$.  Faithful flatness of
$T\to T'$ gives $M=T\otimes F_{\omega_i}$, and extension of scalars to $S$
gives the claimed equality of components.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ordinary-relative-finiteness}]
\textit{Finite generation over $S$ and equality with the decorated coordinate ring.}\par\nobreak
\noindent
A finite set of $S$-algebra generators yields a finite homogeneous
generating set because $\OrdCl_G$ is graded and each generator has
finitely many homogeneous components. A fundamental weight $\omega_i$
cannot be written as a sum of two nonzero dominant weights. Hence
every monomial of degree $\omega_i$ in the homogeneous generators
has exactly one positive-degree factor. All other factors lie in
$S$, so the generators of degree $\omega_i$ span
$(\OrdCl_G)_{\omega_i}$ over $S$.
By Theorem~\ref{thm:ordinary-fundamental-finiteness}, finite
generation in every fundamental degree supplies all of
$S\otimes F_{\omega_i}$ for each $i$. These spaces generate
$S\otimes R$ by Cartan multiplication, giving the equality of rings.
Conversely, bases of the finitely many spaces $F_{\omega_i}$ give
a finite $S$-algebra generating set for $S\otimes R$. The adjoint
component in type $F_4$ is already present by
Proposition~\ref{prop:ordinary-F4-adjoint}, leaving the other three
degrees in the stated criterion.
\end{proof}

\begin{proof}[Proof of Remark~\ref{rem:ordinary-relative-finiteness-scope}]
\textit{The span of the initial variables.}\par\nobreak
\noindent
The proof of Theorem~\ref{thm:ordinary-fundamental-finiteness}
uses only the initial minors \(Q_{i,k}\) to recover
\(F_{\omega_i}\) from a finite generating family. It therefore
applies to the \(S\)-span of these minors alone.

Setting every section parameter to zero takes the initial minors
to extremal coefficients. In \(V_{G_2}(\omega_2)\) and
\(V_{F_4}(\omega_4)\) these have nonzero weights. Their span
therefore misses the zero-weight spaces of dimensions one and two,
respectively. Containment of \(F_{\omega_i}\) in the original
\(S\)-span would survive this specialization. Hence neither
of these two spans is finitely generated over \(S\).
\end{proof}

\subsection{The zero-weight obstruction in the finite strip}
\label{apx:b-obstruction}

In this subsection we first test whether a lift of an extremal
minor can have right weight zero in the prescribed fundamental
degree. We then use module characters to treat all mutation
sequences in the finite strip with both boundaries frozen.

\begin{proof}[Proof of Lemma~\ref{lem:ordinary-minimal-prefix-limit}]
\textit{Obstruction for lifts of extremal minors.}\par\nobreak
\noindent
Let \(\omega\) be the desired degree, namely \(\omega_2\) in
type \(G_2\) or \(\omega_4\) in type \(F_4\).
In Lemma~\ref{lem:ordinary-arbitrary-prefix} the starting weight
\(\lambda=\omega_s\) is fundamental. Since \(w_0=-1\) in both
types, the lift has right weight \(\omega-\mu-\lambda\) for
\(\mu\in W\lambda\). If this weight vanishes, Weyl invariance
gives \(\|\omega-\lambda\|^2=\|\lambda\|^2\), or equivalently
\[
                   (\omega,\lambda)=\tfrac12(\omega,\omega).
\]
We show that this equality fails for every dominant integral
\(\lambda\). For \(G_2\) in the convention of
Proposition~\ref{prop:ordinary-g2-adjoint}, the fundamental Gram
matrix is
\[
             \begin{pmatrix}6&3\\3&2\end{pmatrix}.
\]
For $\lambda=m_1\omega_1+m_2\omega_2$, this condition becomes
$3m_1+2m_2=1$, which has no solution in nonnegative integers.
For $F_4$ we use the normalization in which a short root has
squared length one.  The scalar products of $\omega_4$ with
the four fundamental weights are
\[
                 (1,2,3/2,1).
\]
Thus $\lambda=\sum_{i=1}^4m_i\omega_i$ would have to satisfy
$2m_1+4m_2+3m_3+2m_4=1$. Here too the coefficients $m_i$ are
nonnegative integers, so the required equality is impossible.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:folded-character-specialization}]
\textit{Specialization to a module character.}\par\nobreak
\noindent
On restricting to $N_+$, each principal boundary minor becomes $1$.
Its powers then drop out of both exchange monomials. Deleting the
corresponding frozen rows commutes with mutation because the update
of a retained entry \(b_{uv}\) at \(k\) depends only on the retained
entries \(b_{uv},b_{uk},b_{kv}\).

Put \(m=h/2\). In Lemma~\ref{lem:ordinary-homogeneous-seed}
the chamber minors are indexed by prefixes of \(c^{-m}\).
Each prefix is a suffix of \(c^m\) read in reverse.
In particular, reading the last \(s\) copies of \(c\) in reverse
gives the factor \(c^{-s}\) in the formula for \(Q_{i,-s}\)
in
\eqref{eq:ordinary-anchor-minor}. This is the suffix convention
for the folded unipotent seed of
Proposition~\ref{prop:cited-folded-chamber-characters}.
The sizes and incidences of the diagram orbits give the
exponents in \eqref{eq:ordinary-matrix}.

The suffix minors come from the dual of the initial object
in Proposition~\ref{prop:cited-folded-chamber-characters}.
The duality commutes
with $\Gamma$ and preserves rigidity. Its reversal of all arrows
interchanges the two summands of each exchange polynomial.

By \eqref{eq:conjugation-of-minor-lifts}, the initial extremal
minors on \(N_+\) agree with the character minors after conjugation
by \(t\). On the simply laced group the same conjugation
multiplies the parameters on the simple root subgroups by \(-1\)
and therefore commutes with the diagram action. This identifies
the initial variables. At each mutation, arrow reversal merely
interchanges the two exchange monomials. If the variables agree
before mutation, the two exchanges thus have the same numerator
and the same nonzero denominator. Induction gives
$f(tnt^{-1})=\psi_M(n)$. On a function of root degree
$\sum_i d_i\alpha_i$, conjugation acts by $(-1)^{\sum_i d_i}$,
so it preserves weights and the orders of the simple-root
differentials.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:orbit-socle-differential}]
\textit{Socle multiplicities along $O_i$ and iterates of $D_i^\dagger$.}\par\nobreak
\noindent
Since vertices in $O_i$ are pairwise nonadjacent, the largest
submodule of $M$ supported on $O_i$ is the sum of its simple
socle summands at those vertices.
This submodule has length $k_i$ and contains every initial segment
supported on $O_i$ of a composition series defining $\psi_M$.
In the ambient group, $x_i(u)$ is a product of commuting
simple-root factors at the vertices of $O_i$. The power of $u$
in the flag expansion counts the total length of the corresponding
initial segment. No such segment can have length greater than $k_i$,
and at length $k_i$ it exhausts the socle summands supported on $O_i$.

At each vertex, the Euler characteristic of the full flag variety
of the socle summand cancels the factorial at that vertex. The
remaining flags are exactly those of the quotient, whose character
is nonzero by Proposition~\ref{prop:cited-folded-chamber-characters}.
Thus the bound $k_i$ is attained, and differentiating the leading
term $k_i$ times gives the factor $k_i!$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ordinary-folded-socle-degree}]
\textit{A bound on the socle from the fundamental degrees.}\par\nobreak
\noindent
Let \(F\) be a cluster variable as in the lemma, of dominant degree
\(\lambda=\sum_i\lambda_i\omega_i\), and put \(f=F|_{N_+}\).
Since \(F\) is a
homogeneous lift of \(f\), Proposition~\ref{input:flag-minor-lift}
gives \(a_i(f)\le\lambda_i\). On \(N_+\) we have
\(D_i^\dagger=e_i^\dagger\), so
\((D_i^\dagger)^{\lambda_i+1}f=0\).
By Lemma~\ref{lem:folded-character-specialization},
\(f(tnt^{-1})=\psi_M(n)\). Conjugation by \(t\) changes
\(D_i^\dagger\) by a sign, so the same iterate annihilates
\(\psi_M\). Since \((D_i^\dagger)^{k_i}\psi_M\ne0\) by
Lemma~\ref{lem:orbit-socle-differential}, we have \(k_i\le\lambda_i\).

In fundamental degree the total socle length is at most one.
The specialized variable is nonconstant, so \(M\ne0\). Its
socle is thus a single \(S_j\) at a vertex of the indicated orbit. The
embedding of $S_j$ in $I_j$ extends to a map $M\to I_j$ by
injectivity. Its kernel meets the socle trivially and must vanish,
since every nonzero submodule of a finite-length module contains a
simple submodule.

Every composition series of \(M\) has \(\dim M_j\) factors at
vertex \(j\). Hence the character polynomial has root degree
\(\sum_j(\dim M_j)\operatorname{res}(\widetilde\alpha_j)\) under
conjugation on \(N_+\). Subtracting this degree from the highest-row
weight gives the stated right weight.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:d4-zero-weight-classification}]
\textit{Submodules of an outer $D_4$ injective with vanishing restricted weight.}\par\nobreak
\noindent
We orient the three edges of \(D_4\) toward vertex \(2\)
before doubling. A path basis of \(I_3\) is
\[
 (I_3)_3=\langle c_0,c_1\rangle,\quad
 (I_3)_2=\langle b_0,b_1\rangle,\quad
 (I_3)_1=\langle a\rangle,\quad (I_3)_4=\langle d\rangle.
\]
The following table lists the nonzero images for each arrow.
\[
 \begin{array}{c|cccccc}
 \text{arrow}&3\to2&2\to3&2\to1&1\to2&2\to4&4\to2\\\hline
 \text{vector}&c_1&b_0&b_1&a&b_1&d\\
 \text{image}&b_1&c_0&a&b_0&d&-b_0
 \end{array}
\]
In the relation at vertex \(2\), the paths from \(b_1\) through
\(1\) and \(4\) contribute \(b_0\) and \(-b_0\), respectively.
All other contributions vanish. The maps thus satisfy the
preprojective relations and give five successive layers
\(3,2,\{1,4\},2,3\) starting at the socle \(S_3\).
This realizes the heap module of
Proposition~\ref{prop:cited-minuscule-injectives}. A submodule
containing a vector with nonzero $c_1$ component contains $b_1$,
then $a,d,b_0,c_0$, and hence all of $I_3$. If a $b_1$ component
occurs but no $c_1$ component does, the submodule is exactly
$\langle b_1,a,d,b_0,c_0\rangle$. The remaining possibilities are
$0$, $\langle c_0\rangle$, and the spans of $c_0,b_0$ together
with any subset of $\{a,d\}$. Applying the right-weight formula
of Lemma~\ref{lem:ordinary-folded-socle-degree} to these eight
dimension vectors in order of increasing length gives
\[
 \omega_2,\quad\alpha_1+\alpha_2,\quad\alpha_2,
 \quad0,\quad0,\quad-\alpha_2,
 \quad-\alpha_1-\alpha_2,\quad-\omega_2.
\]
The two submodules of right weight zero are the chains
$1\to2\to3$ and $4\to2\to3$. \end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:d4-zero-weight-extensions}]
\textit{Extensions between triality translates when the restricted weight is zero.}\par\nobreak
\noindent
Lemma~\ref{lem:d4-zero-weight-classification} reduces the
calculation to the two listed chains.
For the first, the modules are
$M=(1\to2\to3)$ and $N={}^\rho M=(3\to2\to4)$, with
$\rho=(1\ 3\ 4)$. For a map $M\to N$, the arrow
$1\to2$ forces the component at $2$ to vanish, and the arrow
$2\to3$ then forces the component at $3$ to vanish. A map $N\to M$
also vanishes at $2$, by the arrow $3\to2$, but its component at
$3$ is arbitrary. The dimension vectors have common vertices $2,3$,
and their symmetric Cartan pairing is $2\cdot2-4=0$. Thus
\[
 \operatorname{Hom}(M,N)=0,\qquad
 \dim\operatorname{Hom}(N,M)=1,
 \qquad (\dim M,\dim N)=0.
\]
The extension formula of Proposition~\ref{prop:cited-minuscule-injectives}
gives $\dim\operatorname{Ext}^1(M,{}^\rho M)=1$.
Our orientation is invariant under every permutation of the
leaves. In particular, the transposition \((1\ 4)\) carries
the first chain to the second and
conjugates \(\rho\) to \(\rho^{-1}\). The extension formula is
symmetric in its two arguments, and \(\rho\) preserves the
extension spaces. Hence
\[
 \dim\operatorname{Ext}^1(M,{}^{\rho^{-1}}M)
   =\dim\operatorname{Ext}^1({}^\rho M,M)
   =\dim\operatorname{Ext}^1(M,{}^\rho M).
\]
Both chains therefore give dimension one for either generator.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:e6-zero-weight-classification}]
\textit{Submodules of $I_1$ in type $E_6$ with vanishing restricted weight.}\par\nobreak
\noindent
We write \(\mu\) for the weight of \(M\) in the minuscule orbit of
\(\widetilde\omega_1\), and \(C_{E_6}\) for the Cartan matrix.
Here a tilde denotes an \(E_6\) weight. The restriction of $\mu$
vanishes exactly when $\mu+\sigma\mu=0$, so its fundamental
coordinates have the form $\mu=(a,0,b,0,-b,-a)$. All weights in
the orbit have the same norm as $\widetilde\omega_1$. Thus
\[
 \mu^{\mathsf T}C_{E_6}^{-1}\mu
 =\tfrac43(a^2+ab+b^2)=\tfrac43.
\]
Moreover the dimension vector
$d=C_{E_6}^{-1}(\widetilde\omega_1-\mu)$ is integral. Its first
coordinate is $(4-2a-b)/3$, so $2a+b\equiv1\pmod3$. Of the six
integer pairs satisfying $a^2+ab+b^2=1$, precisely
$(-1,0),(0,1),(1,-1)$ satisfy this congruence. Substitution into
\(d=C_{E_6}^{-1}(\widetilde\omega_1-\mu)\) and
\(d^{\mathsf T}C_{E_6}\sigma d\) gives the table in
Lemma~\ref{lem:e6-zero-weight-classification}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:e6-zero-weight-extensions}]
\textit{Extensions between diagram translates in type $E_6$ when the restricted weight is zero.}\par\nobreak
\noindent
The diagram involution reduces the calculation to
\(M\subseteq I_1\). We distinguish the three cases in
Lemma~\ref{lem:e6-zero-weight-classification} by writing
\(\mu=(a,0,b,0,-b,-a)\).

For \((a,b)=(-1,0)\), the Cartan pairing is \(-2\), so the
extension formula in Proposition~\ref{prop:cited-minuscule-injectives}
gives \(\dim\operatorname{Ext}^1(M,{}^\sigma M)\ge2\).

In the other two cases the pairing is zero. We use the formula
for the largest semisimple quotient in the same proposition to
construct nonzero maps in both directions. For \((a,b)=(1,-1)\),
\(M\) has a quotient \(S_6\), which is also the socle of
\({}^\sigma M\).
Composing $M\twoheadrightarrow S_6$ with
$S_6\hookrightarrow{}^\sigma M$ gives a nonzero homomorphism.
Applying $\sigma$ gives one in the reverse direction. Since the
Cartan pairing is zero, the extension space again has dimension
at least $2$.

For \((a,b)=(0,1)\), we have \(\operatorname{top}M=S_5\).
The kernel \(K\) of \(M\twoheadrightarrow S_5\) has weight
\[
 \mu+\widetilde\alpha_5=(0,0,1,-1,1,-1).
\]
Thus there is a surjection $K\twoheadrightarrow S_6$ with kernel
$K'$, and $M/K'$ is an extension of $S_5$ by $S_6$. It cannot split,
since a split quotient would give $M\twoheadrightarrow S_6$,
contrary to the zero top multiplicity at $6$.
Hence $M$ surjects onto the edge module $5\to6$.
The nonsimple module ${}^\sigma M$ has simple socle $S_6$. The inverse
image of a simple submodule in ${}^\sigma M/S_6$ is a nonsplit
extension by $S_6$, since a splitting would enlarge that socle.
Since $5$ is the only vertex adjacent to $6$, the extension is
isomorphic to the same two-dimensional edge module. The composite
$M\twoheadrightarrow(5\to6)\hookrightarrow{}^\sigma M$ is therefore
nonzero. Its \(\sigma\)-translate gives a nonzero homomorphism
in the reverse direction. The extension space therefore has
dimension at least two in this case as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ordinary-exceptional-anchor-proper}]
\textit{Strict inclusion for the finite basic affine seeds.}\par\nobreak
\noindent
By Lemma~\ref{lem:ordinary-folded-socle-degree}, a cluster variable
of the indicated fundamental degree and right weight zero, other than
a frozen principal minor, would yield a submodule \(M\) of one of
the minuscule injectives. The diagram orbit of \(M\) would be
rigid. Its minuscule
weight restricts to the right weight of the variable by the
formula in that lemma. Lemmas~\ref{lem:d4-zero-weight-extensions}
and~\ref{lem:e6-zero-weight-extensions} rule out rigidity in the
respective types.

It remains to pass from individual variables to homogeneous
components. The generators have nonnegative dominant degrees,
and a fundamental weight cannot be written as the sum of two
nonzero dominant weights. In this finite strip every factor
of degree zero is a scalar, since \((\C[N_-\backslash G])_0=\C\).
Thus each monomial of fundamental degree is a scalar multiple
of a single cluster variable of that degree, possibly a frozen
one. The preceding argument excludes right weight zero for
every such variable other than the frozen principal minor,
whose right weight is its fundamental weight. Since the right
weight spaces form a direct sum, the two asserted components
of right weight zero vanish. The corresponding spaces in
\(\C[N_-\backslash G]\) have dimensions one and two, respectively, which
proves both strict inclusions.
\end{proof}

\subsection{Unfolding finite mutation sequences}
\label{apx:b-unfolding}

Here we allow mutations to cross the boundaries of the finite
strip considered in Appendix~\ref{apx:b-obstruction}. We embed
a finite interval of the simply laced seed in a larger quiver.
We then show that each exchange in the folded seed lifts to
commuting mutations in a single diagram orbit.

\begin{proof}[Proof of Lemma~\ref{lem:enlarged-reduced-word}]
\textit{A reduced word containing the orbit blocks.}\par\nobreak
\noindent
The letters within each orbit block are distinct and commute.
Adjoining a complete level provides a later occurrence of every
original letter, while each inserted reflection is fixed by
$\Gamma$ and occurs just once.

In the enlarged symmetric Cartan matrix the two entries for a new
vertex and any other vertex are both $-2$. Their product is four, so
the two corresponding reflections satisfy no finite braid relation.
Thus no braid move can move a new letter or pass an old letter
across a new one. Within each block the old letters are distinct
and commute, so braid moves can only permute them. No sequence of
such moves can bring two equal reflections together for deletion.
The Coxeter word property now implies that $w$ is reduced.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:equivariant-extension-pairing}]
\textit{Equivariance of the preprojective extension pairing.}\par\nobreak
\noindent
We label the two parallel copies of each new edge by \(1\) and
\(2\). Each diagram automorphism sends the edge with label \(r\)
to the edge with the same label between the image vertices.
To check invariance of the extension pairing, we use the doubled
quiver. We choose vertexwise splittings of an extension
of $V$ by $W$. The off-diagonal arrow maps
$\xi_a:V_{s(a)}\to W_{t(a)}$ satisfy the linearized preprojective
relations. Changing the splittings adds a vertex coboundary.
For an extension in the opposite direction, we write
$\eta_a:W_{s(a)}\to V_{t(a)}$ for the corresponding maps.
The pairing on arrow cochains is
\[
 \sum_{a\in Q_1}
 \left(\operatorname{tr}_{V_{s(a)}}(\eta_{\bar a}\xi_a)
       -\operatorname{tr}_{V_{t(a)}}(\eta_a\xi_{\bar a})\right),
\]
where $Q_1$ contains the arrows before doubling, $s(a),t(a)$ are the
tail and head of $a$, and $\bar a$ is its reverse. Cyclicity of
trace identifies the linearized relations with the annihilator
of the vertex coboundaries in the opposite complex. Thus this
pairing descends to the duality on extensions. The diagram
action preserves $Q_1$, commutes with $a\mapsto\bar a$, and
permutes the traces in the displayed sum. This verifies
equivariance on the extension spaces of $\operatorname{Sub}(B_w)$
by extension closure.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:window-no-orbit-arrows}]
\textit{Absence of arrows within a diagram orbit.}\par\nobreak
\noindent
The diagram action permutes commuting letters within each block, so
Proposition~\ref{prop:cited-preprojective-reduced-words} identifies
the resulting object with \(T_w\). The action therefore permutes its
indecomposable summands.
The word formula of
Proposition~\ref{prop:cited-preprojective-reduced-words} gives no
arrows within an orbit in the stable quiver. Distinct positions
in one orbit lie in the same block and have nonadjacent root labels,
and the formula has no loops. Passing to the stable category preserves
arrows between nonprojective summands because maps through a
projective lie in the square of the radical between them.

For projective summands we restrict to \(\operatorname{add}B_w\).
Any sum of composites of radical maps through projectives in
this subcategory is also such a sum in \(\operatorname{add}T_w\).
Thus a map representing an arrow between projectives in the full
quiver remains nonzero modulo the square of the radical in
\(\operatorname{add}B_w\). The quiver of this subcategory has at
most the arrows of the doubled graph, since their images generate
the radical of \(B_w\). That graph has no loops or edges within a
vertex orbit. The action preserves projectivity, so the two cases
cover every pair of summands in one orbit.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:window-in-reduced-word}]
\textit{A finite window in a reduced-word quiver.}\par\nobreak
\noindent
The enlarged word of Lemma~\ref{lem:enlarged-reduced-word} uses
the acyclic $\Gamma$-invariant orientation specified after that
lemma.
Proposition~\ref{prop:cited-preprojective-reduced-words} supplies
$\operatorname{Sub}(B_w)$ and its standard cluster-tilting object
$T_w$ for the enlarged quiver and word. This is a Hom-finite
Krull--Schmidt category because $B_w$ is finite dimensional.
The group $\Gamma$ preserves the ideal $I_w$, and the permutation of
commuting letters within each block preserves $T_w$ up to
isomorphism. Hence $\Gamma$ acts by exact functors on the category.
Lemma~\ref{lem:equivariant-extension-pairing} gives invariance of
the extension pairing.
 
Lemma~\ref{lem:window-no-orbit-arrows} excludes arrows within an
orbit in the full endomorphism quiver, including its projective
summands.

The word-quiver formula identifies the subquiver on \(W\) from
consecutive occurrences of each simple reflection and, for each
edge, the order of occurrences of its two endpoints. The inserted
reflections preserve both orders among the original labels.
By Proposition~\ref{prop:cited-preprojective-reduced-words},
the projective summands correspond to last occurrences. The
extra level puts the last occurrence of every original letter
beyond \(W\). Thus every vertex of \(W\) represents a nonprojective
summand of \(T_w\), even though we freeze the two boundary levels
when computing exchanges in \(W\).

In the word-quiver convention of
Proposition~\ref{prop:cited-preprojective-reduced-words}, the
vertical arrow points from $(i,k)$ to $(i,k-1)$. For adjacent
labels with $i\prec j$, the retained occurrences alternate, and
the arrows between $(i,k)$ and the vertices with label $j$ are
$(j,k-1)\to(i,k)$ and $(i,k)\to(j,k)$. In the convention that
$b_{uv}>0$ points from $u$ to $v$, these vertical and adjacent
arrows reverse those of \eqref{eq:ordinary-matrix} for the simply
laced diagram. The restricted stable matrix is therefore the negative
of the simply laced matrix throughout the window.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:projective-radical-rigidity}]
\textit{Rigidity of the diagram orbit of $\operatorname{rad}P$.}\par\nobreak
\noindent
The module \(P\) has simple top \(S_P=\operatorname{top}P\), and
its radical is \(L=\operatorname{rad}P\). As a submodule of \(P\),
\(L\) belongs to \(\operatorname{Sub}(B_w)\).
The images of arrows incident to the vertex of \(P\) in the first
radical layer generate the top \(L/\operatorname{rad}L\).
The doubled graph has no arrows within the orbit of this
vertex, so \(L/\operatorname{rad}L\) has no simple constituent
isomorphic to \({}^g S_P\) for any \(g\). In particular,
\[
 \operatorname{Hom}_{\widetilde\Pi}
        (L,\bigoplus_{g\in\Gamma}{}^g S_P)=0.
\]
Both \(L\) and \({}^gP\) lie in \(\operatorname{Sub}(B_w)\).
By Proposition~\ref{prop:cited-preprojective-reduced-words},
this category is closed under extensions and each \({}^gP\) is
injective in it. Consequently
\[
 \operatorname{Ext}^1_{\widetilde\Pi}
       (L,\bigoplus_g {}^g P)=0.
\]
For each \(g\in\Gamma\) we apply
\(\operatorname{Hom}_{\widetilde\Pi}(L,-)\) to the radical sequence
\(0\to{}^gL\to{}^gP\to{}^gS_P\to0\) in the ambient module category.
The quotient \(S_P=P/L\) is needed only in this ambient
category. We obtain
\[
 \operatorname{Hom}_{\widetilde\Pi}(L,{}^g S_P)
 \longrightarrow
 \operatorname{Ext}^1_{\widetilde\Pi}(L,{}^g L)
 \longrightarrow
 \operatorname{Ext}^1_{\widetilde\Pi}(L,{}^g P).
\]
The two preceding vanishing statements force the middle term to be
zero for every $g$. Applying the elements of $\Gamma$ to these
extension spaces gives rigidity of the entire orbit sum.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:orbit-radical-approximation}]
\textit{Radicals of the projective-injective summands.}\par\nobreak
\noindent
The inclusion \(L\hookrightarrow P\) is a monomorphism in
\(\operatorname{Sub}(B_w)\). We verify the factorization,
rigidity and projective-cover conditions in the definition of a
right rigid quasi-approximation
\cite[Definition~3.17, Remark~3.18, and Section~3.3]{DemonetCore}.

A surjection from an indecomposable object onto $P$ splits because
$P$ is projective as a $B_w$-module. It is therefore an isomorphism.
Every nonisomorphism from an indecomposable object to $P$ consequently
has proper image, contained in the unique maximal submodule
$\operatorname{rad}P$. Decomposing the domain into indecomposables
gives the required factorization for all radical maps.

Lemma~\ref{lem:projective-radical-rigidity} proves rigidity of the
orbit sum. Moreover,
the largest semisimple quotient of $\operatorname{rad}P$ has no
constituent in the orbit of $S_P$. Its minimal $B_w$-projective cover
therefore has no summand in the orbit of $P$.  The kernel of this cover is a submodule of a
finite sum of copies of $B_w$, so this projective cover is an
admissible epimorphism in the exact category $\operatorname{Sub}(B_w)$.
This verifies the projective-cover condition in
the definition of a right rigid quasi-approximation as well.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:equivariant-standard-object}]
\textit{The equivariant cluster-tilting subcategory.}\par\nobreak
\noindent
For each equivariant object \(X\), averaging over \(\Gamma\)
splits the counit \(\operatorname{Ind}(FX)\to X\), making \(X\)
a direct summand of \(\operatorname{Ind}(FX)\). Exact adjunction gives
\[
 \operatorname{Ext}^1_\Gamma(\operatorname{Ind}(T_w),X)
       =\operatorname{Ext}^1(T_w,FX).
\]
By the cluster-tilting property, the right side vanishes precisely
when \(FX\in\operatorname{add}T_w\). In this case the splitting
puts \(X\) in \(\operatorname{add}\operatorname{Ind}(T_w)\).
Conversely, the underlying object of \(\operatorname{Ind}(T_w)\)
is a sum of translates of \(T_w\), all isomorphic to \(T_w\).
This proves the assertion about additive generators. The vanishing
criterion gives rigidity and excludes any larger rigid subcategory.
Tensoring with a representation of \(\Gamma\) only takes a direct
sum of copies at the level of underlying objects, so the subcategory
is stable under this operation.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:orbit-row-sums}]
\textit{Orbit sums of exchange columns.}\par\nobreak
\noindent
Write \([j]\) for the orbit of \(j\). Equivariance gives
independence of the representative. For \(a\in U\) and a fixed row
orbit \(O\), the entries \(b_{ia}\) with \(i\in O\) are either all
nonnegative or all nonpositive. Hence
\[
 \sum_{i\in O}[\pm b_{ia}]_+=[\pm B_{O,U}]_+ .
\]
For \(j\notin U\) mutable, the entries \(b_{aj}\) with \(a\in U\)
are likewise either all nonnegative or all nonpositive. Indeed,
fixing \(a_0\in U\), equivariance identifies them with entries
\(b_{a_0j'}\) for \(j'\in[j]\). Skew-symmetrizability on the mutable
vertices reduces the assertion to the sign condition in column
\(a_0\) for the row orbit \([j]\). Thus positive and negative parts
commute with summation over \(U\) as well.
The increment of the row sum for \(O\ne U\) is
\[
 \begin{aligned}
 &\sum_{a\in U}\sum_{i\in O}
 \bigl([b_{ia}]_+[b_{aj}]_+
       -[-b_{ia}]_+[-b_{aj}]_+\bigr)\\
 &\hspace{1cm}=[B_{O,U}]_+[B_{U,[j]}]_+
              -[-B_{O,U}]_+[-B_{U,[j]}]_+ .
 \end{aligned}
\]
The entries incident to \(U\) change sign. These are precisely
the folded matrix-mutation rules. The same positive-part identity
gives the exponents in each of the two specialized exchange
monomials.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:finite-window-mutation-restriction}]
\textit{Restriction to a finite mutation window.}\par\nobreak
\noindent
The full subquiver retains every arrow between its vertices.
Mutation at \(k\) changes an entry \((i,j)\) using only the entries
at \((i,j),(i,k),(k,j)\). Hence deleting the outside rows and
columns commutes with the prescribed mutations.

An outside vertex initially has zero entries against every vertex
of \(K\). Mutation within \(K\) preserves those zero entries by
the same formula. Hence no exchange in the word acquires an outside
variable. Boundary rows are retained even when their mutation
columns are unused.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ordinary-global-unfolding}]
\textit{Stable unfolding of the infinite seeds.}\par\nobreak
\noindent
The lift of a finite folded word mutates a finite union \(K\) of
complete diagram orbits. A sufficiently large interval \(W\)
contains \(K\) and all its initial neighbors, with its two boundary
levels outside \(K\). Lemmas~\ref{lem:window-in-reduced-word},
\ref{lem:orbit-radical-approximation}, and
\ref{lem:equivariant-standard-object} verify the hypotheses of
Proposition~\ref{prop:cited-orbit-mutation} in the enlarged
preprojective category. By this proposition, at every stage there
are no arrows within an orbit and, in each mutable column, the
entries of each row orbit are either all nonnegative or all
nonpositive. This includes projective rows
\cite[Theorem~3.33(v)]{DemonetCore}.

Restricting the enlarged matrix to \(W\) commutes with mutation
at vertices of \(K\), so these sign conditions hold on \(W\).
Reversing all arrows also commutes with mutation and gives the
convention of \eqref{eq:ordinary-matrix}. Lemma~\ref{lem:orbit-row-sums}
now gives the folded mutation formula for every retained row.

In the original bi-infinite seed, \(W\) contains all initial
neighbors of \(K\). Lemma~\ref{lem:finite-window-mutation-restriction}
therefore also preserves the two exchange monomials, including
their boundary factors.

The two exchange monomials specialize separately by
Lemma~\ref{lem:orbit-row-sums}. At each step the old variable has
the nonzero folded cluster variable as its image, so division by
that variable gives the next folded variable. Induction proves
equality of the rational functions along every recorded path.
Algebraically this evaluation takes place in the localization of
the initial polynomial ring at the polynomials with nonzero image
under orbit identification.

For a fixed window, the induction sends every generator of
\(\mathcal A_{\mathrm{orb},W}\) to its folded coordinate.
Conversely, every folded cluster variable is reached by a finite
mutation path, whose lift supplies a generator mapping to it.
This proves the equality for each window without inverting any
frozen generator.

On enlarging the window, each former boundary variable is still an
initial coordinate, and each former interior mutation path has the
same complete exchange columns by
Lemma~\ref{lem:finite-window-mutation-restriction}. Thus the algebras \(\mathcal A_{\mathrm{orb},W}\) and
\(\OrdCl_{G,W}\) each form a directed system under inclusion
as algebras of rational functions. Every finite mutation path in the bi-infinite
seed occurs in a sufficiently large window. This proves the two
identities immediately following Lemma~\ref{lem:ordinary-global-unfolding},
with polynomial frozen coefficients throughout.
\end{proof}

\subsection{Specialization in degree \texorpdfstring{\(\omega_2\) in type \(G_2\)}{omega 2 in type G2}}
\label{apx:b-specialization}

Here we set the short-root parameters of \(G_2\) to zero.
We then use the transposition fixing a leaf of \(D_4\) to show
that the coefficient of \(X_0\) vanishes in every specialized
cluster variable of degree \(\omega_2\).

\begin{proof}[Proof of Lemma~\ref{lem:d4-minuscule-weight-restriction}]
\textit{Restriction of an outer minuscule weight.}\par\nobreak
\noindent
At the leaf $i=1$ the $D_4$ roots have the realization
\[
 \alpha_1=e_1-e_2,\quad \alpha_2=e_2-e_3,\quad
 \alpha_3=e_3-e_4,\quad \alpha_4=e_3+e_4.
\]
The eight minuscule weights are $\pm e_1,\pm e_2,\pm e_3,
\pm e_4$.  The transposition $\tau_1=(3\ 4)$ fixes
$e_1,e_2,e_3$ and sends $e_4$ to $-e_4$.  Restriction to the
$G_2$ torus identifies the three outer simple roots with
$\alpha_s$ and the central one with $\alpha_l$, where these are
respectively the short and long simple roots of $G_2$. Thus
\[
 e_4\mapsto0,\quad e_3\mapsto\alpha_s,\quad
 e_2\mapsto\alpha_l+\alpha_s,\quad
 e_1\mapsto\alpha_l+2\alpha_s.
\]
Only $\pm e_4$ restrict to zero, and $\tau_1$ interchanges them.
By diagram symmetry, the same calculation applies to the other
two leaves.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:exc-stabilizer}]
\textit{The stabilizer of a variable of degree $\omega_2$ in type $G_2$.}\par\nobreak
\noindent
The central vertex of $D_4$ has label $2$, and its leaves have labels
$1,3,4$. For either ordering of the long and short roots of $G_2$,
the ambient Coxeter word is a product of orbit blocks. Thus the full
diagram group $\mathfrak S_3$ permutes the leaves
while fixing both the Coxeter element $c$ and its pinned
representative.  It acts on
the initial simply laced variables by
$\gamma(Q_{i,k})=Q_{\gamma(i),k}$ and has the same vertex orbits
as the order-three subgroup used in
Lemma~\ref{lem:ordinary-global-unfolding}.

Each product of commuting mutations in an orbit is unchanged when
$\mathfrak S_3$ permutes its factors.  Thus every lifted labeled
seed is $\mathfrak S_3$-equivariant.  In particular, a variable
at an outer label $i$ is fixed by the transposition $\tau_i$
exchanging the other two leaves, while a variable at a central label
is fixed by all of $\mathfrak S_3$.

Lemma~\ref{lem:ordinary-global-unfolding} supplies a lifted variable
\(Y\in\mathcal A_{\mathrm{orb}}\) along a complete orbit mutation
path that specializes to the chosen folded variable \(x\).
Proposition~\ref{prop:folded-ADE-inputs} gives a regular
homogeneous realization of \(Y\) in \(\InvRing_{D_4}\).
Thus the negative of its horizontal weight is a dominant
\(D_4\) weight. With the long root listed first for \(G_2\),
the central weight \(\widetilde\omega_2\) restricts to \(\omega_1\),
and each of \(\widetilde\omega_1,\widetilde\omega_3,\widetilde\omega_4\)
restricts to \(\omega_2\). Since \(x\) has degree \(\omega_2\),
the degree \(\sum_{j=1}^4 m_j\widetilde\omega_j\) of \(Y\) satisfies
\[
 (m_2,m_1+m_3+m_4)=(0,1),\qquad m_j\in\Z_{\ge0}.
\]
The degree of \(Y\) is therefore one outer fundamental weight
\(\widetilde\omega_j\). A central label would force this degree to
be fixed by \(\mathfrak S_3\), which acts transitively on the three
outer fundamental weights. Thus the label is a leaf $i$. Since
\(\tau_iY=Y\), we have \(\tau_i\widetilde\omega_j=\widetilde\omega_j\),
forcing $j=i$. Equivariance of the left-torus action and homogeneity
of \(Y\) likewise force its left-torus weight $\mu$ to be
$\tau_i$-fixed.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:g2-specialized-fundamental-variables}]
\textit{Specialization in degree $\omega_2$ in type $G_2$.}\par\nobreak
\noindent
Lemma~\ref{lem:exc-stabilizer} supplies a lifted variable \(Y\) at
leaf \(i\). We denote its left-torus weight by \(\mu\).
Setting the outer section parameters to zero leaves a
polynomial in the central parameters with coefficients in the
fundamental space \(F_{\widetilde\omega_i}=(R_{D_4})_{\widetilde\omega_i}\)
at \(H_0\).
We write $\widetilde\theta_{2,k}$ for these remaining parameters to
distinguish the central $D_4$ vertex from the short $G_2$ root,
which also has label $2$. Under the left torus action of
Section~\ref{subsec:inverse-group-coordinates}, the weight of
$\widetilde\theta_{2,k}$ is $c^k(\widetilde\omega_2-c\widetilde\omega_2)$,
where $\widetilde\omega_2$ is the central fundamental weight of
$D_4$. Indeed, if $c=u s_2 v$ with $u,v$ omitting $s_2$, then
$(1-c)\widetilde\omega_2=u\widetilde\alpha_2$.
This weight is fixed by the whole
diagram group. Writing the specialized variable as a finite sum gives
\[
 Y\big|_{\widetilde\theta_{a,k}=0\ (a=1,3,4)}
    =\sum_{\mathbf m} f_{\mathbf m}(H_0)
                       \prod_k\widetilde\theta_{2,k}^{m_k}.
\]
Let \(\nu_{\mathbf m}\) be the left-torus weight of the parameter
monomial indexed by \(\mathbf m\). The left action of \(h\) on
the \(g_k\) sends \(H_0=g_0^{-1}\) to \(H_0h^{-1}\).
Comparing coefficients of the independent parameters gives
\[
 \mu=\nu_{\mathbf m}-\wt_{\rm right}(f_{\mathbf m})
 \qquad\text{whenever } f_{\mathbf m}\ne0.
\]
The whole diagram group fixes \(\nu_{\mathbf m}\), and \(\tau_i\)
fixes \(\mu\). Thus \(\tau_i\) fixes the right weight of each
nonzero coefficient. By Lemma~\ref{lem:d4-minuscule-weight-restriction},
this weight restricts to a nonzero \(G_2\) weight.

Under restriction to \(G_2\), the central parameter at \(k\)
becomes \(\theta_{1,k}\), while the three outer parameters all
become \(\theta_{2,k}\). Setting the latter to zero is reduction
modulo \(\mathfrak j\). Every surviving coefficient belongs to
the sum \(U\) of the six nonzero weight lines. Thus the image
of \(x\) in \((\InvRing_{G_2}/\mathfrak j\InvRing_{G_2})_{\omega_2}\)
lies in \((S/\mathfrak j)\otimes U\) and has zero \(X_0\) component.
\end{proof}

\subsection{The generation criterion in type \texorpdfstring{\(F_4\)}{F4}}
\label{apx:b-criterion}

\begin{proof}[Proof of Proposition~\ref{prop:exc-f4-remaining}]
\textit{Three fundamental degrees in type $F_4$.}\par\nobreak
\noindent
Theorem~\ref{thm:ordinary-finite-normalization} proves the assertion
about normalization. The adjoint space \(F_{\omega_1}\) is contained
in \(\OrdCl_{F_4}\) by Proposition~\ref{prop:ordinary-F4-adjoint}.
Since \(S\subseteq\OrdCl_{F_4}\) and the four fundamental
spaces generate \(\InvRing_{F_4}\) over \(S\) by Cartan multiplication,
equality is equivalent to the inclusion of
\(F_{\omega_2},F_{\omega_3},F_{\omega_4}\) in \(\OrdCl_{F_4}\).
Theorem~\ref{thm:ordinary-fundamental-finiteness} gives the
componentwise equivalence, and
Corollary~\ref{cor:ordinary-relative-finiteness} gives the finite generation assertion for
the principal cluster algebra $\OrdCl_{F_4}$.
\end{proof}

\section{Scalar Baxter equations (proofs for Section~\texorpdfstring{\ref*{sec:baxter-operators}}{28})}
\label{app:baxter-operators}

In this appendix we prove the auxiliary results of
Section~\ref{sec:baxter-operators}. We start with the exchanges on a
rooted Dynkin diagram and the eliminations in types \(A_3\) and
\(B_2\). We then prove the rank criterion, recover the Steinberg
parameters and justify the finite computations of the scalar coefficients by
cluster mutations and by representation matrices.

\subsection{Exchanges on a rooted Dynkin diagram}
\label{apx:c-rooted}

Here we use the Coxeter order rooted at \(o\) to compute the
common degree of the two variables in each column just before
its last mutation. We then describe the resulting exchanges
in the tree rooted at \(r=o^*\).

\begin{proof}[Proof of Lemma~\ref{bax:rooted-degree}]
\textit{The common fundamental degree.}\par\nobreak
\noindent
Let \(p\) denote the positive part in the fundamental-weight
basis. If \(m_i>1\), both sites \((i,0)\) and \((i,-1)\) were
last mutated in round \(m_i-1\) by \eqref{bax:sweep-word}.
Proposition~\ref{bax:input-section-sweep} gives \(X_i\) and
\(Y_i\) the common degree \(p(c_o^{-(m_i-1)}\omega_i)\).
If \(m_i=1\), both sites still carry their initial variables,
and the same formula gives \(\omega_i\). In either case,
\[
 p(c_o^{-(m_i-1)}\omega_i)
     =p(-c_o\omega_{i^*})=\omega_o.
\]
For the last equality, the parent-before-child order gives
\[
 c_o\omega_j=\omega_j-\sum_{a\in[o,j]}\alpha_a.
\]
Here \([o,j]\) is the unique vertex path from \(o\) to \(j\).
In the fundamental-weight basis the only negative coefficient
of this weight is \(-1\) at \(o\). Its coefficients at
other vertices of the path are zero, and its coefficients
outside the path are nonnegative. This proves the claim for
\(X_i\) and \(Y_i\), even when \(Y_i\) is frozen.
The degree of \(Q_{o,1}\) is \(\omega_o\) by definition.
\end{proof}

\Needspace{15\baselineskip}
\begin{proof}[Proof of Theorem~\ref{bax:ade-endpoint-theorem}]
\textit{Rooted fundamental-degree exchanges.}\par\nobreak
\noindent
Lemma~\ref{bax:rooted-degree} gives the degree assertion.
At the last mutation in column \(i\), Lemma~\ref{bax:sweep-row-basis}
gives the entry \(-1\) at \((j,0)\) for each neighbor \(j\).
To determine the variable at this vertex, put \(s=m_i\).
By \eqref{bax:rooted-depths}, a child \(j\) of \(i\) in the tree
rooted at \(o\) has \(m_j=s\) or \(s+1\), and a parent has
\(m_j=s\) or \(s-1\). The round proceeds in reverse Coxeter
order, so a child has already performed its block in round \(s\).
When \(m_j=s\), column \(j\) has therefore finished if \(j\)
is a child of \(i\), and has one mutation left if \(j\) is the
parent of \(i\). If \(m_j=s+1\), the child has completed its
penultimate block \((j,0),(j,-1)\) in
\eqref{bax:sweep-word}, leaving only \((j,0)\) for the next
round. If \(m_j=s-1\), the parent finished in the preceding round.

A finished column carries \(T_{j^*,0}\) at \((j,0)\). In every
other case only the last mutation remains, so the variable there
is \(X_j\). By \eqref{bax:rooted-depths}, changing the root from
\(o\) to \(r\) reverses precisely the edges with unequal depths.
This gives the four cases in the table.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Tree rooted at \(o\) & \(m_j-m_i\) & Variable at \((j,0)\) & Tree rooted at \(r\)\\
\midrule
Child  & \(0\)  & \(T_{j^*,0}\) & Child\\
Child  & \(1\)  & \(X_j\)       & Parent\\
Parent & \(0\)  & \(X_j\)       & Parent\\
Parent & \(-1\) & \(T_{j^*,0}\) & Child\\
\bottomrule
\end{tabular}
\end{center}
Outside the upper frozen rows, the only other nonzero entry
is \(+1\) from \(Y_i\). Thus the negative entries give precisely
the unfinished parent and the completed children in the tree
rooted at \(r\), as in \eqref{bax:rooted-tq}.

The column at \(r\) has no unfinished parent. Homogeneity
now restores the upper frozen rows uniquely, since their
dominant degrees form the fundamental-weight basis. No upper
entry is required in a nonroot column. At \(r\), the only
upper entry is \(-1\) from \(Q_{o,1}\). The endpoint is
\(T_{i^*,0}\) by Corollary~\ref{bax:normalized-endpoints},
which proves the full exchange formula.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{bax:orientation-reindexing}]
\textit{Reindexing the rooted relations.}\par\nobreak
\noindent
On an edge \(i\to j\) in the initial orientation, the difference
\(\delta_j-\delta_i\) is \(0\) when the orientations agree
and \(1\) when the new orientation reverses the edge.
Since \(\delta_o=0\) and the successive differences along edges
are integral, every \(\delta_i\) is integral. On a reversed edge
the \(j\)-indices shift by one more than the \(i\)-indices.
Relative to the shifted column, the two neighboring rows at
levels \(k,k-1\) therefore move to levels \(k+1,k\), as required
by \eqref{eq:ordinary-matrix}. Hence the first assignment preserves
the entire seed, including both exchange monomials. Its inverse
uses \(-\delta_i\).

To check the Steinberg parameters, we realize the change of
orientation directly on the group elements in
\eqref{bax:independent-recurrence}, where \(\sigma=1\).
Suppose first that \(a\) is a local maximum of the height
function. All its neighbors follow \(a\) in the Coxeter word,
so we can commute \(a\) past the preceding letters. With
\(H_k=g_k^{-1}\), write
\[
 H_{k+1}=H_k z_a(T_{a,k})B_k,
\]
where \(B_k\) is the ordered product of the remaining factors.
Moving \(a\) to the end of the word reverses its incident edges
and lowers its height by two. To start each new block immediately
after the old first factor, put \(H'_k=H_kz_a(T_{a,k})\).
Then
\[
 H'_{k+1}=H'_k B_k z_a(T_{a,k+1}).
\]
Thus \(T'_{a,k}=T_{a,k+1}\) and \(T'_{j,k}=T_{j,k}\) for \(j\ne a\).
Since \(\langle\omega_j,\alpha_i^\vee\rangle=0\) for \(i\ne j\),
\(z_i(t)\) fixes the highest vector of weight \(\omega_j\) in this
case. In particular \(B_k\) fixes the highest vector of weight
\(\omega_a\). Taking principal minors therefore gives
\[
 Q'_{a,k}=Q_{a,k+1},\qquad Q'_{j,k}=Q_{j,k}\quad(j\ne a).
\]
In the direction of \eqref{bax:orientation-map}, the old index
\(k\) therefore becomes \(k-1\) at \(a\), as required by
\(\delta_a=-1\). The inverse operation raises a local minimum
by two.

It remains to pass from \(\xi^s\) to \(\xi^t\) without moving \(o\).
If the current height exceeds the target anywhere, choose a vertex
of greatest current height among those with positive excess.
A higher neighbor would also have positive excess, since both
height functions change by one along an edge. Thus the chosen
vertex is a local maximum. Its excess is even, so lowering it by
two decreases the sum of the absolute height differences.
Similarly, a vertex of least current height among those with a
deficit is a local minimum and can be raised by two. These steps
terminate and never move \(o\). Composing the identifications
gives both assignments in \eqref{bax:orientation-map}. They
commute with translation, and \(\delta_o=0\) fixes every \(Q_{o,k}\).
\end{proof}

\subsection{Scalar equations in type \texorpdfstring{$A_3$}{A3} and automorphism-twisted type \texorpdfstring{$B_2$}{B2}}
\label{apx:c-examples}

\begin{proof}[Proof of Lemma~\ref{bax:a3:cyclic-state}]
\textit{A basis for the middle fundamental coefficient space.}\par\nobreak
\noindent
The six functions in
\eqref{bax:a3:past-coordinates}--\eqref{bax:a3:state-coordinates}
are obtained from the six \(p_{ij}\) by a linear change of basis
with polynomial entries and determinant \(\pm1\). The \(p_{ij}\)
are linearly independent as regular functions on \(SL_4\), since
their joint values include the six coordinate decomposable
two-vectors. Hence the state functions are linearly independent
over the universal coefficient field.

Modulo the span of the first four basis vectors,
\eqref{bax:a3:R}--\eqref{bax:a3:S} give \(Q_{2,k+2}\equiv R_k\)
and \(Q_{2,k+3}\equiv S_k+T_{2,k+2}R_k\).
Subtracting \(T_{2,k+2}\) times the first auxiliary row from
the second leaves the rows of \(R_k,S_k\) in the directions
\(U_k,V_k\). Hence the determinant is
\[
 \det\begin{pmatrix}
 -T_{3,k}&-T_{1,k}\\
 T_{1,k+1}&T_{3,k+1}
 \end{pmatrix}=-\Delta_k.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{bax:a3:scalar}]
\textit{The middle-coordinate Baxter equation.}\par\nobreak
\noindent
The signed two-row minors of the matrix immediately before
\eqref{bax:a3:coefficients} may be taken as
\(-\Delta_{k+1},\beta_k,\Delta_k\), in row order.
Their linear combination of the three rows vanishes, giving
\eqref{bax:a3:scalar-equation}. Substitution of
\eqref{bax:a3:R}--\eqref{bax:a3:H} shows the claimed support and
extreme coefficients. A common factor of \(\Delta_k\) and
\(\Delta_{k+1}\) can depend only on \(T_{1,k+1}\) and
\(T_{3,k+1}\). It must therefore divide both coefficients of
\(T_{1,k}\) and \(T_{3,k}\) in \(\Delta_k\), namely
\(-T_{1,k+1}\) and \(T_{3,k+1}\). These are relatively prime,
so the scalar relation is primitive.

Lemma~\ref{bax:a3:cyclic-state} proves that six consecutive
translates are independent, and hence that the order is six.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{bax:a3:specialization}]
\textit{Specialized orders.}\par\nobreak
\noindent
The change from \(p_{ij}\) to the six state functions stays
invertible after specialization because its determinant is
\(\pm1\). If \(\Delta_k\ne0\), the determinant of the six
consecutive functions remains nonzero as well.

We now consider the case \(\Delta_k=0\). If \(T_{1,k}T_{3,k}\ne0\), the formulas
for \(R_k,S_k\) give \eqref{bax:a3:order-five}, with extreme
coefficients \(T_{3,k}\) and \(-T_{1,k+1}\). The first five
shifts are independent because the fifth has nonzero auxiliary
row \((-T_{3,k},-T_{1,k})\). If \(T_{1,k}=T_{3,k}=0\), the first
four shifts remain independent, and \(R_k=0\) closes the system.
These cases exhaust the possibilities, since in a difference
field the shift preserves nonvanishing and \(\Delta_k=0\)
precludes exactly one of \(T_{1,k},T_{3,k}\) being zero.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{bax:b2:cyclic-state}]
\textit{Four independent translates.}\par\nobreak
\noindent
Applying \eqref{bax:independent-recurrence} twice gives
\[
 g_{k+2}^{-1}=g_k^{-1}M_k,\qquad
 M_k=z_1(T_{1,k})z_2(T_{2,k})z_3(T_{1,k+1})z_2(T_{2,k+1}).
\]
In the defining representation this matrix is
\[
 M_k=\begin{pmatrix}
 T_{1,k}&T_{1,k+1}-T_{2,k}T_{2,k+1}&T_{2,k}&-1\\
 1&0&0&0\\
 0&T_{2,k+1}&-1&0\\
 0&1&0&0
 \end{pmatrix}.
\]
For \(v=e_1\), the first two columns are \(e_1\) and
\(T_{1,k}e_1+e_2\). Expanding along them gives
\[
 \begin{aligned}
 &\det\bigl(v,M_kv,M_kM_{k+2}v,M_kM_{k+2}M_{k+4}v\bigr)\\
 &\qquad=\det\begin{pmatrix}
 T_{2,k+1}&T_{1,k+4}T_{2,k+1}-T_{2,k+3}\\
 1&T_{1,k+4}
 \end{pmatrix}=T_{2,k+3}.
 \end{aligned}
\]
This determinant is nonzero over the field of independent Steinberg
parameters. As the initial matrix \(g_k^{-1}\) varies, its
first row ranges over all nonzero covectors of the defining
representation. Pairing the four columns with this row therefore
gives four linearly independent principal functions for the
indicated shift.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{bax:b2:scalar}]
\textit{A Baxter equation with shift by two.}\par\nobreak
\noindent
Direct cancellation proves \eqref{bax:b2:certificate}.
Since every \(E_j\) vanishes, this proves the scalar identity in
the universal coordinate ring. This polynomial combination uses no
extra multiplier and no division by a principal minor or a Steinberg parameter.

Lemma~\ref{bax:b2:cyclic-state} gives the order-four lower bound.
Any common polynomial factor of the
coefficients in \eqref{bax:b2:scalar-equation} would divide both
\(T_{2,k+1}\) and \(T_{2,k+3}\), which are independent indeterminates.
This proves primitivity.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{bax:b2:specialization}]
\textit{Specialized orders in the twisted \(B_2\) example.}\par\nobreak
\noindent
The shift is a field automorphism, so the \(T_{2,j}\) are either
all nonzero or all zero. In the first case the determinant
\(T_{2,k+3}\) computed above and the leading coefficient
\(T_{2,k+1}\) in \eqref{bax:b2:scalar-equation} are both nonzero.
Thus the minimal order remains four.

In the second case we return to the exchanges preceding
\eqref{bax:b2:certificate}. The combination \(E_4+E_5-E_6=0\)
gives
\[
 Q_{1,k+6}-T_{1,k+4}Q_{1,k+4}-T_{1,k+3}Q_{1,k+2}+Q_{1,k}
 =-T_{2,k+3}Z_{k+2}.
\]
Since \(Z_{k+2}\) is a cluster variable, it is regular in the
initial group element and the Steinberg parameters by
Corollary~\ref{alg:upper-input}(i). Thus the right side specializes
to zero. In the first three columns of the determinant in the
proof of Lemma~\ref{bax:b2:cyclic-state}, rows \(1,2,4\) form
the matrix
\[
 \begin{pmatrix}
  1&T_{1,k}&T_{1,k}T_{1,k+2}+T_{1,k+1}-T_{2,k}T_{2,k+1}\\
  0&1&T_{1,k+2}\\
  0&0&1
 \end{pmatrix}.
\]
Its determinant is one. Hence the first three translates remain
linearly independent as functions of the initial group element,
which proves minimality.
\end{proof}

\subsection{Elimination and the bilinear formula for Steinberg parameters}
\label{apx:c-elimination}

\begin{proof}[Proof of Proposition~\ref{bax:closure-certificate}]
\textit{Rank criterion for eliminating the auxiliary functions.}\par\nobreak
\noindent
Projection onto the auxiliary columns maps the row space of
\(R\) onto that of \(R_V\). By rank--nullity, the kernel,
consisting of rows of the form \((p,0)\), has dimension
\(\operatorname{rank}R-\operatorname{rank}R_V\).
Each such row gives an identity \(pQ=0\).
By Theorem~\ref{bax:universal-order}, the \(N_i+1\) entries of
\(Q\) span an \(N_i\)-dimensional space over \(K_T\). Their
space of scalar relations is therefore one-dimensional.
The map \((p,0)\mapsto p\) embeds the kernel into this line.
Hence elimination gives a nonzero relation exactly when the
rank difference is one. Every such relation has order \(N_i\)
and the primitive normalization of Theorem~\ref{bax:universal-order}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{bax:recognition}]
\textit{Recognition of a scalar equation.}\par\nobreak
\noindent
By Theorem~\ref{bax:universal-order}, every universal annihilator
of \(Q_{i,k}\) is a left multiple \(P=HL_i\). If \(P\) has
order \(N_i\), additivity of orders gives \(H\in K_T^\times\).
If \(P\) is also monic, then \(H=1\) since \(L_i\) is monic.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{bax:section-minor-lemma}]
\textit{A Steinberg parameter as a principal minor.}\par\nobreak
\noindent
Every factor to the right of \(x_i(T_{i,k})\dot s_i\) fixes the
highest vector \(v_i\). The \(\alpha_i\)-string through \(v_i\) gives
\[
 x_i(T_{i,k})\dot s_i v_i=T_{i,k}v_i+f_iv_i.
\]
Every remaining factor fixes \(v_i\).  Its root differs from
\(i\), so it preserves the coefficient of \(\alpha_i\) in the
root expansion of \(\omega_i-\mu\) for each weight \(\mu\).
The vector \(f_iv_i\) therefore contributes zero to the highest
coefficient, leaving \(T_{i,k}\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{bax:bilinear-wronskian}]
\textit{A bilinear formula for the Steinberg parameters.}\par\nobreak
\noindent
Lemma~\ref{bax:section-minor-lemma} gives
\[
 \mathcal T_i(u)=
 \phi_i\bigl(\rho_i(W(\eta u)^{-1}Z\sigma(W(u)))v_i\bigr).
\]
We insert \(\sum_\alpha e_\alpha e_\alpha^*=1\) and use
\(\rho_i(Z)e_\alpha=\mu_\alpha(Z)e_\alpha\) to obtain the formula.
\end{proof}

\subsection{Mutation paths and polynomial coefficients of the Baxter equation}
\label{apx:c-construction}

\begin{proof}[Proof of Lemma~\ref{lem:ordinary-sweep-degrees}]
\textit{Bidegrees in the valued seed.}\par\nobreak
\noindent
Write \(D_s(t)\) for the pair of left and horizontal torus weights
at \((i,-m+t)\) after round \(s\). Thus \(t=m\) is the top mutable
site and \(t=0\) the lower frozen site.
Formula~\eqref{allcl:intermediate-bidegrees} gives the prescribed
values at \(s=0\) and \(t=0\). Using the positive entries from
Lemma~\ref{lem:ordinary-sweep-orbit-folding}, homogeneity of the
exchange gives
\[
 \begin{aligned}
 D_s(m)&=D_{s-1}(m-1)-D_{s-1}(m)+\sum_jp_j(s)U_j,\\
 D_s(t)&=D_s(t+1)+D_{s-1}(t-1)-D_{s-1}(t)
                                  &&(s\le t<m).
 \end{aligned}
\]
In round \(s\) the positions are visited in the order
\(m,m-1,\ldots,s\). Hence at \(s\le t<m\) the upper neighbor
has already changed and the lower one still has its previous
value. The entries with \(t<s\) remain unchanged.

In the first line the difference of the two earlier degrees is
\((c^{m-s}\omega_i-c^{m-s+1}\omega_i,0)\).
In the second it is
\((c^{t-s}\omega_i-c^{t+1-s}\omega_i,0)\).
Descending induction on \(t\) in each round therefore gives
\eqref{allcl:intermediate-bidegrees}.  Finally,
\(c^{-m}\omega_i=-\omega_i\) gives \(p_j(m)=0\) for every \(j\),
and hence the final bidegree.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{allcl:degree-bound}]
\textit{Polynomial degree bound.}\par\nobreak
\noindent
The operator \(E_\beta\) representing a root vector in
\(\mathfrak g_\beta\) on \(V_G(\lambda)\) satisfies
\(E_\beta^{M_\lambda+1}=0\). Indeed, the number of raising steps
in an \(\mathfrak{sl}_2\)-string is bounded by the largest coroot
pairing among the weights of the representation. This linear
functional on the weight polytope attains its maximum in the Weyl
orbit of \(\lambda\). Thus \(\rho_\lambda(x_a(T))\) has degree
at most \(M_\lambda\).
One shift contains \(e|J|\) such factors and a constant
intertwiner, so its matrix has degree at most \(c\).

The column \(F_e^jv_\lambda\) consequently has degree at most
\(cj\) and uses only the parameters with \(k\le t<k+je\).
The maximal minor omitting column \(j\) has degree at most
\(c(\sum_{a=0}^N a-j)\). This is the first bound in
\eqref{allcl:minor-degree}.

In the split rational form of Subsection~\ref{allcl:construction},
the constant matrices have rational entries. The columns
\(F_e^jv_\lambda\), \(0\le j\le N\), have entries in
\(\mathbb Q[T_{a,t}:(a,t)\in\mathcal J]\), as do their maximal
minors. Dividing the signed minors by their polynomial gcd cannot
increase the degree of any entry. The bound thus holds for the
primitive tuple.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{allcl:finite-linear-search}]
\textit{Finite calculation of the coefficient tuple.}\par\nobreak
\noindent
Lemma~\ref{allcl:degree-bound} guarantees a nonzero kernel vector,
which Gaussian elimination computes. Grouping its entries by the
shift index gives a tuple of polynomials in the Steinberg parameters.
Algebraic independence of the parameters ensures that the tuple is
nonzero. The relation holds in the decorated coordinate ring
because restriction to the initial torus of principal minors is
injective. It is therefore a universal identity.
By Theorem~\ref{bax:universal-order}, this relation has order
\(N\) and its tuple is a polynomial multiple of the primitive
tuple. Dividing the entries by their gcd in
\(\mathbb Q[T_{a,t}:(a,t)\in\mathcal J]\) removes this factor
up to a nonzero rational scalar. Clearing rational denominators
and removing the common integer content now gives the integral
tuple, unique up to sign.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{allcl:graph}]
\textit{Saturated ideal of the recorded exchanges.}\par\nobreak
\noindent
Let \(I=(E_1,\ldots,E_s)\). Each \(E_j\) evaluates to zero and
\(H\) has nonzero image in the initial fraction field. Thus every
element of \(I:H^\infty\) evaluates to zero. For the converse,
let \(F\) evaluate to zero and set \(F_s=F\). For
\(j=s,s-1,\ldots,1\), define
\[
 b_j=\deg_{z_j}F_j,\qquad
 F_{j-1}=w_j^{b_j}F_j\big|_{z_j=M_j/w_j}.
\]
For \(F_j=0\) take \(b_j=0\). Since \(w_j\) and \(M_j\)
involve only earlier variables, \(F_{j-1}\) is a polynomial
in the initial variables and \(z_1,\ldots,z_{j-1}\).
It still evaluates to zero. In particular \(F_0=0\) by
algebraic independence of the initial variables.

Writing \(F_j=\sum_a A_a z_j^a\), we have
\[
 w_j^{b_j}F_j-F_{j-1}
 =\sum_a A_aw_j^{b_j-a}\bigl((w_jz_j)^a-M_j^a\bigr)
 =C'_jE_j,
\]
where the difference of powers gives \(C'_j\) explicitly.
Multiplication by \(\prod_{i<j}w_i^{b_i}\) and summation give
\[
 \left(\prod_{j=1}^s w_j^{b_j}\right)F
  =\sum_{j=1}^s\left(\prod_{i<j}w_i^{b_i}\right)C'_jE_j.
\]
For \(r=\max\{0,b_1,\ldots,b_s\}\) the monomial on the left
divides \(H^r\), since the definition of \(H\) counts each
occurrence of a repeated factor. Multiplying by the quotient
gives \eqref{allcl:polynomial-certificate} and proves the reverse
inclusion.

To bound \(r\), put \(L_j=\max\{2,\deg M_j\}\). For each nonzero
term \(A_a z_j^a\), the corresponding term of \(F_{j-1}\)
has degree at most
\[
 (\deg F_j-a)+(b_j-a)+aL_j
 \le L_j\deg F_j,
\]
since \(a\le b_j\le\deg F_j\) and \(w_j\) is a single variable.
Iterating this bound from \(F_s=F\) down to \(F_1\) gives
the claimed estimate for every \(b_j\). If an intermediate
polynomial vanishes, all subsequent elimination steps have
exponent zero.
\end{proof}

\subsection{Computing the coefficients from the Cartan matrix}
\label{apx:c-arithmetic}

\begin{proof}[Proof of Lemma~\ref{allcoeff:representation}]
\textit{Finite construction of the highest-weight module.}\par\nobreak
\noindent
For the recursive construction in
Subsection~\ref{allcoeff:construction}, induction identifies the
computed Gram matrix at each weight with the one in the abstract
highest-weight module. Lowering words span each weight space,
so retaining a maximal independent family in each such space
gives a basis on which the computed actions are exact.

We stop at the first height at which no new vector is retained.
Every candidate is obtained by lowering a vector retained at the
preceding height, so all subsequent candidate sets are then empty.
Finite dimensionality guarantees that we reach such a height.
The Weyl dimension formula gives an independent check on the
final basis size.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{allcoeff:witness}]
\textit{A finite specialization with nonzero determinant.}\par\nobreak
\noindent
Lemma~\ref{allbax:independent-iterates} gives nonvanishing.
The column estimate in the proof of Lemma~\ref{allcl:degree-bound}
applies to any dominant integral weight \(\lambda\). Since \(d_j\)
has degree at most \(cj\), we have
\(\deg\Delta\le c\sum_{j=0}^{N-1}j=cN(N-1)/2\).
If the determinant vanished on the entire
grid, fixing all but the last variable at grid points would give
a univariate polynomial of degree at most \(D_0\) with \(D_0+1\)
distinct zeros. Each coefficient in that variable would then
vanish on the smaller grid. Induction on the number of variables
would force the determinant to vanish identically.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{allcoeff:operator-construction}]
\textit{Finite arithmetic construction of scalar coefficients.}\par\nobreak
\noindent
Lemma~\ref{allcoeff:representation} gives the Chevalley matrices
and the lowering words. Formula~\eqref{allcoeff:pinned-factors}
gives the pinned factors, and the lowering words determine the
intertwiner \(S_e\). We form \(B_k\) by
\eqref{allcoeff:stride-matrix} and obtain the columns \(d_j\)
by multiplying the successive shifted matrices as in the display
following \eqref{allcoeff:stride-matrix}.

Enumerating the grid in Lemma~\ref{allcoeff:witness} yields an
exact specialization at which the first \(N\) columns are
independent. Each pivot chosen there has nonzero value and hence
is a nonzero rational function. Using the same pivot positions
over the rational function field, we solve
\[
 \sum_{j=0}^{N-1}a_j(T)d_j=-d_N.
\]
The stored additions, products, and inversions compute the monic
coefficients. The recorded row operations and back substitutions
verify the identity.

Every arithmetic operation can be evaluated on polynomial
numerator--denominator pairs.  A common denominator yields a
polynomial tuple, and polynomial greatest-common-divisor
computation gives its primitive normalization.
Theorem~\ref{bax:universal-order} proves its order and uniqueness.
\end{proof}

\section{Spectral bounds and the full Lie algebra action}\label{app:char-screen}

In this appendix we explain how the character image of
Section~\ref{sec:characters} sits in the completed Grothendieck
ring. We then ask which parts of the Lie algebra action extend
to larger rings of series. The negative Borel subalgebra acts
on all series in $\mathcal A_{\rm bd}$ by
Theorem~\ref{thm:char-horizontal}. On that ring we can construct
opposite root operators by choosing a cut. We show why these
operators cannot agree on the regular character image with the
geometric ones of Theorem~\ref{thm:char-action}.

\subsection{Invariants on one or several spectral components}

In this subsection we first specify how we complexify the
Grothendieck ring. We then compare independent changes of initial
value on different spectral components with a simultaneous change
on all of them.

We use the category
$\mathcal O$ of the quantum Borel with the completion in
\cite[Definition~2.15]{FHExtended}. Every integral series of rational
$\ell$-weights with finite support at each ordinary weight and
support in finitely many downward cones is the character of a
unique completed virtual class. Indeed each monomial $M$ has a
simple object with that highest $\ell$-weight, with a one dimensional
top and all other weights strictly lower
\cite[Lemma~3.3]{HJAsym}, \cite[Theorem~2.13]{FHExtended}.
Subtract its character with the required multiplicity at each
maximal weight and repeat downwards. Above any given weight each
original cone contains only finitely many weights. Induction within
these finite sets gives local finiteness even with absolute
multiplicities. Comparison at a maximal weight proves uniqueness.

Choose compatible fractional powers of $v$ for the lattice $L$.
All the $X$-monomials are then rational $\ell$-weights. Each element of
$\mathcal D_V$ is a finite complex linear combination of integral
series, by the full seed Laurent formula and the integral unit
expansions of its images, together with the principal inverses.
Thus $\mathcal B_V$ and $\mathcal D_V$ lie in the character image
of $\C\otimes_{\Z}K_0(\mathcal O)$. For the larger series rings
this assertion concerns their complexified integral forms. A bare
$\ell$-weight need not be the character of the corresponding simple.

For several components take the algebraic tensor product of the
regular images, with finite dependence on components. It embeds
because the variables are disjoint. Indeed a finite linearly
independent set of series is separated by finitely many coefficient
functionals, and these functionals tensor on disjoint variables.
When a separate copy of $\mathfrak g$ acts on each component,
the invariant ring is the tensor product of the $\mathcal T_V$
by Theorem~\ref{thm:char-action}. For each
representative $a$ of $\C^\times/v^\Z$ use the origins $\epsilon_i$
and $\epsilon_i+1$ with that same base. The common shift preserves
the relations among the labels. These choices account for both
parities, so together the invariant rings generate the character
ring of finite-dimensional modules over $\C$.
For the diagonal action, let $F_{0,1}$ and $F_{0,2}$ be the
initial group coordinates of two components. Simultaneous right
multiplication fixes $F_{0,1}F_{0,2}^{-1}$, whose entries can vary
even when both sequences of Steinberg parameters are fixed.

For instance, take the two parities in type $A_1$ and use a common
origin for the labels. Then
$J=X_0P_1-X_1P_0$ is fixed by the three diagonal generators since
$P_r=\mathsf S X_r$, $\mathsf S P_r=\mathsf E X_r=0$ and
$\mathsf E P_r=X_r$. Independent rescaling of the two parities
fixes every $Y$ but gives the two nonzero summands of $J$ distinct
nontrivial characters. Thus the invariant $J$ lies outside the Laurent ring in the $Y$'s.
In particular, the invariant ring for the diagonal action
strictly contains the tensor product of the two invariant rings
for the separate actions.

\subsection{A Lie algebra action depending on the choice of a cut}

In this subsection we keep the Borel derivations on $\mathcal A_{\rm bd}$
and construct the remaining vector fields using a point of the open
cell in $N_-\backslash G$. We then illustrate in rank one how the
choice of a cut affects the action.

\begin{proposition}\label{prop:char-extension}
The Borel action on $\mathcal A_{\rm bd}$ extends to $\mathfrak g$
and hence gives an action of $^L\mathfrak a$. For the extension
constructed below,
\[
 \mathcal A_{\rm bd}^{\mathfrak g}
   =\mathcal A_{\rm bd}^{\mathfrak b_-(\mathfrak g)}.
\]
\end{proposition}
\begin{proof}
In geometric signs let $\partial_{e_b}=\mathsf S^b$ and
$\partial_{h_b}=-\mathsf H^b$. Write $W$ for the expanded longest
lift. The principal minors of $\Phi(F_0)W$ are the longest chamber
series for the intervals at the cut. They are units in
$\mathcal A_{\rm bd}$ since the inverse of a leading monomial
times $1+U$ uses no additional labels. Thus this point belongs to
$N_+HN_-$. Conjugating by $W^{-1}$ and multiplying on the right
by $W^{-2}\in H$ gives
\[
 W^{-1}\Phi(F_0)=l b,\qquad l\in N_-,\quad b\in B_+ .
\]
By Theorem~\ref{thm:char-horizontal} and uniqueness of factorization
over dual numbers, $\partial_z b=bz$ for $z\in\mathfrak b_+$.

Let $\operatorname{pr}_+$ be projection along $\mathfrak n_-$
onto $\mathfrak b_+$ and choose a basis $z_j$ of $\mathfrak b_+$.
First regard $b$ as the variable in $B_+$ and $\partial_z$ as
the field $b\mapsto bz$. Put
\[
 a_x=\Ad(b^{-1})\operatorname{pr}_+(\Ad(b)x)
     =\sum_j a_x^j z_j,\qquad
 \mathcal L_x=\sum_j a_x^j\partial_{z_j}.
\]
On the open cell the field of right multiplication is $b\,a_x$,
by splitting $\Ad(b)x$ into its two projections. Its bracket
identity in this frame is
$a_{[x,y]}=[a_x,a_y]+\mathcal L_x(a_y)-\mathcal L_y(a_x)$.
Now evaluate the coefficients at the Gauss factor above and
use the given derivations on series. The identity survives
evaluation since $\partial_z b=bz$ on every coordinate of that
factor. Expanding the commutator gives
$[\mathcal L_x,\mathcal L_y]=\mathcal L_{[x,y]}$ on every series.
For $x\in\mathfrak b_+$ we have $a_x=x$. Composing with the
Chevalley involution proves the result, including the invariant
assertion since the new fields are linear combinations of Borel
derivations with coefficients in the ring.
\end{proof}

In rank one, let $X$ and $P=\mathsf S X$ be the pair at the chosen cut,
and put $t=X/P$. The lower row of $\Phi(F_0)$ is $(P,X)$.
The first row of $b$ is therefore $(-P,-X)$, and the projection
formula for the raising operator gives
\[
 E_*=-t\mathsf H+t^2\mathsf S .
\]
It sends $X$ to zero and $P$ to $X$. For the next pair $X',P'$
with $PX'-XP'=1$, however, $E_* X'=-X/P^2$. Thus moving the cut
changes the action even on principal minors.

Every fundamental character is a unit in this completion by its
unique highest monomial. A derivation killing it also kills its
inverse, which is outside $\mathcal T_V$ by algebraic independence.
Thus even on one component no action by derivations fixing
$\mathcal T_V$ has precisely that polynomial invariant ring here.

\subsection{Restrictions imposed by the Cartan bracket}
Here we show that the dependence on the cut reflects an obstruction
to extending the geometric action. We then examine what happens
when the upper bound on spectral labels is removed. We use the
Cartan eigenspaces to read off individual components of the image
of an infinite sum without assuming continuity.

\begin{lemma}\label{lem:char-projection}
Suppose $H=\mathsf H_i$, $[H,D]=kD$, $HA_n=(cn+b)A_n$ with
$c\ne0$, and $Z=\sum_n n!A_n$ is allowed, as are the sums
$Z_n=\sum_{j\ne n}j!A_j/(c(j-n))$. Indices range over a subset of
positive integers. The component of $DZ$ of degree $cn+b+k$ is
$n!DA_n$.
\end{lemma}
\begin{proof}
Apply $D$ to $Z-n!A_n=(H-cn-b)Z_n$ to obtain
\[
 DZ-n!DA_n=(H-cn-b-k)DZ_n.
\]
Projection retains the monomials of the indicated degree.
The right side has zero projection there, and $DA_n$ already
has that degree. This uses the coefficientwise action of $H$
alone.
In our examples the auxiliary sums have the same support bounds,
and $j-n$ divides $j!$ for $j>n$. Thus complexification after
integral completion suffices as well.
\end{proof}

\begin{proposition}\label{prop:char-obstructions}
For every $i$, no linear operator on $\mathcal A_{\rm bd}$ of
$\mathsf H_i$-degree two agrees with $\mathsf E_i$ on $\mathcal B_V$.
For any extension of the orbit Borel to a full Lie action by
derivations there, its $i$th raising operator fails to commute with
the period shift on at least one $Y$-variable. On $\mathcal A(V)$ the coefficientwise $\mathsf H_i$
precludes even a linear extension of $\mathsf S_i$ from polynomials
satisfying the Cartan bracket.
\end{proposition}
\begin{proof}
\textit{Agreement with the horizontal action.}
Choose $D>0$ of the allowed parity for $i$.
For odd positive $n$ put $r_n=-Dn$,
$A_n=X_{i,D}^nP_{i,r_n}$ and $B_n=X_{i,D}^n X_{i,r_n}$.
The degrees are $n-1,n+1$ and $\wt B_n=0$. The weights in $A_n$
are $-((Dn+d_i)/(2d_i)+h)\alpha_i$, $h\ge0$, and all labels are
at most $D+1$. Thus $Z$ in Lemma~\ref{lem:char-projection} exists.
The proposed operator must send $A_n$ to $B_n$. This is also forced
by $[E,\mathsf S_i]=\mathsf H_i$ for a raising derivation $E$
annihilating every $X_{i,r}$. The lemma forces infinitely many
distinct monomials of weight zero, a contradiction.

\smallskip\noindent
\textit{Commutation with translation.}
Suppose now that a raising derivation $E$ commutes with $\mathsf T$
on all $Y$. This is meaningful since $EY$ has coweight degree
$\alpha_i^\vee$ by the Cartan brackets. Choose one allowed label
$u_j$ in each $Y$ column and set
\[
 M=X_{i,D}X_{i,-D}\prod_j Y_{j,u_j}^{-C_{ji}},\qquad
 A_n=M^n\mathsf T^{2n}Y\quad(n\ge1).
\]
Here $\wt M=-\alpha_i$. The $A_n$ have degrees $2n$, bounded
labels and weights $\wt Y-n\alpha_i$. The lemma forces
\[
 n!\big(M^n\mathsf T^{2n}(EY)+nM^{n-1}E(M)\mathsf T^{2n}Y\big)
\]
in degree $2n+2$. A monomial of $EY$ of weight $\mu$ gives
weight $\mu+n(2d/d_i-1)\alpha_i$ in the first term. The second
term lies below fixed tops shifted by $-(n-1)\alpha_i$, so cannot
cancel it for large $n$. Hence $EY=0$ for every $Y$.
Successive ratios then give $EX_{j,r}/X_{j,r}=v_c$ depending only
on $c=b(j,r)$. Applying $[E,\mathsf S_j]=\delta_{ij}\mathsf H_i$
to $Y_{j,s}$ gives $E m_{j,s}=0$. Logarithmic differentiation
gives $2v_c-\sum_{b\sim c}v_b=0$. The Cartan matrix of $G$ is
invertible, so $E$ kills every $X$. The first test rules out
such a raising derivation.

\smallskip\noindent
\textit{Removing the spectral bound.}
Finally use odd $n$ and $A_n=X_{i,-D}^n X_{i,(2d_i+D)n}$.
These monomials have weights $-n\varpi_i$ and degrees $n+1$.
A positive multiple of $\varpi_i$ belongs to $Q_+$, so the sums
are allowed in $\mathcal A(V)$. In degree $n-1$ the forced output
contains a term of weight
\[
 -n\varpi_i+\big((1+D/(2d_i))n-1/2\big)\alpha_i
\]
from the first summand of the last factor's screening. All signs
are positive. Take $1+D/(2d_i)$ larger than the coefficient of
$\alpha_i$ in $\varpi_i$. The forced weights violate the upper
bound. The argument applies also in the unrestricted completed
virtual character ring with the same coefficientwise Cartan,
by projecting to these monomials.
\end{proof}

The three factorial series have unbounded degrees and lie outside
\eqref{eq:char-ambient}, whose elements have only finitely many
coweight degrees. Conversely the normalized part of $\mathscr K$
allows $\sum_{n\ge1}Y_{i,s_0+2d_i L'n}^{-n}$, with $s_0$ an
allowed $Y$ label and $L'$ a positive integer. Its partial sums
belong to the ring and converge in the specified truncations.
The termwise screening has positive terms of weights
$-n\varpi_i+(s_0/(2d_i)+L'n)\alpha_i$, inadmissible for $L'$
sufficiently large. Since all contributions have the same sign,
agreement with the limits of the finite sums would force each of
these terms in the output. Thus the termwise formula has no
continuous extension there for the specified truncations. This
last test alone gives no obstruction to an arbitrary discontinuous
map.

\end{document}